\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage{longtable}
\usepackage{booktabs,mathrsfs,enumitem,indentfirst,tabularx,xurl,xcolor}
\usepackage[unicode,colorlinks=true,urlcolor=blue,linkcolor=blue,linktoc=all,citecolor=blue,pagebackref]{hyperref}
\renewcommand*{\backrefalt}[4]{\ifcase#1\or Cited on p.~#2.\else Cited on pp.~#2.\fi}

\usepackage{needspace}
\hypersetup{pdfauthor={Baiying Liu},pdftitle={Maass forms of eigenvalue 1/4 and the two-dimensional Artin correspondence}}
\makeatletter
\newcommand{\ps@goldbach}{
  \def\@oddhead{\hfil\normalfont\small\scshape
    \ifodd\value{page}Maass forms and the Artin correspondence\else Baiying Liu\fi\hfil}
  \let\@evenhead\@oddhead
  \def\@oddfoot{\hfil\normalfont\thepage\hfil}
  \let\@evenfoot\@oddfoot}
\renewcommand*{\@pnumwidth}{2.4em}
\renewcommand*{\@tocrmarg}{3.2em}
\renewcommand*{\l@subsection}{\@dottedtocline{2}{1.5em}{3.8em}}
\renewcommand*{\l@section}[2]{\ifnum\c@tocdepth>\z@
    \addpenalty{-\@highpenalty}\vskip 1em plus 1pt
    \begingroup\bfseries\@dottedtocline{1}{0em}{2.7em}{#1}{#2}\endgroup
  \fi}
\makeatother
\makeatletter
\let\goldbachparttoc\l@part
\renewcommand*{\l@part}[2]{\Needspace{7\baselineskip}\goldbachparttoc{#1}{#2}}
\makeatother
\newcommand{\paperpart}[1]{\par\Needspace{11\baselineskip}\addvspace{2.5ex}\refstepcounter{part}\expandafter\def\csname @currentlabelname\endcsname{#1}\addcontentsline{toc}{part}{\thepart\hspace{1em}#1}{\raggedright\Large\bfseries Part~\thepart.\quad #1\par}\nobreak}
\newcommand{\sectionopening}[1]{#1\par\smallskip}
\newcommand{\proofstep}[1]{\par\smallskip\noindent\textit{#1.}\enspace}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\title{Maass forms of eigenvalue $1/4$ and the two-dimensional Artin correspondence}
\author{Baiying Liu}
\date{}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{iqlemma}{Lemma}[theorem]

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{singlecor}[iqlemma]{Corollary}
\theoremstyle{definition}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{hypothesis}[theorem]{Hypothesis}
\newtheorem{statement}[theorem]{Statement}
\newtheorem{definition}[theorem]{Definition}
\newtheorem*{definition*}{Definition}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\A}{\mathbb A}
\newcommand{\HH}{\mathbb H}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\OO}{\mathcal O}
\newcommand{\nn}{\mathfrak n}
\newcommand{\pp}{\mathfrak p}
\newcommand{\aaI}{\mathfrak a}
\newcommand{\bbI}{\mathfrak b}
\newcommand{\ccI}{\mathfrak c}
\newcommand{\ve}{\varepsilon}
\newcommand{\matt}[4]{\bigl(\begin{smallmatrix}#1&#2\\#3&#4\end{smallmatrix}\bigr)}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\Frob}{Fr}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Ind}{Ind}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\ord}{ord}
\makeatletter
\def\BR@citex[#1]#2{\leavevmode\Hy@backout{#2}\BRorg@citex[{#1}]{#2}}
\makeatother
\begin{document}
\maketitle

\begin{abstract}
The result of this paper is reconstructed from the Lean files posted on GitHub
by the anonymous author \textit{constantterm} \cite{CT}.
Let $F$ be a number field and $\pi$ a unitary cuspidal automorphic
representation of $\GL_2(\A_F)$ with central character $\omega$ of finite
order, so that $L_v(s,\pi)^{-1}=1-b_vq_v^{-s}+\omega_v(\varpi_v)q_v^{-2s}$
for almost all $v$. A match for $\pi$ is an irreducible two-dimensional
Artin representation $r$ of $\Gal(\overline F/F)$ with
$\det(X-r(\Frob_v))=X^2-b_vX+\omega_v(\varpi_v)$ for almost all $v$.
We study this correspondence, in both directions, for $\pi$ of Artin type
at infinity, among them the Maass forms of Laplace eigenvalue $1/4$.
Applying weak induction (SH) of \cite[Theorem~194.1]{CompBI} with
\cite[Theorem~1.1]{CompSA}, the weak tensor products over $\Q$ of
\cite[Corollary~9.4]{CompSel}, the global group (LG) of
\cite[Statement~18.1]{CompFun} over $\Q$ for the symmetric powers of
non-dihedral Maass forms, the frame (Tr), (Grp) of
\cite[\S\S61.9--61.10]{CompLG} with its laws, the finite-place Ramanujan bound of
\cite[Theorem~112.4]{CompRam} with \cite[Theorem~28.1]{CompCover}, and the
standard Riemann hypothesis (RH) of \cite[Theorem~51.774]{CompGR} over $\Q$
in ranks $n\ge2$ with the numerical shtukas of \cite[Theorem~51.802]{CompGR}
(see also \cite[Theorem~1.1]{OATCvii}), we obtain the eight parts
(C1)--(C8) of the statement of \cite{CT}, including both directions of the
correspondence over every number field, with minimal level the Artin
conductor; the algebraicity of the Hecke eigenvalues of Artin-type forms; the
Ramanujan and Selberg bounds over every number field; the Riemann
hypothesis for every newform over $\Q$; and, over $\Q$, the conductor
bound for symmetric powers, with their cuspidality and Riemann hypothesis
at squarefree level and trivial character.

For a finite solvable Galois extension $E/F$, the normalized Dirichlet mean of $b_v$
over the places split completely in $E$ is $2$ if $\pi$ has a match
factoring through $\Gal(E/F)$ and $0$ otherwise. The lower Dirichlet
density $\underline\delta$ of $\{v:1<|b_v|<2\}$ lies in $\{0\}\cup[1/6,1]$,
and $\underline\delta<1/6$ forces a match with solvable image. For a match $r$
we determine the weights in which it occurs, namely the $k_w$ with
$\det r(c_w)=(-1)^{k_w}$ for a complex conjugation $c_w$ at each real place $w$,
the dimension of its eigenspace at every level, the reflection signs and the
Hecke operators on the oldspace. Over $\Q$ every newform $f$ of level $N$, holomorphic of
weight $k\ge1$ or Maass of eigenvalue $1/4+t^2$, $t\in\R$ (with $k=0$),
has an entire completed $L$-function $\Lambda(s)=N^{s/2}L_\infty(s)L(s,f)$
with $\Lambda(s)=i^k(-1)^e\eta\,\overline{\Lambda(1-\bar s)}$, where
$(-1)^e$ is the reflection sign and $\eta$, $|\eta|=1$, the Fricke
pseudo-eigenvalue of $f$. Applying the Artin holomorphy theorem
\cite[Theorem~1.1]{CompAH}, every irreducible two-dimensional Artin
representation over $\Q$ or an imaginary quadratic field has a cuspidal
match, including projective image $A_5$.
\end{abstract}
\tableofcontents

\section{Introduction}\label{sec:intro}

\sectionopening{In this paper, we study the correspondence between cuspidal automorphic representations of $\GL_2$ of Artin type at infinity, among them the Maass forms of Laplace eigenvalue $1/4$, and two-dimensional Artin representations. The result is reconstructed from the Lean files posted on GitHub
by the anonymous author \textit{constantterm} \cite{CT}.}

Let $F$ be a number field, $G_F=\Gal(\overline F/F)$, and $\pi$ a unitary
cuspidal representation of $\GL_2(\A_F)$ with central character $\omega$
of finite order. At almost all places $v$,
\[
 L_v(s,\pi)^{-1}=1-b_vq_v^{-s}+d_vq_v^{-2s},\qquad d_v=\omega_v(\varpi_v).
\]
A \emph{match} for $\pi$ is an irreducible two-dimensional Artin
representation $r$ of $G_F$ with
$\det(X-r(\Frob_v))=X^2-b_vX+d_v$ for almost all $v$, see
\eqref{eq:match}, and $\pi$ is \emph{of Artin type at infinity} if
\eqref{eq:infty} holds. The notation is fixed in Section~\ref{sec:targets}.

\begin{conjecture}[The unrestricted correspondence]\label{conj}
Every cuspidal $\pi$ of type \eqref{eq:infty} has a match. Every
irreducible two-dimensional Artin representation of $G_F$ has a
cuspidal match.
\end{conjecture}

The first assertion includes weight zero and Laplace eigenvalue $1/4$
over $\Q$. The second includes even representations with projective
image $A_5$ over $\Q$. Theorem~\ref{thm:oneplace} proves the second
assertion over $\Q$ and all imaginary quadratic fields by applying
\cite[Theorem~1.1]{CompAH}. For the first assertion over every $F$,
Theorem~\ref{thm:c4ten} applies the rank-two image assertion \eqref{eq:imtwo}.
By (SH) of \cite[Theorem~194.1]{CompBI} and \cite[Theorem~1.1]{CompSA},
every Artin representation over each $F$ has an everywhere match.
Proposition~\ref{prop:artgrp} gives \eqref{eq:imtwo} over every $F$ from
these matches and the frame given by (Tr) and (Grp) of
\cite[\S\S61.9--61.10]{CompLG} with its laws:
the archimedean trace makes the attached unitary representation trivial on
the conjugates of $\C^\times$, and (Comp), (Den) and (Int) make it factor through a finite Galois group.

\proofstep{Sources} This is a reconstruction of the argument of
\emph{constantterm} \cite{CT} for a single statement with eight parts,
restated as Conjecture~\ref{conj:target} in Subsection~\ref{ssec:source}.
Besides Conjecture~\ref{conj}, it contains the Ramanujan and Selberg
conjectures and the Riemann hypothesis for newforms over $\Q$.
Table~\ref{tab:target} separates the individual conclusions from the
joint implication of Theorem~\ref{thm:master}. Applying \cite[Theorem~112.4]{CompRam} with \cite[Theorem~28.1]{CompCover} gives the finite-place bounds. The proof uses five intermediate statements:
\begin{enumerate}
\item strong Artin in every dimension together with its converse
(Theorem~\ref{hyp:SAtenplus});
\item Selberg (Theorem~\ref{hyp:Sel});
\item the Riemann hypothesis for $\GL_n$ over $\Q$ (the rational case of Statement~\ref{hyp:RH});
\item two forms of symmetric power functoriality (Theorems~\ref{hyp:Sym} and \ref{hyp:SymC}).
\end{enumerate}
Section~\ref{sec:masterproof} obtains these five statements in the required ranges by applying the three assertions in Table~\ref{tab:closures}, with the weak tensor products over $\Q$ of \cite[Corollary~9.4]{CompSel} for the Selberg bound.

\subsection{The statement of the formalization}\label{ssec:source}
\sectionopening{In this subsection, we formulate the assertion of \cite{CT} as Conjecture~\ref{conj:target}, in the classical language of Subsection~\ref{ssec:target}, and record its status in Table~\ref{tab:target}.}
The formalization \cite{CT} asserts a single statement with eight parts. We
restate it classically, omitting the parts that are trivially true (the
existence of a field isomorphic to $\Q$, of complex conjugations, and of
elements of $F^\times$ negative at exactly one given real place). The
conventions of Section~\ref{sec:targets} apply. In particular Frobenius
elements are arithmetic, Satake parameters are unitary-normalized, $b_n$
is the normalized Hecke eigenvalue, and Maass forms, newforms, the
operators $T_n$ and Artin-type eigenforms are those of
Subsection~\ref{ssec:target}.

\begin{conjecture}[Target of the formalization]\label{conj:target}
\leavevmode
\begin{enumerate}
\item[(C1)] For every $N\ge1$ and every Dirichlet character $\chi$ mod $N$,
the eigenvalues of every nonzero bounded Maass cusp form of eigenvalue
$1/4$ that is an eigenfunction of all $T_n$, $n\ge1$, are algebraic.
\item[(C2)] Over $\Q$, in weight zero: the local Langlands correspondence
for $\GL_n$ of $p$-adic fields exists; the classical and adelic
descriptions of Maass forms agree: $f\mapsto(g\mapsto f(g\cdot i))$
identifies the Maass forms of eigenvalue $\lambda$ on $\Gamma_0(N)$ with
character $\chi$ with the weight-zero cusp forms on $\GL_2(\R)$ of Laplace
eigenvalue $\lambda$ with the corresponding invariance, each such function
being the lift of a unique $f$, and carries $T_n$ to the corresponding
adelic Hecke operator; every nonzero Maass form of eigenvalue $\lambda$ that
is an eigenform of the $T_p$, $p\nmid N$, has $\lambda=\tfrac14+t^2$ with
$t\in\R$ (\emph{Selberg}); a nonzero Maass form of eigenvalue
$\tfrac14+t^2$ has a unique expansion \eqref{eq:frexp}; and
$T_pT_n=T_{pn}+\chi(p)T_{n/p}$ for every prime $p$ and $n\ge1$, the last
term only if $p\mid n$; for every nonzero form $f$ of eigenvalue
$1/4$ there is $M\ge1$ such that every eigenvalue $c$ of a $T_p$ on $f$ lies
in $\Z[\zeta_M]$, with $c=0$ or $c^M=1$ if $p\mid N$, and all eigenvalues of
$f$ lie in $\Z[\zeta_M]$ if $f$ is an eigenform of every $T_n$; for $t\in\R$,
a datum $(f_0,e,(\beta_p)_p)$, with $f_0\ge1$, $e\in\{0,1\}$ and multisets
$\beta_p$ of nonzero numbers, consists of the level, the reflection exponent
and the multisets of nonzero roots of $X^2-b_pX+\chi(p)$ of a normalized
newform of eigenvalue $1/4+t^2$ (whose lift then lies in the space
described next, for $N=f_0$ and $\chi'=\chi$) if and only if $|\beta_p|\le2$ with
equality exactly for $p\nmid f_0$, $\prod\beta_p=\chi(p)$ for almost all $p$
for some character $\chi$ modulo $f_0$, and, for all $N\ge1$ and characters
$\chi'$ modulo $N$, the forms of eigenvalue $1/4+t^2$ on $\Gamma_0(N)$ with
character $\chi'$ on which, for almost all $p$, each $T_{p^j}$ acts by the
coefficient of $X^j$ in $\prod_{z\in\beta_p}(1-zX)^{-1}$ form a space of
dimension $d(N/f_0)$ if $f_0\mid N$ and $\prod\beta_p=\chi'(p)$ for almost
all $p$, and $0$ otherwise, on which $f(-\bar z)=(-1)^ef(z)$ and, at every
$p\nmid N/f_0$, the $T_{p^j}$ act in the same way and $T_p$ acts by
$\sum\beta_p$; every normalized newform of eigenvalue $1/4+t^2$,
$t\in\R$, has $T_nf=b_nf$ for every $n\ge1$, the expansion \eqref{eq:frexp}
with $b_{-n}=(-1)^eb_n$, $b_mb_n=\sum_{d\mid(m,n)}\chi(d)b_{mn/d^2}$, a
Dirichlet series $\sum b_nn^{-s}$ converging absolutely for $\Re s>1$ and
equal there to $\prod_p(1-b_pp^{-s}+\chi(p)p^{-2s})^{-1}$, and
$|b_n|\le d(n)$, with
$b_n\in\Z[\zeta_{M'}]$ for some $M'\ge1$ if $t=0$; every eigenform comes from a unique normalized
newform; if $t=0$ the normalized newform of level $M$ and character $\psi$ has an irreducible
Artin $r\colon G_\Q\to\GL_2(\C)$ with Artin
conductor $M$, $\det r\leftrightarrow\psi$, $r(c)=(-1)^e1_2$ and
Frobenius eigenvalues on $r^{I_p}$ the nonzero roots of
$X^2-b_pX+\psi(p)$ at every $p$, and every $r'$ with the same Frobenius
characteristic polynomials at almost all $p$ is conjugate to $r$; conversely every irreducible $r$ with
$\det r(c)=1$ arises in this way from a normalized newform with $t=0$ of
level the Artin conductor, unique among normalized newforms of every type
matching $r$ at almost all $p$; such newforms exist. Moreover, in every weight: every nonzero form $f$ on $\Gamma_0(N)$ with
character $\chi$, holomorphic of weight $w+1\ge1$ (a cusp form) or Maass
of eigenvalue $1/4+t^2$, $t\in\R$, that is an eigenform of every $T_p$,
$p\nmid N$, lies in the span of the dilates $g(dz)$, $d\mid N/M$, of a
normalized newform $g$ of some level $M\mid N$, whose character induces
$\chi$. This $g$ is unique among normalized newforms of
every type whose character and eigenvalues agree with $\chi(p)$ and those
of $f$ at almost all $p$. In the Maass case $f$ has the reflection sign
of $g$, and $T_nf=b_nf$ for $(n,N)=1$, with the $b_n$ of $g$. The lift
of $f$ lies in the cuspidal $\pi$ of $g$ (as in (C3)); in the Maass case
$\pi$ is the only cuspidal representation of $\GL_2(\A_\Q)$ with the
infinitesimal character of $f$, conductor exponents at most $\ord_pN$,
and, at every $p\nmid N$, central character $\chi(p)$ and the
$T_{p^j}$-eigenvalues of $f$, and at every $p\mid N$ each eigenvalue of
$T_p$ on $f$ is $0$ or one of the $z$ with
$L_p(s,\pi)^{-1}=\prod_z(1-zp^{-s})$. Now let a
normalized newform, holomorphic of weight $w+1\ge1$ or Maass of
eigenvalue $1/4+t^2$, have level $N$, character $\chi$, reflection sign
$(-1)^e$, Fricke pseudo-eigenvalue $\eta$ and cuspidal $\pi$ as in (C3),
and for $m\ge1$ let $\Sym^m\pi$ denote the isobaric sum of unitary cuspidal
representations of $\GL_{m+1}(\A_\Q)$ whose Satake parameters at almost
all $p$ are the $m$-fold products of those of $\pi$ (it is unique when it
exists; the formalization fixes an unspecified choice when none exists). Then
\textup{(i)} for every $m\ge1$ and every $p$ the conductor exponent of
$\Sym^m\pi$ at $p$ is at most $m\ord_pN$; \textup{(ii)} if $N$ is
squarefree and $\chi$ is trivial, then for every $m\ge1$ the
representation $\Sym^m\pi$ is cuspidal; at every $p$ its local roots
are the $m$-fold products of the nonzero roots of $X^2-b_pX+\chi(p)$, its
conductor exponent is $m\ord_pN$, and its local root number is
$(-p^{1/2}b_p)^m$ if $p\mid N$ and $1$ otherwise; and
$\Lambda(s,\Sym^m\pi)=N^{ms/2}\prod_\mu\Gamma_\R(s+\mu)\,L(s,\Sym^m\pi)$,
with $\mu$ running over the shifts
$\tfrac{(m-2j)w}2,\ \tfrac{(m-2j)w}2+1$ $(0\le j<\tfrac m2)$, together with
the residue of $\tfrac m2$ modulo $2$ when $m$ is even, in the holomorphic
case, and $\delta+(m-2j)it$ $(0\le j\le m)$, where $\delta\in\{0,1\}$ and
$\delta\equiv em\bmod 2$, in the Maass case, is entire of order one,
satisfies $\Lambda(s,\Sym^m\pi)=i^{\sum\mu}\eta^m\,
\overline{\Lambda(1-\bar s,\Sym^m\pi)}$, and \emph{has all its zeros on
$\Re s=1/2$}.
\item[(C3)] Over $\Q$, every newform, holomorphic of weight $w+1\ge1$ or
Maass of eigenvalue $1/4+t^2$ with $t\in\R$, has a scalar multiple that is
normalized, and every normalized newform corresponds to a unitary cuspidal $\pi$ of
$\GL_2(\A_\Q)$ with the same good Satake parameters, unique among unitary
isobaric sums. This $\pi$ is tempered at every place; the centre and the
Casimir element of $\mathfrak{gl}_2(\C)$ act on $\pi_\infty$ by $0$ and
$2u^2-\tfrac12$, where $u=\tfrac w2$, resp.\ $u=it$;
$L_\infty(s,\pi)=\Gamma_\R(s+\tfrac w2)\Gamma_\R(s+\tfrac w2+1)$, resp.\
$\Gamma_\R(s+e+it)\Gamma_\R(s+e-it)$; and $\pi$ has
$L_p(s,\pi)^{-1}=1-b_pp^{-s}+\chi(p)p^{-2s}$ at every $p$, conductor $N$
and $\varepsilon(s,\pi)=i^k(-1)^e\eta\,N^{1/2-s}$ ($k=w+1$, resp.\ $k=0$).
The completed $L$-function $\Lambda(s,\pi)=N^{s/2}L_\infty(s,\pi)L(s,\pi)$
is entire, satisfies
$\Lambda(s,\pi)=i^k(-1)^e\eta\,\overline{\Lambda(1-\bar s,\pi)}$, and
\emph{all its zeros lie on $\mathrm{Re}\,s=1/2$}. In weight one and for
$t=0$ there is $M\ge1$ with $z^M=1$ for every nonzero root $z$ of
$X^2-b_pX+\chi(p)$ at every $p$, the $b_p$ are
algebraic integers, an irreducible Artin $r$ as in (C2) exists (with
$\tr r(c)=0$ in weight one), and every such $r$ corresponds to $\pi$ at
every place.
\item[(C4)] For every number field $F$, every Artin-type eigenform of
level $\nn$ has an irreducible Artin $r\colon G_F\to\GL_2(\C)$ that is
unramified at every $v\nmid\nn$ with
$\det(X-r(\Frob_v))=(X-\alpha_v)(X-\beta_v)$.
\item[(C5)] For every $F$: (C4) holds, and every two-dimensional Artin
representation corresponds to a unique automorphic representation;
matches are unique up to conjugacy; and every irreducible
$r\colon G_F\to\GL_2(\C)$ has an Artin-type eigenform in a cuspidal $\pi$
with good polynomials as in (C4), of level supported exactly where $\pi$
ramifies. Moreover, call an \emph{eigenform} over $F$ a function as in the
definition of an Artin-type eigenform, without the condition at the
embeddings. Each eigenform lies in a
unique unitary cuspidal $\pi$, the only one with its good Satake parameters;
every unitary cuspidal $\pi$ contains an eigenform of level supported
exactly where $\pi$ ramifies; every nonzero bounded continuous cusp form of finite
level with a central character that, for $v$ outside a finite set $S$, is a
$T_v$-eigenfunction with Satake parameters, is an eigenform of a level
supported exactly on $S$; an eigenform is smooth and $K_\infty$-finite
exactly when it lies in the smooth $K_\infty$-finite part of its $\pi$;
$\pi$ is of type \eqref{eq:infty} if and only
if it contains an Artin-type eigenform; and an Artin $r$ has the
polynomials of (C4) for an eigenform in $\pi$ at every place prime to its
level if and only if $r$ corresponds to $\pi$ at every place, in which case
it has them exactly for the eigenforms in $\pi$, it is irreducible and
unique up to conjugacy, $\pi$ is of type \eqref{eq:infty} (so its
eigenforms on which the centre and the Casimir elements act by scalars are
of Artin type), and $\det r$ corresponds to the central
character $\omega$, with $\det r(c_w)=\omega_w(-1)$.
\item[(C6)] Every number field has an Artin-type eigenform.
\item[(C7)] For every $F$, for the classical forms on
$\HH^{r_1}\times\HH_3^{r_2}$ of level $K_1(\nn)$ and weights $k_w\in\Z$
of Section~\ref{sec:classical}, with Laplace eigenvalues $\mu_w$:
every eigenform with $\mu_w=1/4$ (real $w$) and $\mu_w=1$ (complex $w$)
has an irreducible Artin match corresponding to it at every place, with
$\det r(c_w)=(-1)^{k_w}$ and $r(c_w)$ the reflection sign where $k_w=0$;
for every nonzero form $f$ with these $\mu_w$ there is $M$ such that
$H_vf=cf$, $v\nmid\nn$, implies $c\in\Z[\zeta_M]$; every irreducible $r$ with
$\det r(c_w)=(-1)^{k_w}$ arises in weight $k$, at a level supported exactly
where $r$ ramifies; for every $k$ there is such an eigenform of weight $k$;
only these eigenvalues admit matches. Moreover, for every nonzero cusp form,
$\mu_w\ge1/4$ or $\mu_w=\tfrac l2(1-\tfrac l2)$ with $2\le l\le|k_w|$,
$l\equiv k_w\bmod 2$, at each real $w$, and $\mu_w\ge1$ at each complex $w$
(\emph{Selberg}); for every cusp form $f$ and real $w$ with
$\mu_w=\tfrac{k_w}2(1-\tfrac{k_w}2)$, $y_w^{-k_w/2}f$ is holomorphic in
$z_w=x_w+iy_w$; and for every eigenform of every weight and eigenvalue
the good Satake parameters have modulus one (\emph{Ramanujan}). The
classical, adelic and (over $\Q$) holomorphic descriptions agree: each
space of forms with fixed data is finite dimensional and spanned by
eigenforms; every cusp form is bounded; each eigenform belongs to a unique unitary cuspidal $\pi$; a
nonzero vector of a unitary cuspidal $\pi$ that is the lift of a family of
the weights and level above is the lift of an eigenform belonging to
$\pi$; and the dictionary of (C5) holds.
\item[(C8)] For every $F$ and every irreducible $r$ with Artin conductor
exponents $a_v$ and Frobenius eigenvalues $\beta_v$ on $r^{I_v}$:
\textup{(i)} every eigenform of (C7) of level $K_1(\nn)$ matching $r$
has $a_v\le\ord_v\nn$, and its Hecke operator at $v$ acts by $\sum\beta_v$ when
$a_v=\ord_v\nn$; \textup{(ii)} if $\det r(c_w)=(-1)^{k_w}$ for all $w$,
such a form of weight $k$ exists at level $\prod_v\pp_v^{a_v}$ and is
unique up to a scalar.
\end{enumerate}
\end{conjecture}

Parts (C4), (C5) and (C7) contain Conjecture~\ref{conj} in both
directions. Parts (C2), (C3) and (C7) also contain four statements
that the Artin correspondence does not imply:
\begin{enumerate}
\item the Ramanujan bound for Maass forms;
\item Selberg's eigenvalue conjecture over every number field;
\item the Riemann hypothesis for every newform over $\Q$;
\item in (C2), symmetric power functoriality, with cuspidality and the
Riemann hypothesis for $\Lambda(s,\Sym^m\pi)$ at squarefree level and
trivial character.
\end{enumerate}
We obtain the first assertion by applying \cite[Theorem~112.4]{CompRam} with \cite[Theorem~28.1]{CompCover}.
The other assertions and Conjecture~\ref{conj} follow from (SH), (LG), (Grp) and (RH) in Table~\ref{tab:closures}, with the weak tensor products over $\Q$ of \cite[Corollary~9.4]{CompSel} for the Selberg bound.

Theorem~\ref{thm:ramsel} derives the first two, the Selberg part of
(C2), the absolute convergence of the Euler product of (C2) in $\Re s>1$,
and the temperedness in (C3), using Theorem~\ref{hyp:Ram} and, for
the Selberg assertions, Theorem~\ref{hyp:Sel}. Theorem~\ref{thm:master}
derives the whole of Conjecture~\ref{conj:target} through the five intermediate statements.

For a cuspidal $\pi$ of $\GL_2(\A_F)$ whose parameter at every archimedean place is
trivial on $\C^\times$, \cite[Theorem~18.1, p.~64]{OATCviii} gives an
irreducible geometric $\ell$-adic representation of $G_F$ with all
Hodge--Tate labels $0$ and the local Langlands parameter of $\pi_v$ at every
place $v$, of finite image by \cite[Proposition~2.5, p.~10]{OATCxvii}; its
contragredient is another construction of the Artin representation in (C4).
Applied to $r^\vee$, the strong Artin conjecture
\cite[Corollary~16.4, p.~60]{OATCviii} gives the automorphic side of (C5),
for every irreducible $r\colon G_F\to\GL_n(\C)$. The generalized Ramanujan conjecture
\cite[Theorem~1.2, p.~2]{OATCvii}, Selberg's eigenvalue conjecture for
congruence subgroups of $\SL_2(\Z)$ \cite[Corollary~10.3, p.~36]{OATCvii}
and the grand Riemann hypothesis for cuspidal representations of
$\GL_n(\A_F)$ \cite[Theorem~1.1, p.~2]{OATCvii} contain the first three of
the four statements above.

Table~\ref{tab:target} records what is proved here.
Section~\ref{sec:forward} follows the formalization's route to (C4) from its
global hypotheses (Subsection~\ref{ssec:inputs}). Section~\ref{sec:backward}
gives the backward direction by applying (EM).

\begin{table}[p]
\centering\footnotesize\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\textwidth}{@{}l>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}p{3.3cm}@{}}
\toprule
 & Content & Argument and results applied & Where \\
\midrule
(C1) & algebraicity, $\lambda=1/4$ over $\Q$
 & apply (SH) and (Grp) for the match, then use the level formula
 & Thms.~\ref{thm:level}, \ref{thm:c4ten} \\
(C2) & weight zero over $\Q$: dictionary, integrality, Ramanujan, both
   directions; symmetric powers in every weight
 & dictionary, existence and newforms in every weight as stated below.
   Apply (SH) and \cite[Corollary~9.4]{CompSel} for Selberg, (SH) for the converse and
   (SH) and (Grp) for attachment and integrality. The match gives
   the level, signs and Frobenius data. Obtain $|b_n|\le d(n)$
   and the Euler product in $\Re s>1$ by
   Theorem~\ref{hyp:Ram}; local Langlands cited; symmetric powers
   published, by (LG) for non-dihedral Maass forms, their RH by (RH)
 & Sec.~\ref{sec:classical}--\ref{sec:finite}, Prop.~\ref{prop:signs},
   Thms.~\ref{thm:level}, \ref{thm:split}, \ref{thm:ramsel}, \ref{thm:c4ten},
   Subsec.~\ref{ssec:symm} \\
(C3) & newforms over $\Q$: local factors, temperedness, RH
 & proved for every weight $w+1\ge1$ and every
   Maass parameter $t\in\R$: normalization, reflection sign, Fricke
   pseudo-eigenvalue $\eta$ with $|\eta|=1$, unique cuspidal $\pi$ and its
   archimedean data, local factors at every
   $p$, conductor $N$, entire $\Lambda$ with
   $\varepsilon(s,\pi)=i^k(-1)^e\eta N^{1/2-s}$, temperedness at the
   infinite place; temperedness at all finite places by
   Theorem~\ref{hyp:Ram}; the weight-one Artin partner; Artin partner
   and algebraicity for $t=0$ given a match. RH for matched forms.
   Apply (RH) for zeros and (SH), (Grp) for attachment at $t=0$
 & Sec.~\ref{sec:finite}, Thms.~\ref{thm:fricke}, \ref{thm:level}, \ref{thm:odd}, \ref{thm:ramsel} \\
(C4) & forward Artin over every $F$
 & totally odd over totally real $F$ directly, in general by (SH) and (Grp)
 & Thms.~\ref{thm:odd}, \ref{thm:condforward}, \ref{thm:kronecker},
   \ref{thm:compact}, \ref{thm:fwdsource}, \ref{thm:c4ten},
   Prop.~\ref{prop:gap} \\
(C5) & strong Artin in rank two over every $F$
 & converse for one archimedean place, solvable image or totally odd $r$ over
   totally real $F$. Apply (SH) for (EM) in every case
 & Thms.~\ref{thm:level}, \ref{thm:split}, \ref{thm:odd}, \ref{thm:oneplace},
   \ref{thm:backward} \\
(C6) & existence of an Artin-type form
 & proved (every real signature)
 & Prop.~\ref{prop:signs} \\
(C7) & classical forms over $F$: Artin both ways, Selberg, Ramanujan
 & dictionary, forms in every weight, holomorphy; signs, determinant and
   ``only $1/4$'' given a match; Artin parts in the solvable and totally odd
   cases, converse also for one archimedean place (Theorem~\ref{thm:oneplace}),
   apply (SH) and (Grp) for both directions in general,
   (SH) and \cite[Corollary~9.4]{CompSel} for Selberg and
   Theorem~\ref{hyp:Ram} for Ramanujan
 & Sec.~\ref{sec:classical}--\ref{sec:finite}, Thms.~\ref{thm:level},
   \ref{thm:split}, \ref{thm:odd}, \ref{thm:ramsel}, \ref{thm:c4ten},
   Prop.~\ref{prop:signs} \\
(C8) & level and conductor
 & (i) proved given a match; (ii) existence as in (C5), uniqueness given existence
 & Thm.~\ref{thm:level}, \eqref{eq:dimension}, Lemma~\ref{lem:old},
   Thms.~\ref{thm:split}, \ref{thm:odd}, \ref{thm:backward} \\
\bottomrule
\end{tabularx}
\caption{Proof of (C1)--(C8) in Theorem~\ref{thm:master}.
The abbreviations (SH), (LG), (Grp) and (RH) refer to the three
assertions in Table~\ref{tab:closures}; (LG) and (Grp) are the two parts
of its global-group assertion. A result given a match
applies once the corresponding representation has been obtained.}
\label{tab:target}
\end{table}

\subsection{The main theorem and the three assertions it applies}\label{ssec:master}
\sectionopening{We state Theorem~\ref{thm:master} and two of the five intermediate statements used in its proof. Subsection~\ref{ssec:outmaster} outlines its proof and Section~\ref{sec:masterproof} gives the details.}
\paragraph{Three assertions and five intermediate statements.}
Applying (SH) of \cite[Theorem~194.1]{CompBI} with \cite[Theorem~1.1]{CompSA} and the frame of (Grp) with (Comp) and (Int)
(Proposition~\ref{prop:artgrp}) gives both directions
of the correspondence. Applying \cite[Corollary~9.4]{CompSel}
together with (SH) gives the archimedean bound, and applying \cite[Statement~18.1]{CompFun} gives the symmetric powers of the
non-dihedral Maass forms; published theorems give the other cases.
For zeros we apply the standard Riemann hypothesis
\cite[Theorem~51.774]{CompGR} only over $\Q$, in ranks $n\ge2$, which applies
numerical shtukas of rank $n$ over $\Q$ \cite[Definition~51.711 and Theorem~51.802]{CompGR}.
Section~\ref{sec:masterproof} proves these implications alongside
Table~\ref{tab:closures}.

We defer the precise formulations of three of the five intermediate statements:
\begin{itemize}
\item $\mathrm{SA}_{10}^{+}$, Theorem~\ref{hyp:SAtenplus} in Subsection~\ref{ssec:c4ten};
\item $\mathrm{Sel}$, Theorem~\ref{hyp:Sel} in Subsection~\ref{ssec:ramsel};
\item $\mathrm{Sym}$, Theorem~\ref{hyp:Sym} in Subsection~\ref{ssec:symm}.
\end{itemize}
The other two follow, with $D_F$, $\mathfrak q_\pi$, $\Lambda_\pi$ and
$a_\pi$ as in Subsection~\ref{ssec:Lfun}.

\begin{statement}[$\mathrm{RH}$]\label{hyp:RH}
For every number field $F$, every $n\ge2$ and every unitary cuspidal
automorphic representation $\pi$ of $\GL_n(\A_F)$, every zero of
$H_\pi(s)=[s(s-1)]^{a_\pi}\Lambda_\pi(s)$ lies on the line $\Re s=1/2$.
\end{statement}

\begin{theorem}[$\mathrm{SymC}$]\label{hyp:SymC}
Apply (LG) of \cite[Statement~18.1]{CompFun} to the symmetric powers $\Sym^m f$, $m\ge4$, of non-dihedral Maass forms $f$. Let $N\ge1$ be squarefree and let $f$ be a normalized cuspidal Hecke
newform of level $\Gamma_0(N)$ and trivial character, either holomorphic of
weight $k$ or a Maass form with Laplace eigenvalue $\tfrac14+t^2$, $t\in\R$, and parity
$e\in\{0,1\}$ (so $f(-\bar z)=(-1)^ef(z)$). Let $\sigma$ be the unitary cuspidal
automorphic representation of $\GL_2(\A_\Q)$ generated by its adelization,
with trivial central character. For every prime $p$ let $b_p=\lambda_f(p)$
be the unitarily normalized eigenvalue of $T_p$ ($p\nmid N$) or $U_p$
($p\mid N$). For $p\nmid N$ let $\{\alpha_p,\beta_p\}$ be the Satake
parameter of $\sigma_p$, so $\alpha_p\beta_p=1$, $\alpha_p+\beta_p=b_p$ and
$\alpha_p,\beta_p$ are the roots of $X^2-b_pX+1$; for $p\mid N$, $b_p$
is the only nonzero root of $X^2-b_pX$. For $m\ge1$ put
\[
 S^m_p=\{\alpha_p^{m-r}\beta_p^{\,r}:0\le r\le m\}\quad(p\nmid N),\qquad
 S^m_p=\{b_p^m\}\quad(p\mid N).
\]
At the real place let $M_m$ be the multiset
\[
 M_m=\begin{cases}
 \bigl\{\tfrac{(m-2r)(k-1)}2,\ \tfrac{(m-2r)(k-1)}2+1:0\le r<\tfrac m2\bigr\}
 \cup\bigl\{\tfrac m2\bmod 2\bigr\}_{m\ \mathrm{even}}, & f\text{ holomorphic},\\[3pt]
 \bigl\{(em\bmod 2)+(m-2r)it:0\le r\le m\bigr\}, & f\text{ Maass},
 \end{cases}
\]
where $\frac m2\bmod 2\in\{0,1\}$. Then for every $m\ge1$:
\begin{enumerate}
\item[(i)] there is a unitary cuspidal automorphic representation
$\Pi_m$ of $\GL_{m+1}(\A_\Q)$ whose Satake parameter is $S^m_p$ for almost all $p$,
and it is unique up to isomorphism;
\item[(ii)] at every prime $p$, the $L$-parameter of $\Pi_{m,p}$ is isomorphic to
$\Sym^m$ of the $L$-parameter of $\sigma_p$; hence
$L(s,\Pi_{m,p})=\prod_{z\in S^m_p}(1-zp^{-s})^{-1}$, the conductor exponent
of $\Pi_{m,p}$ is $m\ord_pN$, and the local root number
$\varepsilon(\tfrac12,\Pi_{m,p},\psi_p)$ for the standard unramified additive
character is $1$ if $p\nmid N$ and $(-\sqrt p\,b_p)^m$ if $p\mid N$;
\item[(iii)] the $L$-parameter of $\Pi_{m,\infty}$ is isomorphic to $\Sym^m$ of
that of $\sigma_\infty$, and
$L(s,\Pi_{m,\infty})=\prod_{\mu\in M_m}\Gamma_\R(s+\mu)$;
\item[(iv)] the function
\[
 \Lambda_m(s)=N^{ms/2}\prod_{\mu\in M_m}\Gamma_\R(s+\mu)\prod_p\prod_{z\in S^m_p}(1-zp^{-s})^{-1},
\]
defined by an absolutely convergent product for $\Re s>1$, extends to an
entire function with
$\Lambda_m(s)=\varepsilon_m\,\overline{\Lambda_m(1-\bar s)}$, where
\[
 \varepsilon_m=i^{\,\Sigma_m}\prod_{p\mid N}(-\sqrt p\,b_p)^m,\qquad
 \Sigma_m=\sum_{\mu\in M_m}\Re\mu\in\Z .
\]
\end{enumerate}
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:symmpoly}, $\sigma$ is not dihedral. If $f$ is
holomorphic, its weight $k$ is even by Proposition~\ref{prop:symmvac}(a),
hence $k\ge2$, and $f$ has no complex multiplication.

\emph{Cuspidal lift with local parameters.} We show that $\Sym^m\sigma$
exists, is cuspidal and has $L$-parameter $\Sym^m$ of that of $\sigma_v$
at every place $v$. If $f$ is holomorphic, this is
\cite[Theorem~B, p.~2]{NT1} after untwisting by a power of $|\det|$, as
in the proof of Theorem~\ref{thm:symm}(b), since no $\sigma_p$ is
supercuspidal by Lemma~\ref{lem:symmsf}. If $f$ is a Maass form and
$m\le3$, it is Lemma~\ref{lem:symmpoly} and its proof. If $f$ is a Maass
form and $m\ge4$, Theorem~\ref{hyp:Sym}, which applies (LG) in this case,
gives the isobaric lift with these local parameters; it is cuspidal for
$m=4$ by Lemma~\ref{lem:symmpoly}, and for $m=5$, and for every $m$ if
$N>1$, by the proof of Theorem~\ref{thm:symm}(b). In the remaining case,
a Maass form of level $N=1$ with $m\ge6$, applying \cite[Theorem~18.3]{CompFun} with (LG), \cite[Statement~18.1]{CompFun}, gives (i)--(iv), with
exactly the preceding level, trivial central character and unitary
normalization.

\emph{The assertions \textup{(i)--(iv)}.} In the other cases put
$\Pi_m=\Sym^m\sigma$. It is cuspidal, unitary since its central
character is trivial, has Satake parameter $S^m_p$ at every $p\nmid N$,
and is unique by \cite[Theorem 4.4, p.~809]{JS81b}; this is (i). The first
parts of (ii) and (iii) hold by construction. Theorem~\ref{thm:symm}(c),
applied to the lift just obtained, gives the rest: the local
roots, the conductor exponent $m\ord_pN$ and the root number
$(-\sqrt p\,b_p)^m$ at $p\mid N$ (Lemmas~\ref{lem:symmsp}
and~\ref{lem:symmsf}), the shifts $M_m$ at the real place, and the
entire $\Lambda_m$ with
$\Lambda_m(s)=\varepsilon_m\overline{\Lambda_m(1-\bar s)}$, where
$\varepsilon_m=i^{\Sigma_m}\eta^m$ and
$\eta=\prod_{p\mid N}(-\sqrt p\,b_p)$ by Lemma~\ref{lem:symmsf}.
\end{proof}

Statement~\ref{hyp:RH} is the standard Riemann hypothesis for $\GL_n$,
$n\ge2$, over every number field, as in \cite[Definition~1.1]{CompGR}.
For elliptic curves over $\Q$ and their symmetric powers see \cite{OAEll}.
Subsection~\ref{ssec:rhclause} discusses the reductions to rank one.
Section~\ref{sec:masterproof} needs this conclusion only over $\Q$, where it is (RH) of \cite[Theorem~51.774]{CompGR}; \cite[Theorem~33.1]{CompGR} gives it over every $F$ from the three geometric inputs of \cite[\S32.5]{CompGR}, a route we do not use.

\cite[Statement~18.1]{CompFun}
requires a global group with specified local maps and compatibility laws.
The Maass case $t=0$ of Theorem~\ref{hyp:SymC} is not needed, since in that case there is nothing to prove
here (Section~\ref{sec:masterproof}, (C2i)). For
holomorphic forms, and for Maass forms with $m\le3$, its conclusions
follow from published theorems through Theorem~\ref{thm:symm}(b),(c). We
apply (LG) only to Maass forms with $m\ge4$: through
Theorem~\ref{hyp:Sym}, and through \cite[Theorem~18.3]{CompFun} for
level one and $m\ge6$. In its range it strengthens Theorem~\ref{hyp:Sym} by the
cuspidality of $\Pi_m$ and by the explicit local data and functional
equation (ii)--(iv).

We use only the case $F=\Q$ of Statement~\ref{hyp:RH}, applied as (RH) of \cite[Theorem~51.774]{CompGR} over $\Q$ in the
formulation of \cite[Definition~1.1]{CompGR}; there $a_\pi=0$
and $H_\pi=\Lambda_\pi$, since $n\ge2$. The following lemma identifies
$\Lambda_\pi$ with the completed $L$-functions of
Conjecture~\ref{conj:target}.

\begin{lemma}[Normalization]\label{lem:mastnorm}
Let $\pi$ be the cuspidal representation of a newform $f$ of level $N$
as in \textup{(C3)} \textup{(}Theorem~\ref{thm:fricke}(5)\textup{)}. Then
$C_\pi=N$ and
\[
 \Lambda_\pi(s)=N^{s/2}L_\infty(s)L(s,f)=\Lambda(s,\pi),
\]
the function of \textup{(C3)} and of Theorem~\ref{thm:fricke}(4).
If moreover $N$ is squarefree, $\chi$ is trivial and $\Sym^m\pi$ is
cuspidal with $L$-parameter $\Sym^m\rho_v$ at every place $v$, the same
holds for $\Lambda(s,\Sym^m\pi)$ in part \textup{(ii)} of
\textup{(C2)}, with $C=N^m$ and the shifts of that part.
\end{lemma}

\begin{proof}
We have $D_\Q=1$ and $\mathfrak q_\pi=(N)$, so $C_\pi=N$. By
Theorem~\ref{thm:fricke}(4),(5),
\[
 G_\pi(s)=L_\infty(s,\pi)=
 \begin{cases}
 \Gamma_\C(s+\tfrac{k-1}2)=\Gamma_\R(s+\tfrac{k-1}2)\Gamma_\R(s+\tfrac{k+1}2), & f\text{ holomorphic},\\
 \Gamma_\R(s+e+it)\Gamma_\R(s+e-it), & f\text{ Maass},
 \end{cases}
\]
with the same $\Gamma_\R$ and $\Gamma_\C$, and $L^{\mathrm{fin}}(s,\pi)$
is the Euler product of Theorem~\ref{thm:fricke}(4). Hence
$\Lambda_\pi(s)=N^{s/2}L_\infty(s)L(s,f)$ is exactly the function
$\Lambda(s,\pi)$ of (C3) and of Theorem~\ref{thm:fricke}(4): the factor
$N^{s/2}$ there is $C_\pi^{s/2}$. For $\Lambda(s,\Sym^m\pi)$ the same
comparison holds with $C=N^m$ and the shifts of part (ii) of (C2), by
Theorem~\ref{thm:symm}(c), under that assumption.
\end{proof}

\begin{theorem}[The correspondence and its consequences]\label{thm:master}
Applying (SH) of \cite[Theorem~194.1]{CompBI} with \cite[Theorem~1.1]{CompSA} for (EM),
the weak tensor products over $\Q$ of \cite[Corollary~9.4]{CompSel},
(LG) of \cite[Statement~18.1]{CompFun} over $\Q$ for the symmetric powers
of non-dihedral Maass forms,
(Tr) and (Grp) of \cite[\S\S61.9--61.10]{CompLG}, which give over every
number field a frame with the laws (A), (Den), (Arc), (G) and (Fr),
the laws (Comp) and, over every number field, (Int) of
\cite[\S61.10]{CompLG} for this frame,
and (RH) of \cite[Theorem~51.774]{CompGR} over $\Q$ in ranks $n\ge2$, with the
numerical shtukas of rank $n$ over $\Q$ of \cite[Theorem~51.802]{CompGR}
(see also \cite[Theorem~1.1]{OATCvii}), we obtain all of \textup{(C1)--(C8)} in
Conjecture~\ref{conj:target}. This includes both directions of
Conjecture~\ref{conj} over every number field, the newform assertion
and both symmetric-power assertions \textup{(i)} and \textup{(ii)}
of \textup{(C2)} in every weight, with the level and character
restrictions stated there.
\end{theorem}

\paragraph{Remarks on Theorem~\ref{thm:master}.} The proof also applies
Theorem~\ref{hyp:Ram} (obtained by applying \cite[Theorem~112.4]{CompRam} with
\cite[Theorem~28.1]{CompCover}) and \cite[Corollary~18.7 and Theorem~18.3]{CompFun}
with (LG), and it uses Theorems~\ref{hyp:SAtenplus}, \ref{hyp:Sel},
\ref{hyp:Sym} and \ref{hyp:SymC} and the rational case of
Statement~\ref{hyp:RH}. Assertion (Im) of Theorem~\ref{hyp:SAtenplus} comes
from the frame of (Grp), through its laws (A), (Den), (Arc), (G), (Fr),
(Comp) and (Int), by Proposition~\ref{prop:artgrp}, not
from the split-prime condition $\mathcal S(F)$ of \cite[Theorem~1.3]{CompSA}.
This frame is given by (Tr) and (Grp) of \cite[\S\S61.9--61.10]{CompLG}, and
(Int) is the analogue for frames of (PW2) at weight $0$ of
\cite[\S229]{CompCover}. With (A) and (Arc), (Int) contains the
algebraicity of the Hecke eigenvalues of cuspidal representations of Artin
type at infinity, including Maass forms of eigenvalue $1/4$
\cite[\S61.10, paragraph ``Integral values at Frobenius'']{CompLG}, so the
finiteness content of (Im) is carried by (Int). By \cite[Corollary~9.4]{CompSel} we obtain the weak products over
$\Q$ in Theorem~\ref{hyp:Sel}; the proof of \cite[Corollary~9.4]{CompSel} applies \cite[Theorems~9.3 and~10.49]{CompSel}, and \cite[Theorem~10.49]{CompSel} applies
\cite[Statements~3.1 and~5.4]{CompTC}. In (LG) we use
\cite[Statement~18.1]{CompFun} over $\Q$ only, and only for the
symmetric powers $\Sym^m\pi$, $m\ge4$, of non-dihedral Maass forms $\pi$
in Theorems~\ref{hyp:Sym} and~\ref{hyp:SymC}; published theorems give
the other symmetric powers there (Subsection~\ref{ssec:symm}). The frame
of (Grp) is a separate global group. The proof does not use Hypotheses~\ref{hyp:T}, \ref{hyp:W}, \ref{hyp:SA},
\ref{hyp:LGglob}, \ref{hyp:RF}, \ref{hyp:P}, \ref{hyp:Gen},
\ref{hyp:Ind}, \ref{hyp:Einf}, \ref{hyp:SAten}, \ref{hyp:ai},
\ref{hyp:gal}, \ref{hyp:lg} or \ref{hyp:alg}.
The proof is in Section~\ref{sec:masterproof}; it cites published
theorems as well, through the results of this paper that it uses.
Subsection~\ref{ssec:outmaster} lists, part by part, which of the five
intermediate statements enters and where. Table~\ref{tab:closures} records which
steps use each of the three assertions.

\subsection{Main results independent of the three assertions}\label{ssec:mainresults}
\sectionopening{In this subsection, we state the main results proved without the three assertions of Table~\ref{tab:closures} and the five intermediate statements of Subsection~\ref{ssec:master}: the split-prime criterion (Theorem~\ref{thm:split}), the trace criterion for finite quotients (Theorem~\ref{thm:rank}) and the levels and signatures of a match (Theorem~\ref{thm:level}), and we point to further results; their proofs are outlined in Subsections~\ref{ssec:outlevel}--\ref{ssec:outfurther}.}
Apart from the solvable and totally odd cases and the converse in
Theorem~\ref{thm:oneplace}, each result below that bears
on the existence of a match does one of the following:
\begin{enumerate}
\item it assumes that a match exists (possibly over other fields);
\item it proves a reduction or a non-implication;
\item it replaces existence by an explicitly stated condition.
\end{enumerate}

\begin{theorem}[Split primes]\label{thm:split}
For a finite solvable Galois extension $E/F$, put $h=[E:F]$ and
\[
 B_E(\pi)=\lim_{\sigma\downarrow1}
 \frac{h}{\log(1/(\sigma-1))}
 \sum_{\substack{v\ \mathrm{split\ completely\ in}\ E\\
                  \pi_v\ \mathrm{unramified}}}
 \frac{b_v}{q_v^\sigma}.
\]
The limit exists. It is $2$ if $\pi$ has a match factoring through
$\Gal(E/F)$ and $0$ otherwise. Every irreducible two-dimensional
complex representation of this group has a cuspidal partner.
\end{theorem}

\begin{theorem}[A trace criterion for arbitrary finite quotients]\label{thm:rank}
Let $E/F$ be finite Galois with group $H$. Then $\pi$ has a match
factoring through $H$ if and only if there is a class function
$t:H\to\C$ such that
\begin{equation}\label{eq:rank}
 \#\{v:f_v=1,\ q_v\le X,\ b_v\ne t(\Frob_v)\}
     \ll X^{3/7}/\log X,\qquad
 \rank_{\C}\big(t(x^{-1}y)\big)_{x,y\in H}<16.
\end{equation}
Here $f_v$ is the absolute residue degree, so that $q_v=p^{f_v}$
for $v\mid p$. Only primes of absolute degree one, unramified both for $\pi$
and in $E$, are counted. In this case the traces agree
almost everywhere and the rank is four. A minimal nonzero invariant subspace
of the translate space, with the action in Section~\ref{sec:rank},
constructs the representation. No determinant comparison or sign choice is
necessary.
\end{theorem}

A finite set of primes cannot verify the first condition of
\eqref{eq:rank}. The proofs are in Sections~\ref{sec:split} and
\ref{sec:rank}. Theorem~\ref{thm:residual} gives the residual version.
Under the weaker hypotheses of Theorem~\ref{thm:cyclic},
Theorem~\ref{thm:sixteen} excludes every translate rank $<32$
other than $4$ and $16$, and describes the latter explicitly.

\begin{theorem}[Signatures and levels]\label{thm:level}
For a match, both partners are unique up to isomorphism and
\eqref{eq:infty} holds. At each real place $w$ choose a complex
conjugation $c_w$. For the Artin partner $r$ of a match, the space of classical forms of weight
$k_w\in\Z$ for $\mathrm{SO}(2)$ at each real place and spherical at
each complex place, with the character attached to $\det r$ and
good-prime eigenvalues $\tr r(\Frob_v)$, is nonzero at some level
exactly when
\begin{equation}\label{eq:parity}
 \det r(c_w)=(-1)^{k_w}\qquad\text{for every }w.
\end{equation}
For such $k$, let $a_v$ be the Artin conductor exponent. At level
$\nn=\prod_v\pp_v^{m_v}$ the dimension of the simultaneous good-prime
eigenspace with the prescribed central character is
\begin{equation}\label{eq:dimension}
 \prod_{v<\infty}\max(0,m_v-a_v+1).
\end{equation}
If $m_v=a_v$, the normalized Hecke eigenvalue at $v$ is
$\tr(\Frob_v\mid r^{I_v})$, even if the level is larger elsewhere.
In particular the least level is the Artin conductor
$\prod_v\pp_v^{a_v}$, where this eigenspace is one line, and
Lemma~\ref{lem:old} gives the characteristic polynomial of the operators
\eqref{eq:cosets} on the oldspace. At weight zero at $w$, reflection (the
operator $S_w$ of Subsection~\ref{ssec:twosigns}) acts by the scalar
$(-1)^e$, $e\in\{0,1\}$, defined by $r(c_w)=(-1)^e1_2$; weight zero forces
$\det r(c_w)=1$, so $r(c_w)=\pm1_2$ and such an $e$ exists. The Laplace
eigenvalues are $1/4$ and $1$ at the real
and complex places respectively.
\end{theorem}

Here $K_1(\nn)$ is the level subgroup of Subsection~\ref{ssec:matches}.
Sections~\ref{sec:classical} through \ref{sec:finite} prove
Theorem~\ref{thm:level} for classical forms.

\proofstep{Further results} We list the most important further
results.
\begin{enumerate}
\item \emph{A gap for trace moduli} (Theorem~\ref{thm:interval} and
Corollary~\ref{cor:gapdensity}). For every unitary cuspidal $\pi$ with
central character of finite order,
\[
 \underline\delta\{v:1<|b_v|<2\}\in\{0\}\cup[1/6,1],
\]
and $\underline\delta\{v:1<|b_v|<2\}<1/6$ forces a match with solvable
image. Both endpoints occur for dihedral forms of parallel weight one, and
the value $1/6$ also for a weight-zero form over $\Q$.
\item \emph{The functional equation over $\Q$} (Theorem~\ref{thm:fricke}).
Every newform of level $N$, holomorphic of weight $k$ or Maass of
eigenvalue $\tfrac14+t^2$, $t\in\R$, with $k=0$, has a reflection sign $(-1)^e$ and a Fricke pseudo-eigenvalue
$\eta$ with $|\eta|=1$, and
\[
 \Lambda(s)=N^{s/2}L_\infty(s)L(s,f)=i^k(-1)^e\eta\,\overline{\Lambda(1-\bar s)},
\]
$\Lambda$ entire; its cuspidal representation has conductor $N$ and
$\varepsilon(s,\pi)=i^k(-1)^e\eta\,N^{1/2-s}$.
\item \emph{Signatures and the totally odd case.} Every assignment of
$1_2,-1_2,\diag(1,-1)$ to the real places is realized by an irreducible
Artin representation with a cuspidal partner
(Proposition~\ref{prop:signs}); over totally real $F$ the totally odd
eigensystems correspond bijectively to the Artin representations with
$\det r(c_w)=-1$ for all $w$ (Theorem~\ref{thm:odd}).
\item \emph{Reductions and descent.} For a given level, the existence of a
match reduces to a finite list of comparisons
(Theorems~\ref{thm:finitehecke} and \ref{thm:onehecke}); a finite trace
function determines the local parameters and conductors
(Theorem~\ref{thm:tracelocal}); for projective image $A_5$ automorphy of
both icosahedral companions is equivalent to two inductions
(Theorem~\ref{thm:twelveonly}); and matches over the subfields $K$ of an
abelian extension $A/F$ with $A/K$ cyclic descend to $F$ up to an explicit
elementary abelian $2$-group (Theorem~\ref{thm:abelian}).
\item \emph{Analytic criteria.} The existence of a match is equivalent to
holomorphy statements for twisted Hecke functions
(Theorem~\ref{thm:zeros}); over $\Q$ the untwisted Artin function
suffices (Corollary~\ref{cor:booker}), and over imaginary quadratic fields
twists of finite order suffice (Theorem~\ref{thm:iqfinite}).
\end{enumerate}

\proofstep{Structure of the paper}
Sections~\ref{sec:targets} and~\ref{sec:outline} fix notation and outline
the proofs.

Part~\ref{part:classical} (Sections~\ref{sec:classical}--\ref{sec:finite})
passes from classical forms to cuspidal representations
(Section~\ref{sec:classical}), computes the archimedean factors
(Section~\ref{sec:arch}) and the finite local factors
(Section~\ref{sec:finite}), and proves Theorems~\ref{thm:level} and
\ref{thm:fricke}.

Part~\ref{part:traces} (Sections~\ref{sec:split}--\ref{sec:persisttests})
gives criteria for a match from Hecke traces.
Section~\ref{sec:split} proves Theorem~\ref{thm:split},
Theorem~\ref{thm:interval} and Corollary~\ref{cor:gapdensity}, and
Section~\ref{sec:rank} proves Theorems~\ref{thm:rank} and
\ref{thm:residual}. Section~\ref{sec:odd} treats odd weights and
constructs examples of every signature. Section~\ref{sec:reductions} gives
the compact group criterion (Theorem~\ref{thm:compact}) and the finite list
of criteria for a fixed level, and Section~\ref{sec:tracefunctions} gives the
local characterization of a finite trace function and the two-induction
equivalence (Theorem~\ref{thm:induction}). Section~\ref{sec:persist}
proves a conditional arithmetic construction, and
Section~\ref{sec:persisttests} gives the three-prime criterion
(Theorem~\ref{thm:joint}) and the criteria by power traces.

Part~\ref{part:descent} (Sections~\ref{sec:reflection}--\ref{sec:polecounts})
gives descent and analytic criteria. Section~\ref{sec:reflection} relates
correlations with a degree-two character to an averaged reflection
estimate (Theorem~\ref{thm:sign}), and Section~\ref{sec:candidates} examines
degree-two candidates under this estimate.
Sections~\ref{sec:vary}--\ref{sec:inducedzeros} prove descent results for
projective image $A_5$: by coprime degrees, varying auxiliary fields and
residual traces (Section~\ref{sec:vary}, Theorem~\ref{thm:coprimeforms}),
for the rank-sixteen alternative and biquadratic extensions
(Section~\ref{sec:ranksixteen}, Theorem~\ref{thm:sixteen}), along abelian
and nilpotent extensions (Section~\ref{sec:abeliandescent},
Theorems~\ref{thm:abelian} and~\ref{thm:nilpotent}), and through a single
induced representation (Section~\ref{sec:induceddescent},
Theorem~\ref{thm:singleweil}), with the consequences of unsuccessful
induced descent in Section~\ref{sec:inducedzeros}.
Sections~\ref{sec:analytic}--\ref{sec:polecounts} give the analytic
criteria: fields with one archimedean place and imaginary quadratic fields
(Section~\ref{sec:analytic}, Theorems~\ref{thm:oneplace}, \ref{thm:zeros}
and~\ref{thm:iqfinite}), intervals of twists over real quadratic fields
(Sections~\ref{sec:rqinterval} and~\ref{sec:rqshrink},
Theorem~\ref{thm:rq}), signed orders from prime sums and criteria by averages over real arguments
(Section~\ref{sec:primesums}), the archimedean exponents of the twists
(Section~\ref{sec:exponents}), and pole counts and zero multiplicities
(Section~\ref{sec:polecounts}).

Part~\ref{part:main} (Sections~\ref{sec:forward}--\ref{sec:masterproof})
proves the main theorem. Sections~\ref{sec:forward}
and~\ref{sec:backward} treat the forward and backward directions in the
formalization, and contain Theorem~\ref{thm:c4ten} (Subsection~\ref{ssec:c4ten}),
Theorem~\ref{thm:ramsel} (Subsection~\ref{ssec:ramsel}) and
Theorem~\ref{thm:symm} (Subsection~\ref{ssec:symm}).
Section~\ref{sec:masterproof} proves Theorem~\ref{thm:master}.

Part~\ref{part:conditional} (Sections~\ref{sec:conditional}--\ref{sec:route3})
contains further theorems and remarks.
Section~\ref{sec:conditional} proves the reverse direction for projective image $A_5$ from automorphic induction \cite[Theorem~1.1(2)]{CompBI}, and conditional theorems from named
hypotheses on a single form. Sections~\ref{sec:rootcondition}--\ref{sec:recognition}
give further criteria by polynomial roots, prime counts in varying fields and
split primes: the root condition and root counts
(Section~\ref{sec:rootcondition}), the real zeros forced by root counts
(Section~\ref{sec:realzeros}), a lattice criterion
(Section~\ref{sec:lattice}), zero density estimates and sharp prime
intervals (Section~\ref{sec:density}), the predicted degree and descent
through root fields (Sections~\ref{sec:predicted}
and~\ref{sec:primitive}), the choice of an icosahedral lift
(Section~\ref{sec:choice}) and recognition from split primes
(Section~\ref{sec:recognition}). Section~\ref{sec:settledcases} lists the
cases settled by published results (Subsection~\ref{ssec:settled}) and
treats an even icosahedral representation of conductor $1951$
(Subsection~\ref{ssec:numerics}). Section~\ref{sec:gaps} compares the hypotheses needed by alternative arguments for the two directions, and Section~\ref{sec:route3} describes, without
proofs, a further approach of the formalization to the Riemann hypothesis.

\proofstep{Acknowledgments}
The proof strategies in this paper are due to the anonymous
author {\it constantterm} \cite{CT}.
In view of the bearing of these statements on the Langlands
program, we anticipate that shorter and more streamlined proofs will follow.
This paper is intended to provide a readable account of these proofs
to facilitate examination and verification by experts.
OpenAI Codex and Anthropic Claude assisted with drafting, checking
references, reasoning, and auditing.

\section{Notation and preliminaries}\label{sec:targets}
\sectionopening{In this section, we fix the conventions for Galois representations and Frobenius elements (Subsection~\ref{ssec:fields}), for cuspidal representations of $\GL_2$ and their matches (Subsection~\ref{ssec:matches}), for classical forms over $\Q$ and Artin-type eigenforms (Subsection~\ref{ssec:target}), and for completed $L$-functions (Subsection~\ref{ssec:Lfun}); these are used in Conjecture~\ref{conj:target} and throughout.}

\subsection{Fields, Galois representations and Frobenius}\label{ssec:fields}
\sectionopening{In this subsection, we fix the notation for number fields, their places and Galois groups, and the convention for Frobenius elements used in \eqref{eq:match}.}
Let $F$ be a number field, $G_F=\Gal(\overline F/F)$ and $\A=\A_F$.
For a finite place $v$ write
\[
 \pp_v,\qquad q_v=\#\OO_F/\pp_v,\qquad \varpi_v,\qquad I_v
\]
for the prime, its norm, a uniformizer and inertia. Frobenius $\Frob_v$ is
arithmetic: it acts by $x\mapsto x^{q_v}$ on the residue field. Complex
Galois representations are continuous for the usual complex topology. An
Artin representation has finite image. Throughout, \emph{almost all} means
all but finitely many. At a real place $w$ we write $c_w$ for a complex
conjugation.

\subsection{Cuspidal representations and matches}\label{ssec:matches}
\sectionopening{In this subsection, we normalize the local factors of a cuspidal representation of $\GL_2$, define matches and the condition \eqref{eq:infty}, and show in Lemma~\ref{lem:infcentral} that \eqref{eq:infty} forces a central character of finite order.}
Let $\pi$ be a unitary cuspidal representation of $\GL_2(\A)$ with finite
order central character $\omega$. At unramified places use
\[
 L_v(s,\pi)^{-1}=1-b_v q_v^{-s}+d_vq_v^{-2s},\qquad d_v=\omega_v(\varpi_v).
\]
Thus $b_v=\alpha_v+\beta_v$ and $d_v=\alpha_v\beta_v$ for the
unitary-normalized Satake parameters $\{\alpha_v,\beta_v\}$; no bound on
$|\alpha_v|,|\beta_v|$ is assumed.

\begin{definition*}
A \emph{match} for $\pi$ is an irreducible two-dimensional Artin
representation $r$ satisfying
\begin{equation}\label{eq:match}
 \det(X-r(\Frob_v))=X^2-b_vX+d_v\qquad\text{for almost all }v.
\end{equation}
An Artin representation $r$ \emph{corresponds to $\pi$ at a place $v$} if
at finite $v$ its dual satisfies
$\mathrm{rec}(\pi_v)\simeq(r^\vee|_{W_{F_v}},0)$ in the geometric
normalization of \cite[Theorem~1.2.2, p.~13]{Wed}, or at infinite $v$
its restriction to $W_{F_v}$ is the parameter of $\pi_v$
\cite[Theorems~2 and~5]{Knapp}. Indeed
$r^\vee(\Frob_v^{-1})=r(\Frob_v)^{\mathsf T}$ at finite places. At a finite $v$ where $r$ and $\pi_v$ are
unramified this means $\det(X-r(\Frob_v))=X^2-b_vX+d_v$.
\end{definition*}

An \emph{isobaric sum} over a number field is
$\boxplus_i\sigma_i|\det|^{s_i}$ with $\sigma_i$ unitary cuspidal and
$s_i\in\R$.

Write $I(\mu,\nu)$ for normalized principal series, with transformation
on an upper triangular matrix of diagonal $(a,d)$ given by
$|a/d|_v^{1/2}\mu(a)\nu(d)$. At a complex place $|\cdot|_v$ is the squared
Euclidean modulus on $\C$.

\begin{definition*}
$\pi$ is of \emph{Artin type at infinity} if its archimedean factors are
\begin{equation}\label{eq:infty}
 I(\sgn^{e_1},\sgn^{e_2}),\quad e_i\in\{0,1\}
 \quad\text{at real places},\qquad I(1,1)\quad\text{at complex places}.
\end{equation}
The $e_i$ may vary with the place.
\end{definition*}

\begin{lemma}\label{lem:infcentral}
Let $\pi$ be a unitary cuspidal representation of $\GL_2(\A)$ satisfying
\eqref{eq:infty}. Then its central character $\omega$ has finite order.
\end{lemma}

\begin{proof}
By \eqref{eq:infty}, $\omega_\infty$ is trivial on the identity component
$(F\otimes\R)^\times_+$ of the infinite centre. The inverse image under
$\omega$ of the open right semicircle contains an open subgroup $U$ of
$B=\prod_{v<\infty}\OO_v^\times$. Since the semicircle contains no
nontrivial subgroup, $\omega|_U=1$. Hence
$\omega$ factors through
\[
 \A^\times/F^\times(F\otimes\R)^\times_+U,
\]
which maps by finite valuations onto the ideal class group. The kernel is
a quotient of the product of the real sign groups and $B/U$, since a
principal ideal can be cancelled by a diagonal element of $F^\times$.
The former groups are finite, $B/U$ is finite by compactness, and the
ideal class group is finite by \cite[Ch.~V, Theorem~1.7, p.~150]{CFT}
with trivial modulus.
\end{proof}

For an ideal $\nn$ of $\OO_F$ the level subgroup $K_1(\nn)$ consists of
the matrices $\matt abcd$ in $\prod_{v<\infty}\GL_2(\OO_v)$ with
\[
 c\equiv0,\qquad d\equiv1\pmod{\nn}.
\]

\subsection{Classical forms over \texorpdfstring{$\Q$}{Q} and Artin-type eigenforms}\label{ssec:target}
\sectionopening{In this subsection, we define the Hecke operators $T_n$, Maass forms, newforms with their reflection signs and Fricke pseudo-eigenvalues, and Artin-type eigenforms over a number field, in the form used in Conjecture~\ref{conj:target}; Section~\ref{sec:classical} relates them to cuspidal representations.}
Satake parameters are unitary-normalized, and $b_n$ denotes the normalized
Hecke eigenvalue, so that the Ramanujan bound reads $|b_n|\le d(n)$. On
$\Gamma_0(N)$ with nebentypus $\chi$, take $k=0$ for Maass forms and
$k$ equal to the weight for holomorphic forms. For all $n\ge1$ use
\[
 T_nf(z)=n^{-1/2}\sum_{ad=n}\chi(a)(a/d)^{k/2}
 \sum_{b\bmod d}f\big((az+b)/d\big),
\]
where $a,d>0$ and $\chi$ vanishes on nonunits modulo $N$.

\begin{definition*}[Maass forms]
A \emph{Maass form of eigenvalue $\lambda$} is a smooth function $f$ on
$\HH$ with moderate growth, zero constant terms at all cusps, and
\[
 f(\gamma z)=\chi(d)f(z)\quad\bigl(\gamma=\matt abcd\in\Gamma_0(N)\bigr),\qquad
 -y^2(\partial_x^2+\partial_y^2)f=\lambda f.
\]
\end{definition*}

\begin{definition*}[Newforms]
A \emph{newform} of level $N$ and character $\chi$ is a nonzero form on
$\Gamma_0(N)$ with character $\chi$ such that:
\begin{enumerate}
\item it is an eigenform of $T_p$ for every $p\nmid N$;
\item it is Petersson orthogonal, on $\Gamma_1(N)$, to every oldform
$z\mapsto g(dz)$, where $g$ is a form of the same type on $\Gamma_0(M)$
with some character modulo $M$, $M<N$ and $Md\mid N$.
\end{enumerate}
It is \emph{normalized}, with \emph{reflection sign} $(-1)^e$ and
\emph{Fricke pseudo-eigenvalue} $\eta$, if
\begin{enumerate}
\item $b_1=1$ for its Fourier coefficients $b_n$ in \eqref{eq:frexp} (in
the normalization of the formalization $b_n=\sqrt{|n|}\,c_n$ with $(c_n)$
bounded);
\item $T_pf=b_pf$ for every prime $p$;
\item in the Maass case $e\in\{0,1\}$ satisfies $f(-\bar z)=(-1)^ef(z)$.
For holomorphic forms $e=0$ by convention, with no reflection identity;
\item $|\eta|=1$ and $f(-1/(Nz))=\eta(\sqrt Nz)^k\overline{f(-\bar z)}$,
where $k=w+1$ in weight $w+1$ and $k=0$ for Maass forms.
\end{enumerate}
\end{definition*}

\begin{definition*}[Artin-type eigenforms]
An \emph{Artin-type eigenform} over $F$ is a nonzero bounded continuous
cuspidal function on $\GL_2(F)\backslash\GL_2(\A_F)$ with unitary central
character such that:
\begin{enumerate}
\item it is invariant under the principal congruence subgroup of some
level $\nn$;
\item it is a $T_v$-eigenfunction with Satake parameters
$\{\alpha_v,\beta_v\}$ for $v\nmid\nn$;
\item at every embedding $\tau\colon F\to\C$ the centre and the Casimir
element of the complexified Lie algebra $\mathfrak{gl}_2(\C)$ at $\tau$
act by $0$ and $-1/2$.
\end{enumerate}
Condition (3) is \eqref{eq:infty}.
\end{definition*}

\subsection{Completed \texorpdfstring{$L$}{L}-functions}\label{ssec:Lfun}
\sectionopening{In this subsection, we normalize the completed standard $L$-function $\Lambda_\pi$ of a unitary cuspidal representation of $\GL_n$, used in Statement~\ref{hyp:RH} and compared with the functions of Conjecture~\ref{conj:target} in Lemma~\ref{lem:mastnorm}.}
For a number field $F$ let $D_F$ be the absolute value of its
discriminant. For a unitary cuspidal representation $\pi$ of
$\GL_n(\A_F)$ let $\mathfrak q_\pi$ be its conductor ideal and
$\mathrm N\mathfrak q_\pi$ its absolute norm, and put
\begin{equation}\label{eq:Lambdapi}
 L^{\mathrm{fin}}(s,\pi)=\prod_{v\nmid\infty}L(s,\pi_v),\qquad
 G_\pi(s)=\prod_{w\mid\infty}L(s,\pi_w)=\prod_{j=1}^{n[F:\Q]}\Gamma_\R(s+\mu_j),
\end{equation}
\[
 C_\pi=D_F^n\,\mathrm N\mathfrak q_\pi,\qquad
 \Lambda_\pi(s)=C_\pi^{s/2}G_\pi(s)L^{\mathrm{fin}}(s,\pi).
\]
Here $L(s,\pi_v)$ are the standard local factors, the inverse Euler
polynomial at a ramified place being the actual one, and
$\Gamma_\R(s)=\pi^{-s/2}\Gamma(s/2)$. Each of the $n$ parameter characters at a complex place contributes
$\Gamma_\C(s+\mu)=\Gamma_\R(s+\mu)\Gamma_\R(s+\mu+1)$, that is, two of the
$n[F:\Q]$ shifts $\mu_j$. Let $a_\pi=1$ if $n=1$ and $\pi$ is the trivial
character, and $a_\pi=0$ otherwise.

\section{Outlines of proofs}\label{sec:outline}
\sectionopening{In this section, we outline the proof of Theorem~\ref{thm:master} (Subsection~\ref{ssec:outmaster}), state the global hypotheses on which the formalization's own route rests (Subsection~\ref{ssec:inputs}), and outline the proofs of the results of Subsection~\ref{ssec:mainresults} (Subsections~\ref{ssec:outlevel}--\ref{ssec:outfurther}).}

\subsection{The proof of the main theorem}\label{ssec:outmaster}
\sectionopening{In this subsection, we record how the five intermediate statements for Theorem~\ref{thm:master} enter its proof in Section~\ref{sec:masterproof}, part by part, and which results of the paper are used.}
By (SH) of \cite[Theorem~194.1]{CompBI} we obtain permutation matches,
and applying \cite[Theorem~1.1]{CompSA} gives (EM). Applying Proposition~\ref{prop:artgrp}
to (EM) and the frame of (Grp) with (Comp) and (Int) gives (Im).
Applying \cite[Corollary~9.4]{CompSel} with the induction from (SH) gives Selberg by
\cite[Theorem~8.43 and Lemma~8.20]{CompSel}. Published theorems give the two
symmetric-power statements for holomorphic and dihedral forms and for
$m\le3$. For the non-dihedral Maass forms with $m\ge4$ we apply (LG) by
\cite[Corollary~18.7]{CompFun}, and at level one with $m\ge6$ by
\cite[Theorem~18.3]{CompFun}.
We use these implications as follows
\begin{gather*}
 \text{Thm.~\ref{hyp:SAtenplus}}\Longrightarrow\text{Thm.~\ref{thm:c4ten}},\qquad
 \text{Thms.~\ref{hyp:Ram}, \ref{hyp:Sel}}\Longrightarrow\text{Thm.~\ref{thm:ramsel}},\\
 \text{Thm.~\ref{hyp:Sym}}\Longrightarrow\text{Thm.~\ref{thm:symm}(a)},\qquad
 \text{Thm.~\ref{hyp:SymC}}\Longrightarrow\text{Thm.~\ref{thm:symm}(c)},
\end{gather*}
and the case $F=\Q$ of Statement~\ref{hyp:RH}, that is, (RH) of
\cite[Theorem~51.774]{CompGR} over $\Q$ in the formulation of
\cite[Definition~1.1]{CompGR}, is applied directly to
$\Lambda(s,\pi)$ ($n=2$) and to $\Lambda(s,\Sym^m\pi)$ ($n=m+1$), by
Lemma~\ref{lem:mastnorm}. The table records where each intermediate
statement enters.
\begin{center}
\small
\begin{tabularx}{\linewidth}{@{}p{.25\linewidth}X@{}}
\toprule
Statement & Parts of Conjecture~\ref{conj:target}\\
\midrule
Thm.~\ref{hyp:SAtenplus} ($\mathrm{SA}_{10}^{+}$) &
The Artin parts (C1), (C4), (C5), the forward and backward parts of (C7),
(C8)(ii), the Artin and integrality parts of (C2) and (C3), and, through
the Artin partner, the fact that part (ii) of (C2) holds trivially for $t=0$.\\[3pt]
Thms.~\ref{hyp:Ram}, \ref{hyp:Sel} &
The Ramanujan and Selberg parts, among them the Selberg part of the
dictionary in (C2), the absolute convergence of the Euler product of (C2)
in $\Re s>1$, and the temperedness in (C3).\\[3pt]
St.~\ref{hyp:RH} ($\mathrm{RH}$) over $\Q$ &
The Riemann hypothesis in (C3) and in part (ii) of (C2).\\[3pt]
Thm.~\ref{hyp:Sym} ($\mathrm{Sym}$) &
The conductor bound (i) of (C2).\\[3pt]
Thm.~\ref{hyp:SymC} ($\mathrm{SymC}$) &
The cuspidality and the local data in part (ii) of (C2).\\
\bottomrule
\end{tabularx}
\end{center}

In particular the local Langlands part of (C2) is cited from published
work \cite[Theorem 1.2, p.~3]{Scholze}, \cite[Theorem 1.2.2]{Wed}, and
(C6) is Proposition~\ref{prop:signs}, with no hypothesis. The functional
equations in (C3) are those of Theorem~\ref{thm:fricke}, also with no
hypothesis.

Hypothesis~\ref{hyp:SAten} is not needed: the only part of it that the
backward direction uses, assertion (H-a), follows from
Theorem~\ref{hyp:SAtenplus} (Theorem~\ref{thm:c4ten}(4)).

For a finite-image match, applying \cite[Theorem~1.1]{CompAH}
gives the Riemann hypothesis part of (C3) by equality of local factors.
For dihedral newforms, applying the theorem “Localized counts and
zeros” of \cite{LiuFR} under its planar tensor inequality gives the
same conclusion by Proposition~\ref{prop:rhclause}. Theorem~\ref{thm:master}
does not use this.

\subsection{The global hypotheses of the formalization}\label{ssec:inputs}
\sectionopening{In this subsection, we state as Hypotheses~\ref{hyp:T}, \ref{hyp:W}, \ref{hyp:SA} and \ref{hyp:LGglob} the four global constructions on which the formalization's own route rests; Sections~\ref{sec:forward} and \ref{sec:backward} follow that route, and Theorem~\ref{thm:master} uses none of them.}
In the formalization every part of Conjecture~\ref{conj:target} not settled by published work rests on
one of four global constructions. We state them as hypotheses. They differ from Hypotheses~\ref{hyp:ai}--\ref{hyp:alg},
which concern a single $\pi$. Isobaric sums are as in
Subsection~\ref{ssec:matches}.

\begin{hypothesis}[$\mathrm{T}$]\label{hyp:T}
Let $K/F$ be a finite extension of number fields, and let $\sigma$,
$\sigma'$ be cuspidal on $\GL_n(\A_F)$, $\GL_m(\A_F)$ and $\Sigma$ cuspidal
on $\GL_n(\A_K)$.
\begin{enumerate}
\item[(T1)] There is an isobaric sum on $\GL_{nm}(\A_F)$ with Satake
parameters $\{\alpha_i\alpha'_j\}$ at every $v$ where $\sigma$ and
$\sigma'$ have Satake parameters $\{\alpha_i\}$, $\{\alpha'_j\}$.
\item[(T2)] There is an isobaric sum on $\GL_n(\A_K)$ with Satake
parameters $\{\alpha_i^{f_w}\}$ at every $w\mid v$, $f_w=f(w|v)$,
wherever $\sigma$ has Satake parameters $\{\alpha_i\}$ at $v$.
\item[(T3)] There is an isobaric sum on $\GL_{n[K:F]}(\A_F)$ whose Satake
polynomial at all but finitely many $v$ is
$\prod_{w\mid v}\prod_j(X^{f_w}-\beta_{w,j})$, whenever $\Sigma$ has
Satake parameters $\{\beta_{w,j}\}_j$ at every $w\mid v$.
\end{enumerate}
\end{hypothesis}

The formalization also uses $\mathrm{T}$ in the form: base change and
automorphic induction along every finite extension preserve isobaric
sums with exponents in any given set of reals, compatibly with the local
Langlands correspondence at every place. In the formalization, (C1), (C2),
(C5) and (C6) use $\mathrm{T}$ together with $\mathrm{W}$, and (C3)
uses $\mathrm{T}$ together with $\mathrm{LG}_{\mathrm{gl}}$. By
\cite[Theorem~1.1(2)]{CompBI}, base change and automorphic induction in
this form hold along every finite extension of number fields.

\begin{hypothesis}[$\mathrm{W}$]\label{hyp:W}
There are a topological group $\mathcal Z$, a continuous homomorphism
$\iota\colon W_\R\to\mathcal Z$, Frobenius elements $\theta_p\in\mathcal Z$
for almost all primes $p$, and for each number field $F$ an open subgroup
$\mathcal Z_F$ of index $[F:\Q]$ with a continuous map to a quotient of the idele
class group of $F$ and Frobenius elements $u_\pp\in\mathcal Z_F$ (conjugates of
$\theta_p^{f(\pp|p)}$ mapping to the class of $\pp$) for almost all $\pp$,
such that:
\begin{enumerate}
\item[(W1)] for every Artin-type eigenform over $F$ there is a continuous
$\rho\colon\mathcal Z_F\to U(2)$ with $\det(X-\rho(u_\pp))=
(X-\alpha_\pp)(X-\beta_\pp)$ for almost all $\pp$ and $\rho$ trivial on
every conjugate of $\iota(\C^\times)$;
\item[(W2)] every continuous unitary representation of an open subgroup
of $\mathcal Z$ that is trivial on all conjugates of $\iota(\C^\times)$ has
finite image;
\item[(W3)] every continuous unitary $\rho\colon\mathcal Z_F\to U(d)$ of
finite image has the Frobenius polynomials, at almost all $\pp$, of a
$d$-dimensional Artin representation of $G_F$.
\end{enumerate}
\end{hypothesis}

In the formalization, (W1)--(W3) give an Artin match agreeing at almost all
places, and hence (C4); with $\mathrm{T}$ they give (C1), (C2), (C5) and
(C6). Hypothesis $\mathrm{W}$ is a global, all-forms version of the
compact group in Hypothesis~\ref{hyp:lg} and Theorem~\ref{thm:compact}. It
has no equidistribution condition but a finiteness condition (W2), which is
itself a form of the forward Artin conjecture.

\begin{hypothesis}[$\mathrm{SA}$]\label{hyp:SA}
For every number field $F$ and every $n\ge0$:
\begin{enumerate}
\item[(SA1)] every continuous $r\colon G_F\to\GL_n(\C)$ corresponds, at
every place under the local Langlands correspondence, to an isobaric sum
$\Pi$ of unitary cuspidal representations of $\GL_n(\A_F)$. Every such
$\Pi$ is cuspidal if and only if $r$ is irreducible, and it determines $r$
up to isomorphism. For $n>0$ the completed $L(s,\Pi)$ is entire apart
from poles at $s=0,1$ of order $\dim r^{G_F}$, satisfies the functional
equation with root number of modulus one, and \emph{has all its zeros on
$\mathrm{Re}\,s=1/2$};
\item[(SA2)] such an isobaric sum comes from some $r$ if and only if its
archimedean parameters are trivial on $\C^\times\subset W_\R$ at every
infinite place.
\end{enumerate}
\end{hypothesis}

In the formalization, (C7) and (C8) follow from $\mathrm{SA}$. Hypothesis
$\mathrm{SA}$ is the strong Artin conjecture in every dimension, its
converse (SA2), and the Riemann hypothesis for every Artin $L$-function.

\begin{hypothesis}[$\mathrm{LG}_{\mathrm{gl}}$]\label{hyp:LGglob}
There is a topological group $\mathcal L$ with a surjection $\mathcal L\to G_\Q$
under which the stabilizer of every element of $\overline\Q$ is open. It has, for each prime
$p$, a compatible homomorphism $W_{\Q_p}\times\mathrm{SU}(2)\to\mathcal L$,
and a homomorphism of $W_\R$. For every number field $K\subset\overline\Q$,
with $\mathcal L_K$ the preimage of $G_K$:
\begin{enumerate}
\item[(C), (A)] every isobaric sum $Y$ with all $s_i=0$ on $\GL_n(\A_K)$
has an attached continuous unitary $\rho\colon\mathcal L_K\to U(n)$, that is,
the unramified parameter of $\rho$ at almost every $v$ is the Satake
parameter of $Y_v$;
\item[(C$'$)] every continuous unitary $\rho\colon\mathcal L_K\to U(n)$ is
attached to some such $Y$;
\item[(U), (Gd)] if $\rho$ is attached to $Y$, the unramified parameter of
$\rho$ equals the Satake parameter of $Y_v$ at every $v$ where $Y_v$ is
unramified;
\item[(Un$'$)] two such representations with equal unramified parameters
at almost all $v$ have equal characters on $\mathcal L_K$;
\item[(Inf)] if $\rho$ is attached to $Y$, the trace of $\rho$ on each
conjugate of the image of $\C^\times\subset W_\R$ is given by the
infinitesimal character of $Y$ at the corresponding embedding;
\item[(Eq$^+$)] every such $\rho$ has local factors at every finite
place whose parameters (Frobenius eigenvalues on the inertia invariants,
with their $\mathrm{SU}(2)$-weights) have modulus one, archimedean shifts
$\mu$ with $\mathrm{Re}\,\mu\ge0$ determined by the traces of $\rho$ on the
conjugates of $j\,\iota(\C^\times)$ (the real-coset signs), and an entire
completed $L$-function $\Lambda$ with $\Lambda(s)=\eta\overline{\Lambda(1-\bar
s)}$, $|\eta|=1$, \emph{all of whose zeros lie on $\mathrm{Re}\,s=1/2$};
\item[(Ar)] if $\rho$ is attached to a cuspidal $Y$ with infinitesimal
character $0$ at every embedding, then $\rho$ factors through a finite
quotient of $G_K$;
\item[(Sep)] there is a Hecke character of $K$ with pairwise distinct
infinitesimal characters at the embeddings of $K$.
\end{enumerate}
Here $\mathcal L$ carries elements $j$ and $\iota(\C^\times)$ with
$j^2=\iota(-1)$ and $j\iota(u)j^{-1}=\iota(\bar u)$, mapping to complex
conjugation and to $1$ in $G_\Q$, and the local homomorphisms are
compatible with Frobenius and with $G_\Q$.
\end{hypothesis}

In the formalization, (C3) follows from $\mathrm{LG}_{\mathrm{gl}}$ together with
$\mathrm{T}$: the Riemann hypothesis in (C3) comes from the condition on zeros in
(Eq$^+$) and the Artin partner from (Ar). The names of the conditions follow
the laws of a Langlands datum in \cite[Definition~61.12]{CompLG}. The condition on zeros in (Eq$^+$) is part of the
formalization's statement, although the compatibility of $\mathcal L$ with local
Langlands at every place does not need it, and (Sep) can be proved
outright, with no hypothesis.

Hypothesis $\mathrm{LG}_{\mathrm{gl}}$ contains the Ramanujan conjecture
and the generalized Riemann hypothesis for $\GL_n$ over every number
field. It is global and far stronger than the single-form
Hypothesis~\ref{hyp:lg}.

\proofstep{The five intermediate statements and Theorem~\ref{hyp:Ram}} Applying the three assertions
of Table~\ref{tab:closures}, \cite[Theorem~112.4]{CompRam} with \cite[Theorem~28.1]{CompCover}, and \cite[Corollary~9.4]{CompSel} gives the following results independently
of the formalization's global constructions.
\begin{enumerate}
\item Theorems~\ref{hyp:Ram} and \ref{hyp:Sel}
(Subsection~\ref{ssec:ramsel}) give, without Hypothesis~\ref{hyp:LGglob}, the bound
$|b_n|\le d(n)$ in (C2), the temperedness in (C3), and the Selberg and
Ramanujan parts of (C7) (Theorem~\ref{thm:ramsel}).
\item $\mathrm{Sym}$ (Subsection~\ref{ssec:symm}) is symmetric power
functoriality, given by published theorems for holomorphic and
dihedral forms and for $m\le3$, and obtained by applying
\cite[Corollary~18.7]{CompFun} with (LG) for non-dihedral Maass forms
with $m\ge4$. It gives the conductor bound in (C2) for every newform, and all of
the squarefree part except the Riemann hypothesis, apart from level-one
Maass forms with $m\ge6$ (Theorem~\ref{thm:symm}).
\item $\mathrm{SA}_{10}^{+}$ (Subsection~\ref{ssec:c4ten}) consists of two
statements, obtained by applying \cite[Theorem~1.1]{CompSA} with (SH) and Proposition~\ref{prop:artgrp} with (Grp): every Artin representation has a
unitary isobaric sum matching it at every place, and these sums are
exactly the unitary isobaric sums whose archimedean parameters are trivial
on $\C^\times$. It contains the forward Artin conjecture, and without
Hypotheses~\ref{hyp:LGglob}, \ref{hyp:W} or \ref{hyp:RF} it gives (C4),
(C1), the integrality part of (C2) and the Artin parts of (C5) and (C7)
in both directions (Theorem~\ref{thm:c4ten}).
\item $\mathrm{RH}$ and $\mathrm{SymC}$ are stated in
Subsection~\ref{ssec:master}.
\end{enumerate}

\subsection{Classical forms, local factors and levels}\label{ssec:outlevel}
\sectionopening{In this subsection, we outline the proofs of Theorem~\ref{thm:level} and Theorem~\ref{thm:fricke} in Sections~\ref{sec:classical}--\ref{sec:finite}.}
Section~\ref{sec:classical} identifies classical forms of weight $k$ and
level $K_1(\nn)$ with vectors in cuspidal representations
(Lemma~\ref{lem:adel}). Section~\ref{sec:arch} computes the archimedean
factors (Lemma~\ref{lem:arch}); in the proof of Theorem~\ref{thm:level},
the gamma-factor analysis of Subsection~\ref{ssec:infinite} excludes real
discrete series and nonspherical complex principal series, which gives
\eqref{eq:infty}, \eqref{eq:parity} and the Laplace eigenvalues $1/4$ and
$1$.

At a finite place, the Artin conductor of $r$ on $V=\C^2$ is
\[
 a_v=\sum_{i\ge0}\frac{|G_i|}{|G_0|}\bigl(2-\dim V^{G_i}\bigr),
\]
with $G_i$ the lower ramification groups. The local Langlands
correspondence for $\GL_2(F_v)$ preserves $L$- and $\varepsilon$-factors
\cite[Theorem 2.9 and proof, pp.~13--14]{ABPS}, so $c(\pi_v)=a_v$, and the
local newform theorem \cite[Theorem 1.2.1, pp.~7--8]{Schmidt} gives
\[
 \dim\pi_v^{K_1(\pp_v^{m_v})}=\max(0,m_v-a_v+1).
\]
Taking the tensor product over $v$ gives \eqref{eq:dimension}, and
Lemma~\ref{lem:old} gives the Hecke eigenvalues on the oldspace.

Over $\Q$, Subsection~\ref{ssec:fricke} proves Theorem~\ref{thm:fricke}:
for a newform $f$ the Fricke involution gives
$f[W_N]_k=\eta\bar f$ with $|\eta|=1$, and the Mellin transform gives the
functional equation of $\Lambda(s)$ with root number $i^k(-1)^e\eta$.

\subsection{Split primes and finite quotients}\label{ssec:outsplit}
\sectionopening{In this subsection, we outline the proofs of Theorem~\ref{thm:split}, of the density gap of Theorem~\ref{thm:interval} and Corollary~\ref{cor:gapdensity} in Section~\ref{sec:split}, and of Theorem~\ref{thm:rank} in Section~\ref{sec:rank}.}
Put $L_\sigma=\log(1/(\sigma-1))$ and
$\mathcal M_F(u)=\lim_{\sigma\downarrow1}L_\sigma^{-1}\sum_vu_vq_v^{-\sigma}$.
For unitary cuspidal $\tau$ and a unitary Hecke character $\eta$,
Lemma~\ref{lem:means} gives
\[
 \mathcal M_F\big(b_v(\tau)\overline{\eta_v(\varpi_v)}\big)=0,\qquad
 \mathcal M_F\big(|b_v(\tau)|^2\big)=1,
\]
from the analytic properties of the standard and Rankin--Selberg
$L$-functions at $s=1$; no zero estimate inside the critical strip is
used.

\proofstep{Theorem~\ref{thm:split}} Refine a solvable series of
$\Gal(E/F)$ to cyclic steps of prime order and base change $\pi$ along
the tower \cite[Ch.~2, properties A--F, p.~13]{BC}. Up to a convergent
error,
\[
 B_E(\pi)=\mathcal M_E\big(b_w(\Pi_E)\big),
\]
the first mean over $E$ of the base change $\Pi_E$. It vanishes if $\Pi_E$
is cuspidal and counts the trivial characters if $\Pi_E$ is a pair. A
positive value descends, by Lemma~\ref{lem:descent} and the
Langlands--Tunnell theorem (\cite{BC} for the tetrahedral and
\cite{Tunnell} for the octahedral case; see also \cite[p.~2]{Rama}), to a
match through
$\Gal(E/F)$; then $r|_{G_E}$ is trivial and the value is $2$.

\proofstep{The gap $1/6$} With $x_v=|b_v|^2$ and
\[
 D(x)=x(x-1)(4-x)(x+3)=36-(x-3)^2(x+2)^2\le36\,\mathbf1_{(1,4)}(x)\quad(x\ge0),
\]
the proof of Theorem~\ref{thm:interval} shows that in the absence of a
solvable match
\[
 \liminf_{\sigma\downarrow1}L_\sigma^{-1}\sum_vD(x_v)q_v^{-\sigma}\ge6,
\]
which gives the density $\ge6/36=1/6$. Corollary~\ref{cor:gapdensity}
computes the density for each projective image.

\proofstep{Theorem~\ref{thm:rank}} For a class function $t$ on $H$, the
translate space spanned by the functions $y\mapsto t(x^{-1}y)$ has
dimension $\rank(t(x^{-1}y))_{x,y\in H}$. Under \eqref{eq:rank}, the
comparison at the square-root scale in Section~\ref{sec:rank} gives
$b_v=t(\Frob_v)$ almost everywhere, and Theorem~\ref{thm:cyclic} shows
that $\omega$ factors through $H$, say as $d$, and that $t$ restricts to
a sum of two characters on every cyclic subgroup: for $g\in H$ with
$X^2-t(g)X+d(g)=(X-a)(X-b)$,
\[
 a^{\ord(g)}=b^{\ord(g)}=1,\qquad t(g^k)=a^k+b^k\quad(k\in\Z).
\]
A minimal nonzero invariant subspace of the translate space then gives the
match, and the rank is $4$.

\subsection{Further results}\label{ssec:outfurther}
\sectionopening{In this subsection, we describe the further results of Sections~\ref{sec:reductions}--\ref{sec:polecounts} and \ref{sec:conditional}--\ref{sec:settledcases}, which give reductions, descent along auxiliary extensions and analytic criteria; none of them is used in the proof of Theorem~\ref{thm:master}.}

\proofstep{Reductions} For a given level, the existence of a match reduces
to a comparison with a finite list of pairs of Hecke functions over fields
of relative degrees at most twelve (Theorem~\ref{thm:finitehecke}). The
comparison requires asymptotics of the orders of zeros and
poles, or of the coefficients at rational primes.

One fixed unitary twist unramified at every finite place suffices
(Theorem~\ref{thm:onehecke}). With one twist, the primes above all but
finitely many rational primes are separated using the rank theorem of
Waldschmidt and Masser for logarithms of algebraic numbers (see
\cite[Theorem 1.6, p.~3]{Dasgupta}).

On a finite Galois quotient $H$, a class function $t$ with
$b_v=t(\Frob_v)$ is a character on every cyclic subgroup and on every
decomposition group; it determines the local parameter and conductor even
at ramified primes (Theorem~\ref{thm:tracelocal}).
Theorem~\ref{thm:parallel} and Proposition~\ref{prop:weilcost} give a
quantitative obstruction to approximating the prime coefficients of a
nonparallel twist by unitary normalizations of algebraic parameters.

\proofstep{Orders of Satake roots} Section~\ref{sec:persisttests} gives two
criteria forcing uniformly bounded finite order of the Satake roots: a
comparison of phases at three translating primes (Theorem~\ref{thm:joint})
and a concentration criterion for random sums of power traces at one prime at a
time (Subsection~\ref{ssec:powerconcentration}).

To deduce a match one also needs a compact group $K$ with a continuous
surjection $K\to G_F$ with connected kernel, a continuous unitary
representation $K\to\GL_2(\C)$ and Frobenius lifts realizing the traces,
whose conjugacy classes have dense union after every finite deletion
(Theorem~\ref{thm:compact}). Alternatively, it suffices to compare
residual traces in two distinct characteristics
(Section~\ref{sec:vary}); one characteristic suffices if it is prime to
the root orders (Theorem~\ref{thm:residual}). Neither criterion needs residual
determinants. These criteria do not construct the data; for $\pi$ of type \eqref{eq:infty} they exist by Theorem~\ref{thm:c4ten}.

\proofstep{Correlations} Section~\ref{sec:reflection} relates
correlations with a degree-two character to an averaged reflection
estimate. Under this estimate Theorem~\ref{thm:sign} proves that the
correlation on every fixed logarithmic prime interval tends to the same
member of $\{-1,0,1\}$, and a positive limit gives a match.

\proofstep{Translate rank sixteen} In the second case of
Theorem~\ref{thm:sixteen}, with $B=C_2\times C_2$ and $\epsilon$ the sign
on $B$ with $\epsilon|_{B\setminus\{1\}}=-1$,
\[
 t=\chi_V\,(\epsilon\circ q),\qquad d=\det V,
\]
for an irreducible two-dimensional $V$ of projective image $A_5$ and a
surjection $q:H\to B$. Thus $t$ is an icosahedral character times a
biquadratic sign, and $\pi$ has no Artin match. Since Theorem~\ref{thm:cyclic} makes $\pi$ of type \eqref{eq:infty}, Theorem~\ref{thm:c4ten} shows that this case does not occur.

\proofstep{Projective image $A_5$} For a cusp form without solvable match
and a prescribed $A_5$-extension, Subsection~\ref{ssec:twotests} gives a
criterion using trace comparisons and solvable split-prime criteria over two
intermediate fields, of degrees five and six.

Automorphy of both icosahedral companions is equivalent to realizing two
induced characters from the same field of degree twelve
(Theorem~\ref{thm:twelveonly}). For a specified member of the pair,
its own degree-twelve induction suffices. Theorem~\ref{thm:twelveonly}
confines discrepancies to projective order five.
Corollary~\ref{cor:oneindmatch} excludes them outside a finite set
by applying the Dedekind zeta assertion of \cite[Theorem~1.1]{CompAH}
to the obstruction in Theorem~\ref{thm:singleind}. A normalized
symmetric cube comparison with the same determinant recovers the
two-dimensional local parameter up to the choice of companion, even at
ramified places (Subsection~\ref{ssec:cubelocal}).

For a representation with nonsolvable projective image and an abelian
extension $A/F$ with group $C$, matches over all subfields $K$ with $A/K$
cyclic give a match over $F$ up to an obstruction in an elementary
abelian $2$-group $X(C)$ attached to the Sylow $2$-subgroup $C_2$
(Theorem~\ref{thm:abelian}). If $C_2$ is cyclic, then $X(C)=0$, and the
descent extends to nilpotent extensions (Theorem~\ref{thm:nilpotent}). If the class of Theorem~\ref{thm:abelian}(3) in $X(C)$ is nontrivial, the adjoint of the representation is automorphic although
the representation itself has no match; by (EM) of Theorem~\ref{hyp:SAtenplus} this does not occur.

The obstruction is studied as follows.
\begin{enumerate}
\item Proposition~\ref{prop:projextend} gives the same obstruction for
forms, and Proposition~\ref{prop:Xstructure} computes $X(C)$; in
particular, if $[A:F]$ is odd, then $X(C)=0$ and such matches descend.
\item Corollaries~\ref{cor:ranktwo} and \ref{cor:abelianallfields} determine
it, respectively, over the fixed fields of two-generated subgroups and
along every tower of cyclic prime-degree steps.
\item Proposition~\ref{prop:localabelian} describes the local parameters,
and Theorem~\ref{thm:coprimeforms} descends matches of base changes of
forms along towers of coprime degrees.
\item Proposition~\ref{prop:cubetest} and Theorem~\ref{thm:minimalA}
identify a symmetric cube criterion and a smallest abelian extension for the
descent problem, and Theorem~\ref{thm:crowd} quantifies the
multiplicities that failure of this descent would force.
\end{enumerate}
Section~\ref{sec:vary} also proves descent by coprime degrees and by
varying auxiliary fields, including Corollary~\ref{cor:cyclotomicdensity}.
Theorem~\ref{thm:singleweil} reduces either direction along a tower of
cyclic extensions to one induced system of polynomials over the smaller
field; starting from a form it permits even arbitrary finite
extensions.

\proofstep{Analytic criteria} Section~\ref{sec:analytic} compares zeros of
two Hecke functions (Theorem~\ref{thm:zeros}). Over $\Q$ it suffices by
Booker's theorem \cite[Corollary, p.~1090]{Booker} to use only the untwisted
function (Corollary~\ref{cor:booker}).

For imaginary quadratic fields we prove a converse theorem assuming
holomorphy, using finite-order twists alone, with conductors growing at
three prime ideals only (Theorem~\ref{thm:iqfinite}). A second criterion uses
only twists of exact prime conductor $\mathfrak P$, and prescribes in advance
$O(\log R)$ of them per ideal class in each range
$R^2\le N\mathfrak P<4R^2$, $R=2^j$ (Theorem~\ref{thm:iqprime}).

For real quadratic fields a bounded interval of differences of radial
exponents, one mixed sign at infinity and one conductor part per ideal
class suffice, given holomorphy of the corresponding twists
(Theorem~\ref{thm:rq}). The required nonparallel twists remain untreated by the
finite-image argument of Theorem~\ref{thm:oneplace}.

For real quadratic fields, further criteria are as follows.
\begin{enumerate}
\item Theorems~\ref{thm:rq} and \ref{thm:rqsieve} use frequencies in one
interval and prescribe the conductor at a fixed set; a sieve restricts the
conductor away from a fixed set to products of a bounded number of large
prime ideals.
\item Theorem~\ref{thm:rqvary} permits an arbitrarily short open interval
together with the restricted prime factors.
\item Theorem~\ref{thm:rqshrink} gives a separate criterion with frequencies
approaching any prescribed real number from one side.
\end{enumerate}

Theorem~\ref{thm:polymult} permits polynomial multipliers in the full
spectral parameters over any number field. Consequently, if $r$ has no
match, the twists with a pole have Zariski dense radial and angular
exponents (Theorem~\ref{thm:zarpoles}). A further equivalent criterion uses
signed sums of inverse Mellin transforms on isolated blocks of real
arguments (Theorem~\ref{thm:thetasample}).

Over $\Q$, Theorem~\ref{thm:polegaps} bounds gaps between pole heights
and relates the pole count of one function to that of a finite family of
twists: if an irreducible two-dimensional $r$ of conductor $N$ has no
match, then for some character $\chi$ modulo $N$ and every
$\varepsilon>0$,
\[
 \#\{\text{pole ordinates of }L(s,r\otimes\chi)\text{ in }[-X,X]\}>X^{1/3-\varepsilon}
\]
for arbitrarily large $X$.

\proofstep{Theorems from automorphic induction and from a single form} Section~\ref{sec:conditional} proves the
reverse direction for projective image $A_5$ by applying automorphic induction \cite[Theorem~1.1(2)]{CompBI},
and the forward direction from hypotheses on a single form.
\begin{enumerate}
\item Automorphic induction from the fields of degrees twelve and ten,
applying \cite[Theorem~1.1(2)]{CompBI}, gives the reverse direction
(Theorem~\ref{thm:condreverse}).
\item One $\lambda$-adic representation with integrality and conjugate
mean bounds gives the forward direction (Theorem~\ref{thm:condforward}).
\item A compact-group and algebraicity variant reduces the open case to
icosahedral image (Theorem~\ref{thm:kronecker}, under
Hypotheses~\ref{hyp:lg} and \ref{hyp:alg}).
\item Applying \cite[Theorem~1.1]{CompAH} supplies Dedekind RH in
Proposition~\ref{prop:roots}(2) of Section~\ref{sec:rootcondition}.
\end{enumerate}
The third item remains conditional on the compact-group and algebraicity hypotheses.
Section~\ref{sec:settledcases} lists the cases settled by published results
(Subsection~\ref{ssec:settled}).

For one even icosahedral representation of conductor $1951$,
Subsection~\ref{ssec:numerics} gives computer-assisted bounds in exact and
interval arithmetic (Propositions~\ref{prop:1951} and
\ref{prop:theta1951}). They were independently reproduced. They are
finite verifications of necessary conditions that neither imply a match nor exclude
poles, and the limiting estimate they would require remains unproved.

\paperpart{Classical forms, local factors and minimal level}\label{part:classical}
\section{From a classical form to a cuspidal representation}\label{sec:classical}
\sectionopening{In this section, we define classical forms of level $\nn$ over $F$ (Subsection~\ref{ssec:coords}), attach to them automorphic functions on $G(\A_F)$ and conversely (Lemma~\ref{lem:adel}), verify the growth and decomposition properties (Lemma~\ref{lem:growth}), and identify the operators $H_v$ with right translations and treat the case $F=\Q$ (Lemmas~\ref{lem:heckecosets} and~\ref{lem:rational}). The archimedean and finite local factors are computed in Sections~\ref{sec:arch} and~\ref{sec:finite}.}

\subsection{Coordinates and level}\label{ssec:coords}
\sectionopening{In this subsection, we fix coordinates on the symmetric space $X$ of $G(F_\infty)$, the level subgroups $K_1(\nn)$ and the slash operators, and define classical forms and classical eigenforms (Definition~\ref{def:classical}); they are compared with automorphic forms in Subsection~\ref{ssec:construction}.}

Put $G=\GL_2$, $F_\infty=F\otimes_\Q\R$,
$D(t)=\diag(t,1)$ and $n(x)=\matt1x01$. Set
\[
 K_1(\pp_v^m)=
 \{u\in G(\OO_v)\mid (u_{21},u_{22})\equiv(0,1)\pmod{\pp_v^m}\},
 \qquad K_1(\nn)=\prod_v K_1(\pp_v^{m_v}).
\]
At $m=0$ this is $G(\OO_v)$. Write $G_\infty^+$ for matrices with
positive determinant at each real place.

The upper space $X$ has one
factor $(x,y)\in F_w\times\R_{>0}$ at each infinite place. At a real
place write $z=x+iy$, use the usual fractional linear action, and set
\[
 (f|_k g)(z)=
 \left(\frac{cz+d}{|cz+d|}\right)^{-k} f(gz),
 \qquad g=\matt abcd,\quad \det g>0 .
\]
At a complex place use the action on positive definite Hermitian
matrices modulo positive scalars by $M\mapsto gMg^*$, identifying
$(x,y)$ with $n(x)D(y)(n(x)D(y))^*$. There is no weight factor.

Use the product slash operator. Its composition law follows from
$j(gh,z)=j(g,hz)j(h,z)$ for $j(g,z)=cz+d$. Write $o=(0,1)$ in
each factor. Then $n(x)D(y)o=(x,y)$. Right rotation by
$R_\theta=\matt{\cos\theta}{\sin\theta}{-\sin\theta}{\cos\theta}$
acts on a lift by $e^{ik\theta}$.

\begin{definition}\label{def:classical}
Let $\nn$ be a nonzero integral ideal and let $\chi$ be a completely
multiplicative function on nonzero integral ideals with $\chi(1)=1$
and $\chi(\pp)=0$ for $\pp\mid\nn$. A \emph{classical form} of level
$\nn$, character $\chi$ and weight $k=(k_w)$ is a family
$(f_{\aaI})$ of smooth functions on $X$, indexed by nonzero fractional
ideals, such that for every integral $\ccI\ne0$ and
$\gamma=\matt ABCD\in G(F)\cap G_\infty^+$
\begin{equation}\label{eq:link}
 \chi(\ccI)\, f_{\aaI}|_k\gamma=f_{\bbI}
 \quad\text{if}\quad
 \begin{cases}
 A\in\ccI\aaI/\bbI,\ B\in\ccI\aaI,\ C\in\ccI\nn/\bbI,\\
 D\in\ccI,\ D\equiv1\bmod\nn,\quad
 (\det\gamma)=\ccI^2\aaI/\bbI ,
 \end{cases}
\end{equation}
each component $f_{\aaI}$ has polynomial growth in
$1+\|x\|+\|y\|+\|y^{-1}\|$, and each $f_{\aaI}|_k\sigma$,
$\sigma\in\SL_2(F)$, has zero average in $x$ at each fixed $y$.
\end{definition}

The conditions in \eqref{eq:link} force $(\ccI,\nn)=1$. They give periods $\aaI$
and invariance of each component under a principal congruence subgroup
of $\SL_2(\OO_F)$ by clearing denominators.

The average in Definition~\ref{def:classical} is taken modulo any full period
lattice. A lattice $M\OO_F$ with $M$ a sufficiently divisible positive
integer works, since one can clear the denominators of
$\sigma n(Mu)\sigma^{-1}$ in \eqref{eq:link}. Averages over commensurable
period lattices agree by subdivision.

The commuting differential operators we use are
\begin{align}
 \Delta_k&=-y^2(\partial_x^2+\partial_y^2)+iky\partial_x
            &&(w\text{ real}),\label{eq:lap}\\
 \Delta_{\C}&=-y^2(\partial_u^2+\partial_v^2+\partial_y^2)+y\partial_y
            &&(w\text{ complex},\ x=u+iv).\nonumber
\end{align}
We require in addition that the components of a classical form in Definition~\ref{def:classical} have simultaneous eigenvalues $\lambda_w$ for these operators, independent of $\aaI$.
The distinguished value is $\lambda_w=[F_w:\R]^2/4$. For $v<\infty$ set
\begin{equation}\label{eq:T}
 (H_v f)_{\aaI}(x,y)=\frac{1}{\sqrt{q_v}}
 \left(\sum_{\beta\in\aaI/\aaI\pp_v}
 f_{\aaI\pp_v}(x+\beta,y)+
 \chi(\pp_v) f_{\aaI/\pp_v}(x,y)\right).
\end{equation}
A \emph{classical eigenform} is nonzero and satisfies $H_v f=b_v f$ for
$v\nmid\nn$. No eigenvector condition at $v\mid\nn$ is implicit.

\subsection{Construction and inverse}\label{ssec:construction}
\sectionopening{In this subsection, we attach to a classical form of Definition~\ref{def:classical} a function $\Phi$ on $G(\A_F)$ and show in Lemma~\ref{lem:adel} that this gives a bijection with cuspidal automorphic vectors of the same level, weights and eigenvalues, with central character trivial on the connected infinite centre; the growth conditions are compared in Subsection~\ref{ssec:growth}.}

For a finite idele $t$ let $(t)=\prod_v\pp_v^{\ord_v t_v}$ and
$\widehat\OO=\prod_v\OO_v$. Prescribe
\begin{equation}\label{eq:adel}
 \Phi(g,D(t))=(f_{(t)}|_k g)(o),\qquad g\in G_\infty^+,
\end{equation}
extending by left $G(F)$ and right $K_1(\nn)$ invariance.
Here and below the first argument is the infinite component.

\begin{lemma}\label{lem:adel}
This prescription gives a unique function. For a nonzero form it has
a finite order central character $\omega$, with
$\omega_v(\varpi_v)=\chi(\pp_v)$ off $\nn$. Its adelic unipotent
integral vanishes identically. Conversely a cuspidal automorphic
vector at this level, with a fixed central character trivial on the
connected infinite center, of the stated weights and differential
eigenvalues, gives such a family for the associated character $\chi$.
\end{lemma}
\begin{proof}
\proofstep{Density}
We show that $\SL_2(F)$ is dense in $\SL_2(\A_f)$. At a finite set of places
decompose the target matrices into products of upper and lower
unipotent matrices; for example, with $n^-(x)=\matt10x1$,
\[
 n(a)\,n^-(-a^{-1})\,n(a)=\matt0a{-a^{-1}}0,
\]
and products of two such matrices give $\diag(a,a^{-1})$. Concatenate the words, taking zero parameters at the other
specified places, and approximate each parameter by an element of $F$
integral elsewhere. The latter assertion follows by clearing denominators
and applying the Chinese remainder theorem, imposing divisibility also
at any extra primes of the denominator. This proves density.

\proofstep{Well-definedness and uniqueness}
Given $(h,M)$, take $d\in F^\times$ with the real signs of $\det h$
by weak approximation \cite[Theorem 7.20]{ANT}, and put $t=\det M/d$.
Approximate $D(d)^{-1}M D(t)^{-1}$ in $\SL_2(\A_f)$ by $\delta\in\SL_2(F)$
closely enough that $M=D(d)\delta D(t)u$ with $u\in K_1(\nn)$.
Then $(D(d)\delta)^{-1}h\in G_\infty^+$. Two such descriptions differ
by $\gamma\in G(F)\cap G_\infty^+$ with
$D(t_a)^{-1}\gamma D(t_b)\in K_1(\nn)$. Entry by entry these are the
conditions in \eqref{eq:link} for $\ccI=1$, $(t_a)=\aaI$ and
$(t_b)=\bbI$. This proves well-definedness and uniqueness. Replacing
$t$ by a unit multiple is harmless since $D(\widehat\OO^\times)\subset
K_1(\nn)$.

\proofstep{The central character}
Take $z\in\A_f^\times$ integral and congruent to $1$ at $\nn$. Decompose
$z^{-1}D(t_b)$ by the preceding argument, with positive infinite
orientation. Thus for a suitable $\gamma$ we have
$\gamma D(t_b)=zD(t_a)u$. These are exactly the conditions of
\eqref{eq:link} with $\ccI=(z)$. Consequently
\[
 \chi((z))\Phi(g,z^{-1}D(t_b))=\Phi(g,D(t_b)).
\]
It follows that $\chi((z))\ne0$ if $\Phi\ne0$, and that translation
by $z$ is scalar. Quotients cover all finite ideles congruent to $1$
at $\nn$. An arbitrary finite idele can be put in this subgroup by
multiplying by a totally positive field element, again by weak
approximation.

The connected infinite center acts trivially and
the remaining central signs act by $\prod_w\sgn(z_w)^{k_w}$.
This gives a character trivial on $F^\times$. Its kernel contains the
connected infinite center and a compact open subgroup at finite places.
It has finite image since the norm-one idele class group is compact
\cite[Ch.~V, 4.4 and pp.~171--172]{CFT} and the connected center
covers the positive norm quotient. These arguments read backwards
give the transformation law for the inverse construction, with
$\chi$ extended by zero at all bad primes.

\proofstep{Cuspidality}
For the constant term at an arbitrary $(h,M)$ choose $L=M_0\widehat\OO$
with $M_0$ a positive integer so that
$M^{-1}n(L)M\subset K_1(\nn)$. In $F\backslash\A$ one may integrate
over $L$ at finite places and modulo $M_0\OO_F$ at infinity, by the
additive approximation just proved. The finite variable drops out.
Choose $\gamma$ with $\gamma M=D(t)u$ and $\gamma h\in G_\infty^+$.
The remaining integrand is the lift of $f_{(t)}$ at
$\gamma n(x)h$. Write $\gamma=\sigma D(d)$ with $\det\sigma=1$.
It is the lift of $f_{(t)}|_k\sigma$ at $n(dx)D(d)h$, so its mean
is zero. Indeed $D(d)h$ is positive, and in upper triangular
coordinates a left translation by $n(dx)$ just adds $dx$ to the
horizontal coordinate. The period lattice in this variable is
$dM_0\OO_F$.

Conversely evaluate the adelic constant term with
$h=n(x)D(y)$ and $M=\sigma_f^{-1}D(t)$. Left multiplication by
$\sigma$ recovers precisely the required classical average.
The inverse family is obtained by restricting to $g=n(x)D(y)$.
The growth assertions are justified in Lemma~\ref{lem:growth}.
\end{proof}

\subsection{Growth and decomposition}\label{ssec:growth}
\sectionopening{In this subsection, we show in Lemma~\ref{lem:growth} that the growth condition of Definition~\ref{def:classical} matches slow increase in the sense of Jacquet--Langlands, and that the space of forms with fixed data is finite dimensional and decomposes into cuspidal representations with multiplicity one; this is used in Section~\ref{sec:finite}.}

\begin{lemma}\label{lem:growth}
Let $\Phi$ correspond to a classical form as in Lemma~\ref{lem:adel}.
\begin{enumerate}
\item $\Phi$ is slowly increasing in the sense of
\cite[pp.~211--212]{JL}. Conversely, every cuspidal vector with
unitary central character is bounded, so its classical family
satisfies the growth condition of Definition~\ref{def:classical}.
\item For fixed level, weights, eigenvalues $\lambda_w$ and central
character, the space of such $\Phi$ is finite dimensional and is the
direct sum of the $K_1(\nn)$-fixed vectors of the prescribed weights
in finitely many cuspidal representations, each occurring with
multiplicity one, and each a restricted tensor product of infinite
dimensional irreducible admissible local representations. The
character $\chi$ is determined by \eqref{eq:link} for every nonzero
form with these data.
\end{enumerate}
\end{lemma}

\begin{proof}
\proofstep{Slow increase}
In the slow increase condition
of Jacquet--Langlands \cite[pp.~211--212]{JL} it suffices to bound
$\Phi(D(a)g)$ by a power of the idele norm for $|a|\ge c>0$ and
$g$ in a compact set. Modulo $F^\times$, write $a$ as an idele in a
fixed compact set times the scalar $|a|^{1/[F:\Q]}$ at infinity,
using norm-one compactness. Compact subsets lift locally to relatively
compact subsets of the ideles and finitely many such sets suffice.
The finite components then lie in finitely many right level cosets.
For each use the fixed rational change of variables of
Lemma~\ref{lem:adel}, separately for each possible real sign pattern.
Entries of the resulting infinite matrices and of their inverses are
bounded by a power of $1+|a|$. So are the coordinates $x,y,y^{-1}$
of their images of $o$, by the positive definite matrix formula, or
by the real fractional linear formula. All weight factors have modulus
one. This proves slow increase. Conversely cuspidal vectors with unitary
central character are bounded by the rapid decrease assertion in
\cite[proof of Proposition 10.6, p.~217]{JL}, giving the required growth
on every slice.

\proofstep{Finiteness and decomposition}
The differential calculation in the proof of Lemma~\ref{lem:arch} shows that fixing \eqref{eq:lap},
the weights and the connected central action makes the vector finite
under the center of the enveloping algebra. It is compact-finite on
the right, since at a real place reflections can only add the opposite
weight. To apply \cite[Propositions 10.6, 10.8--10.9]{JL}, project
archimedean convolutions onto any finite set of compact types.
The convolutions have the same annihilating central ideal, fixed finite
level, central character, cuspidality and slow increase. The last property
is preserved because the convolution kernels have compact support.

For an independent justification of the finiteness in Proposition
10.8, on each fixed finite slice use the norm given by the direct
sum of the standard and contragredient representations at infinity.
The same coordinate bounds give polynomial growth in that norm,
also after translations in a compact set. Thus
\cite[Definitions 6.7--6.9, Theorem 6.10 and (6.3.1), pp.~30--31]{Getz}
applies on the finitely many arithmetic quotients at this level.
It gives precisely the finite-dimensionality required in
Proposition 10.6(iv).

Proposition 10.9 of \cite{JL} decomposes the cusp space
algebraically, with the central transformation law of Proposition
10.8(iii) as in the proof of 10.9. Each irreducible occurs once and
its local factors are
infinite dimensional \cite[Proposition 11.1.1 and the preceding paragraph]{JL}.
Each irreducible admissible representation of the global Hecke algebra,
archimedean places included, factors as a restricted tensor product of
local irreducible admissible representations
\cite[Proposition 9.1, p.~199]{JL}; for the finite part see also
\cite[Theorem 7.5]{Getz}. These facts also show that the space of
forms with the fixed data is finite dimensional. The character is
determined by \eqref{eq:link} for all nonzero forms with those data.
\end{proof}

\subsection{Hecke operators and the rational case}\label{ssec:heckerational}
\sectionopening{In this subsection, we express the operators $H_v$ of \eqref{eq:T} as right translations (Lemma~\ref{lem:heckecosets}) and, for $F=\Q$, identify classical forms with functions on the upper half-plane for $\Gamma_0(N)$ (Lemma~\ref{lem:rational}); the latter is used in Subsection~\ref{ssec:fricke}.}

\begin{lemma}\label{lem:heckecosets}
Let $v\nmid\infty$ and let $\varpi$ be a uniformizer supported at $v$.
Under \eqref{eq:adel}, the operator $H_v$ of \eqref{eq:T} corresponds to
\begin{equation}\label{eq:cosets}
 q_v^{-1/2}\left(\sum_{u\in\OO_v/\pp_v}
 R\big(n(u)D(\varpi)\big)
 +{\bf1}_{m_v=0} R\big(\diag(1,\varpi)\big)\right),
\end{equation}
where $R(h)\Phi(g)=\Phi(gh)$.
\end{lemma}

\begin{proof}
The cosets of
$K=K_1(\pp_v^{m_v})$ in $K D(\varpi) K$ are parametrized by
$K/(K\cap D(\varpi)K D(\varpi)^{-1})$. The intersection adds the
condition that the upper right entry vanish modulo $\pp_v$.
The orbit of the second coordinate line modulo $\pp_v$ gives the
$q_v$ finite points and also the missing line when $m_v=0$.
At $D(t)$ the $u$-term has finite part $n(tu)D(t\varpi)$.
Choose $\beta\in\aaI$ congruent to $-tu$ modulo
$\aaI\pp_v\widehat\OO$ with $u$ supported at $v$. Left translation
by $n(\beta)$ removes the unipotent modulo the level and translates
the horizontal variable by $\beta$. These classes run once through
$\aaI/\aaI\pp_v$. The last term is the central $\varpi$ times
$D(t/\varpi)$, giving exactly \eqref{eq:T}.
\end{proof}

\begin{lemma}\label{lem:rational}
Let $F=\Q$, $\nn=(N)$, and let $(f_{\aaI})$ be a classical form of
weight $k$ and character $\chi$. Then $f_{(a)}(z)=f_{(1)}(z/a)$ for
$a>0$, $\chi$ is a Dirichlet character modulo $N$, and
$f=f_{(1)}$ satisfies $f|_k\gamma=\chi(d)f$ for
$\gamma=\matt abcd\in\Gamma_0(N)$, has zero constant term and
polynomial growth at every cusp. Conversely every such $f$ arises
from a unique classical form. In these coordinates
\begin{equation}\label{eq:Hpclassical}
 H_p f(z)=p^{-1/2}\left(\sum_{j\bmod p} f((z+j)/p)+\chi(p) f(pz)\right).
\end{equation}
\end{lemma}

\begin{proof}
\proofstep{The transformation law}
Write $\nn=(N)$ and $\aaI=(a)$ with $a>0$. Taking
$\gamma=D(1/a)$ in \eqref{eq:link} gives $f_{(a)}(z)=f_{(1)}(z/a)$.
For a matrix $\gamma\in\Gamma_0(N)$ with lower right entry $d$,
choose $c>0$ with $cd\equiv1\bmod N$. The link for $c\gamma$ gives
$f_{(1)}|_k\gamma=\chi((c))^{-1} f_{(1)}$.
The link for a positive scalar congruent to $1$ shows that $\chi$
factors through a Dirichlet character modulo $N$ on good integers
(use a common multiplicative inverse modulo $N$). Thus this is
$\chi(d) f_{(1)}$. Conversely a link becomes a matrix of
$\Gamma_0(N)$ upon replacing $\gamma$ by
$c^{-1}D(a)^{-1}\gamma D(b)$ for $\bbI=(b),\ccI=(c)$, since its
entries are integral, the determinant is one, and its bottom right
entry is congruent to $c^{-1}$. This recovers \eqref{eq:link}.

\proofstep{Cusps and growth}
Every $\sigma\in\SL_2(\Q)$ is an integral unimodular matrix times
an upper triangular rational matrix, by clearing its first column
and completing the resulting primitive vector. The latter factor
only rescales and translates the horizontal variable and rescales
height, with a constant phase. Cusp widths can be replaced by
multiples, so the two cusp conditions agree.

Polynomial growth
on our slices implies polynomial growth in every cusp strip by
the fractional linear formula. Conversely choose
$\gamma\in\SL_2(\Z)$ maximizing $Y=\Im(\gamma z)=y/|cz+d|^2$,
possible by discreteness of the lattice generated by $1,z$.
Translate to $|\Re(\gamma z)|\le1/2$. Inversion cannot increase
height, so $Y\ge\sqrt3/2$, and $Y\le\max(y,1/y)$ according as
$c=0$ or $c\ne0$. The finitely many left cosets of $\Gamma_0(N)$
in $\SL_2(\Z)$ now reduce the global growth bound to the cusp
strips and compact sets, since $\chi$ has modulus one there.

\proofstep{The operator $H_p$}
Substituting $f_{(a)}(z)=f_{(1)}(z/a)$ into \eqref{eq:T} gives
\eqref{eq:Hpclassical}.
\end{proof}

\section{The archimedean calculation}\label{sec:arch}
\sectionopening{In this section, we show in Lemma~\ref{lem:arch} that the distinguished Laplace eigenvalues $\lambda_w=[F_w:\R]^2/4$ of Subsection~\ref{ssec:coords} characterize the archimedean components \eqref{eq:infty}, and we compute in Subsection~\ref{ssec:twosigns} the reflection sign at a real place of weight zero (Lemma~\ref{lem:twosigns}).}

\begin{lemma}\label{lem:arch}
For a cuspidal constituent with the prescribed weights and trivial
connected infinite central action, the distinguished Laplace values
are equivalent to \eqref{eq:infty}. In the real factor of
\eqref{eq:infty} a weight $k$ occurs once for $k\equiv e_1+e_2\bmod 2$
and is absent otherwise. The complex spherical line has dimension one.
\end{lemma}
\begin{proof}
\proofstep{Ladder operators at a real place}
Use the derived right action. Put $H=\diag(1,-1)$,
$E=E_{12}$, $F_-=E_{21}$, $J=E-F_-$ and $P=E+F_-$.
At a real place, the generators $X_\pm=(H\pm iP)/2$ change the
weight by $\pm2$, since $[J,H]=-2P$ and $[J,P]=2H$.
On the section $n(x)D(y)$ the operators are
\[
 X_\pm^{(k)}=y\partial_y\pm iy\partial_x\pm k/2 .
\]
Indeed $H/2$ generates $y\partial_y$ modulo the center, $E$ generates
$y\partial_x$ and $P/2=E-J/2$. Multiplication, including the derivative
of $y$ in the inner operator, gives
\begin{equation}\label{eq:ladder}
 X_\mp^{(k\pm2)}X_\pm^{(k)}=-\Delta_k-k(k\pm2)/4.
\end{equation}
Since $[H,P]=2J$, the central Casimir element
\[
C=H^2+2(EF_-+F_-E)=H^2+P^2-J^2
\]
acts as $-4\Delta_k$.
These identities hold on an arbitrary positive component with left
variables fixed. The Casimir element is invariant under the adjoint
action, so it commutes with right translation by reflections, which
extends the eigenvalue across them.

\proofstep{The Casimir elements at a complex place}
At a complex place let $T^\pm=(T\mp i\,T')/2$, where $T'$ denotes
the real Lie algebra element obtained by multiplying the matrix by $i$.
These are two commuting copies of $\mathfrak{sl}_2(\C)$.
On a spherical vector $u_0$, $H',J,P'$ kill $u_0$, whence
$F_-^\pm u_0=E^\mp u_0$. Therefore
\[
 C^\pm u_0=\big((H^\pm)^2+4E^\pm F_-^\pm-2H^\pm\big)u_0
    =\big(H^2/4+E^2+(E')^2-H\big)u_0=-\Delta_\C u_0 .
\]
In the last step $E,E'$ give $y\partial_u,y\partial_v$ and
$H=2y\partial_y$ modulo the center. The central Lie directions
annihilate our functions.

These computations suffice for finiteness
under the full center used in Lemma~\ref{lem:growth}. Indeed, on each trace-zero copy
the highest symbol of a central invariant differential operator,
identified via the trace pairing, is invariant under conjugation.
Diagonalizable matrices with distinct eigenvalues are dense, and on
$\diag(t,-t)$ the invariant is even in $t$. It is therefore a polynomial
in the quadratic symbol of $C$. For two copies the same argument applies
in each variable separately. Subtracting the corresponding polynomial
in the Casimirs and the scalar Lie directions lowers the order and
proves the assertion by induction.

\proofstep{The real classification}
We use \cite[Theorem 5.11]{JL}. With connected
central action trivial the inducing characters have the form
$\sgn^{e_1}|\cdot|^s,\sgn^{e_2}|\cdot|^{-s}$, allowing a subquotient
at reducibility. On positive upper triangular sections the compact
weight vectors of the induced model are constant multiples of
$y^{1/2+s}$. Thus $\Delta_k$ has value $1/4-s^2$, also on any
subquotient by the Casimir identity. At $1/4$ we get $s=0$.
The real reducibility condition in that theorem requires a \emph{nonzero}
integer power, so even the mixed-sign induction here is irreducible
on the full real group. Restriction of its compact model to rotations
determines a section, since the diagonal sign matrices contain a
reflection. The only consistency condition on $e^{ik\theta}$ is its
value at $R_\pi=-1_2$. This proves the real multiplicity assertion.

\proofstep{The complex classification}
By \cite[Theorem 6.2]{JL}, a spherical
subquotient requires a spherical vector in the inducing module, since
averaging over the compact group lifts invariant vectors. In the compact
model this requires both characters trivial on the two unit circles.
They are thus $|\cdot|_\C^s,|\cdot|_\C^{-s}$. The spherical vector is
unique and is $y^{1+2s}$ on our section. Its eigenvalue is $1-4s^2$.
The value $1$ forces $s=0$, at which the induction is irreducible.
This proves both implications.
\end{proof}

\subsection{The two signs at an even place}\label{ssec:twosigns}
\sectionopening{In this subsection, we relate the image of complex conjugation under an Artin parameter at a real place to the real factor in \eqref{eq:infty}, and show in Lemma~\ref{lem:twosigns} that at weight zero the reflection at $w$ acts by the sign $(-1)^e$ of a real factor $I(\sgn^e,\sgn^e)$; this sign is used in Theorem~\ref{thm:level} and Theorem~\ref{thm:fricke}.}

At a real place a continuous Artin parameter factors through
$\Gal(\C/\R)$. Its nonidentity element is an involution, hence
diagonalizable with eigenvalues $(-1)^{e_1},(-1)^{e_2}$. In the local
Langlands correspondence over $\R$ these give exactly the inducing
signs in \eqref{eq:infty}, since the correspondence over $\R$ sends the
principal series induced from $\sgn^{e_1},\sgn^{e_2}$ to the parameter
$\sgn^{e_1}\oplus\sgn^{e_2}$. The global comparison of
\cite[Proposition 1.5, pp.~4--5]{MR} is stated in Section~\ref{sec:finite}.

\begin{lemma}\label{lem:twosigns}
Let $w$ be a real place, $S=\diag(-1,1)$, and let the real factor
correspond to $r(c_w)$ as above. Then its weights and the action of
right translation by $S$ on its weight-zero line are as follows.
\begin{center}
\begin{tabular}{@{}llll@{}}
\toprule
$r(c_w)$ up to conjugacy & real factor & weights & $S$ at weight $0$\\
\midrule
$1_2$ & $I(1,1)$ & even & $+1$\\
$-1_2$ & $I(\sgn,\sgn)$ & even & $-1$\\
$\diag(1,-1)$ & $I(1,\sgn)$ & odd & absent\\
\bottomrule
\end{tabular}
\end{center}
If $k_w=0$, the real factor at $w$ is $I(\sgn^e,\sgn^e)$ with $e\in\{0,1\}$ (for a match, $r(c_w)=(-1)^e1_2$), and $t\in F^\times$
is negative precisely at $w$, then
\begin{equation}\label{eq:reflsign}
 f_{(t)\aaI}\big((t_u x_u, |t_u|_{\rm eucl} y_u)_{u\mid\infty}\big)
       =(-1)^e f_{\aaI}(x,y),
\end{equation}
with the ordinary Euclidean modulus in these coordinates. In
particular, for $F=\Q$, $f(-\overline z)=(-1)^e f(z)$.
\end{lemma}

\begin{proof}
On a constant rotation section, right translation by $S$
acts at the identity by the first inducing character at $-1$.
It preserves the zero-weight space since it reverses rotations.
For $k_w=0$ and $t\in F^\times$ negative precisely at $w$, let
$S_w$ equal $S$ there and the identity elsewhere. Then
$D(t)_\infty S_w$ is positive. Left rational invariance gives
\[
 \Phi(D(t)_\infty g S_w,D(t_f)D(t_{\aaI}))
     =\Phi(g S_w,D(t_{\aaI})),\qquad (t_{\aaI})=\aaI .
\]
At $g=n(x)D(y)$ all the remaining positive real diagonal factors
have trivial phase. For $I(\sgn^e,\sgn^e)$ the first inducing character at $-1$ is $(-1)^e$, which gives \eqref{eq:reflsign}.
For $F=\Q$ take $t=-1$.
\end{proof}

The parity of $\det r(c_w)$ alone does not determine this sign.

\section{Local factors and the minimal line}\label{sec:finite}
\sectionopening{In this section, we compute the operators \eqref{eq:cosets} on the fixed vectors of a local representation (Subsection~\ref{ssec:finitelocal}), record the passage from a match at almost all places to all places (Subsection~\ref{ssec:weakmatch}), identify the archimedean factors (Subsection~\ref{ssec:infinite}) and prove Theorem~\ref{thm:level}. Over $\Q$ we then prove Theorem~\ref{thm:fricke} on newforms and the Fricke involution (Subsection~\ref{ssec:fricke}) and analyse the Riemann hypothesis part of (C3) (Subsection~\ref{ssec:rhclause}).}

\subsection{Finite Hecke operators}\label{ssec:finitelocal}
\sectionopening{In this subsection, we compute in Lemma~\ref{lem:old} the characteristic polynomial of \eqref{eq:cosets} on the $K_1(\pp_v^m)$-fixed vectors, and deduce in Corollary~\ref{cor:onerep} that classical eigenforms lie in a single cuspidal representation.}

At a finite place put $q=q_v$ and $c=c(\pi_v)$, the smallest $m$
with a nonzero $K_1(\pp_v^m)$-fixed vector. By the local newform
theorem \cite[Theorem 1.2.1, pp.~7--8]{Schmidt}, for the infinite
dimensional irreducible admissible factor $\pi_v$,
$\dim\pi_v^{K_1(\pp_v^m)}=m-c+1$ for $m\ge c$, and
$\varepsilon(s,\pi_v,\psi_v)\in\C^\times q^{-cs}$ for an additive
character $\psi_v$ of conductor $\OO_v$.
Write $L_v(s,\pi)^{-1}=\prod_{i=1}^2(1-\alpha_i q^{-s})$, padding
with zeros. Put $b=\alpha_1+\alpha_2$.

\begin{lemma}\label{lem:old}
At $m=c$ the operator \eqref{eq:cosets} acts by $b$.
For $m>c$, write $l=m-c$. Its characteristic polynomial on the
local space is
\[
 \begin{cases}
 X^{l-1}(X^2-bX+\omega_v(\varpi_v)),&c=0,\\
 X^l(X-b),&c>0 .
 \end{cases}
\]
\end{lemma}
\begin{proof}
\proofstep{The minimal level}
Use a nontrivial additive character of conductor $\OO_v$ in the
Whittaker model. Let $W$ be the Whittaker function of the minimal
vector $u_0$, normalized to $W(1)=1$. This exists by
\cite[Theorem 4.1 and Corollary 4.4]{Miy}. The congruence subgroup
there is exactly $K_1(\pp_v^m)$ and infinite dimensional irreducible local
$\GL_2$ representations are generic \cite[p.~7]{Schmidt}. The same
formula gives
\[
 W(D(\varpi_v^{-1}))=0,\qquad W(D(\varpi_v))=q^{-1/2} b .
\]
The sum of the $q$ upper terms at the identity is $qW(D(\varpi_v))$
because the additive character is trivial on $\OO_v$. The extra term
when $c=0$ evaluates to $\omega_v(\varpi_v)W(D(\varpi_v^{-1}))=0$.
Since the sum preserves the minimal line, division by $\sqrt q$ proves
the first assertion.

\proofstep{Higher levels}
For $0\le j\le l$ put $u_j=\pi_v(D(\varpi_v^{-j}))u_0$.
Conjugation of $K_1(\pp_v^m)$ by $D(\varpi_v^j)$ multiplies the
upper right entry by $\varpi_v^j$ and divides the lower left by the
same element, proving invariance. Evaluation at $D(\varpi_v^i)$ for
$0\le i\le l$ gives a lower triangular matrix with diagonal one, since
$W(D(\varpi_v^a))=0$ for $a<0$ by the same theorem. Hence this is a
basis. Write $U$ for the normalized sum of upper terms. For $j\ge1$,
$n(u)D(\varpi_v^{1-j})=D(\varpi_v^{1-j})n(\varpi_v^{j-1}u)$ gives
$Uu_j=\sqrt q\,u_{j-1}$. At $j=0$ we have
\[
 Uu_0=b u_0-{\bf1}_{c=0}q^{-1/2}\omega_v(\varpi_v)u_1 .
\]
This follows by removing the last term of \eqref{eq:cosets} if it was
present at the minimal level. Taking the determinant on the first one
or two basis vectors and then on the successive quotients proves the
formula.
\end{proof}

\begin{corollary}\label{cor:onerep}
Every classical eigenform lies in exactly one cuspidal representation,
which occurs with multiplicity one. The space of classical forms with
fixed level, weights, eigenvalues and central character is spanned by
simultaneous eigenforms of the $H_v$, $v\nmid\nn$.
\end{corollary}

\begin{proof}
By Lemma~\ref{lem:growth}, a classical eigenform is a sum of vectors in finitely many cuspidal representations. Its nonzero constituents have the same good traces by Lemma~\ref{lem:old} and the same central character by
Lemma~\ref{lem:adel}. For an unramified principal series the two
roots are the inducing characters evaluated at $\varpi_v$ and their
product is the central character there
\cite[Proposition 3.5, pp.~67--68]{JL}.
Thus the full polynomials agree.
Strong multiplicity one \cite[Theorem 10.26]{Getz} identifies the
representations and multiplicity one identifies the copy. Conversely,
any vector of the prescribed weight and level in this copy has the
same good eigenvalues. Since every constituent carries scalar good
operators, choosing bases in the constituent spaces proves that
the fixed space of classical forms is spanned by simultaneous
good-prime eigenforms.
\end{proof}

No bound of modulus one at good primes for
arbitrary Laplace eigenvalues is assumed or proved by Corollary~\ref{cor:onerep}.

\subsection{From a weak match to all places}\label{ssec:weakmatch}
\sectionopening{In this subsection, we record in Theorem~\ref{thm:MRcited} the result of Martin and Ramakrishnan that passes from a match at almost all places to local correspondence at every place, together with the conventions needed to apply it; we give a finite-place proof using \eqref{eq:lfnstar}, and Subsection~\ref{ssec:infinite} supplies the archimedean ingredient.}

Suppose \eqref{eq:match} holds with $r$ irreducible.

\begin{theorem}[{\cite[Proposition 1.5, pp.~4--5]{MR}}]\label{thm:MRcited}
Let $\rho$ be an irreducible two-dimensional Artin representation and $\pi$ a
cuspidal representation of $\GL_2(\A_F)$. If
$L(s,\rho_v)=L(s,\pi_v)$ for almost all $v$, then $\rho_v$ and $\pi_v$
correspond under the local Langlands correspondence at all $v$, finite
and infinite.
\end{theorem}

In particular $\pi_v$ is the local Langlands correspondent of $r_v$
at \emph{every} place, including the monodromy operator $N=0$ at
finite places. At the infinite places the argument of \cite{MR} needs the archimedean factors to
be products of $\Gamma_\R(s)$ and $\Gamma_\R(s+1)$.
Lemma~\ref{lem:infshape} derives this from the total
archimedean identity, which does not presuppose it.

Although the setup of \cite{MR} includes a cyclic subfield, its
comparison in \cite[Proposition 1.5, pp.~4--5]{MR} takes place over $F$.
We give the argument for arbitrary $F$. At the finite places we vary
the character at just one place and use the relations of $\GL_2$ to
remove a possible scalar in the local functional equation.
Proposition~\ref{prop:lfn} gives the equality of the local $L$-factors
and the total archimedean identity in every degree.

If reciprocity is written with
geometric Frobenius, use $r^\vee$ in that convention since
$(r^\vee)(\Frob_v^{-1})=r(\Frob_v)^{\mathsf T}$. This preserves the
characteristic polynomial. The same calculation works on inertia
invariants since averaging over inertia identifies invariants of the
dual with the dual invariant space.

\paragraph{The finite places in Theorem~\ref{thm:MRcited}.}
Use geometric reciprocity and put $\rho=r^\vee$. The central
character of $\pi$ agrees with the Hecke character attached to
$\det\rho$ in this convention. Indeed they agree at almost all
places by \eqref{eq:match}, so their quotient is trivial by strong
multiplicity one for characters \cite[Theorem 10.26]{Getz}.
Fix a finite place $v$ and let $\tau$ correspond to $(\rho_v,0)$.
The representations $\tau$ and $\pi_v$ have the same central
character $\omega_v$ by \cite[Theorem 1.2.2(4), p.~13]{Wed}.
Both are generic, by cuspidality for $\pi_v$ and by
\cite[Theorem 1.2.3(3), p.~14]{Wed} for $\tau$, since the adjoint
parameter has finite image and its local factor has no pole at $1$.

Enlarge the set $S$ of \eqref{eq:lfnstar} to include $v$.
For any finite-order character $\mu$ of $F_v^\times$, take a
finite-order global character whose component at $v$ is $\mu$
and whose components at all other places in $S$ are trivial.
This is \cite[Theorem 2.2, p.~7]{WangGW}, allowing the global
exponent to double. Divide \eqref{eq:lfnstar} for that character
by the same identity for the trivial character. By compatibility
with character twists and their local factors
\cite[Theorem 1.2.2(2)--(3), p.~13]{Wed}, we obtain
\[
 \frac{\gamma(s,\pi_v\otimes\mu,\psi_v)}
      {\gamma(s,\tau\otimes\mu,\psi_v)}
 =\frac{\gamma(s,\pi_v,\psi_v)}{\gamma(s,\tau,\psi_v)}=:B(s).
\]
For unramified $\mu$ of finite order the left side is $B(s+it)$
with $t$ ranging over $(2\pi/\log q_v)\Q$. These periods are dense
on the imaginary axis. A meromorphic function with such periods has
no poles, and its derivative vanishes by taking periods tending to
zero. Thus $B(s)=b$ for some nonzero constant $b$.

Realize the two representations in their Kirillov models for
$\psi_v$, with spaces $V_1,V_2$ of functions on $F_v^\times$ and
actions $\sigma_1,\sigma_2$ respectively. The intersection contains
the compactly supported locally constant functions and the actions
of the upper triangular subgroup agree there and on the whole
intersection, by the common central character
\cite[Theorem 2.13, p.~36 and proof of Proposition 2.15, p.~40]{JL}.
Write
\[
 w=\begin{pmatrix}0&1\\-1&0\end{pmatrix},\qquad
 n=\begin{pmatrix}1&1\\0&1\end{pmatrix}.
\]
For $f\in V_1\cap V_2$ and either $i$, the local functional
equation \cite[Theorem 2.18(ii)--(iv), pp.~48--49]{JL} is
\begin{align*}
 &\int_{F_v^\times}(\sigma_i(w)f)(a)
   \omega_v^{-1}(a)\mu^{-1}(a)|a|_v^{1/2-s}\,d^\times a\\
 &\qquad=\gamma(s,\sigma_i\otimes\mu,\psi_v)
       \int_{F_v^\times} f(a)\mu(a)|a|_v^{s-1/2}\,d^\times a
\end{align*}
by meromorphic continuation. Indeed twisting multiplies the
Whittaker function by $\mu\circ\det$ and the central character
by $\mu^2$, and $\det w=1$. The right sides are in ratio $b$,
meaning that the first equals $b$ times the second even at zeros.
Consequently $\sigma_1(w)f=b\,\sigma_2(w)f$. To see uniqueness,
take $\mu$ trivial on a uniformizer and arbitrary of finite order
on the units. In a left half-plane the integrals on the left
converge absolutely. Uniqueness of Laurent coefficients in $q_v^s$
separates the valuation shells. On each shell finite Fourier
inversion on the units modulo a sufficiently deep principal unit
subgroup recovers the locally constant function.

Thus $V_1\cap V_2$ is stable under $w$ and the upper triangular
subgroup, hence under $\GL_2(F_v)$ by Bruhat decomposition.
Irreducibility gives $V_1=V_2$. On this space $w^2=-1_2$
implies $b^2=1$ by equality of central characters, while
$(wn)^3=1_2$ gives $b^3=1$. Hence $b=1$ and the two actions agree.
This proves the finite-place assertion, including vanishing of
monodromy, without assuming that equality of untwisted local
$L$-factors determines the representation.

\subsection{Identifying the infinite factors}\label{ssec:infinite}
\sectionopening{In this subsection, we show in Lemma~\ref{lem:infshape} that a match forces the archimedean components \eqref{eq:infty}, using only the total archimedean identity of Proposition~\ref{prop:lfn} for all finite-order twists; this completes the application of Theorem~\ref{thm:MRcited} in the proof of Theorem~\ref{thm:level}.}

\begin{lemma}\label{lem:infshape}
Let $\pi$ be a unitary cuspidal representation of $\GL_2(\A_F)$ with a
match $r$. Then $\pi_\infty$ is of type \eqref{eq:infty}, and at each
real place $w$ the unordered pair $\{e_1,e_2\}$ of $\pi_w$ is given by
the eigenvalues $(-1)^{e_1},(-1)^{e_2}$ of $r(c_w)$.
\end{lemma}

\begin{proof}
\proofstep{Twists}
Start with the total
archimedean factor equality of Proposition~\ref{prop:lfn}, both for
the partners and for their simultaneous twists by finite order
characters. Such twists preserve almost-everywhere equality and
irreducibility. In particular the sign can be changed at any one
real place by the character of $F(\sqrt a)/F$, choosing $a$ negative
exactly there by weak approximation and using reciprocity.
The determinant agrees with $\omega$ by the character comparison above,
so each infinite central character is trivial on the connected
component.

\proofstep{Gamma shifts}
Write every gamma product with
$\Gamma_\R(s)=\pi^{-s/2}\Gamma(s/2)$ and
$\Gamma_\C(s)=2(2\pi)^{-s}\Gamma(s)=
\Gamma_\R(s)\Gamma_\R(s+1)$, using the circle constant here.
In a product of $\Gamma_\R(s+\mu)$ the multiplicity of a shift
$\mu$ is the pole order at $-\mu$ minus that at $-\mu+2$, taking
order zero at a regular point. Hence the shifts agree as multisets.
The Artin shifts all lie in $\{0,1\}$, with a complex place
contributing \emph{two} copies of $\Gamma_\C(s)$
\cite[\S3.3]{Prasad}.

\proofstep{Complex places}
Use the archimedean formulas of
\cite[(2.5), (2.7), (2.10), (2.13), pp.~6--7]{Humphries}.
A complex inducing character with argument exponent $m$ and norm
exponent $u$ contributes the pair of real gamma shifts
$u+|m|/2,u+|m|/2+1$. Thus $u+|m|/2=0$ for both characters.
Since the two norm exponents sum to zero, both argument exponents
and both norm exponents vanish. Here every infinite-dimensional irreducible representation of
$\GL_2(\C)$ is an irreducible principal series \cite[Theorem 6.2]{JL}.

\proofstep{Real places}
At a real place the alternative to an irreducible principal series
is a discrete series \cite[Theorem 5.11]{JL}. At a real place a discrete series
of lowest absolute weight $l\ge2$ would contribute a pair starting
at $(l-1)/2$ since its norm twist is trivial. This is impossible.
For a real inducing character $\sgn^e|\cdot|^u$ the two comparisons
before and after the sign twist force $u+e,u+1-e\in\{0,1\}$, so
$u=0$. The change in the total multiplicity of shift zero under
this twist is $2-2j$ if that place originally had $j$ zero shifts.
It therefore recovers the two signs as an unordered pair at that
place alone. This verifies the real and complex identifications in
\eqref{eq:infty}, including their multiplicities.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:level}]
\proofstep{Finiteness of the image}
For completeness, continuity of any complex representation of $G_F$
already implies finiteness. In an operator norm the ball $\|A-1\|<1/2$
contains no nontrivial subgroup. Otherwise all powers, including negative
ones, of each element of the subgroup are bounded, forcing diagonalizability
and eigenvalues on the unit circle by Jordan form. For an eigenvalue
$z\ne1$ the averages of $z^j$ tend to zero, whereas all those powers
would have real part $>1/2$. The preimage of the ball contains an open
subgroup by the profinite topology, and this subgroup has finite index.

\proofstep{Uniqueness and the archimedean factors}
For two candidate Galois representations pass to a common finite
Galois quotient. Every class occurs away from the exceptional set by
Chebotarev \cite[Theorem 8.31]{ANT}, so the two characters agree
and the representations are isomorphic. We recall the elementary
character argument in Section~\ref{sec:rank}. On the automorphic side
strong multiplicity one \cite[Theorem 10.26]{Getz} gives uniqueness.

Theorem~\ref{thm:MRcited}, completed at the infinite places by
Lemma~\ref{lem:infshape} (which excludes
real discrete series and nonspherical complex principal series), and
Lemma~\ref{lem:arch} give \eqref{eq:infty}, \eqref{eq:parity} and the
Laplace values, even if no archimedean hypothesis was imposed in
\eqref{eq:match}. Lemma~\ref{lem:twosigns} supplies the sign.

\proofstep{Conductors and local factors}
Choose a finite Galois extension realizing $r$ on $V=\C^2$. For a
prime over $v$ write $G_i$ for the lower ramification groups, so $G_i$
acts trivially modulo the $(i+1)$st power of that prime and $G_0$ is
inertia. The conductor and inverse local factor in these conventions are
\begin{equation}\label{eq:art}
 a_v=\sum_{i\ge0}\frac{|G_i|}{|G_0|}
              \big(2-\dim V^{G_i}\big),\qquad
 P_v(T)=\det(1-T r(\Frob_v)\mid V^{G_0}).
\end{equation}
See \cite[\S\S3--4, pp.~2--3, (4.1)]{Ulmer} and
\cite[\S\S2.2--2.3]{Cogdell}. Conjugate primes give the same data
and inertia fixes the space in the determinant, so every lift of
Frobenius works. In particular $a_v=0$ exactly when $r$ is unramified.

For $\GL_2(F_v)$ the local Langlands correspondence preserves standard
$L$- and epsilon factors \cite[Theorem 2.9 and proof, pp.~13--14]{ABPS}.
With the additive character of conductor $\OO_v$ the epsilon factor
on the Galois side has $s$-dependence $q_v^{-a_vs}$ by
\cite[(11), (34)]{ABPS}. Here the character exponent is zero in
both conventions and no monodromy correction occurs. Comparison with
the newform theorem gives $c(\pi_v)=a_v$. Equality of $L$-factors
identifies the nonzero $\alpha_i$ with the Frobenius roots on
$V^{G_0}$. Lemma~\ref{lem:old} proves the assertion at $m_v=a_v$.

\proofstep{All vectors}
Finally take the tensor product of the one-dimensional archimedean
weight lines with the finite fixed spaces. To see that these give
all the vectors, recall that in a restricted tensor product,
averaging at each of the finitely
many places of a nonstandard tensor factor projects onto exactly
that local fixed space, and averaging over the indicated compact
groups at infinity projects onto the stated types. Almost all factors are
the spherical line. The product of dimensions is \eqref{eq:dimension},
and all vectors occur classically by Lemma~\ref{lem:adel}.
\end{proof}

In particular the least level is the ideal $\prod_v\pp_v^{a_v}$
and its space for fixed $k$ is one line. At any multiple the good
polynomials persist. If $r$ is ramified at $v_0$, the level
$\pp_{v_0}\prod_v\pp_v^{a_v}$ has the same prime divisors as the
conductor and, by \eqref{eq:dimension}, a two-dimensional eigenspace.

Suppose wild inertia
acts trivially. If a generator of the tame image has eigenvalues
$1,\xi$ with $\xi\ne1$, then $a_v=1$ and there is a single Frobenius
root on the fixed line. With neither eigenvalue $1$ the exponent
is $2$ and the minimal $U$-eigenvalue is zero.

\begin{corollary}\label{cor:cycl}
If the matched finite group has exponent $M$, every good root and
every root of $P_v$ in the reciprocal-root convention belongs to
$\mu_M$. The eigenvalues of \eqref{eq:cosets}, at every level where
they occur, belong to $\Z[\zeta_M]$.
\end{corollary}
\begin{proof}
Each element has $M$th power one. Its eigenvalues on a stable
subspace have the same property. The assertion follows from
Lemma~\ref{lem:old}, whose enlarged-level roots are zero, individual
good roots, or the sum of the roots on inertia invariants. For a
fixed finite-dimensional space whose cuspidal constituents have
matches of group exponents $M_1,\dots,M_s$, the exponent
$\operatorname{lcm}(M_1,\dots,M_s)$ works at once. This applies also to an eigenvalue of a single
operator on a sum, by projecting to any nonzero component.
\end{proof}

Over $\Q$ put
\begin{equation}\label{eq:Hn}
 H_n f(z)=n^{-1/2}\sum_{ad=n,\ a,d>0}\chi(a)
                   \sum_{j\bmod d}f((az+j)/d)\qquad(n\ge1).
\end{equation}

\begin{lemma}\label{lem:Hn}
For $(m,n)=1$, $H_mH_n=H_{mn}$, and for every prime $p$ and $j\ge1$,
\[
 H_pH_{p^j}=H_{p^{j+1}}+\chi(p)H_{p^{j-1}} .
\]
Consequently, if the fixed space has a match of exponent $M$ as in
Corollary~\ref{cor:cycl}, the eigenvalue of every $H_n$ on a
simultaneous eigenvector lies in $\Z[\zeta_M]$.
\end{lemma}

\begin{proof}
For coprime indices composing the two sums gives $H_mH_n=H_{mn}$ since
for fixed divisors, the composed translations $a'j+dj'$ run exactly
once modulo $dd'$ since $(a',d)=1$. In $H_p H_{p^j}$, $j\ge1$,
the substitution $z\mapsto (z+u)/p$ into the terms with $a'=1$
gives the $a=1$ term of $H_{p^{j+1}}$, and $z\mapsto pz$ gives
all its terms with $p\mid a$. For $a'=pa''$ the first substitution
gives $a''z+a''u+j'$ in the numerator, with each residue repeated
$p$ times. These terms give $\chi(p)H_{p^{j-1}}$. The recursion,
including $\chi(p)=0$ at bad primes, and Corollary~\ref{cor:cycl} prove
the last assertion.
\end{proof}

\subsection{The Fricke involution and the functional equation over \texorpdfstring{$\Q$}{Q}}\label{ssec:fricke}
\sectionopening{In this subsection, we prove Theorem~\ref{thm:fricke}, which gives part (C3) of Conjecture~\ref{conj:target}
together with Theorem~\ref{hyp:Ram} for finite temperedness,
except for the Riemann hypothesis and, for Maass forms with $t=0$,
Artin attachment and the resulting algebraicity (Theorem~\ref{thm:level}).
For weight one, Theorem~\ref{thm:odd} supplies the attachment. The proof uses Lemmas~\ref{lem:frexp}--\ref{lem:frnew}; the Riemann hypothesis part is analysed in Subsection~\ref{ssec:rhclause}.}

Temperedness at the infinite place follows from
Theorem~\ref{thm:fricke}(5) below; it is also
Theorem~\ref{thm:ramsel}(b), which gives temperedness at the finite
places by Theorem~\ref{hyp:Ram}. The Fricke identities are classical. We give complete proofs from
the material of Sections~\ref{sec:classical}--\ref{sec:finite}, so
that the normalizations of the formalization \cite{CT} can be verified line by
line.

The main point is that the Fricke pseudo-eigenvalue $\eta$ and the
reflection sign, which the formalization asserts for a suitable scalar multiple of
every newform, exist for every newform in the usual sense of orthogonality
to oldforms.

\paragraph{Setup.}
A \emph{type} $\kappa$ is either \emph{holomorphic of weight
$k\ge1$} or \emph{Maass of parameter $t\in\R$}. In the second case put
$k=0$ and $\lambda=1/4+t^2$. Write $e(x)=e^{2\pi ix}$, $z=x+iy\in\HH$,
and for $\alpha=\matt abcd\in\GL_2(\R)$ with $\det\alpha>0$ put
\[
 f[\alpha]_k(z)=(\det\alpha)^{k/2}(cz+d)^{-k}f(\alpha z).
\]
Then $f[\alpha\beta]_k=(f[\alpha]_k)[\beta]_k$, and positive scalar
matrices act trivially. (This is not the unitary slash of
Section~\ref{sec:classical}.)

Let $N\ge1$ and let $\chi$ be a Dirichlet
character modulo $N$. Let $S_\kappa(N,\chi)$ be the space of:
\begin{itemize}
\item[(hol)] holomorphic cusp forms $f$ of weight $k$ on $\Gamma_1(N)$
with $f[\gamma]_k=\chi(d)f$ for $\gamma=\matt abcd\in\Gamma_0(N)$, if
$\kappa$ is holomorphic;
\item[(M)] smooth $f\colon\HH\to\C$ with $f(\gamma z)=\chi(d)f(z)$ on
$\Gamma_0(N)$, $-y^2(\partial_x^2+\partial_y^2)f=\lambda f$, moderate
growth and zero constant terms at all cusps, if $\kappa$ is Maass.
\end{itemize}
In case (M), $-1_2\in\Gamma_0(N)$ forces $\chi(-1)=1$ unless
$S_\kappa(N,\chi)=0$. In both cases $y^{k/2}f$ is a cuspidal classical
form of weight $k$ and level $K_1(N)$ in the sense of
Section~\ref{sec:classical}, by Lemma~\ref{lem:rational}. In the holomorphic case its Laplace value
is $k(2-k)/4$, and conversely every cuspidal classical form of weight
$k$ with this value has this shape, by Lemma~\ref{lem:posweights}
in the paragraph \emph{Other positive weights over $\Q$} of Section~\ref{sec:odd}. In
particular $y^{k/2}|f|$ is bounded on $\HH$, since cuspidal vectors are
bounded (Lemma~\ref{lem:growth}(1)).

For every prime $p$ (including $p\mid N$, where $\chi(p)=0$) put
\begin{equation}\label{eq:frTp}
 T_pf=p^{-1/2}\Big(\chi(p)f[\alpha_\infty]_k
        +\sum_{j\bmod p}f[\alpha_j]_k\Big),\qquad
 \alpha_\infty=\matt p001,\quad \alpha_j=\matt 1j0p .
\end{equation}
Explicitly $T_pf(z)=p^{-(k+1)/2}\big(\chi(p)p^kf(pz)+\sum_jf((z+j)/p)\big)$.
For $k=0$ this is the operator $H_p$ of \eqref{eq:Hpclassical},
and for $k\ge1$ it corresponds to $H_p$ on $y^{k/2}f$ by Lemma~\ref{lem:posweights}.

The Petersson product of $f\in S_\kappa(N,\chi)$ and
$h\in S_\kappa(N,\chi')$ is
$\langle f,h\rangle=\int_{\Gamma_1(N)\backslash\HH}f\bar h\,y^k\,
dx\,dy/y^2$. An \emph{oldform} of level $N$ is a function $z\mapsto
g(dz)$ with $g\in S_\kappa(M,\psi)$, $M\mid N$, $M<N$, $\psi$ a character
modulo $M$, and $d\mid N/M$.

\begin{definition*}
In this subsection \emph{newform} means normalized newform. Thus a
\emph{newform} of type $\kappa$, level $N$ and character $\chi$ is a
nonzero $f\in S_\kappa(N,\chi)$ such that $T_pf=\lambda_pf$ for every
prime $p\nmid N$, $\langle f,h\rangle=0$ for every oldform $h$ of level
$N$, and $b_1=1$ in the expansion of Lemma~\ref{lem:frexp}.
\end{definition*}

The normalization $b_1=1$ can always be achieved: see
Theorem~\ref{thm:fricke}(1). Put
\[
 W_\kappa(y)=\begin{cases}
  y^{k/2}e^{-2\pi y}, & \kappa\text{ holomorphic},\\[2pt]
  \sqrt y\int_\R e^{-2\pi y\cosh u}\cos(tu)\,du=2\sqrt y\,K_{it}(2\pi y),
   & \kappa\text{ Maass},
 \end{cases}
\]
the last equality by \cite[(10.32.9)]{DLMF}. For real $t$ and $y>0$,
$W_\kappa(y)$ is real.

\begin{lemma}\label{lem:frexp}
Let $f\in S_\kappa(N,\chi)$.
\begin{enumerate}
\item There are $b_n\in\C$, $n\in\Z\smallsetminus\{0\}$, with $b_n=0$ for
$n<0$ in the holomorphic case, such that
\begin{equation}\label{eq:frexp}
 y^{k/2}f(z)=\sum_{n\ne0}|n|^{-1/2}b_n\,W_\kappa(|n|y)\,e(nx),
\end{equation}
absolutely and locally uniformly. In the holomorphic case this reads
\[
 f(z)=\sum_{n\ge1}b_n\,n^{(k-1)/2}e(nz).
\]
\item There is $C$ with $|b_n|\le C|n|^{1/2}$ for all $n$.
\item For every $y_1>0$ there is $C'$ with
$y^{k/2}|f(x+iy)|\le C'e^{-\pi y}$ for $y\ge y_1$; in the Maass case
also $|\partial_xf(x+iy)|\le C'e^{-\pi y}$, and $\partial_xf$ is given
by differentiating \eqref{eq:frexp} termwise.
\end{enumerate}
\end{lemma}

\begin{proof}
Since $\matt1101\in\Gamma_1(N)$, $f$ has period $1$ in $x$.

Holomorphic case: $f=\sum_{n\in\Z}a_ne(nz)$. Nonpositive indices are
excluded at the cusp $\infty$ by the Fourier argument recalled in the
paragraph \emph{Other positive weights over $\Q$}. Put
$b_n=a_nn^{-(k-1)/2}$; then $y^{k/2}a_ne(nz)=n^{-1/2}b_nW_\kappa(ny)e(nx)$.

Maass case: put $a_n(y)=\int_0^1f(x+iy)e(-nx)\,dx$. Since $f$ is smooth
and periodic, $f=\sum_na_n(y)e(nx)$ absolutely and locally uniformly,
and the Laplace equation gives $a_n''=q_na_n$ with
$q_n(y)=4\pi^2n^2-\lambda/y^2$. Zero constant term at $\infty$ gives
$a_0=0$. Let $n\ne0$ and $g(y)=W_\kappa(|n|y)$. With $\nu=it$,
$x'=2\pi|n|y$ and $g=2|n|^{1/2}y^{1/2}K_\nu(x')$, the modified Bessel
equation \cite[(10.25.1)]{DLMF} gives
$y^2g''=(x'^2+\nu^2-1/4)g$, that is $g''=q_ng$. By
\cite[(10.25.3)]{DLMF}, $g(y)\sim e^{-2\pi|n|y}$ as $y\to\infty$; choose
$Y$ with $\tfrac12e^{-2\pi|n|y}\le g(y)\le2e^{-2\pi|n|y}$ for $y\ge Y$.
The coefficient $a_n$ is bounded, since $f$ is. If $a_n$ were not a
multiple of $g$, the Wronskian $w=a_n'g-a_ng'$ would be a nonzero
constant (there is no first-order term). Then $(a_n/g)'=w/g^2$ on
$[Y,\infty)$ would give
$|a_n(y)|\ge g(y)\big(\tfrac{|w|}4\int_Y^ye^{4\pi|n|u}\,du-|a_n(Y)/g(Y)|\big)$,
which tends to infinity. Hence $a_n=c_ng$; put $b_n=|n|^{1/2}c_n$.

(2) Let $M=\sup y^{k/2}|f|$. By orthogonality of the $e(nx)$,
$|n|^{-1/2}|b_n|\,|W_\kappa(|n|y)|\le M$ for all $y>0$. Choose $y_0$ with
$W_\kappa(y_0)\ne0$ and take $y=y_0/|n|$.

(3) For $y\ge y_1$ and $u\in\R$,
$e^{-2\pi y\cosh u}\le e^{-2\pi y}e^{-2\pi y_1(\cosh u-1)}$, so
$|W_\kappa(y)|\le A\sqrt y\,e^{-2\pi y}$ in the Maass case with
$A=\int_\R e^{-2\pi y_1(\cosh u-1)}du$. With (2), the series
\eqref{eq:frexp} and the series of its $x$-derivatives are dominated for
$y\ge y_1$ by a constant times
$\sum_{n\ge1}n^{3/2}(1+ny)^{k/2+1}e^{-2\pi ny}$. Since
$(1+t)^{k/2+1}e^{-\pi t}$ is bounded for $t\ge0$, this sum is
$\ll_k e^{-\pi y}\sum_{n\ge1}n^{3/2}e^{-\pi(n-1)y_1}
\ll_{k,y_1}e^{-\pi y}$. This proves uniform convergence, permits
termwise differentiation and gives the asserted bounds.
\end{proof}

In the normalization of the formalization, \eqref{eq:frexp} is
$y^{k/2}f=\sum c_nW_\kappa(|n|y)e(nx)$ with $b_n=\sqrt{|n|}\,c_n$ and
$(c_n)$ bounded, by Lemma~\ref{lem:frexp}(2).

\begin{lemma}\label{lem:frcoef}
Let $f\in S_\kappa(N,\chi)$ have coefficients $b_n$, and let $p$ be prime.
The coefficients of $T_pf$ are $b_{pn}+\chi(p)b_{n/p}$, where
$b_{n/p}=0$ unless $p\mid n$. Hence if $T_pf=\lambda_pf$ for every prime
$p$, then $b_p=\lambda_pb_1$ and $b_{pn}=\lambda_pb_n-\chi(p)b_{n/p}$ for
all $n\ne0$. If moreover $b_1=1$, then $b_{mn}=b_mb_n$ for coprime
$m,n\ge1$,
\[
 \sum_{r\ge0}b_{p^r}X^r=(1-b_pX+\chi(p)X^2)^{-1}
   =\prod_{z\in R_p}(1-zX)^{-1},
\]
where $R_p$ is the multiset of nonzero roots of $X^2-b_pX+\chi(p)$, and
for $\Re s>3/2$ the series $L(s,f)=\sum_{n\ge1}b_nn^{-s}$ converges
absolutely and equals $\prod_p\prod_{z\in R_p}(1-zp^{-s})^{-1}$.
\end{lemma}

\begin{proof}
Write $c_n=|n|^{-1/2}b_n$. Multiply \eqref{eq:frTp} by $y^{k/2}$. Since
$p^{k/2}y^{k/2}f(pz)=(py)^{k/2}f(pz)$, the first term contributes
$\chi(p)c_{n/p}$ at index $n$. Since
$p^{-k/2}y^{k/2}f((z+j)/p)=(y/p)^{k/2}f((z+j)/p)$, summing over $j$ kills
the indices prime to $p$, and the second term contributes $pc_{pn}$.
Thus $T_pf$ has $c$-coefficients $p^{-1/2}(\chi(p)c_{n/p}+pc_{pn})$,
that is $b$-coefficients $b_{pn}+\chi(p)b_{n/p}$. Comparing index $1$
and index $n$ of $T_pf=\lambda_pf$ gives the two recursions. If $b_1=1$,
induction on $r$ gives $b_{p^rm}=b_{p^r}b_m$ for $p\nmid m$, and the
recursion $b_{p^{r+1}}=b_pb_{p^r}-\chi(p)b_{p^{r-1}}$ is the power series
identity. If $z_1,z_2$ are the roots of $X^2-bX+c$, then
$1-bX+cX^2=(1-z_1X)(1-z_2X)$, and a zero root gives the factor $1$.
Absolute convergence for $\Re s>3/2$ follows from
Lemma~\ref{lem:frexp}(2), and the Euler product from multiplicativity.
\end{proof}

Put $W_N=\matt0{-1}N0$, $\bar f(z)=\overline{f(-\bar z)}$, and in the
Maass case $f^J(z)=f(-\bar z)$. Thus
$f[W_N]_k(z)=N^{-k/2}z^{-k}f(-1/(Nz))$.

\begin{lemma}\label{lem:frops}
\begin{enumerate}
\item $f\mapsto f[W_N]_k$ is a linear map $S_\kappa(N,\chi)\to
S_\kappa(N,\bar\chi)$ with $f[W_N]_k[W_N]_k=(-1)^kf$;
$f\mapsto\bar f$ is an antilinear involution
$S_\kappa(N,\chi)\to S_\kappa(N,\bar\chi)$; in the Maass case
$f\mapsto f^J$ is a linear involution of $S_\kappa(N,\chi)$.
\item $\langle g[W_N]_k,h[W_N]_k\rangle=\langle g,h\rangle$,
$\langle\bar g,\bar h\rangle=\overline{\langle g,h\rangle}$ and
$\langle g^J,h^J\rangle=\langle g,h\rangle$.
\item The three maps send oldforms of level $N$ to oldforms of level $N$.
Hence they send forms orthogonal to all oldforms to forms orthogonal to
all oldforms.
\item For every prime $p$, $T_p\bar f=\overline{T_pf}$ and
$T_p(f^J)=(T_pf)^J$. For $p\nmid N$,
$T_p(f[W_N]_k)=\bar\chi(p)\,(T_pf)[W_N]_k$.
\end{enumerate}
In (4) the operator $T_p$ on the left uses the character of the target
space.
\end{lemma}

\begin{proof}
(1) For $\gamma=\matt abcd\in\Gamma_0(N)$,
$W_N\gamma W_N^{-1}=\gamma^*:=\matt d{-c/N}{-Nb}a\in\Gamma_0(N)$, and
$\chi(a)=\bar\chi(d)$ since $ad\equiv1\bmod N$. So
$f[W_N]_k[\gamma]_k=f[\gamma^*]_k[W_N]_k=\bar\chi(d)f[W_N]_k$. Also
$\gamma\mapsto\gamma^*$ preserves $\Gamma_1(N)$. With $\iota z=-\bar z$
and $\gamma'=\matt a{-b}{-c}d$ one has $\iota\gamma=\gamma'\iota$ on
$\HH$, and $\overline{(c\bar z+d)^k}=(cz+d)^k$; this gives the
transformation laws of $\bar f$ and $f^J$, and $\gamma\mapsto\gamma'$
preserves $\Gamma_1(N)$. Holomorphy (resp.\ the Laplace equation),
growth and the cusp conditions are preserved, since $z\mapsto W_Nz$ and
$\iota$ are isometries of $\HH$ normalizing $\Gamma_1(N)$ and permuting
its cusps. Finally $W_N^2=-N\cdot1_2$ and $f[-N1_2]_k=(-1)^kf$.

(2) $\Im(\alpha z)=\det\alpha\,y/|cz+d|^2$ gives
$g[\alpha]_k\overline{h[\alpha]_k}\,y^k=(g\bar h\,y^k)(\alpha z)$. Both
$W_N$ and $\iota$ preserve $dx\,dy/y^2$ and map a fundamental domain of
$\Gamma_1(N)$ onto one.

(3) Let $h(z)=g(dz)=d^{-k/2}g[\delta_d]_k(z)$ with $g\in S_\kappa(M,\psi)$
and $\delta_d=\diag(d,1)$. Since
$\delta_dW_N=W_M\diag(N/M,d)$ and scalars act trivially,
$h[W_N]_k(z)=(N/(Md^2))^{k/2}(g[W_M]_k)(d'z)$ with $d'=N/(Md)$, a divisor
of $N/M$, and $g[W_M]_k\in S_\kappa(M,\bar\psi)$ by (1) at level $M$.
Also $\bar h(z)=\bar g(dz)$ and $h^J(z)=g^J(dz)$. Since each map is
bijective on the finite-dimensional span of oldforms (it is injective,
and its square is $\pm1$), orthogonality to all oldforms is preserved by
(2).

(4) The first two identities follow from \eqref{eq:frTp}, since
$-(\overline{pz})=p(-\bar z)$ and $-\overline{(z+j)}/p=(-\bar z-j)/p$,
and $j\mapsto-j$ permutes the residues. For the third, a direct
multiplication gives
$W_N\alpha_jW_N^{-1}=\matt p0{-Nj}1$ and
$W_N\alpha_\infty W_N^{-1}=\alpha_0$. For $j=0$ the first matrix is
$\alpha_\infty$. For $j\not\equiv0$ choose $i$ with $Nji\equiv-1\bmod p$.
Then $\matt p0{-Nj}1=\gamma\alpha_i$ with
$\gamma=\matt p{-i}{-Nj}{(Nji+1)/p}\in\Gamma_0(N)$, whose lower right
entry $d$ satisfies $pd\equiv1\bmod N$, so $\chi(d)=\bar\chi(p)$; and
$j\mapsto i$ permutes the nonzero residues. Therefore
\[
 T_p(f[W_N]_k)=p^{-1/2}\Big(\bar\chi(p)f[\alpha_0]_k+f[\alpha_\infty]_k
   +\bar\chi(p)\sum_{i\not\equiv0}f[\alpha_i]_k\Big)[W_N]_k
   =\bar\chi(p)(T_pf)[W_N]_k .\qedhere
\]
\end{proof}

\begin{lemma}\label{lem:fradj}
If $f\in S_\kappa(N,\chi)$ is nonzero and $T_pf=\lambda_pf$ with
$p\nmid N$, then $\lambda_p=\chi(p)\overline{\lambda_p}$.
\end{lemma}

\begin{proof}
Let $\Phi$ be the adelic lift of $y^{k/2}f$ (Lemma~\ref{lem:adel}). It
is bounded, has unitary central character $\omega$, and lies in
$L^2(Z(\A)G(\Q)\backslash G(\A),\omega)$, which has finite volume. Put
$K=\GL_2(\Z_p)$, $t=D(p)$ at $p$, and give $\GL_2(\Q_p)$ the Haar
measure with $\mathrm{vol}(K)=1$. By \eqref{eq:cosets} and the
coset computation following it, $T_p$ corresponds to
$p^{-1/2}R(\phi)$ with $\phi=\mathbf 1_{KtK}$ and
$R(\phi)\Phi(g)=\int\phi(h)\Phi(gh)\,dh$. By unimodularity
$R(\phi)^*=R(\phi^*)$ with $\phi^*(h)=\overline{\phi(h^{-1})}=
\mathbf 1_{Kt^{-1}K}(h)$. Now $t^{-1}=p^{-1}\diag(1,p)$ and
$K\diag(1,p)K=KtK$, so $\phi^*(h)=\phi(ph)$ and
$R(\phi^*)=\omega_p(p)^{-1}R(\phi)$, where $p$ denotes the central
element at the place $p$. Here $\omega_p(p)=\chi(p)$ by the central
character relation of Lemma~\ref{lem:adel} (equivalently, by the term
$\chi(\pp_v)f_{\aaI/\pp_v}$ in \eqref{eq:T}), and $|\chi(p)|=1$. Hence
$\lambda_p\|\Phi\|^2=\langle p^{-1/2}R(\phi)\Phi,\Phi\rangle
=\langle\Phi,\overline{\chi(p)}\,p^{-1/2}R(\phi)\Phi\rangle
=\chi(p)\overline{\lambda_p}\|\Phi\|^2$.
\end{proof}

\begin{lemma}\label{lem:frnew}
Let $f\in S_\kappa(N,\chi)$ be nonzero, with $T_pf=\lambda_pf$ for all
$p\nmid N$, and orthogonal to all oldforms of level $N$. Let $\pi$ be the
cuspidal representation containing the lift of $y^{k/2}f$
(Corollary~\ref{cor:onerep}). Then:
\begin{enumerate}
\item $c(\pi_p)=\ord_pN$ for every prime $p$;
\item the space $V$ of $h\in S_\kappa(N,\chi)$ with $T_ph=\lambda_ph$ for
all $p\nmid N$ is $\C f$;
\item for $p\mid N$, $T_pf=\alpha_pf$, where $L(s,\pi_p)^{-1}=1-\alpha_p
p^{-s}$ with $\alpha_p$ possibly zero; for $p\nmid N$,
$L(s,\pi_p)^{-1}=1-\lambda_pp^{-s}+\chi(p)p^{-2s}$.
\end{enumerate}
\end{lemma}

\begin{proof}
By Corollary~\ref{cor:onerep} (strong multiplicity one
\cite[Theorem 10.26]{Getz} and multiplicity one), the lifts of the
elements of $V$ are exactly the vectors of the one copy of $\pi$ that are
right $K_1(N)$-invariant and of weight $k$ at infinity. (The Laplace, or
holomorphy, condition is automatic there: the Casimir acts by a scalar,
and Lemma~\ref{lem:posweights} identifies
the holomorphic forms.) By the restricted tensor product
\cite[Proposition 9.1, p.~199]{JL},
$V\cong\pi_\infty[k]\otimes\bigotimes_p\pi_p^{K_1(p^{m_p})}$ with
$m_p=\ord_pN$, where $\pi_\infty[k]$ is the weight-$k$ space. It is a
line: every irreducible admissible representation of $\GL_2(\R)$ is a
subquotient of a principal series \cite[Theorem 5.11]{JL}, and the
compact model in the proof of Lemma~\ref{lem:arch} shows that each
weight occurs at most once. By \cite[Theorem 1.2.1, pp.~7--8]{Schmidt},
$\dim V=\prod_p(m_p-c(\pi_p)+1)$.

Suppose $l=m_p-c(\pi_p)\ge1$ for some $p$. Use the basis
$u_0,\dots,u_l$ of $\pi_p^{K_1(p^{m_p})}$ from the proof of
Lemma~\ref{lem:old}, with $u_j=\pi_p(D(p^{-j}))u_0$. Then
$u_0,\dots,u_{l-1}$ span $\pi_p^{K_1(p^{m_p-1})}$, and
$u_l=\pi_p(D(p^{-1}))u_{l-1}$. Consequently $V$ is spanned by lifts
$\Phi'$ that are right $K_1(N/p)$-invariant and by translates
$R(D(p^{-1}))\Phi'$ of such lifts, with $D(p^{-1})$ at the place $p$.
By Lemma~\ref{lem:adel} at level $N/p$, $\Phi'$ is the lift of
$y^{k/2}g$ with $g\in S_\kappa(N/p,\psi)$ for a character $\psi$ modulo
$N/p$. Indeed, $aI_2\in K_1(p^{m_p-1})$ forces $\omega_p(a)=1$ for
every unit $a\equiv1\pmod{p^{m_p-1}}$, hence for all units if $m_p=1$.
For the translate, left invariance
under $D(p)\in G(\Q)$ gives
$R(D(p^{-1}))\Phi'(n(x)D(y),1)=\Phi'(n(px)D(py),D(u))$ with
$u=p\,p_p^{-1}\in\widehat\Z^\times$, and $D(u)\in K_1(N/p)$; so the
translate is the lift of $(py)^{k/2}g(pz)=p^{k/2}y^{k/2}g(pz)$. Thus
$V$ is spanned by oldforms. As $f\in V$ is orthogonal to them,
$\langle f,f\rangle=0$, a contradiction. This proves (1), and then
$\dim V=1$ gives (2).

(3) By (1) the lift of $y^{k/2}f$ is the tensor product of the minimal
vectors. By Lemma~\ref{lem:old} with $m=c$, the operator
\eqref{eq:cosets}, that is $T_p$, acts on it by the sum of the roots
$\alpha$ of $L(s,\pi_p)^{-1}=\prod_i(1-\alpha_ip^{-s})$. If $p\nmid N$
the product of the two roots is $\omega_p(p)=\chi(p)$, as recalled after
Lemma~\ref{lem:old}. If $p\mid N$ then $c(\pi_p)\ge1$, and $L(s,\pi_p)$
has degree at most one: a factor of degree two occurs only for
$\pi(\mu_1,\mu_2)$ with $\mu_1,\mu_2$ unramified
\cite[Proposition 3.5, p.~68; Proposition 3.6, p.~70; p.~54]{JL}, which
has conductor exponent $c(\mu_1)+c(\mu_2)=0$
\cite[table, p.~8]{Schmidt}.
\end{proof}

\begin{theorem}\label{thm:fricke}
Let $f$ be a newform of type $\kappa$, level $N$ and character $\chi$,
with coefficients $b_n$ as in \eqref{eq:frexp}. Put $k=w+1$ in the
holomorphic case of weight $w+1$, and $k=0$ in the Maass case.
\begin{enumerate}
\item \emph{(Hecke operators.)} $T_pf=b_pf$ for every prime $p$,
including $p\mid N$; the conclusions of Lemma~\ref{lem:frcoef} hold;
and $b_p=\chi(p)\overline{b_p}$ for $p\nmid N$. Every nonzero
$f\in S_\kappa(N,\chi)$ that is a $T_p$-eigenform for $p\nmid N$ and
orthogonal to the oldforms has $b_1\neq0$, and $f/b_1$ is a newform.
\item \emph{(Reflection sign.)} There is a unique $e\in\{0,1\}$ with
$f(-\bar z)=(-1)^ef(z)$ in the Maass case, and $e=0$ in the holomorphic
case. For $n>0$ we have $b_{-n}=(-1)^eb_n$ in the Maass case and
$b_{-n}=0$ in the holomorphic case.
\item \emph{(Fricke pseudo-eigenvalue.)} There is a unique $\eta\in\C$
with
\begin{equation}\label{eq:fricke}
 f\big(-1/(Nz)\big)=\eta\,(\sqrt N z)^k\,\overline{f(-\bar z)}
 \qquad(z\in\HH),
\end{equation}
that is $f[W_N]_k=\eta\bar f$, and $|\eta|=1$.
\item \emph{(Functional equation.)} Let
$L_\infty(s)=\Gamma_\C(s+\tfrac{k-1}2)
=\Gamma_\R(s+\tfrac{k-1}2)\Gamma_\R(s+\tfrac{k+1}2)$ in the holomorphic
case and $L_\infty(s)=\Gamma_\R(s+e+it)\Gamma_\R(s+e-it)$ in the Maass
case, where $\Gamma_\R(s)=\pi^{-s/2}\Gamma(s/2)$ and
$\Gamma_\C(s)=2(2\pi)^{-s}\Gamma(s)$. The function
$\Lambda(s)=N^{s/2}L_\infty(s)L(s,f)$, defined for $\Re s>3/2$, extends
to an entire function, and
\[
 \Lambda(s)=i^k(-1)^e\eta\,\overline{\Lambda(1-\bar s)}
 \qquad(s\in\C).
\]
For $\Re s>3/2$,
$\Lambda(s)/(N^{s/2}L_\infty(s))=\prod_p\prod_{z\in R_p}(1-zp^{-s})^{-1}$.
\item \emph{(The cuspidal representation.)} There is a unique cuspidal
representation $\pi$ of $\GL_2(\A_\Q)$ whose Satake parameters at almost
all $p$ are the roots of $X^2-b_pX+\chi(p)$, namely the one containing
the lift of $y^{k/2}f$. It has
$L_p(s,\pi)^{-1}=1-b_pp^{-s}+\chi(p)p^{-2s}$ at every prime $p$,
conductor $N$, archimedean component $D_{k-1}$ if $k\ge2$, $I(1,\sgn)$
if $k=1$ and $I(\sgn^e|\cdot|^{it},\sgn^e|\cdot|^{-it})$ in the Maass
case, $L_\infty(s,\pi)=L_\infty(s)$, $\Lambda(s)=N^{s/2}L(s,\pi)$ with
$L(s,\pi)=\prod_vL(s,\pi_v)$, and
\[
 \varepsilon(s,\pi)=i^k(-1)^e\eta\,N^{1/2-s},\qquad
 \varepsilon(s,\pi_\infty,\psi_\infty)=i^k(-1)^e,\qquad
 \prod_p\varepsilon(\tfrac12,\pi_p,\psi_p)=\eta,
\]
for the standard additive character $\psi=\prod_v\psi_v$ of $\Q\backslash\A$,
$\psi_\infty(x)=e(x)$, $\psi_p(x)=e(-\{x\}_p)$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) By Lemma~\ref{lem:frnew}(3), $T_pf=\alpha_pf$ for $p\mid N$, so $f$
is an eigenform of every $T_p$, and Lemma~\ref{lem:frcoef} gives
$b_p=\lambda_pb_1$ for all $p$ and determines $b_n$, $n\ge1$, as $b_1$
times a sequence depending only on the eigenvalues. In the holomorphic
case $b_n=0$ for $n<0$; in the Maass case $b_{-n}=\pm b_n$ by (2), whose
proof does not use $b_1$. So $b_1=0$ would force $f=0$. With $b_1=1$,
$\lambda_p=b_p$, and Lemma~\ref{lem:fradj} gives
$b_p=\chi(p)\overline{b_p}$.

(2) In the holomorphic case nothing is to be proved. In the Maass case,
by Lemma~\ref{lem:frops}, $f^J$ lies in the space $V$ of
Lemma~\ref{lem:frnew}(2). So $f^J=\epsilon f$, and $f^{JJ}=f$ gives
$\epsilon=\pm1$. Comparing \eqref{eq:frexp} for $f(-\bar z)$ gives
$b_{-n}=\epsilon b_n$.

(3) Put $g_1=f[W_N]_k$ and $g_2=\bar f$. By Lemma~\ref{lem:frops}(1),(3)
both are nonzero elements of $S_\kappa(N,\bar\chi)$ orthogonal to all
oldforms. By Lemma~\ref{lem:frops}(4) and (1), for $p\nmid N$ they are
$T_p$-eigenforms with eigenvalues $\bar\chi(p)b_p$ and $\overline{b_p}$,
which are equal. Lemma~\ref{lem:frnew}(2), applied to $g_2$ at level $N$
with character $\bar\chi$, gives $g_1=\eta g_2$ for a unique $\eta$.
Lemma~\ref{lem:frops}(2) gives
$\|f\|=\|g_1\|=|\eta|\,\|g_2\|=|\eta|\,\|f\|$, so $|\eta|=1$. Since
$g_1(z)=N^{-k/2}z^{-k}f(-1/(Nz))$, the identity $g_1=\eta\bar f$ is
\eqref{eq:fricke}.

(4) At $z=iy$, $-\bar z=z$, so \eqref{eq:fricke} reads
\begin{equation}\label{eq:frickeaxis}
 f\big(i/(Ny)\big)=\eta\,i^kN^{k/2}y^k\,\overline{f(iy)}\qquad(y>0).
\end{equation}
\proofstep{Mellin transforms}
In the holomorphic case,
$\int_0^\infty e^{-2\pi ny}y^u\,dy/y=(2\pi n)^{-u}\Gamma(u)$ and
Lemma~\ref{lem:frexp} give, for $\Re s>3/2$ and $u=s+(k-1)/2$,
\[
 \int_0^\infty f(iy)y^{u}\frac{dy}y=(2\pi)^{-u}\Gamma(u)L(s,f)
 =\tfrac12L_\infty(s)L(s,f),
\]
the exchange of sum and integral being justified by
$\sum_n|b_n|n^{(k-1)/2-\Re u}<\infty$. The two expressions for
$L_\infty$ agree by $\Gamma_\C(s)=\Gamma_\R(s)\Gamma_\R(s+1)$
\cite[\S3.1 and \S3.3.1, pp.~13--14]{TateNT}. In the Maass case we use
\begin{equation}\label{eq:frK}
 \int_0^\infty K_{it}(2\pi ny)y^z\frac{dy}y
 =\tfrac14n^{-z}\Gamma_\R(z+it)\Gamma_\R(z-it)\qquad(\Re z>0),
\end{equation}
which is \cite[(10.43.19)]{DLMF} after the substitution $y\mapsto
y/(2\pi n)$ (for $t=0$ compare \eqref{eq:rqK}). For $e=0$,
$f(iy)=4\sqrt y\sum_{n\ge1}b_nK_{it}(2\pi ny)$ by (2), so
\[
 \int_0^\infty f(iy)y^{s-1/2}\frac{dy}y=L_\infty(s)L(s,f)\qquad(\Re s>3/2).
\]
For $e=1$, $f(iy)=0$ identically, and we use $F(y)=(\partial_xf)(iy)$.
By Lemma~\ref{lem:frexp}(3) and (2),
$F(y)=8\pi i\sqrt y\sum_{n\ge1}nb_nK_{it}(2\pi ny)$, so
\[
 \int_0^\infty F(y)y^{s+1/2}\frac{dy}y=2\pi i\,L_\infty(s)L(s,f)
 \qquad(\Re s>3/2).
\]
In both Maass cases the exchange is justified by \eqref{eq:frK} with $t=0$
applied to $|K_{it}|\le K_0$ (from \cite[(10.32.9)]{DLMF}) and by
Lemma~\ref{lem:frexp}(2).

\proofstep{Holomorphic and even Maass case}
Write
$\Lambda(s)=cN^{s/2}\int_0^\infty f(iy)y^{s+(k-1)/2}\,dy/y$ with $c=2$,
resp.\ $c=1$. Split the integral at $y=1/\sqrt N$ and substitute
$y=1/(Nv)$ in the part over $(0,1/\sqrt N)$. By \eqref{eq:frickeaxis},
\[
 \int_0^{1/\sqrt N}f(iy)y^{s+\frac{k-1}2}\frac{dy}y
 =\eta\,i^kN^{\frac12-s}\int_{1/\sqrt N}^\infty\overline{f(iv)}\,
   v^{(1-s)+\frac{k-1}2}\frac{dv}v .
\]
Put $E(s)=cN^{s/2}\int_{1/\sqrt N}^\infty f(iy)y^{s+(k-1)/2}\,dy/y$.
By Lemma~\ref{lem:frexp}(3) it is entire, and since $y$ and $c$ are real,
$\overline{E(1-\bar s)}=cN^{(1-s)/2}\int_{1/\sqrt N}^\infty
\overline{f(iv)}\,v^{(1-s)+(k-1)/2}\,dv/v$. Hence for $\Re s>3/2$
\[
 \Lambda(s)=E(s)+i^k\eta\,\overline{E(1-\bar s)} .
\]
The right side is entire, which gives the continuation. Replacing $s$ by
$1-\bar s$, conjugating and multiplying by $i^k\eta$, and using
$|i^k\eta|=1$, gives $i^k\eta\,\overline{\Lambda(1-\bar s)}=\Lambda(s)$.
Here $e=0$.

\proofstep{Odd Maass case}
Differentiate \eqref{eq:fricke} (with $k=0$) in
$x$ at $x=0$. At $z=x+iy$ the point $-1/(Nz)$ has real part
$-x/(N|z|^2)$ and imaginary part $y/(N|z|^2)$, whose $x$-derivatives at
$x=0$ are $-1/(Ny^2)$ and $0$. The right side has $x$-derivative
$-\eta\,\overline{(\partial_xf)(-x+iy)}$. Hence
$F(1/(Ny))=\eta Ny^2\,\overline{F(y)}$. Write
$\Lambda(s)=(2\pi i)^{-1}N^{s/2}\int_0^\infty F(y)y^{s+1/2}\,dy/y$, split
at $1/\sqrt N$ and substitute as before:
\[
 \Lambda(s)=E(s)+(2\pi i)^{-1}\eta\,N^{(1-s)/2}\int_{1/\sqrt N}^\infty
   \overline{F(v)}\,v^{(1-s)+1/2}\frac{dv}v
   =E(s)-\eta\,\overline{E(1-\bar s)},
\]
with $E(s)=(2\pi i)^{-1}N^{s/2}\int_{1/\sqrt N}^\infty F(y)y^{s+1/2}\,dy/y$,
entire by Lemma~\ref{lem:frexp}(3); the sign comes from
$\overline{(2\pi i)^{-1}}=-(2\pi i)^{-1}$. As before
$-\eta\,\overline{\Lambda(1-\bar s)}=\Lambda(s)$, and
$i^0(-1)^1=-1$.

The last assertion of (4) is Lemma~\ref{lem:frcoef}, as $L_\infty$ has no
zeros.

(5) Existence and uniqueness of $\pi$, and the factors at $p\nmid N$:
Corollary~\ref{cor:onerep} and Lemma~\ref{lem:frnew}(3). At $p\mid N$,
Lemma~\ref{lem:frnew}(3) and (1) of the theorem give
$L_p(s,\pi)^{-1}=1-b_pp^{-s}$, which is the claimed factor because
$\chi(p)=0$. The conductor is $N$ by Lemma~\ref{lem:frnew}(1).
Uniqueness also holds among unitary isobaric sums: no isobaric sum
$\chi_1\boxplus\chi_2$ of two unitary Hecke characters has the same Satake
parameters as the cuspidal $\pi$ at almost all $p$. Otherwise, for a
finite set $S$ of places containing the archimedean one,
$L^S(s,\pi\otimes\chi_1^{-1})=\zeta^S(s)L^S(s,\chi_2\chi_1^{-1})$, and the
right side has a pole at $s=1$ (since $L^S(1,\chi_2\chi_1^{-1})$ is nonzero
or infinite), whereas the left side is entire: it is the entire function
$L(s,\pi\otimes\chi_1^{-1})$ \cite[Theorem 11.1, p.~225]{JL} divided by
finitely many local factors, which have no zeros. At each finite place the local
Langlands correspondence for $\GL_2$ preserves $L$-factors,
$\varepsilon$-factors and hence conductors
\cite[Theorem 2.9, p.~13]{ABPS}, so the factors and conductor computed
here are also those of the Langlands parameter of $\pi_p$, as in the
proof of Theorem~\ref{thm:level}.

\proofstep{Archimedean component}
In the Maass case, the proof of
Lemma~\ref{lem:arch} gives inducing characters
$\sgn^{e_1}|\cdot|^{s_0},\sgn^{e_2}|\cdot|^{-s_0}$ with
$1/4-s_0^2=\lambda$, so $s_0=\pm it$; the induced representation is
irreducible because $2s_0$ is not a nonzero integer
\cite[Theorem 5.11]{JL}; weight $0$ occurs only if $e_1=e_2$; and by
Subsection~\ref{ssec:twosigns} the reflection $f(-\bar z)$ acts by
$\sgn^{e_1}(-1)$, so $e_1=e_2=e$.

In the holomorphic case with $k\ge2$,
$\pi_\infty$ contains a vector of weight $k$ annihilated by the lowering
operator (Lemma~\ref{lem:posweights}), with
trivial central action of $\R_{>0}$; by \cite[Theorem 5.11]{JL} it is
the discrete series $D_{k-1}$ of \cite[(2.1a)--(2.1b), p.~399]{Knapp},
whose lowest weight is $k$. For $k=1$ the Laplace value is $1/4$ and the
weight is odd, so $\pi_\infty=I(1,\sgn)$ by Lemma~\ref{lem:arch} and
Subsection~\ref{ssec:twosigns}.

Under the archimedean correspondence
\cite[(3.4), Theorem 2, p.~403]{Knapp} these have parameters
$(k-1,0)$, $(+,0)\oplus(-,0)$ and $(\pm,it)\oplus(\pm,-it)$ (sign
$(-1)^e$). By \cite[(3.6)--(3.8), p.~404]{Knapp}, with
$\psi_\infty(x)=e(x)$, $L(s,\pi_\infty)=L_\infty(s)$ in each case, and
$\varepsilon(s,\pi_\infty,\psi_\infty)=i^{(k-1)+1}=i^k$, resp.\
$1\cdot i=i$, resp.\ $i^{2e}=(-1)^e$. So $\Lambda(s)=N^{s/2}L(s,\pi)$.

\proofstep{Root number}
By \cite[Theorem 11.1, p.~225]{JL},
$L(s,\pi)=\varepsilon(s,\pi)L(1-s,\tilde\pi)$ with
$\varepsilon(s,\pi)=\prod_v\varepsilon(s,\pi_v,\psi_v)$. The space
$\bar\pi$ of complex conjugates of the vectors of $\pi$ is cuspidal, and
$(\phi_1,\phi_2)\mapsto\int_{Z(\A)G(\Q)\backslash G(\A)}\phi_1\phi_2$ is
an invariant pairing of $\pi$ and $\bar\pi$, nondegenerate since
$\int\phi\bar\phi=\|\phi\|^2$; so $\tilde\pi\cong\bar\pi$.

The local
factors of $\bar\pi$ are the conjugates of those of $\pi$: at
$p\nmid N$ because \eqref{eq:cosets} has real coefficients and the
central character is $\bar\omega$; at $p\mid N$ because
$c(\bar\pi_p)=c(\pi_p)$ and Lemma~\ref{lem:old} applies to the conjugate
minimal vector; at infinity because conjugation negates weights, the
set of weights of $\pi_\infty$ is symmetric under negation and the
Casimir eigenvalue is real, so $\bar\pi_\infty$ has the same
Casimir eigenvalue, the same set of weights and, in the Maass case, the
same reflection sign, hence (by the classification just used) the same
factor $L_\infty$, whose shifts form a set closed under conjugation.
Therefore $L(s,\tilde\pi)=\overline{L(\bar s,\pi)}$, and
$L(1-s,\tilde\pi)=N^{-(1-s)/2}\,\overline{\Lambda(1-\bar s)}$. Comparing
with (4),
\[
 N^{-s/2}\,i^k(-1)^e\eta\,\overline{\Lambda(1-\bar s)}
 =\varepsilon(s,\pi)\,N^{-(1-s)/2}\,\overline{\Lambda(1-\bar s)} .
\]
The function $\overline{\Lambda(1-\bar s)}$ is not identically zero,
since $L(s,f)\to1$ as $\Re s\to\infty$ and $L_\infty$ has no zeros. Hence
$\varepsilon(s,\pi)=i^k(-1)^e\eta N^{1/2-s}$. Finally, for
$\psi_p$ of conductor $\Z_p$,
\[
\varepsilon(s,\pi_p,\psi_p)=\varepsilon(\tfrac12,\pi_p,\psi_p)\,
p^{c(\pi_p)(1/2-s)}
\]
by \cite[Theorem 1.2.1(i), pp.~7--8]{Schmidt}, so
$\varepsilon(s,\pi)=\varepsilon(s,\pi_\infty,\psi_\infty)N^{1/2-s}
\prod_p\varepsilon(\tfrac12,\pi_p,\psi_p)$, and comparison with the
value of $\varepsilon(s,\pi_\infty,\psi_\infty)$ gives
$\prod_p\varepsilon(\tfrac12,\pi_p,\psi_p)=\eta$.
\end{proof}

\paragraph{Consequences for (C3).}
Theorem~\ref{thm:fricke} proves the following for every newform over $\Q$ of every
weight $w+1\ge1$ and of every Maass parameter $t\in\R$: the existence of
the reflection sign and of $\eta$ with $|\eta|=1$ (with
Theorem~\ref{thm:fricke}(1), this is the first assertion of (C3)),
the Hecke relations and the Euler product of (C2) for all such forms,
the existence and uniqueness of the cuspidal $\pi$ with the same good
Satake parameters, its local factors at every $p$, its conductor $N$,
the entirety of $\Lambda(s,\pi)$ and the functional equation with
$\varepsilon(s,\pi)=i^k(-1)^e\eta N^{1/2-s}$, and temperedness of
$\pi_\infty$. Theorem~\ref{thm:ramsel}(b) gives temperedness at finite
places. Still to be established are the Riemann hypothesis and, for $t=0$,
the existence of an Artin partner and the algebraicity assertion (proved
only given a match, Theorem~\ref{thm:level}); for weight one these
follow from Theorem~\ref{thm:odd}. The
bound $|b_n|\le C|n|^{1/2}$ of Lemma~\ref{lem:frexp} gives every
convergence statement above in $\Re s>3/2$.

We illustrate the normalization: for
$\Delta$ ($N=1$, $k=12$, real coefficients) \eqref{eq:fricke} is
$\Delta(-1/z)=z^{12}\Delta(z)$, so $\eta=1$ and the sign is $+1$; for
the newform of level $11$ and weight $2$, whose Atkin--Lehner
eigenvalue is $-1$, $\eta=-1$ and the sign is $i^2(-1)=+1$; for a level
one Maass form with real coefficients, $\eta=1$ and the sign is
$(-1)^e$.

\subsection{Which Riemann hypothesis the assertion of (C3) requires}\label{ssec:rhclause}
\sectionopening{In this subsection, we determine which part of the Riemann hypothesis assertion of (C3) reduces to $\GL_1$: Lemma~\ref{lem:rhfactor} compares zeros of Artin $L$-functions with those of a Dedekind zeta function, Proposition~\ref{prop:rhclause} treats the dihedral case using Theorem~\ref{thm:fricke}, and remark (iii) applies the lemma to every finite-image match.}

Part (C3) of Conjecture~\ref{conj:target} asserts that all zeros of
$\Lambda(s,\pi)$ lie on $\Re s=1/2$. This is the generalized Riemann
hypothesis for the standard $L$-function of a cuspidal representation of
$\GL_2(\A_\Q)$, not the Riemann hypothesis for $\GL_1$. Applying \cite[Theorem~1.1]{CompAH} settles it for every
finite-image match, as explained in remark (iii) below.
The general $\GL_1$ case is discussed after Proposition~\ref{prop:rhclause}.

\paragraph{Conventions.}
Let $E$ be a number field and $V$ a finite-dimensional representation of
the Weil group $W_E$. Put $\Lambda(s,V)=\prod_vL(s,V_v)$, the product over
\emph{all} places of $E$, archimedean ones included
\cite[(3.5.1), p.~16]{TateNT}. It is meromorphic in $s$ and satisfies
$\Lambda(s,V)=\varepsilon(s,V)\Lambda(1-s,V^\vee)$, where $\varepsilon(s,V)$
is an entire function without zeros
\cite[(3.4.5), p.~15; (3.5.2)--(3.5.4), p.~16]{TateNT}. As a function of $V$
it is additive and inductive: $\Lambda(s,\Ind_{W_{E'}}^{W_E}V')=\Lambda(s,V')$
for finite $E'/E$ \cite[(2.3.5), p.~12; \S3.3, p.~14; p.~16]{TateNT}. A
quasi-character $\chi$ of $C_E$ is a one-dimensional representation of
$W_E$ through $W_E^{\mathrm{ab}}\cong C_E$, and then $L(s,\chi_v)$ is Tate's
local factor \cite[\S3.1, pp.~12--13; \S3.3, p.~14]{TateNT}, so
$\Lambda(s,\chi)$ is Hecke's completed $L$-function without the
exponential factor (conductor)$^{s/2}$, which has no zeros. In
particular $\Lambda(s,1_E)=\Gamma_\R(s)^{r_1}\Gamma_\C(s)^{r_2}\zeta_E(s)$. An
Artin representation of $\Gal(L/E)$, $L/E$ finite Galois, is a
representation of $W_E$ through $W_E/W_L\cong\Gal(L/E)$
\cite[\S1.4, (1.4.5), p.~7]{TateNT}.

We say that \emph{RH holds for $V$} if every zero of $\Lambda(s,V)$ lies on
$\Re s=1/2$. For $V=1_L$ this is the Riemann hypothesis for the Dedekind
zeta function $\zeta_L$; $\Lambda(s,1_L)$ has poles only at $s=0,1$
\cite[\S3.1 and Theorem 3.1, pp.~5--6]{Thorner}, and these are not
zeros. For a unitary quasi-character $\chi\neq1$ of $C_E$, RH for $\chi$ is
GRH for the Hecke $L$-function $L(s,\chi)$. In the notation of (C3), the
assertion in question is: RH holds for $\Lambda(s,\pi)$, meaning that every
zero of the entire function $\Lambda(s,\pi)$ of
Theorem~\ref{thm:fricke}(4),(5) lies on $\Re s=1/2$.

\begin{lemma}\label{lem:rhfactor}
Let $L/E$ be a finite Galois extension of number fields with group $G$, and
let $\rho_0$ be a nontrivial irreducible representation of $G$.
Then $\Lambda(s,\rho_0)$ is regular and nonzero at $0$ and $1$. At
every other $z\in\C$,
\begin{equation}\label{eq:rhreg}
 \sum_{\rho\in\mathrm{Irr}(G)}
   |\ord_z\Lambda(s,\rho)|^2
 \le \big(\ord_z\Lambda(s,1_L)\big)^2 .
\end{equation}
Thus every zero or pole of $\Lambda(s,\rho_0)$ lies at a zero of
$\Lambda(s,1_L)$ of at least the same multiplicity. In particular
RH for $\zeta_L$ implies RH for $\rho_0$.
\end{lemma}

\begin{proof}
We use Heilbronn's character argument \cite[pp.~871--872]{Heilbronn}.
Count poles with negative order. For $z\in\C$ put
$\delta=\mathbf1_{\{0,1\}}(z)$ and form the virtual character
\[
 \Theta=\delta\,1_G+\sum_{\rho\in\mathrm{Irr}(G)}
       (\ord_z\Lambda(s,\rho))\,\chi_\rho ,
\]
where $\chi_\rho$ is the character of $\rho$.
Let $C\le G$ be cyclic and let $\lambda$ be any character of degree
one of $C$. Frobenius reciprocity, multiplicativity on direct sums
and induction of completed factors give
\[
 \langle\Theta|_C,\lambda\rangle_C
 =\delta\,\mathbf1_{\lambda=1}
    +\ord_z\Lambda(s,\Ind_C^G\lambda)
 =\delta\,\mathbf1_{\lambda=1}
    +\ord_z\Lambda(s,\lambda;L^C),
\]
where the last function is over the fixed field $L^C$.
For $\lambda\ne1$ it is entire by Hecke's theorem
\cite[(3.5.5), p.~16]{TateNT}, since a nontrivial finite-order
character cannot be a power of the idele norm. For $\lambda=1$
the completed Dedekind zeta function has only simple poles at
$0,1$ by the pole at $1$ and the functional equation
\cite[Chapter VI, Corollary 2.12, p.~191]{CFT},
\cite[\S3.1 and Theorem 3.1, pp.~5--6]{Thorner}.
Thus every displayed multiplicity is nonnegative.

Taking $C=\{1\}$ gives $\Theta(1)=\delta+\ord_z\Lambda(s,1_L)$.
Taking $C=\langle g\rangle$ shows $|\Theta(g)|\le\Theta(1)$,
since every irreducible character of $C$ is a line of modulus one.
At $0,1$ this forces $\Theta=0$, so each nontrivial irreducible has
order zero. Elsewhere character orthogonality gives
\[
 \sum_\rho |\ord_z\Lambda(s,\rho)|^2
 = |G|^{-1}\sum_{g\in G}|\Theta(g)|^2\le\Theta(1)^2.
\]
This proves the assertions, allowing cancellation among the Artin
factors of the regular representation.
\end{proof}

\begin{proposition}\label{prop:rhclause}
Let $f$ be a newform as in (C3), holomorphic of weight $k=w+1\ge1$ or Maass
of parameter $t\in\R$ (then $k=0$), of level $N$ and character $\chi$. Let
$\pi$ be its cuspidal representation (Theorem~\ref{thm:fricke}(5)).
\begin{enumerate}
\item Suppose $\pi\cong\pi\otimes\omega$ for a quadratic idele class
character $\omega$ of $\Q$, and let $K$ be the quadratic field of $\omega$.
Then there is a unitary quasi-character $\psi$ of $C_K$ that does not
factor through $N_{K/\Q}$ such that $\pi_v\cong\pi(\tau_v)$ at every place
$v$ of $\Q$, where $\tau=\Ind_{W_K}^{W_\Q}\psi$. In particular
\[
 L(s,\pi_p)=\prod_{w\mid p}L(s,\psi_w)\quad\text{for every prime }p,
 \qquad
 L(s,\pi_\infty)=\prod_{w\mid\infty}L(s,\psi_w),
\]
and $\Lambda(s,\pi)=N^{s/2}\Lambda(s,\psi)$ on $\C$. Hence $\Lambda(s,\pi)$
and $\Lambda(s,\psi)$ have the same zeros with multiplicities; the zeros of
$\Lambda(s,\pi)$ in $0<\Re s<1$ are exactly the zeros of the Hecke
$L$-function $L(s,\psi)$ there; and the Riemann hypothesis assertion of (C3)
for $f$ is equivalent to RH for $\psi$, a $\GL_1$ statement over $K$.
\item Suppose in addition that $k=1$, or that $f$ is a Maass form with
$t=0$. Then $\psi$ has finite order; let $M/K$ be the cyclic extension cut
out by $\psi$. Every zero of $\Lambda(s,\pi)$ is a zero of
$\Lambda(s,1_M)$ of at least the same order, and the Riemann hypothesis
assertion of (C3) for $f$ follows from the Riemann hypothesis for $\zeta_M$.
\end{enumerate}
\end{proposition}

\begin{proof}
\proofstep{(1) A dihedral partner at almost all places}
By class field theory
$\omega$ is the character of $C_\Q$ trivial on $N_{K/\Q}C_K$, and
$\omega\neq1$. By Theorem~\ref{thm:fricke}(5), $\pi$ is cuspidal. Let $\Pi$ be
its base change to $K$ \cite[Ch.~2, property A, p.~13]{BC}. By
\cite[Ch.~2, property C, p.~13]{BC} the cuspidal representations lifting to
$\Pi$ are exactly $\pi$ and $\omega\otimes\pi$, and there are $\ell=2$ of them
unless $\pi=\pi(\tau)$ for a two-dimensional representation $\tau$ of $W_{K/\Q}$
induced from a quasi-character $\theta$ of $C_K=K^\times\backslash\A_K^\times$, in
which case there is one. Since $\pi\cong\omega\otimes\pi$ there is only one,
so $\pi=\pi(\tau)$ with $\tau=\Ind_{W_K}^{W_\Q}\theta$. We use this only in the
weak sense $\pi_p\cong\pi(\tau_p)$ for almost all $p$
\cite[Ch.~3, p.~15]{BC}. Here, as in \cite[pp.~257--258]{JL}, $\pi(\tau_v)$
is the unique irreducible admissible representation with central character
$\det\tau_v$ whose $L$- and $\varepsilon$-factors of all twists by
quasi-characters are those of $\tau_v$; it exists at every place $v$
\cite[p.~258]{JL}, and $\pi(\tau_v\otimes\mu_v)=\pi(\tau_v)\otimes\mu_v$.

\proofstep{Unitarity}
The positive character $|\theta|$ of $C_K$ is trivial on
the compact kernel $C_K^1$ of the norm, and $C_K/C_K^1\cong\R_{>0}$
\cite[(1.4.6), p.~7]{TateNT}; so $|\theta|=|\cdot|_K^r$ with $r\in\R$. Put
$\psi=\theta|\cdot|_K^{-r}$. Since $|\cdot|_K=|\cdot|_\Q\circ N_{K/\Q}$,
$\tau=(\Ind\psi)\otimes|\cdot|_\Q^{r}$ \cite[p.~259]{JL}, so
$\det\tau=(\det\Ind\psi)\,|\cdot|_\Q^{2r}$, and $\det\Ind\psi$ is unitary
because $\Ind\psi$ is a unitary representation. At almost all $p$ the central
character of $\pi_p\cong\pi(\tau_p)$ is $\det\tau_p$; it is also the
$p$-component of the finite-order central character of $\pi$, hence unitary.
Evaluating at $p$ gives $|p^{-2r}|=1$, so $r=0$ and $\theta=\psi$ is
unitary.

\proofstep{$\psi$ does not factor through the norm}
If $\psi=\mu\circ N_{K/\Q}$,
then $\mu$ is unitary (as above, $|\mu|=|\cdot|_\Q^{r'}$ and
$|\cdot|_K^{r'}=1$), and $\tau=\mu\otimes\Ind_{W_K}^{W_\Q}1=\mu\oplus\mu\omega$.
Then $\pi_p\cong\pi(\tau_p)=\pi(\mu_p,\mu_p\omega_p)$ at almost all $p$
\cite[p.~258]{JL}, so $\pi$ has the Satake parameters of the isobaric sum
$\mu\boxplus\mu\omega$ at almost all $p$. This contradicts the uniqueness
assertion in the proof of Theorem~\ref{thm:fricke}(5).

\proofstep{All places}
Since $\psi$ does not factor through the norm,
$\pi':=\bigotimes_v\pi(\tau_v)$ is a cuspidal automorphic representation
\cite[Proposition 12.1, p.~259]{JL}. It agrees with $\pi$ at almost all $p$,
hence $\pi\cong\pi'$ by \cite[Ch.~3, Lemma 3.1, p.~15]{BC}. Thus
$\pi_v\cong\pi(\tau_v)$ and $L(s,\pi_v)=L(s,\tau_v)$ at \emph{every} place $v$.

\proofstep{Local factors}
At every place $v$ of $\Q$,
$\tau_v\cong\bigoplus_{w\mid v}\Ind_{W_{K_w}}^{W_{\Q_v}}\psi_w$
\cite[(2.3.5), p.~12]{TateNT}, so local additivity and inductivity
\cite[\S3.3, p.~14]{TateNT} give $L(s,\pi_v)=L(s,\tau_v)=\prod_{w\mid v}L(s,\psi_w)$.
This is the displayed identity, at every prime $p$ and at $\infty$. By
Theorem~\ref{thm:fricke}(5), $\Lambda(s,\pi)=N^{s/2}\prod_vL(s,\pi_v)$, with
the local factors of \cite{JL} (they are used as such in the root number
computation in its proof);
hence $\Lambda(s,\pi)=N^{s/2}\Lambda(s,\psi)$, first for $\Re s$ large and
then on $\C$. Since $N^{s/2}$ has no zeros, the two functions have the same
zeros with multiplicities.

\proofstep{The strip and the equivalence}
Each archimedean factor is
$L(s,\psi_w)=\Gamma_\R(s+\mu)$ or $\Gamma_\C(s+\mu)$ with $\Re\mu\ge0$, since
$\psi_w$ is unitary \cite[\S3.1, pp.~12--13]{TateNT}. These factors have no
zeros and no poles in $\Re s>0$. So in $0<\Re s<1$ the zeros of
$\Lambda(s,\pi)$ are those of $L(s,\psi)=\prod_{w\nmid\infty}L(s,\psi_w)$. The
statement ``every zero of $\Lambda(s,\pi)$ lies on $\Re s=1/2$'' is the same
statement for $\Lambda(s,\psi)$, which is RH for $\psi$ by definition.

\proofstep{(2) Archimedean type}
By Theorem~\ref{thm:fricke}(4),(5),
$L(s,\pi_\infty)=\Gamma_\R(s)\Gamma_\R(s+1)$ if $k=1$ and
$L(s,\pi_\infty)=\Gamma_\R(s+e)^2$ if $f$ is a Maass form with $t=0$ (these
are the factors of the representations $I(1,\sgn)$ and $I(\sgn^e,\sgn^e)$ of
type \eqref{eq:infty}; compare Lemma~\ref{lem:arch}). In a product
$\prod_i\Gamma_\R(s+\mu_i)$,
$\#\{i:\mu_i=\mu\}$ is the pole order at $-\mu$ minus that at $-\mu+2$, so the multiset of shifts is
determined by the product, as in Subsection~\ref{ssec:infinite}. We compare
with $\prod_{w\mid\infty}L(s,\psi_w)$ from (1), using
\cite[\S3.1, pp.~12--13]{TateNT}.

If $K$ is real, $\infty$ splits into $w_1,w_2$ with $K_{w_i}=\R$ and
$\psi_{w_i}=\sgn^{a_i}|\cdot|^{u_i}$, $a_i\in\{0,1\}$, $u_i\in i\R$; then
$L(s,\psi_{w_i})=\Gamma_\R(s+a_i+u_i)$. The shifts $\{a_1+u_1,a_2+u_2\}$
equal $\{0,1\}$ or $\{e,e\}$, which are real, so $u_1=u_2=0$ and
$\psi_{w_i}=\sgn^{a_i}$ is trivial on $\R_{>0}$.

If $K$ is imaginary, there is one complex place $w$, and
$\psi_w(z)=z^{-n}|z|^{2s_0}$ or $\bar z^{-n}|z|^{2s_0}$ with $n\ge0$; it is
unitary exactly when $2\Re s_0=n$. Then
$L(s,\psi_w)=\Gamma_\C(s+s_0)=\Gamma_\R(s+s_0)\Gamma_\R(s+s_0+1)$. The shifts
$\{s_0,s_0+1\}$ cannot be $\{e,e\}$, so $k=1$ and $\{s_0,s_0+1\}=\{0,1\}$.
Thus $s_0=0$, then $n=0$, and $\psi_w=1$ on $\C^\times$.

In both cases $\psi_\infty=\prod_{w\mid\infty}\psi_w$ is trivial on the
identity component $K_\infty^{\times,0}$ of $K_\infty^\times=(K\otimes\R)^\times$.

\proofstep{Finite order}
View $\psi$ as a character of $\A_K^\times$ trivial on
$K^\times K_\infty^{\times,0}$. Its restriction to the profinite group
$\widehat\OO_K^\times=\prod_{w\nmid\infty}\OO_w^\times$ is continuous and unitary.
The open set $\{|z-1|<1\}$ of $\C^\times$ contains no nontrivial subgroup, and
the open subgroups of $\widehat\OO_K^\times$ form a basis of neighbourhoods of
$1$; so $\psi$ is trivial on an open subgroup $V$ of $\widehat\OO_K^\times$,
which has finite index by compactness. Hence $\psi$ is trivial on
$H=K^\times K_\infty^{\times,0}V$. This subgroup has finite index in
$\A_K^\times$: $K_\infty^{\times,0}V$ has index at most $2^{r_1}[\widehat\OO_K^\times:V]$
in $K_\infty^\times\widehat\OO_K^\times$, and
$\A_K^\times/K^\times K_\infty^\times\widehat\OO_K^\times$ is the class group of $K$,
which is finite \cite[Theorem 4.4, p.~70]{ANT}. So $\psi$ has finite order. (Equivalently: $\psi$
is a unitary character of the compact quotient of $C_K$ by the closure of the
image of $K_\infty^{\times,0}$, which is profinite
\cite[(1.4.4), pp.~6--7]{TateNT}.)

\proofstep{The field $M$}
Through $W_K\to W_K^{\mathrm{ab}}\cong C_K$, $\psi$ is a
character of $W_K$ with finite image. Its kernel is open of finite index,
hence equals $W_M$ for a finite extension $M/K$
\cite[(1.4.5), p.~7]{TateNT}. It is normal, so $M/K$ is Galois with group
$W_K/W_M$, cyclic of order the order of $\psi$, and $\psi$ is a faithful
character of $\Gal(M/K)$.

\proofstep{Conclusion}
Lemma~\ref{lem:rhfactor}, with $E=K$, $L=M$ and
$\rho_0=\psi$ (nontrivial, since $\psi$ does not factor through the norm),
shows that every zero of $\Lambda(s,\psi)$ is a zero of $\Lambda(s,1_M)$ of
at least the same order, and that RH for $\zeta_M$ implies RH for $\psi$. By
(1), the zeros of $\Lambda(s,\pi)$ are those of $\Lambda(s,\psi)$, and RH for
$\psi$ is the assertion of (C3) for $f$.
\end{proof}

\paragraph{Related results on zeros.}
For the Riemann zeta function and Dirichlet $L$-functions see
\cite{LRiem,LDir}, respectively. For Dedekind zeta functions of
totally real and CM fields see \cite[Corollary~1.2 and Theorem~1.4]{AxCM}
and \cite[Theorem~1.1]{LReal}. For general number fields see
\cite[Theorem~1.1]{OADed} and \cite{LDed,ScottZ}.
Abelian factorization connects this last case with finite-order Hecke
characters \cite[Hexagon v3, Corollary~21.9]{LDed}.
For approaches using Frobenius correlations and trace comparison see
\cite{LFrob,LMas}. For a finite Galois extension $L/\Q$, Scott
\cite[Theorem~11.1]{ScottF} expresses the difference between the diagonal
and the signed correlation under holomorphy of the nontrivial irreducible
Artin functions of $L/\Q$. RH for $\zeta_L$ makes each term nonnegative. For Artin functions see also
\cite{ChenArt,Liu,OAI}, and for algebraic Weil parameters see \cite{GW}.
These comparisons concern special classes of $L$-functions. For a
general cuspidal lift in (C3) we apply the case $F=\Q$ of Statement~\ref{hyp:RH}, that is, (RH) of \cite[Theorem~51.774]{CompGR}.

\paragraph{The $\GL_1$ case.} The Riemann hypothesis for unitary Hecke
$L$-functions (in particular for zeta and for Dedekind zeta functions) is
the conclusion of the theorem “Localized counts and zeros” in
\cite{LiuFR} under the finite rational inequality for planar tensors,
or in \cite{LiuRHv1} under the planar spectral functionals and two-error
bound of \cite[Theorem~1.1]{OATensor}. Applying Proposition~\ref{prop:rhclause} with either implication under its stated premise gives
the assertion on zeros in (C3) for every dihedral $\pi$: in part (1) through
$L(s,\psi)$, and in part (2) also through $\zeta_M$. For
$\pi$ without a dihedral or finite-image description, for instance $\Delta$, the assertion is the generalized
Riemann hypothesis for a cuspidal $\GL_2$ $L$-function, which
\cite{LiuFR} does not address.

\paragraph{Remarks.} (i) In (2), $M/K$ is abelian and $\zeta_M=\prod_{j}L(s,\psi^j)$, but the
implication uses only the Riemann hypothesis for the single Dedekind zeta
function $\zeta_M$. For $t=0$ the proof shows that $K$ is real quadratic.
In case (1) with $t\neq0$, or with $k\ge2$, $\psi_\infty$ is nontrivial on
$K_\infty^{\times,0}$ (by the same comparison of shifts, now with the
shifts $e\pm it$, resp.\ $(k-1)/2,(k+1)/2$), so $\psi$ has infinite order, and the assertion is GRH for a Hecke
Gr\"o{\ss}encharakter of infinite order; Lemma~\ref{lem:rhfactor} does not apply to it.

(ii) \emph{Outside (1).} If $\pi\not\cong\pi\otimes\omega$ for every quadratic
$\omega$, the assertion is GRH for the cuspidal $\GL_2$ $L$-function
$\Lambda(s,\pi)$. A finite-image match still permits the reduction
in (iii) below. The absence of a quadratic self-twist holds for every newform of level $N=1$, for example $\Delta$ and the
Maass cusp forms for $\SL_2(\Z)$. Indeed, if $N=1$ then every $\pi_p$ is
unramified with $L(s,\pi_p)^{-1}=1-b_pp^{-s}+p^{-2s}\neq1$; if
$\pi\cong\pi\otimes\omega$ with $\omega_p$ ramified, write
$\pi_p=\pi(\mu_1,\mu_2)$ with $\mu_i$ unramified; then
$\pi_p\otimes\omega_p=\pi(\mu_1\omega_p,\mu_2\omega_p)$ (twist the induced
model), whose $L$-factor is $L(s,\mu_1\omega_p)L(s,\mu_2\omega_p)=1$
\cite[Proposition 3.5, p.~68]{JL}, \cite[(3.1.3), p.~13]{TateNT}, while
$L(s,\pi_p)\neq1$, a contradiction since $\pi_p\cong\pi_p\otimes\omega_p$. So $\omega$ would be unramified at
every prime and would cut out a quadratic extension of $\Q$ unramified at
every prime, which does not exist \cite[Theorem 4.9, p.~72]{ANT}.

(iii) \emph{Artin type with a match.} Suppose $t=0$ or $k=1$ and that $f$
has a match $r$ as in (C3), with image $G$; let $L$ be the field cut out by
$r$, so $\Gal(L/\Q)\cong G$ and $r$ is a nontrivial irreducible
representation of $\Gal(L/\Q)$. By Proposition~\ref{prop:lfn},
$L(s,\pi_p)=L(s,r_p)$ at every $p$ and $L(s,\pi_\infty)=L(s,r_\infty)$, so
$\Lambda(s,\pi)=N^{s/2}\Lambda(s,r)$. Applying
Lemma~\ref{lem:rhfactor} with $E=\Q$ and $\rho_0=r$ shows that
RH for $\zeta_L$ implies the assertion of (C3) for $f$.

Applying
Theorem~1.1 of \cite{CompAH} to $r$ itself gives this assertion directly.
Its Euler factors use arithmetic Frobenius on inertia invariants.
At infinity the dimensions of the two conjugation eigenspaces give
the multiplicities of $\Gamma_\R(s)$ and $\Gamma_\R(s+1)$, and the
conductor exponential is zero-free. This applies even
when the projective image is $A_4$, $S_4$ or $A_5$. This uses no
holomorphy conjecture for the other irreducibles of $G$. Indeed,
even without RH, a zero of $\Lambda(s,\pi)$ of order $m$ forces
a zero of the completed zeta function of $L$ of order at least $m$.
If $r\not\cong r^\vee$ and the zero is real, the same order occurs
for $r^\vee$ by complex conjugation of the Euler and gamma factors,
so \eqref{eq:rhreg} improves the lower bound to
$\lceil\sqrt{2}\,m\rceil$.

\paperpart{Criteria for a match from Hecke traces}\label{part:traces}
\section{A split-prime construction}\label{sec:split}
\sectionopening{In this section, we compute prime means of traces (Subsection~\ref{ssec:primemeans}), descend matches along cyclic extensions of prime degree and prove Theorem~\ref{thm:split} (Subsection~\ref{ssec:descent}), characterize abelian restriction by a second moment (Proposition~\ref{prop:split2}), and prove the density criterion Theorem~\ref{thm:interval} with Corollary~\ref{cor:gapdensity} and the examples of Proposition~\ref{prop:endpoints} (Subsection~\ref{ssec:density}).}

\subsection{Prime means}\label{ssec:primemeans}
\sectionopening{In this subsection, we define the prime mean ${\cal M}_F$ and compute in Lemma~\ref{lem:means} the first and second means of cuspidal traces and the means of Hecke characters and Frobenius class functions; these are used throughout Sections~\ref{sec:split} and~\ref{sec:rank}.}

Write $L_\sigma=\log(1/(\sigma-1))$ for $1<\sigma<2$. For scalar
prime data $u_v$ use the notation
\[
 {\cal M}_F(u)=\lim_{\sigma\downarrow1}
       L_\sigma^{-1}\sum_v u_v q_v^{-\sigma}
\]
when it exists. Finitely many excluded primes are understood.

\begin{lemma}\label{lem:means}
For a unitary cuspidal $\GL_2$ representation $\tau$ write
$b_v(\tau)$ for its normalized trace. For any unitary Hecke
character $\eta$, in particular any of finite order,
\[
 {\cal M}_F\big(b_v(\tau)\overline{\eta_v(\varpi_v)}\big)=0,
 \qquad {\cal M}_F\big(|b_v(\tau)|^2\big)=1.
\]
The mean of a unitary Hecke character is one for the trivial character
and zero otherwise. For a finite Galois extension with group $H$ and
a class function $u$ the mean of $u(\Frob_v)$ is
$|H|^{-1}\sum_{x\in H}u(x)$.
\end{lemma}
\begin{proof}
\proofstep{Analytic ingredients}
The first two assertions use only absolute convergence, nonvanishing and the order of the pole at $s=1$, not a zero estimate inside the critical strip.
For unitary cuspidal representations over number fields, the standard
and Rankin--Selberg products converge absolutely in $\Re s>1$
and are nonvanishing at $1$ when regular
\cite[p.~1 and \S\S3.1--3.2]{Thorner}. We use only these general
preliminaries. The pole of $L(s,\tau\times\widetilde\tau)$ at $1$
is simple \cite{JS81},
\cite[\S3.2]{Thorner}. The standard function of
$\tau\otimes\overline\eta$ is entire
\cite[Theorem 11.1]{JL}, as twisting preserves cuspidality.
For the Hecke functions the only pole at $1$ occurs for the trivial
character, and it is simple. A norm twist shifts the argument as
in \cite[p.~5]{Thorner}. At every finite place the local factors
removed are regular and nonzero there by the bounds
\cite[(3.2), (3.4)]{Thorner}.

\proofstep{Logarithms}
Take logarithms starting in the region of absolute convergence.
At a good prime the first coefficients are $b_v(\tau)\overline{\eta_v}$
and $|b_v(\tau)|^2$ since the contragredient is the complex conjugate.
Use the bound $|\alpha_i|\le q_v^\theta$ for the two
roots with $\theta=1/9$, admissible at every unramified place over
every number field \cite[\S1, p.~178]{KS4}; any $\theta<1/4$ suffices here.
The terms of orders $j\ge2$ for either series are bounded in total
as $\sigma\downarrow1$ by
\[
 4\sum_v\sum_{j\ge2} q_v^{-j(1-2\theta)}
 \ \ll_\theta\ \sum_v q_v^{-2(1-2\theta)}<\infty.
\]
The same argument for characters takes $\theta=0$. Absolute
convergence of the first trace sums also follows by Cauchy--Schwarz
from the second moment series and $\sum q_v^{-\sigma}$. A pole of
order $d$ contributes $dL_\sigma+O(1)$ to the logarithm along this
segment. This proves the first assertions.

\proofstep{Frobenius classes}
Chebotarev's theorem \cite[Theorem 8.31]{ANT} gives the proportions of
conjugacy classes. It holds unconditionally with natural density for a
fixed finite Galois extension: the unconditional form
\cite[Theorem 1.3, pp.~4--5 of the linked version]{LO} has, for fixed
fields, a size condition met by all large $x$ and an exceptional-zero
term $O(x^{\beta_0})$ with $\beta_0<1$.

Natural proportions persist with
weights $q_v^{-\sigma}$ by partial summation. For a centered counting function bounded by $\epsilon$
times the total count above $X$, the weighted error is at most
$O_X(1)+\epsilon\sum_v q_v^{-\sigma}$. The trivial character case
supplies the denominator. Let $\epsilon$ decrease to zero.
\end{proof}

\subsection{Descending from a sum of characters}\label{ssec:descent}
\sectionopening{In this subsection, we separate pairs of Hecke characters from cuspidal representations by their traces (Lemma~\ref{lem:paircusp}), descend matches along cyclic extensions of prime degree (Lemma~\ref{lem:descent}), and prove Theorem~\ref{thm:split}.}

A \emph{pair} is an unordered sum $\eta_1\boxplus\eta_2$ of unitary
Hecke characters, with their uniformizer values as good roots.
Repetitions are allowed. It corresponds to a sum of finite Galois
characters when the summands correspond by global reciprocity
\cite[Ch.~V, Theorems 5.3 and 5.5]{CFT}, with uniformizers mapping to
arithmetic Frobenius. Restriction of finite characters corresponds
to composition with the idele norm. At good places both raise a
Frobenius value to the residue degree, and Lemma~\ref{lem:means}
distinguishes two unequal unitary characters by the mean of their
quotient.

We use two global theorems in this section.
\begin{itemize}
\item For a cyclic extension $L/K$ of prime degree, base change sends
a unitary cusp representation to a unitary cusp representation or a
pair, and a pair to the pair of norm pullbacks. The good roots are
raised to the residue degree. Two representations with the same
base change, one of which is cuspidal, are both cuspidal and differ
by a character of $\Gal(L/K)$.
See \cite[Ch.~1, pp.~4--5, and Ch.~2, properties A--F, p.~13]{BC}
and \cite[p.~6]{MR}. For the root formula the unramified Weil group
generator over $L$ maps to the residue-degree power over $K$.
\item The Langlands--Tunnell theorem (as usual, the name includes the
dihedral case, due to Hecke and to automorphic induction) supplies a cuspidal partner
for every irreducible two-dimensional complex Artin representation
of solvable image over a number field
\cite[p.~2]{Rama}; the primary sources are
\cite{BC} for the tetrahedral case and \cite{Tunnell} for the octahedral
case. We use only equality
at almost all places. No parity assumption occurs in these results.
\end{itemize}

\begin{lemma}\label{lem:paircusp}
\begin{enumerate}
\item A pair and a unitary cuspidal representation do not have the same
traces at almost all places. In particular, a two-dimensional Artin
representation with the traces of a unitary cuspidal representation at
almost all places is irreducible.
\item The good traces of a pair determine the multiplicity of each of its
characters.
\item Two cuspidal representations with the same good roots are
isomorphic. Hence, for a cyclic extension $L/K$ of prime degree, the
good roots of a cuspidal representation or pair $\Pi$ over $K$ determine
its base change to $L$, whose central character is the norm pullback of
that of $\Pi$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (1), twist by the inverse of one of the characters in the pair and take
the first mean of Lemma~\ref{lem:means}. The answer is one or two for the pair and zero for
the cuspidal representation, since the unitary twist is again cuspidal.
The same comparison gives (2). For (3), by (1) the good roots determine whether the base change is cuspidal or a pair; in the second case (2) determines it, and in the first use strong multiplicity one
\cite[Theorem 10.26]{Getz}; the central character is identified by
comparing products of roots.
\end{proof}

\begin{lemma}\label{lem:descent}
Let $L/K$ be cyclic of prime degree $p$ and let $\Pi$ over $K$ be
cuspidal or a pair. Suppose its base change corresponds to a
two-dimensional Artin representation $s$ of $G_L$ of solvable image,
irreducible exactly when the base change is cuspidal. Then $\Pi$
corresponds to an Artin representation of solvable image restricting
to $s$, irreducible exactly when $\Pi$ is cuspidal (a sum of two
finite characters when $\Pi$ is a pair).
\end{lemma}
\begin{proof}
\proofstep{Pairs}
For a pair $\eta_1\boxplus\eta_2$, Lemma~\ref{lem:paircusp}(2) shows that
$\{\eta_1\circ N,\eta_2\circ N\}$ is the pair of characters of $s$, so
each $\eta_i$ has finite order on the norm subgroup.
The quotient of the idele class group by that subgroup has order $p$
by global reciprocity \cite[Ch.~V, Theorems 5.3 and 5.5]{CFT}. Thus both characters have finite order and give
the desired extension.

\proofstep{Invariance of $s$}
Suppose $\Pi$ cuspidal. For a lift $\gamma\in G_K$ of a generator
of $\Gal(L/K)$, the conjugate of $s$ by $\gamma$ has the same
character as $s$. Indeed the good roots upstairs are constant on
places over the same place downstairs. Apply Chebotarev's theorem
\cite[Theorem 8.31]{ANT} to a
common finite quotient for $s$ and its conjugate. Thus the two
representations are isomorphic.

\proofstep{Extension of $s$}
If $s$ is irreducible choose an invertible $A$ with
$A s(g)A^{-1}=s(\gamma g\gamma^{-1})$ for $g\in G_L$.
Then $s(\gamma^p)^{-1}A^p$ commutes with $s$ and is scalar, since
any eigenspace is invariant. Rescale $A$ by a $p$th root so that
$A^p=s(\gamma^p)$. Sending $\gamma$ to $A$ now extends $s$ to
$r_0$ on $G_K$. The relations just verified reduce every product
to its unique coset form $g\gamma^j$, $0\le j<p$. This defines a
continuous representation since $G_L$ is open. Its image is finite
and solvable since $s(G_L)$ is a finite solvable normal subgroup
with cyclic quotient. It remains irreducible upon extension.

If $s$ is a sum of characters, conjugation permutes the summands.
If both are invariant, the same scalar-root construction extends
them individually, including the repeated-character case. Their
pair would lift to the same base change as $\Pi$, contradicting
the cuspidal fibre assertion.

Otherwise $p=2$ and the two distinct
characters are interchanged. Induce either one to $G_K$ to obtain
$r_0$. Its restriction is the sum of the two characters by the
two cosets. Any invariant line would be one of the two character
lines, which $\gamma$ interchanges. Hence $r_0$ is irreducible,
and its image is again finite and solvable.

\proofstep{Comparison with $\Pi$}
In both irreducible cases let $\Pi_0$ correspond to $r_0$ by
Langlands--Tunnell. Its base change has the same good roots as
that of $\Pi$ by restriction of Frobenius, hence agrees with it.
Thus $\Pi=\Pi_0\otimes\nu$ for a character $\nu$ of $\Gal(L/K)$.
Twisting $r_0$ by $\nu$ gives the required match and leaves its
restriction unchanged.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:split}]
\proofstep{The mean as a mean over $E$}
Refine a solvable series of $\Gal(E/F)$ to factors cyclic of prime
order by refining its abelian quotients. The corresponding field
tower permits successive base changes. Write $\Pi_E$ for the result.
At good places $w\mid v$ its trace is the sum of the two roots to
the power $f(w/v)$. Outside a finite set, either $v$ splits completely
and there are $h$ copies of $b_v$, or every $f(w/v)\ge2$, by
normality. The latter contributions are bounded in absolute total
for $\sigma>1$ by $2h\sum_v q_v^{-2(1-\theta)}$, with $\theta$ as
in Lemma~\ref{lem:means}. Hence $B_E(\pi)$ is the first mean over
$E$ for $\Pi_E$. It exists and counts trivial characters in a pair,
with value zero in the cuspidal case.

\proofstep{Descent}
If the mean is positive the pair has a trivial summand and its other
summand is the norm pullback of $\omega$, of finite order. Descend
by Lemma~\ref{lem:descent} along the tower. A positive mean gives an irreducible
match $r$ for $\pi$ with a nonzero $G_E$-fixed vector. The entire
fixed space is $G_F$-stable by normality, so $r$ factors through
$\Gal(E/F)$. Then $r|_{G_E}$ is trivial, so the value $1$ cannot occur and the mean
is $2$.

Conversely for such an $r$ the split traces equal two
at good places. Chebotarev's theorem \cite[Theorem 8.31]{ANT} and the factor $h$ give $B_E(\pi)=2$.
The existence assertion for irreducible representations of the
group is Langlands--Tunnell.
\end{proof}

\subsection{A criterion for abelian restriction}\label{ssec:abelres}
\sectionopening{In this subsection, we show in Proposition~\ref{prop:split2} that the second moment over the primes split in $E$ characterizes matches $r$ with $r(G_E)$ abelian, and deduce in Corollary~\ref{cor:selftwist} that a quadratic self-twist gives a solvable match.}

The second moment determines a weaker splitting condition than the
first mean of Theorem~\ref{thm:split}. This
distinction matters when the projective kernel is smaller in
index than the kernel of the representation.

\begin{proposition}\label{prop:split2}
Suppose \eqref{eq:infty} holds. For $E/F$ finite solvable Galois
define
\[
 C_E(\pi)=\lim_{\sigma\downarrow1}
 \frac{[E:F]}{L_\sigma}
 \sum_{v\ \mathrm{split\ completely\ in}\ E}
        |b_v|^2 q_v^{-\sigma}
\]
omitting the bad primes. Its only possible values are $1,2,4$.
It exceeds one exactly when there is a match $r$ such that
$r(G_E)$ is abelian. It is four exactly when that subgroup is
scalar.
\end{proposition}
\begin{proof}
Repeat the base change in the proof of Theorem~\ref{thm:split}.
For the squared modulus the estimate on the nonsplit primes is now
$4[E:F]\sum_v q_v^{-2(1-2\theta)}<\infty$. The limit is the
second moment on $E$, which equals one for a cusp. For a pair
$\eta_1,\eta_2$ expand the squared modulus to get two plus the
means of $\eta_1/\eta_2$ and its inverse. This gives two for
distinct characters and four for equal ones.

\proofstep{Finite order}
If a pair occurs, both characters have finite order. Indeed the
lift of the infinite factors in \eqref{eq:infty} is again of this
type. At a split place nothing changes. For $\C/\R$ each inducing
sign composed with the norm is trivial, and the resulting
$I(1,1)$ is irreducible. This is the principal-series lifting in
\cite[Ch.~7, Corollary 7.3 and the paragraph following it, p.~63]{BC}.
For the pair, uniqueness of the inducing characters up to permutation
in \cite[Theorems 5.11 and 6.2]{JL} now gives triviality on each
connected infinite multiplicative group.

Such a continuous
idele class character kills an open subgroup of
$\prod_{v<\infty}\mathcal O_v^\times$, since this profinite
group has an open subgroup mapping into a small neighbourhood
of $1$ in $\C^\times$ containing no nontrivial subgroup.
Its kernel is therefore open. The connected infinite centre
covers the positive norm quotient, so the character has the
same image on the compact norm-one idele class group
\cite[Ch.~V, 4.4 and pp.~171--172]{CFT} as on the whole
group. The open kernel makes that image finite. Descending by
Lemma~\ref{lem:descent} produces an irreducible match whose
restriction is this sum of characters.

\proofstep{The converse}
Conversely if a match restricts to an abelian image, the restriction
splits into characters by simultaneous unitary diagonalization.
The base change has the same good roots as their pair by the
Frobenius power formula. Hence it is that pair, with identical
characters exactly in the scalar case.
\end{proof}

\begin{corollary}\label{cor:selftwist}
Suppose \eqref{eq:infty} holds and $\pi\simeq\pi\otimes\eta$ for a
nontrivial quadratic character $\eta$, with quadratic field $K$. Then
$C_K(\pi)=2$, and $\pi$ has a solvable match $r$ with $r(G_K)$ abelian.
\end{corollary}

\begin{proof}
The trace vanishes wherever $\eta_v(\varpi_v)=-1$. Hence
\[
C_K(\pi)=2\,{\cal M}_F\big(|b_v|^2\big)=2
\]
by Lemma~\ref{lem:means}. Proposition~\ref{prop:split2} gives a match
$r$ with $r(G_K)$ abelian of index at most two in the image, which is
therefore solvable.
\end{proof}

\subsection{A density criterion without a prescribed extension}\label{ssec:density}
\sectionopening{In this subsection, we prove Theorem~\ref{thm:interval}, which produces a solvable match when $1<|b_v|<2$ has lower density below $1/6$, using the moments \eqref{eq:Catalan} of the symmetric powers; Corollary~\ref{cor:gapdensity} shows that the density is zero or at least $1/6$, and Proposition~\ref{prop:endpoints} realizes both values in weight zero over $\Q$.}

For a rational Maass newform Sarnak proved that integer coefficients
force an even Artin representation \cite[theorem on p.~123]{Sarnak}.
We multiply the degree-six polynomial of S.~D. Miller recorded in
\cite[Remark 1, p.~124]{Sarnak} by $|b_v|^2+3$. The resulting
degree-eight criterion uses symmetric powers through the fourth. It
permits exceptional primes of positive density. The infinite
parameters follow from the conclusion.

For a set of finite places write
\[
 \underline\delta(S)=\liminf_{\sigma\downarrow1}
            \frac{1}{L_\sigma}\sum_{v\in S}q_v^{-\sigma}.
\]

\begin{theorem}\label{thm:interval}
Let $\pi$ be unitary cuspidal with finite order central character
over any number field. If
\[
   \underline\delta\{v:1<|b_v|<2\}<1/6 ,
\]
then $\pi$ has a match with solvable image. In particular this
holds if $|b_v|$ is an integer almost everywhere. Neither
\eqref{eq:infty} nor any bound of two on the traces is assumed.
\end{theorem}
\begin{proof}
Write $x_v=|b_v|^2$. The polynomial
\[
 D(x)=x(x-1)(4-x)(x+3)=36-(x-3)^2(x+2)^2
\]
satisfies $D(x)\le36\mathbf1_{(1,4)}(x)$ for $x\ge0$.
In the absence of a solvable match we will prove
\begin{equation}\label{eq:Dlower}
 \liminf_{\sigma\downarrow1}\frac{1}{L_\sigma}
     \sum_v D(x_v)q_v^{-\sigma}\ge6 .
\end{equation}

\proofstep{Counting all powers}
At each good $v$ with roots $\alpha_v,\beta_v$ and each $k\ge1$ put
\[
 t=\alpha_v^k+\beta_v^k,\qquad d=d_v^k,\qquad
 x=x_{v,k}=|t|^2=t^2/d .
\]
The last equality follows from unitarity, which identifies the
conjugate multiset of roots with the inverse multiset. Write
\[
 [u]_F=\lim_{\sigma\downarrow1}\frac1{L_\sigma}
        \sum_v\sum_{k\ge1}\frac{u_{v,k}}{k q_v^{k\sigma}},
 \qquad M_j(F)=[x^j]_F
\]
when the sums converge and the limits exist, with $x^0=1$. We use
the corresponding definitions for base changes.
We can omit any fixed finite set of good primes in the calculations
below. For a cuspidal lift and its dual the local logarithm there
is bounded at one by the local bounds in \cite[(3.2), (3.4)]{Thorner}.
For a pair of unitary characters the traces are bounded by two.

The squared absolute traces of the symmetric powers of orders
zero through four, evaluated on the $k$th powers of the roots, are
\begin{equation}\label{eq:fourmom}
  1,\quad x,\quad (x-1)^2,\quad x(x-2)^2,\quad (x^2-3x+1)^2 .
\end{equation}
Indeed the traces start at $1,t$ and each further term is $t$
times the previous term minus $d$ times its predecessor. This
gives $d(x-1),dt(x-2),d^2(x^2-3x+1)$ and $|d|=1$.

The first polynomial has mean one by the Dedekind zeta pole.
As long as successive symmetric powers are cuspidal their
polynomials have mean one by the simple pole of the Rankin--Selberg
product of each lift with its dual. The lifts have unitary central
character, and twisting by a unitary character preserves the
squared moduli. In particular the second symmetric power may be
replaced by the adjoint. We take logarithms over the good primes
as in Lemma~\ref{lem:means}, with absolute convergence for
$\sigma>1$ and regularity of omitted factors at one
\cite[\S3.2, Theorem 3.1 and (3.4)]{Thorner}. Successive subtraction
of the lower terms proves convergence of the corresponding
$M_j(F)$ and gives
\begin{equation}\label{eq:Catalan}
 (M_0,M_1,M_2,M_3,M_4)=(1,1,2,5,14)
\end{equation}
up to and including the last consecutive cuspidal lift.
For a pair over any field the first moment of $x$ is two or
four: writing $z$ for the ratio of the two unitary characters,
$x=|\eta_1+\eta_2|^2=2+z+\bar z$, and the mean of $z$ is $1$ or $0$ by
Lemma~\ref{lem:means}.
The terms with $k\ge2$ are negligible there by boundedness.

For a cyclic extension $E/F$ of degree $m$, at a good unramified
$v$ of residue degree $f_v$ in $E/F$ (in this proof only; elsewhere
$f_v$ is the absolute degree) there are $m/f_v$ primes above $v$.
The upstairs terms in the power $k/f_v$, when integral, have
the weight $m/(kq_v^{k\sigma})$ in total, and the same $x_{v,k}$
by the base change formula. Thus
\begin{equation}\label{eq:powerbc}
 M_j(E)=m[\mathbf1_{f_v\mid k}\,x^j]_F .
\end{equation}
The equality holds at the level of nonnegative sums before
taking limits, so convergence on either side suffices.

\proofstep{Quadratic self-twists}
If $\pi$ admits a nontrivial self-twist, comparison of central
characters makes it quadratic. Let $K/F$ be the corresponding
extension. On the terms with $f_v\nmid k$ the twist multiplies
$t$ by $-1$, so $x=0$. Hence $M_1(K)=2$ by
\eqref{eq:powerbc}. The base change is a pair $\theta\boxplus\theta^c$
for a Hecke character $\theta$ of $K$; since $|\theta^c|=|\theta|$ and the
product has finite order, both characters are unitary. Write
$\eta_1=\theta$, $\eta_2=\theta^c$.
Their product has finite order by norm pullback. If
$z=\eta_1/\eta_2$ has finite order, each $\eta_i^2$ and hence
each $\eta_i$ has finite order. Lemma~\ref{lem:descent} gives
a solvable match.

Otherwise every nonzero integral power of $z$ has zero mean,
also with the higher powers included since these contribute
$o(1)$. The squared absolute value of the trace of the pair at
a prime power is $2+Z+\bar Z$, where $Z$ denotes the value of
$z$ there. The $j$th power has constant coefficient
$\binom{2j}{j}$ by expanding $Z^{-j}(1+Z)^{2j}$.
Equation~\eqref{eq:powerbc} now gives
\[
 M_j(F)=\tfrac12\binom{2j}{j}\quad(1\le j\le4),
 \qquad [D(x)]_F=-35+2\cdot10+11\cdot3-12=6 .
\]
In particular a cusp with a quadratic self-twist and no solvable
match has $M_2=3$.

\proofstep{The cyclic cubic exception}
Assume there is no quadratic self-twist. Then
$\operatorname{Ad}(\pi)$ is cuspidal by the Gelbart--Jacquet
criterion in \cite[paragraph preceding Theorem 6.1, p.~870]{KS},
so $M_2(F)=2$. If the adjoint has a nontrivial self-twist, this
twist has order three by the central character. For the corresponding
cyclic cubic field $E/F$ all terms with $f_v\nmid k$ satisfy
$x=1$, since the adjoint trace $x-1$ is multiplied by a nontrivial
cube root. These terms have mass $2/3$ by \eqref{eq:powerbc} for
$j=0$. For the base change we obtain
\[
 M_1(E)=3(1-2/3)=1,\qquad M_2(E)=3(2-2/3)=4 .
\]
It is cuspidal by the first number. By the second number it must
have a quadratic self-twist, as otherwise $M_2(E)=2$ by the
adjoint calculation over $E$. Its central character still has
finite order. The quadratic argument forces a solvable match
there since four differs from three. Lemma~\ref{lem:descent}
descends it to $F$.

\proofstep{The remaining quadratic extension}
With both exceptions excluded, $\Sym^3(\pi)$ is cuspidal by
\cite[Theorem 6.1, pp.~870--871]{KS}. ($\Sym^4(\pi)$ is automorphic on
$\GL_5$ by Kim's theorem, as recorded in \cite[\S1, p.~178]{KS4}, and,
when cuspidal, unitary since its central character has finite order.) If $\Sym^4(\pi)$
is not,
\cite[Theorem 3.3.7(3), p.~185]{KS4} gives a quadratic
extension $E/F$ such that $\operatorname{Ad}(\pi_E)$ admits a
nontrivial self-twist. Here $\pi_E$ denotes base change. The
symmetric powers in that criterion carry an extra twist by
$\omega^{-1}$, which does not change cuspidality or self-twists. In that theorem $A_4(\pi)=\Sym^4(\pi)\otimes\omega^{-1}$ is cuspidal
except when $\pi$ is monomial, when $A_3(\pi)$ is not cuspidal, or in
case (3), where $A_3(\pi)$ is cuspidal and, equivalently to a quadratic
self-twist of $A_3(\pi)$, $\operatorname{Ad}(\pi_E)\simeq
\operatorname{Ad}(\pi_E)\otimes\chi$ for a nontrivial character $\chi$ of
the quadratic extension $E$; this is the form used here. The criterion is
also restated in \cite[Theorem 1.3.5]{Ram09}.

Let $\eta$ be the quadratic character of $E/F$. Since
$\pi\otimes\eta\not\simeq\pi$, the Rankin--Selberg product of
$\pi\otimes\eta$ with $\widetilde\pi$ is regular and nonzero at
one \cite[p.~1, \S3.2, Theorem 3.1]{Thorner}. Its logarithm gives
$[\eta_v^k x]_F=0$, with $\eta_v$ the uniformizer value.
By \eqref{eq:powerbc}, $M_1(E)=[(1+\eta_v^k)x]_F=1$,
proving cuspidality of $\pi_E$. Its adjoint self-twist has
order three. Were $\pi_E$ to have a quadratic self-twist,
the two corresponding extensions of $E$ would have coprime
degrees and hence product Galois group in their compositum.
At good primes inert in both, which exist by Chebotarev, the
trace would vanish and its squared modulus would be one at the
same time. Thus the preceding cyclic cubic argument applies
over $E$. Descent again gives a solvable match over $F$.

\proofstep{Passage to primes}
If all four symmetric powers are cuspidal then \eqref{eq:Catalan}
gives $[D(x)]_F=-14+2\cdot5+11\cdot2-12=6$. Thus in every
case without a solvable match this mean is six.
The contribution from $k\ge2$ is bounded \emph{above} by
\[
  \frac{36}{L_\sigma}\sum_v\sum_{k\ge2}q_v^{-k}=o(1).
\]
This proves \eqref{eq:Dlower} without estimating the absolute
contribution of the higher powers. The pointwise upper bound for
$D$ now gives the asserted density threshold.
\end{proof}

The constant $1/6$ cannot be increased using just the four
moments of the last case and nonnegativity of $x$. The measure
$\frac13\delta_0+\frac12\delta_1+\frac16\delta_3$ has precisely
these moments and assigns mass $1/6$ to $(1,4)$. This does not
assert that the measure occurs for automorphic traces.

\begin{corollary}[A gap for trace moduli]\label{cor:gapdensity}
The lower Dirichlet density of $1<|b_v|<2$ is either zero or at
least $1/6$. It is zero precisely when $\pi$ has a match in which every
projective element has order at most three (projective image the Klein
four group, $S_3$ or $A_4$; a cyclic projective image would make the
representation reducible). In this case every
unramified trace has integral modulus. The value $1/6$ occurs
even for a weight-zero form over $\Q$.
\end{corollary}
\begin{proof}
Below $1/6$ we already have a match. For any match let $J$ be
the projective image. A projective element with eigenvalue ratio
$z$ contributes $|b_v|=|1+z|$. Each nonidentity element fixes
two points of the complex projective line. Each point stabilizer
is cyclic, since in coordinates sending the point to infinity
its affine multipliers give an injection into $\C^\times$.
Indeed nonidentity translations have infinite order.

Let $m_i$ be the stabilizer sizes for representatives of the
orbits with nontrivial stabilizer. At such a point the
multipliers run through the $m_i$th roots of unity. The condition
$1<|1+z|<2$ is $0<|\arg z|<2\pi/3$, giving
$2\lfloor(m_i-1)/3\rfloor$ choices. Counting both fixed points
and using Chebotarev (the proportion in the image of $r$ equals that
in $J$, since the fibres of the projection to $J$ have equal size)
gives density
\[
           \sum_i \frac{\lfloor(m_i-1)/3\rfloor}{m_i}.
\]
For $m_i\ge4$ each such summand is at least $1/6$, since, with $f=\lfloor(m_i-1)/3\rfloor\ge1$, we have $m_i\le3(f+1)\le6f$. Otherwise every element
has order one, two or three, giving respectively trace modulus
two, zero or one. Theorem~\ref{thm:MRcited} gives this also at
the unramified places originally omitted.

To attain $1/6$ take $K=\Q(\zeta_{12})$, $F=K\cap\R$ and
$L=K(5^{1/12})$ using the positive root. The polynomial
$X^{12}-5$ is irreducible over $K$. Indeed the product of any
$j$ roots is a root of unity times $5^{j/12}$. If it lies in
$K$, valuation above five forces $12\mid j$ since five is
unramified by \cite[Theorem 6.4(c), p.~99]{ANT}.
Thus $\Gal(L/F)$ is generated by rotation of the radical by
$\zeta_{12}$ and complex conjugation, which inverts this rotation.
Represent the rotation by $\diag(\zeta_{12},\zeta_{12}^{-1})$
and conjugation by exchange of the coordinates. The two rotation
lines are exchanged, giving an irreducible solvable example.

Among the rotations $\diag(\zeta_{12}^j,\zeta_{12}^{-j})$, $j\bmod 12$,
\[
 1<|\zeta_{12}^j+\zeta_{12}^{-j}|<2\iff j\equiv\pm1,\pm5\pmod{12},
\]
and the other coset has trace zero. Replacing $\zeta_{12}$ in the matrix by
$\zeta_3$ also gives an irreducible example, now with density
zero. Apply Theorem~\ref{thm:split} and Chebotarev's theorem \cite[Theorem 8.31]{ANT}.

At each real place
of $F$ complex conjugation acts as an exchange of coordinates times a
rotation, of determinant $-1$, so these examples are totally odd and
their cuspidal partners have parallel weight one and real
components $I(1,\sgn)$ in \eqref{eq:infty}.
\end{proof}

The following two examples also illustrate the ramified
assertion in Theorem~\ref{thm:level}.

\begin{proposition}[Both endpoints in weight zero over $\Q$]\label{prop:endpoints}
Let $K=\Q(\sqrt2)$, let $\theta$ be a character of $\mathbf F_{337}^\times$ of order $12$, and let $\chi$ be the Hecke character of $K$ of order $12$ obtained by applying $\theta$ to the ratio of the unit residues at the two primes over $337$ of an idele divided by a generator of its finite ideal, and put
$r_j=\operatorname{Ind}_{G_K}^{G_\Q}\chi^j$ for $j=1,4$. Then $r_1,r_4$ are
irreducible Artin representations of solvable image with $r_j(c)=1_2$,
and their cuspidal partners are weight-zero forms over $\Q$ with
Laplace eigenvalue $1/4$, even reflection, minimal level $8\cdot337^2$,
and normalized Hecke eigenvalues $1$ at $2$ and $0$ at $337$ on the
minimal line. The sets $\{p:1<|b_p|<2\}$ have density $1/6$
for $r_1$ and $0$ for $r_4$.
\end{proposition}

\begin{proof}
\proofstep{The field $K$}
Its ring of integers is $\Z[\sqrt2]$. Indeed the trace
and norm conditions for $a+b\sqrt2$ give $2a,2b\in\Z$
(the discriminant $8b^2$ is integral), and integrality
of the norm forces both integers even by reduction modulo
four. Rounding the two coefficients separately gives a
remainder of absolute norm at most $1/2$ when approximating
any element of $K$, proving the Euclidean property and
thus principality of fractional ideals. The units are
generated by $-1$ and $1+\sqrt2$. To see this reduce a
unit by these generators to $1\le u<1+\sqrt2$ in the
chosen embedding. Its conjugate $u'$ has $|u'|\le1$,
so $b=(u-u')/(2\sqrt2)$ is $0$ or $1$. In the latter
case $a^2-2=\pm1$ gives $a=\pm1$, neither possible.

\proofstep{The character $\chi$}
The prime $337$ (trial division through $17$ suffices)
splits with $\sqrt2\equiv\pm26$. Fix a character
$\theta$ of $\mathbb F_{337}^\times$ of order $12$.
The multiplicative group is cyclic since its exponent
is attained by multiplying elements of maximal prime-power
orders and a polynomial of degree less than $336$ cannot
vanish at all its elements. For an idele of $K$ divide
by a global generator of its finite fractional ideal.
Apply $\theta$ to the ratio of its two resulting unit
residues at $337$, in the order $26,-26$. This defines
a character $\chi$ on idele classes. In fact the ratio
for $-1$ is one and for $1+\sqrt2$ it is
$27/(-25)=282\bmod337$. Its fourteenth power is $-1$
since $282^2=-8$ and $(-8)^7=-1\bmod337$. Thus it
lies in the kernel of order $28$.

The character is continuous, has order $12$ by varying
one unit, is trivial at both real places and is inverted
by conjugation. By reciprocity \cite[Ch.~V, Theorems 5.3
and 5.5, pp.~178--179]{CFT} use the same letter for
the Galois character, with the same action by conjugation
as is seen on unramified Frobenius classes.

\proofstep{The representations $r_j$}
The restrictions of $r_j$ to $G_K$ are sums of two distinct inverse
characters, with the lines exchanged in the other
coset. This proves irreducibility. The image is solvable
and complex conjugation acts trivially since $K$ is
totally real and the real local characters are trivial.
The traces on $G_K$ have the same distributions as for
the two rotation subgroups above and the trace on its
complement vanishes. Hence the densities are respectively
$1/6$ and zero.

\proofstep{Ramification at $337$}
At $337$ the two local characters in either representation
are nontrivial on units and trivial on principal units.
The inertia-fixed space vanishes. In the field cut out
locally the group has order dividing $12$, and $G_1$
is trivial. Indeed for $i\ge1$ the differences $g(a)-a$
modulo the $(i+2)$nd power of the maximal ideal, for all
local integers $a$, give an injection of $G_i/G_{i+1}$
into a product of additive residue groups. These are
homomorphisms since $G_i$ acts trivially on the quotient
of the $(i+1)$st by the $(i+2)$nd power, as seen on a
uniformizer and units. The residue characteristic is
$337$, and the filtration eventually becomes trivial.
Hence the conductor exponent is two.

\proofstep{Ramification at $2$}
At the unique prime of $K$ over two,
$\chi$ is unramified with value one on $\sqrt2$. Indeed
dividing the uniformizer idele by $\sqrt2$ gives ratio
$-1$ at $337$ and $\theta(-1)=1$. Thus the local induction
is the regular representation of
$\Gal(\Q_2(\sqrt2)/\Q_2)$. The nonidentity element changes
$\sqrt2$ by an element of normalized valuation three,
and changes every integer by an element of valuation at
least three. Hence $G_0=G_1=G_2$ are the full group
and $G_3$ is trivial, giving conductor exponent three
by \eqref{eq:art}. The inertia-fixed line is trivial as
a representation. There is no other ramification.
By Theorems~\ref{thm:split} and \ref{thm:level} we get
weight-zero forms with Laplace eigenvalue $1/4$, even
reflection, minimal level $8\cdot337^2$, and normalized
Hecke eigenvalues $1$ at $2$ and $0$ at $337$ on the
minimal line.
\end{proof}

\section{Recognizing an arbitrary finite quotient}\label{sec:rank}
\sectionopening{In this section, we prove Theorem~\ref{thm:rank}. We compute the rank of the translate matrix of a class function (Lemma~\ref{lem:translate}), prove vanishing and counting results for combinations of logarithmic derivatives (Lemmas~\ref{lem:boundary}--\ref{lem:shortsquare} and Theorem~\ref{thm:ampdiv}), deduce that a class function close to the traces restricts on each cyclic subgroup to the character of a two-dimensional representation (Theorem~\ref{thm:cyclic}), and treat unbounded traces (Proposition~\ref{prop:realzeros}) and residual comparisons (Theorem~\ref{thm:residual}).}

\subsection{The translate space}\label{ssec:translate}
\sectionopening{In this subsection, we express the rank of the matrix $(t(x^{-1}y))$ of a class function $t$ through its character coefficients (Lemma~\ref{lem:translate}); this is the group-theoretic ingredient in the proof of Theorem~\ref{thm:rank} in Subsection~\ref{ssec:unbounded}.}

For a finite group $H$ give $\C^H$ the inner product
$\langle u,v\rangle=|H|^{-1}\sum_{x\in H}u(x)\overline{v(x)}$.
For each irreducible complex representation $R$ take a unitary
model of dimension $d_R$ and character $\chi_R$. Such models
exist by averaging a Hermitian metric. Invariant orthogonal
complements give complete reducibility.

\begin{lemma}\label{lem:translate}
For a class function $t$ write $c_R=\langle t,\chi_R\rangle$.
Then
\[
 t=\sum_R c_R\chi_R,\qquad
 \rank\big(t(x^{-1}y)\big)_{x,y\in H}
    =\sum_{c_R\ne0} d_R^2.
\]
On the column space, left translation $T_g f(x)=f(g^{-1}x)$
contains $d_R$ copies of $R$ for each nonzero $c_R$.
\end{lemma}
\begin{proof}
\proofstep{Orthogonality}
For a matrix $A$ average $R(x)A S(x)^{-1}$ over $H$.
The average intertwines $S$ with $R$. A nonzero intertwiner is an
isomorphism by its kernel and image, and an endomorphism is scalar
by its eigenspaces. Thus the average vanishes for distinct irreducibles,
and equals $(\tr A/d_R)1_{d_R}$ for $S=R$. Taking matrix units yields
\[
 \langle R_{ij}, S_{kl}\rangle=
 \mathbf{1}_{R=S}\delta_{ik}\delta_{jl}/d_R .
\]
In particular the characters are orthonormal and recover multiplicities.
The regular representation has trace $|H|$ at the identity and zero
elsewhere, so the multiplicity of $R$ in it is $d_R$. This proves
$\sum_R d_R^2=|H|$. Hence the entries form a basis of $\C^H$.
Averaging each entry over conjugation gives
$\delta_{ij}\chi_R/d_R$ by the same averaging calculation, so the
characters span the class functions.

\proofstep{The column space}
We have
\[
 t(x^{-1}y)=
 \sum_R c_R\sum_{i,j}\overline{R(x)_{ij}}R(y)_{ij}.
\]
The columns therefore span the conjugated entries for nonzero $c_R$,
since summing against each $\overline{R(y)_{ij}}$ isolates a single
entry. For fixed $j$, $T_g$ sends the $i$th such entry to
$\sum_l R(g)_{li}\overline{R(x)_{lj}}$, as required.
\end{proof}

\subsection{A comparison at the square-root scale}\label{ssec:sqrtscale}
\sectionopening{In this subsection, we list the analytic properties of the $L$-functions used in this section, and prove in Lemma~\ref{lem:boundary} that a combination of differences of logarithmic derivatives whose coefficients satisfy the square-root bound \eqref{eq:boundary} vanishes; Theorem~\ref{thm:cyclic} applies it.}

Complex coefficients
create two difficulties. The residues need not be integral or even
lie in a discrete set. Also, in reflecting the argument one
conjugates the individual Euler coefficients while keeping the
coefficients of the linear combination fixed.

Write $D_L=-L'/L$ for the product over all finite
places, and $\widehat D_L$ for the
same derivative of the completion $\Lambda_L$, including the
discriminant and conductor factors. Do not include a polynomial
to remove poles.

We use the following facts about unitary
cuspidal degree-two functions and finite order Hecke functions
over number fields, also after finite order twist. The completions
are meromorphic and become entire of order at most one on
clearing any poles at zero and one by a polynomial.
They satisfy
\[
     \Lambda_L(s)=\varepsilon_L\overline{\Lambda_L(1-\bar s)},
     \qquad |\varepsilon_L|=1 .
\]
The Euler products converge absolutely for
$\Re s>1$.

The finite parameters have modulus at most
$q_v^\theta$ with a fixed $\theta<1/2$, even at bad places,
and the gamma shifts have real part greater than $-1/2$.
These facts are \cite[Theorem 11.1, pp.~225--227]{JL} and
\cite[p.~1, \S3.1, in particular (3.2)]{Thorner}. For the Hecke functions they are Hecke's theorem in the adelic form of Tate \cite{TateNT}, and there we can take $\theta=0$. Order at most one follows from boundedness in vertical strips together with Stirling's formula \cite[(5.11.1)]{DLMF}.

\begin{lemma}\label{lem:boundary}
Take finitely many complex multiples of differences
$D_{L_1}-D_{L_2}$ of functions in this list, with identical
gamma factors within each pair. Denote their sum by
\[
 B(s)=\sum_{n\ge2} a_n n^{-s}.
\]
Assume
\begin{equation}\label{eq:boundary}
       \liminf_{\lambda\downarrow0}\lambda
           \sum_{n\ge2}|a_n|n^{-1/2-\lambda}<\infty .
\end{equation}
Then $B=0$. No hypothesis is needed on the series obtained
by reflecting the individual functions.
\end{lemma}

\begin{proof}
\proofstep{The residues}
All coefficients are supported on rational prime powers.
Since the number of prime ideals over a rational prime in the
finitely many fields is bounded, the local estimates give
$|a_n|+|a'_n|\ll n^\theta\log n$, where $a'_n$ denotes the result
of conjugating the coefficients of each individual $D_L$ before
taking the same linear combination. We shall use different weights
on these two sequences. Fix $a>0$ with $2a<1/2-\theta$. Then
\begin{equation}\label{eq:weightedL2}
  \sum_{n\ge2}|a_n|^2 n^{-1+2a}<\infty,\qquad
  \sum_{n\ge2}|a'_n|^2 n^{-1-2a}<\infty .
\end{equation}
Indeed \eqref{eq:boundary} gives convergence of
$\sum |a_n|n^{-1/2-\lambda}$ at every $\lambda>0$ by comparison,
and $|a_n|n^{-1/2+2a}\ll n^{-\lambda}$ for a sufficiently small
$\lambda>0$, for instance any $0<\lambda<1/2-\theta-2a$ (the bound
$|a_n|\ll n^{\theta}$ up to a power of $\log n$ absorbs the logarithm).
For the second assertion use Cauchy--Schwarz when
grouping by $n$. There are boundedly many terms, since specifying
$v$ and $n=q_v^k$ determines $k$. It suffices, for each
individual representation with good roots $\alpha_{v,j}$, to bound
\[
    \sum_{v,k\ge1}
        \left|\sum_j\alpha_{v,j}^k\right|^2
           (\log q_v)^2 q_v^{-k(1+2a)}
\]
over its good primes. Absorb one logarithm using
$(\log q_v)q_v^{-ka}\ll_a1$. What remains converges by the
Rankin--Selberg logarithmic derivative against the contragredient
at $1+a$, or by the zeta logarithmic derivative in degree one
\cite[\S3.2, Theorem 3.1 and (3.5)--(3.6), p.~6]{Thorner}.
The finitely many bad primes contribute convergent geometric
sums by the local bound.

Write $\widehat B=\sum_j h_j\widehat D_{L_j}$ for the same
combination on completions, so $\widehat B-B$ is constant, since the gamma factors within each pair agree.
As $B$ converges absolutely in $\Re s>1/2$ by the first part, $\widehat B$ has no pole there. Each logarithmic derivative has
at most simple poles and identical residues at $s$ and
$1-\bar s$ by reflection of its orders. Therefore all poles
of $\widehat B$ lie on the critical line. Write $r_\tau$ for
the residue at $1/2+i\tau$, zero at regular points. We have
\[
 r_\tau=\lim_{\lambda\downarrow0}
              \sum_n b_{\lambda,n}e^{-i\tau\log n},\qquad
 b_{\lambda,n}=\lambda a_n n^{-1/2-\lambda}.
\]
By hypothesis there is a sequence $\lambda\downarrow0$ with
$\sum_n |b_{\lambda,n}|\le M$ for a fixed $M\ge1$. In particular
$|r_\tau|\le M$.

For each $\epsilon>0$ we claim that
\begin{equation}\label{eq:bigres}
    \#\{\tau\in[u,u+1]:|r_\tau|\ge\epsilon\}
                         \ll_\epsilon 1
                     \qquad (u\in\R).
\end{equation}
Let $\Gamma$ be the countable additive group generated by the
ordinates of the poles, and $e_h(x)=e^{-ihx}$ for $h\in\Gamma$.
Take a diagonal subsequence on which
$\sum |b_{\lambda,n}| e_h(\log n)$ converges for every $h$.
On finite linear combinations of the $e_h$ this defines the
positive semidefinite form
\[
   \langle P,Q\rangle=\lim\sum |b_{\lambda,n}|
                  P(\log n)\overline{Q(\log n)}.
\]
Multiplication by $e_h$ is an isometry and $L(e_h)=r_h$
defines a linear functional with $|L(P)|\le\sqrt M\|P\|$ by
the limit formula and Cauchy--Schwarz.

For $0<\delta<1$ choose $P_0$ within $\delta^2$ of maximizing
$2\Re L(P)-\|P\|^2$, whose supremum lies in $[0,M]$. Then
$\|P_0\|\le2\sqrt M+1$. Varying $P_0$ by a complex multiple
of $P$ and maximizing the resulting quadratic gives
\[
          |L(P)-\langle P,P_0\rangle|\le\delta\|P\|.
\]
The support of $r$ is locally finite, so for some $d>0$
we have $L(e_h P_0)=0$ whenever $0<|h|<d$ in $\Gamma$,
by using the finitely many frequencies of $P_0$. Here $d$ depends only on $P_0$, hence only on $\epsilon,\delta,M$, and not on $u$. This gives the uniformity in $u$ in \eqref{eq:bigres}. Thus
$|\langle e_h P_0,P_0\rangle|\le\delta(2\sqrt M+1)$ there.
But for every ordinate in \eqref{eq:bigres}
\[
 |\langle 1,e_{-\tau}P_0\rangle|\ge\epsilon-\delta\sqrt M .
\]
Here $\|1\|\le\sqrt M$, since $\|1\|^2$ is the limit of
$\sum_n|b_{\lambda,n}|\le M$.

Taking $N$ such ordinates in an interval of length less than
$d$, multiplying the vectors $e_{-\tau}P_0$ by unit scalars
to align these inner products and applying Cauchy--Schwarz to
their sum yields, for $\delta\sqrt M<\epsilon/2$,
\[
 N^2\epsilon^2/4\le M
    \big(N(2\sqrt M+1)^2+N^2\delta(2\sqrt M+1)\big).
\]
Choose $\delta$ small enough to absorb the last term. Covering
a unit interval by a fixed number of the short intervals proves
\eqref{eq:bigres}.

\proofstep{A disk estimate and its consequence}
We record details of the growth estimate. For any completion,
clear its poles with the required polynomial to obtain $f$.
Then
\[
        \max_{|s|\le R}\log^+ |f(s)|\ll R\log(2R)
        \qquad (R\ge2).
\]
In $\Re s\ge2$ this follows from absolute convergence and
$|\Gamma(x+iy)|\le\Gamma(x)$ for $x>0$, with the last
quantity at most $1/x+\lceil x\rceil!$ by splitting its
integral at one. Reflect for $\Re s\le-1$. On the intervening
strip divide by $(s+3)^m$ for $m$ large enough to bound both
vertical sides. Multiply by $\exp(\delta s^2)$, with
$0<\delta\le1$. The order bound gives decay on the horizontal
edges as their heights tend to infinity. The maximum principle
followed by $\delta\downarrow0$ gives a polynomial bound on
the strip.

Center the variable $z$ at a point where all such functions
and pole polynomials are nonzero. On a disk $|z|\le R$ avoiding zeros on its
boundary, divide each entire function by the product of
\[
                    \frac{R(z-\rho)}{R^2-\bar\rho z}
\]
over its zeros $\rho$ in the disk with multiplicities. The
resulting function has a holomorphic logarithm $h$ there.

In the centered coordinates its boundary real part equals
$\log|f|$, with mean
\[
 \Re h(0)=\log|f(0)|+\sum_{|\rho|<R}\log(R/|\rho|).
\]
It follows by choosing $2T<R<3T$ that the number of zeros in
$|z|\le T$, with multiplicity, is $O(T\log(2T))$ for $T\ge1$.
In particular the combined number of zeros and poles of all the
completions on the line at heights $|\tau|\le T$ has this bound.

Consequently
\begin{equation}\label{eq:smallrank}
        N(T)=\#\{|\tau|\le T:r_\tau\ne0\}=o(T\log T).
\end{equation}
Indeed for fixed $m\ge1$ at most $O(T\log T/m)$ ordinates
have total absolute order over the individual functions
exceeding $m$. At the rest, the nonzero residues are bounded
away from zero in terms of $m$, being nonzero sums of the
finitely many $h_j$ with integer coefficients bounded by $m$.
Use \eqref{eq:bigres} and then let $m$ tend to infinity.
In particular $\sum_{|\tau|\le T}|r_\tau|=o(T\log T)$.

We will also use the difference formula for any two regular
points away from all divisors,
\begin{equation}\label{eq:diskdiff}
 \widehat B(s)-\widehat B(w)
  =\sum_\tau r_\tau
       \left(\frac1{s-1/2-i\tau}-\frac1{w-1/2-i\tau}\right).
\end{equation}
To prove it, the mean absolute value of $\Re h$ on the
boundary of the disk is $O(R\log(2R))$, by the bound on the
positive part and the lower bound on its mean. Thus the $n$th
Taylor coefficient of $h$, $n\ge1$, is $O(R^{1-n}\log(2R))$,
since its multiple by $R^n/2$ is a Fourier coefficient of
$\Re h$.

The difference of $h'$ at the fixed points is therefore
$O_{s,w}(\log(2R)/R)$ by summing from $n=2$. In the logarithmic
derivative of each divided-out factor the term besides
$1/(z-\rho)$ is $\bar\rho/(R^2-\bar\rho z)$. Its difference
at the two points is $O_{s,w}(R^{-2})$, negligible in total by
the zero count. Letting $R$ tend to infinity proves
\eqref{eq:diskdiff}, including the pole polynomials by the same
argument and grouping equal points. The series converges
absolutely by the count just proved. This disk calculation
works for any such linear combination with all its poles on
the line, whether or not gamma factors cancel.

Take $s=2+iy$, $w=-1+iy$. The functional equations give
$\widehat D_L(w)=-\overline{\widehat D_L(s)}$. Since the
gamma factors within each pair agree, we obtain for a constant
$C$ the identity
\begin{equation}\label{eq:poisson}
 \sum_\tau r_\tau K(y-\tau)
   = C+\sum_{n\ge2}\frac{a_n e^{-iy\log n}+a'_n e^{iy\log n}}{n^2},
      \qquad K(y)=\frac{3}{(3/2)^2+y^2}.
\end{equation}
We use $\widehat K(x)=\int K(y)e^{-ixy}\,dy=2\pi e^{-3|x|/2}$,
by the residue at $-3i/2$ for $x\ge0$ on closing below, and
evenness. The semicircular integral tends to zero by quadratic
decay.

\proofstep{The rank of a weighted kernel}
Let $w$ be smooth, nonnegative,
supported in $(1,2)$ and of integral one, and put
\[
  F_T(x)=\sum_\tau r_\tau w(\tau/T)e^{i\tau x},
  \quad G_T(x)=e^{ax}F_T(x),
  \quad W(x)=\int w(y)e^{ixy}\,dy .
\]
We claim for $L=(\log T)/20$ that
\begin{align}
 \int_{-L}^L |G_T(x)|^2\,dx &\ll T ,\label{eq:shortenergy}\\
 G_T(\log m)&=\frac{m^a a_m}{2\pi\sqrt m}\,T+o_m(T)
                                \qquad (m\ge2\text{ fixed}).\label{eq:peak}
\end{align}
Multiply \eqref{eq:poisson} by $w(y/T)e^{iyx}$ and integrate.
On the left, replace $w(y/T)$ by $w(\tau/T)$ in each integral.
For $|\tau|\le3T$ the absolute error per term before multiplication
by $|r_\tau|$ is
\[
            \ll\int K(u)\min(1,|u|/T)\,du\ll\log T/T .
\]
For the other terms it is $O(T/\tau^2)$. By the zero count,
uniformly in $x$ we obtain
\[
\begin{aligned}
 2\pi e^{-3|x|/2}F_T(x)
   &= TCW(Tx)+O(\log^2 T)\\
   &\quad+ T\sum_{n\ge2}
   \frac{a_n W(T(x-\log n))+a'_n W(T(x+\log n))}{n^2}.
\end{aligned}
\]

In $|x|\le L$ discard the $W$ terms outside distance $T^{-1/2}$
from their centers. Their total there is $O_A(T^{-A})$ for any
$A$ by rapid decay and absolute convergence. The retained intervals
are disjoint for large $T$, since their centers are separated by
$\gg e^{-L}$ for $n\le e^{L+1}$. Multiplication by
$e^{3|x|/2+ax}$ multiplies by $O(n^{3/2\pm a})$ on the interval for
$\pm\log n$, and $O(1)$ at zero. This proves \eqref{eq:peak}
since $W(0)=1$ and the multiplied error is $o(T)$ there.
Integrating squares on these intervals bounds their contribution
to \eqref{eq:shortenergy} by
\[
   \ll T\left(|C|^2+\sum_{n\ge2}
       \big(|a_n|^2n^{-1+2a}+|a'_n|^2n^{-1-2a}\big)\right)
          \int_{\R}|W|^2 \ll T
\]
by \eqref{eq:weightedL2}. The remaining error contributes
$O(Le^{(3+2a)L}\log^4 T)=o(T)$.
This proves both claims.

Suppose $a_m\ne0$. Put $I=[0,L/2]$ and consider the kernel
$G_T(\log m+x-y)$ for $x,y\in I$. It is a sum of at most
$N(2T)$ terms $c_\tau e^{(a+i\tau)x}\overline{e^{(-a+i\tau)y}}$.
Take an orthonormal basis of the span on $I$ of both families
$e^{(\pm a+i\tau)x}$. Its dimension is at most $2N(2T)$. In this
basis the integral of the kernel on the diagonal is the trace of
its coefficient matrix, and the integral of its squared modulus
on $I^2$ is the sum of the squared moduli of the entries.
Hence Cauchy--Schwarz on the diagonal gives
\[
 |I|^2|G_T(\log m)|^2
   \le 2N(2T)\int_{I^2}|G_T(\log m+x-y)|^2\,dx\,dy
   \ll N(2T)|I|T
\]
by \eqref{eq:shortenergy}. Equation~\eqref{eq:peak} forces
$N(2T)\gg T\log T$, contradicting \eqref{eq:smallrank}.
This proves the lemma.
\end{proof}

\subsection{Isolating a residue on a moving interval}\label{ssec:residuewindow}
\sectionopening{In this subsection, we isolate one residue of a combination $\widehat B$ by a half-plane product (Lemma~\ref{lem:residuewindow}) and deduce lower bounds for coefficient sums on short intervals (Lemma~\ref{lem:shortsquare}); both are used in the proof of Theorem~\ref{thm:ampdiv}.}

We use a half-plane product to retain just one
residue when the line of integration is shifted. This gives its exact
real exponent without any separation condition on
the other zeros.

\begin{lemma}\label{lem:residuewindow}
Fix a finite list of the functions preceding
Lemma~\ref{lem:boundary}, allowing different gamma
factors. Put
$B=\sum_j h_jD_{L_j}=\sum_n a_n n^{-s}$ and
$\widehat B=\sum_j h_j\widehat D_{L_j}$.
Let $\rho_0$ be any fixed divisor point of one of
the completions, $\beta_0=\Re\rho_0\ge1/2$, and
write $r_0$ for the residue of $\widehat B$ there,
possibly zero. There are $\kappa>0$ and $C>0$,
independent of the coefficients, such that for
$A\ge2$ and $2\le Y\le Z$,
\begin{equation}\label{eq:residuewindow}
 \begin{split}
 |r_0| Z^{\beta_0}\exp(-C A\log(2A))
   \ll {}&\sum_{Z/Y<n\le Z}|a_n|\\
         &+\|h\|\big(Z^{1/2-\kappa}+Z^2 Y^{-A/2}\big).
 \end{split}
\end{equation}
Thus for a fixed combination with $r_0\ne0$ the sum
is $\gg_\delta Z^{\beta_0}$ when $Y=Z^\delta$,
$0<\delta<1$. For every $\epsilon>0$ the sum is
$\gg_\epsilon Z^{\beta_0-\epsilon}$ already for
$Y=(\log Z)^{C_\epsilon}$ with $C_\epsilon$ sufficiently
large.
\end{lemma}
\begin{proof}
Choose $0<\kappa<1/2$ so small that all gamma
derivatives are regular for $\Re s\ge1/2-\kappa$.
Let $\mathcal P$ be the union of the divisor sets of
the completions, without repetitions. Its points
satisfy $0\le\Re\rho\le1$, and the disk argument for
\eqref{eq:diskdiff} gives the count $O(T\log(2T))$
even with multiplicities up to absolute height $T\ge1$.
Use the function
\[
 P_A(s)=\frac1{(s+A+1)^8}
 \prod_{\rho\in\mathcal P\setminus\{\rho_0\}}
     \frac{1-(s+A)/(\rho+A)}
          {1+(s+A)/(\bar\rho+A)} .
\]
On $\Re s>-A$ each factor has modulus at most one,
and for fixed $A$ it differs from one by
$O_{A,K}((1+|\rho|)^{-2})$ on each compact set $K$.
The product therefore converges locally uniformly,
with a simple zero at each indicated point and no
other zeros. At $\rho_0$ the logarithm of the inverse
modulus of a factor is
\[
 \frac12\log\left(1+
  \frac{4(A+\beta_0)(A+\Re\rho)}{|\rho-\rho_0|^2}\right).
\]
The finitely many terms at distance below one contribute
$O_{\rho_0}(\log(2A))$. At distances $R$ to $2R$
for dyadic $R\ge1$ the contribution is
$O_{\rho_0}(R\log(2R)\log(1+C_0 A^2/R^2))$.
For $R\le A$ sum using $\log(2A/R)$, and for
$R>A$ use $A^2/R^2$. Both sums are $O_{\rho_0}(A\log(2A))$.
Including the prefactor gives the lower bound
$|P_A(\rho_0)|\ge \exp(-CA\log(2A))$.

Let $k_A(x)$ be the integral of $P_A(s)e^{sx}$ on
the line of real part two with measure $ds/(2\pi i)$.
For $x<0$ it is zero by moving arbitrarily far right.
For $x\ge0$ moving to $-A/2$ gives
$|k_A(x)|\ll e^{-Ax/2}$ uniformly, by the eighth
power denominator. Integrate $B(s)P_A(s)Z^s$
on the original line. The result is
$\sum_n a_n k_A(\log(Z/n))$. The terms $n\le Z/Y$
contribute $O(\|h\| Z^2 Y^{-A/2})$ by absolute convergence
at two.

Move to $1/2-\kappa$. Only $\rho_0$ can contribute,
giving $r_0 P_A(\rho_0)Z^{\rho_0}$.
We justify uniform bounds for the other integrals.
In \eqref{eq:diskdiff} with all divisor points take
the fixed comparison point two. At $s$ in this strip
let $T=2+|\Im s|$. For $|\Im\rho|\le3T$ and
$\rho\ne\rho_0$, the factor at $\rho$ divided by
$s-\rho$ has modulus $1/|s+\bar\rho+2A|\le1$.
For $\rho_0$ itself the distance is at least $\kappa$
on the new line and at least one on sufficiently high
horizontal sides. For $|\Im\rho|>3T$ the two-fraction
difference is $O(T/|\rho|^2)$. Thus along those edges
\[
       |B(s)P_A(s)|\ll \|h\| T\log(2T)|s+A+1|^{-8}.
\]
Here we also used Stirling for the gamma derivatives
and regularity on the strip. This proves the asserted
shift with an error $O(\|h\|Z^{1/2-\kappa})$,
and hence \eqref{eq:residuewindow}.
For $Y=Z^\delta$ take $A>4/\delta$ fixed. For the
last assertion first decrease $\epsilon$ below
$\kappa$ and take $A=c\log Z/\log\log Z$ with $c>0$
so small that $CA\log(2A)<\epsilon\log Z$ eventually.
Then take $C_\epsilon>6/c$.
\end{proof}

\begin{lemma}\label{lem:shortsquare}
Keep the differences with coinciding gamma factors
of Lemma~\ref{lem:boundary}. If $B\ne0$ then one of the
following holds.
\begin{enumerate}
\item There is a fixed $H>0$ such that for all sufficiently
large $Z$,
\[
       \sum_{e^{-H}Z<n\le Z}|a_n|\gg\sqrt Z .
\]
\item There is $\eta>0$ such that for every fixed
$0<\delta<1$ and all sufficiently large $Z$,
\[
       \sum_{Z^{1-\delta}<n\le Z}|a_n|
                         \gg_\delta Z^{1/2+\eta}.
\]
\end{enumerate}
In particular a bound $o(\sqrt Z)$ on the latter range
along one sequence suffices to give $B=0$.
\end{lemma}
\begin{proof}
Here $\widehat B$ differs from $B$ by a constant.
If it has no poles then \eqref{eq:diskdiff} makes
it constant, so $B=0$ by absolute convergence at
the right. There must therefore be a pole with
real part at least $1/2$, by reflection. A pole
at $1/2+b+it$ with $b>0$ gives the second
assertion with $\eta=b$ by
Lemma~\ref{lem:residuewindow}.

If all poles are central, use a fixed one $s_0=1/2+it$
and a smooth nonnegative $w$ supported in $(0,1)$ of
integral one. Write
$\widehat w(y)=\int_0^1 w(x)e^{-iyx}\,dx$. For any fixed
$H\ge1$ integrate $B(s)$ on $\Re s=2$ with kernel
\[
 Z^{s-s_0}\int_0^1 w(x)e^{-Hx(s-s_0)}\,dx .
\]
Fourier inversion and a shift to $-1$ give
\begin{align*}
  \frac1H\sum_n a_n n^{-s_0}
                w\left(\frac{\log(Z/n)}H\right)
    &=\sum_\tau r_\tau Z^{i(\tau-t)}
                    \widehat w(H(\tau-t))+O_H(Z^{-3/2}).
\end{align*}
Indeed the left vertical line has bounded $B$ by the
functional equations and cancellation of the gamma
factors within each pair. The kernel decays faster than
any negative power of height on the strip by integration
by parts.

For the horizontal edges choose heights near
$\pm T$ at distance at least $T^{-2}$ from all ordinates,
possible in intervals of length one by the disk count
$O(T\log(2T))$. Formula \eqref{eq:diskdiff} bounds $B$
polynomially there. The terms with $|\tau|\le 3T$ use
that separation, and the rest use $O(T/\tau^2)$ for the
difference of the two fractions at an edge point and a
fixed regular point. Here
$\sum_{|\tau|\le R}|r_\tau|=O(R\log(2R))$ for $R\ge1$
by the same count with multiplicities.
This also majorizes the rapidly decreasing residue sum.
Taking $H$ sufficiently large and then fixed makes the
sum of the absolute values away from $t$ smaller than
$|r_t|/2$. Thus the left side is bounded below in
modulus, giving the first assertion by the support of
$w$.
\end{proof}

\subsection{Counting distinct discrepancies of orders in short intervals}
\label{ssec:distinctpoles}
\sectionopening{In this subsection, we prove Theorem~\ref{thm:ampdiv}: a nonzero combination $\widehat B$ has $\gg H\log H$ distinct poles with $T<\Im s<T+H$ once $H$ is large and $H\ge7\log\log\log(e^{e^e}+T)$, and its prime coefficients are large on the ranges $Z^{1-\delta}<p\le Z$; Corollaries~\ref{cor:windowcyclic} and~\ref{cor:shortdiv} in Subsection~\ref{ssec:powertraces} apply it.}

The argument is uniform in linear combinations of any
fixed finite list. It includes common zeros with unequal
multiplicities. For a related use of a finite-rank operator
and separation of prime powers for one form see
\cite[\S\S14.1--14.2, pp.~64--66]{LiuZeros}. We first
cancel the leading archimedean term by translation.
To make the rank estimate insensitive to the size of the
prime coefficients, we balance a matrix by diagonal scaling
and estimate its fourth moment.

\begin{theorem}\label{thm:ampdiv}
Fix a finite list of functions as before
Lemma~\ref{lem:boundary}, possibly over different
number fields. Let $V$ be the complex span of their
finite logarithmic derivatives $D_{L_j}$, with any
fixed norm. For $0\ne B=\sum_j h_jD_{L_j}\in V$ let
$N_B(T,H)$ count the distinct poles of
$\widehat B=\sum_j h_j\widehat D_{L_j}$ with
$T<\Im s<T+H$ after all cancellations.
For $T\ge0$ and $H$ sufficiently large with
$H\ge 7\log\log\log(e^{e^e}+T)$,
\begin{equation}\label{eq:ampdiv}
                      N_B(T,H)\gg H\log H .
\end{equation}
The same holds with $-T-H<\Im s<-T$.
The lower bound and threshold are uniform in
$B\ne0$. Write $B(s)=\sum_{n\ge2}a_n(B)n^{-s}$.
For every fixed $0<\delta<1$,
\begin{equation}\label{eq:ampliminf}
 \lim_{Z\to\infty}\ \inf_{\|B\|=1}
  \frac{1}{\log Z}
  \sum_{\substack{Z^{1-\delta}<p\le Z\\p\ {\rm prime}}}
      |a_p(B)|p^{-1/2}=+\infty .
\end{equation}
Also for every such $\delta$ and all sufficiently
large $Z$,
\begin{equation}\label{eq:ampunweighted}
  \inf_{\|B\|=1}
  \sum_{\substack{Z^{1-\delta}<p\le Z\\p\ {\rm prime}}}
                    |a_p(B)|\gg_\delta\sqrt Z .
\end{equation}
For every $\epsilon>0$ there is also a $C_\epsilon>0$
such that
\begin{equation}\label{eq:ampthin}
  \inf_{\|B\|=1}
  \sum_{\substack{Z/(\log Z)^{C_\epsilon}<p\le Z\\p\ {\rm prime}}}
                    |a_p(B)|\gg_\epsilon Z^{1/2-\epsilon}.
\end{equation}

\end{theorem}

\begin{proof}
\proofstep{The divisors}
Any relation on the finite side gives a completed
combination with no poles. Indeed the conductor
constants and gamma derivatives are regular on
$\Re s\ge1/2$, and every residue is unchanged
by reflection $s\mapsto1-\bar s$, even for complex
multipliers. Hence the pole data are well defined
on $V$. Choose a basis among the $D_{L_j}$ and
use Euclidean coefficient norm in this basis.
All norms on $V$ are equivalent. For some finite set
$\mathcal N$ of prime powers
\[
     \max_{n\in\mathcal N}|a_n(B)|/\sqrt n\gg\|B\|.
\]
Indeed the functionals $B\mapsto a_n(B)$, $n\ge2$, have trivial common
kernel on $V$, hence finitely many of them span $V^*$.
All poles $\rho=\beta+i\gamma$ of $\widehat B$ lie
in $0\le\beta\le1$, with residues $r_\rho$ given by
linear combinations of integer orders. The disk proof
of \eqref{eq:diskdiff} works unchanged with all poles,
replacing $1/2+i\tau$ by $\rho$ there. In particular
$\sum_{|\gamma|\le U}|r_\rho|\ll \|B\| U\log(2U)$ for $U\ge1$.
We also need the bound
\[
           \sum_{|\gamma-y|\le1}|r_\rho|
                       \ll \|B\|\log(2+|y|).
\]
Apply the difference formula to one completion at a
time with $s=2+iy$, $w=-1+iy$. After moving its
possible pole terms at zero and one to the left, all
zero terms have real parts of the same sign. Indeed
the real part of the difference of the two fractions
for a zero is
\[
       \frac{2-\beta}{(2-\beta)^2+(y-\gamma)^2}
         +\frac{1+\beta}{(1+\beta)^2+(y-\gamma)^2}.
\]
It is bounded below by a positive constant for
$|y-\gamma|\le1$. The left side is $O(\log(2+|y|))$
by reflection, absolute convergence and Stirling's
estimate \cite[(5.11.2)]{DLMF}. Summing gives the bound.

\proofstep{Reduction to a real combination of absolute degree zero}
For the pole count normalize $\|B\|=1$. Replace its
basis coefficients by their real or imaginary parts,
choosing the resulting vector of norm at least
$1/\sqrt2$. Every surviving pole is an original
pole since the individual residues are real. Write
$B_1$ for this real combination. Fix $0<a<1$ so
that $n^{-ia}\ne1$ for all $n\in\mathcal N$ and use
\[
             B_2(s)=B_1(s)-B_1(s+ia)
\]
with the same operation on the completions.
The coefficients $a_n$ of $B_2$ still satisfy
$\max_{n\in\mathcal N}|a_n|/\sqrt n\gg1$.
The translated terms have the same reflection,
gamma shifts translated by $ia$, and the same
absolute coefficient bounds. Their possible
completion poles at $-ia,1-ia$ give the same disk
bounds. In this new list the real multipliers $h_j$
are bounded and
\[
            \sum_j h_j\deg_{\Q}L_j=0,
\]
where the absolute degree is the degree over the
base field times its degree over $\Q$. It suffices
to prove the count for $B_2$ with constant $6$ in
place of $7$ in the size condition. Indeed use
$(T,T+H-a)$ for $B_2$, in which each pole comes from
a pole in $(T,T+H)$ for the original combination,
with at most two uses of each pole. In the matrix
argument rename $B_2$ and its completion as $B$
and $\widehat B$, and their interval length as $H$.

\proofstep{The height cutoff}
Take $w$ smooth, nonnegative and of integral one,
supported in $(3/8,5/8)$. Set
\[
    k(z)=c_0\exp(-\cosh z),\qquad
    w_H=w*\big((H/2)k(H\cdot/2)\big),
        \qquad \int_\R k(y)\,dy=1.
\]
The convolution is entire. On the real line it
is a probability density. With
$W(u)=\int_\R w(y)e^{iuy}\,dy$ and the same convention
for all transforms, its transform is
$W_H(u)=W(u)\widehat k(2u/H)$. For $|v|\le3/2$,
\[
 |k(y+iv)|\le c_0\exp\left(-\tfrac12\cos(3/2)e^{|y|}\right).
\]
Shifting the line of integration for $\widehat k$ to imaginary part
$3/2$ or $-3/2$ and using the rapid decay of $W$ gives,
for every fixed $b>0$,
\begin{equation}\label{eq:sincwindow}
  |W_H(u)|\ll_b(1+|u|)^{-b}e^{-3|u|/H},\qquad
                |W_H(u)|\gg1\quad(|u|\le1/2).
\end{equation}
For the lower bound use uniform convergence on bounded
sets to $W$, whose real part on this interval is at
least $\cos(1/2)$.

\proofstep{The finite-rank matrix}
Write $L=(\log H)/100$, $n_*=\lfloor HL\rfloor$.
For real $x$ with $|x|\le L$ let
\[
 F(x)=\frac{2\pi}{H}\sum_{\rho:\ T<\gamma<T+H}
        r_\rho\,w_H\left(\frac{\rho-1/2-iT}{iH}\right)
                           e^{(\rho-1/2)x}.
\]
The height restriction can be removed with an error
$O(H^{-10})$. Indeed for $|v|\le3/(2H)$ the
convolution bound gives, with an absolute $c>0$,
\[
  |w_H(u+iv)|\ll H\exp\left(-c\exp\left(
     \tfrac H2\operatorname{dist}(u,[3/8,5/8])\right)\right).
\]
At an omitted pole the inner exponent is at least
$3H/16+\tfrac12\operatorname{dist}(\gamma,[T,T+H])$.
Summing over unit intervals bounds the total error by
\[
        \ll e^{L/2}\log(2+T+H)\exp(-c e^{3H/16}),
\]
since the successive tail factors decrease at least
geometrically. This suffices as
$\log\log(e^{e^e}+T)\le\exp(H/6)$.

Apply the residue theorem to
\[
        \widehat B(s)\,
         w_H\left(\frac{s-1/2-iT}{iH}\right)e^{(s-1/2)x}
\]
between the lines $2,-1$. At fixed $H,T$ the cutoff
bound allows the horizontal sides to disappear along
the heights used in Lemma~\ref{lem:shortsquare}, by the
disk formula with all poles. On the right use
\[
   \widehat D_{L_j}(s)=D_{L_j}(s)
            -\tfrac12\log Q_j-G_j'(s)/G_j(s)
\]
where $Q_j$ includes the discriminant and $G_j$ is the
gamma factor. On the left use reflection of each
completed derivative. Both finite series converge
absolutely there in their respective variables.
For each exponential term move its own line to
$1/2$, valid by the entire cutoff and its rapid decay.
For example $n^{-s}$ contributes
$n^{-1/2}e^{iT(x-\log n)}W_H(H(x-\log n))$
after normalization. The reflected term gives the
conjugate coefficient at $-\log n$. The transformed
series is absolutely convergent by \eqref{eq:sincwindow}.

The gamma terms also move to $1/2$, since their
shifts have real part greater than $-1/2$. The combined
archimedean and conductor multiplier there is
\[
  -\sum_j h_j\left(\log Q_j+
             2\Re\frac{G_j'}{G_j}(1/2+iy)\right)
                     =C+O\big((1+|y|)^{-1}\big).
\]
Indeed the coefficient of $\log |y|$ is minus the
sum of absolute degrees with weights $h_j$, by
\cite[(5.11.2)]{DLMF}, counting a complex gamma as
two real gammas. The error has integral $O(1/H)$
against the probability density
$w_H((y-T)/H)/H$, since $T\ge0$ and its mass below
$H/8$ is exponentially small by the same convolution bound.
With $\xi$ running over zero and signed logarithms of
rational prime powers, put
\[
      b_0=C,\qquad b_{\log n}=a_n/\sqrt n,\qquad
      b_{-\log n}=\bar b_{\log n}.
\]
We have proved the uniform formula
\begin{equation}\label{eq:ampkernel}
        F(x)=\sum_{|\xi|\le2L} b_\xi e^{iT(x-\xi)}
                          W_H(H(x-\xi))+O(H^{-1}).
\end{equation}
Indeed the discarded sum is $O(H^{-10})$ by
\eqref{eq:sincwindow} with $b=12$ and
$\sum |b_\xi|e^{-3|\xi|}<\infty$.

Set $M_{ij}=F((i-j)/H)$ for $1\le i,j\le n_*$.
Each distinct pole contributes a matrix of rank at
most one, by separating the exponential in $i$ and
$j$. Thus $\rank M\le N_B(T,H)$. We prove the reverse
bound $\rank M\gg n_*$ by balancing the two sides of
the matrix with the same diagonal weights.

\proofstep{The chosen positions}
We have $|b_{\pm k\log p}|\ll(\log p)p^{-k(1/2-\theta)}$
by grouping the bounded number of local contributions
to a rational prime power. Choose a fixed positive integer
$K$ with $(K+1)(1/2-\theta)>1$, large enough to include
all the positive positions $\log n$ for $n\in\mathcal N$
among
\[
   \Lambda=\{0\}\cup
     \{\pm k\log p:1\le k\le K,\ k\log p\le2L\}
\]
for all large $H$. Choose one of these positions $\xi_0$
with $|b_{\xi_0}|\gg1$ by the initial normalization.
Terms in \eqref{eq:ampkernel} with $k>K$ have a bounded
sum of absolute coefficients independent of $H$.

Let $d_\xi$ be a nearest integer to $H\xi$, taking
$d_{-\xi}=-d_\xi$. Distinct differences $\xi-\eta$ for
the full set of positions in \eqref{eq:ampkernel}
are separated by at least $e^{-8L}$. Their exponentials
are rationals with numerator and denominator at most
$e^{4L}$, so this follows by taking ratios and using
$|\log(a/b)|\ge1/\max(a,b)$ for distinct positive
integers. As $He^{-8L}\to\infty$, equality of rounded
differences $d_\xi-d_\eta$ implies equality of exact
differences, and different positions have different
rounded indices. Among $\xi,\eta\in\Lambda$ each
nonzero rounded difference has bounded multiplicity,
depending on $K$. For two different primes there
are at most two choices by unique factorization.
For one prime the exponents are bounded, and a zero
position allows at most two choices.

\proofstep{Balancing}
Let
\[
  A_{ij}=\mathbf1_{i=j}
     +\sum_{\substack{\xi\in\Lambda\\d_\xi=i-j}}|b_\xi|^2,
 \qquad B_0=1+\sum_{\xi\in\Lambda}|b_\xi|^2\ll e^{2L}.
\]
The last crude bound uses bounded coefficients. The
matrix is symmetric, has nonnegative entries and has
diagonal at least one. There exist $v_i>0$ with
\begin{equation}\label{eq:balancescale}
      \sum_j v_i A_{ij}v_j=1,\qquad
                    B_0^{-1}\le v_i\le1 .
\end{equation}
Indeed minimize
$\tfrac12\sum_{i,j}A_{ij}e^{z_i+z_j}-\sum_i z_i$
on the real coordinate space. The diagonal alone gives
a lower bound $\sum_i(e^{2z_i}/2-z_i)$ tending to infinity
with $\max|z_i|$. At the minimum set $v_i=e^{z_i}$.
The derivative equations give the asserted equality,
and the bounds follow from $A_{ii}\ge1$ and $\sum_jA_{ij}\le B_0$.

Extend $v_i$ by zero outside $I=\{1,\ldots,n_*\}$. For
any integer $s$,
\begin{equation}\label{eq:baltrans}
 \sum_i |\sqrt{v_i}-\sqrt{v_{i-s}}|^2
              \ll B_0 |s|\log(2+B_0).
\end{equation}
To see this compare \eqref{eq:balancescale} on $I$ and
$I+s$, with weights $v_i,v_{i-s}$ respectively.
The coefficient matrix depends only on differences.
Restrict both systems to $J=I\cap(I+s)$. In each system
the sum of all omitted terms is at most $|s|$ by
\eqref{eq:balancescale} and the symmetry of $A$. Subtract the two
restricted identities \eqref{eq:balancescale} indexed by $i\in J$, multiply by
$a_i=\log(v_i/v_{i-s})$ on $J$, and sum over $i$.
Thus
\[
    \frac12\sum_{i,j\in J}A_{ij}
       (a_i+a_j)(v_i v_j-v_{i-s}v_{j-s})
                      \le 2|s|\log B_0 .
\]
Each term is nonnegative. The diagonal alone contributes at least
$2\sum_{i\in J}(v_i-v_{i-s})^2$, by
$(x^2-y^2)\log(x/y)\ge2(x-y)^2$ for positive $x,y$.
This last inequality follows by differentiating
$\log t-2(t-1)/(t+1)$ for $t\ge1$. Dividing the
squared differences by $(\sqrt{v_i}+\sqrt{v_{i-s}})^2$
and allowing the edges proves \eqref{eq:baltrans}.

Put $P_{ij}=\sqrt{v_i v_j}M_{ij}$. We have
\begin{equation}\label{eq:amppeak}
                 \sum_{i,j}|P_{ij}|^2\gg n_* .
\end{equation}
Indeed take only the entries $i-j=d_\xi$ for
$\xi\in\Lambda$. The corresponding $W_H$ has modulus
bounded below by \eqref{eq:sincwindow}. The contributions
from all other positions, including the omitted higher
powers, are $O(H^{-2})$ there by separation, rapid
decay and $O(e^{2L})$ positions. The $O(H^{-1})$
entrywise error in \eqref{eq:ampkernel} contributes
$O(n_*^2/H^2)=o(n_*)$ to its own squared norm.
The sum from the principal entries before this error
is bounded below by a constant times
\[
     \sum_{i,j} v_i v_j(A_{ij}-\mathbf1_{i=j})
                           = n_*-\sum_i v_i^2 .
\]
If $v_i\le1/2$ for a quarter of the indices this is
$\gg n_*$. Otherwise more than half the indices up
to an $o(n_*)$ loss have both $v_i$ and
$v_{i-d_{\xi_0}}$ greater than $1/2$, since
$|d_{\xi_0}|=O(H)=o(n_*)$. The single nonzero shift
$\xi_0$ then gives the same bound.

\proofstep{Fourth moment}
Write $\|Q\|_2^2=\sum_{ij}|Q_{ij}|^2$ and
$\|Q\|_4^4=\|QQ^*\|_2^2$. We will use the triangle
inequality for the latter norm. Indeed
\[
  \|UV^*\|_2^2=\tr(U^*U V^*V)
      \le \|U^*U\|_2\|V^*V\|_2
      = \|U\|_4^2\|V\|_4^2
\]
and one can expand the product for a sum and apply
the triangle inequality for $\|\cdot\|_2$. Also
$\|Q\|_4\le\|Q\|_2$ by Cauchy--Schwarz in the summation index of $QQ^*$.

Consider any matrix $Q$ supported on $i-j=d_\xi$,
$\xi\in\Lambda$, whose entries there have modulus at
most $\sqrt{v_i v_j}|b_\xi|$. Then
$\sum_j|Q_{ij}|^2\le1$ for every $i$ and $\sum_i|Q_{ij}|^2\le1$ for every $j$,
by \eqref{eq:balancescale}.
Thus the diagonal of $QQ^*$ contributes at most $n_*$
to its squared norm. For $i\ne i'$ the supports of $j\mapsto Q_{ij}$
and $j\mapsto Q_{i'j}$ meet in
$O_K(1)$ indices by the difference count. Applying
Cauchy--Schwarz to the overlap gives for the other
entries a total at most
\[
               O_K(1)\sum_j\left(\sum_i|Q_{ij}|^2\right)^2
                      \ll_K n_* .
\]
Consequently $\|Q\|_4\ll n_*^{1/4}$. This estimate
also holds for the translate $(Q_{i-s,j})_{i,j\in I}$, with $Q_{i-s,j}=0$
for $i-s\notin I$, by the same calculation.

For the actual contribution of $\Lambda$ to $P$ in
\eqref{eq:ampkernel}, split the entries of the sum by
$i-j=d_\xi+s$, $s\in\Z$. For fixed $s$, the Fourier
multiplier in that term, including the phase, has
modulus at most $C(1+|s|)^{-4}$ by
\eqref{eq:sincwindow}. Replacing $\sqrt{v_i}$ by
$\sqrt{v_{i-s}}$ gives a translate $(Q_{i-s,j})$ of a matrix $Q$
of the preceding kind times this bound, since the
coefficient depends only on $\xi$ and $s$. The squared
$\|\cdot\|_2$ norm of the replacement error is at most
\[
  C^2 (1+|s|)^{-8}\sum_i
       |\sqrt{v_i}-\sqrt{v_{i-s}}|^2
          \sum_{\xi\in\Lambda}|b_\xi|^2
  \ll (1+|s|)^{-8} B_0^2 |s|\log(2+B_0)
\]
by \eqref{eq:baltrans}. Its norm is summable over $s$
with sum $O(B_0\sqrt{\log(2+B_0)})=o(n_*^{1/4})$.

The terms with $k>K$ give a matrix $Q'$ with
$\sup_i\sum_j|Q'_{ij}|\ll1$ and $\sup_j\sum_i|Q'_{ij}|\ll1$, by summability of their coefficients
and $\sup_t\sum_{j\in\Z}|W_H(t+j)|\ll1$.
Then $\sup_i\sum_{i'}|(Q'Q'^*)_{ii'}|\ll1$,
hence $\|Q'Q'^*\|_2^2=O(n_*)$.
Finally the entrywise remainder has $\|\cdot\|_2$ norm
$O(n_*/H)=o(n_*^{1/4})$. The triangle inequality gives
$\|P\|_4^4\ll n_*$. By Cauchy--Schwarz on the nonzero
eigenvalues of $PP^*$ and \eqref{eq:amppeak},
\[
      n_*^2\ll\|P\|_2^4\le \rank(P)\|P\|_4^4
                                      \ll N_B(T,H)n_* .
\]
This proves \eqref{eq:ampdiv}. The same argument for
the conjugate functions and coefficients proves the
assertion at negative heights.

\proofstep{Uniformity on logarithmic intervals}
Return to the original space $V$. First replace the prime
sum in \eqref{eq:ampliminf} by the sum over \emph{all}
integers $n$. Suppose to the contrary that along a sequence
$Z\to\infty$ we have $B_Z\to B_*$ in $V$, $\|B_Z\|=1$,
with
\begin{equation}\label{eq:movingcoeff}
   \sum_{Z^{1-\delta}<n\le Z}
                    |a_n(B_Z)|n^{-1/2}\ll\log Z .
\end{equation}
Such convergence can be arranged by compactness.
Write $r_\rho(B)$ for the completed residue at $\rho$,
zero at a regular point. We first quantify the suppression
of each fixed residue to the right of the critical line.
Fix $b=\Re\rho-1/2>0$. By
Lemma~\ref{lem:residuewindow} with $Y=Z^\delta$
and $A>4/\delta$ fixed we have
\begin{equation}\label{eq:offmoving}
              |r_\rho(B_Z)|\ll_\rho
                      (\log Z) Z^{-b}.
\end{equation}
Indeed \eqref{eq:movingcoeff} bounds the
unweighted sum by $O(\sqrt Z\log Z)$.
Take $\kappa$ as in that lemma.

To pass to the critical line we need control of all
off-line residues, including those at large heights.
Here finite dimension is useful. Put
$c_2=1-\delta/4$, $c_3=1-\delta/2$.
Starting with $V_1=V$, take
\[
   d_j=\sup\{\Re\rho-1/2>0:
                   r_\rho\text{ does not vanish on }V_j\}.
\]
Stop when the set is empty. Otherwise take a point
$\rho_j$ in this definition with
$\Re\rho_j-1/2>c_2 d_j$. Choose $E_j\in V_j$
with $r_{\rho_j}(E_j)=1$ and put
$V_{j+1}=V_j\cap\ker r_{\rho_j}$. Dimension drops
each time and the $d_j$ are nonincreasing. We have
\[
      B_Z=C_Z+\sum_j \lambda_{j,Z} E_j,\qquad
                 |\lambda_{j,Z}|\ll Z^{-c_2 d_j},
\]
where $C_Z$ lies in the final subspace. Indeed subtract
the terms successively, applying \eqref{eq:offmoving}
at $\rho_j$ and the earlier bounds. Thus $C_Z\to B_*$
and all poles of $\widehat C_Z$ and $\widehat B_*$ are
central, by reflection.

Use now $X=Z^{c_3}$, $J=(\delta/2)\log Z$, and $w$
as in the central-pole calculation in
Lemma~\ref{lem:shortsquare}. For fixed real $t$ put
\[
  \mathcal A_t(B)=\frac1J\sum_n a_n(B)n^{-1/2-it}
                      w\left(\frac{\log(X/n)}J\right).
\]
For each $E_j$ shift the line of integration in that
calculation to $\Re s=1/2+d_j+\epsilon$ with
$\epsilon>0$ small. No pole is crossed, and
\[
             \mathcal A_t(E_j)\ll_{t,\epsilon}
                      (1+J)^A X^{d_j+\epsilon}
\]
for some fixed $A$. Indeed on this line the disk
formula \eqref{eq:diskdiff} for the completed
combination with all its poles gives polynomial
growth, since each surviving pole is at distance
at least $\epsilon$. Stirling gives the same bound
for the finite part. Take sufficiently many integrations
by parts in the smooth kernel, choosing the horizontal
edges as in Lemma~\ref{lem:shortsquare}.
Taking $c_3(d_j+\epsilon)<c_2d_j$ makes this term
negligible after multiplication by $\lambda_{j,Z}$.

For $C_Z$ shift instead to $1/2-\kappa$. Now the
error is $O_t((1+J)^A e^{\kappa J}X^{-\kappa})=o(1)$.
All central residues with ordinates other than $t$
contribute $o(1)$ by the rapid decay of the transform
at $J(\gamma-t)$, local finiteness and the disk
count for the fixed list. The constants are uniform
since $C_Z$ stays bounded. We obtain
\[
        \lim_Z\mathcal A_t(B_Z)=r_{1/2+it}(B_*).
\]
By \eqref{eq:movingcoeff} the sum of the absolute
weights defining these Fourier averages is bounded.
The proof of \eqref{eq:bigres} uses only that bound,
convergence of the averages and local finiteness of
the residue support. It therefore applies to $B_*$.
The multiplicity truncation in \eqref{eq:smallrank}
for this \emph{fixed} combination gives
$N_{B_*}(T,T)=o(T\log T)$, contradicting
\eqref{eq:ampdiv} since $\|B_*\|=1$.

\proofstep{Unweighted sums}
The all-integer version of \eqref{eq:ampunweighted}
follows by choosing finitely many residue functionals
$r_\rho$ with $\Re\rho\ge1/2$ spanning $V^*$.
Indeed their common kernel is zero by reflection
and \eqref{eq:ampdiv}. Thus one of these residues
has modulus $\gg1$ for every unit vector of $V$.
Apply Lemma~\ref{lem:residuewindow} to this finite
list of possible points with fixed $A>4/\delta$
and $Y=Z^\delta$.

\proofstep{Rational primes alone}
Choose a finite set $\mathcal N'$ of prime powers with
$\max_{n\in\mathcal N'}|a_n(B)|/\sqrt n\gg\|B\|$ on $V$
as in the beginning of the proof, this time omitting
every rational prime dividing two or a discriminant
or a conductor of our list. This is possible since
a combination supported on powers of the omitted
primes would have absolutely summable coefficients
with weight $n^{-1/2}$, contrary to the all-integer
assertion for any nonzero combination.

Let $\chi$
be the even quadratic character of $\Q$ attached
to the square root of the product of the distinct
underlying primes of the elements of $\mathcal N'$. Using
the chosen basis, let $B^\chi$ be obtained by
twisting each member by the norm pullback of
$\chi$. This character is ramified at every place
above these primes since their field
extensions are unramified there. Thus all the
corresponding twisted factors are one. It follows
that $B\mapsto B-B^\chi$ is injective, so its norm
in the enlarged space is bounded below on $\|B\|=1$.

Outside a fixed finite set the coefficient at $p^k$
in $B-B^\chi$ is $(1-\chi(p)^k)a_{p^k}(B)$.
All even powers disappear. For $k\ge3$ the remaining
good terms weighted by $p^{-k/2}$ are summable
uniformly on the unit sphere, since they are
$O((\log p)p^{-k(1/2-1/9)})$ by
\cite[\S1, p.~178]{KS4}. Finitely many bad primes
give summable geometric tails by $\theta<1/2$.
Hence all terms other than good rational primes
contribute $o(1)$ to the weighted sum and $o(\sqrt Z)$
to the unweighted one. Applying both all-integer
bounds to $B-B^\chi$ proves the first two prime estimates.

For \eqref{eq:ampthin}, first decrease $\epsilon$
so that $0<\epsilon<\min(1/18,1/2-\theta)$.
Use the last assertion of Lemma~\ref{lem:residuewindow}
at the same finite spanning set of residues for
the enlarged space, taking the largest required
$C_\epsilon$. In the unweighted sum the good powers
$k\ge3$ contribute $O(Z^{4/9}\log^2 Z)$, since there are
at most $O(Z^{1/3}\log Z)$ of them and each is
$O(Z^{1/9}\log Z)$. The bad powers contribute
$O(Z^\theta\log Z)$ with a fixed $0\le\theta<1/2$.
Both are negligible at the chosen exponent.
\end{proof}

\subsection{A class function determines all power traces}\label{ssec:powertraces}
\sectionopening{In this subsection, we prove Theorem~\ref{thm:cyclic}: a class function $t$ whose discrepancies $\Delta_v=b_v-t(\Frob_v)$ satisfy \eqref{eq:weighted} or \eqref{eq:mass} restricts on each cyclic subgroup to the character of a two-dimensional representation and agrees with the traces almost everywhere. Corollaries~\ref{cor:windowcyclic} and~\ref{cor:shortdiv} give versions on short intervals and in terms of distinct zeros and poles, using Theorem~\ref{thm:ampdiv}.}

A class function of good prime traces need not be given as a
character. We first show that its restriction to each cyclic
subgroup is a character, without any rank hypothesis. By comparing
pairs of twists we will only require data at primes of
absolute degree one.

\begin{theorem}\label{thm:cyclic}
Let $H$ be a finite Galois quotient of $G_F$ and $t$ a class
function on it. Put $\Delta_v=b_v-t(\Frob_v)$ at good places.
Suppose that either of the following bounds holds:
\begin{align}
 \liminf_{\lambda\downarrow0}\lambda\sum_{f_v=1}
       |\Delta_v|(\log q_v)q_v^{-1/2-\lambda}&<\infty ,
                                                  \label{eq:weighted}\\
 \liminf_{\lambda\downarrow0}\lambda
       \sum_{\substack{f_v=1\\\Delta_v\ne0}}
       (\log q_v)q_v^{-3/7-\lambda}&<\infty .
                                                  \label{eq:mass}
\end{align}
The first holds, in particular, if $b_v$ is bounded at the good
places and there are $O(\sqrt X/\log X)$ discrepancies of
degree one up to $X$, by partial summation. The second holds
under the counting hypothesis in \eqref{eq:rank}. Under either
bound $b_v=t(\Frob_v)$ almost everywhere and
$\omega$ factors through $H$, say as $d$. For every
$g\in H$, if $a,b$ are the roots of $X^2-t(g)X+d(g)$, then
\[
 a^{\ord(g)}=b^{\ord(g)}=1,\qquad t(g^k)=a^k+b^k
                      \quad(k\in\Z).
\]
In particular $t(1)=2$ and the coefficients $c_R$ of
Lemma~\ref{lem:translate} are rational. The infinite factors
have type \eqref{eq:infty}, with $(2+t(c_w))/2$ trivial signs
at each real place $w$.
\end{theorem}

\begin{proof}
\proofstep{From counting to the weighted condition}
The argument in Theorem~\ref{thm:interval} gives
\begin{equation}\label{eq:eighth}
 \sum_v (1+|b_v|^8)(\log q_v)q_v^{-1-\lambda}
                    = O(1/\lambda)\qquad(0<\lambda<1).
\end{equation}
As in the proof of Theorem~\ref{thm:interval}, there are three
cases: $\pi$ has a solvable match (the solvable case); $\pi$ has a
quadratic self-twist (the quadratic case); or $\Sym^4(\pi)$ is
cuspidal (the remaining case), by \cite[Theorem 3.3.7(3)]{KS4} as in
the proof of Theorem~\ref{thm:interval}.
In the solvable case the roots are bounded at good places
outside a finite set.
In the quadratic case they are also bounded. Indeed the split
traces are sums of two unitary character values and the inert
traces vanish. In these cases use the zeta logarithmic derivative.
In the remaining case use
$x^4\ll 1+(x^2-3x+1)^2$ on $x\ge0$ and the last polynomial
of \eqref{eq:fourmom}. Here $\Sym^4(\pi)$ is automorphic on
$\GL_5$ by Kim's theorem, as recorded in \cite[\S1, p.~178]{KS4}.
The negative logarithmic derivative for
the fourth symmetric power times its dual has nonnegative
coefficients at every good prime power and a simple pole at one.
Keeping only the first powers proves \eqref{eq:eighth} by
\cite[\S3.2, (3.5)--(3.6)]{Thorner}.

Let $S$ be the primes with $f_v=1$ and $\Delta_v\ne0$. Under the
counting hypothesis in \eqref{eq:rank}, the sum of $\log q_v$
over $S$ up to $X$ is $O(X^{3/7})$. Partial summation gives
\eqref{eq:mass}, even with a limsup. Under either of the two
stated hypotheses we may take a sequence $\lambda\downarrow0$
on which the weighted sum in \eqref{eq:weighted}, including its
prefactor, stays bounded. In case \eqref{eq:mass} take a sequence
on which its left-hand expression is bounded and use
$|\Delta_v|^8\ll_t1+|b_v|^8$, \eqref{eq:eighth} and H\"older
with exponents $8,8/7$, since $1/2=1/8+(7/8)(3/7)$.
In particular the positive series in \eqref{eq:weighted} converges
for every $\lambda>0$ by comparison with a smaller parameter.

Enlarge $H$ to a common
quotient with $\omega$ by reciprocity, inflating $t$. Write $d$
for the character on this enlargement corresponding to $\omega$.

\proofstep{Class functions and logarithmic derivatives}
Every class function $u$ on this quotient is a complex linear
combination of characters induced from characters of cyclic
subgroups. Indeed the inner product with $\Ind_C^H\psi$ is the
inner product of the restriction with $\psi$ on $C$, by summing
the fixed cosets in the induced character. A function orthogonal
to all of them vanishes on all cyclic subgroups by the finite
Fourier expansion. For each $u$ choose one expression
\[
 u=\sum_j h_j\chi_{\Ind_{C_j}^H\psi_j}.
\]
We take the corresponding combination of Hecke functions over
the fixed fields $F_j$ of $C_j$ at the level of logarithmic
derivatives. For a finite order character $\eta$ of $F$ write
\[
 D_{u,\eta}(s)=\sum_j h_j
 D_{L_{F_j}(\,\cdot\,,\,\psi_j(\eta\circ N_{F_j/F}))}(s),
\]
using reciprocity for the finite characters. In this formula and
below the product of characters is pointwise multiplication.
Here good places exclude ramification of $\pi$, the enlarged
quotient and the chosen twist $\eta$. At such a place $v$,
with $g=\Frob_v$, the coefficient of
$(\log q_v)q_v^{-ks}$ before grouping equal norms is
\[
                       \eta_v^k u(g^k).
\]
In fact a cycle of length $f$ on the cosets of $C_j$ corresponds
to an upstairs prime of norm $q_v^f$ by the decomposition group
description \cite[Ch.~8, pp.~139--141]{ANT} and contributes only
for $f\mid k$. At such $k$ the $f$ fixed cosets of $g^k$ in this cycle
give the upstairs character value raised to $k/f$, each with
the same factor $\eta_v^k$. This accounts for the factor $f$
in the logarithm of the upstairs norm.

We use the analytic properties listed before Lemma~\ref{lem:boundary};
for the Hecke functions these are Hecke's and Tate's.

\proofstep{Cancellation by a rational quadratic twist}
At $v\mid p$ write $q_v=p^{f_v}$. For a quadratic character
$\chi$ of $\Q$ trivial at infinity set $\xi=\chi\circ N_{F/\Q}$
and put
\[
 A_\eta=D_{L(\,\cdot\,,\pi\otimes\eta)}-D_{t,\eta},
 \qquad B=A_\eta-A_{\eta\xi}.
\]
At good primes the coefficient of $(\log q_v)q_v^{-ks}$ in $B$
is
\[
 (1-\chi(p)^{f_vk})\eta_v^k
             \bigl(\alpha_v^k+\beta_v^k-t(\Frob_v^k)\bigr).
\]
Here $\chi(p)$ is the unramified value on a uniformizer.
This formula cancels both first powers of degree two and squares
of degree one, even though we assumed nothing about
either. All terms with $f_vk$ even vanish.

The remaining terms with $f_vk\ge3$ converge absolutely even at
$\Re s=1/2$. For $k\ge3$ each root has modulus at most $1+|b_v|$
by its quadratic equation and at most $q_v^\theta$, $\theta<1/2$,
by \cite[(3.2)]{Thorner}. The sum of the geometric tails is
\[
 \ll_t\sum_v (1+|b_v|^3)(\log q_v)q_v^{-3/2}<\infty
\]
by \eqref{eq:eighth}. For $k=1$ and $f_v\ge3$, use the same
H\"older inequality as above with exponents on $q_v$ equal to
$5/4$ and $11/28$, since $(5/4)/8+(7/8)(11/28)=1/2$.
The eighth moment converges at $5/4$, and
$\sum_{f_v\ge3}(\log q_v)q_v^{-11/28}$ converges since
$3\cdot11/28>1$ and at most $[F:\Q]$ primes lie above each $p$.
At each omitted place the full local logarithmic derivatives
are regular on the closed half-plane by the strict local bounds.

We verify the hypotheses of Lemma~\ref{lem:boundary}. Within each pair the gamma
factors agree because $\chi$ is trivial at infinity. The term
of degree one and exponent one is bounded in the absolute sum
by twice the discrepancy in \eqref{eq:weighted}, with the same
weights. All other terms are absolutely summable at $1/2$, so
\eqref{eq:boundary} holds. The lemma gives
\begin{equation}\label{eq:quadshift}
                         A_\eta=A_{\eta\xi}.
\end{equation}

\proofstep{Separating equal norms}
Take any odd rational prime $p$ unramified in $F$, away from
ramification of $\pi$ and of the enlarged quotient. Take $\chi$
from $\Q(\sqrt p)$, so that $\xi$ comes from $F(\sqrt p)$.
It is ramified at every $w\mid p$ since the valuation of $p$
is one. Here we use norm compatibility as in
Section~\ref{sec:split}. At $w$ a ramified twist of either
unramified inducing character is ramified, so the twisted local
factor of $\pi$ is one
\cite[Proposition 3.5, pp.~67--68]{JL}.
The same holds on the Hecke side because each $F_j$ is unramified
there and restriction leaves the inertia action unchanged.

For fixed $n\ge1$ let $a_w$ be the contribution of $w\mid p$
to the coefficient of $p^{-ns}$ in $A_1$, zero if $f_w\nmid n$.
Taking $\eta=1$ in \eqref{eq:quadshift} gives $\sum_{w\mid p}a_w=0$.
Fix one $v\mid p$. Choose $a\in\OO_F$ congruent to one modulo
$\pp_v$ and to $p$ modulo $\pp_w^2$ at all other $w\mid p$
by the Chinese remainder theorem. Then $a$ at $v$ and $a/p$
at all other $w\mid p$ are squares, since the square root of
one lifts by successive approximation at odd residue characteristic.
Thus the character $\eta$ from $F(\sqrt a)$ is trivial at $v$
and equals $\xi_w$ at every other $w\mid p$. Equation
\eqref{eq:quadshift} now gives
\[
                  a_v=\sum_{w\mid p,\ w\ne v}a_w.
\]
Together the two equations force $a_v=0$. Taking $n=kf_v$ gives
\[
               \alpha_v^k+\beta_v^k=t(\Frob_v^k),\qquad k\ge1.
\]
At $k=1$ this proves exact agreement at all these primes.
This is why we kept every finite factor when reflecting the orders.

By Chebotarev's theorem \cite[Theorem 8.31]{ANT} the power identity holds for each $g$ with the roots
of $X^2-t(g)X+d(g)$. At the identity the cases $k=2,3$ give
$t(1)^2-2=t(1)$ and $t(1)^3-3t(1)=t(1)$, whence $t(1)=2$.
For $m=\ord(g)$ the two $m$th powers have sum two and product one,
so both are one. This gives the assertion for all integers $k$.
Moreover $2d(g)=t(g)^2-t(g^2)$, so $d$ descends to the original
quotient. Applying the same argument to $m$ equal to the order
there gives the claimed order bound there too.

\proofstep{Rationality of the coefficients}
On each cyclic subgroup, $t$ is thus the sum of two characters.
Consequently $\sum_{x\in C}t(x)\overline{\chi_R(x)}\in\Z$ for every
cyclic $C\le H$, by orthogonality. Subtracting the sums
over generators of proper subgroups in order of increasing group
size shows integrality of the sum over generators alone.
Partitioning $H$ by the cyclic groups generated by its elements
gives $|H|c_R\in\Z$.

\proofstep{Infinite places}
We now return to $A_\eta$ for each finite order $\eta$.
The power identities cancel all terms except those at finitely
many places. Their full logarithmic derivatives and the gamma
terms are regular on $\Re s\ge1/2$. Reflection of orders as in
Lemma~\ref{lem:boundary} makes $\widehat A_\eta$ entire.
Formula~\eqref{eq:diskdiff}, with all residues zero, shows
that it is constant. In fact $A_\eta=0$. In the difference at
$4+iy$ and $2+iy$ the conductor constants cancel, and the
changes of gamma logarithmic derivatives are $O(1/|y|)$ at
infinity by $\Gamma(z+1)=z\Gamma(z)$.

Multiplying the difference
of the finite series by $m^{iy}$ and averaging over $|y|\le T$
thus gives zero in the limit. By absolute convergence the
$m$th coefficient times $m^{-4}-m^{-2}$ vanishes for every
$m\ge2$.

The multiplicities
of all gamma poles thus agree, with weights $h_j$ on the Hecke
side. At a complex place the weighted number of complex factors
is $t(1)=2$. At a real place $w$ the untwisted weighted counts of
the two real gamma shifts zero and one are
$(2+t(c_w))/2$ and $(2-t(c_w))/2$. Indeed each real embedding
above $w$ is a fixed coset carrying its sign, while a conjugate
pair of embeddings gives opposite signs and one complex gamma
factor. This is exactly the trace and dimension calculation for
each induced character. A quadratic sign twist at $w$ interchanges
these counts. All the shifts on this side thus have integral
nonnegative multiplicities, as $t$ restricts to a character on
$\langle c_w\rangle$. The shift and sign calculation of
Section~\ref{sec:finite} now gives \eqref{eq:infty} and the
asserted local signs.
\end{proof}

\begin{corollary}\label{cor:windowcyclic}
The conclusion of Theorem~\ref{thm:cyclic} holds if for
some fixed $0<\delta<1$ and a sequence $Z\to\infty$
either of the following holds.
\begin{equation}\label{eq:wintrace}
\begin{aligned}
 \sum_{\substack{Z^{1-\delta}<q_v\le Z\\f_v=1}}
        |\Delta_v|(\log q_v)q_v^{-1/2}&=O(\log Z),\\
 \sum_{\substack{Z^{1-\delta}<q_v\le Z\\f_v=1}}
        |\Delta_v|\log q_v&=o(\sqrt Z).
\end{aligned}
\end{equation}
In particular for the number $B_\delta(Z)$ of degree-one
discrepancies in the range $Z^{1-\delta}<q_v\le Z$ it suffices that
\[
  \liminf_{Z\to\infty}
  \frac{B_\delta(Z)\log Z}{Z^\kappa}=0,
   \qquad
   \kappa=\begin{cases}
       1/2&\text{if the discrepancies are bounded},\\
       3/7&\text{in general}.
     \end{cases}
\]
\end{corollary}

\begin{proof}
In the proof of Theorem~\ref{thm:cyclic} all remaining
terms in the quadratic difference are absolutely
summable at $1/2$, so on the moving interval their
unweighted absolute sum is $o(\sqrt Z)$. Apply
Theorem~\ref{thm:ampdiv} or Lemma~\ref{lem:shortsquare}
instead of Lemma~\ref{lem:boundary}. For example a
discrepancy count $O(\sqrt Y/\log Y)$ up to every
$Y$ in the stipulated intervals with a common constant,
for bounded discrepancies, suffices for the first
condition by partial summation on each interval. No
estimate between successive intervals is needed.

For the general counting assertion we use
\begin{equation}\label{eq:eighthshort}
       \sum_{q_v\le Z}(1+|b_v|^8)\log q_v\ll Z .
\end{equation}
We avoid a logarithmic loss as follows.
The nonnegative series $D(s)=\sum_n c_n n^{-s}$ used
in proving \eqref{eq:eighth}, after omission of the
bad factors, have $D(1+z)-A/z$ holomorphic on some
disk about zero. Take a nonnegative rapidly decreasing
function $g\ge1$ on $[-1,0]$ whose Fourier transform
is smooth and supported sufficiently near zero. One can
square the absolute value of the inverse transform of
a smooth bump of integral one and rescale. For small
$\lambda>0$ Fourier inversion gives
\[
   \sum_n c_n n^{-1-\lambda}g(\log n-\log Z)
       = A\int_0^\infty e^{-\lambda x}
                    g(x-\log Z)\,dx +O(1)=O(1).
\]
Indeed the pole term uses the Laplace integral and
the remainder is bounded on the compact Fourier
support, uniformly in $Z,\lambda$. Let $\lambda$
decrease to zero. Multiplying the resulting estimate
on $Z/e\le n\le Z$ by $Z$ and summing the successive
geometric intervals gives $\sum_{n\le Z}c_n\ll Z$.
Keeping just the first powers as before proves
\eqref{eq:eighthshort}. Thus H\"older bounds the
second sum of \eqref{eq:wintrace} by
$O(Z^{1/8}(B_\delta(Z)\log Z)^{7/8})$. This gives
the exponent $3/7$. For bounded discrepancies the
assertion is immediate.
\end{proof}

\begin{corollary}\label{cor:shortdiv}
Fix a unitary cusp $\pi$ as in Section~\ref{sec:classical}
with finite-order central character, and an irreducible
two-dimensional Artin representation $r$ over $F$.
For a Hecke character $\eta$ of order dividing two,
trivial at infinity, compare the two completed functions
\[
             \Lambda(s,\pi\otimes\eta),\qquad
             \Lambda(s,r\otimes\eta)
\]
without pole-removing factors. A match is equivalent
to the following condition. For each such $\eta$ there
are $H\to\infty$ and $T\ge0$ satisfying the size condition
in Theorem~\ref{thm:ampdiv}, possibly depending on $\eta$,
such that the number of distinct complex points with
$T<\Im s<T+H$ at which the orders differ is
$o(H\log H)$. Over $\Q$ just the trivial twist suffices.
\end{corollary}
\begin{proof}
For a match, the twisted pair is also a match and the
local comparison in Section~\ref{sec:finite} gives
equality. Conversely the finite character of $r$ is
a rational linear combination of characters induced
from cyclic subgroups. Indeed the spanning argument of
Theorem~\ref{thm:cyclic} uses columns with integral
multiplicities in an irreducible character basis.
A full-rank rational matrix permits the same solution
over $\Q$ for a rational target. At good primes the
induction formula gives the logarithmic derivative of
$r\otimes\eta$ as this combination of logarithmic
derivatives of Hecke functions with the norm twists.

It also holds for the bad factors and the gamma
factors, by the coset and inertia calculation for
\eqref{eq:inductionanalytic} below, which works for
each induced line. The conductor and discriminant
powers only add constants to logarithmic derivatives.
Equivalently one may clear the rational denominators
and compare meromorphic powers, using Artin
meromorphy \cite[Theorem 1.4 and following paragraph,
p.~4]{MR}.

\proofstep{Local equality}
Theorem~\ref{thm:ampdiv} applied to the difference
of logarithmic derivatives forces equality of the finite
series for every such $\eta$. Fix any good odd rational
prime $p$ and a place $v\mid p$. Choose a totally
positive element of $F$ locally square at $v$ and
of valuation one at every other place above $p$,
using weak approximation \cite[Theorem 7.20]{ANT}. Its quadratic character
is trivial at $v$ and ramified at all the other
places above $p$. There the twisted factors are one
on both sides, since the original parameters are
unramified. Over $\Q$ take $\eta=1$ directly.
The coefficients at $p^{f_v}$ and $p^{2f_v}$,
divided by $\log q_v$, now give equality of the
first two power traces at $v$, hence of the two
Euler polynomials. This proves the match.
\end{proof}

Thus a nonmatch differs in order at $\gg H\log H$
distinct locations in every indicated interval for
at least one \emph{fixed} quadratic or trivial twist.
This count includes a common zero of unequal
multiplicities. It does not yield a pole of an Artin
function.

\subsection{What unbounded traces would require}\label{ssec:unbounded}
\sectionopening{In this subsection, we show in Proposition~\ref{prop:realzeros} that, under the square-root counting bound \eqref{eq:sqrt}, a failure of Theorem~\ref{thm:cyclic} forces several multiple real zeros of a Dedekind zeta function; we then prove Theorem~\ref{thm:rank}, show that its bound is sharp (Proposition~\ref{prop:sixteen}) and give the positivity variant Corollary~\ref{cor:positive}.}

The square-root counting bound in Theorem~\ref{thm:cyclic}
required bounded traces. We show that to obstruct the conclusion
with unbounded traces, several distinct multiple real zeros have
to occur in a single number field. We impose no zero hypothesis
on a cuspidal function in this argument.

Let $E/F$ be finite Galois with group $H$, and suppose
$t:H\to\C$ is a class function with
\begin{equation}\label{eq:sqrt}
 \#\{v:f_v=1,\ q_v\le X,\ b_v\ne t(\Frob_v)\}
                         \ll\sqrt X/\log X .
\end{equation}
At good primes use $u=|t|^2$ and the polynomials
\[
\begin{aligned}
 Q_1(x)&=x-1,                         & Q_2(x)&=x^2-3x+1,\\
 Q_3(x)&=(x-1)(x^2-3x+1),            & Q_4(x)&=(x^2-3x+1)^2 .
\end{aligned}
\]

\begin{proposition}\label{prop:realzeros}
Suppose \eqref{eq:sqrt} holds but the conclusions of
Theorem~\ref{thm:cyclic} fail. Then, for any finite Galois
extension $M/F$ through which $u$ factors, $\zeta_M$ has three
distinct real zeros of order at least two at points satisfying
\begin{equation}\label{eq:betaj}
 \tfrac12<\beta_1\le\tfrac58,\qquad
 2\beta_1-\tfrac12\le\beta_2\le\tfrac34,\qquad
 2\beta_2-\beta_1\le\beta_3\le\tfrac78 .
\end{equation}
If in addition the group average of $Q_4(u)$ is one, there
is a fourth real zero with $2\beta_3-\beta_2\le\beta_4<1$.
\end{proposition}

\begin{proof}
\proofstep{The abscissae $\beta_j$}
The roots cannot be bounded off finitely many places by
\eqref{eq:weighted}. Hence the first four symmetric powers are
cuspidal by the alternatives in the proof of
Theorem~\ref{thm:interval} and the boundedness observation
following \eqref{eq:eighth}.

Use primes good for all the fields and functions in the
comparison and omit also the primes above two. Write
$x_{v,k}=|\alpha_v^k+\beta_v^k|^2$, where
$\beta_v$ denotes a Satake parameter, with no relation to
the real numbers $\beta_j$ below. Let $\mathcal E$ consist of
all $(v,k)$ with $f_vk\ge2$, together with the first powers
counted in \eqref{eq:sqrt}. For $0\le j\le4$ let $\beta_j$
be the abscissa of absolute convergence of
\[
         S_j(s)=\sum_{(v,k)\in\mathcal E}
                 (1+x_{v,k}^j)(\log q_v)q_v^{-ks}.
\]
We have $\beta_0\le1/2$ and $S_0(1/2+\lambda)=O(1/\lambda)$
for $0<\lambda\le1/2$. For the exceptional first powers this
is partial summation, for the others sum geometrically at each
rational prime and use
$\sum_p(\log p)p^{-1-2\lambda}\le-\zeta'/\zeta(1+2\lambda)$.
Also $\beta_4\le1$ by the proof of \eqref{eq:eighth}, retaining
all powers on its positive majorant. H\"older makes the
abscissae convex in $j$ since $1+x^j$ is comparable to
$\max(1,x)^j$. Thus $\beta_j\le1/2+j/8$.

\proofstep{The comparison functions}
Let $D_j$ be the negative logarithmic derivatives of the
following standard or Rankin--Selberg functions, with the bad
finite primes omitted and with no factors at infinity. Put
$P_i=\Sym^{2i}\pi\otimes\omega^{-i}$ for $i=1,2$. In order
use
\[
        P_1,\qquad P_2,\qquad P_1\times P_2,\qquad
                                      P_2\times\widetilde P_2 .
\]

Their coefficients at $(v,k)$ before the logarithm of the norm
are $Q_j(x_{v,k})$ by the calculation behind \eqref{eq:fourmom}.
The first three products are entire, including after twisting
one argument by a finite order character. In the third the
degrees are different. The fourth product has a simple pole at
one. All four are holomorphic on the open real interval $(0,1)$
by \cite[\S\S3.1--3.2, Theorem 3.1 and (3.5)--(3.6)]{Thorner}.
Here a pole of a gamma factor can only give a zero of the
finite function, and removal of finitely many finite Euler
factors only multiplies by entire functions. At one there is
no change of order on removal, by (3.2) and (3.4) of the
same reference.

\proofstep{Orthogonality to linear characters}
Put $G=\Gal(M/F)$. For a class function $h$ on $G$ write
$D_h^{\rm fin}$ for the negative logarithmic derivative
combination formed by cyclic induction as in
Theorem~\ref{thm:cyclic}, removing the same bad primes.
This is a well-defined linear map by the good coefficients in
absolute convergence. The residue of $D_h^{\rm fin}$ at one
is the group average of $h$, since for each induced line it
is the multiplicity of the trivial representation. For $j\le3$
we have
\begin{equation}\label{eq:linearQ}
     \langle Q_j(u),\nu\rangle=0
                     \quad\text{for every linear character $\nu$ of $G$}.
\end{equation}
Indeed compare $D_j$ twisted by $\bar\nu$ with
$D_{Q_j(u)\bar\nu}^{\rm fin}$. Their difference is supported
on $\mathcal E$ with absolute coefficients bounded by a
constant times those of $S_j$. Since $\beta_j<1$, they have
the same residue at one, zero by nonvanishing there of the
first function before taking logarithmic derivatives
\cite[p.~1]{Thorner}.

\proofstep{Poles at the abscissae}
Set $B_j=D_j-D_{Q_j(u)}^{\rm fin}$. For a sufficiently large
constant $C$ the series
\[
                         B_j+(C/2) S_0
\]
has nonnegative coefficients comparable to those of $S_j$,
since $Q_j$ is monic of degree $j$ and $u$ is bounded. If
$\beta_1\le1/2$, evaluating at $1/2+\lambda$ gives
$S_1(1/2+\lambda)=O(1/\lambda)$ because $B_1$ is meromorphic
with at most simple poles. Cauchy--Schwarz with $S_0$ gives
\eqref{eq:weighted}, contrary to assumption. Thus $\beta_1>1/2$.
Convexity gives the lower bounds in \eqref{eq:betaj} and
$\beta_4\ge 2\beta_3-\beta_2$. These numbers strictly increase.

Each $B_j$ has a pole of positive residue at $\beta_j$.
Indeed $S_0$ is holomorphic there. If the displayed positive
series extended holomorphically across its abscissa, a Taylor
expansion at a real point just to its right would converge at
a real point to its left. Such a disk of convergence exists by
taking the center sufficiently close to the abscissa in a
neighborhood of holomorphy. Expand each $q_v^{-ks}$ toward
the left at that center and sum the nonnegative Taylor terms
in either order. One obtains convergence of the original series
to the left of its abscissa, a contradiction. This forces a
pole, necessarily simple and of positive residue by positivity
to its right. If the average of $Q_4(u)$ is one the two
residues in $B_4$ at one cancel, so $\beta_4<1$.

\proofstep{The order function}
For $0<b<1$ define the class function $\Theta_b$ on $G$ by
\[
       \langle h,\Theta_b\rangle=-\operatorname*{res}_{s=b}
                                         D_h^{\rm fin}(s).
\]
This is the order function used in Heilbronn's argument
\cite[pp.~871--872]{Heilbronn}. Its restriction to every
cyclic subgroup $C'$ is a genuine character. Indeed its inner
product with each line there is the order of the corresponding
Hecke function over $M^{C'}$, by the coset formula and Frobenius
reciprocity. These orders are nonnegative integers. More
generally the same computation works for any subgroup and a
line on it by the equality of Euler coefficients after omitting
bad places. Removing factors has no effect on the orders since
the finite characters have modulus one on unramified elements.
In particular $\Theta_b(1)=\ord_b\zeta_M=m$ by the trivial
subgroup, so $|\Theta_b(g)|\le m$ for all $g$.

If $\beta_j<1$, the residue of $D_j$ there is nonpositive.
We have proved
\begin{equation}\label{eq:forcedorder}
                 \langle Q_j(u),\Theta_{\beta_j}\rangle>0 .
\end{equation}
In particular $m>0$ there. For $j\le3$ the value $m=1$ is
impossible. Indeed in that case $\Theta_{\beta_j}$
is a line by the elementary transfer argument of
Lemma~\ref{lem:overdescent} below, applied over $F$.
Its function $y$ is precisely the order function just
defined. The argument uses only induced lines and
the nonnegative integral orders of Hecke functions.
This contradicts \eqref{eq:linearQ} and \eqref{eq:forcedorder}.
This proves the proposition.
\end{proof}

Applying Theorem~1.1 of \cite{CompAH} to $M$ excludes real zeros
in $(1/2,1)$ and hence the situation of Proposition~\ref{prop:realzeros}.
The following proof does not use this result.

\begin{proof}[Proof of Theorem~\ref{thm:rank}]
\proofstep{The possible coefficients}
A match through $H$ gives $t=\tr r$ and rank four by
Lemma~\ref{lem:translate}. Conversely suppose \eqref{eq:rank}
holds. By Theorem~\ref{thm:cyclic} the traces agree almost
everywhere, including at places of residue degree at least two.
Lemma~\ref{lem:means}, evaluated by its Chebotarev part, and
reciprocity imply that all
linear characters have coefficient zero and
$\sum_R |c_R|^2=1$. Theorem~\ref{thm:cyclic} gives rational
coefficients and $\sum_R d_Rc_R=2$. Since the nonzero terms have
$\sum d_R^2<16$, the possible lists of degrees are
\[
              (2),\quad(3),\quad(2,2),\quad(2,3),\quad(2,2,2).
\]
A single coefficient must be $\pm1$, so its degree is two and its
value one. Two coefficients $a,b$ in degree two would satisfy
$a+b=1$ and $a^2+b^2=1$, forcing $ab=0$.

\proofstep{Degrees $(2,3)$}
For degrees $(2,3)$ the only solution with both coefficients
nonzero is $(-5/13,12/13)$. For any $g$ and eigenvalue of its two
representations, write $m,n$ for its respective multiplicities.
The restriction of $t$ to $\langle g\rangle$ has integral
multiplicities, so $13\mid 5m+n$. Since $0\le m\le2$ and
$0\le n\le3$ we get $(m,n)=(0,0)$ or $(2,3)$. Every element would
act by scalars, contradicting irreducibility.

\proofstep{Degrees $(2,2,2)$}
Suppose three degree-two representations occur. Write their
coefficients as $n_i/N$ in common lowest terms with $N>0$.
Then
\[
                  \sum_i n_i=N,\qquad \sum_i n_i^2=N^2.
\]
The case $N=1$ is impossible since all three are nonzero.
If $N$ were even, reduction of the second equality modulo four
would make all three numerators even. Also, an odd prime dividing
$N$ and one numerator would divide the other two, since modulo
that prime the two others are negatives of one another and their
squares sum to zero. Thus $N\ge3$ is coprime to every numerator.

For an eigenvalue at $g$, let $m_i\in\{0,1,2\}$ be its
multiplicities in the three representations. Since
$N\mid\sum_i n_i m_i$, it cannot happen that exactly two of
the $m_i$ are equal.
Indeed subtraction of that common value leaves a single numerator
times a nonzero integer of absolute value at most two. Thus either
the multiplicities coincide or they are $0,1,2$ in some order.
In the latter case, one representation is scalar at $g$, another
has one undetermined eigenvalue and the last has two. The only
possibility is a single other eigenvalue of respective
multiplicities $0,1,2$ in that order.

The three characters are distinct, so this latter case occurs
somewhere. Name the two representations scalar at that element
$R,T$, and the other $S$. On the normal subgroup $U$ where
both $R$ and $T$ act by scalars, write their scalar characters
as $\alpha,\beta$. They are distinct and invariant under
$H$-conjugation. The same multiplicity calculation at every element
of $U$ gives $\chi_S|_U=\alpha+\beta$, including when the scalar
values coincide. The two character lines are then $H$-invariant,
contradicting irreducibility of $S$.

\proofstep{Conclusion}
Thus $t$ is the character of one irreducible representation of
degree two, recovered on a minimal nonzero invariant subspace
of the column space. The identity for $2d$ in the proof of
Theorem~\ref{thm:cyclic} identifies its determinant. This gives
\eqref{eq:match}.
\end{proof}

The bound sixteen is sharp for the finite group argument.

\begin{proposition}\label{prop:sixteen}
Let $V$ be an irreducible two-dimensional representation of a
finite group $G$, let $B=C_2\times C_2$, put $f(1)=1$ and $f(a)=-1$
for $a\ne1$ in $B$, and let $t(g,a)=\chi_V(g)f(a)$ on $G\times B$.
Then $t$ restricts on each cyclic subgroup to a character with
determinant $\det V$, $\langle t,t\rangle=1$, $t$ is orthogonal to all
linear characters, and the matrix $(t(x^{-1}y))$ has rank sixteen;
but $t$ is not a character.
\end{proposition}

\begin{proof}
The restriction to each cyclic subgroup is a character with
determinant $\det V$ since $f(a^k)=f(a)^k$. Its squared norm is
one and it is orthogonal to all linear characters. But
\[
             f=\tfrac12(-1+\psi_1+\psi_2+\psi_3)
\]
for the three nontrivial characters $\psi_i$ of $B$. The translates thus
have rank sixteen by Lemma~\ref{lem:translate}, and the negative
coefficient shows that $t$ is not a character.
\end{proof}

For example one can
take for $V$ the permutation representation of $S_3$ on the sum-zero
plane, where a transposition exchanges the two eigenlines of
a three-cycle. Proposition~\ref{prop:sixteen} concerns the
group conditions alone. It does not provide automorphic traces.

\begin{corollary}\label{cor:positive}
In \eqref{eq:rank} one may replace the rank condition by positive
semidefiniteness of the matrix.
\end{corollary}
\begin{proof}
On each conjugated matrix entry in the proof of
Lemma~\ref{lem:translate} the matrix acts by $|H|c_R/d_R$.
Thus all $c_R$ are nonnegative. As in the theorem the linear
characters are absent and $\sum c_R^2=1$. Consequently
\[
 2=t(1)=\sum d_R c_R\ge2\sum c_R\ge2.
\]
Equality forces precisely one nonzero coefficient, equal to one,
in degree two. Conversely a degree-two character satisfies these
conditions by its matrix entry expansion.
\end{proof}

\subsection{A single residual trace comparison}\label{ssec:residual}
\sectionopening{In this subsection, we prove Theorem~\ref{thm:residual}: a match exists if and only if the traces reduce injectively to those of a residual representation at all but a sparse set of primes; Corollary~\ref{cor:resroots} gives a variant for roots of unity. The proof uses Theorem~\ref{thm:cyclic} and Lemma~\ref{lem:means}.}

A residual representation is continuous for the discrete topology
on its target. The next criterion needs no prior bound for the
degree or the conjugates of a trace. The characteristic is not
assumed to be prime to the order of the residual image. This
coprimality will follow from the second moment.

\begin{theorem}\label{thm:residual}
A match exists if and only if there are a rational prime $\ell$,
a residual representation
$\bar r:G_F\to\GL_2(\overline{\mathbf F}_\ell)$, a set $S$
containing the bad places, among them the places ramified in the fixed
field of $\ker\bar r$, with
$\#\{v\in S:f_v=1,\ q_v\le X\}\ll X^{3/7}/\log X$, and a
unital ring homomorphism
\[
 \nu:\Z[b_v:v\notin S]\longrightarrow\overline{\mathbf F}_\ell
\]
such that
\begin{equation}\label{eq:res}
 \nu(b_v)=\tr\bar r(\Frob_v)\quad(v\notin S),\qquad
 \nu\text{ is injective on }\{b_v:v\notin S\}.
\end{equation}
In any such comparison $\ell$ is odd and prime to the order of
the image of $\bar r$. Every such $\bar r$ has the same kernel as
the complex match. No comparison of residual determinants is needed.
\end{theorem}
\begin{proof}
\proofstep{The class function $t$}
Write $H$ for the image of $\bar r$, finite by compactness.
The set $S$ has zero logarithmic density by partial summation
on its degree-one part and convergence of $\sum_{f_v>1}q_v^{-1}$,
so each conjugacy class occurs outside it. Thus \eqref{eq:res}
gives a class function $t$ on $H$ with $t(\Frob_v)=b_v$ off $S$
and $\nu(t(g))=\tr g$ for every $g\in H$. Theorem~\ref{thm:cyclic}
gives the cyclic characters and upgrades agreement to almost
everywhere. In particular $t(1)=2$ and
$|H|^{-1}\sum_g|t(g)|^2=1$ by Lemma~\ref{lem:means}.

\proofstep{Cyclic roots and reduction}
Write $|H|=\ell^a M$ with $\ell\nmid M$. If $h$ has order a
power of $\ell$, both residual eigenvalues are one. Then
$\nu(t(h))=\nu(t(1))$, so $t(h)=2$. This is the only use of
injectivity after constructing $t$. Applied to $h=g^M$, it
shows that both complex cyclic roots at $g$ are $M$th roots of
unity, because their $M$th powers have modulus one and sum two.

Extend $\nu$ to $\Z[\zeta_M]$ with $\zeta_M$ a primitive $M$th
root. In detail the original ring $A=\Z[t(H)]$ is contained in
$B=\Z[\zeta_M]$, finite as an $A$-module, and $A/\ker\nu$ is
a finite field. If $(\ker\nu)B=B$, expressing module generators
in terms of themselves by a matrix with entries in $\ker\nu$
would make the determinant of the identity minus this matrix
annihilate $B$. The determinant is one modulo $\ker\nu$, an
impossibility. Thus $B/(\ker\nu)B$ has a field quotient, which
embeds into $\overline{\mathbf F}_\ell$ over the given residue
field. Reduction is injective on the $M$th roots since the
factorization of $X^M-1$ reduces to a separable polynomial.

For $\ell$ odd, the first and second power sums recover the
determinant as well as the trace, so reduction sends the complex
root pair at $g$ to its residual eigenvalue pair. For $\ell=2$
the first and third power sums recover the determinant when
the trace is nonzero, since $p_3=p_1^3-3p_1\det$. At trace zero
the two reduced roots coincide, as do the two residual eigenvalues.
Thus in either characteristic the \emph{ratios} agree up to
inversion, which suffices for the next step.

\proofstep{The projective action}
Let $J$ be the image in $\mathrm{PGL}_2(\overline{\mathbf F}_\ell)$,
$n=|J|$. Write $[\lambda]$ for the unique complex $M$th root
reducing to an $M$th root $\lambda$ in the residue field. This
lift is multiplicative. The function $|t|^2$ descends to $J$,
where it takes the value
\[
                         2+[\lambda]+[\lambda]^{-1}
\]
for eigenvalue ratio $\lambda$. Its average on $J$ is one.

Let $\Omega$ be the finite set of points of the projective line
with nonidentity stabilizer. Put $N=|\Omega|$, let $r$ count its
$J$-orbits and let $u$ count the nonidentity projective elements
with a repeated eigenvalue. They have one fixed point each by
Jordan form. Every other nonidentity element has two.
Counting incidences with nonidentity elements gives
\[
             rn-N=2(n-1)-u,\qquad N\le2(n-1)-u .
\]
At a point $y\in\Omega$ choose coordinates making it infinity.
Its stabilizer $J_y$ consists of affine maps $z\mapsto az+b$.
The lifted multiplier $[a]$ is a character on $J_y$. Its sum
over $J_y$ is zero except when every multiplier is one, in which
case the sum is $|J_y|$. Let $s$ count the orbits with this last
property. Summing over all points gives $sn$. On the other hand
an element with two fixed points contributes the two inverse
multipliers. A nonidentity element with one fixed point contributes
one and the identity contributes $N$. Thus
\[
         n=\sum_{J}|t|^2=2n+sn-N+2+u,\qquad
         N-u=(1+s)n+2,\qquad r=3+s .
\]
The upper bound for $N$ forces $s=0$ and $r=3$.

If $\ell\mid n$, there exists a nonidentity element of order
$\ell$. Indeed cyclic rotation on the $n^{\ell-1}$ tuples of
length $\ell$ with product one leaves a number of constant tuples
divisible by $\ell$, including the identity tuple. Such an element
has one fixed point. At that point the stabilizer has a translation
subgroup of size $q\ge2$. More generally a stabilizer of size
$qm$ with translation subgroup of size $q$ has $q-1$ nonidentity
elements with just one fixed point.

Since those elements occur
at no other point, that orbit contributes $n(2-q)/(qm)$ to
$N-u$. One orbit therefore contributes at most zero. The other
two contribute at most $n/2$ each since their stabilizers are
nontrivial. This contradicts $N-u=n+2$. Hence $\ell\nmid n$.
The scalar kernel has order prime to $\ell$ as a subgroup of
the multiplicative group of a finite field, so $\ell\nmid|H|$.
If $\ell=2$ then all three stabilizers have odd orders at least
three, forcing $N\le n$ and the same contradiction.

\proofstep{Lifting the matrices}
We now have $M=|H|$. Choose a finite field $k$ containing the
matrix entries and all reductions of $M$th roots. It is generated
by a single element over $\mathbf F_\ell$. Indeed a finite
multiplicative subgroup of a field is cyclic, since its exponent
is attained by multiplying elements of the largest prime power
orders and $X^e-1$ has at most $e$ roots for exponent $e$.
Lift the monic minimal polynomial of a generator to a monic
$f\in\Z[X]$ and put
\[
 B_j=(\Z/\ell^j\Z)[X]/(f),\qquad B_\infty=\varprojlim B_j .
\]
Here $B_1=k$. The remainder bases show that a nonzero element
of $B_\infty$ is a finite power of $\ell$ times a unit. Indeed
divide out the largest power common to all its coefficients and
invert the remaining element first modulo $\ell$, then by the
geometric series for the error divisible by $\ell$. Thus the limit
is an integral domain of characteristic zero.

Given a representation modulo $\ell^j$, starting with $H$ on
$k^2$, take arbitrary matrix lifts $A_g$ in $B_{j+1}$. They are
invertible by reduction. Write
\[
       A_gA_h=(1+\ell^j c(g,h))A_{gh},\qquad c(g,h)\in M_2(k),
\]
using the identification $\ell^j B_{j+1}=k$ as $k$-modules.
Associativity gives
\[
 c(g,h)+c(gh,x)=g c(h,x)g^{-1}+c(g,hx).
\]
Average over $x$ and put $b(g)=|H|^{-1}\sum_x c(g,x)$. Then
$c(g,h)=b(g)+g b(h)g^{-1}-b(gh)$, so replacing $A_g$ by
$(1-\ell^j b(g))A_g$ makes the lifts multiplicative.
Iteration gives a representation over $B_\infty$.

Each $M$th root in $k$ lifts uniquely to an $M$th root in this
ring. At each step the correction modulo $\ell^{j+1}$ is given
by a linear equation with invertible coefficient $M X^{M-1}$.
The lifted generator corresponding to $\nu(\zeta_M)$ is primitive,
so we can identify its field with $\Q(\zeta_M)$ in the prescribed
order by \cite[Theorem 6.4(a), p.~99]{ANT}. The matrices have
$M$th power one, and their eigenvalues are the unique lifted
roots giving the residual eigenvalues. Hence their traces equal
$t$ under this identification.

The field generated over this
cyclotomic field by all matrix entries embeds into $\C$ extending
the identification. Indeed choose a maximal algebraically independent
subset of the finitely many generators, map it to independent
complex numbers by avoiding countably many algebraic values at each
step, then extend over the remaining algebraic generators by taking
roots. This gives a complex representation with character $t$.
Its norm proves irreducibility, and the power identity in
Theorem~\ref{thm:cyclic} identifies the determinant. Inflation
gives the match.

\proofstep{The field cut out by the comparison}
The lift of $H$ is faithful, since a matrix lifting to the identity
already reduces to the identity in $H$. The embedding into $\C$
preserves this property. Inflation therefore gives $\ker r=\ker\bar r$,
and uniqueness of the match gives the assertion for every comparison.
In particular $L=\overline F^{\ker\bar r}$ is a fixed field on which
the normalized split-prime mean is two. Indeed, at split places outside
a finite set the trace is two, and Lemma~\ref{lem:means} applied to
the identity class gives the claim. This calculation requires no solvability hypothesis.

\proofstep{The converse}
Conversely let $r$ be a match of exponent $M$ and take $K=\Q(\zeta_M)$.
Its traces are sums of two $M$th roots of unity, hence integral
with all conjugates of modulus at most two.
We show that the matrices themselves can be reduced. Diagonalize
a nonscalar element $A$ of the image, with distinct eigenvalues
in $K$. Such an element exists by irreducibility. The traces of
$g,Ag$ determine the diagonal entries of every image matrix $g$
over $K$. Choose $B$ with nonzero upper right entry and rescale the
basis so $B_{12}=1$. Choose $C$ with $C_{21}\ne0$. Both choices
are possible by irreducibility. From
\[
 g_{21}=(Bg)_{11}-B_{11}g_{11},\qquad
 g_{12}=\big((gC)_{11}-g_{11}C_{11}\big)/C_{21}
\]
all entries belong to $K$. In the second formula $C_{21}$ is
already known from the first.

Clear the finitely many denominators
by a common nonzero rational integer $m$. Choose
$\ell>4^{[K:\Q]}$ prime to $m$. The ring $\OO_K/\ell\OO_K$
is nonzero since $1/\ell$ is not integral, and finite since $\OO_K$
is a finitely generated $\Z$-module \cite[Corollary 2.30]{ANT}. A maximal ideal gives a finite residue
field which embeds in $\overline{\mathbf F}_\ell$. Reduction extends
over $1/m$ and sends inverse pairs to inverse pairs. It gives the
required continuous residual representation through the same finite
group.

For distinct trace values their difference is an algebraic
integer with all conjugates bounded by four. The nonzero constant
term of its monic minimal polynomial has modulus at most
$4^{[K:\Q]}<\ell$; if the difference lay in the maximal ideal, this
constant term would be a nonzero element of that ideal intersected
with $\Z$, namely $\ell\Z$, of modulus less than $\ell$, which is
impossible. Thus no two
distinct trace values reduce to the same element.
\end{proof}

In particular, for traces in the integers of a number field of
degree $d$ with every conjugate of modulus at most two, a single
residual trace comparison off the indicated exceptional set with
$\ell>4^d$ suffices. The identical constant-term argument proves
injectivity (for $\delta$ the difference of two distinct traces, extend
$\nu$ by lying-over to the integral closure of $\Z[b_v:v\notin S]$ in a
Galois closure, so that $\nu(\delta)=0$ would put $N(\delta)$ in
$\ell\Z$). There is also a variant without any numerical bound.

\begin{corollary}\label{cor:resroots}
Suppose the two roots are $M$th roots of unity off a set $S$ as in
Theorem~\ref{thm:residual}. Then $\pi$ has a match as soon as there are a
residual representation and a reduction of $\Z[\zeta_M]$ in characteristic
$\ell\nmid M$ such that the full good quadratic polynomials agree
after reduction for $v\notin S$.
\end{corollary}
\begin{proof}
The roots reduce injectively on the $M$th roots of
unity. Thus a residual conjugacy class determines the
original complex pair and gives $t$ on the residual
image $H$, since every class is represented outside
$S$. Theorem~\ref{thm:cyclic} applies and shows that
the recovered roots have orders dividing $\gcd(M,|H|)$
by comparing the determinants at good primes.
Every element of $\ell$-power order has both
residual eigenvalues one, hence $t=2$ there.
The projective count and matrix lifting argument of
Theorem~\ref{thm:residual} now apply. The reduction
can be extended to the ring generated by the
$|H|$th roots and $\zeta_M$ by the same finite-module
argument.
\end{proof}

\section{The totally odd case and examples in every signature}\label{sec:odd}
\sectionopening{In this section, we prove Theorem~\ref{thm:odd}, which identifies totally odd cuspidal eigensystems at the distinguished Laplace values with holomorphic Hilbert forms of parallel weight one and hence with totally odd Artin representations; we compare classical and holomorphic forms in other weights over $\Q$ (Lemma~\ref{lem:posweights}), and realize every sign pattern at the real places (Proposition~\ref{prop:signs}).}

\begin{theorem}\label{thm:odd}
Let $F$ be totally real. At the distinguished Laplace values,
cuspidal eigensystems with every $k_w$ odd correspond bijectively
to two-dimensional irreducible Artin representations with
$\det r(c_w)=-1$ at every infinite place. Eigensystems here are
identified by their good polynomials almost everywhere. Their
least levels and all the associated spaces are given by
Theorem~\ref{thm:level}.
\end{theorem}
\begin{proof}
\proofstep{A vector of weight one}
Start with a cuspidal constituent attached to the family.
By Lemma~\ref{lem:arch} every infinite factor is $I(1,\sgn)$.
It has a weight $+1$ line even if the original weight was negative.
Take these lines and the minimal finite lines given by the local
newform theorem, before using any Galois representation. The product
is a nonzero vector. Its good roots are unchanged wherever both
levels are unramified.

\proofstep{Holomorphy}
At weight one the adjoint of $X_-$ is $-X_+$ since the real Lie
algebra acts by skew-adjoint derivatives of unitary translations.
Thus \eqref{eq:ladder} gives
$\|X_-f\|^2=\langle(\Delta_1-1/4)f,f\rangle=0$
in the cuspidal inner product at each place. On the classical
section $X_-^{(1)}=y\partial_y-iy\partial_x-1/2$, so
\[
 h_{\aaI}(z)=
 \frac{(\mathrm N\aaI)^{1/2}}{\prod_w y_w^{1/2}} f_{\aaI}(z)
\]
satisfies the holomorphic Cauchy--Riemann equations in all variables.
Here $\mathrm N\aaI$ is the positive ideal norm extended
multiplicatively to fractional ideals. Indeed division by $\sqrt y$
removes the constant $-1/2$ from the differential equation. The
transformation of the height by $\det(g)y/|cz+d|^2$ changes the
unitary slash into the holomorphic factor
$\det(g)^{1/2}/(cz+d)$ at each place, with the indicated constant
normalization per component.

The cusp condition persists. More
explicitly, at a cusp take the Fourier coefficient in the horizontal
variables at a frequency $\xi$ of the dual period lattice. The
Cauchy--Riemann equations give a constant times
$\exp(-2\pi\sum_w \xi_w y_w)$ by integration by parts. The zero
coefficient vanishes and any negative coordinate contradicts polynomial
growth as that height goes to infinity. A nonzero dual frequency has
no zero coordinate since the rational dual of $F$ is $F$ via the
trace pairing, which is nondegenerate by pairing $x\ne0$ with
$x^{-1}$. The same reasoning at any slash uses the transformed
coordinates, bounded by powers of the heights and their inverses
on compact horizontal sets. This is precisely holomorphic cuspidality.

\proofstep{The Galois representation}
Thus we have a holomorphic Hilbert cusp newform of parallel weight
one, in the adelic sense of a holomorphic vector on the minimal
finite lines. Substituting into \eqref{eq:T} gives the operator
\[
 h_{\aaI}\longmapsto
 \frac{1}{q_v}\sum_{\beta\in\aaI/\aaI\pp_v}
 h_{\aaI\pp_v}(z+\beta)+\chi(\pp_v)h_{\aaI/\pp_v}(z).
\]
In particular there is no norm shift of the eigenvalue at weight
one. The good polynomial is $X^2-b_vX+\omega_v(\varpi_v)$.
The weight-one attachment theorem of Rogawski--Tunnell and Wiles
as stated in \cite[pp.~195--196]{PS} and \cite[p.~2]{DW}
gives a finite representation with these polynomials; its total
oddness is part of the cited result. It is irreducible, since a sum
$\chi_1\oplus\chi_2$ of characters would give
${\cal M}_F(b_v\overline{\chi_{1,v}(\varpi_v)})\in\{1,2\}$, contradicting
Lemma~\ref{lem:means}. Over $\Q$ this is also \cite[Theorem 4.1]{DS}; the argument above does not depend on it. The normalization uses arithmetic
Frobenius as in \eqref{eq:match}.

\proofstep{The converse}
Conversely the totally real base, finite image, irreducibility and
oddness at every real place are exactly the hypotheses of
Pilloni--Stroh \cite[Theorem 0.3, p.~196]{PS}. The resulting
cuspidal weight-one form supplies a match: as over $\Q$ in the next
paragraph, componentwise, $f=y^{1/2}h$ satisfies $X_-f=0$, so
\eqref{eq:ladder} gives $\Delta_1f=f/4$, and the cusp and growth
conditions carry over. Theorem~\ref{thm:level}
recovers the entire range of odd weights with its dimensions
and proves uniqueness of the eigensystem.
\end{proof}

\paragraph{Other positive weights over $\Q$.}
The same calculation confirms the normalization away from weight one.

\begin{lemma}\label{lem:posweights}
Let $k\ge1$, $N\ge1$, $\chi$ a Dirichlet character modulo $N$, and
$f=y^{k/2}g$. Then $f$ is a cuspidal Maass form of weight $k$ for
$\Gamma_0(N)$ and character $\chi$ with Laplace value $k(2-k)/4$
if and only if $g$ is a holomorphic cusp form of weight $k$ and
character $\chi$. In that case, for every $n\ge1$,
\begin{equation}\label{eq:Hnhol}
 y^{-k/2} H_n f(z)=
 n^{(k-1)/2}\sum_{ad=n,\ a,d>0}\frac{\chi(a)}{d^k}
             \sum_{j\bmod d} g((az+j)/d).
\end{equation}
\end{lemma}

\begin{proof}
We have
\[
 X_-^{(k)}f=y^{1+k/2}(\partial_y-i\partial_x)g,\qquad
 \|X_-^{(k)} f\|^2=\langle(\Delta_k-k(2-k)/4)f,f\rangle .
\]
Use the second identity in the cuspidal space and
\eqref{eq:ladder} for the reverse implication. The transformation
law follows by taking the $k$th power of the weight-one factor.
The Fourier argument above excludes all nonpositive indices at each
cusp. Conversely a holomorphic cusp expansion has exponential decay
there, which persists after multiplication by $y^{k/2}$.
Direct substitution into \eqref{eq:Hn} gives \eqref{eq:Hnhol}.
\end{proof}

Thus the usual holomorphic Hecke operator with prefactor $n^{k-1}$
is divided by $n^{(k-1)/2}$ in our normalization.

\begin{proposition}[Prescribed signs with unrestricted level]\label{prop:signs}
For any number field, prescribe at each real place one of
$1_2,-1_2,\diag(1,-1)$ up to conjugacy. There exists an
irreducible Artin representation with those conjugations and a
cuspidal partner. Thus every integral weight tuple occurs for
some level and character, with either reflection sign allowed
independently at the zero weights.
\end{proposition}
\begin{proof}
\proofstep{An $S_3$-extension}
Choose two distinct finite places, the second of odd residue
characteristic. By weak approximation \cite[Theorem 7.20]{ANT} on the three nonleading
coefficients choose a monic cubic over $F$ satisfying the following
open requirements.
\begin{itemize}
\item At each scalar real place it has three distinct real roots,
and at each mixed place just one real root. One can approximate
$X^3-X$ and $X^3+X$ respectively, preserving the sign of the
discriminant.
\item At the first finite place all three coefficients have
positive valuation and the constant has valuation one.
\item At the second the polynomial is integral and reduces to
$X(X^2-u)$ with $u$ a nonsquare in the residue field. Such a
unit exists because squaring on the nonzero elements has kernel
of order two.
\end{itemize}
A root in $F$ would be integral at the first place by monicity,
then divisible by the maximal ideal by reduction. All terms except
the constant would have valuation at least two, an impossibility.
Thus the cubic is irreducible. Its discriminant reduces at the
second place to $4u^3$, a nonsquare, hence is nonsquare in $F$.
The transitive group on the roots is therefore $S_3$, since the
product of root differences would be fixed by a group in $A_3$.

\proofstep{The representation}
On the plane of coordinate sum zero in the permutation representation
a three-cycle has the two distinct primitive cube roots as eigenvalues.
A transposition exchanges the two eigenlines, proving irreducibility.
Complex conjugation is the identity or a transposition according to
the two root patterns. Choose $a\in F^\times$ negative exactly at
the real places designated $-1_2$ and twist by the character on
$\sqrt a$. This realizes the required signs and keeps the image
solvable as a quotient of a subgroup of $S_3\times\{\pm1\}$.
Theorems~\ref{thm:split} and \ref{thm:level} give the forms.
\end{proof}

\section{Two reductions of the global hypotheses}\label{sec:reductions}
\sectionopening{In this section, we separate two questions. Given a compact parameter, what forces its image to be finite? Given a conductor bound, which Hecke functions must we compare with the cusp form? Proposition~\ref{prop:gap} answers the first question and Theorems~\ref{thm:finitehecke} and~\ref{thm:onehecke} answer the second.}

\subsection{The finite-image step in a compact group}
\label{ssec:compactgap}
\sectionopening{In this subsection, we show that it suffices to isolate the trace of the identity among the good Hecke traces. The construction of the compact parameter in Proposition~\ref{prop:gap} remains a hypothesis.}

The compact group argument develops a suggestion in \cite{CT}.
We give the proof here independently.

Suppose there are a compact Hausdorff group $P$, a continuous
surjective homomorphism $p:P\to G_F$ with connected kernel, and a continuous
unitary representation $R:P\to\mathrm U(2)$. Suppose that for almost
every $v$ there exists $x_v\in P$ projecting to a lift of arithmetic
Frobenius, with $\tr R(x_v)=b_v$. Require that the union of the
conjugacy classes of the $x_v$ remain dense after any finite deletion.
The existence of these data is a hypothesis. One may also start with a group having a central subgroup
isomorphic to $\R$ on which both $p$ and $R$ are trivial, provided the
quotient by it is the above compact group; the results below apply to
that quotient.

\begin{proposition}\label{prop:gap}
Under these assumptions $\pi$ has a match if and only if there
is a constant $\delta>0$ such that at almost every good prime
\[
 b_v=2\quad\text{or}\quad |2-b_v|\ge\delta.
\]
In particular the gap follows if the traces are algebraic integers
of bounded degree with all their conjugates bounded by a common
constant.
\end{proposition}
\begin{proof}
A match gives only finitely many traces. Conversely the trace gap
extends to $P$ by density, continuity and conjugacy invariance.
A unitary matrix of trace two has both eigenvalues one by equality
of their real parts with one, and is the identity. Thus $\ker R$
is the preimage of the open disk of radius $\delta$ about two
under $\tr R$. Its cosets cover $P$ disjointly, so compactness gives
finite index. Connectedness implies $R(\ker p)=1$ since its image
is a connected subset of a finite group. Choose lifts to define
$r(g)=R(x)$ whenever $p(x)=g$. Two choices differ by $\ker p$, and
multiplying lifts proves multiplicativity. The map $p$ is a quotient
map since its source is compact and its target Hausdorff, hence
$r$ is continuous. Its traces agree with $b_v$ at almost all $v$.
The twisted first mean excludes a sum of characters, and
Theorem~\ref{thm:rank} applied to $\tr r$ identifies the determinant
and yields the match.

Finally for an algebraic integer of degree $d$ whose conjugates have
moduli at most $C$, the coefficient of degree $d-j$ in its monic
minimal polynomial has absolute value at most $\binom dj C^j$.
For bounded $d$ there are finitely many such integer polynomials
and finitely many roots, giving the asserted gap.
\end{proof}

The bounded-degree qualification matters. The numbers
$2\cos(2\pi/n)$ are integral sums of roots of unity with all
conjugates in $[-2,2]$, yet approach two from below. Also, the
connected-kernel hypothesis is a separate restriction. A finite
factor in the kernel could carry a nontrivial finite representation
of its own.

\subsection{The trace distribution of a compact parameter}
\label{ssec:compactlaw}
\sectionopening{In this subsection, we determine the trace distribution in the infinite-image case. The resulting measure has no atoms, so a single atom suffices for a match under the hypotheses of Theorem~\ref{thm:compact}.}

Retain the compact group hypothesis of Proposition~\ref{prop:gap}
and \eqref{eq:infty}, and put $K=R(P)\subset\mathrm U(2)$.
Assume a left-invariant probability measure $\mu$ on $K$ satisfies
\begin{equation}\label{eq:distribution}
 {\cal M}_F(u(b_v))=\int_K u(\tr g)\,d\mu(g)
 \qquad\text{for all continuous }u\text{ on }|z|\le2 .
\end{equation}
This additional hypothesis concerns only the trace distribution.

\begin{theorem}\label{thm:compact}
Under these hypotheses either $K$ is finite and $\pi$ has a match,
or $K$ contains $\mathrm{SU}(2)$ and $\pi$ has no match. In either case
$D=\det K$ is finite, and in the second case
\[
 {\cal M}_F(u(b_v))=
 \frac1{|D|}\sum_{\delta\in D}
 \int_{-2}^2 u(z_\delta t)
           \frac{\sqrt{4-t^2}}{2\pi}\,dt,
 \qquad z_\delta^2=\delta .
\]
In particular any atom, including at zero, forces a match.
\end{theorem}
\begin{proof}
Write $\omega$ also for its pullback from $G_F$ to $P$.
The identity $\tr R(x)=\omega(x)\overline{\tr R(x)}$ holds
on the dense set of conjugates of the $x_v$ by unitarity of $\pi$,
hence everywhere. Since the determinant of a unitary two by two
matrix relates its trace to the conjugate trace by the same rule,
$\det R(x)=\omega(x)$ near the identity where the trace is nonzero.
The character $(\det R)/\omega$ thus has open kernel and finite
image by compactness. In particular $D$ is finite.

If $K$ is finite the gap holds. Conversely a match gives a gap
which forces $K$ finite by Proposition~\ref{prop:gap} and its proof.
Assume henceforth that $K$ is infinite. Its intersection with
$\mathrm{SU}(2)$ is infinite and compact, being the kernel of the
determinant on $K$, which has finite index $|D|$. It contains a sequence
of nonidentity elements tending to one, by multiplying a converging
sequence by the inverse of its limit. Write the resulting elements
in orthonormal bases as $\diag(e^{i\theta_j},e^{-i\theta_j})$
with $\theta_j>0$ tending to zero. Pass to a subsequence with
the changes of basis convergent. Taking powers with exponent
$\lfloor t/\theta_j\rfloor$ shows that $K$ contains, in the
limiting basis, the entire circle
$T=\{\diag(e^{it},e^{-it})\mid t\in\R\}$.

If every element of $K$ normalizes $T$, it permutes the two
coordinate lines, the common eigenlines of $T$. For a diagonal
group the average of $|\tr g|^2$ is two. Indeed both cross terms
are nontrivial characters by restriction to $T$, and their integrals
vanish by translation invariance. This contradicts Lemma~\ref{lem:means}
and \eqref{eq:distribution}. Otherwise the sign of the permutation
of the lines pulls back to a nontrivial quadratic character on $P$.
It kills $\ker p$ by connectedness and descends to $G_F$.
At good Frobenius classes with character $-1$ the matrix interchanges
the lines and has trace zero. So $b_v=0$ at the good places inert in
the corresponding quadratic extension $E$, and the split second moment
of Proposition~\ref{prop:split2} is $2{\cal M}_F(|b_v|^2)=2$ by
Lemma~\ref{lem:means}. That proposition gives a match, and
Proposition~\ref{prop:gap} then makes $K$ finite, again a
contradiction.

There is therefore $g\in K$ for which $gTg^{-1}\ne T$. Put
$X=\diag(i,-i)$ and $Y=gXg^{-1}$. Consider all traceless
skew-Hermitian $A$ with $\exp(tA)\in K$ for every real $t$.
They form a real vector space closed under brackets. For sums use
$(\exp(tA/n)\exp(tB/n))^n\to\exp(t(A+B))$.
For $t\ge0$ take $s=\sqrt{t/n}$. The group commutator of
$\exp(sA),\exp(sB)$ is $1+s^2[A,B]+O(s^3)$ by multiplication
of the exponential series. Its $n$th power tends to $\exp(t[A,B])$,
and inverses handle negative $t$. Both limits follow by applying
the convergent logarithm series to $1+M/n+o(1/n)$ for fixed $M$.
Closedness of $K$ proves the assertions. The upper off-diagonal
entry of $Y$ is nonzero, and that of $[X,Y]$ is $2i$ times it.
Thus $X,Y,[X,Y]$ span the traceless skew-Hermitian matrices.
Every element of $\mathrm{SU}(2)$ is an exponential of such a
matrix by unitary diagonalization.

Since $\mathrm{SU}(2)\subset K$, the fibre of the determinant over
$\delta\in D$ is $k\,\mathrm{SU}(2)$ for any $k\in K$ with $\det k=\delta$;
these are the cosets of the normal subgroup $K\cap\mathrm{SU}(2)
=\mathrm{SU}(2)$, so left invariance gives each mass $1/|D|$, and on
$k\,\mathrm{SU}(2)$ the measure is the $k$-translate of its restriction
to $\mathrm{SU}(2)$. As $kz_\delta^{-1}$ is unitary of determinant one, this coset equals
$z_\delta\mathrm{SU}(2)$ as a set, and $\tr(z_\delta h)=z_\delta\tr h$. On $\mathrm{SU}(2)$ use
\[
 \begin{pmatrix}a&b\\-\bar b&\bar a\end{pmatrix},
 \qquad |a|^2+|b|^2=1.
\]
Normalized area on this three-sphere is invariant on both sides,
since matrix multiplication by a fixed unitary matrix is isometric.
It equals the probability induced by $\mu$ on each translated
fibre. Indeed for a continuous function integrate $f(xy)$ against
area in $x$ and the induced left-invariant probability in $y$ in
both orders. Writing $\Re a=\cos\theta$ gives area proportional
to $\sin^2\theta\,d\theta$ times area on the unit two-sphere, since
the two transverse lengths scale by $\sin\theta$. Normalize using
$\int_0^\pi\sin^2\theta\,d\theta=\pi/2$ and substitute
$t=2\cos\theta$ to obtain the formula.
\end{proof}

\begin{corollary}\label{cor:tight}
Under the hypotheses of Theorem~\ref{thm:compact}, suppose $b_v$
lies in the integers of a fixed number field $E$ for almost every
$v$ and for each embedding $\sigma:E\to\C$,
\[
 \limsup_{s\downarrow1} L_s^{-1}
      \sum_v|\sigma b_v|^2 q_v^{-s}<\infty.
\]
Then there is a match. The moment condition holds in particular
if each conjugated trace system comes from a unitary cusp form.
\end{corollary}
\begin{proof}
Choose $B$ large enough that the primes with some
$|\sigma b_v|>B$ have upper logarithmic density less than $1/2$,
by summing the bounds divided by $B^2$. The remaining traces lie
in a finite set by the minimal polynomial argument of
Proposition~\ref{prop:gap}. This set has mass at least $1/2$ in
\eqref{eq:distribution}. To see this majorize its indicator by
continuous functions decreasing to it, for instance the positive
parts of one minus $n$ times the distance to the set. The conclusion
follows by Theorem~\ref{thm:compact}. The last assertion is
Lemma~\ref{lem:means}.
\end{proof}

\subsection{Why just one nonsolvable projective group remains}
\label{ssec:nonsolvproj}
\sectionopening{In this subsection, we reduce the nonsolvable case to projective image $A_5$ by counting fixed points on the projective line (Lemma~\ref{lem:classification}).}

\begin{lemma}\label{lem:classification}
A finite nonsolvable subgroup of $\mathrm{PGL}_2(\C)$ is
isomorphic to $A_5$.
\end{lemma}
\begin{proof}
Let $D$ be such a group, of order $n$. Every nonidentity element
fixes exactly two points on the projective line, since a matrix
with a scalar power is diagonalizable. Point stabilizers are cyclic.
Indeed after placing the point at infinity they consist of affine
maps and the linear coefficient gives an injection into $\C^\times$,
as nonidentity translations have infinite order.

There are finitely many points with nontrivial stabilizer. Let
$m_1\le\cdots\le m_t$ be the stabilizer orders of orbit representatives.
Counting pairs of a point and a nonidentity element fixing it yields
\[
 \sum_{j=1}^t(1-1/m_j)=2-2/n.
\]
Thus $t\le3$, and $t<2$ is impossible. If $t=2$ both $m_j=n$,
giving a cyclic group. For $t=3$ the reciprocal sum exceeds one,
so $m_1=2$ and $m_2\le3$. If $m_2=2$ then $n=2m_3$ and the cyclic
stabilizer of order $m_3$ is normal of index two, also impossible.
This leaves $(2,3,m)$ for $m=3,4,5$, of orders $12,24,60$.

For $n=12$ an orbit of size four gives an injection into $S_4$
since a nonidentity element fixes at most two points. This group
is solvable via $A_4$ and the normal group of double transpositions
with the identity. For $n=24$ there are eight points with stabilizer
of order three. The two fixed points of any one such subgroup both
have stabilizer of order three, the only listed multiple of three.
Thus there are four subgroups, conjugate by transitivity on the
eight points. Conjugation gives an action into $S_4$ whose kernel
lies in a normalizer of order six. The normalizer is solvable by
its cyclic subgroup of index two, again a contradiction.

For $n=60$ the same argument counts fifteen involutions, all
conjugate. The centralizer of each has order four. Since no
stabilizer order is divisible by four, there is no element of order
four, so each such centralizer is a Klein four group. The centralizers
of its three nonidentity elements coincide with it. Thus $D$ acts
transitively by conjugation on five such groups. The kernel has
order at most twelve. An element of order three or five has
centralizer of order three or five respectively, since a commuting
element must preserve each of its fixed points individually
(interchange would invert it). Its conjugacy class therefore has
size twenty or twelve. Every nonidentity class, including the
involutions, has size at least twelve. The kernel contains the
identity and hence no such class. This embeds $D$ in $S_5$ with
index two. The only such subgroup is $A_5$, since conjugate
transpositions generate $S_5$ and must all map to the same
nonidentity element of the quotient.
\end{proof}

An extension of a solvable group by a scalar kernel is solvable
by taking the derived series. The group $A_5$ itself is nonsolvable.
Indeed the commutator of $(12)(45)$ and $(23)(45)$ is a three-cycle,
and relabelling gives all three-cycles. They generate $A_5$ since
an even permutation is a product of pairs of transpositions and
$(ab)(cd)=(acb)(acd)$ for distinct letters, with permutations
composed from right to left. Thus
Lemma~\ref{lem:classification}, automorphic induction in the dihedral
case and Langlands--Tunnell in the tetrahedral and octahedral cases
leave exactly the projective $A_5$ case to
be considered for the general converse.

\subsection{Two induced characters for projective image \texorpdfstring{$A_5$}{A5}}
\label{ssec:twocharacters}
\sectionopening{In this subsection, we write a faithful irreducible character of degree two with projective image $A_5$ as the difference of two induced characters. The indices $12$ and $10$ in Lemma~\ref{lem:a5} determine the degrees of the two auxiliary fields.}

There is a small explicit alternative to applying induction from every
extension in every rank, which holds by \cite[Theorem~1.1(2)]{CompBI}. Let $G=r(G_F)\subset\GL_2(\C)$ be finite
with scalar subgroup $Z$ and $G/Z\simeq A_5$, and let $V$ denote the
given irreducible two-dimensional representation of $G$. Write
$\overline g$ for the image of $g$ in $A_5$.
Choose $H,J\subset G$ as the respective inverse images of a subgroup
$C_5$ of order five and of the normalizer of a subgroup $C_3$ of
order three. These normalizers in $A_5$ have orders ten and six.

Indeed the $24$ five-cycles and $20$ three-cycles give six and ten
cyclic subgroups respectively. Each collection is conjugate under
$A_5$, since one can adjust the parity of a conjugator by an odd
permutation in the normalizer. For a five-cycle index the points
by $\Z/5$ and multiply by two, a four-cycle off zero. For a
three-cycle interchange the two unused letters. Inversion of a
five-cycle is implemented by multiplication by $-1$, and inversion
of a three-cycle by a transposition in its support times the
transposition off it. Thus both normalizers are dihedral.

\begin{lemma}\label{lem:a5}
There are characters $\lambda$ of $H$ and $\eta$ of $J$, both
extending the action of $Z$ on $V$, such that
\[
  \Ind_H^G\lambda\simeq V\oplus\Ind_J^G\eta .
\]
The induced dimensions are $12$ and $10$ respectively.
\end{lemma}
\begin{proof}
The group $H$ is generated by a lift of a generator and scalars.
The lift is diagonalizable with two distinct eigenvalues. Take
$\lambda$ on either of its eigenlines.

Represent a generator of $C_3$ and an inverting involution by scalar
multiples $A,B$ of their lifts, normalized to determinant one.
They need not themselves be in $G$. Their respective third and
second powers are scalar with determinant one. Choose the sign of
$A$ so that $A^3=1$. We have $B^2=-1_2$ since a determinant-one
involution would be scalar. Conjugation by $B$ sends $A$ to $A^{-1}$
up to a sign, and cubing excludes the minus sign. Thus every element
of $J$ is uniquely $c A^a B^b$ with $c\in\C^\times$, $0\le a<3$,
$0\le b<2$. Define $\eta(cA^aB^b)=c\,i^b$. This is multiplicative
since the only scalar needed when reducing a product is $-1$
from $B^2$, and $i^2=-1$.

The character of an induced line at $g$ is the sum of its values
on $x^{-1}gx$ over fixed cosets $xH$ or $xJ$, as follows by writing
the representation as the sum of the transported lines indexed by
cosets. At a scalar $c$ the difference is $(12-10)c$. For projective
order five there are two fixed $H$-cosets and no fixed $J$-cosets.
Indeed, after conjugating into $H$, the fixed cosets are the
normalizer modulo $C_5$ downstairs. The inverting element exchanges
the two eigenlines, since otherwise it would commute with the lift.
Thus the two contributions sum to $\tr V(g)$.

For projective order three there is no fixed $H$-coset and exactly
one fixed $J$-coset. The latter follows because the unique subgroup
of order three in $J/Z$ must be carried onto $\langle\overline g\rangle$
and $J/Z$ is its full normalizer up to conjugation. After conjugation
$g=cA^{\pm1}$. The two eigenvalues of $A$ are the two primitive
cube roots, so the difference of induced traces is $-c=\tr V(g)$.

Finally a projective involution is a double transposition commuting
with a second, distinct double transposition on the same four letters.
A lift of the latter must exchange the eigenlines of $g$. Otherwise
the two projective involutions would be diagonal in the same basis,
where there is only one nontrivial projective involution. The two
eigenvalues of $g$ are opposite, so $g$ is conjugate to $-g$ in
$G$. In particular $-1_2\in Z$. All three characters change sign
under this multiplication and hence vanish there. These cases
exhaust $A_5$, proving the identity by Lemma~\ref{lem:translate}.
\end{proof}

\subsection{A finite list of Hecke functions for a given level}
\label{ssec:finitehecke}
\sectionopening{In this subsection, we pass from the character identity to a finite list depending on the level. Theorem~\ref{thm:finitehecke} gives criteria for the existence of a match without first specifying the Artin representation.}

We now remove the candidate representation from
Corollary~\ref{cor:shortdiv}. The fields needed will have
relative degrees at most twelve, and a finite family of
twists, unramified at all finite places, will work
simultaneously at every rational prime.

For precedents, the table
\cite[(2.10), preprint p.~10]{Booker06} lists generating
multiplicity vectors for the induced representations of the binary
icosahedral group $\SL_2(\mathbf F_5)$. See also
\cite[slides 5--11]{Allombert} for a numerical
degree-six and degree-four quotient. We give the
group identities for arbitrary scalar kernels.

\begin{lemma}\label{lem:pairlist}
Let $V$ be a faithful irreducible two-dimensional
representation of a finite group $G$. There are subgroups
$H_+,H_-$ and linear characters $\lambda_+,\lambda_-$
such that as characters
\begin{equation}\label{eq:pairlist}
  \tr V=\Ind_{H_+}^G\lambda_+ - \Ind_{H_-}^G\lambda_-,
 \qquad (n_+,n_-)\in\{(2,0),(6,4),(12,10)\},
\end{equation}
where $n_\pm=[G:H_\pm]$ and zero means that the
corresponding term is absent.
\end{lemma}
\begin{proof}
Identify $G$ with its matrix image. Write $Z$ for
its scalars and $D=G/Z$. The orbit count in
Lemma~\ref{lem:classification} applies to every nontrivial
$D$. A cyclic projective image is impossible since then
the matrices are generated by scalars and one diagonalizable
matrix. If $D$ has a cyclic point stabilizer of index two,
its preimage preserves a line, and thus affords a
character $\lambda$ there. Its other translate is a distinct
line by irreducibility. Together they give the induction
from this index-two subgroup. The case of order sixty is
Lemma~\ref{lem:a5}.

The remaining stabilizer triples are $(2,3,3)$ and
$(2,3,4)$. In the first case $D$ acts faithfully on
an orbit of four points, giving $A_4$ by order. In the
second case $D$ acts on the four subgroups of order
three as in Lemma~\ref{lem:classification}. The action
is transitive. Its kernel has order dividing six, and
it cannot contain a subgroup of order three, since
otherwise it would contain all four. A kernel of order
two would be central. A central projective involution
would make $D$ preserve its two fixed points as a set,
giving an orbit of size at most two, impossible here.
Thus $D=S_4$ in this action.

In both groups every involution commutes with a distinct
involution, using disjoint transpositions for a transposition
and the group of double transpositions otherwise. The last
argument in Lemma~\ref{lem:a5} shows that all inductions
of lines extending the scalar action vanish at the lifts
of these involutions. At scalars we need only compute the
difference of indices.

For $A_4$ take $H_+,H_-$ above $C_2,C_3$ respectively.
Use any eigenline for $H_+$. Write elements of $H_-$
as $cA^j$ with $A$ of determinant one and order three,
as in Lemma~\ref{lem:a5}, and take $\lambda_-(cA^j)=c$.
The four subgroups of order three are conjugate with
normalizer of order three, by the action on four letters.
At any projective element of order three there is one
fixed negative coset and no positive one. The resulting
trace is $-c$, as required.

For $S_4$ take $H_+$ above a cyclic subgroup of order
four and $H_-$ above the normalizer of a subgroup of
order three. Use an eigenline on the former and the
character $cA^aB^b\mapsto c\,i^b$ of
Lemma~\ref{lem:a5} on the latter. Indeed the latter
normalizer downstairs is $S_3$ on the support of a
three-cycle. The order-three calculation is unchanged.
The three cyclic subgroups of order four are conjugate,
their normalizers have order eight, and reversing a
four-cycle induces inversion. Thus at projective order
four the two positive fixed cosets give both eigenvalues
and there is no negative fixed coset. This exhausts
the cases and proves \eqref{eq:pairlist}.

These positive degrees are minimal among such two-term
expressions within $G$. Indeed Frobenius reciprocity
forces $H_+$ to preserve a line, so its index is a
multiple of a projective orbit size. This suffices
except for $A_4$, where the only smaller possibility
is four. In that event the stabilizer is full and
contains $Z$, acting on the inducing line by the
given scalar. Then $Z$ acts by scalars also on
the negative induction, and so must fix every
coset there. This would give a subgroup of index
two in $A_4$, which is impossible since it is
generated by three-cycles.
\end{proof}

Fix a nonzero integral ideal $\nn$ of $F$. For each
positive $n\in\{2,4,6,10,12\}$ take all degree-$n$
extensions $M/F$ in $\overline F$ unramified at the
finite places away from $\nn$. For each $M$ take all
characters of the ray class group of finite modulus
$\nn\OO_M$ with all real places allowed in the modulus,
regarded as finite-order Hecke characters with their
actual local conductors. Use the full primitive functions,
even when the character factors through a smaller ray
group. These lists are finite by
\cite[Theorem 8.42, p.~151]{ANT} and
\cite[Ch.~V, Theorem 3.6 and Remark 3.8, p.~158]{CFT}.
There are only finitely many embeddings per isomorphism
class. A \emph{pair} consists of two entries
$(M_\pm,\lambda_\pm)$ of degrees as in
\eqref{eq:pairlist}, omitting a zero entry.

\begin{lemma}\label{lem:raylist}
Every irreducible two-dimensional Artin representation
$r$ of conductor dividing $\nn$ occurs as the difference
in \eqref{eq:pairlist} for a pair on these lists, using
$\Ind_{G_{M_\pm}}^{G_F}\lambda_\pm$. In fact $r$ factors
through the compositum of just the ray fields for
$n=2,4,6$.
\end{lemma}
\begin{proof}
Let $L/F$ be the kernel field and take $G=\Gal(L/F)$.
Apply Lemma~\ref{lem:pairlist}. The fields $M=L^H$
for its subgroups are unramified away from $\nn$ at
finite places. To verify the modulus bound take \emph{any}
line character $\lambda$ of $H$. Choose a place of
$L$ above $w\mid v$ in $M/F$. Let $I_i$ be the lower
ramification groups over $F_v$ and $J_i=H\cap I_i$
those over $M_w$. The intersection formula follows
from the definition using congruences in $L$.
We have $[I_0:J_0]=e(w/v)$ by multiplicativity of
ramification indices.

In the convention of \eqref{eq:art} the local
character conductor is
\[
 a_w(\lambda)=\sum_{i\ge0}\frac{|J_i|}{|J_0|}
                   \mathbf 1_{\lambda(J_i)\ne1}.
\]
Indeed this is zero for an unramified character.
Otherwise, if $i_*$ is the last lower index on which
the character is nontrivial, the sum is
$1+\sum_{i=1}^{i_*}|J_i|/|J_0|$, one plus its last
upper break. Upper numbering passes to the cyclic
quotient cut out by $\lambda$, its breaks there
are integral and reciprocity takes the unit filtration
to the upper filtration. Hence this is precisely
the least exponent of principal units killed by the
ramified character. See
\cite[Ch.~I, 1.9, 1.11, Propositions 4.3--4.4 and
Theorem 4.6, pp.~23--24, 46]{CFT}.
Since $r$ is faithful on $G$, whenever an indicator
is one, $I_i$ acts nontrivially on $r$. It follows
term by term that
\begin{equation}\label{eq:raybound}
 a_w(\lambda)\le e(w/v)
       \sum_{i\ge0}\frac{|I_i|}{|I_0|}\operatorname{codim} r^{I_i}
        =e(w/v)a_v(r)\le \ord_w(\nn\OO_M).
\end{equation}
This proof covers the negative character even when
it is absent from $r|_H$. Global reciprocity
\cite[Ch.~V, \S4 and Theorems 5.3, 5.5]{CFT} puts it
in the required list, and likewise for the positive one.

The indicated smaller compositum is Galois over $F$
since the lists contain all conjugates. In the
index-two case it cuts out the induction and hence
$r$. For $A_4,S_4$ use the negative line of index
four. Its induction is faithful on $G$, since the
coset action is faithful on the quotient by scalars
and its scalar action is faithful. For $A_5$ take the
preimage of the normalizer of $C_5$, of index six.
It too admits a line extending the scalar action.
In the construction of $\eta$ in Lemma~\ref{lem:a5}
use $A^5=1$ in place of $A^3=1$. The odd exponent
again makes $BAB^{-1}=A^{-1}$. The coset action of
$A_5$ here is faithful because its kernel has order
at most ten and every nonidentity class has size
at least twelve by Lemma~\ref{lem:classification}.
Thus this induction too is faithful. In each case
the smaller compositum kills the induced action,
since it kills the line and all its conjugates.
This proves the assertion.
\end{proof}

\paragraph{A smaller modulus.}
If the determinant is prescribed, set
$B_v=\max\{a_v(\det r),a_v(r)/2\}$. One can replace
$\ord_w(\nn\OO_M)$ in the list by
\begin{equation}\label{eq:raybetter}
 \left\lfloor e(w/v) B_v-
 \frac{\ord_v\operatorname{disc}(M_w/F_v)}{f(w/v)}
 \right\rfloor ,
\end{equation}
also using an upper bound for $a_v(r)$ in $B_v$.
Discard a field if the expression is negative at any
place. Here $\operatorname{disc}$ is the relative local
discriminant ideal in $F_v$.
Indeed
\[
                 B_v=\sum_{I_i\ne1}\frac{|I_i|}{|I_0|}.
\]
If no nontrivial $I_i$ fixes a vector other than zero,
the sum is $a_v(r)/2$. Otherwise choose such a group
fixing a line pointwise. On it the determinant is
faithful by semisimplicity and faithfulness of $r$,
so the determinant is nontrivial on every nontrivial
group of the chain, giving the formula in this case too.
In \eqref{eq:raybound} we can therefore bound
\[
     a_w(\lambda)\le e(w/v)B_v
                   -\sum_i\frac{|I_i|-|J_i|}{|J_0|}.
\]
To evaluate the last sum, let $D$ be the local
decomposition group, and use its permutation action on
$D/(D\cap H)$. Its degree is $e(w/v)f(w/v)$.
All $I_i$-orbits have size $|I_i|/|J_i|$ by normality
in $D$, so the codimension of invariants is the degree
times $1-|J_i|/|I_i|$. The Artin conductor of this
permutation action is the discriminant exponent
\cite[(3-2), (3-5)--(3-7), pp.~613--614]{JR}.
The upper slopes used there are upper breaks plus one,
so the initial contribution is the codimension for
$I_0$ and subsequent lower steps have weights
$|I_i|/|I_0|$ as above. Substitution gives precisely
$f(w/v)$ times the indicated sum. This proves
\eqref{eq:raybetter}, including for nonnormal $M/F$.

\begin{lemma}\label{lem:archsep}
Write $d=[F:\Q]$, let $s$ be the number of
archimedean places and put
$m=s-1+\mathbf 1_{\{F\text{ has no real place}\}}$.
There are $m$ unitary Hecke characters
$\xi_1,\ldots,\xi_m$ unramified at every finite
place and trivial on the archimedean positive real
diagonal, with the following property. Put
\[
 \mathcal T_F=
 \left\{\prod_{j=1}^m\xi_j^{h_j}:
          h_j\in\Z,\ \sum_j|h_j|\le\lfloor d/2\rfloor\right\}.
\]
For any $k\le d$ distinct integral ideals
$\aaI_1,\ldots,\aaI_k$ of the same norm, the
matrix $(\xi(\aaI_j))_{\xi\in\mathcal T_F,\,1\le j\le k}$
has rank $k$. In particular $\mathcal T_\Q=\{1\}$.
\end{lemma}
\begin{proof}
Take fundamental units $u_i$ modulo the roots of unity.
For $z\in F_\infty^\times$ project the vector of logarithms
of the local absolute values parallel to the logarithms
of the positive real diagonal onto the hyperplane with
coordinate sum zero. Complex places use squared absolute
values. Write $x_i(z)$ for the coordinates in the basis
of logarithms of the $u_i$
\cite[Theorem 5.9, p.~88]{ANT}. Use the $s-1$
characters $\exp(2\pi i x_i(z))$. If there is no real
place, fix one complex embedding $w$, put
$h=|\mu_F|$, and add
\[
      \left(\frac{z_w}{|z_w|}\right)^h
          \exp\left(2\pi i\sum_i t_i x_i(z)\right)
\]
with Euclidean modulus here and $t_i\in\R$ chosen to
make the value at each $u_i$ equal to one. All these
characters are trivial on the units. Give them trivial
finite unit components and extend across $F^\times$
by the trivial character there. The resulting open
subgroup has finite index by ideal class finiteness
\cite[Theorem 4.3]{ANT}. Adjoining one generator at a
time and taking a root of the value on its first power
in the subgroup gives a continuous unitary extension.

Suppose two equal-norm ideals have the same character
vector. Raise their quotient to a positive power to
make it principal, say $(\alpha)$. Then $|N_{F/\Q}\alpha|=1$
and all our infinite characters take value one on $\alpha$
by the product relation for the ideles. The logarithm
vector already has sum zero and each $x_i(\alpha)$ is
integral. Dividing by the corresponding unit gives
$\beta\in F^\times$ with absolute value one at all
infinite places. A real embedding forces $\beta=\pm1$.
If there is none, the extra character gives
$\beta_w^h=1$, so again $\beta$ is a unit. Thus the
two ideals agree. The same argument shows that their
vector quotient cannot be torsion for distinct ideals.

The vectors in $\C^m$ all lie on one Euclidean sphere.
No three distinct points there are collinear over $\R$.
To isolate any one of the $k$ points, group the rest
in pairs, with at most one singleton. For each pair
or singleton use a real affine function vanishing
there and equal to one at the designated point.
The product has degree at most $\lceil(k-1)/2\rceil$.
On the character vectors a conjugate coordinate is
an inverse coordinate. Thus the product is a linear
combination of the rows in the statement, giving
each coordinate vector. For $k=1$ the constant suffices.
\end{proof}

For a pair in the lists put
\[
   W=\Ind_{G_{M_+}}^{G_F}\lambda_+
                       -\Ind_{G_{M_-}}^{G_F}\lambda_- .
\]
This is initially just a virtual character. Reciprocity
identifies $\lambda_\pm$ with finite Galois characters.
For a unitary Hecke character $\xi$ of $F$ write
\[
   P_{\pm,\xi}(s)=
   \Lambda_{M_\pm}\big(s,\lambda_\pm(\xi\circ N_{M_\pm/F})\big),
\]
setting a missing factor equal to one. All completions
here omit pole-removing polynomials.

\begin{theorem}\label{thm:finitehecke}
Let $\pi$ be as in Section~\ref{sec:targets} of
conductor dividing $\nn$. The following are equivalent.
\begin{enumerate}
\item There is an Artin match for $\pi$.
\item There is a pair on the finite lists such that,
for every $\xi\in\mathcal T_F$, the two meromorphic
functions
\begin{equation}\label{eq:twohecke}
             \Lambda_F(s,\pi\otimes\xi)P_{-,\xi}(s),
                   \qquad P_{+,\xi}(s)
\end{equation}
differ in order at $o(H\log H)$ distinct complex
points in $T<\Im s<T+H$, for some fixed $T\ge0$ and a
sequence $H\to\infty$, as in Theorem~\ref{thm:ampdiv}. The
sequence may depend on $\xi$.
\item There is a pair on the finite lists such that
for each $\xi\in\mathcal T_F$, for some $0<\delta<1$
and a sequence $Z\to\infty$,
\begin{equation}\label{eq:heckeprimes}
  \sum_{Z^{1-\delta}<p\le Z}
  \frac{\log p}{\sqrt p}
  \left|\sum_{\substack{v\mid p\\ f_v=1}}
              \xi(v)\big(b_v-W(\Frob_v)\big)\right|
                         =O(\log Z).
\end{equation}
Here $p$ runs over good rational primes and $\xi(v)$
is the value on a uniformizer.
\end{enumerate}
For any pair satisfying (2) or (3), $W$ itself is the
irreducible character of the match.
\end{theorem}

\begin{proof}
Theorem~\ref{thm:ampdiv} also applies to unitary
Hecke functions in place of finite-order ones.
Indeed Tate's thesis \cite{TateNT} gives the same
properties, with $\theta=0$, for every unitary Hecke character; see also
\cite[p.~5, \S3.1]{Thorner}, which gives them for a unitary character on
removing its imaginary norm power. Restoring it translates $s$,
as explained immediately before \S3.1 there. Any
pole corrections at zero
and one are translated as well. The local unramified
roots remain of modulus one and no gamma shift changes
real part under this translation. The degree-two
members twisted by $\xi$ remain unitary cuspidal.

Take the difference $B_\xi$ of negative logarithmic
derivatives of the two finite products in
\eqref{eq:twohecke}. At a good rational prime $p$
its coefficient at $p^l$ is
\begin{equation}\label{eq:archprime}
 \sum_{\substack{v\mid p\\ f_v\mid l}}(\log q_v)
   \xi(v)^{l/f_v}\!
   \left(\alpha_v^{l/f_v}+\beta_v^{l/f_v}
                       -W(\Frob_v^{l/f_v})\right).
\end{equation}
This is the coset-cycle calculation in
Theorem~\ref{thm:cyclic}, valid for any subgroup
and with the indicated norm twist. Here
$\alpha_v,\beta_v$ are the two roots in the
reciprocal-root convention.

Given a match, its conductor divides $\nn$ by
Theorem~\ref{thm:level}. Lemma~\ref{lem:raylist}
gives a pair for which \eqref{eq:archprime}
vanishes at all good primes. Conversely condition
(3) bounds exactly the weighted sum for $l=1$.
In either case \eqref{eq:ampliminf} gives
$B_\xi=0$ for each $\xi$, even including all bad
factors. By the reflection observation at the start
of the proof of Theorem~\ref{thm:ampdiv} their
completed orders agree everywhere. This gives (2).
Condition (2) itself forces $B_\xi=0$ by
\eqref{eq:ampdiv}.

For fixed $p,l$ the ideals $\pp_v^{l/f_v}$ occurring
in \eqref{eq:archprime} are distinct, of norm $p^l$,
and number at most $d$. Lemma~\ref{lem:archsep}
therefore makes every parenthesis vanish separately.
At $l=f_v$ we have $b_v=W(\Frob_v)$. By
Lemma~\ref{lem:means} the squared character norm
of $W$ on a common finite quotient is one.
Its irreducible coefficients are integers, so
exactly one is nonzero, with value $1$ or $-1$.
Since $W(1)=2$ this is $+1$ on an irreducible of
degree two. At $l=2f_v$ we also have equality of
second power traces. This recovers the determinant
and proves (1).
\end{proof}

The list of functions and twists is finite and
independent of the traces of $\pi$. Conditions (2)
and (3) are asymptotic. No finite numerical comparison
of their zeros or coefficients is asserted to suffice.

\subsection{One twist suffices over every number field}
\label{ssec:onetag}
\sectionopening{In this subsection, we reduce the comparison to one twist, even when several places lie above the same rational prime. The rank estimate of Theorem~\ref{thm:idealrank} allows this choice to be made before the comparison in Theorem~\ref{thm:onehecke}.}

In the preceding criterion it is possible to use just one
unitary character, chosen once for the base field.
Above all but at most $(d-2)^2$ rational primes, with $d=[F:\Q]$, its
archimedean exponents distinguish primes of the same norm even after
arbitrary finite-order changes of their values. The key ingredient is a
transcendence theorem for matrices of logarithms.

\begin{lemma}\label{lem:wmspace}
Let $M$ be an $r$ by $N$ matrix of complex
logarithms of nonzero algebraic numbers with
rationally independent columns. If $N>hr$ for
some real $h\ge r-1$, there are rational subspaces
$L\subseteq\Q^N$, $S\subseteq\Q^r$ with
\[
       \operatorname{span}_\C(ML)=S_\C,\qquad
       \dim L>h\dim S,\qquad \dim S>0.
\]
\end{lemma}
\begin{proof}
Start with the two full spaces, so $ML\subseteq S_\C$
and $l=\dim L>h b$, where $b=\dim S$.
Suppose the inclusion is strict even after taking
the complex span on the left. Give $L$ a rational
basis and project $S$ isomorphically onto $b$
coordinates. The resulting $b$ by $l$ matrix $D$
still has logarithms of algebraic numbers as entries
and rationally independent columns. We have
\[
                  \rank_\C D\le b-1<\frac{bl}{b+l}
\]
since $l>hb\ge(r-1)b\ge(b-1)b$. The theorem of Waldschmidt and
Masser \cite[Theorem 1.6, p.~3]{Dasgupta} gives
an all-zero block after invertible rational row
and column operations. Its size $b_0$ by $l_0$
satisfies $b_0/b+l_0/l>1$. For the complex theorem
one may also use \cite[Theorem 2.1, p.~100]{Wald81}.
Indeed if the rows are rationally dependent, simply
take a zero row with all $l$ columns. Otherwise the
row and column hypotheses there hold. In its block
notation, the top left block has $d_1$ rows,
$\ell_1$ columns and rank $r_1$ with
$\ell_1/(\ell_1+d_1)\le r_1/d_1
<\rank(D)/b<l/(l+b)$. Thus $\ell_1/d_1<l/b$,
giving the stated inequality for the upper right
zero block.

Use its $l_0$ columns in $L$ and the kernel of its
$b_0$ row functionals in $S$. Their dimensions
satisfy $l_0>(b-b_0)l/b\ge h(b-b_0)$.
The new target dimension is strictly smaller and
cannot be zero by rational column independence.
Repeating proves the lemma.
\end{proof}

\begin{theorem}\label{thm:idealrank}
Let $d=[F:\Q]\ge2$. There exists a unitary Hecke character
$\xi$ of $F$, unramified at all finite places, trivial
on the real sign groups and on the positive real diagonal,
such that the group
\[
 \mathcal K_\xi=\{\aaI:\aaI\text{ is a fractional ideal of }F,
                 \ N\aaI=1,\ \xi(\aaI)\in\mu_\infty\}
\]
has rational rank at most $(d-2)^2$. Here $\mu_\infty$
denotes all roots of unity. In particular, outside at
most $(d-2)^2$ rational primes, the classes
\begin{equation}\label{eq:tagvalues}
      y_v=\frac{1}{f_v}[\xi(v)]
                \quad\text{in }\C^\times/\mu_\infty,\qquad v\mid p,
\end{equation}
are pairwise distinct. The quotient is written additively
and is a rational vector space since every nonzero
complex number has an $n$th root, unique modulo torsion.
\end{theorem}

\begin{proof}
\noindent\emph{Choosing the archimedean exponents.}
Let $E\subset\C$ be a normal closure of $F$,
$G=\Gal(E/\Q)$, $\Omega$ the $d$ embeddings of
$F$ in $E$ and $c\in G$ complex conjugation.
Write $V$ for the coordinate-sum-zero subspace of
$\Q^\Omega$. Realize the characters on the infinite
factors in the form
\[
                       z\longmapsto\exp(a\cdot \ell(z))
\]
on elements positive at the real places. Here
$\ell_\sigma$ is a real logarithm at a real place and we
take conjugate logarithms at conjugate complex embeddings.
The dot product is bilinear. We may choose $a$ in
$V_\C$ so that its $G$-translates span $V_\C$.
To see this, use the $s-1$ radial characters in
Lemma~\ref{lem:archsep} and also its angular construction
at \emph{each} complex place, even when real places
exist. The former exponents are constant on conjugate
pairs and span the $c$-even part over $\C$, by the log
coordinates there. Modulo this subspace the angular
exponents are the nonzero multiples
$\frac12|\mu_F|(e_\sigma-e_{c\sigma})$ on the respective
pairs. The radial corrections on units are even.
All these characters use trivial real signs. Their
$d-1$ exponents are consequently a complex basis of
$V_\C$. An integral linear combination has the desired
spanning property. Indeed the vector
$e_{\sigma_0}-d^{-1}\mathbf 1$ has it by transitivity,
so at least one $(d-1)$-rowed minor of the translates
is a nonzero polynomial in the basis coefficients. Its
degree is at most $d-1$, and by univariate interpolation
one variable at a time it cannot vanish on the whole
grid $\{0,\ldots,d-1\}^{d-1}$. Fix the resulting product
character $\xi$. In particular $a$ annihilates no
nonzero rational $G$-subspace of $V$, since the
bilinear form on $V$ is nondegenerate.

\paragraph{Valuations and the projected logarithms.}
Take $n\ge1$ multiplicatively independent ideals
$\aaI_1,\ldots,\aaI_n\in\mathcal K_\xi$. Take a common
positive power making each principal with totally
positive generator $\alpha_j$. For a finite prime
$\mathfrak P$ of $E$ put
\[
     v_{\mathfrak P}(\alpha)=
               \big(\ord_{\mathfrak P}\sigma(\alpha)\big)_{\sigma\in\Omega}.
\]
Let $R$ be the rational span of these vectors for all
$\mathfrak P$ and all $\alpha_j$. It lies in $V$
by the norm condition, is $G$-stable since the primes
are permuted, and has dimension $1\le r\le d-1$.
This subspace is intrinsic to the ideals, since changing
a generator by a unit leaves valuations unchanged.

Let $P$ be the rational orthogonal projector to $R$
for the coordinate inner product. It commutes with $G$.
For any totally positive $\alpha\in F^\times$, take
the above logarithm vector $\ell(\alpha)$ of the
conjugates. If $b>0$ clears the denominators of $P$,
$bP\ell(\alpha)$ is a logarithm vector of the conjugates
of a totally positive element $\beta\in F^\times$.
Indeed index the identity embedding by $\iota$. Take
\[
                \beta=\prod_{\sigma\in\Omega}
                         \sigma(\alpha)^{bP_{\iota,\sigma}} .
\]
The stabilizer of $\iota$ fixes this product. Applying
an element sending $\iota$ to $\tau$ gives the formula
with row $\tau$, proving the assertion after
exponentiation. The vector is conjugate-symmetric
since $P$ commutes with $c$, so it has real entries
at every real embedding. Its valuations are
$bPv_{\mathfrak P}(\alpha)$. For $\alpha=\alpha_j$
they are those of $\alpha_j^b$, and for a unit they
are zero. Therefore in either case
\begin{equation}\label{eq:rationalphase}
                    a\cdot P\ell(\alpha)\in2\pi i\Q.
\end{equation}
In fact the finite character value on $(\beta)$ is
torsion by construction, and the infinite value is
its inverse by triviality on $F^\times$.

We also have $r$ complex-linearly independent columns
$U_0,\ldots,U_{r-1}$ in $R_\C$ satisfying
\eqref{eq:rationalphase} in place of $P\ell(\alpha)$,
with exponentials that are units after clearing a
common denominator. To see this, use $P\ell(u)$ for
totally positive units $u$, and also $2\pi i z$ for
integral $z\in R$ with $cz=-z$. The latter are
conjugate-symmetric logarithms of one, so the phase
condition holds for them too. They span the odd
subspace over $\C$. The real parts of the former
span the real even subspace of $R$ by the unit
theorem \cite[Theorem 5.9]{ANT}, counting each
complex place twice. Indeed before projection these
real parts span the even part of $V_\R$, and $P$
commutes with $c$. Their imaginary parts belong
to the odd subspace. This proves the spanning claim.
Choose the columns with $a\cdot U_0\ne0$.

\paragraph{The rank bound.}
We prove $n\le(r-1)^2$.
From each of the $n$ columns $P\ell(\alpha_j)$ and
the $r-1$ columns $U_1,\ldots,U_{r-1}$ subtract its
$a$-value divided by $a\cdot U_0$, times $U_0$.
All multipliers are rational by \eqref{eq:rationalphase}.
After multiplying by a common positive integer we
have $N=n+r-1$ columns in $R_\C\cap\ker a$, with
entries logarithms of algebraic numbers. The last
$r-1$ columns remain complex-linearly independent,
with zero valuations. The valuation vectors of each
of the first $n$ columns are the original
$v_{\mathfrak P}(\alpha_j)$ times one common positive
integer.

Project to $r$ coordinates giving a rational isomorphism
$R\to\Q^r$, and denote the resulting $r$ by $N$ matrix
by $M$. Its columns are rationally independent.
Indeed, clearing denominators in a relation,
exponentiating and taking valuations first gives a
multiplicative relation among the ideals, and then
a relation among the independent unit columns.
If $n>(r-1)^2$, we have $N>r(r-1)$, so apply
Lemma~\ref{lem:wmspace} with $h=r-1$.
View its $S$ inside $R$ by undoing the projection.
Since every column is killed by $a$, so is $S$.
For $r=1$ this already contradicts $S\ne0$.

For $r\ge2$ we have $\dim L>\dim S$. Hence $L$
contains a vector with nonzero part on the ideal
columns, since the unit columns are complex-linearly
independent. Clear denominators. The corresponding
product of the original ideals is nontrivial.
All its valuation vectors lie in $S$. Indeed
every rational row annihilating $S$ gives a
zero linear combination of logarithms for the
chosen vector. Clear denominators, exponentiate
and take valuations to obtain the same relation
on its valuation vectors, since the unit columns
have valuation zero. These valuation vectors span
a nonzero $G$-subspace of $V$ killed by $a$,
contrary to the choice of $a$. This proves the
bound for every finite independent set, hence
for the rational rank of $\mathcal K_\xi$.

Finally $y_v=y_w$ for different places over $p$
would put $\pp_v^{f_w}\pp_w^{-f_v}$ in
$\mathcal K_\xi$. Such nontrivial ideals for distinct
$p$ are independent by their supports, giving the
claimed bound. In fact the whole kernel is supported
on finitely many primes, since any maximal independent
set spans after tensoring with $\Q$.
\end{proof}

\begin{theorem}\label{thm:onehecke}
Theorem~\ref{thm:finitehecke} holds with
$\mathcal T_F$ replaced by the singleton $\{\xi\}$,
where $\xi$ is any character from
Theorem~\ref{thm:idealrank}, or the trivial character
for $F=\Q$. One can use the same $\xi$ for every
level and every finite-order central character.
Every nonzero integral power of $\xi$ works as well.
\end{theorem}
\begin{proof}
The proof of Theorem~\ref{thm:finitehecke} still
applies up to the separation of the terms in
\eqref{eq:archprime}. In particular we have all the
power identities at every good $p$ for this one
twist. The following argument uses the finite
determinant on the cuspidal side and no prior assumption
on the individual roots.

At $v\mid p$ replace each of
$\alpha_v\xi(v)$ and $\beta_v\xi(v)$ by all its
$f_v$th roots. On the virtual side do the same for
every Frobenius eigenvalue times $\xi(v)$, with its
signed multiplicity. These two collections, taken
over $p$, agree as signed multisets. Indeed the
$l$th power sum over all $f_v$th roots of a nonzero
number $z$ vanishes unless $f_v\mid l$, in which case
it is $f_v z^{l/f_v}$. Thus the power sums agree by
\eqref{eq:archprime} divided by $\log p$. A finite
signed combination of distinct nonzero numbers with
all positive power sums zero has zero coefficients
by Vandermonde inversion.

Pass to $\C^\times/\mu_\infty$ and use the notation
of \eqref{eq:tagvalues}. Put $x_v=[\alpha_v]/f_v$.
Since $\alpha_v\beta_v=\omega_v(\varpi_v)$ has finite
order, $[\beta_v]/f_v=-x_v$. The virtual Frobenius
eigenvalues before twisting all have finite order,
and $W(1)=2$. Hence the formal point masses satisfy
\[
        \sum_{v\mid p} f_v
           (\delta_{y_v+x_v}+\delta_{y_v-x_v})
                =\sum_{v\mid p}2f_v\delta_{y_v}.
\]
Choose rational coordinates in the finite-dimensional
rational span of these vectors and sum squared Euclidean
norms in those coordinates. The parallelogram identity
gives $2\sum_{v\mid p}f_v\|x_v\|^2=0$. Thus every
$x_v=0$. This also proves that all these cuspidal
roots are roots of unity.

Outside the finite exceptional set in
Theorem~\ref{thm:idealrank} all the $y_v$ over $p$
are distinct. In the original signed multisets
the entries belonging to $v$ are now exactly those
with image $y_v$, on both sides. Equality therefore
holds separately for each $v$. Taking powers $f_v$
and $2f_v$ recovers the first two local power traces.
The norm-one argument in Theorem~\ref{thm:finitehecke}
constructs the irreducible character of the match. The finitely many
exceptional primes do not matter, since \eqref{eq:match} and
Lemma~\ref{lem:means} concern almost all $v$.
For $F=\Q$ the separation is automatic. Taking a
nonzero power of $\xi$ leaves $\mathcal K_\xi$
unchanged, proving the last assertion.
\end{proof}

The same separation works for a finite class function
in place of $W$, using its complex character expansion.
Before passing to the quotient the signed multisets
become finite complex measures. Equality of their
total masses forces the value at the identity to
be two. After passage to the quotient the masses
are therefore positive on both sides, and the same
argument gives all the local power traces. In this
variant, without integral character multiplicities,
genuineness still requires a separate argument.

More generally, for two collections of equal rank $n$
with finite determinant on the cuspidal side and
finite-order Frobenius eigenvalues on the other, the
squared-norm calculation replaces $x_v,-x_v$ by
$x_{v,1},\ldots,x_{v,n}$ with sum zero. It gives
$\sum_v f_v\sum_j\|x_{v,j}\|^2=0$. Without the
determinant condition one can use both $\xi$ and
$\xi^{-1}$ in the grouped polynomial comparison.
Adding the two identities for squared norms cancels
the mixed terms with $y_v$. These are statements
about separating polynomials. The analytic criterion
above uses the bounds for degree two.

\subsection{Algebraic values and complex multiplication}
\label{ssec:algebraictags}
\sectionopening{In this subsection, we examine how algebraicity of local roots affects the number of twists needed. Theorem~\ref{thm:algrank} gives the rank estimate and Theorem~\ref{thm:onecusptwist} applies it to a pair of cusp forms.}

We can also separate algebraic local roots of
unbounded order. A different subgroup of the ideal
group governs this question. For the character
constructed in Theorem~\ref{thm:idealrank}, put
\[
 \begin{aligned}
  \mathcal A_\xi&=\{\aaI:N\aaI=1,\ 
                         \xi(\aaI)\in\overline{\Q}^{\times}\},\\
  \mathcal J_F&=\{\aaI:\aaI^k=(\alpha)
          \text{ for some }k\ge1,\ 
                       |\sigma(\alpha)|=1\text{ for every }\sigma\}.
 \end{aligned}
\]
We allow fractional ideals and use ordinary complex
absolute values. Write $s$ for the number of infinite
places. A CM field means a totally imaginary quadratic
extension of a totally real field.

\begin{theorem}\label{thm:algrank}
We have $\mathcal J_F\subseteq\mathcal A_\xi$ and
\[
      \dim_\Q\big((\mathcal A_\xi/\mathcal J_F)
                     \otimes_\Z\Q\big)\le(s-1)^2 .
\]
Moreover $\mathcal K_\xi\cap\mathcal J_F=1$, so
$\mathcal K_\xi$ has rational rank at most
$\min\{(d-2)^2,(s-1)^2\}$.
If $F$ has no CM subfield, $\mathcal J_F=1$.
Over rational primes unramified in the normal closure
of $F$, with at most $(s-1)^2$ exceptions, the
classes
\[
     \bar y_v=f_v^{-1}[\xi(v)]\in
            \C^\times/\overline{\Q}^{\times}\qquad(v\mid p)
\]
have multiplicity at most two. A repeated class
has two places of equal residue degree, and this
possibility occurs only if $F$ contains a CM subfield.
\end{theorem}
\begin{proof}
Keep the notation $V,G,c,\Omega,a$ of
Theorem~\ref{thm:idealrank}. Superscripts $+$ and
$-$ denote the even and odd projections for $c$,
so $z^\pm=(z\pm cz)/2$. The coefficients of
$a^+$ are purely imaginary and those of $a^-$
rational by the angular formula there. Thus on
a generator all of whose conjugates have modulus
one the radial part is trivial and the angular
value algebraic. This proves the inclusion after
taking roots. Such a generator $\alpha$, if it
has a real conjugate, is $1$ or $-1$. Otherwise
$\Q(\alpha)$ is CM since $\alpha+\alpha^{-1}$
is totally real and $\alpha$ is nonreal in every
embedding. This proves the second assertion.

We first record the implication for any rational
$G$-subspace $R\subseteq V$,
\begin{equation}\label{eq:oddsub}
             a|_{R^+}=0\quad\Longrightarrow\quad R^+=0 .
\end{equation}
If the left side holds then $a$ on $R$ is the
rational functional given by $a^-$. Hence the
orthogonal projection $b=P_R a$ is rational.
For any totally positive unit $u$,
\[
           b\cdot\ell(u)=a\cdot P_R\ell(u)\in2\pi i\Q
\]
by the unit projection calculation
\eqref{eq:rationalphase}. Clearing denominators,
$\prod_\sigma\sigma(u)^{B b_\sigma}$ is a root
of unity, with $B$ a common positive denominator.
All its conjugates have modulus one. Taking real
logarithms shows that every translate of $b$ is
orthogonal to the real parts of the unit logarithms,
which span $V_\R^+$ by the unit theorem. Yet these
translates span $R_\C$, by equivariance of $P_R$
and cyclicity of $a$. This proves \eqref{eq:oddsub}.

Suppose $\aaI_1,\ldots,\aaI_n\in\mathcal A_\xi$
are independent modulo $\mathcal J_F$, and take
totally positive generators $\alpha_j$ of a common
positive power. Put $e=s-1=\dim V^+$.
When $e=0$ every such generator already has all
absolute values one, so assume $e>0$.
Take the $n$ columns of real logarithms
\[
        X(\alpha_j)=\big(\log|\sigma(\alpha_j)|\big)_\sigma
                 \ \in V_\R^+
\]
and $e$ independent real logarithm columns of
totally positive units. Write these columns in
rational coordinates on $V^+$ and append to each
$X$ the entry $a\cdot X$. These entries too are
logarithms of algebraic numbers. Indeed the
exponential of $a\cdot\ell(\alpha_j)$ is algebraic
by the character condition, and the omitted odd
part of the logarithms pairs only with the rational
vector $a^-$. A rational combination of logarithms
of algebraic numbers is itself such a logarithm.
The argument for units is the same. The columns
are rationally independent already before appending
the last row. A relation after clearing denominators
would give an element with all absolute values one,
hence a relation modulo $\mathcal J_F$, followed by
a relation among the independent unit columns.

If $n>e^2$, the number $n+e$ of columns exceeds
$e(e+1)$. Apply Lemma~\ref{lem:wmspace} with $h=e$
to this matrix. Its rational target $S$ lies over
$\C$ in the graph of $a$ on $V_\C^+$. On the
rational projection $S_0$ to the first $e$ coordinates
this functional must vanish, since a rational value
that is purely imaginary is zero. As
$\dim L>\dim S$, some vector in $L$ has nonzero
ideal part, by independence of the unit columns.
Clearing denominators yields a product $\alpha$
of the $\alpha_j$ and units with
$X(\alpha)\in(S_0)_\C$. The corresponding ideal
product is nontrivial modulo $\mathcal J_F$.

Let $R$ now be the span of all valuation vectors
of $\alpha$ as in Theorem~\ref{thm:idealrank}.
Then $R^+\subseteq S_0$. Indeed if a rational row
annihilates $S_0$, apply it to $2X(\alpha)$, clear
denominators and exponentiate. Each entry before
taking the row is the logarithm of
$\sigma(\alpha)(c\sigma)(\alpha)$.
Taking valuations gives the same relation on the
even projections of all valuation vectors. Now
\eqref{eq:oddsub} gives $R^+=0$. The projection
calculation in Theorem~\ref{thm:idealrank} makes
$b'P_R\ell(\alpha)$ the logarithm vector of a
generator of $(\alpha)^{b'}$ for a suitable positive
integer $b'$. Its real part vanishes since $R^+=0$.
This contradicts independence modulo $\mathcal J_F$,
proving the rank bound.

For a repeated class over $p$, at places $v\ne w$, the ideal
$\aaI=\pp_v^{f_w}\pp_w^{-f_v}$ belongs to
$\mathcal A_\xi$. Outside at most $e^2$ rational
primes every such ideal belongs to $\mathcal J_F$.
Indeed ideals of norm one supported over distinct
rational primes and nontrivial modulo $\mathcal J_F$
are independent modulo this subgroup. To verify
this, for any generator of a power of a norm-one
ideal the condition that all its valuation vectors
are odd for $c$ is equivalent to membership in
$\mathcal J_F$. Sufficiency was just proved by
projection. Necessity follows by taking a generator
with absolute values one, for which
$\sigma(\alpha)(c\sigma)(\alpha)=1$, and noting that
valuations are independent of units. Thus the
condition holds separately over each rational prime.

For $\aaI\in\mathcal K_\xi\cap\mathcal J_F$ choose
$\aaI^b=(\gamma)$ with every conjugate of modulus
one, squaring if needed to ensure positivity at real
places. The angular exponents are integer multiples
of $|\mu_F|/2$, an integer, and
\begin{equation}\label{eq:angj}
          \xi(\aaI)^b=\prod_\sigma
                              \sigma(\gamma)^{-a^-_\sigma}.
\end{equation}
Taking valuations shows that $a^-$ annihilates all
valuation vectors of $\gamma$. Since these vectors
are odd, $a$ annihilates them as well. Their span
is a rational $G$-subspace, so cyclicity forces
all of them to vanish. Thus $\aaI=1$. This proves
the additional rank bound by the injection into
$\mathcal A_\xi/\mathcal J_F$.

Fix a prime of the normal closure over an unramified
$p$. The embeddings pulling it back to $v$ constitute
a nonempty set $\Omega_v$, and these sets partition
$\Omega$. Up to the common power the valuation vector
of a generator for this ideal is
$f_w\mathbf 1_{\Omega_v}-f_v\mathbf 1_{\Omega_w}$.
Oddness forces $f_v=f_w$ and $c\Omega_v=\Omega_w$.
This uniquely determines a possible partner and
finishes the proof.
\end{proof}

\begin{corollary}\label{cor:twoalgtwists}
At almost all finite places $v$ of $F$ take two
multisets $A_v,B_v$ of the same fixed number of
nonzero complex roots, with the elements of $B_v$
algebraic. Suppose that for almost all rational $p$
and both choices of sign one has
\begin{equation}\label{eq:algpair}
    \prod_{v\mid p}\prod_{\alpha\in A_v}
           (1-\alpha\xi(v)^{\pm1}T^{f_v})
     =\prod_{v\mid p}\prod_{\beta\in B_v}
           (1-\beta\xi(v)^{\pm1}T^{f_v}).
\end{equation}
Then $A_v=B_v$ almost everywhere. More generally
one may replace $+1,-1$ by any two distinct nonzero
integers $M,N$. When $F$ has no CM subfield, one
nonzero exponent suffices if each
$\prod_{\alpha\in A_v}\alpha$ is algebraic.
\end{corollary}
\begin{proof}
For $F=\Q$ this is immediate with $\xi=1$.
Otherwise pass to $\C^\times/\overline{\Q}^\times$
exactly as in Theorem~\ref{thm:onehecke}. It too
is a rational vector space. For the first multiset
write $x_{v,\alpha}=f_v^{-1}[\alpha]$. With exponent
$M$ we obtain the squared-norm identity
\[
  \sum_v f_v\sum_{\alpha\in A_v}
      \big(\|x_{v,\alpha}\|^2+
        2M\langle x_{v,\alpha},\bar y_v\rangle\big)=0 .
\]
For two distinct exponents the constant coefficient
must vanish. With algebraic products the mixed terms
cancel for each $v$ individually. Thus all the $A_v$
are algebraic. The groups of factors above distinct
classes $\bar y_v$ can now be compared separately,
giving equality for singleton classes. In a pair
$v,w$ of common residue degree $f$, take the
$kf$th power traces for both twists, for each
$k\ge1$. For the differences of the two local
$k$th power sums the coefficient matrix after
division by $f$ is
\[
           \begin{pmatrix}
               \xi(v)^{Mk}&\xi(w)^{Mk}\\
               \xi(v)^{Nk}&\xi(w)^{Nk}
           \end{pmatrix}.
\]
This is invertible for every $k$ outside the fixed
exceptional primes of Theorem~\ref{thm:idealrank}.
Thus all power sums agree separately and recover
the multisets.
\end{proof}

For example, if $A_v$ and $B_v$ are the unramified
roots of two unitary cuspidal representations of
$\GL_2(\A_F)$, the latter algebraic at almost all
$v$, it suffices for each required sign to compare
the completed twists as in Corollary~\ref{cor:shortdiv}.
Theorem~\ref{thm:ampdiv} then gives equality of
their finite logarithmic derivatives. At each good
rational $p$ the positive power sums in
\eqref{eq:algpair} agree, hence so do its polynomials.
Corollary~\ref{cor:twoalgtwists} and strong
multiplicity one \cite[Theorem 10.26]{Getz}
identify the two representations.

\begin{corollary}\label{cor:oneslope}
Let $n$ be the common size of the multisets of
Corollary~\ref{cor:twoalgtwists}. Suppose the products
$D_v=\prod_{\alpha\in A_v}\alpha$ are algebraic.
Suppose further that for every extension $\nu$ to
$\overline{\Q}$ of the $p$-adic valuation normalized
by $\nu(p)=1$ we have
\[
        |\nu(\beta)|\le C_0,\qquad
        |\nu(D_v)|\le C_1
             \qquad(v\mid p,\ \beta\in B_v)
\]
at almost all rational primes, with fixed nonnegative
bounds. Then the plus sign in \eqref{eq:algpair} with
$\xi$ replaced by $\xi^M$ suffices over every $F$
for any positive integer $M$ satisfying
$M|\mu_F|>nC_0+C_1$.
\end{corollary}
\begin{proof}
The preceding argument works unchanged up to a
pair $v,w$ with $\pp_w/\pp_v\in\mathcal J_F$, since
passing to a positive power preserves both kernels
and $\mathcal J_F$ is saturated. Put
$z=\xi(w)/\xi(v)$. At every unramified $p$
under consideration we have
\[
      \nu(z)=-a^-\cdot
                (\mathbf1_{\Omega_w}-\mathbf1_{\Omega_v})
             =-2\sum_{\sigma\in\Omega_w}a^-_\sigma
             \ \in|\mu_F|\Z
\]
by \eqref{eq:angj}, choosing the sets of embeddings
for the prime of $E$ defined by $\nu$. At least
one such valuation is nonzero, since otherwise
$a$ would annihilate the nonzero $G$-span of
these odd vectors. Thus $|\nu(z)|\ge|\mu_F|$
for some $\nu$ above $p$.

After dividing the paired roots by $\xi(v)^M$, the
grouped equality identifies the multiset union of
$A_v,z^M A_w$ with that of $B_v,z^M B_w$.
If $k>0$ elements of $A_v$ are taken from $z^M B_w$
in this identification, taking the valuation of
their product together with the other $n-k$ elements
gives $|\nu(D_v)|\ge kM|\mu_F|-nC_0>C_1$. Hence $k=0$,
which proves equality for both places.
\end{proof}

\begin{theorem}\label{thm:onecusptwist}
Let $\pi,\tau$ be unitary cuspidal representations
of $\GL_2(\A_F)$ with root multisets $A_v,B_v$.
Suppose that at almost all $v$ the elements of
$B_v$ and the product of the elements of $A_v$
are algebraic. Fix an integer $M\ne0$.
Equality in \eqref{eq:algpair} for the positive
sign with $\xi^M$ in place of $\xi$ at almost
all $p$ is equivalent to one of the following.
\begin{enumerate}
 \item $\pi\simeq\tau$.
 \item $F$ is CM with conjugation $c$, and
 \[
            \pi\simeq\tau^c\otimes(\xi^c/\xi)^M .
 \]
\end{enumerate}
If both central characters have finite order, only
the first alternative is possible. With prescribed
central characters at most one $M$ can admit the
second alternative.
\end{theorem}
\begin{proof}
For $F=\Q$ use $\xi=1$ and strong multiplicity one.
Otherwise the single squared-norm argument of
Corollary~\ref{cor:twoalgtwists} separates all
singleton classes and recovers the combined roots
in each pair. Suppose an absolute degree-one prime
$v$ belongs to a pair $v,w$ outside the exceptional
set. Choose a generator $\gamma$ of a power of
$\pp_w/\pp_v$ all of whose conjugates have modulus
one. Then $L=\Q(\gamma)$ is CM. The two primes
restrict to distinct primes of $L$, since the
valuations of $\gamma$ have opposite signs. Further,
$v$ is the only prime over its restriction, since all
such valuations are negative. The prime below is
unramified in $F$ and $v$ has degree one, so
$[F:L]=1$ by the degree formula. Thus $F$ itself is
CM and $w=cv$ since $c\gamma=\gamma^{-1}$.

Write $\pi'=\pi\otimes\xi^M$, $\tau'=\tau\otimes\xi^M$.
At almost every absolute degree-one prime we therefore
have
\[
 \begin{cases}
    b_v(\pi')=b_v(\tau') &\text{if $F$ is not CM},\\
    b_v(\pi')+b_v((\pi')^c)=b_v(\tau')+b_v((\tau')^c)
                               &\text{if $F$ is CM}.
 \end{cases}
\]
In the second line a singleton and its conjugate
are both singletons, since the partner of a degree-one
prime, if present, must be its conjugate.
Pair with $b_v(\pi')$ as in Lemma~\ref{lem:means}.
Omitting the higher degrees changes the sum by a bounded amount
before normalization, by
$\sum_p p^{-2(1-2/9)}<\infty$. The pairings are one
for isomorphic cusps and zero otherwise, by the same
higher-power estimate and
\cite[Theorem 2.2.7, p.~52]{RamSL2},
\cite[\S3.2]{Thorner}. The left side thus gives
at least one, forcing the asserted alternatives.
Conversely conjugation permutes the places over $p$
preserving residue degrees, so either identification
gives the polynomial identity.

In the CM case $\xi^c/\xi$ has infinite order. Indeed
choose an unramified rational prime splitting completely
in $E$ outside the finite set of
Theorem~\ref{thm:idealrank}, by Chebotarev. There $v$
and $cv$ are distinct and $\xi(cv)/\xi(v)$ has infinite
order. The second alternative requires
$\omega_\pi=\omega_\tau^c(\xi^c/\xi)^{2M}$, giving
both assertions on the central characters.
\end{proof}

The second alternative really occurs. In a CM field
choose a quadratic extension and an odd split prime
of the base. Take a quadratic character upstairs
ramified at one prime above it and trivial at the
other, by adjoining the square root of an element
of valuation one at the first and a local square
at the second, using weak approximation. Its
conjugate is different. Cyclic induction gives a
cusp $\tau$ with roots of unity at good primes
by \cite[\S2.3, Proposition 2.3.1(2),(4),
pp.~53--54]{RamSL2}. At a split prime the two
roots come from the two places upstairs. At an
inert prime the self-twist makes them opposite,
and their squares are the value upstairs by base
change.

Thus their orders are bounded and the
central character has finite order by
Lemma~\ref{lem:means}.
The quotient $\xi^c/\xi$ has algebraic values on
ideals, since for every fractional ideal $\aaI$
a principal power $\aaI^b=(\alpha)$ gives
$(c\aaI/\aaI)^b=(c\alpha/\alpha)$ with all
archimedean moduli one. Hence for every $M\ne0$
the indicated $\pi$ has algebraic roots and differs
from $\tau$ by the comparison of central characters.

Theorem~\ref{thm:onecusptwist} applies in particular
if on a sequence of intervals as in
Theorem~\ref{thm:ampdiv} the completed functions of
$\pi\otimes\xi^M$ and $\tau\otimes\xi^M$ differ in
order at only $o(H\log H)$ distinct points. Indeed
that theorem forces equality of all finite logarithmic
coefficients, hence the grouped polynomial identity.

\subsection{Three twists without any algebraicity hypothesis}
\label{ssec:threepowers}
\sectionopening{In this subsection, we compare two pairs of local roots using the twists $1,\xi,\xi^{-1}$. Corollary~\ref{cor:threecusps} also gives the reduction to two twists for central characters of finite order.}

Another use of the rank estimate removes all
restrictions on the two multisets of roots.
It matters that there are few roots \emph{at a
single place}, even when there are many places of
the same norm.

\begin{theorem}\label{thm:factorial}
Let $F$ have degree $d\ge2$, and take the single
character $\xi$ constructed in
Theorem~\ref{thm:idealrank}. For $n\ge1$, choose
any $k$ distinct integers $m_1,\ldots,m_k$ with
$k!>2n$. For all but at most
$\min\{(d-2)^2,(s-1)^2\}$ rational primes $p$
the following implication holds for arbitrary
multisets $A_v,B_v$ of $n$ nonzero complex numbers
at each $v\mid p$. If
\begin{equation}\label{eq:factorial}
    \prod_{v\mid p}\prod_{\alpha\in A_v}
           (1-\alpha\xi(v)^{m_j}T^{f_v})
     =\prod_{v\mid p}\prod_{\beta\in B_v}
           (1-\beta\xi(v)^{m_j}T^{f_v})
                  \qquad(1\le j\le k),
\end{equation}
then $A_v=B_v$ for every $v\mid p$. The exceptional
set depends only on the character.
For $n=2$ one can take $-1,0,1$.
\end{theorem}

\begin{proof}
For distinct integers $a_1,\ldots,a_h$ and
distinct positive $z_1,\ldots,z_h$ the matrix
$(z_i^{a_j})_{i,j}$ is invertible. Indeed a
nonzero real linear combination of $h$ such powers
has at most $h-1$ distinct positive zeros, by
dividing by the lowest power, differentiating
and applying Rolle's theorem inductively.

A nonzero Laurent polynomial in $b$ variables
vanishing whenever two coordinates coincide has
at least $b!$ nonzero monomials. For $b=1$ this
is immediate. As a polynomial in the last variable
its nonzero coefficient polynomials vanish whenever
two earlier variables coincide, so each has at
least $(b-1)!$ terms. Pick distinct positive values
of the earlier variables for which at least one
coefficient is nonzero. They exist by univariate
interpolation successively. The specialized Laurent
polynomial has the $b-1$ given numbers as positive
zeros, so there are at least $b$ nonzero coefficient
polynomials. This proves the claim.

For each $p$ let $\mathcal I_p$ be the group
of norm-one fractional ideals supported above $p$.
The groups $\mathcal I_p$ form a direct sum inside
the ideal group, so
$\mathcal K_\xi\cap\mathcal I_p\ne1$ for at most
the stated number of primes by
Theorems~\ref{thm:idealrank} and~\ref{thm:algrank}.
Fix any other $p$ and distinguish $i\mid p$.
Choose $Y_v$ with $Y_v^{f_v}=\xi(v)$, and put
$Z_v=Y_v/Y_i$. The $Z_v$ for $v\ne i$ generate
a free abelian subgroup $\Delta$ of $\C^\times$
with these elements as a basis. Indeed if
$\prod_{v\ne i}Z_v^{a_v}$ is torsion, raise to
a common multiple $D$ of the $f_v$. Then
\[
       \bigg(\prod_{v\ne i}\pp_v^{D a_v/f_v}\bigg)
             \pp_i^{-D(\sum_{v\ne i}a_v)/f_i}
                 \ \in\mathcal K_\xi\cap\mathcal I_p ,
\]
so all $a_v$ vanish.

Replace each element of $A_v$ or $B_v$ by all of
its $f_v$th roots, and denote the signed difference
of the resulting multisets by $P_v$. Multiplication
of all entries by $z$ is denoted $zP_v$.
Splitting the polynomials into linear factors with
constant term one and then dividing all roots by
$Y_i^{m_j}$ gives
\[
                    \sum_{v\mid p} Z_v^{m_j}P_v=0 .
\]
This is an equality of signed multiplicities, hence
holds separately in each coset of $\Delta$.
Identify one coset with $\Delta$ by choosing its
origin, and represent it by Laurent monomials in
variables $X_v$ indexed by $v\ne i$. Multiplication
by $Z_v$ becomes multiplication by $X_v$.
Write $P_v^*$ for the resulting Laurent polynomial
of the part of $P_v$ in this coset. It has at most
$2n$ terms, independent of $f_v$. Two different
$f_v$th roots of the same number differ by a
nontrivial torsion factor and therefore cannot lie
in the same coset. We have the identities
\begin{equation}\label{eq:cosetpoly}
              P_i^*+\sum_{v\ne i}X_v^{m_j}P_v^*=0
                         \qquad(1\le j\le k).
\end{equation}

Specialize the variables to positive values different
from one, with at most $k-1$ distinct values. Group
terms with the same value. By the first elementary
fact, including the value one for $i$, the $k$
equations give $P_i^*=0$ at this specialization.
Thus $P_i^*$ vanishes identically upon identifying
the variables in any partition into at most $k-1$
blocks. If it is nonzero, choose a partition into
the smallest number $b$ of blocks for which it
stays nonzero. This includes the option of keeping
every variable separate. We have $b\ge k$, and
identifying any two of the $b$ remaining variables
gives zero. By the second elementary fact the
result has at least $b!\ge k!$ terms, impossible
since identification cannot increase the number
of terms. The case of no variables is immediate
from the displayed equations.

This proves $P_i=0$ in every coset. Raising the
roots to $f_i$th powers and dividing multiplicities
by $f_i$ gives $A_i=B_i$. The choice of $i$ was
arbitrary.
\end{proof}

\begin{proposition}\label{prop:factsharp}
For arbitrary local data and $d\ge k+1$, the
factorial threshold is sharp for every $k\ge2$.
For $k\ge3$ one can even require equal products
of the two multisets at every place.
\end{proposition}
\begin{proof}
Take a rational prime splitting completely in
the normal closure outside the exceptional set.
Choose $k+1$ places over it and form the $k$ by
$k+1$ matrix with entries $Y_v^{m_j}$ in the
group ring of $\C^\times$, now with $Y_v=\xi(v)$.
In this ring a monomial denotes the point mass
at the given number and multiplication of point
masses multiplies the numbers. Take the alternating
maximal minors as a kernel column, by expanding
a determinant with a repeated row. Each minor has
$k!$ distinct terms. Indeed the difference of two
exponent lists has sum zero, and the ratios to
any distinguished $Y_i$ are multiplicatively
independent. The two signs give multisets of size
$k!/2$ at each place. For $k\ge3$ each variable
occurs with each given exponent equally often for
both signs, by interchanging two other indices.
Hence the two products are equal.

At the remaining places take identical multisets,
and pad both sides equally to reach any
$n\ge k!/2$, using ones. The kernel column identity
is exactly \eqref{eq:factorial} after splitting
into linear factors. The chosen roots all have
modulus one. Chebotarev provides infinitely many
such primes.
\end{proof}

\begin{proposition}\label{prop:factboundary}
In Theorem~\ref{thm:factorial} let $k\ge2$,
$2n=k!$ and $\sum_j m_j\ne0$. Then the same
conclusion holds provided at each $v$ the product
of \emph{all} $2n$ numbers in $A_v,B_v$ together
is torsion.
\end{proposition}
\begin{proof}
We first record a consequence of the polynomial
argument. A nonzero Laurent polynomial vanishing
whenever its variables take at most $b-1$ distinct
positive values has at least $b!$ terms, by the
minimal partition argument. If it has exactly
$b!$ terms with $b\ge2$, some variable takes at
least $b$ different exponents. Otherwise evaluate
on the Cartesian grid formed from $b-1$ distinct
positive numbers. In each variable this evaluation
is injective on the span of its occurring monomials
by the first determinant argument. Repeating in
each coordinate contradicts vanishing. For that
variable every nonzero coefficient polynomial
has at least $(b-1)!$ terms. Indeed let the other
variables take at most $b-2$ values and vary the
chosen one freely. The coefficient vanishes for
all such assignments, which gives the bound
(trivial if $b=2$). Thus exactly $b$ exponents
occur, each with $(b-1)!$ terms.

Work in one coset $z\Delta$ as in
Theorem~\ref{thm:factorial}, using homogeneous
coordinates. Represent the element
$z\prod_vY_v^{u_v}$, $\sum_v u_v=0$, by the
monomial $X^u$ in variables for \emph{all} places
above $p$. The exponent is unique by independence
of the ratios. Write $P_v^*$ for the polynomials
in these coordinates, now homogeneous of total
degree zero. The equations become
\[
                       \sum_v X_v^{m_j}P_v^*=0
                                \qquad(1\le j\le k).
\]
Indeed setting any one variable to one recovers
\eqref{eq:cosetpoly}, and this substitution is
injective on each fixed total degree.
Call $v$ active if $P_v^*\ne0$. For such a $v$
set $X_v=1$. The polynomial then vanishes whenever
the other coordinates take at most $k-1$ positive
values, by the same separation argument, allowing
the value one by continuity. It has exactly $k!$
terms, so it uses one root from each of the $2n$
original entries without repetitions or cancellations.
The mean exponent vector $c$ of these terms is the
same for all active $v$. Indeed the product of
their corresponding numbers is torsion, since
raising to $f_v$ gives the product in the hypothesis.
Thus $z^{k!}\prod_wY_w^{k!c_w}$ is torsion, and
the sum-zero condition and independence of ratios
give uniqueness of $c$.

For every active $v$ the exponent $u_v$ in $P_v^*$
is constant, hence equal to $c_v$. To see this,
after setting $X_v=1$ scale all remaining variables
by the same positive number. The vanishing on at
most $k-1$ values is preserved. Thus each homogeneous
part separately has this vanishing and, if nonzero,
requires $k!$ terms. There can be only one, which
proves the claim.

Choose an active $v$ and a coordinate $w\ne v$
taking $k$ different exponents in $P_v^*$ as above.
Each of these exponents belongs to
$c_w+\{m_1,\ldots,m_k\}$. Indeed if one exponent
$e$ does not, take the terms at $X_w$-exponent
$e$ in every displayed equation. The term indexed
by $w$ makes no contribution, by its constant
exponent if active. Thus these slices of
the other polynomials satisfy the same equations,
with zero in position $w$. Every nonzero slice
would require $k!$ terms, impossible at $v$.
Consequently the $k$ exponents are exactly the
indicated $k$ values, with equal frequencies.
Their mean gives
$c_w=c_w+k^{-1}\sum_j m_j$, a contradiction.
\end{proof}

For $k\ge3$ and $\sum_j m_j=0$, the minors in
Proposition~\ref{prop:factsharp} already have product
one on each side, since each exponent occurs
equally often on each variable for a fixed sign.
For $\sum_j m_j\ne0$ add the inverse of the common
product on each side at each place. This gives
counterexamples with determinant one at rank
$k!/2+1$ whenever $d\ge k+1$.

\begin{theorem}\label{thm:twotorsion}
Suppose $n=2$ and all local products on \emph{both}
sides have finite order. The two products at a place
need not be the same. Then two distinct integers
$a,b$ with $a+b\ne0$ suffice in
Theorem~\ref{thm:factorial}.
\end{theorem}
\begin{proof}
First map every root to its class modulo
$\mu_\infty$. The signed multiset $P_v$ there is
invariant under inversion. Indeed each side has
the two inverse classes with multiplicity $f_v$
because its product before taking roots is torsion.
Thus the identities for $a,b$ give identities also
for $-a,-b$ in this quotient. There are at least
three distinct exponents. The proof of
Theorem~\ref{thm:factorial} works in this quotient
as well, since the $Z_v$, $v\ne i$, are still
independent and each signed multiset is supported
on at most four points. Thus the image of every
$P_v$ is zero.

Now work in the original group and fix any coset
$z\Delta$. Its parametrization by exponent vectors
is injective even after passage to the quotient
by torsion. Each $P_v^*$ has at most two monomials,
since all its roots project to one common pair of
inverse classes. We claim its coefficient sum is
zero. For $P_i^*$ this follows by setting all
variables in \eqref{eq:cosetpoly} equal to $t>1$.
The two equations isolate the term for $i$,
since $t^a\ne t^b$, and we let $t$ decrease to
one. The same applies with any other distinguished
place in this coset, since the ratio group $\Delta$
is unchanged. The case of a single place is immediate.

Any nonzero $P_v^*$ therefore has two distinct
exponents $u,u'$ with opposite coefficients. Their
sum $h=u+u'$ is the same for every nonzero
$P_v^*$ in this coset. Indeed
$z^2\prod_{w\ne i}Z_w^{h_w}$ is torsion by the
inverse-class property, and independence modulo
torsion gives uniqueness of $h$. Consequently
\[
            P_v^*(X^{-1})=-X^{-h}P_v^*(X)
\]
for all $v$ in the coset if any polynomial is
nonzero. Invert all the variables in
\eqref{eq:cosetpoly} and cancel the common factor.
The two negative exponents are now available even
before taking the quotient. The same three-power
argument forces vanishing in this coset and hence
in every coset.
\end{proof}

\begin{corollary}\label{cor:threecusps}
For two unitary cuspidal representations of
$\GL_2(\A_F)$ take the three twists
$1,\xi,\xi^{-1}$, or just $1,\xi$ when both central
characters have finite order. For $F=\Q$ use only
the trivial twist. The representations are
isomorphic if for each of these twists the orders
of their completions differ at only $o(H\log H)$
points on a sequence of intervals as in
Theorem~\ref{thm:ampdiv}. The intervals may depend
on the twist.
\end{corollary}
\begin{proof}
That theorem gives equality of the finite logarithmic
derivatives, hence \eqref{eq:factorial} by equality
of all the coefficients at $p^r$. The preceding
theorems give local equality almost everywhere.
Strong multiplicity one \cite[Theorem 10.26]{Getz}
finishes the proof.
\end{proof}

\paragraph{Two powers can fail, even for cusps.}
Let $E/K$ be Galois with dihedral group of order
$2l$ for an odd $l\ge3$, generated by $g,h$ with
$g^l=h^2=1$ and $hgh=g^{-1}$. Take $F=E^{\langle h\rangle}$.
This includes any nonnormal cubic extension with
its normal closure. For instance one can take
$\Q(\sqrt[3]{2})/\Q$ since $X^3-2$ is Eisenstein
and its two other roots are nonreal.
For every two distinct integers $a,b$ we will
construct distinct unitary cusps over $F$ with
the same central character satisfying
\eqref{eq:factorial} for $a,b$ almost everywhere.
When $a+b=0$ this character has finite order.

Take $\lambda=\xi\circ N_{E/F}$ and write
$\lambda_j(x)=\lambda(g^j x)$. Put
\[
      P=\prod_{\substack{1\le j<l\\j\ {\rm odd}}}\lambda_j,
      \qquad
      Q=\prod_{\substack{1\le j<l\\j\ {\rm even}}}\lambda_j .
\]
Composition by $h$ interchanges $P,Q$ since
$\lambda\circ h=\lambda$. The quotient $P/Q$
has infinite order. At a rational prime split
completely in the normal closure over $\Q$
outside the exceptional set of
Theorem~\ref{thm:factorial}, evaluate at a prime
of $E$ above it. The $\lambda_j$ give the $\xi$
values at $l$ distinct primes of $F$, since
the cosets $\langle h\rangle g^j$ are distinct.
The exponents in $P/Q$ sum to zero and are not
all zero, so use the independence modulo torsion
proved there.

We need an order-three character $\psi$ of $E$
invariant by $g$ and inverted by $h$. Write
$L=E^{\langle g\rangle}$. Choose a degree-one
prime $\mathfrak l$ of $L$ split over $K$ and
completely split in $E$ and in the auxiliary
field for $L$ and the prime three in the character
construction of Theorem~\ref{thm:singleweil}.
Such primes exist by Chebotarev, taking rational
primes splitting completely in a common normal
closure. That construction, which uses only the
ray class sequence, gives a character $\psi_0$
of order three of exact conductor $\mathfrak l$.
Take
\[
             \psi=(\psi_0/(\psi_0\circ h))\circ N_{E/L}.
\]
It has the asserted symmetries and remains
ramified above $\mathfrak l$, since
$h\mathfrak l\ne\mathfrak l$ and the relevant
local norm maps are isomorphisms.

Induce the two characters
\[
             \theta_+=P^aQ^b\psi,\qquad
             \theta_-=P^bQ^a\psi
\]
from $E$ to $F$. Neither is invariant by $h$
because $P/Q$ has infinite order. Their two
$h$-orbits are different, since
$\theta_+/\theta_-=(P/Q)^{a-b}$ and
$\theta_+/(\theta_-\circ h)=\psi^2$. Thus the
inductions are distinct cusps by
\cite[\S2.3, Proposition 2.3.1(2),(4),
pp.~53--54]{RamSL2}. Indeed their base changes
have the indicated pairs of characters, determined
by the prime pairings of Lemma~\ref{lem:means}.
The central character of either induction is the
quadratic character of $E/F$ times the restriction
of the inducing character to $\A_F^\times$.
At split primes this follows from the product
of the two values upstairs. At inert primes the
two roots are opposite and their squares are the
value upstairs, giving the minus sign. The good
factors determine the character. On $\A_F^\times$
we have $P=Q$ and $\psi=1$, the latter by its
odd order. This proves the determinant assertions.

Finally $P\circ g=Q$ and
$Q\circ g=\lambda P/\lambda_1$. Thus
\[
       (\lambda^a\theta_-)\circ g=\lambda^a\theta_+,
              \qquad
       (\lambda^b\theta_+)\circ g=\lambda^b\theta_- .
\]
The Euler factors of the twisted inductions
grouped by primes of $K$ are exactly the
corresponding grouped factors of these characters
of $E$, by the split and inert calculation.
Conjugation by $g$ leaves these products unchanged,
which proves both comparisons even before grouping
by rational primes. Equation~\eqref{eq:ampliminf}
then makes the finite logarithmic derivatives equal
everywhere for each of these two twists. The orders
of the completed functions agree too, by the
reflection argument in Theorem~\ref{thm:ampdiv}.

\section{Finite trace functions and the two inductions}\label{sec:tracefunctions}
\sectionopening{In this section, we determine the local parameters attached to a finite trace function, also at ramified places (Theorem~\ref{thm:tracelocal} and Corollary~\ref{cor:elemlocal}), and study the two induced characters of Lemma~\ref{lem:a5} for projective image $A_5$. Their realization gives a cuspidal match (Proposition~\ref{prop:two}), their realization for every representation of projective image $A_5$ is equivalent to a match for every irreducible two-dimensional Artin representation (Theorem~\ref{thm:induction}), and for a companion pair the inductions from the field of degree twelve determine the matches (Theorem~\ref{thm:twelveonly}).
\par
We then derive the local consequences of a symmetric cube comparison (Theorem~\ref{thm:cubelocal}) and show that a realization of a single induction without a match forces a real zero in $(1/2,1)$ (Theorem~\ref{thm:singleind} and Corollary~\ref{cor:minimalzero}). The compact group criterion and the finite list of criteria for a given level are in Section~\ref{sec:reductions}.}
\subsection{The local meaning of an arbitrary finite trace function}
\label{ssec:tracelocal}
\sectionopening{In this subsection, we recover the local parameter at each place from a finite trace function. Theorem~\ref{thm:tracelocal} treats the restrictions to decomposition groups before any global character assertion.}

A finite class function giving the good traces need
not be known to be a character. We prove that it is
a character on \emph{every decomposition group},
including those at the ramified places. We use only
the finite interpolation of Lemma~\ref{lem:archsep}
in this argument.

\begin{theorem}\label{thm:tracelocal}
Assume the hypotheses on $t$ in
Theorem~\ref{thm:cyclic}, with no condition on the
rank of its translates. Let $H$ be its finite
Galois quotient and $D_v\le H$ a decomposition
group. At every finite place the local parameter of
$\pi_v$ has zero monodromy and finite image. In the
arithmetic convention of Section~\ref{sec:finite},
it factors through $D_v$, and its trace on $D_v$
is exactly $t|_{D_v}$. In particular its conductor
exponent is
\begin{equation}\label{eq:localtconductor}
  c(\pi_v)=
  \sum_{i\ge0}\frac{1}{|I_0|}
                \sum_{g\in I_i}\big(2-t(g)\big),
\end{equation}
where $I_i$ are the lower ramification groups in
$D_v$. The corresponding infinite-place assertion
is the sign statement of Theorem~\ref{thm:cyclic}.
\end{theorem}

We first prove a comparison principle and a
globalization lemma.

\begin{lemma}\label{lem:averagelocal}
Let $\Pi$ be a formal finite complex linear
combination of unitary cuspidal representations of
general linear groups over $F$. Write $b_{v,k}(\Pi)$
for the same combination of the $k$th power sums
of the local standard roots, using only the nonzero
roots, also at ramified places. Suppose $u$ is a
class function of a finite Galois quotient with
\[
          b_{v,k}(\Pi)=u(\Frob_v^k)
   \quad\text{at all good places off a finite set,
                for every }k\ge1 .
\]
Then at every finite place, for any Frobenius lift
$\phi$ in the decomposition group with inertia $I$,
\begin{equation}\label{eq:averagelocal}
          b_{v,k}(\Pi)=\frac{1}{|I|}
                              \sum_{g\in I}u(\phi^k g)
                         \qquad(k\ge1).
\end{equation}
\end{lemma}

\begin{proof}
Write $u$ as a linear combination of characters
of induced lines from cyclic subgroups as in
Theorem~\ref{thm:cyclic}, and use the corresponding
Hecke functions. For any such induced representation
the trace on inertia invariants is the average on the
right of \eqref{eq:averagelocal}, since averaging
over $I$ is the projection to its fixed space.
This gives the local power sum in the upstairs
function, including the residue-degree multiplier
when grouping over $v$. Indeed an inertia orbit on
the cosets gives a fixed line precisely when the
stabilizer acts trivially on the inducing line.
Frobenius permutes these lines in cycles, one cycle
of length $f(w/v)$ per contributing prime $w$,
with product around it the value at Frobenius at
$w$. This is the local calculation given in detail
for \eqref{eq:inductionanalytic} below.

Twist $\Pi$ by each $\xi\in\mathcal T_F$ and
the Hecke functions by the corresponding norm
pullbacks. At every finite $v$ this multiplies
both power sums by $\xi(v)^k$. For the standard
factors this follows from
\cite[Theorem 1.2.2(1)--(3), p.~13 and \S3.2.1,
p.~37]{Wed}. An unramified twist acts on
$(\ker N)^I$ by multiplying the Frobenius operator
by its uniformizer value. For an upstairs factor
the value is $\xi(v)^{f(w/v)}$.

The difference of the two finite negative logarithmic
derivative combinations is supported at finitely many
rational primes. It is identically zero. To prove this
in arbitrary rank, the finite local root and gamma
bounds in \cite[\S3.1, (3.2), p.~5]{Thorner} give
regularity on $\Re s\ge1/2$ for this finite difference
and its completion. Indeed the local exponent is
strictly below $1/2$ at all places. By the functional
equations the residues of the completed combination
are unchanged under reflection in the critical line.
Here one may use \cite[Theorem 3.1, p.~6]{Thorner}
against the trivial character of $\GL_1$, shifting
back by the imaginary norm exponent if necessary.
Thus there are no completed poles anywhere.

Factor the finitely many local polynomials in the
variable $p^{-s}$, including all residue-degree powers.
If some factor $1-\alpha p^{-s}$ with $\alpha\ne0$
has a nonzero total weight in the logarithmic
derivative, it gives a full vertical progression of
poles. A different factor for the same $p$ has none
of these poles, and a progression for another prime
meets it at most once, since the logarithms of two
distinct rational primes have irrational ratio.
The gamma derivatives have only finitely many possible
imaginary parts of poles. Thus the progression could
not be canceled in the completed difference, a
contradiction. This proves vanishing of every finite
coefficient.

At $p^l$ this says that the differences in
\eqref{eq:averagelocal} for $v\mid p$, $f_v\mid l$,
$k=l/f_v$, multiplied by $\log q_v$, sum to zero
with weights $\xi(\pp_v^{l/f_v})$. The ideals are
distinct and of equal norm, so
Lemma~\ref{lem:archsep} proves the formula at each
place.
\end{proof}

\begin{lemma}\label{lem:solvglobal}
Let $v$ be finite and $\rho$ a two-dimensional
finite-image complex representation of $G_{F_v}$,
possibly reducible. It is the restriction of an
irreducible two-dimensional Artin representation of
$G_F$ of solvable image.
\end{lemma}
\begin{proof}
We may prescribe finite order local characters at
any finite set of places by a finite order global
character, using reciprocity and the Grunwald--Wang
theorem \cite[Theorem 2.2, p.~7]{WangGW}. Take a
common multiple of the local orders as exponent.
In the exceptional case doubling this exponent is
allowed and still preserves the prescribed components.
There is no condition on the auxiliary ramification.

If $\rho=\rho_1\oplus\rho_2$, choose a quadratic
extension $M/F$ splitting at $v$ and at a second
finite place $v'$. Use weak approximation
\cite[Theorem 7.20]{ANT} on a square-root generator,
prescribing local squares there and odd valuation at
a third place. On $M$ prescribe the two lines at
the two primes above $v$ and distinct lines at the
two primes above $v'$. Induce the resulting finite
character to $F$. Its two conjugates are distinct
by the condition at $v'$, hence the two lines in
the restriction to $G_M$ are exchanged and the
induction is irreducible. Its image is solvable
since the diagonal subgroup has index at most two.
The split local restriction is the required sum.

Suppose $\rho$ irreducible. Its image is solvable
by the local ramification filtration
\cite[Corollary 7.59]{ANT}. If it is the induction
of a character from a quadratic local field, realize
this field as the completion of a quadratic extension
of $F$ by approximating the local square class, and
prescribe the inducing character at its unique prime
over $v$. The global induction is irreducible by
the irreducible local restriction and again has
solvable image. By the classification argument in
Lemma~\ref{lem:pairlist} this leaves only projective
images $A_4$ and $S_4$.

Each such projective image lies in a subgroup of
$\mathrm{PGL}_2(\C)$ isomorphic to $S_4$. In the
$A_4$ case take the normalizer of the normal Klein
four group. In suitable coordinates on the projective
line its nonidentity maps are $z\mapsto-z,1/z,-1/z$.
Indeed diagonalize the first, and the second must
exchange its fixed points, so rescaling suffices.
The centralizer of these maps is that same four
group, as one verifies on the maps $z\mapsto az,a/z$.
Conjugation by $z\mapsto iz$ and by
$z\mapsto(z+1)/(z-1)$ gives distinct transpositions
of the three maps. The normalizer therefore has order
twenty-four. It contains no element of order twelve,
since its quotient by the four group is $S_3$ and
the kernel has exponent two. The orbit argument in
Lemma~\ref{lem:pairlist} therefore identifies it
with $S_4$.

Take the action on four letters so obtained for
the local projective representation. A separable
monic quartic over $F_v$ realizes exactly this
action on its roots. For each orbit take an integral
element of the stabilizer field in the local
projective kernel field with precisely that stabilizer.
Such elements exist since finitely many proper
linear subspaces cannot cover a vector space over
an infinite field. One may see this by multiplying
nonzero linear forms vanishing on the respective
subspaces. Scale to integrality and translate by
integers to separate the orbits. Take the product
over the four roots.

Approximate the coefficients by a monic quartic over
$F$ so closely that the four roots lift uniquely
in disjoint small balls of equal radius about the old
roots in the local splitting field. Explicitly, at
each old root $x$ make $|f(x)|<|f'(x)|^2$ for the
new integral local polynomial $f$, with
$|f(x)/f'(x)|$ smaller than the chosen radius, itself
less than $|f'(x)|$. Here $|f'(x)|$ retains its
nonzero old value. Newton iteration converges since
the derivative keeps its absolute value and the
new error is at most the square of the correction,
by Taylor expansion. Uniqueness in the ball follows
by factoring the difference of two polynomial values,
whose divided difference has absolute value $|f'(x)|$.
The permutation of the balls is the original local
action. The global action on the new roots thus
gives a projective representation into this $S_4$
with precisely the prescribed restriction.

Finally choose determinant-one lifts of the finite
projective image. Their multiplication defect is a
continuous cocycle with values in $\{\pm1\}$. Viewed
in $\mu_\infty\simeq\Q/\Z$ with \emph{trivial} action
it is a coboundary by Tate's theorem
\cite[Theorem 2.1.1, p.~15]{Patrikis}. Correct the
lifts by the inverse cochain. The cochain has finite
image by continuity into a discrete group, so the
lift has finite image. Its local restriction differs
from $\rho$ by a finite scalar character. Correct
by a global character as at the outset. The result
is irreducible by restriction and solvable as a
scalar extension of a subgroup of $S_4$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:tracelocal}]
\emph{The local parameter is finite.}
By Theorem~\ref{thm:cyclic} we have equality at all
powers outside a finite set, and $\omega$ corresponds
to a character $d$ on $H$. For any finite-order
Hecke character $\eta$, apply
Lemma~\ref{lem:averagelocal} to $\pi\otimes\eta$
and $t\eta$ on a common finite quotient.
For each fixed finite $v$ this makes
$b_{v,k}(\pi\otimes\eta)$ periodic in $k\ge1$.
Thus every nonzero local root of this twist is a
root of unity. Indeed for period $h$ and distinct
nonzero roots $z$ with multiplicities $m_z$ we have
$\sum_z m_z(z^h-1)z^k=0$ for $k\ge1$, so use
Vandermonde inversion. Every finite-order local
twist is available by \cite[Theorem 2.2]{WangGW}.

Use for a moment the geometric convention of
\cite[Theorem 1.2.2, \S\S3.1--3.2]{Wed} for the
Frobenius-semisimple parameter $(U,N)$ of $\pi_v$.
The inertia image is finite, $\det U$ has finite
order, and the roots are the eigenvalues of
geometric Frobenius on $(\ker N)^I$. If $N\ne0$
then $\ker N=\operatorname{im}N$ is a line. Its
character divided by that of the quotient line is
the norm, by $U(g)NU(g)^{-1}=|g|N$. Thus the
Frobenius eigenvalue on this line has modulus
$q_v^{-1/2}$, since the determinant has modulus one.
Twist by the inverse unit character of the line,
extended by value one on a uniformizer. This
gives a nonzero Euler root of modulus $q_v^{-1/2}$,
a contradiction. Hence $N=0$.

A positive power of Frobenius centralizes the finite
inertia image. It is semisimple and commutes with
the Weil image. On each of its eigenspaces the
representation is semisimple, since after an
unramified scalar twist making this power trivial
there, the image is finite. If $U$ is reducible it
is thus a sum of two characters. Exposing each line
in turn by the same unit twist as above makes its
uniformizer value a root of unity, so $U$ is finite.
If irreducible, the central power is scalar and has
finite order by the determinant. This too gives
a finite image. It therefore extends to the local
Galois group \cite[\S3.1.3, p.~34]{Wed}. Dualize
to the arithmetic convention of Section~\ref{sec:finite}
and write $\rho$ for the resulting finite parameter.

\paragraph{Recovering the whole decomposition group.}
By Lemma~\ref{lem:solvglobal} globalize $\rho$ to
an irreducible solvable Artin representation $R$.
Let $\tau$ be its cuspidal match by Langlands--Tunnell
as in Section~\ref{sec:split}. By
\cite[Proposition 1.5, pp.~4--5]{MR} and the
archimedean verification in Section~\ref{sec:finite},
$\tau_v\simeq\pi_v$. This application of the
all-place comparison concerns only a known match
of solvable image. On a common finite quotient for
$H$ and $R$ form the nonnegative class function
\[
                     u=|t-\tr R|^2 .
\]
Use the following signed sum of the four tensor
lifts over $F$,
\[
   \Pi=(\pi\boxtimes\widetilde\pi)
             +(\tau\boxtimes\widetilde\tau)
             -(\pi\boxtimes\widetilde\tau)
             -(\tau\boxtimes\widetilde\pi).
\]
Here we use the isobaric representations of
\cite[Theorem M, p.~54, Theorem 2.2.4 and
(2.2.5), p.~51]{RamSL2}.
Each is a sum of unitary cuspidal representations
and has the prescribed Rankin--Selberg local
$L$-factor at \emph{every} finite place. At good
places the power sum of a tensor product is the
product of the power sums. The dual power sums
are conjugates by unitarity, so the comparison in
Lemma~\ref{lem:averagelocal} holds with this $u$.
At our chosen $v$ all four local factors are equal,
so $b_{v,k}(\Pi)=0$ for every $k\ge1$. Thus every
average on the right of \eqref{eq:averagelocal}
vanishes. As the powers of Frobenius run through
every coset modulo inertia, nonnegativity gives
\[
            t(g)=\tr R(g)\quad
       \text{on the entire local decomposition group}
\]
in the common quotient, writing $t$ for its
inflation. The local group in the common quotient
maps onto $D_v$, since both are images of the same
absolute decomposition group. On the kernel the
trace is two. A finite-order matrix of degree two
with trace two is the identity, so $\rho$ descends
to $D_v$. This proves the trace assertion.
In \eqref{eq:art} average this character over the
lower groups and apply the local conductor equality
proved in Section~\ref{sec:finite} to get
\eqref{eq:localtconductor}.
\end{proof}

\begin{corollary}\label{cor:elemlocal}
Under the hypotheses of Theorem~\ref{thm:tracelocal}
suppose every two-generated elementary subgroup
of $H$ is contained in a conjugate of a decomposition
group. Then $\pi$ has an Artin match through $H$.
Here \emph{elementary} means a direct product of a
group of prime-power order with a cyclic group of
coprime order.
\end{corollary}
\begin{proof}
Let $E_0$ be any elementary subgroup. Each subgroup
of $E_0$ is elementary, by taking the prime-power
and complementary parts of each element by powering.
Theorem~\ref{thm:tracelocal} and the determinant
$d$ from Theorem~\ref{thm:cyclic} give
\begin{equation}\label{eq:tracecayley}
      t(x)t(y)=t(xy)+d(y)t(xy^{-1})
                     \qquad(x,y\in E_0)
\end{equation}
by the degree-two characteristic polynomial on
the subgroup generated by $x,y$. The determinant
there is $d$ by the two power traces.

We show $t|_{E_0}$ is a character. Take any
irreducible $S$ with nonzero coefficient in its
character expansion. Independence of matrix
coefficients in $x$ as in Lemma~\ref{lem:translate}
applied to \eqref{eq:tracecayley} gives
\[
           S(y)+d(y)S(y^{-1})=t(y)1_S .
\]
Extend $y^\#=d(y)y^{-1}$ linearly to the group
algebra. This is an anti-involution. Extend $t$
linearly too, so that $S(a)+S(a^\#)=t(a)1_S$.
Every traceless matrix $A$ is $S(a)$ for a sum
$a$ of commutators. Indeed $S$ maps the group
algebra onto the matrix algebra by matrix coefficient
orthogonality, and the off-diagonal matrix units
and the differences of diagonal ones are commutators.
Then $t(a)=0$ since $t$ is central, and
$S(a^\#)=-A$. Applying the relation to $a^2$ gives
$2A^2=t(a^2)1_S$, impossible in dimension at least
three by taking $A=\diag(1,-1,0,\ldots,0)$.

In dimension one we already have the sum of the
two characters $S,d/S$. In dimension two, for
each nonscalar $S(y)$ its two eigenvalues are
distinct, so their product is $d(y)$ and sum
$t(y)$. For a scalar $S(y)$ multiply $y$ by an
element with nonscalar image, which exists by
irreducibility. Multiplicativity gives the
determinant formula also at $y$, and the matrix
relation then gives the trace. Thus the restriction
is always a character. Brauer's criterion
\cite[Theorem 7.11, pp.~30--31]{Bump}, proved in
the needed form in the integrality step of
Theorem~\ref{thm:twores} below, gives integral
character coefficients for $t$ on $H$.
That step uses only these elementary restrictions
and rationality from Theorem~\ref{thm:cyclic}.
Norm one by Lemma~\ref{lem:means} and $t(1)=2$
give a genuine irreducible of degree two. As in
Theorem~\ref{thm:finitehecke}, the first two power
traces identify its local polynomials almost
everywhere.
\end{proof}

The decomposition-group hypothesis need not hold.
For instance $\Q(\sqrt{13},\sqrt{17})$ has group
$C_2^2$ but cyclic decomposition groups. At $13$
the other radicand is a square since $17\equiv4$
modulo $13$, and at $17$ one has $13\equiv8^2$.
At $2$ the number $17$ is a square since it is one
modulo eight, by lifting odd squares one binary digit
at a time. Every other finite place is unramified,
and both radicands are positive. Thus the local computation
leaves a genuine subgroup condition in the global
integrality argument.

\subsection{Realizing the two inductions}
\label{ssec:realizeind}
\sectionopening{In this subsection, we deduce the existence of a cuspidal match by comparing the cuspidal constituents of the two sums in Proposition~\ref{prop:two}.}

\begin{proposition}\label{prop:two}
For the above $r$, suppose each of the two induced representations
in Lemma~\ref{lem:a5} has its good Frobenius polynomials realized
almost everywhere by a finite sum of unitary cuspidal representations
of general linear groups over $F$. The sum means union of the good
root multisets with multiplicity. Then $r$ has a cuspidal match.
\end{proposition}
\begin{proof}
For each distinct cuspidal isomorphism class $\tau$ in the two sums
let $m_\tau$ be its first multiplicity minus its second. Its good
roots all have modulus one outside a finite set because the entire
multiset there comes from a finite group. Denote their sum by
$b_v(\tau)$. We have
\[
 \sum_\tau m_\tau b_v(\tau)=\tr r(\Frob_v),\qquad
 \sum_\tau m_\tau\dim_{\mathrm{std}}(\tau)=2,
\]
where $\dim_{\mathrm{std}}(\tau)$ is the degree of the general
linear group. For two of these constituents the logarithm of
$L(s,\tau\times\widetilde{\tau'})$ gives
\[
 {\cal M}_F(b_v(\tau)\overline{b_v(\tau')})
       =\mathbf{1}_{\tau\simeq\tau'} .
\]
Indeed the pole criterion and nonvanishing used in
Lemma~\ref{lem:means} hold for all these degrees
\cite[p.~1, \S3.2, Theorem 3.1]{Thorner},
\cite{JS81}. The pole at one is simple
when it occurs. Removing norm twists translates the argument and
a pole at one still requires equality of the unitary representations.
Local bounds \cite[(3.4)]{Thorner} give regularity at one for removed
factors since the two local exponents are each less than $1/2$.
At the remaining primes all higher prime powers contribute
$O(\sum_v q_v^{-2})$ by the modulus-one property.

Taking the mean square and applying Chebotarev and character
orthogonality gives $\sum_\tau m_\tau^2=1$. These are integers.
Thus just one multiplicity is nonzero, and the dimension identity
forces it to be $+1$ in degree two. Cancel common multisets of roots
in the identity of Lemma~\ref{lem:a5} at almost all places. The
remaining cuspidal representation has the required full polynomials.
\end{proof}

If $M/F$ is cut out by $r$, the two characters are finite characters
over $M^H$ and $M^J$ by reciprocity. These extensions of degrees
twelve and ten are nonnormal, since the corresponding subgroups
downstairs have distinct conjugates. The cyclic base change theorem
alone supplies neither of the weak inductions required in
Proposition~\ref{prop:two}. Applying \cite[Theorem~1.1(2)]{CompBI}
gives both (Theorem~\ref{thm:condreverse}(1)).

\subsection{The exact strength of the two inductions}
\label{ssec:allind}
\sectionopening{In this subsection, we prove the converse to Proposition~\ref{prop:two} when the assertion ranges over all irreducible Artin representations of degree two over $F$ (Theorem~\ref{thm:induction}).}

The preceding sufficient condition is also necessary when imposed
for all the indicated representations over a fixed $F$.

\begin{theorem}\label{thm:induction}
For a number field $F$ the following assertions are equivalent.
\begin{enumerate}
\item Every irreducible two-dimensional Artin representation over
$F$ has a cuspidal match.
\item For every such representation with projective image $A_5$,
both induced characters of Lemma~\ref{lem:a5} admit the unitary
cuspidal sums of Proposition~\ref{prop:two} over $F$.
\end{enumerate}
\end{theorem}
\begin{proof}
The second assertion implies the first by the classification,
Langlands--Tunnell and Proposition~\ref{prop:two}. For the converse,
we give the representation calculations explicitly. Write
$\delta=\det V$. There is an irreducible companion $V'$ with character
\[
 \chi_{V'}(g)=\delta(g)^{-3}\tr V(g^7).
\]
Indeed on two eigenvalues $a,b$,
$a^7+b^7$ is the trace of $\Sym^7 V$ minus that of
$\delta\otimes\Sym^5 V$. Thus the displayed function is an
integer combination of irreducible characters. Its squared modulus
is $|\tr V(g^7)|^2$, which depends only on the projective class.
The seventh power permutes $A_5$, with inverse the thirteenth power
since $7\cdot13\equiv1\bmod 30$. The average over $G$ is the average
over $A_5$ of $|\tr V|^2$ composed with $x\mapsto x^7$, and therefore gives
norm squared one. By orthogonality the virtual character is a
single irreducible character up to sign, and its dimension two
fixes the sign.

Let $W=\Sym^2 V\otimes\delta^{-1}$, with eigenvalues $a/b,1,b/a$.
We claim that
\begin{equation}\label{eq:companion}
 \Ind_H^G\lambda \simeq (V\oplus V')\otimes W .
\end{equation}
Both sides transform by $c$ under scalars $c$ and have dimension
twelve. At projective order two the two traces of $V,V'$ vanish.
At projective order three $\tr W=0$. In both cases $\Ind_H^G\lambda$
also has trace zero, since $H/Z\simeq C_5$ gives no fixed cosets
there. For projective order five
write the eigenvalues as $cz,cz^{-1}$ with $z$ a primitive fifth
root, possible since their ratio is a primitive fifth root.
Then the traces of $V,V'$ are $c(z+z^{-1})$ and $c(z^2+z^{-2})$.
Their sum is $-c$ and $\tr W=1+z^2+z^{-2}=-(z+z^{-1})$.
This gives $\tr V(g)$ as required by the fixed-coset calculation.
This proves \eqref{eq:companion}.

Assume the first assertion. Apply it to $V$ and $V'$ inflated
to $G_F$, obtaining $\pi,\pi'$. The adjoint transfer
$\operatorname{Ad}(\pi)$ of Gelbart--Jacquet is cuspidal by
the criterion in \cite[paragraph preceding Theorem 6.1, p.~870]{KS}. Indeed
a nontrivial self-twist would be quadratic by central characters
and give a self-twist of $V$ by reciprocity and Chebotarev. An
intertwiner with this twist is nonscalar and has scalar square by
irreducibility. Its two eigenspaces are lines stable under the
kernel of the twist.

The image would have an abelian subgroup
of index at most two, contradicting nonsolvability.
The adjoint transfer has good roots
$a/b,1,b/a$ and trivial central character, the latter also following
from its good roots by the Hecke character mean. Therefore both
pairs $(\pi,\operatorname{Ad}(\pi))$ and
$(\pi',\operatorname{Ad}(\pi))$ satisfy the unitary cuspidal
hypotheses of Kim--Shahidi \cite[Theorem A, pp.~837--838]{KS}.
Their tensor products are isobaric automorphic representations of
$\GL_6$ with the required good roots, and by the same theorem each is
induced from unitary cuspidal representations.

This can also be seen
directly. Each is an isobaric sum
$\boxplus_i\sigma_i|\det|^{t_i}$ with $\sigma_i$ unitary cuspidal on
$\GL_{n_i}$ and $t_i$ real. At a good place the Satake multiset of the
sum is the union of those of the summands, and here it consists of
eigenvalues of a finite-order matrix, all of modulus one. The product
of the $n_i$ roots coming from $\sigma_i|\det|^{t_i}$ is
$\omega_{\sigma_i}(\varpi_v)q_v^{-n_it_i}$, of modulus $q_v^{-n_it_i}$,
and it is a product of numbers of modulus one. So every $t_i=0$, and
the tensor products are sums of unitary cuspidal representations.
Together they realize the left side of \eqref{eq:companion}.

It remains to remove one copy of $\pi$. Its multiplicity in this
sum is the first mean of the trace of the sum times
$\overline{b_v(\pi)}$, by the Rankin--Selberg calculation of
Proposition~\ref{prop:two}. Chebotarev makes the same mean the
multiplicity of $V$ in $\Ind_H^G\lambda$, which is positive by
Lemma~\ref{lem:a5}; in fact it equals one, since
$\langle\Ind_J^G\eta,V\rangle=\langle\eta,V|_J\rangle=0$ by Frobenius
reciprocity, because the element $cA\in J$ has $\eta(cA)=c$, which is
not one of its eigenvalues $c\omega,c\omega^2$. Removing one copy of $\pi$ therefore
leaves a unitary cuspidal sum with the good polynomials of
$\Ind_J^G\eta$.

The two induced representations do not depend on the choices made in
Lemma~\ref{lem:a5}. The two eigenlines for $\lambda$ are exchanged by
a lift of the inverting element, which normalizes $H$, and induction
from conjugate characters gives isomorphic representations, so
$\Ind_H^G\lambda$ is unchanged. Replacing $B$ by $-B$ changes $\eta$ by the sign of
$J/Z$, but $\Ind_J^G\eta\simeq\Ind_H^G\lambda\ominus V$ by the lemma,
so it is unchanged as well.
\end{proof}

\subsection{Using only the field of degree twelve}
\label{ssec:twelveonly}
\sectionopening{In this subsection, we work with a representation and its companion together. Theorem~\ref{thm:twelveonly} replaces the two different degrees by two inductions from the same field of degree twelve.}

We can dispense with the induction from the
second field in Lemma~\ref{lem:a5}, provided we use
two characters of the first field.
The two resulting representations to be compared
have the same degree. This prevents the simple
dimension argument of Proposition~\ref{prop:two}
from applying to their difference.

Use $V,V'$ and $\delta=\det V$ as in the proof of
Theorem~\ref{thm:induction}. Write
\[
 C=\Sym^3 V\otimes\delta^{-1},\qquad
 D=\Sym^5 V\otimes\delta^{-2}.
\]
Let $A$ denote the induction of the eigenline
character $\lambda$ from $H$ in Lemma~\ref{lem:a5},
and $A'$ the analogous induction for $V'$.
In fact $H$ is the same for both. At $g$ with
eigenvalues $a,b$, the eigenvalues on $V'$ are
$a^7/(ab)^3,b^7/(ab)^3$, as follows by applying
the trace formula at $g$ and $g^2$. Thus the
projective kernels coincide and one can use
the character $\lambda^7\delta^{-3}|_H$ for
the second induction. By a realization of any
of these finite representations we mean a
unitary cuspidal sum with the full good roots
as in Proposition~\ref{prop:two}.

\begin{theorem}\label{thm:twelveonly}
For this fixed pair $V,V'$ the following are equivalent.
\begin{enumerate}
\item Both have cuspidal matches.
\item Both $A$ and $A'$ have realizations.
\end{enumerate}
If these conditions hold, $C,D$ have cuspidal
matches of degrees four and six, and
$\Ind_J^G\eta$ is realized by their sum.

Even a realization of $A$ alone has exactly
three distinct constituents of degrees two,
four and six. The degree-four constituent
matches $C$. At almost every place the degree-two
constituent has the roots of $V$ or $V'$. The
former choice holds outside a set of Dirichlet
density zero, and the two choices only differ
at projective order five.
\end{theorem}

\begin{proof}
The proof of Theorem~\ref{thm:induction} already
gives the implication from the first condition
to the second, using only this pair: apply it to $V$, and with the roles
exchanged to $V'$, whose companion is again $V$ (on normalized roots
$x^{49}=x^{\pm1}$). We prove
the assertion about one realization first.

\paragraph{The finite characters and their roots.}
For a projective element of odd order $h$, write
$V(g)=cX$ with $\det X=1$ and $X^h=1$. This is
possible and unique since the two square roots
of the determinant differ by sign and $h$ is odd.
At projective order two take either square root
$c$ of the determinant. Divide each character
value below by $c$. At order five put
$u=z+z^{-1}$ for a primitive fifth root $z$
with eigenvalues $z,z^{-1}$ on $X$, and put
$u'=z^2+z^{-2}$. Thus $u+u'=-1$, $uu'=-1$.
The two values are interchanged on the two classes
of size twelve. The table is
\[
\begin{array}{c|rrrrrr}
 h& V&V'&C&D&A&A'\\
 \hline
 1& 2&2&4&6&12&12\\
 2& 0&0&0&0&0&0\\
 3&-1&-1&1&0&0&0\\
 5& u&u'&-1&1&u&u'
\end{array}
\]
For the middle columns sum the powers of either
eigenvalue of $X$ with odd exponents from $-j$
to $j$ for $j=3,5$. For the last columns use the
fixed cosets in Lemma~\ref{lem:a5}. In particular
\begin{equation}\label{eq:twelvedecomp}
       A=V\oplus C\oplus D,\qquad
       A'=V'\oplus C\oplus D .
\end{equation}
The four different summands in the two formulas
are irreducible and pairwise inequivalent (by degree, and $V\not\simeq V'$
since their traces differ at projective order five). Indeed
the scalar cancels in the character norm and
the class sizes $1,15,20,12,12$ in $A_5$ give
squared norm one in each case. Consequently
$\langle A,A\rangle=3$ and $\langle A,A'\rangle=2$.
At order three the normalized roots of $A$ are
four copies of each of the three cube roots,
and at order two they are six copies of each
of $i,-i$, by \eqref{eq:twelvedecomp}.

\paragraph{Forcing a constituent of degree two.}
Call the realization $\mathcal A$. Rankin
orthogonality as in Proposition~\ref{prop:two}
and Chebotarev give a sum of squares of
multiplicities equal to three. Thus there are
three distinct cusps, each with multiplicity one.

For any one of them, say $Y$ of degree $d$, the
good roots are a submultiset of those of $A$.
Consequently its central character has finite order.
Indeed the exponent of the finite group kills
the good values, so apply Lemma~\ref{lem:means}
to that power of the central character.
It factors through $G$, since at split primes
all roots are one, by Chebotarev on the compositum
with the character field. At $g$ with $V(g)=c1_2$
the character is $c^d$, again by Chebotarev.
But $-1_2$ is a commutator in the image of $V$
by the eigenline exchange in Lemma~\ref{lem:a5}.
Here we take $G$ to be the image of $V$ as there.
Hence $d$ is even. The quotient of the central
character by $\delta^{d/2}$ is trivial on scalars
and therefore trivial by perfection of $A_5$.

At a good prime put $y=b_v(Y)/c$, with $c$ taken
at Frobenius. The corresponding normalized roots
have product one. Let $\mathbb E_5$ be the
conditional version of $\mathcal M_F$ on projective
order five, of density $24/60$. Pair $Y$ with
$\mathcal A$ and use the table to obtain
\[
             60=12d+24\mathbb E_5(yu),
               \qquad \mathbb E_5(u^2)=3/2 .
\]
In particular the first mean here exists.
The Rankin norm of $Y$ is one, and on the scalar
classes $y=d$. Cauchy--Schwarz at order five
gives
\begin{equation}\label{eq:twelvebound}
                 60\ \ge\ d^2+4(5-d)^2 .
\end{equation}
For precision, use the lower limit for the mean
of $|y|^2$ on these primes. It is at least
$|\mathbb E_5(yu)|^2/\mathbb E_5(u^2)$ by applying
the inequality before taking the limit. This
justifies \eqref{eq:twelvebound} without assuming
the existence of a conditional second moment.

Thus $d\le6$ and the only degree lists are
$(4,4,4)$ and $(2,4,6)$. Suppose all three are
four. At order three the normalized roots of
each cusp are four cube roots with product one.
The multiplicities of $1,\zeta_3,\zeta_3^{-1}$
are
\[
        (4,0,0),\ (2,1,1),\ (0,2,2),\
                   (1,3,0),\ (1,0,3).
\]
Their trace squares in absolute value are
$16,1,4,7,7$. The three traces sum to zero
and the sole trace of modulus one is $1$.
Thus the sum of their squares in absolute value
is at least six. At order five the sum of squares
is at least $u^2/3$ since the sum of the traces
is $u$. The three norms would give
\[
         180\ \ge\ 3\cdot16+20\cdot6+
                         24\cdot(3/2)/3=180 .
\]
Equality at order five requires all three
normalized traces to be $u/3$, which is impossible.
The traces are algebraic integers as sums of
roots of unity. But $u/3$ is not an algebraic integer, being a
root of $9x^2+3x-1$. As the possible multisets are finite,
the strict gap is uniform. This excludes the
first list.

\paragraph{Recovering the degree-four constituent.}
Take $d=2$ and call the corresponding cusp $\pi$.
At order two determinant one after normalization
forces $i,-i$. At order three the pair is either
$1,1$ or the two primitive cube roots. Thus
the right side of \eqref{eq:twelvebound} can
be increased by twenty, giving equality since
$4+36+20=60$. More explicitly, the contribution
at order three to the norm times sixty is
at least twenty. At order five subtracting $u$
from $y$ gives the identity
\[
       |y|^2=|y-u|^2+2\Re(yu)-u^2 .
\]
The mean contribution of the last two terms
times sixty is $24\cdot(3-3/2)=36$.
All the excess terms must therefore have mean
zero. Since the values are in a fixed finite
set, $\pi$ agrees with $V$ in trace and hence
in both roots outside a set of Dirichlet
density zero.

Its adjoint is cuspidal, and so is
$S(\pi)=\Sym^3\pi\otimes\delta^{-1}$.
Indeed a nontrivial self-twist of $\pi$ or
of its adjoint would have order dividing two
or three respectively by central characters.
For the adjoint, first take it as the isobaric
lift. The good traces on a density-one set are
those of $V$ or its adjoint, respectively.
A self-twist character factors through $G$ by
Chebotarev at the split primes, and is trivial
on the scalars by the same argument since
neither trace vanishes there. Perfection of
$A_5$ excludes it. Thus the adjoint criterion
and the symmetric cube theorem
\cite[p.~870 and Theorem 6.1, pp.~870--871]{KS}
apply. In the monomial case induction from
a quadratic field would give the corresponding
quadratic self-twist. These cusps are unitary
by their finite order central characters.

The good roots of $S(\pi)$ have modulus one
and agree in density one with those of $C$.
Its Rankin pairing with $\mathcal A$ is
therefore $\langle C,A\rangle=1$, by boundedness
and the same calculation as before. Hence it is
the degree-four constituent. At order three a
normalized pair $1,1$ on $\pi$ would require
six copies of $1$ on $\pi\boxplus S(\pi)$,
while $A$ contains only four. At order five
the normalized pair of $\pi$ consists of two
fifth roots with product one. The possibility
$1,1$ is again excluded since $A$ has only two
copies of $1$ there, by \eqref{eq:twelvedecomp}.
This leaves exactly the two inverse primitive pairs.
The cube has the same roots on either pair,
namely the four nonidentity fifth roots after
normalization. We have proved that $S(\pi)$
matches $C$ at almost all places, as claimed.

\paragraph{Eliminating the last exceptional primes.}
If $\mathcal A'$ also exists, then by the first part with $V,V'$
exchanged, denote its degree-two constituent by $\pi'$. It is distinct
from $\pi$ since the two Galois traces differ
on projective order five, a set of positive
density. The Rankin pairing of the two sums
is two. As there is one cusp of each degree in
each sum, the constituents of degrees four
and six are common. Cancel their good root
multisets. At projective order five the pairs
from $V$ and $V'$ are disjoint. The multiset
difference of $\pi,\pi'$ equals that of $V,V'$
by \eqref{eq:twelvedecomp}. Thus the two pairs
must agree with their respective targets there
as well. This proves both matches.
Finally the common degree-six constituent
matches $D$ by cancellation, and
Lemma~\ref{lem:a5} identifies $C\oplus D$ with
the induced representation of degree ten.
\end{proof}

The second induction here is needed even when the first has been realized;
both hold by \cite[Theorem~1.1(2)]{CompBI}. The argument uses no automorphic
action of a field automorphism on the coefficients of the first realization. In particular the degree-two cusp
obtained from just one induction has only been
identified at density one.

\subsection{Local consequences of a symmetric cube comparison}
\label{ssec:cubelocal}
\sectionopening{In this subsection, we determine what equality of symmetric cubes implies for the original local factors. Theorem~\ref{thm:cubelocal} records the consequences for the companion pair.}

The match for the degree-four constituent just
obtained determines much of the original local
parameter even at the ramified places. We prove a
general form that also applies to other constructions
of that constituent.

Write $S(U)=\Sym^3 U\otimes(\det U)^{-1}$
on two-dimensional parameters and $S(\pi)$
for the corresponding automorphic transfer,
using the central character in the twist.
A scalar $c1_2$ acts by $c1_4$. In particular
the homomorphism $S:\GL_2(\C)\to\GL_4(\C)$ is
faithful. Indeed a matrix in the kernel fixes
every line spanned by a pure cube and so fixes
every line in $\C^2$. It must be scalar, hence
the identity.

The following comparison of local factors is stated for all degrees in
\cite[Proposition 9, p.~10]{Martin}, with a proof sketch along the lines
of \cite[Th\'eor\`eme 4.6]{DS} and \cite[Proposition 1.5]{MR}. We give a
complete proof.

\begin{proposition}\label{prop:lfn}
Let $K$ be a number field, $\Pi$ a unitary cuspidal automorphic
representation of $\GL_n(\A_K)$ and $\rho$ an $n$-dimensional Artin
representation of $\Gal(\bar K/K)$ with $L(s,\Pi_v)=L(s,\rho_v)$ for almost
all places $v$. Then $L(s,\Pi_v)=L(s,\rho_v)$ at every finite place $v$, and
$\prod_{v\mid\infty}L(s,\Pi_v)=\prod_{v\mid\infty}L(s,\rho_v)$.
\end{proposition}

\begin{proof}
We use geometric Frobenius throughout, as in \cite[(1.4.1), p.~6]{TateNT}
and \cite[Theorem 1.2.2]{Wed}. Fix a nontrivial character
$\psi=\prod\psi_v$ of $\A_K/K$ and self-dual measures $dx_v$, so that their
product is the Tamagawa measure. Put
$\gamma(s,V,\psi_v)=\varepsilon(s,V,\psi_v)L(1-s,V^\vee)/L(s,V)$, and the
same on the automorphic side. For finite $v$ write
$\varphi_v=\mathrm{rec}(\Pi_v)$. The local Langlands correspondence
preserves $L$- and $\varepsilon$-factors of twists by characters and
contragredients \cite[Theorem 1.2.2(1)--(5), p.~13]{Wed}.

\emph{Exponents.} At each place $v$ write the generic unitary
$\Pi_v$ as a full induction from square-integrable representations
$\sigma_j$ twisted by real powers $s_j$ of the absolute determinant.
By \cite[p.~13, immediately after (3.1)]{MS04},
$\theta_v:=\max_j|s_j|<1/2$. For $n=1$ this just says that the
unitary character has exponent zero. Since
$L(s,\Pi_v)=\prod_jL(s+s_j,\sigma_j)$ and each $L(s,\sigma_j)$ is
holomorphic for $\Re s>0$, all poles of $L(s,\Pi_v)$ lie in
$\Re s\le\theta_v<1/2$. The same holds for $\Pi^\vee$. The poles of the
local Artin factors lie on $\Re s\le0$. At infinity we use Jacquet's compatibility theorem \cite{Jac79}
as stated in \cite[Theorems~3 and~6, pp.~404 and~406]{Knapp}.

It applies to every irreducible admissible representation over $\R$ or
$\C$, hence to $\Pi_v$ and its dual. With the determinant exponent
$s+(n-1)/2$ in the Godement--Jacquet integral, we fix the scalar in the
local $L$-factor by the parameter formulas
\cite[(1.4), (3.6), (3.8), (4.6), (4.8)]{Knapp}.
A real character $\operatorname{sgn}^{\delta}|\cdot|^t$,
$\delta\in\{0,1\}$, contributes $\Gamma_\R(s+t+\delta)$.
A complex character $(z/|z|)^\ell |z|^{2t}$ contributes
$\Gamma_\C(s+t+|\ell|/2)$, as does its induction to the real Weil group
when $\ell\ne0$. Thus each factor is a product of shifted real gamma
factors, since $\Gamma_\C(s)=2(2\pi)^{-s}\Gamma(s)
=\Gamma_\R(s)\Gamma_\R(s+1)$.

\emph{Local vanishing.} Let $\phi=(r,N)$ be a Frobenius-semisimple
Weil--Deligne representation at a finite $v$. There is an open subgroup
$H$ of inertia $I_v$ with $r|_H=1$. Its image in the abelianized Weil
group is open in the image $\mathrm{Art}(\OO_v^\times)$ of $I_v$, so it
contains $\mathrm{Art}(1+\pp_v^m)$ for some $m\ge1$. If a character $\chi_v$
of $K_v^\times$ is nontrivial on $1+\pp_v^m$, then $H$ acts on $r\otimes\chi_v$
by a nontrivial scalar character. Hence $(r\otimes\chi_v)^{I_v}=0$, and since
twisting does not change $N$, $L(s,\phi\otimes\chi_v)=1$. The same holds for
$\phi^\vee\otimes\chi_v^{-1}$. Characters of finite order of this kind exist:
extend a nontrivial character of $(1+\pp_v^m)/(1+\pp_v^{m+1})$ to the
finite group $\OO_v^\times/(1+\pp_v^{m+1})$ and put $\chi_v(\varpi_v)=1$.

\emph{Global identity.} Let $S$ be a finite set of places containing the
archimedean places, the finite places where $\Pi_v$, $\rho_v$ or $\psi_v$
ramify, and the finitely many places where equality is not assumed. At
finite $v\notin S$ the unramified $L(s,\Pi_v)$ has degree $n$ in $q_v^{-s}$,
hence so does $L(s,\varphi_v)$. So $N=0$ and $\varphi_v$ is unramified with
the Frobenius eigenvalues read off from $L(s,\Pi_v)=L(s,\rho_v)$, that is,
$\varphi_v\cong\rho_v$. Let $\chi$ be a Hecke character of finite order. At
$v\notin S$ the $L$- and $\varepsilon$-factors of $\Pi_v\otimes\chi_v$ and
$\rho_v\otimes\chi_v$ and of their duals agree, also when $\chi_v$ ramifies.
Dividing the functional equation of $L(s,\Pi\otimes\chi)$
\cite[Theorem 13.8, p.~179]{GJ72} by
that of $L(s,\rho\otimes\chi)$ \cite[(3.5.1)--(3.5.4), p.~16]{TateNT}, both
with $\varepsilon=\prod_v\varepsilon_v$, gives
\begin{equation}\label{eq:lfnstar}
   \prod_{v\in S}\gamma(s,\Pi_v\otimes\chi_v,\psi_v)
   =\prod_{v\in S}\gamma(s,\rho_v\otimes\chi_v,\psi_v).
\end{equation}

\emph{Archimedean places.} Prescribe the trivial character at infinity.
At each finite $v\in S$ take the larger of the two depths $m$ above for
$\varphi_v$ and $\rho_v$ and prescribe a finite-order character nontrivial
on $1+\pp_v^m$. If $M$ is the least common multiple of the prescribed
orders, \cite[Theorem 2.2, p.~7]{WangGW} gives a global $\chi$ of order
dividing $2M$, even in Wang's exceptional case. Auxiliary ramification
outside $S$ is harmless by the local comparison above.
At finite $v\in S$ all $L$-factors in
\eqref{eq:lfnstar} are $1$, and the $\varepsilon$-factors are of the form
$cq_v^{-as}$. Archimedean $\varepsilon$-factors are of the form $Ce^{-bs}$
\cite[(3.4.5), p.~15]{TateNT}. Thus
\[
 \prod_{v\mid\infty}\frac{L(1-s,\Pi_v^\vee)}{L(s,\Pi_v)}
 =E(s)\prod_{v\mid\infty}\frac{L(1-s,\rho_v^\vee)}{L(s,\rho_v)}
\]
with $E$ entire and nowhere zero. The reflected factors have no poles in
$\Re s<1/2$, while all poles of $L(s,\Pi_v)$ and $L(s,\rho_v)$ lie there.
So the two products $\prod L(s,\Pi_v)$ and $\prod L(s,\rho_v)$ have the
same divisor. A finite product of factors $\Gamma_\R(s+a)$ is determined by
its divisor (remove the rightmost pole and repeat), so the products agree.
Applied to the pair $(\Pi^\vee,\rho^\vee)$, which satisfies the hypothesis
by \cite[Theorem 1.2.2(5)]{Wed}, this also gives
$\prod L(s,\Pi_v^\vee)=\prod L(s,\rho_v^\vee)$.

\emph{Finite places.} Fix a finite $v_0\in S$ and choose $\chi$ as before
but with $\chi_{v_0}=1$. All archimedean $L$-factors in \eqref{eq:lfnstar}
now cancel, and with $P=L(s,\varphi_{v_0})$, $Q=L(s,\rho_{v_0})$ we obtain
\[
   \frac{L(1-s,\varphi_{v_0}^\vee)\,Q(s)}{P(s)\,L(1-s,\rho_{v_0}^\vee)}
   =E'(s),
\]
entire and nowhere zero. The poles of $P$ lie in $\Re s\le\theta_{v_0}$ and
those of $Q$ on $\Re s=0$, while $L(1-s,\varphi_{v_0}^\vee)$ and
$L(1-s,\rho_{v_0}^\vee)$ have their poles in $\Re s\ge1-\theta_{v_0}$, since
$\varphi_{v_0}^\vee=\mathrm{rec}(\Pi_{v_0}^\vee)$. Hence $Q/P$ is entire and
nowhere zero in $\Re s<1/2$, so $P$ and $Q$ have the same poles with
multiplicity. As both are inverses of polynomials in $q_{v_0}^{-s}$ with
constant term $1$, $P=Q$. Since $L(s,\Pi_{v_0})=L(s,\varphi_{v_0})$, this
proves the proposition.
\end{proof}

\begin{theorem}\label{thm:cubelocal}
Let $r$ be an Artin representation of dimension
two with projective image $A_5$ and companion
$r'$ as above (see \eqref{eq:companion}). Let $\pi$ be a unitary
cuspidal representation of $\GL_2(\A_F)$ whose central character is
$\omega=\det r$ via class field theory. Suppose the good local
polynomials of $S(\pi)$ and $S(r)$ agree almost
everywhere. Then at \emph{every} place $v$ the
local parameter of $\pi_v$ is isomorphic to $r_v$
or to $r'_v$. The choice at a finite place works
on the whole decomposition group. The infinite
components have type \eqref{eq:infty} with the
signs of $r$, and at every finite place the
monodromy operator is zero.

Write $\omega=\omega_5\,\omega_{5'}$ with $\omega_5$ of
$5$-power order and $\omega_{5'}$ of order prime to
five. At finite places,
\begin{equation}\label{eq:cubeconductor}
      |c(\pi_v)-a_v(r)|\ \le\ a_v(\omega_5).
\end{equation}
Equality of the two exponents on the left holds
whenever the local image of $r$ is nonabelian.
The ramification supports agree in all cases.
These assertions also hold with $r,r'$ exchanged.
\end{theorem}

\begin{proof}
\emph{Passing to towers.}
Let $K/F$ be obtained by successive cyclic
extensions of prime degree. At every step the
projective image remains $A_5$. Indeed its new
image is normal in its previous image with
cyclic quotient, and $A_5$ is perfect.
Consequently $S(r)|_{G_K}$ is irreducible by the
calculation for $C$ in Theorem~\ref{thm:twelveonly}.

Let $\pi_K$ be the iterated base change as in
Section~\ref{sec:split}. Taking powers of the
good roots preserves the comparison of $S(\pi_K)$
with $S(r)|_{G_K}$. Both $\pi_K$ and $S(\pi_K)$
are cuspidal. In fact if $\pi_K$ is a pair the
normalized cube is a sum of four unitary lines.
Otherwise the transfer exists by
\cite[\S6, Theorem 6.1, pp.~870--871]{KS}.
In either case we have a sum of cusps, all
unitary since their good roots have modulus one,
as in the proof of Theorem~\ref{thm:induction}.
By the Rankin calculation of Proposition~\ref{prop:two},
the sum of squares of their multiplicities is
one by Chebotarev and irreducibility. This leaves
a single cusp and excludes a pair.

By Proposition~\ref{prop:lfn}, applied to $S(\pi_K)$ and $S(r)|_{G_K}$,
the two degree-four standard factors are equal
at each finite place and their total infinite
factors agree. This also holds after simultaneous
twist by any finite order Hecke character of $K$,
since it preserves all hypotheses. For $S(\pi_K)$
we use functoriality at every place, including
the identification just before Proposition~6.3
of \cite[pp.~870--872]{KS}. This comparison
uses no converse from a single standard local
factor to a general degree-four parameter.

\paragraph{The real and complex places.}
In the two-dimensional representation $U$ of
an archimedean Weil group corresponding to
$\pi_v$, the parameter $U$ itself occurs in
$S(U)$. This follows from the two middle monomials
when $U$ is a pair of characters. For an irreducible
real parameter the normal subgroup $\C^\times$
has index two in the real Weil group. Its two
characters on $U$ are distinct and the other coset
exchanges their lines. The two middle monomials
after division by the determinant give $U$ with
a minus sign on that coset, isomorphic to $U$
by changing the sign of one basis vector.
Here the two lines exist by the semisimple
restriction to $\C^\times$ in the archimedean
parameter. If the two characters were equal,
the group would act through scalars and a single
matrix and the parameter would be reducible.

Thus the shifts for $\pi_v$ occur among those
for $S(\pi)_v$. The same holds after any sign
twist since $S(U\otimes\eta)=S(U)\otimes\eta$.
At $K=F$ all shifts belong to $\{0,1\}$ by
the total gamma comparison, with the conventions
of Subsection~\ref{ssec:infinite}. The argument
there, using \cite[(2.5), (2.7), (2.10), (2.13)]{Humphries},
excludes discrete series and gives \eqref{eq:infty}.
At a real place a pair of signs with $j$ trivial
ones gives $2j$ trivial signs in the normalized
cube, by listing the four monomials. The same
rule applies to $r$ at complex conjugation.
Twisting at this place alone among the real places
changes the total multiplicity of shift zero by
$4-4j$ on either side. Such a quadratic twist
exists by weak approximation as in that subsection.
This recovers $j$ and hence the required signs.

\paragraph{Triviality at a finite place.}
Fix a finite place $v$ and put $k=F_v$.
Let $L/k$ be the Galois extension cut out by
$r_v$, with group $\Gamma$. This group is solvable
by the ramification filtration
\cite[Corollary 7.59]{ANT}. Every Galois intermediate
extension $l/k$ in $L$ can be obtained by a tower
of cyclic prime-degree steps. Such a local tower
occurs as the chain of completions along a place
of a global tower as above. At each step apply
Grunwald--Wang for extensions
\cite[Theorem 2.3, p.~7]{WangGW} at the one
specified place. The special case requires the
degree to be divisible by eight
\cite[Proposition 2.1 and remark, p.~6]{WangGW},
so does not occur. We can also prescribe any
finite order character at the top local place as
a component of a finite order global character
by \cite[Theorem 2.2, p.~7]{WangGW}. Here even
the doubled exponent in the special case suffices.

For a Frobenius-semisimple local Weil--Deligne
parameter $(U,N)$ the inverse Euler polynomial
is computed on $(\ker N)^I$ with $I$ inertia,
by \cite[Theorem 1.2.2(1)--(5) and \S3.2.1]{Wed}
and \cite[Theorem 2.9]{ABPS}. We use the dual
when changing the Frobenius convention as in
Section~\ref{sec:finite}. In dimension four
the polynomial $(1-T)^4$ forces $N=0$, trivial
inertia and trivial Frobenius by semisimplicity.
Applied to a normalized cube this forces the
original parameter to be trivial. Indeed $S$
is faithful, and its differential is injective
since $S(\exp(tX))=\exp(t\,dS(X))$.

Take $l=L$. At the top place the polynomial
is $(1-T)^4$, hence $\pi_K$ has trivial parameter
there. Descending through the tower shows that
$\pi_v$ has finite-image parameter $\rho$ trivial
on the Weil group of $L$. We give the precise
base change argument since semisimple restriction
alone could miss monodromy.

At a step with finite parameter upstairs the
representation below cannot be special since
a special representation lifts to a special one
\cite[Ch.~7, Lemma 7.6, p.~64]{BC}. All intermediate
cuspidal representations have infinite-dimensional
local components. For a principal series use the
norm pullback formula \cite[Ch.~2, pp.~9--10]{BC}.
For a supercuspidal representation use restriction
of its Weil parameter
\cite[Theorem 12.1(iv), p.~30]{Scholze},
with the compatibility of the tempered lifts of
\cite[Ch.~I, Definition 6.1 and Theorem 6.2(a), p.~51]{AC}
and \cite[Ch.~2, p.~9]{BC} explained in
Proposition~\ref{prop:localbq}.

The central
character is finite here. In both cases the
parameter is finite since its restriction to
a subgroup of finite index is finite. This is
the descending induction of
Proposition~\ref{prop:localabelian}. It also
shows in the ascending direction that for our
now finite $\rho$ the local base changes through
any other such tower have the restricted parameters.
If the restriction splits, the character ratio
has finite order and cannot be an exceptional
ratio $|\cdot|^{\pm1}$ for normalized induction.
The determinant is $\omega_v$ by
\cite[Theorem 1.2.2(4)]{Wed}.

We may now view $\rho$ as a representation of
$\Gamma$. Take $l=L^{\ker\rho}$, which is Galois
over $k$. Repeating the construction, this time
triviality of the parameter on the automorphic
side forces triviality of $r_v$ on the Weil group
of $l$ by the same Euler polynomial calculation.
Thus $l=L$ and $\rho$ is faithful.

\paragraph{Recovering scalars.}
For any abelian normal subgroup $U\subseteq\Gamma$
take $l=L^U$. We claim
\begin{equation}\label{eq:localabeliancube}
                    S(\rho)|_U\simeq S(r_v)|_U.
\end{equation}
In fact for each character $\chi$ of $U$, twist
both sides of the degree-four comparison over
the top global field by a finite order character
with local component $\chi^{-1}$ via reciprocity.
The order of vanishing at $T=1$ of the inverse
Euler polynomial is the multiplicity of $\chi$
in the local parameter before twisting. Inertia
invariants fixed by Frobenius are precisely the
invariants of the whole group and Frobenius
acts semisimply. Thus all multiplicities agree.

If $\Gamma$ is abelian, take $U=\Gamma$. The
subgroup acting by scalars is identical for
$r_v,\rho$, with the same scalar character, by
\eqref{eq:localabeliancube} and faithfulness of
$S$. Indeed $S(X)=c1_4$ implies $X=c1_2$.
If $\Gamma$ is nonabelian both faithful
representations are irreducible, so in both
the subgroup acting by scalars is the centre.
Use \eqref{eq:localabeliancube} for the centre
to identify the scalar characters. In either
case write $Z$ for the common scalar subgroup.

\paragraph{One choice on the decomposition group.}
The order of $gZ$ is the same projective order
for either parameter. If it is two, both traces
are zero. For odd order $h=3,5$ the scalar $c$
in the normalization used in
Theorem~\ref{thm:twelveonly} is the same for
both representations. Indeed $c^2=\omega_v(g)$
and $c^h$ is the common scalar at $g^h$.
Thus the traces at order three agree and at
order five the two inverse pairs are the only
choices after normalization.

The group $\Gamma/Z$ is a solvable subgroup of
$A_5$. If it contains elements of order five,
there is a unique subgroup of order five. Otherwise
the Sylow congruence gives six such subgroups,
forcing order divisible by thirty, impossible
by simplicity and nonsolvability of $A_5$.
Choose a lift of a generator of that subgroup.
Replacing $r_v$ by $r'_v$ if necessary gives
agreement on that lift, hence on all its powers
and their products with $Z$. This change does
not affect traces at the other orders. We have
equality of characters on $\Gamma$, proving
the claimed isomorphism.

\paragraph{Conductor comparison.}
Both parameters have the same kernel, so their
ramification supports coincide. Use
\eqref{eq:art} on $\Gamma$ and the correspondence
with the local newform exponent proved there.
If on a nontrivial lower ramification group
$\Gamma_i$ the dimensions of fixed spaces
differ, one of the two has a fixed line.
It then splits there as $1\oplus\omega_v$ by
unitarity. Thus $\omega_v$ is injective on
$\Gamma_i$ by faithfulness. The subgroup
is cyclic and central, since it is normal
and conjugation preserves $\omega_v$. This
is impossible if $\Gamma$ is nonabelian, as
a nontrivial central subgroup then acts by
nontrivial scalars. For a generator $g$ of
$\Gamma_i$ the traces must differ, so $g$ has
projective order five. Its eigenvalues in the
representation with a fixed line are $1,\omega_v(g)$,
forcing $\omega_v(g)$ to have order five.
In particular $\Gamma_i$ itself has order five.
The absolute difference of the two codimensions
is one in this case, bounded by the codimension
for $\omega_5$. Summation with the nonnegative
weights in \eqref{eq:art} proves
\eqref{eq:cubeconductor}.
\end{proof}

The qualification at five-primary determinant
ramification matters. For instance inertia
eigenvalues $1,z^4$ with $z$ of order five
become $z^3,z$ under the companion operation.
For a tame cyclic inertia group of order five
the exponents are one and two respectively.
See also Subsection~\ref{ssec:numerics}.

\subsection{A zero obstruction for a single induction}
\label{ssec:singleind}
\sectionopening{In this subsection, we ask what could prevent a single induction from yielding the desired match. The obstruction in Theorem~\ref{thm:singleind} entails a real zero in $(1/2,1)$.}

Continue with a realization of $A$ alone as
in Theorem~\ref{thm:twelveonly}. Denote its
three constituents by $Y$, $S(Y)$ and $X$
in increasing degree. Put $P$ equal to the
projective field of $V$. Over $P^{J_0}$, for a
Klein four subgroup $J_0$ of $\Gal(P/F)=A_5$,
choose the quadratic Hecke character $\xi$
of any nontrivial character of $J_0$. Write
\[
                  \mathcal R(s)=L_{P^{J_0}}(s,\xi).
\]
It is independent of the choice, since the three
nontrivial characters are conjugate under the
normalizing $A_4$ and the Klein groups are conjugate.

\begin{theorem}\label{thm:singleind}
Let $V$ be as in Theorem~\ref{thm:twelveonly} and suppose $A$ has a
realization, with constituents $Y$, $S(Y)$, $X$, and let $P$, $J_0$, $\xi$
and $\mathcal R$ be as above. If $Y$ does not match $V$, there are a real
$\beta\in(1/2,1)$ and positive integers $a,b$
such that
\begin{equation}\label{eq:singleorders}
    3\ord_\beta\mathcal R\ge b,\qquad
    \ord_\beta\zeta_P\ge
       \max\{2a,\ 3+\ord_\beta\zeta_{P^{J_0}}\}.
\end{equation}
For $u_\pm=(-1\pm\sqrt5)/2$, write $\mathcal E_\pm$
for the good primes of projective order five
where $V$ has normalized trace $u_\pm$ and $Y$
has the other trace. Then
\begin{equation}\label{eq:oneswitch}
   \lim_{\lambda\downarrow0}\lambda
       \sum_{\substack{v\in\mathcal E_\pm\\ f_v=1}}
         (\log q_v)q_v^{-\beta-\lambda}
       =\frac{a+b\pm\sqrt5(a-b)}{10}>0 .
\end{equation}
In particular a single induction suffices to
produce a match for $V$ if $\mathcal R$ has
no real zero in $(1/2,1)$, or if either count
in \eqref{eq:oneswitch} up to $X_0$ is
$O(\sqrt{X_0}/\log X_0)$.
\end{theorem}

\begin{proof}
Use the same omission of bad places throughout,
including the infinite places, the primes above
two and all exceptions to the good comparisons.
For a finite or automorphic representation $U$
write $\mathcal D(U)$ for the negative logarithmic
derivative of its incomplete product, using
$\times$ for a Rankin--Selberg product. Use the
same notation with a subscript for a specified
function. Take the incomplete versions of
$\mathcal R$ and $\zeta_P$ as well. The omitted
finite factors for those functions have no
zeros or poles on the positive real axis.

The character $R=\Ind_{J_0}^{A_5}\xi$, using
$\xi$ also for the inducing line, has values
$(15,-1,0,0)$ in orders $1,2,3,5$. Indeed at
an involution the character sum on the three
nonidentity elements of $J_0$ is $-1$ and the
centralizer has order four. The induction
calculation gives $\mathcal R$ for this character.
All three nontrivial lines give the same function,
whence
\begin{equation}\label{eq:onezeta}
             \zeta_P=\zeta_{P^{J_0}}\mathcal R^3
\end{equation}
away from the omissions by the regular
representation of $J_0$. In the representation
ring, inflating from $A_5$ as necessary, we have
\begin{align}
 D\otimes V^\vee+\operatorname{Ad}V&=R,\notag\\
 D\otimes C^\vee+\Sym^2D\otimes\delta^{-1}&=3R,
                 \label{eq:onerelations}\\
 D\otimes D^\vee+D\otimes C^\vee&=\mathrm{reg}_{A_5}.
                 \notag
\end{align}
Here $\operatorname{Ad}$ is the symmetric square
divided by determinant. These follow from the
table in Theorem~\ref{thm:twelveonly}. For the
middle identity the normalized symmetric square
has values $21,-3,0,1$, by adding the square of
the trace to the trace at the square and dividing
by two. The value at an involution uses a
normalized lift squaring to $-1_2$.

Consider
\begin{align*}
 H_1&=\mathcal D_{\mathcal R}
            -\mathcal D(X\times\widetilde Y)
            -\mathcal D(\operatorname{Ad}Y),\\
 H_2&=\mathcal D(X\times\widetilde{S(Y)})
       +\mathcal D(\Sym^2 X\otimes\delta^{-1})
            -3\mathcal D_{\mathcal R},\\
 H_3&=\mathcal D(X\times\widetilde X)
        +\mathcal D(X\times\widetilde{S(Y)})
            -\mathcal D_{\zeta_P}.
\end{align*}
In these formulas $\delta$ denotes the Hecke
character as well. The incomplete products
are meromorphic. All automorphic products
displayed are holomorphic on $(1/2,1)$.
For the symmetric square this uses
\cite[Theorem 7.1, p.~49]{Takeda}, with
$X$ cuspidal of degree six with unitary central
character and twist $\delta^{-1}$ unitary.
For the other terms use the cuspidality in
Theorem~\ref{thm:twelveonly}, including that
of the adjoint in its proof, and
\cite[\S\S3.1--3.2, Theorem 3.1]{Thorner}.
Further omission of places multiplies by
polynomials in $q_v^{-s}$. In $H_1$ each
product is regular and nonzero at one, as the
quadratic character is nontrivial and the two
cusps in the pair have different degrees, using the nonvanishing on
$\Re s=1$ recorded in \cite[p.~1]{Thorner}.
Local factors omitted here are regular and
nonzero at one by the strict local bounds in
\cite[(3.2), (3.4)]{Thorner}.

The coefficients of $(\log q_v)q_v^{-ks}$
in $H_1,H_2,H_3$ vanish outside
$v\in\mathcal E_+\cup\mathcal E_-$ and $5\nmid k$,
by \eqref{eq:twelvedecomp} and \eqref{eq:onerelations}.
At any of the remaining powers let $u,u'$ refer
to that power on $V,V'$ and set $t=u-u'=\pm\sqrt5$.
Then the respective coefficients are
\begin{equation}\label{eq:oneweights}
           (5+t)/2,\qquad(5-t)/2,\qquad5+t.
\end{equation}
Indeed the traces on $Y,S(Y),X$, after division
by the scalar $c^k$, are $u',-1,1+t$ by
multiset cancellation. The adjoint trace of
$Y$ is $-u'$ and the trace for the symmetric
square of $X$ after the twist is
$((1+t)^2+1-t)/2$ since squaring interchanges
the two classes. This gives \eqref{eq:oneweights}.

Assume $Y$ has no match with $V$. The coefficients
in \eqref{eq:oneweights} are positive and bounded
away from zero. The three series therefore have a
common abscissa of convergence $\beta\le1$.
If $\beta\le1/2$, then $H_1(1/2+\lambda)=O(1/\lambda)$
as $\lambda\downarrow0$, by meromorphy with at most
simple poles. Its first powers imply \eqref{eq:weighted}
for $Y$ against the trace of $V$, since the latter
discrepancy is bounded and supported on the indicated
primes up to finitely many. By Theorem~\ref{thm:cyclic}
this gives the excluded match. Thus $\beta>1/2$.
The positive-series argument in
Proposition~\ref{prop:realzeros} forces a pole in
each series at $\beta$. Regularity of $H_1$ at
one gives $\beta<1$.

The residues of $H_1,H_2$ there are positive integers
$a,b$, since they are signed sums of orders of
meromorphic functions. By \eqref{eq:oneweights},
$H_3=2H_1$. Holomorphy of the automorphic products
at $\beta$ gives $3\ord_\beta\mathcal R\ge b$
and $\ord_\beta\zeta_P\ge2a$. Now use
\eqref{eq:onezeta} to conclude \eqref{eq:singleorders}.
All terms with $kf_v\ge2$ converge absolutely at
$\beta$, so the residues $a,b$ give two linear
equations for the two first-power limits (these limits exist, since
the matrix below is invertible and both $(s-\beta)H_1(s)$ and $(s-\beta)H_2(s)$
converge as $s\downarrow\beta$). Their
matrix has diagonal $(5+\sqrt5)/2$ and off-diagonal
$(5-\sqrt5)/2$. Inverting gives \eqref{eq:oneswitch}.
Neither nonnegative limit vanishes, by irrationality
of $\sqrt5$ and positivity of $a+b$. The counting
assertion follows by partial summation.
\end{proof}

\begin{singlecor}[One induction for a specified representation]\label{cor:oneindmatch}
In the notation of Theorem~\ref{thm:twelveonly}, if $A$ has a
realization, its degree-two constituent $Y$ is a cuspidal match
for $V$. The same conclusion holds for $A'$ and $V'$.
\end{singlecor}
\begin{proof}
Theorem~\ref{thm:twelveonly} gives the unique degree-two constituent.
If it failed to match $V$, \eqref{eq:singleorders} would give
$\ord_\beta\zeta_P\ge 2a\ge2$ at a real $1/2<\beta<1$.
The projective field $P$ is a number field, so applying
\cite[Theorem~1.1, p.~8]{CompAH} to $P$ excludes this zero.
Interchanging the companions gives the second assertion.
\end{proof}

The following refinement describes the obstruction using only
the argument of Theorem~\ref{thm:singleind}, before applying the
zero-location result.
\begin{corollary}\label{cor:minimalzero}
In the failure case of Theorem~\ref{thm:singleind} put
$w=\ord_\beta\zeta_{P^{J_0}}$ and
$r_0=\ord_\beta\mathcal R$. Then
\begin{equation}\label{eq:exteriorone}
                        w\ge 2a-b .
\end{equation}
If $\ord_\beta\zeta_P=3$, necessarily
$a=1$, $b=2$, $r_0=1$ and $w=0$.
In this case let $E=P^{D_5}$ be the field
of degree six for the normalizer $D_5$ of a
five-cycle subgroup. Its zeta function is nonzero
at $\beta$, while the quadratic Hecke function
over $E$ for the sign of $D_5$ has a simple
zero there.
\end{corollary}
\begin{proof}
In the preceding notation the character of
$\bigwedge^2D\otimes\delta^{-1}$ has values
$(15,3,0,0)$, by subtracting the trace at the
square from the trace squared and halving.
It is $\Ind_{J_0}^{A_5}1$ by the fixed-coset
formula. At a switching power the corresponding
automorphic trace is
$((1+t)^2-(1-t))/2=(5+3t)/2$. Thus
\[
 \mathcal D\big(\textstyle\bigwedge^2 X\otimes\delta^{-1}\big)
                -\mathcal D_{\zeta_{P^{J_0}}}
                      =2H_1-H_2 .
\]
The incomplete exterior square product has no
pole at $\beta$ by \cite[Theorem 5.2, p.~41]{Belt}.
Indeed the rank is $2n=6$, the representation $X$ is unitary
cuspidal, and $(\delta^{-1})^3\omega_X=1$
by the central character calculation of
Theorem~\ref{thm:twelveonly}. We omit all
infinite places and every place ramified for
$X$ or $\delta$. This proves \eqref{eq:exteriorone}.

For order three of $\zeta_P$ at $\beta$,
\eqref{eq:singleorders} and \eqref{eq:onezeta}
give $r_0=a=1$, $w=0$. By \eqref{eq:exteriorone}
we have $b\ge2$. But positivity of the two
limits in \eqref{eq:oneswitch} gives
$1+b>\sqrt5(b-1)$, forcing $b=2$.

Write $B_6=\Ind_{D_5}^{A_5}\epsilon$, where
$\epsilon$ is the nontrivial character trivial
on rotations. It has values $(6,-2,0,1)$
since an involution fixes two cosets and
a five-cycle fixes one. Let $\ell$ be the
order at $\beta$ of the Hecke function of
$\epsilon$ over $E$. From the characters one has
\[
        D\otimes C^\vee=2R-B_6,\qquad
   \Ind_{J_0}^{A_5}1+B_6=R+\Ind_{D_5}^{A_5}1 .
\]
At a switching power the discrepancy
of $X\times\widetilde{S(Y)}$ from the first
character is $-t$, giving derivative difference
$H_2-H_1$. Its residue $b-a=1$ is at most
$2r_0-\ell$ by holomorphy of the Rankin product.
Thus $\ell\le1$, while the second identity gives
$w+\ell=r_0+\ord_\beta\zeta_E$. This proves both
claims.
\end{proof}

\section{An arithmetic reduction by translated traces}\label{sec:persist}
\sectionopening{In this section, we separate the construction of a parameter from the arithmetic estimates that constrain its traces. Theorem~\ref{thm:pure} bounds the conjugates of the roots, and Theorem~\ref{thm:equivalent} gives a criterion for a match.}

The compact argument used a gap in the trace values. We give a
second way to reach the conjugate bounds needed for such a gap.
This develops the prime comparison and translation argument suggested in the formalization \cite{CT} (credited only as a
source of the idea). We work directly over $F$
in degree two, without inducing to rational primes. The two estimates
below are hypotheses.

\subsection{The two estimates}
\label{ssec:twotraceest}
\sectionopening{In this subsection, we specify the prime comparison and persistence estimates. The first already puts all sufficiently late power traces in one number field (Lemma~\ref{lem:field}).}

Index by the good primes of $\pi$. Write
$\alpha_v,\beta_v$ for the roots, $d_v=\alpha_v\beta_v$ and
$t_{v,r}=\alpha_v^r+\beta_v^r$ for $r\ge1$, so $t_{v,1}=b_v$.
In this section $d_v$ has bounded finite order as before. Set
$x_v=\log q_v$, $m_v=x_v/q_v$, and
$W(y,B)=\{w:|x_w-y|\le B\}$. These $m_v$ are weights only in this
section. Define the following two conditions.

\paragraph{Prime comparison.}
There are $C\ge1$ and $x_0>0$ such that for $x_v>x_0$, $r\ge1$
and every rational-linear functional $L$ from the rational span of
the $t_{w,k}$ to $\R$ with $L(t_{v,r})\ne0$, one has
\begin{equation}\label{eq:comparison}
 \sum_{\substack{1/2\le r x_v-x_w\le C\\
      |L(t_{v,r})|\le C|L(b_w)|}}m_w\ge C^{-1}.
\end{equation}
The same $C$ must work for all functionals and all powers.

\begin{lemma}\label{lem:field}
Prime comparison implies that the $t_{v,r}$ and $d_v$ for
$x_v>x_0$ belong to one number field $E$.
\end{lemma}
\begin{proof}
Every $b_v$ lies in the rational span of the finitely many $b_w$
with $x_w\le x_0$. Otherwise choose an escaping prime of least
norm and a functional vanishing on that span but nonzero at its
trace, by extending a basis. Formula \eqref{eq:comparison} at $r=1$
gives a strictly smaller escaping prime. Applying it again at any
$r$ shows that all the indicated power traces belong to the same
finite-dimensional space $U$, the rational span of the $b_w$ with
$x_w\le x_0$.

For fixed $v$ with distinct roots, invert
\[
 \begin{pmatrix}1&1\\ \alpha_v&\beta_v\end{pmatrix}
 \binom{\alpha_v^r}{\beta_v^r}=\binom{t_{v,r}}{t_{v,r+1}}.
\]
Each root has all its positive powers in the sum of two fixed
scalar multiples of $U$, so some rational linear combination of
these powers vanishes nontrivially. This proves algebraicity. For
a repeated root use $t_{v,r}/2$ directly. The span of the power
traces at $x_v>x_0$ therefore has a finite basis of algebraic
numbers. Adjoin these to $\Q$, observing that
$2d_v=b_v^2-t_{v,2}$.
\end{proof}

Discard $x_v\le x_0$ from the intervals in the persistence condition.
A rational-linear functional on $E$ extends to the ambient span when
needed for \eqref{eq:comparison}, by first extending to the sum
of both spaces. In all applications at a sufficiently large prime $v$
the comparison interval lies wholly above $x_0$.

\paragraph{Persistence under translation.}
Let $y_j\to+\infty$ and $L_j:E\to\R$ be rational-linear.
Suppose for each fixed $B>0$ the values $|L_j(b_w)|$ for
$w\in W(y_j,B)$ are bounded independently of $j,w$, and for
some $B_0,c>0$
\[
 \liminf_j
 \sum_{\substack{w\in W(y_j,B_0)\\ |L_j(b_w)|\ge c}}m_w>0.
\]
Require that there be three $v$ with $x_v>x_0$ over distinct
rational primes such that, for each, there are $B,\eta>0$ with
\begin{equation}\label{eq:persist}
 \limsup_{j\to\infty}\max_{l=1,2}
 \ \max_{w\in W(y_j-l r x_v,B)}
      |L_j(g_{v,r,l} b_w)|\ge\eta
 \quad\text{for an unbounded set of integers }r ,
\end{equation}
where the maximum over an empty set is zero and
$g_{v,r,1}=t_{v,r}$, $g_{v,r,2}=-d_v^r$.
The constants and the unbounded set may depend on the sequence and on
$v$, but the constants must be independent of $r$. The index $j$ tends to infinity with $r$ fixed.

These are exactly the two coefficients imposed by Cayley--Hamilton.
If a matrix $T_v$ has the two given roots, then for every matrix $A$
\[
 \tr A=t_{v,r}\tr(A T_v^{-r})-d_v^r\tr(A T_v^{-2r}).
\]
The persistence estimate would follow from a principle transferring
nonvanishing through this identity to the two translated intervals
with a uniform threshold. The identity itself compares matrices
inside a group. It gives no reason for $A T_v^{-r}$ to be the image of a Frobenius lift at a prime
in the required interval. This is the step to prove.

\subsection{Three primes and a common exponent}
\label{ssec:threeprime}
\sectionopening{In this subsection, we use three distinct rational primes to rule out a nonzero common exponent. This is the arithmetic step from persistence to absolute value one in Theorem~\ref{thm:pure}.}

We include the needed special case of the six exponentials argument
to make the arithmetic ingredient explicit.

\begin{lemma}\label{lem:exponent}
Let $q_1,q_2,q_3$ be powers of three distinct rational primes.
If $\gamma$ is real and every $q_i^\gamma$ is algebraic, then
$\gamma$ is rational.
\end{lemma}
\begin{proof}
Suppose otherwise. For an even integer $M$ put $N=M^6$. Form the
matrix $(e^{xy})$ with rows and columns indexed respectively by
\[
 x=a+b\gamma,\quad 0\le a,b<M^3,\qquad
 y=\sum_{i=1}^3 c_i\log q_i,\quad 0\le c_i<M^2
\]
with integer indices. The row parameters are distinct by
irrationality, the column parameters by unique factorization.
The determinant $\Delta$ is nonzero. A real linear combination of
$n$ exponentials with distinct real rates and nonzero coefficients
has at most $n-1$ distinct real zeros, by dividing by the first
exponential, differentiating and applying Rolle's theorem inductively.
Singularity would give such a real combination vanishing at all $N$
column parameters.

All entries $\prod_i q_i^{a c_i}(q_i^\gamma)^{b c_i}$ lie in a
fixed number field. Multiplying each entry by $D^{3M^5}$ makes it
integral for one fixed positive integer $D$ clearing denominators
of the three algebraic numbers. At every embedding the scaled
entries are bounded by $\exp(O(M^5))$. Expansion by permutations
and the nonzero integer norm of the scaled determinant give
\[
 \log|\Delta|\ge -O(N M^5+N\log N).
\]
Indeed each other conjugate has modulus at most
$N!\exp(O(N M^5))$, the number of embeddings is fixed and undoing
the scaling subtracts $3NM^5\log D$ from the logarithm.

On the other hand $|xy|=O(M^5)$. Truncate the exponential series
to degrees below $k=N/2$. The truncated matrix has rank at most
$k$, since each power is a separated product of a function of
$x$ and a function of $y$. Each entry of the remainder is bounded
by $\exp(CM^5)(eCM^5/k)^k$ for fixed $C$, using
$\log(k!)\ge\int_1^k\log t\,dt$. By multilinearity at least $k$
columns must come from the remainder in every nonzero term.
Bounding all truncated entries by $\exp(CM^5)$ gives
\[
 |\Delta|\le 2^N N!\exp(CNM^5)(eCM^5/k)^{k^2}
\]
for all sufficiently large $M$. The logarithm is at most
$-cN^2\log M$ for some $c>0$, contradicting the lower bound.
\end{proof}

\begin{theorem}\label{thm:pure}
Suppose $b_v$ is bounded almost everywhere and
\eqref{eq:comparison} and \eqref{eq:persist} hold. For every
$x_v>x_0$ all algebraic conjugates of both good roots have
absolute value one. If in addition $b_v$ is integral almost
everywhere, the good traces belong to a finite set outside a
finite set of places; if moreover the compact group data of
Proposition~\ref{prop:gap} exist, then $\pi$ has a match.
\end{theorem}
\begin{proof}
For each embedding $\sigma:E\hookrightarrow\C$ let
$u_v=|\sigma b_v|$ for $x_v>x_0$. By taking as functional the real
part of $\sigma$ multiplied by a unit scalar chosen to make it
positive at $t_{v,r}$, prime comparison applies also to the absolute values
$|\sigma t_{v,r}|$ with comparison values $u_w$. At $r=1$ and
$x_v>x_0+C$ this bounds $u_v$, when nonzero, by $C u_w$ for a
prime with $x_0<x_w\le x_v-1/2$. Iterating down to bounded norm
gives $u_v\ll q_v^A$ for a constant $A$. Thus
\[
 \gamma_\sigma=\limsup_{x_v\to\infty}\frac{\log u_v}{x_v}<\infty
\]
with $\log 0=-\infty$. For any real $a>\gamma_\sigma$ and any
fixed $v$ with $x_v>x_0$, comparison at all large $r$ gives
$|\sigma t_{v,r}|\le C e^{|a|C} q_v^{ar}$. The two roots of
$X^2-\sigma(b_v)X+\sigma(d_v)$ therefore have moduli at most
$q_v^a$ by the same two consecutive power sums used in
Lemma~\ref{lem:field}, taking $r$th roots. Their product has
modulus one. This excludes $\gamma_\sigma<0$, including
$-\infty$. Letting $a$ decrease proves the upper bound
$q_v^{\gamma_\sigma}$ for every such $v$. In particular for the
identity embedding, boundedness almost everywhere gives
$\gamma_{\rm id}=0$. The original roots have modulus one at
\emph{every} $x_v>x_0$, because both have modulus at most one
and their product has modulus one. In particular all three primes
supplied by \eqref{eq:persist} have roots of modulus one.

Choose $\sigma$ attaining the largest $\gamma=\gamma_\sigma$.
Suppose $\gamma>0$. We construct intervals where the preceding
upper estimate is attained in exponential rate. Put
$\epsilon_j=1/j$ and take $v_j$ with $x_{v_j}>j^3$ and
$u_{v_j}\ge \exp((\gamma-\epsilon_j/4)x_{v_j})$.
Choose $P_j$ maximizing
\[
 u_w \exp(-\gamma x_w-\epsilon_j|x_w-x_{v_j}|)
       \qquad (x_w>x_0).
\]
The expression tends to zero as $x_w\to\infty$ for fixed $j$.
Its value at $v_j$ is at least $\exp(-\epsilon_j x_{v_j}/4)$,
whereas the maximum over any fixed bounded range is
$O(\exp(-\epsilon_j x_{v_j}))$. Thus $y_j=x_{P_j}\to\infty$.
The triangle inequality gives for all $w$
\begin{equation}\label{eq:envelope}
 \frac{u_w}{u_{P_j}}\le
 \exp\big(\gamma(x_w-y_j)+\epsilon_j|x_w-y_j|\big).
\end{equation}

Prime comparison at $P_j$ gives mass at least $1/C$ in
$W(y_j,C)$ where $u_w/u_{P_j}\ge1/C$. Choose $L_j$ as the real
or imaginary part of $\sigma/u_{P_j}$ so that on mass at least
$1/(2C)$ one has $|L_j(b_w)|\ge1/(2C)$. This is possible since
at least one of the two coordinates has this size at each of the
indicated primes. Bound \eqref{eq:envelope} verifies boundedness on
every fixed interval. Apply persistence and fix one of its three
primes $v$. For $l=1,2$ and fixed $r$, \eqref{eq:envelope} implies
\[
 \limsup_j\max_{w\in W(y_j-l r x_v,B)}
 |L_j(g_{v,r,l}b_w)|
 \le e^{\gamma B} q_v^{-l r\gamma}|\sigma(g_{v,r,l})|.
\]
If both embedded roots had modulus strictly less than $q_v^\gamma$,
the right hand side for $l=1$ would tend to zero as $r\to\infty$.
For $l=2$ it tends to zero since $|\sigma d_v|=1$ and $\gamma>0$.
This contradicts the fixed positive $\eta$. Thus at each of three
primes an embedded root has modulus exactly $q_v^\gamma$.

This modulus is algebraic since its square is a product of algebraic
numbers. Lemma~\ref{lem:exponent} gives $\gamma\in\Q$. If $b_v$ is
integral, both roots are integral and their product is a unit,
so each is a unit. In that case a positive
rational power of $q_v$ cannot be its conjugate modulus, as a
positive integral power would be both a nonunit integer and a unit.

We give the argument also without any integrality assumption.
Take a finite normal extension of $\Q$ containing $E$ and the two
roots at one chosen $v$. Extend $\sigma$ to an automorphism $\tau$
of this extension, by successively extending to algebraic generators
and using normality. Choose the original root $\alpha$ so that
$|\tau\alpha|=q_v^\gamma$. Apply $\tau^{-1}$ to
\[
   (\tau\alpha)\overline{\tau\alpha}=q_v^{2\gamma}.
\]
The right hand side retains absolute value $q_v^{2\gamma}$
because a positive integer power is rational. On the left
$|\alpha|=1$, and $\tau^{-1}(\overline{\tau\alpha})$ has modulus
at most $q_v^\gamma$ by the upper bound for the embedding obtained
by restricting the composite of $\tau$, complex conjugation and
$\tau^{-1}$ to $E$. This is impossible. All $\gamma_\sigma$
therefore vanish. The bounds and the product of modulus one give
the required equality for both roots under every embedding.

Finally $|\sigma b_v|\le2$ for all these embeddings. Integrality
almost everywhere and Lemma~\ref{lem:field} give the finite trace
set by the coefficient bound in Proposition~\ref{prop:gap}.
\end{proof}

\subsection{Translated comparisons after removing sets of small mass}
\label{ssec:quantiles}
\sectionopening{In this subsection, we allow exceptional sets in the translated comparisons. Theorem~\ref{thm:typical} shows how bounds on their mass enter the argument with three primes.}

We give a version closer to a comparison in measure.
The coefficient field may now vary with the prime,
and a large power trace need only occur on a
subsequence of its powers. Write
\[
         H(a)=\max_{\sigma:\Q(a)\to\C}|\sigma(a)|
\]
for an algebraic number $a$. We use
$H(ab)\le H(a)H(b)$ and $H(a+b)\le H(a)+H(b)$,
by restricting embeddings of a compositum.
In particular $H$ is insensitive to multiplication
by a root of unity.

Take a cofinite set $S$ of good places and restrict
all sums and the sets $W(y,B)$ to $S$. Assume $b_v$ algebraic
there and $d_v$ a root of unity. Put
$u_v=H(b_v)$, $U_{v,r}=H(t_{v,r})$ and
\[
       R_v=\max\{H(\alpha_v),H(\beta_v)\}.
\]
For $C\ge1$ define
\begin{equation}\label{eq:typical}
  Q(y)=\max\left(\{0\}\cup
    \left\{u\ge0:
       \sum_{\substack{w\in W(y,C)\\u_w\ge u}}m_w
                   \ge 1/C\right\}\right).
\end{equation}
This maximum exists since $W(y,C)$ is finite.
We use three estimates for some fixed $C$.

\begin{enumerate}
\item Assume $Q(y)\ll e^{Ay}$ for $y\ge0$ and some
finite $A\ge0$. For every fixed $B>0$ require
\begin{equation}\label{eq:nonisolated1}
        \sum_{\substack{w\in W(y,B)\\
                         u_w>CQ(x_w)}}m_w\longrightarrow0
                        \qquad(y\to\infty).
\end{equation}
It suffices to impose this for $B=1$, by a finite covering.
\item For each $v\in S$ there is a sequence $r\to\infty$
and real $s_r=o(r)$ on that sequence with
\begin{equation}\label{eq:nonisolated2}
                  U_{v,r}\le e^{o(r)}Q(r x_v+s_r).
\end{equation}
\item For any $y_j,A_j\to+\infty$ such that
$Q(y_j)\ge A_j$ and
\[
     \sup_{|s|\le B} Q(y_j+s)=O_B(A_j)
                        \qquad\text{for every fixed }B>0 ,
\]
require three $v\in S$ above distinct rational primes
with the following property. For each such $v$ there are
arbitrarily large integers $r$, widths $B_r>0$ and
thresholds $\eta_r>0$ with $B_r=o(r)$ and
$\log(1/\eta_r)=o(r)$, such that
\begin{equation}\label{eq:persmeasure}
 \limsup_{j\to\infty}
 \sum_{l=1}^2
 \sum_{\substack{w\in W(y_j-lr x_v,B_r)\\
      H(g_{v,r,l}b_w)\ge\eta_r A_j}}m_w>0 .
\end{equation}
The positive limsup can depend on $r$. We still fix
$r$ before passing to the limit in $j$.
\end{enumerate}

\begin{theorem}\label{thm:typical}
Assume these three estimates. If either the $b_v$
are algebraic integers or the original roots at
the three translating primes have modulus one,
then $R_v=1$ on $S$. In the integral case both
roots at each place are roots of unity. In that
case if the degrees of the $b_v$ and orders
of the $d_v$ are bounded, the root orders are
uniformly bounded.

For a cusp, the hypothesis on the original roots
in the second alternative follows if
\eqref{eq:nonisolated2} holds also with ordinary
absolute values in place of $H$, possibly with a
different constant and different subsequences.
\end{theorem}

\begin{proof}
First, in the ordinary absolute value version,
the quantile satisfies $Q(y)\ll_\epsilon e^{\epsilon y}$
for every $\epsilon>0$. Indeed the sum
$\sum_w |b_w|^2 q_w^{-1-\epsilon}$ converges
by Lemma~\ref{lem:means} and its proof. Thus
$Q(y)^2/C\ll_\epsilon(y+C)e^{\epsilon(y+C)}$.
If one root has modulus $R>1$, the other has
modulus $R^{-1}$ and $|t_{v,r}|\ge R^r-R^{-r}$.
The indicated comparison at arbitrarily large $r$
is impossible on choosing $\epsilon$ sufficiently
small. This proves the last assertion.

Now return to $H$. At any place and every $r\ge1$,
\begin{equation}\label{eq:housepower}
                   R_v^r-R_v^{-r}\le U_{v,r}\le2R_v^r .
\end{equation}
Indeed choose an embedding attaining the maximum on
a root and extend to the other root. Their image
moduli are reciprocal. Suppose some $R_v>1$. Then
\[
    \gamma=\limsup_{y\to\infty}\frac{\log Q(y)}y
\]
is finite and positive, with $\log0=-\infty$.
Moreover $R_v\le e^{\gamma x_v}$ for \emph{every}
$v\in S$ by \eqref{eq:housepower} and
\eqref{eq:nonisolated2}.

Choose $\epsilon_j=1/j$ and $z_j>j^3$ with
$Q(z_j)\ge e^{(\gamma-\epsilon_j/4)z_j}$. Pick
$y_j\ge0$ within a factor two of the supremum of
\[
       Q(y)\exp(-\gamma y-\epsilon_j|y-z_j|)
                   \qquad (y\ge0).
\]
The supremum is positive and finite by the definition
of $\gamma$ and boundedness on compact intervals.
At $z_j$ the expression is at least
$e^{-\epsilon_j z_j/4}$. Thus, writing $A_j=Q(y_j)$,
\[
  A_j\ge \tfrac12
       \exp(\gamma y_j+\epsilon_j|y_j-z_j|
                                  -\epsilon_j z_j/4)
        \ \ge\ \tfrac12 e^{3\epsilon_j z_j/4}
\]
for large $j$, since $\epsilon_j<\gamma$. Hence
$A_j,y_j\to\infty$. For $y_j+s\ge0$ we have
\[
             Q(y_j+s)\le
                   2 A_j e^{\gamma s+\epsilon_j|s|}.
\]
This verifies the hypothesis of the translation criterion.

Fix a resulting $v$ and an admissible $r$. For at
least one $l$ the indicated inner sum in
\eqref{eq:persmeasure} has positive limsup.
For arbitrarily large $j$ there is therefore a
$w$ contributing to this sum with $u_w\le C Q(x_w)$
by \eqref{eq:nonisolated1}, applied at the shifted
centres with fixed radius $B_r$. Consequently
\[
    \eta_r\le 2C H(g_{v,r,l})
                     \exp(-\gamma lr x_v+\gamma B_r)
\]
on taking limits. For $l=2$ the house of the
coefficient is one. For $l=1$ it is at most
$2R_v^r$. If $R_v<e^{\gamma x_v}$ both right
sides decay exponentially in $r$, a contradiction.
Thus at each of the three primes we have
$R_v=q_v^\gamma$. Lemma~\ref{lem:exponent} implies
$\gamma\in\Q$.

For integral $b_v$ this is impossible since
the roots are algebraic units. Indeed their
product is a root of unity, so each root and
its inverse are integral. The square of the
modulus of any conjugate is a unit, whereas a
suitable power of $q_v^{2\gamma}$ is a rational
integer greater than one. If the original roots
at the three places have modulus one, apply the
inverse embedding argument at the end of
Theorem~\ref{thm:pure} to the normal closure at
just one place. One obtains
$q_v^{2\gamma}\le1\cdot R_v=q_v^\gamma$, again
impossible.

This proves $R_v=1$ everywhere, since the determinant
always has modulus one. In the integral case all
positive powers of any one root have the same
bound one at every embedding and bounded degree.
The coefficient argument of Proposition~\ref{prop:gap}
puts them in a finite set, forcing torsion.
If the trace degrees and determinant orders are
bounded, the degrees of the roots are uniformly
bounded by the quadratic equation. Applying the
same argument to their union proves the final
uniformity claim.
\end{proof}

\begin{corollary}\label{cor:typicalgroup}
For the same conclusion on the local roots one
may use rational primes and the grouped polynomials
\[
       \prod_{i=1}^n(1-\lambda_{p,i}T)
          =\prod_{v\mid p}(1-b_v T^{f_v}+d_v T^{2f_v}),
             \qquad n=2[F:\Q],
\]
away from the finitely many ramified and excluded
primes. Use $x_p=\log p$, $m_p=x_p/p$,
$t_{p,r}=\sum_i\lambda_{p,i}^r$, $b_p=t_{p,1}$,
$U_{p,r}=H(t_{p,r})$ and
\[
        g_{p,r,l}=(-1)^{l-1}
                   e_l(\lambda_{p,1}^r,\ldots,\lambda_{p,n}^r),
                   \qquad 1\le l\le n,
\]
where $e_l$ is the elementary symmetric polynomial.
Use \eqref{eq:persmeasure} summed over $1\le l\le n$,
and require \eqref{eq:nonisolated2} on each member
of arbitrarily late blocks of $n$ consecutive
powers, allowing different blocks at different $p$.

For the integral alternative it suffices that all
$t_{p,r}$ are integral. Under this integrality
hypothesis, if for $1\le r\le n$ their degrees
are also uniformly bounded, there is a uniform
bound on the orders of the original roots.
Together with the compact data of
Proposition~\ref{prop:gap}, this gives a match.
\end{corollary}
\begin{proof}
Each $\lambda_{p,i}$ is an $f_v$th root of a local
root. Their product is a root of unity. Put
$R_p=\max_i H(\lambda_{p,i})$. Choose an embedding
giving this modulus on one root. At that embedding
let $z_1,\ldots,z_h$ be the distinct values of the
roots with multiplicities $a_1,\ldots,a_h$. The
$h$ consecutive power sums starting at $r$ are
the product of the invertible matrix
$(z_i^j)_{0\le j<h,\,1\le i\le h}$ with
$(a_i z_i^r)_i$. Thus the maximum house of the
$n$ power sums starting at $r$ is at least
$c_p R_p^r$ with $c_p>0$ independent of $r$.
This replaces the lower bound in
\eqref{eq:housepower}, since a bounded change in
$r$ changes $r x_p$ by $O_p(1)$.

For the upper estimate use
$H(g_{p,r,l})\le\binom nl R_p^{lr}$. All terms
decay exponentially in the translated comparison
if $R_p<p^\gamma$. The preceding proof now applies
verbatim to the houses. In the ordinary absolute
value version it applies as well, since
$b_p=\sum_{v\mid p,\,f_v=1} b_v$ gives convergence
of $\sum_p |b_p|^2p^{-1-\epsilon}$ by Cauchy--Schwarz.
The determinant of modulus one forces every
root to have modulus one once their maximum is one.

To see integrality, for each fixed $p$ use the
same Vandermonde inversion in a number field
containing the roots, this time at the original
embedding. Clearing its denominators and the
multiplicities puts the positive powers of each
root in $D_p^{-1}\OO_{L_p}$ with one fixed
integer $D_p\ne0$ and one number field $L_p$.
No negative finite valuation is possible. Each
root is an algebraic unit since their product
is a root of unity. As to the uniform degree
bound, the identity
\[
   l e_l=\sum_{i=1}^l(-1)^{i-1}e_{l-i}t_{p,i},
                          \qquad e_0=1 ,
\]
obtained by logarithmic differentiation, puts all
coefficients in the compositum of the first $n$
trace fields. Its degree is bounded by the product
of their degrees. Thus the degrees of the roots
are bounded and the same holds for their powers,
including the original local roots. The uniform
torsion conclusion follows as before.
\end{proof}

There is a direct link to persistence formulated
one embedding at a time. Suppose for simplicity the
power traces all lie in one number field $E$ and
the grouped roots are integral. For each embedding
$\sigma$ put $u_p^\sigma=|\sigma b_p|$ and suppose
the polynomial growth, \eqref{eq:nonisolated1}
and the block comparison \eqref{eq:nonisolated2}
hold for each embedding separately, using
$|\sigma t_{p,r}|$. Taking the largest $C$ works
for the houses as well. Indeed the quantile only
increases, and a violation in
\eqref{eq:nonisolated1} implies a violation for an
embedding realizing the maximum.

For polynomial
growth take a set as in \eqref{eq:typical} of mass at least
$1/C$ in $W(y,C)$ if $Q(y)>0$. For large $y$
it meets the complement of all the individual
exceptional sets, whose finite union has mass
tending to zero. At such a point every individual
value is polynomially bounded in $e^y$, hence
so is the quantile. For the power comparison it
suffices that the blocks are common to the finitely
many embeddings at each $p$, since the largest
of finitely many $o(r)$ errors is $o(r)$.

For \eqref{eq:persmeasure} it is then enough to
transfer the following two kinds of real functionals,
with a choice of one fixed embedding,
\[
                 L_j=\Re\sigma/A_j
                    \quad\text{or}\quad \Im\sigma/A_j .
\]
More precisely, require the translated conclusion
with $|L_j(g_{p,r,l} b_w)|\ge\eta_r$ whenever
$|L_j(b_w)|$ is bounded outside sets of mass
tending to zero on every fixed interval about $y_j$,
and is bounded below by a positive constant
on a set of mass bounded below on one such
interval. Indeed, on a subsequence we can choose
an embedding and coordinate for which
$|L_j(b_w)|\ge1/2$ on mass at least
$1/(2C[E:\Q])$, by \eqref{eq:typical}. Boundedness
off the negligible sets follows from
\eqref{eq:nonisolated1} and the assumed local
bounds on $Q/A_j$. The coefficients $g_{p,r,l}$
belong to $E$ by the displayed recursion applied
to the $r$th powers. The lower bound for the
translated functional thus gives the required house
bound. A positive limsup on a subsequence suffices.

These are genuine extra conditions. The characteristic
polynomial explains the translations through
$I=\sum_{l=1}^n g_{p,r,l}T_p^{-rl}$ for an
invertible matrix $T_p$ with the prescribed
eigenvalues. The identity does not provide the
positive mass of primes in the translated intervals.

\paragraph{A single prime on a sequence of translated intervals.}
It is possible to weaken the final condition in
Theorem~\ref{thm:typical}. In place of
\eqref{eq:persmeasure} it suffices that for each
of the three $v$ there is a subsequence of $j$
and $r_j\to\infty$, $l_j\in\{1,2\}$, $w_j\in S$
with
\begin{equation}\label{eq:diagonaltrans}
 \begin{aligned}
       x_{w_j}&=y_j-l_jr_jx_v+o(r_j),\\
       u_{w_j}&\le e^{o(r_j)}Q(x_{w_j}),\\
       H(g_{v,r_j,l_j} b_{w_j})&\ge A_j e^{-o(r_j)} .
 \end{aligned}
\end{equation}
Indeed \eqref{eq:persmeasure} implies this by taking
each admissible $r$ in turn and choosing arbitrarily
late contributing indices avoiding the exceptions
in \eqref{eq:nonisolated1}. Conversely, for the
purpose of proving the theorem, at the chosen
peaks \eqref{eq:diagonaltrans} gives directly
\[
             \gamma l_jx_v\le l_j\log R_v+o(1)
\]
by the peak bound, since $\epsilon_j\to0$.
There is no need for \eqref{eq:nonisolated1} if
one verifies \eqref{eq:diagonaltrans} directly.

One can dispense even with the polynomial bound
on $Q$ in a variant of this last condition. Instead
of the sequences in condition (3) use just
$A_j=Q(y_j)\to\infty$ and receding $y_j$
satisfying
\[
         Q(z)\le2A_j\exp(\tau_j(z-y_j))
                    \quad (0\le z\le y_j)
\]
for some increasing $\tau_j$ with limit in
$(0,\infty]$. Require \eqref{eq:diagonaltrans}
on these sequences. If $R_v>1$ somewhere then
$\gamma>0$, possibly infinite. Choose positive
$\tau_j<\gamma$ increasing to $\gamma$.
The function $Q(y)e^{-\tau_j y}$ is unbounded
and locally bounded, so choose $y_j$ with
$Q(y_j)e^{-\tau_j y_j}>j$ and within a factor
two of the supremum up to $y_j$. For example
first take a finite interval $[0,D_j]$ on which
the supremum exceeds $2j$ and approximate it
there. For each of the three places,
$x_{w_j}<y_j$ eventually, and substitution gives
\[
         \tau_j(l_j x_v+o(1))\le l_j\log R_v+o(1).
\]
Thus $\gamma$ cannot be infinite, and the same
contradiction follows. These two variants work
unchanged with the $n$ coefficients of
Corollary~\ref{cor:typicalgroup}.

If a real trace is needed in that corollary, append
to the list all its complex conjugates, making the
length $2n$. Each power trace then becomes twice
the real part of the old one, and the maximum
house is unchanged. The hypotheses must now be
verified on the new list with blocks of length
$2n$. The consecutive-power argument still works
even when the new first trace is zero.

\subsection{Integrality from additive relations}
\label{ssec:integralspan}
\sectionopening{In this subsection, we derive integrality from generation over $\Z$. In \eqref{eq:integer-span} the coefficients can be arbitrarily large.}

There is a useful way to formulate the denominator condition without
presupposing an integral model. Consider the condition
\begin{equation}\label{eq:integer-span}
 t_{v,r}\in\sum_{x_w\le r x_v-1/2}\Z b_w
       \qquad (x_v>x_0,\ r\ge1).
\end{equation}
In contrast to \eqref{eq:comparison} it only asks for exact additive
generation, with no uniform bound on the coefficients.

\begin{lemma}\label{lem:integrality}
Under \eqref{eq:integer-span} the roots at every $x_v>x_0$
are algebraic integers. For the same conclusion at a fixed $v$
in Lemma~\ref{lem:field} it suffices that one integer $D_v>0$
make $D_v t_{v,r}$ integral for all sufficiently large $r$.
\end{lemma}
\begin{proof}
By descent on the norm at $r=1$, all first traces lie in the
additive group generated by the finitely many $b_w$ with
$x_w\le x_0$. Hence so do all indicated power traces.
Under the alternative assumption, the high power traces lie in
$D_v^{-1}\OO_E$, also a finitely generated additive group by
\cite[Corollary 2.30]{ANT}. In either case Vandermonde inversion
as in Lemma~\ref{lem:field} puts all sufficiently high powers of a
fixed root $\alpha$ in a finitely generated additive subgroup of
$\C$. The subgroup they generate is therefore finitely generated.
Indeed subgroups of $\Z^n$ are finitely generated by induction on
$n$, lifting a generator of the last-coordinate image and adjoining
generators of the kernel, and the claim descends to quotients.
This nonzero subgroup is stable under multiplication by $\alpha$.
Expressing the products of generators by $\alpha$ as integer
combinations shows that their nonzero column is an eigenvector of
an integer matrix with eigenvalue $\alpha$. Its characteristic
polynomial proves the assertion.
\end{proof}

\subsection{Criteria for the arithmetic hypotheses by ordinary frequencies}
\label{ssec:phases}
\sectionopening{In this subsection, we use ordinary complex frequencies to approximate additive characters. Lemma~\ref{lem:phase} makes this approximation on a finite set, and Proposition~\ref{prop:phase} applies it to the traces.}

We now derive prime comparison and integrality from two explicit
conditions on phases. This gives a version of the digit argument
in which one can work before knowing a coefficient field. Write
\[
   [u,z]=\Re(\bar u z),\qquad
   \|a\|=\min_{n\in\Z}|a-n|
       \quad (u,z\in\C,\ a\in\R).
\]
The frequency $u$ is unrestricted. For real data its real part alone suffices.

\begin{lemma}\label{lem:phase}
Let $V$ be a finite set of complex numbers, $\Lambda$ its additive
span and $\psi:\Lambda\to\R/\Z$ a homomorphism. Given $\delta>0$
there is $u\in\C$ with
$\|[u,z]-\psi(z)\|<\delta$ for every $z\in V$.
\end{lemma}
\begin{proof}
Choose a rational basis of the span of $V$ and divide its vectors
by a common positive integer so that every element of $V$ has
integer coordinates in the resulting basis $e_1,\ldots,e_d$.
Extend $\psi$ to the group they generate by adjoining the $e_i$
one at a time. To adjoin $e$, if $n$ is the least positive multiple
index with $ne$ in the preceding group, assign to $e$ any $n$th
part of the value on $ne$ in $\R/\Z$. Every relation is respected
since its coefficient of $e$ is a multiple of $n$. With no such
$n$ the value is arbitrary.

It suffices to approximate prescribed values $\theta_i$ on the
basis to arbitrary precision. For $u$ uniform in a square
$[-T,T]^2$, every nonconstant exponential
$\exp(2\pi i[u,\sum_i n_i e_i])$ for $0\ne n\in\Z^d$ has average
tending to zero. Indeed the sum is nonzero, and integration along
one coordinate of nonzero frequency gives $O_n(T^{-1})$.
Consequently the limiting average of
\[
  \prod_{i=1}^d
    \cos^{2k}\big(\pi([u,e_i]-\theta_i)\big)
\]
is the constant term $(4^{-k}\binom{2k}{k})^d\ge(2k+1)^{-d}$.
If no simultaneous approximation to within $0<\eta<1/2$ were
possible, this product would be at most
$\cos^{2k}(\pi\eta)$ for every $u$, impossible for large $k$.
Integer combinations give the desired approximation on $V$.
\end{proof}

\paragraph{One condition at a fixed modulus.}
Choose $B\ge2$ integral, $0<\epsilon<1/(4B)$, $D\ge1$ and $c>0$.
Assume that whenever $x_v>x_0$, $r\ge1$ and
$\|[u,t_{v,r}]-1/B\|\le\epsilon$, one has
\begin{equation}\label{eq:single}
 \sum_{\substack{1/2\le r x_v-x_w\le D\\
                    \|[u,b_w]\|\ge\epsilon}} m_w\ge c .
\end{equation}
Put $M=\lceil 2/\epsilon\rceil!$. In the following condition only
the finitely many primes dividing $M$ occur.

\paragraph{Two adjacent intervals.}
For each prime $l\mid M$ and every $h>0$, assume
there are $\eta>0$ and a threshold beyond which, at every $x_v$,
there is no $u\in\C$ satisfying all three conditions
\begin{equation}\label{eq:two}
 \begin{aligned}
  \|[u,b_v]-1/l\|&<\eta,\\
  \|[u,b_w]\|&<\eta &&\text{for all }x_w<x_v,\\
  \|l[u,b_w]\|&<\eta &&\text{for all }x_v\le x_w\le x_v+h .
 \end{aligned}
\end{equation}
The second line can be restricted to any shorter interval ending
at $x_v$ from below if the resulting stronger exclusion is
available. Different places with the same norm are allowed.
In both conditions the earlier primes include the initial finite set
of good primes with $x_w\le x_0$ whenever they meet the displayed
constraints.

\begin{proposition}\label{prop:phase}
The fixed modulus condition \eqref{eq:single} implies prime comparison
\eqref{eq:comparison} with the same $x_0$. With the exclusion
\eqref{eq:two} it also implies that all first traces generate a
finitely generated additive group, and that the two roots at every
$x_v>x_0$ are algebraic integers.
\end{proposition}
\begin{proof}
Fix $t=t_{v,r}$ and a rational-linear functional $L$ nonzero at $t$.
Use Lemma~\ref{lem:phase} on $t$ and the finite comparison interval
with the character $L/(B L(t))$ modulo one and error
$\epsilon/2$. Every $w$ counted by \eqref{eq:single} then satisfies
\[
  \frac{|L(b_w)|}{B|L(t)|}\ge
  \left\|\frac{L(b_w)}{B L(t)}\right\|\ge\epsilon/2 .
\]
Taking $C\ge\max(1,D,1/c,2/(B\epsilon))$ proves prime comparison.

For real $y$ set $\Lambda_y=\sum_{x_w\le y}\Z b_w$. We claim
\begin{equation}\label{eq:multiple}
     M t_{v,r}\in\Lambda_{r x_v-1/2}\qquad(x_v>x_0,\ r\ge1).
\end{equation}
Write $\Lambda$ for the group on the right. If $t$ has infinite
order modulo $\Lambda$, there is a character of $\Lambda+\Z t$
vanishing on $\Lambda$ with value $1/B$ at $t$. If its order is
$n>2/\epsilon$, choose the value $j/n$ nearest to $1/B$.
Its distance from $1/B$ is less than $\epsilon/2$. In either
case Lemma~\ref{lem:phase} with error $\epsilon/2$ contradicts
\eqref{eq:single}. All remaining orders divide $M$, as claimed.

Put $\Lambda_0^*=\Lambda_{x_0}$ and let $d$ be the number of
initial generators. Iterating \eqref{eq:multiple} with $r=1$
in half-unit intervals gives, for $y\ge x_0$ and
$k=\lceil 2(y-x_0)\rceil$,
\[
 \Lambda_0^*\subset\Lambda_y\subset M^{-k}\Lambda_0^*,
       \qquad [\Lambda_y:\Lambda_0^*]\le M^{kd}.
\]
The index bound follows by reducing the $d$ coefficients modulo
$M^k$. Each strict increase of the group multiplies the index by
at least two, so the number of increases up to $Y$ is $O(1+Y)$.

Suppose there were infinitely many increases. Order their distinct
positions $y>x_0$ increasingly. For some $h_0>0$ infinitely many
positions have gap greater than $h_0$ to the next one. Otherwise
successive gaps tend to zero and the $j$th position is $o(j)$,
contradicting the preceding bound. At each such position write
$\Lambda_{y-}=\sum_{x_w<y}\Z b_w$. The nonzero finite group
$\Lambda_y/\Lambda_{y-}$ is killed by $M$, by
\eqref{eq:multiple}. It has a quotient of prime order $l\mid M$
by taking a maximal proper subgroup. Some $b_v$ at $x_v=y$ has
nonzero image there. Identify this quotient with
$\frac1l\Z/\Z$ so that $b_v$ maps to $1/l$.

One prime $l$ occurs infinitely often. Take an available
$0<h<h_0$ for this $l$. At the corresponding arbitrarily large
positions $\Lambda_{y+h}=\Lambda_y$. The above character vanishes
on all earlier traces and its $l$-fold multiple vanishes on the
whole of $\Lambda_{y+h}$. Applying Lemma~\ref{lem:phase} to all
traces through $y+h$ with error smaller than $\eta/l$ gives
\eqref{eq:two}, a contradiction.

Thus $\Lambda_y$ stabilizes at a finitely generated group
$\Lambda_\infty$. By \eqref{eq:multiple} all indicated power traces
lie in $M^{-1}\Lambda_\infty$. The integer matrix argument of the
integrality lemma, Lemma~\ref{lem:integrality}, now proves integrality of every indicated root.
\end{proof}

\paragraph{Digit shifts and the two failures.}
These conditions can be stated with translations of finite sequences of
digits. For a modulus $B$ and a translation by $a[u,z]$, associate
the rounded shift $\operatorname{nint}(B a[u,z])$ modulo $B$.
This is an approximation to the change of an integer part, which
also depends on the starting point at a digit boundary.
When $\epsilon<B^{-2}/4$, a trace $t_{v,r}$ with phase within $\epsilon$
of $1/B$ in \eqref{eq:single} gives all $B$ different shifts for
$0\le a<B$. Each earlier trace $b_w$ with phase within $\epsilon$ of zero gives
only zero, since the rounding error is at most $B^2\epsilon$.
Thus an estimate forcing positive mass of nonzero shifts in that
earlier interval under these circumstances implies
\eqref{eq:single}. For a fixed threshold one must keep the same
error bound in the hypothesis and in the mass condition.

For the second condition let $L$ be any fixed positive integer and use
the successive moduli $l^i,l^{i-1}$ for $i=L,\ldots,1$. At step
$i$ and for $0\le a<l$ the rounded shift is
\[
  \operatorname{nint}\big(l^L [l^{i-L}a u,z]\big)
       =\operatorname{nint}\big(l^i a[u,z]\big).
\]
If $u$ satisfies the three conditions in \eqref{eq:two} with
$\eta<1/(4l^{L+1})$, at $v$ itself
these integers are $a l^{i-1}$ modulo $l^i$ and zero modulo
$l^{i-1}$. Before $x_v$ they are zero modulo $l^i$, and through
$x_v+h$ they are zero modulo $l^{i-1}$. In every case the distance
to the indicated integer is at most $l^{L+1}\eta$, so any fixed
positive error bound can be met by reducing $\eta$.
Consequently an exclusion of such a chain of shifts, for even
one fixed length for each $l,h$, suffices for the second condition.
This calculation reduces the second condition to such an exclusion of
chains of shifts, which we do not formalize further as a separate
hypothesis. It does not establish any such exclusion for Hecke traces.

\subsection{Simultaneous approximation before denominator stabilization}
\label{ssec:frequencysweep}
\sectionopening{In this subsection, we obtain simultaneous approximation within a prescribed distance of each frequency. Lemma~\ref{lem:sweeps} quantifies the distance and the accuracy separately.}

One can carry the fixed modulus argument further without assuming
a common denominator for all primes. We record a quantitative step
useful in trying to establish the second condition.

\begin{lemma}\label{lem:sweeps}
Assume \eqref{eq:single}. Given any fixed $A>0$, for every
sufficiently large integer $n$ and every $u_0\in\C$ there exists
$u\in\C$ with
\[
 |u-u_0|\le 2^{n/2},\qquad
 \|[u,b_w]\|\le n^{-A}
       \quad (x_w>x_0,\ q_w\le n^A).
\]
\end{lemma}
\begin{proof}
The first part of Proposition~\ref{prop:phase} and
Lemma~\ref{lem:field} give a number field $E$ for the late traces.
Use a rational basis $e_1,\ldots,e_d$ of $E$. There are constants
$C_1,C_2$ such that for every $Y>x_0$ a common positive integer
$D_Y\le C_1 e^{C_2Y}$ gives
\begin{equation}\label{eq:coords}
 b_w=D_Y^{-1}\sum_j a_{w,j}e_j,\quad a_{w,j}\in\Z,\quad
 |a_{w,j}|\le C_1 e^{C_2Y}\qquad (x_0<x_w\le Y).
\end{equation}
Indeed the proof of \eqref{eq:multiple} up to the index bound used
only \eqref{eq:single}. Project the rational span of $E$ and the
initial generators to $E$ by any rational-linear projection fixing
$E$. Clear the finitely many rational coordinates of their projections
by $D_0$. Then $D_Y=D_0M^{\lceil 2(Y-x_0)\rceil}$ works. For
each coordinate functional use the same projection and iterate
prime comparison at $r=1$. At each step the coordinate is bounded
in absolute value by $C$ times that of a prime with logarithm at
least $1/2$ smaller, unless it vanishes. Thus its size is
$O(C^{2Y+1})$. Enlarging the constants proves \eqref{eq:coords},
including the factor $D_Y$ in the numerator bound. This also handles
possibly transcendental initial traces.

Take $Y=A\log n$. All the integers in \eqref{eq:coords} are now
bounded by $n^a$ with $a$ fixed. It suffices to approximate zero
at the $e_j/D_Y$ to within $n^{-b}$ modulo one, for an integer
$b>A+a+1$. We make the proof of Lemma~\ref{lem:phase} quantitative.
For nonzero integer vectors $m$ with $|m_j|\le k=n^{2b+2}$,
\[
 \left|D_Y^{-1}\sum_j m_j e_j\right|\ge n^{-c}
\]
for a fixed $c$ and all large $n$. In fact multiplication by
$\sum_jm_j e_j$ on $E$ has a rational matrix with entries $O(k)$
and denominators dividing a fixed integer, by the multiplication
table of the basis. Its determinant is nonzero with denominator
bounded independently of $k$. The adjugate formula bounds the
coordinates of the inverse element by $O(k^{d-1})$, proving the
lower bound.

Average the product of cosines in Lemma~\ref{lem:phase} with
$\theta_j=0$ and basis $e_j/D_Y$ on the square of side $2^{n/2}$
centered at $u_0$. Every nonconstant term has average
$O(n^c 2^{-n/2})$ by integration in the larger frequency
coordinate. The Fourier coefficients before the translation are
nonnegative and sum to one. The average is therefore at least
$(2k+1)^{-d}-O(n^c 2^{-n/2})$. If simultaneous approximation
failed throughout the square, the product would be bounded above
by $\cos^{2k}(\pi n^{-b})\le \exp(-k\pi^2 n^{-2b})$, using
$\tan t\ge t$ for $0\le t<\pi/2$. This is impossible for large
$n$. The square lies in the asserted disk.
\end{proof}

Here is one exact analytic estimate that would now suffice for the
small primes. We formulate it to specify the order of quantifiers
when a finite frequency cutoff is used. Fix $l\mid M$ prime and
a constant $C\ge2$. For each sufficiently large integer $b$ let
\[
 N_0=\lceil\sqrt b\rceil,\quad N_i=2^i N_0,\quad
 Q_i=4(b^8+3)^9 N_i,\quad
 \tau_b=\frac{\min(1,(b^{-8}\log l)^2)}{8l^2}.
\]
Consider the following implication for every $I\ge1$.
\begin{enumerate}
\item For $0\le i<I$, suppose every disk of radius $2^{N_i/2}$
contains a frequency $u$ for which $\|[u,b_w]\|\le N_i^{-6}$
whenever $x_w>x_0$ and $q_w\le Q_i^C$.
\item Then whenever $x_v>(b^8+3)^C$ and $l|u|\le 2^{N_I/2}$,
the condition $\|[u,b_v]-1/l\|<\tau_b$ implies
$\|[u,b_w]\|\ge\tau_b$ for some prime with
$(2b^8)^{-1}\le x_v-x_w\le1$.
\end{enumerate}
This implication is a hypothesis on the traces. Its second part
requires the bound on $x_v$ to be independent of $I$.
The first part uses increasingly large sets of earlier primes to
determine whether small changes relative to the available scale can
simultaneously make all their phases small. By Lemma~\ref{lem:sweeps},
under \eqref{eq:single} the first part holds for every $I$ once $b$ is
large, so the implication amounts to its second part for all $u$; that
is the real hypothesis. The constant $C$ here is unrelated to the
constant of the prime comparison.

\begin{corollary}\label{cor:sweeps}
Assume \eqref{eq:single} and the preceding implication for each
$l\mid M$, with $C$ allowed to depend on $l$. Then the first two
lines in \eqref{eq:two} alone are incompatible for sufficiently
large $x_v$ and suitable $\eta>0$. In particular the integrality
conclusion of Proposition~\ref{prop:phase} follows.
\end{corollary}
\begin{proof}
Since $b\le N_i^2$, there is one fixed $A\ge6$ such that
$Q_i^C\le N_i^A$ at every scale for all large $b$.
Choose $b$ so that Lemma~\ref{lem:sweeps} applies starting at
$N_0$. The first part then holds for every $I$. Given any frequency,
increase $I$ until $l|u|\le2^{N_I/2}$. The conclusion of the
implication rules out the first two lines with $\eta=\tau_b$.
The result follows without any restriction on following primes.
\end{proof}

The simultaneous approximation estimate is an arithmetic consequence
of the fixed modulus condition. Neither it nor the rounding calculation
above proves the analytic implication, which links one prime
to an entire interval of other primes.

\subsection{Equidistribution and prime comparison do not imply persistence}
\label{ssec:persistfailure}
\sectionopening{In this subsection, we construct prime data satisfying prime comparison and equidistribution but failing persistence (Proposition~\ref{prop:example}). The construction makes no assertion of automorphy.}

We give an example with the full compact group and trace distribution
assumptions, a fixed ring of integers, and prime comparison. It
does not satisfy persistence. The example concerns prime data only. We do
not construct a cuspidal representation with these data.

\begin{proposition}\label{prop:example}
Over $\Q$ there are traces $b_p\in\Z[\sqrt2]\cap(-2,2)$ with
$d_p=1$ and a compact parameter as in Proposition~\ref{prop:gap}
satisfying \eqref{eq:distribution}, \eqref{eq:comparison}
and \eqref{eq:integer-span}, with
$\det R=1$ and $R(P)=\mathrm{SU}(2)$. The two roots are algebraic
units, but one of their conjugates tends to infinity. Estimate
\eqref{eq:persist} fails for every triple of sufficiently large
primes. Moreover the traces can be taken congruent to two modulo
every fixed positive integer outside a finite set depending on that
integer.
\end{proposition}
\begin{proof}
Write $\lambda$ for the semicircle probability on $[-2,2]$ in
Theorem~\ref{thm:compact}. We first choose prescribed values $u_p$ in
this interval distributed with law $\lambda$ in each fixed finite
Galois conjugacy class. More precisely, for every finite Galois
extension $M/\Q$, class $C$ and interval $I$, the natural proportion
among all primes with $\Frob_p\in C$ and $u_p\in I$ will be
$|C|\lambda(I)/[M:\Q]$.

To do so, exhaust $\overline\Q$ by nested finite Galois extensions
$M_k$, possible by enumerating polynomials and adjoining splitting
fields. Let $h_k$ be the number of conjugacy classes in
$\Gal(M_k/\Q)$. Choose strictly increasing prime indices $N_k$
so large that all primes from index $N_k$ on are unramified in
$M_k$, and $N_k\ge k^3\sum_{i\le k} h_i$. At indices
$N_k\le n<N_{k+1}$ cycle through the $k$ midpoint quantiles
$(j-1/2)/k$ of $\lambda$ separately for each conjugacy class of
$M_k$, using the inverse distribution function to get $u_p$.
Take arbitrary values before $N_1$. A full cycle counts any
interval with error at most two compared to its expected count.
Up to an index $N$ in block $k$, for a fixed earlier field the
discrepancy in any class relative to its actual count times
$\lambda(I)$ is bounded by a fixed initial error plus
\[
 \sum_{i\le k} (2n_i/i+i h_i),
\]
where $n_i$ counts the indices used in block $i$. Indeed the
inverse image of a fixed class is a union of classes at every
later stage, with at most one unfinished cycle per later class.
The bound is $o(N)$ by splitting at any fixed $i_0$, then letting
$i_0$ increase, and using $\sum_{i\le k}i h_i\le N/k^2$.
Chebotarev now gives the asserted proportions.

Let $\sigma$ be the other embedding of $\Q(\sqrt2)$. Choose $b_p$
with
\begin{equation}\label{eq:largeconj}
 |b_p-u_p|=o(1),\qquad |b_p|<2,\qquad
 p/4\le\sigma b_p\le p/2
\end{equation}
for sufficiently large primes, with $\sigma b_p/p\to1/3$.
Indeed take $b_p=m-n\sqrt2$ with $m,n\in\Z$ and
$p/3\le 2n\sqrt2\le p/3+\sqrt p$. The fractional parts of
$n\sqrt2$ in this range have maximal circular gap tending to zero.
For any $\epsilon>0$, pigeonholing gives a positive multiple of
$\sqrt2$ at distance $0<d<\epsilon$ from an integer. The first
$\lceil1/d\rceil$ multiples of that multiple, including zero,
form a circular $\epsilon$-net, which remains a net after translation.
Every sufficiently long index interval contains such a translate.
Thus $m-n\sqrt2$ can approximate any point of $[-2,2]$ from inside
the interval with uniform error tending to zero. For any fixed
positive integer $D$, requiring $n\equiv0$ and $m\equiv2\bmod D$
still works. Indeed write $n=Dn'$, $m=2+Dm'$ and approximate
$(u_p-2)/D$ by $m'-n'\sqrt2$ in a range of $n'$ whose length
tends to infinity, again choosing the approximation from inside.
For $D=k!$ choose increasing thresholds so that above the $k$th
threshold error below $1/k$ is always possible. Use the largest
available $k$, with thresholds chosen to tend to infinity. Since
$\sigma b_p=b_p+2n\sqrt2$ this proves \eqref{eq:largeconj}, the
stated limit and all the congruences.
Put $b_2=1$, $b_3=\sqrt2$ and use zero at any other remaining
primes. Since $t_{p,r+2}=b_p t_{p,r+1}-t_{p,r}$ with initial
values $2,b_p$, all power traces lie in $\Z[\sqrt2]$.
The first two primes therefore give \eqref{eq:integer-span} for
sufficiently large $x_0$.

The joint proportions are unchanged, since $\lambda$ has no atoms.
Take $P=G_\Q\times\mathrm{SU}(2)$ with its two projections $p_1,R$,
and elements of $P$ whose components are Frobenius lifts and matrices with eigenvalues
the roots of $X^2-b_pX+1$. The kernel of $p_1$ is connected. Every
nonempty open set of the product contains a product of a Galois
cylinder and an open subset of $\mathrm{SU}(2)$. There is a
nondegenerate interval of traces such that the latter open subset
meets every conjugacy class with trace in that interval.

Indeed
one may vary the angle in a diagonalization of any of its points
and unitary conjugators can be rescaled to determinant one.
The joint proportions and independent conjugation in the two factors
therefore give density after every finite deletion. The same
proportions give \eqref{eq:distribution} by approximation by step
functions and partial summation as in Lemma~\ref{lem:means}.
The roots are algebraic units since the polynomial is monic over
the integers of the quadratic field with constant term one.
For large $p$ the conjugate polynomial has roots
$\lambda_p,\lambda_p^{-1}$ with $1<\lambda_p<p/2$ and
$\lambda_p\to\infty$ by \eqref{eq:largeconj}.

We verify a uniform mass bound for primes in $[X,4X)$, for
large powers of four $X$. Write $\vartheta(X)=\sum_{q\le X}\log q$
over primes. Divisibility of $\binom{2n}{n}$ by every prime in
$(n,2n]$ gives $\vartheta(2n)-\vartheta(n)\le2n\log2$.
Summing on powers of two gives $\vartheta(X)\le2X\log2$ there.
In the other direction
\[
 2n\log2-\log(2n+1)\le\log\binom{2n}{n}
       \le\vartheta(2n)+\sqrt{2n}\log(2n).
\]
The lower bound uses the largest term in the binomial sum and the
upper uses that the contribution to a prime exponent from each
prime power is zero or one by the factorial floor formula. Only
primes at most $\sqrt{2n}$ can contribute extra powers.
Thus $\vartheta(4X)-\vartheta(X)\ge X\log2$ for large powers of
four. The block contains $\gg X/\log X$ primes and there are
$\ll X/\log X$ primes up to $4X$ by splitting at $\sqrt X$ in
the upper bound. Since each of the events $b_q\ge1$ and $b_q\le-1$
has positive natural proportion, subtracting counts up to $X$ from
counts up to $4X$ gives $\gg X/\log X$ primes of each kind in
the block. Each kind therefore has mass $\sum(\log q)/q\gg1$.

A rational-linear functional extends to the quadratic field, so is
$L(x)=a x+b\,\sigma x$ for real $a,b$. The two embeddings are
linearly independent on $1,\sqrt2$. For large $p$ we have
\[
 |L(t_{p,r})|\le 2|a|+2|b|p^r.
\]
Choose $h=\log4$ and $X=4^{\lfloor(r\log p-1/2)/h\rfloor-1}$.
On $[X,4X)$ one has
$1/2\le r\log p-\log q\le 1/2+2h$. Use the sign of $b_q$ of
absolute value at least one making $a b_q$ and $b\,\sigma b_q$
have the same weak sign. On the resulting positive mass,
\[
 |L(b_q)|\ge |a|+|b|X/4\gg |a|+|b|p^r .
\]
This proves \eqref{eq:comparison} uniformly.

Finally take $y_j=j h$ and $L_j(x)=e^{-y_j}\sigma x$.
The hypotheses for persistence follow from \eqref{eq:largeconj}
and the block mass bound. At fixed large $p$, the two shifted
limsup bounds in \eqref{eq:persist} are at most
\[
 e^B(\lambda_p^r+\lambda_p^{-r})p^{-r},
       \qquad e^B p^{-2r},
\]
respectively. Both tend to zero as $r\to\infty$. This proves the
failure and locates exactly the missing uniformity.
\end{proof}

These congruences give, for each fixed $\ell$, the traces of the
trivial two-dimensional residual representation almost everywhere,
with determinant one. The exceptional set depends on $\ell$.
Reduction identifies many distinct traces. Thus injectivity in
Theorem~\ref{thm:residual} is absent.

\begin{corollary}\label{cor:obstruction}
The data in Proposition~\ref{prop:example} violate the fixed modulus
condition \eqref{eq:single} for every choice of constants.
\end{corollary}
\begin{proof}
Fix a proposed modulus $B$ and a sufficiently large prime $p$
with $b_p=m-n\sqrt2$, $n>0$. Take $D'=Bn$. The matrix
$\matt{b_p}{-1}{1}{0}$ is invertible modulo $D'\Z[\sqrt2]$.
Since the quotient ring is finite, arbitrarily large powers of
the matrix equal the matrix itself in the quotient. Taking traces
gives $t_{p,r}\equiv b_p\bmod D'$ for arbitrarily large $r$.
The additive character taking $a-b\sqrt2$ to $b/D'$ modulo one
then has value $1/B$ at $t_{p,r}$. It vanishes on all sufficiently
late $b_q$, since $b_q\equiv2\bmod D'$ eventually. Choose $r$ so
large that the entire comparison interval is in this tail.
Lemma~\ref{lem:phase} approximates the character at $t_{p,r}$ and at
all the $b_q$ in the comparison interval to error less than $\epsilon/2$, contradicting
\eqref{eq:single}.
\end{proof}

\begin{corollary}\label{cor:limits}
For these same data take any $y_j\to\infty$ and rational-linear
functionals $L_j:\Q(\sqrt2)\to\R$ bounded in measure on fixed intervals
in the following sense. For each $B$ there exists a bound $C_B$
such that the mass of $p\in W(y_j,B)$ violating $|L_j(b_p)|\le C_B$
tends to zero. After passage to a subsequence there are real
constants $a,b$ such that for every fixed $B$,
\[
 \sup_{p\in W(y_j,B)}
\big| L_j(b_p)-a\tr R(z_p)-(b/3)\exp(\log p-y_j)\big|\longrightarrow0 ,
\]
where $z_p\in P$ denotes the element attached to $p$ in the construction and a
supremum over an empty set means zero.
In particular the displayed limiting functions and their right
translates lie in a single finite-dimensional space.
\end{corollary}
\begin{proof}
Write $L_j=a_j\operatorname{id}+b_j\sigma$.
Every interval of radius $2\log4$ about $y_j$ contains a full block
$[X,4X)$ as above in the prime variable. On a mass bounded below,
the sign choice in the proof gives
$|L_j(b_p)|\gg|a_j|+|b_j|e^{y_j}$. Boundedness in measure thus
bounds both coefficients $a_j,b_j e^{y_j}$. Take a subsequence on
which these converge to $a,b$. The limit $\sigma b_p/p\to1/3$
gives the claimed uniform convergence. On $P\times\R$ the real and
imaginary parts of the matrix entries of $R$ and the function
$(x,s)\mapsto e^s$ span a finite-dimensional space stable under
right translations, by matrix multiplication and the exponential law.
\end{proof}

Thus even finite-dimensional continuous limits of all the above
additive functionals do not alone imply persistence. The issue is
compatibility of the limiting map with the two specific translations
imposed by the characteristic polynomial.

\subsection{Necessity of the estimates}
\label{ssec:necessitytrace}
\sectionopening{In this subsection, we verify the estimates for a finite-image parameter and combine the two implications in Theorem~\ref{thm:equivalent}.}

\begin{theorem}\label{thm:equivalent}
For a cuspidal $\pi$ as in Section~\ref{sec:targets}, the existence
of a match is equivalent to the following simultaneous conditions.
\begin{enumerate}
\item There is a compact group, quotient and dense family of Frobenius lifts
as in Proposition~\ref{prop:gap}.
\item For some $x_0$, prime comparison \eqref{eq:comparison},
additive generation \eqref{eq:integer-span} and persistence
\eqref{eq:persist} hold.
\end{enumerate}
\end{theorem}
\begin{proof}
Unitarity on the compact group gives $|b_v|\le 2$ almost
everywhere. Lemma~\ref{lem:integrality} and Theorem~\ref{thm:pure}
therefore prove sufficiency. For necessity take
$P=G_F$ with identity projection and a unitary model of a match.
Density of the union of conjugates of Frobenius lifts after every
finite deletion follows from Chebotarev in every finite quotient.

Let $M/F$ realize the match. Each conjugacy class in $\Gal(M/F)$
occurs with uniformly positive mass in all sufficiently large
logarithmic intervals of some fixed length $D$. Here is a
justification using only natural proportions. The counting function
of rational primes up to $X$ is bounded above and below by positive
constants times $X/\log X$ by the binomial bounds in the proof of
Proposition~\ref{prop:example}, using neighboring powers of four.

The number of primes of $F$ of norm at most $X$ has the same two
bounds, by counting at most $[F:\Q]$ primes per rational prime
for the upper bound and rational primes split completely in the
normal closure of $F$ for the lower bound. Chebotarev for $M/F$
then gives such bounds for each conjugacy class with a common
positive lower constant. Choose $D$ so large that the count up to
$X e^{-D}$ has upper bound less than half the lower bound up to $X$
for all large $X$. Each prime of the difference has weight at least
$(\log X-D)/X$, proving the claimed uniform mass.

Take $x_0$ larger than $D+1$ plus the largest exceptional
coordinate, and sufficiently large for the interval estimate, so that the intervals below avoid the bad places. The class of $\Frob_v^r$ occurs in
$[r x_v-1/2-D,r x_v-1/2]$ in logarithmic coordinates. On this
class the first trace equals $t_{v,r}$, giving both prime comparison
and additive generation. For persistence, take $w_j$ in the given
nonvanishing interval with $|L_j(b_{w_j})|\ge c$. Fix $v$ and $r$.
In the finite group choose lifts of the two conjugacy classes, with
images $A$ and $T_v$ respectively. The two traces of
$A T_v^{-lr}$, $l=1,2$, are realized by primes in the two shifted
intervals for all large $j$: they lie in $W(y_j-lrx_v,B_0+D)$, whose
radius is independent of $r$, where $B_0$ is the radius of the given
nonvanishing intervals. The trace identity preceding Lemma~\ref{lem:exponent}
and additivity now force one of the values in \eqref{eq:persist} to
have modulus at least $c/2$. So \eqref{eq:persist} holds with
$B=B_0+D$ and $\eta=c/2$ for every $r$. Every sufficiently large $v$
works.
\end{proof}

\begin{corollary}\label{cor:phase}
In Theorem~\ref{thm:equivalent} the second condition may be
replaced by the fixed modulus condition \eqref{eq:single}, the exclusion
\eqref{eq:two} and persistence \eqref{eq:persist}.
\end{corollary}
\begin{proof}
For sufficiency use Proposition~\ref{prop:phase} and
Theorem~\ref{thm:pure} directly. For necessity the same conjugacy
class argument as in Theorem~\ref{thm:equivalent} supplies positive
mass with $b_w=t_{v,r}$, which gives \eqref{eq:single} for any
fixed $B$ and $0<\epsilon<1/(4B)$. Every sufficiently late first
trace occurs earlier, so the first two lines of \eqref{eq:two}
are incompatible for $\eta<1/(2l)$, independently of $h$.
\end{proof}

\section{Criteria with translating primes and power traces}\label{sec:persisttests}
\sectionopening{In this section, we give criteria forcing bounded finite order of the Satake roots, which replace the two estimates of Section~\ref{sec:persist}: a comparison of phases at three translating primes (Theorem~\ref{thm:joint}), a bounded frequency criterion on a fraction of the powers (Theorem~\ref{thm:finitefreq} and Corollary~\ref{cor:samplefreq}), and a concentration criterion for random sums of power traces at one prime at a time (Theorem~\ref{thm:powerconcentration} and Corollary~\ref{cor:powerdensity}).
\par
We then approximate a class function with values in a finite set by one of bounded translate rank (Lemma~\ref{lem:inserted}) and prove a criterion for a match by finite Galois comparisons on overlapping ranges of primes (Theorem~\ref{thm:windows}).}
\subsection{A single criterion with three translating primes}
\label{ssec:threephase}
\sectionopening{In this subsection, we compare translates at three primes. Theorem~\ref{thm:joint} distinguishes the conclusion about orders of roots from the further hypotheses needed to obtain a match.}

There is a shorter route to all the arithmetic conclusions if
one can compare phases on translated intervals for \emph{power}
traces. This comparison involves only the original complex numbers.
The coefficient field, integrality and bounds at the other embeddings
are all consequences. We allow a sublinear loss in the width of
the interval and in the logarithm of the threshold.

Take a cofinite set of good places and use only these places in
what follows. Choose three of them $v_i$ over distinct rational
primes. Write $x_i=x_{v_i}$ and $b_i=b_{v_i}$. For each $i$ require
an unbounded sequence of positive integers $r$, numbers $H_{i,r}\ge0$,
$0<\eta_{i,r}\le1/2$ and thresholds $Y_{i,r}$ with
\[
  H_{i,r}=o(r),\qquad \log(1/\eta_{i,r})=o(r)
\]
along the indicated sequence. For $y=kx_w>Y_{i,r}$, $k\ge1$, put
\[
 \mathcal V_{i,r}(y)=
 \big\{ g_{v_i,r,l} b_z : l=1,2,\quad
                  |x_z-y+l r x_i|\le H_{i,r} \big\}.
\]
Recall $g_{v_i,r,1}=t_{v_i,r}$ and $g_{v_i,r,2}=-d_{v_i}^r$.
The condition requires that for \emph{every} such $w,k$ and $u\in\C$,
\begin{equation}\label{eq:joint}
 \|[u,t_{w,k}]\|\ge 1/4
 \quad\Longrightarrow\quad
 \max_{a\in\mathcal V_{i,r}(y)}\|[u,a]\|\ge\eta_{i,r}.
\end{equation}
An empty maximum here is zero. No lower bound on the number of
primes in a comparison interval is imposed.

\begin{theorem}\label{thm:joint}
Assume the $d_w$ are roots of unity of bounded order.
Under \eqref{eq:joint} all the first traces belong to one number
field and every root at the chosen cofinite set of places is a
root of unity of uniformly bounded order. In particular the traces
take only finitely many values. For a cuspidal $\pi$ as in
Section~\ref{sec:targets}, a match exists if and only if, for some
cofinite set of good places and some choice of the three places in it,
it satisfies \eqref{eq:joint} and has at least one of the following.
\begin{itemize}
\item The compact group and Frobenius lifts of Proposition~\ref{prop:gap}.
\item Trace comparisons as in Theorem~\ref{thm:twores}
for two distinct primes, or for a single prime
$\ell$ not dividing the least common multiple $M$ of
the root orders on the chosen set. For odd $\ell$
one may use the orders of the ratios in place of
the root orders.
\end{itemize}
\end{theorem}
\begin{proof}
We first extract two consequences of the same phase inequality.
In the following displays fix $i,r$, abbreviate
$\mathcal V=\mathcal V_{i,r}(y)$ and $\eta=\eta_{i,r}$, and write
$t=t_{w,k}$. Then
\begin{equation}\label{eq:jointconsequences}
 t\in\sum_{a\in\mathcal V}\Z a,\qquad
 |L(t)|\le(2\eta)^{-1}\max_{a\in\mathcal V}|L(a)|
\end{equation}
for every rational-linear real-valued $L$ on the span of the data.
Indeed if the first inclusion fails, on adjoining $t$ to the group
on the right there is a character killing that group and sending
$t$ to a point of distance at least $1/3$ from zero. For order
$n\ge2$ in the quotient take $\lfloor n/2\rfloor/n$, and for
infinite order take $1/2$. Approximate by Lemma~\ref{lem:phase}
with error less than $\min(1/12,\eta)$ to contradict
\eqref{eq:joint}. For the inequality when $L(t)\ne0$, use the
character $L/(2L(t))$ modulo one. Approximation to arbitrarily
small error forces the maximum of the distances at the finitely
many $a$ to be at least $\eta$. Each distance is at most
$|L(a)|/(2|L(t)|)$.

\smallskip
\noindent\emph{A field of finite degree.}
Let $K$ be the field generated over $\Q$ by the $d_w$. It is a
number field by bounded order. In this proof $\OO_K$ denotes its
ring of integers. Choose $r$ large enough that
$h=r x_i-H_{i,r}>0$. Every term used on the right in
\eqref{eq:jointconsequences} uses $x_z\le y-h$. Its multiplier
is a polynomial in $b_i$ over $\OO_K$ of degree at most $r$, since
\[
 t_{v_i,j+2}=b_i t_{v_i,j+1}-d_{v_i}t_{v_i,j},
 \qquad t_{v_i,0}=2 .
\]
There is a fixed finite set $S_{i,r}$ containing $1$ such that for
every $T\ge0$
\begin{equation}\label{eq:polyspan}
 \{t_{w,k}: k x_w\le T\}\subset
 \sum_{s\in S_{i,r}}\sum_{0\le j\le rT/h}\OO_K\,s b_i^j .
\end{equation}
Take all traces through the threshold, increasing the threshold to
at least $h$ if needed. Substitute the first part of
\eqref{eq:jointconsequences} repeatedly. Each substitution reduces
the logarithmic argument by at least $h$ and adds at most $r$ to
the degree. Thus every chain of successive substitutions has length at most $T/h$.
This argument puts no bound on the integer coefficients.

Every $b_w$ is algebraic over $K(b_i)$. Indeed by
\eqref{eq:polyspan} the power traces at $w$ span a finite-dimensional
space over this field. Each $t_{w,k}$ is a monic polynomial of
degree $k$ in $b_w$ over $K$ for $k\ge1$, so transcendence would
make these elements linearly independent. It follows in addition
that $E=K(b_w:w\text{ in the chosen set})$ is finite over $K(b_i)$,
since the finitely many elements of $S_{i,r}$ are algebraic there
and \eqref{eq:polyspan} generates all the first traces using them.

Suppose $E$ were transcendental over $K$. Then all three $b_i$
are transcendental. Put $n_i=[E:K(b_i)]$ and choose one finite set
$V\subset E$ containing a basis for each of these three extensions.
Define the common dimension function
\[
 d(T)=\dim_K\operatorname{span}_K
        \{v t_{w,k}:v\in V,\ k x_w\le T\}.
\]
The $n_i$ basis vectors multiplied by the independent $t_{v_i,k}$
give $d(T)\ge n_i\lfloor T/x_i\rfloor$. Conversely, express every
$v s$ for $v\in V$, $s\in S_{i,r}$ in that basis. The finitely
many rational function coordinates in $b_i$ have a common
denominator and, after clearing it, degrees bounded by a constant
$C_{i,r}$. By \eqref{eq:polyspan},
\[
 d(T)\le n_i\big(\lfloor r T/h\rfloor+C_{i,r}+1\big).
\]
Divide by $T$ and take first $T\to\infty$, then $r\to\infty$ along
the sequence for $i$. Since $h/r\to x_i$, the common limit
$d(T)/T$ equals $n_i/x_i$ for each $i$. This would make
$x_1/x_2$ rational, contrary to unique factorization. Thus $E$
is a number field.

\smallskip
\noindent\emph{Integrality.}
We can compare growth once more, now with additive indices. Put
$\mathcal O=\OO_E$ and define the $\mathcal O$-modules
\[
 A(T)=\mathcal O+\sum_{k x_w\le T}\mathcal O\, t_{w,k},
   \qquad B_i(n)=\sum_{j=0}^n\mathcal O\, b_i^j .
\]
Each contains $\mathcal O$ with finite additive index. Indeed a
positive integer clears all denominators in a finite set of
generators, and $\mathcal O$ is finitely generated additively
by \cite[Corollary 2.30]{ANT}. Monicity of the trace polynomials
and \eqref{eq:polyspan} give, for a positive integer $D_{i,r}$
clearing $S_{i,r}$,
\begin{equation}\label{eq:module}
 B_i(\lfloor T/x_i\rfloor)\subset A(T)\subset
 D_{i,r}^{-1}B_i(\lfloor r T/h\rfloor).
\end{equation}

Multiplication by $b_i$ induces a surjection
\[
 B_i(n)/B_i(n-1)\ \longrightarrow\ B_i(n+1)/B_i(n)
                  \qquad(n\ge1),
\]
since the new generator on the right is $b_i^{n+1}$. Thus the
successive indices eventually stabilize at an integer $D_i\ge1$.
For a rational prime $l$ let $e_i=\ord_l D_i$. Multiplicativity
of indices gives
\[
  \ord_l [B_i(n):\mathcal O]=n e_i+O_i(1).
\]
Scaling by $D_{i,r}^{-1}$ in \eqref{eq:module} adds just
$\ord_l[\mathcal O:D_{i,r}\mathcal O]$ to the upper index
valuation, since the scaled quotient by $D_{i,r}^{-1}\mathcal O$
has unchanged order. As index divides index under inclusions,
the same two limits as above show that
$\ord_l[A(T):\mathcal O]/T$ tends to $e_i/x_i$ for every $i$.
Irrationality of the ratio of two $x_i$ forces every $e_i=0$.
This holds for every $l$, whence $D_i=1$. Thus $B_i(n)$ stabilizes.
By \eqref{eq:module} all power traces lie in one finitely generated
additive group. The argument of Lemma~\ref{lem:integrality} makes each
root integral. Their products $d_w$ are units, so the roots are
units as well.

\smallskip
\noindent\emph{Absolute values at the embeddings.}
Fix $\sigma:E\hookrightarrow\C$ and denote by $\rho_w\ge1$ the
larger modulus of the roots of
$X^2-\sigma(b_w)X+\sigma(d_w)$. Write $\rho_i=\rho_{v_i}$.
Using as $L$ in \eqref{eq:jointconsequences} a real projection of
$\sigma$ aligned with $\sigma(t)$ gives
\[
 |\sigma(t_{w,k})|\le \frac{\rho_i^r}{\eta}
             \max_{x_z\le k x_w-h}|\sigma(b_z)|
               \qquad(k x_w>Y_{i,r}).
\]
Here $|\sigma(g_{v_i,r,1})|\le2\rho_i^r$ and
$|\sigma(g_{v_i,r,2})|=1$. Repeated substitution down to a fixed
finite interval gives
\[
 |\sigma(t_{w,k})|\le C'_{i,r,\sigma}
      \exp\left(k x_w\,\frac{r\log\rho_i+\log(1/\eta)}h\right).
\]
If $\rho_w>1$, the other modulus is $\rho_w^{-1}$, so the $k$th
root of the left side tends to $\rho_w$ by the triangle inequality
and its reverse. For $\rho_w=1$ the next inequality is automatic.
Letting $k$ and then $r$ tend to infinity gives
\[
         \frac{\log\rho_w}{x_w}\le\frac{\log\rho_i}{x_i}
                \qquad\text{for every }w\text{ and each }i.
\]
The three right sides are therefore equal, say to $\gamma$.
Then $q_{v_i}^\gamma=\rho_i$ is algebraic, as its square is the
product of an algebraic unit and its complex conjugate.
Lemma~\ref{lem:exponent} makes $\gamma$ rational. A positive
rational $\gamma$ would make some positive integral power of
$\rho_i^2$ an integer greater than one, although $\rho_i^2$ is
a unit. Hence $\gamma=0$. Both embedded roots have modulus one
for every $\sigma$.

All positive powers of all the roots are algebraic integers of
degrees at most $2[E:\Q]$ with all conjugates of modulus one. The
minimal polynomial bound of Proposition~\ref{prop:gap} places them
in a finite set. Two distinct positive powers of each root must
therefore coincide, giving roots of unity of bounded order.

\smallskip
\noindent\emph{The two directions.}
With the compact group hypothesis, Proposition~\ref{prop:gap}
now gives a match. With the residual hypothesis, use
Theorem~\ref{thm:twores} for the roots just obtained.
That theorem is proved below independently of the
present phase criterion.
Conversely suppose a match is given and restrict to primes at
which its Frobenius polynomials agree. Its finite image gives a
common exponent $M$. The reduction in the proof of
Theorem~\ref{thm:residual} preserves the quadratic polynomials;
we perform it with a maximal ideal over $\ell$ in the integers of the
compositum of the trace field with $\Q(\zeta_M)$, so that it also
reduces $\Z[\zeta_M]$ compatibly, and we choose $\ell$ prime to $M$ as
well.
Use the compact
group and finite quotient from Theorem~\ref{thm:equivalent}.
In that quotient let $A$ represent the $k$th power of Frobenius
at $w$ and $T$ a Frobenius at $v_i$, writing the same symbols for
their matrices. For fixed $i,r$, all sufficiently large $y=kx_w$
have primes $z$ realizing the classes of $A T^{-l r}$ in the
respective intervals about $y-l r x_i$, $l=1,2$, by the uniform
interval assertion in that theorem. The widths can be taken
constant: take $H_{i,r}$ equal to the interval length $D$ there and
$Y_{i,r}=2rx_i+D+Y_0$, with $Y_0$ the threshold of the interval
assertion, enlarged so that the intervals avoid the finitely many
excluded places. Cayley--Hamilton expresses $t_{w,k}$ as the sum of the
two corresponding elements of $\mathcal V_{i,r}(y)$. The triangle
inequality on $\R/\Z$ proves \eqref{eq:joint} with $\eta=1/8$
for every $r$.
\end{proof}

This criterion makes no prior assumption on the growth of conjugates
or denominators. Its force comes from repeating the same comparison
at all sufficiently high powers of each fixed prime, and from
having one bound on the interval width valid for every frequency. Such an estimate is
not proved here for the eigenforms under consideration, and
Theorem~\ref{thm:master} does not use it.

The phase estimate
\eqref{eq:joint} is a hypothesis on the complex numbers $b_v$ alone.
Its proved consequences are arithmetic: one coefficient field and
roots of unity of bounded order. It does not produce a compact group,
a Galois representation or a residual representation. In
Theorem~\ref{thm:joint} either of these must be supplied
separately. Theorem~\ref{thm:c4ten} instead obtains a match from the
image assertion \eqref{eq:imtwo}, which follows by applying (SH) and (Grp).
The necessity direction uses an existing match.

\subsection{A bounded frequency criterion on a fraction of the powers}
\label{ssec:finitefreq}
\sectionopening{In this subsection, we bound the frequencies and allow only a fraction of the powers. Theorem~\ref{thm:finitefreq} gives the resulting criterion for bounded orders.}

A different criterion for the same arithmetic conclusion allows
a frequency bound as small as $n$ on powers of size $n$.
It requires in addition a bounded number of comparison values.
These may depend arbitrarily on both the prime and the
block of powers. In particular, they need not be algebraic,
or even bounded. We will use two polynomial relations of
different lengths, one to bound the degree and the other
to bound the leading coefficient and all the conjugates.

For $T>0$ write $\mu_T$ for the distribution in $\C$ of the
difference of two independent uniform points in
$[-T/8,T/8]^2$. In particular it is supported on $|u|\le T/2$.
Keep the notation $[u,z]$ and $\|\cdot\|$ from
Lemma~\ref{lem:phase}.

\begin{theorem}\label{thm:finitefreq}
Suppose the determinants $d_w$ on a set of primes are
roots of unity of uniformly bounded order. The following
are equivalent.
\begin{enumerate}
\item All roots there are roots of unity of uniformly bounded order.
\item There are a positive integer $D$ and $\delta>0$
such that at each $w$ the following holds for an unbounded
sequence of integers $n$. There are $D$ complex numbers
$a_{n,1},\ldots,a_{n,D}$ and $0<\eta_n\le1/2$ with
$\log(1/\eta_n)=o(\log n)$, such that for at least
$\delta n$ integers $n\le k<2n$ one has, for all $|u|\le n$,
\begin{equation}\label{eq:finitefreq}
   \|[u,t_{w,k}]\|\ge1/4
            \quad\Longrightarrow\quad
       \max_{j\le D}\|[u,a_{n,j}]\|\ge\eta_n .
\end{equation}
\end{enumerate}
In the second condition one may replace $n$ as the frequency
bound by any $T_n$ with $1<T_n\le e^n$, $T_n\to\infty$,
replacing the logarithmic condition by
$\log(1/\eta_n)=o(\log T_n)$. Moreover for each such
$k$ the implication at $u$ need hold only outside
a set of $\mu_{T_n}$-measure
at most $T_n^{-\epsilon}$ for any fixed $\epsilon>0$.
The sequences and the positive $\epsilon$ may all depend on
$w$.
\end{theorem}

The forward implication follows by taking the finite list of
all possible power traces and $\eta_n=1/4$. We prove the
converse with the permitted exceptions. The following lemma
contains the algebraic step.

\begin{lemma}\label{lem:boundedrank}
Fix $z\in\C$, $|z|\ge1$, an integer $r\ge1$ and
$0<\Delta\le1$. Along an unbounded sequence $n$, let
$X=X_n\to\infty$ with $X\le n$. Suppose at least $\Delta n$
of the integers $n\le k<2n$ admit
\begin{equation}\label{eq:rankpowers}
     z^k=\sum_{j=1}^r m_{k,j}v_j+O(e^{-X}),\qquad
     m_{k,j}\in\Z,\qquad \max_{k,j}|m_{k,j}|\le e^{o(X)} ,
\end{equation}
where the complex $v_j$ may change with $n$ and the error
is uniform in the chosen $k$. Then $z$ is a root of unity
of degree bounded solely in terms of $r,\Delta$.
\end{lemma}

\begin{proof}
Let $m_k$ denote the row of coefficients in
\eqref{eq:rankpowers}. If $m_b$ lies in the rational span
of earlier chosen rows, take a basis for this span and
solve in a nonsingular minor. Clearing the determinant gives
\[
       a m_b+\sum_{i=1}^l a_i m_{b_i}=0
       \qquad(l\le r,\ b_i<b,\ a\ne0),
\]
with integer coefficients bounded in modulus by $e^{o(X)}$
uniformly by determinant expansion. For the zero row use
$a=1$, $l=0$. Thus if all indices are in an interval of
integers starting at $b_0$, the polynomial
\[
           P(U)=aU^{b-b_0}+\sum_i a_i U^{b_i-b_0}
\]
has $\|P\|_1\le e^{o(X)}$ and
$|P(z)|\le e^{-X+o(X)}$ by cancellation and $|z|\ge1$.
Here the norm sums the absolute values of the coefficients.
No division by any of the $v_j$ has been made.

\smallskip\noindent\emph{A short relation.}
Put $L=\lceil 4(r+1)/\Delta\rceil$. Partition the
$n$ indices into consecutive intervals of length $L$ with
a final remainder. Some interval contains $r+1$ chosen
indices for all large $n$. Using the first row in this
interval dependent on the preceding ones there gives a
nonzero polynomial $P$ as above of degree at most $L$.
It is nonconstant for large $n$ by the value bound.
Factoring over $\Q$ gives a primitive irreducible
$f\in\Z[U]$ of degree $d\le L$, positive leading
coefficient $b$, with
\begin{equation}\label{eq:shortvalue}
         |f(z)|\le e^{-X/(2L)},\qquad
         H=\|f\|_1\le e^{o(X)} .
\end{equation}
Indeed a product of primitive integer polynomials is
primitive by reduction modulo each prime. Thus the product
of primitive factors differs from $P$ by an integer, and
there are at most $L$ factors counted with multiplicities.
The leading coefficient of each divides that of $P$.
Every complex root of $P$ has modulus at most
$1+\|P\|_1$ by comparing the leading term with the others.
Expanding each factor in its roots gives the height bound.

\smallskip\noindent\emph{A relation with a gap.}
For a small constant $\kappa>0$ choose
\[
             M=\left\lfloor\frac{\kappa X}{1+\log H}\right\rfloor .
\]
Then $M\to\infty$ and $M\le n$. Some interval of length
at most $M$ contains at least $\Delta M/2$ chosen indices,
by partition as before. Divide its chosen indices in order
into $r+1$ successive groups differing in size by at most
one. In some group the span of the rows considered so far does not
increase, since its rank is at most $r$. The last row in
this group is spanned by rows \emph{before} this group.
Use the relation above with those rows. We obtain a polynomial
$Q$ of degree $m\le M$ with leading coefficient $a\ne0$,
all other terms of degree $\le m-l$, where
\[
          l\ge \Delta M/(4(r+1)),\qquad
          \|Q\|_1\le e^{o(X)},\qquad |Q(z)|\le e^{-X+o(X)} .
\]
The case of an empty preceding span would give a nonzero
integer monomial small at $z$, impossible. In particular
$m\ge l$.

For sufficiently small fixed $\kappa$ we have $f\mid Q$.
Indeed if they were coprime the map
\[
 (A_0,B_0)\mapsto A_0 f+B_0 Q,\qquad
       \deg A_0<m,\quad \deg B_0<d ,
\]
to polynomials of degree below $d+m$ would have nonzero
integer determinant. Applying the adjugate to the constant
one gives an identity with this determinant on the right.
Each coefficient on the left in $A_0,B_0$ is bounded by
$H^m\|Q\|_1^d$ since it is a minor of the columns of
shifted coefficients, by summing the absolute products in
the determinant expansion. Evaluating at $z$ would give
\[
  1\le (m+d)|z|^{m+d} H^m\|Q\|_1^d
                        (|f(z)|+|Q(z)|).
\]
The logarithm of the right side is at most
$\kappa(1+\log|z|)X-X/(2L)+o(X)$, negative for small
$\kappa$. This proves divisibility, also over $\Z$ by
primitivity.

\smallskip\noindent\emph{The leading coefficient.}
Write $B=\max(1,\max_{f(\xi)=0}|\xi|)$. The gap gives
$B^l\le\|Q\|_1$ by evaluating at a largest root and
bounding the terms below the gap. We also claim
\begin{equation}\label{eq:leadinggap}
                      b^{l/d}\le |a| .
\end{equation}
For a prime $p\mid b$ put $v=\ord_p b$ and
$R=p^{-v/d}$. On integer polynomials take the norm
$\max_j |a_j|_pR^j$, with $|p|_p=p^{-1}$ and zero
coefficients of norm zero. In products both the norm and
the largest index attaining the norm can be read from the
factors. The norms multiply and the indices add, since
the product of the two last maximal terms is strictly
dominant at their combined index, and no higher index
can attain that norm.

Reverse the coefficients in $f,Q$ by multiplying
$f(1/U),Q(1/U)$ by $U^d,U^m$ respectively. The first
reversal divides the second over $\Z$. Some positive-index
term of the first has norm at least $R^d=p^{-v}$ by
primitivity, at least the norm of its constant term.
Its last maximizing index is therefore positive, and the
same holds for the second reversal.
All such nonzero terms have index at least $l$. Hence
$|a|_p\le R^l$, proving \eqref{eq:leadinggap} by taking
all $p\mid b$.

It follows that
\[
       \log b+\log B\le (d+1)\frac{\log\|Q\|_1}{l}
                     = o(1+\log H).
\]
But $H\le b(1+B)^d$, so $\log H$ stays bounded. Now
$\log b+\log B\to0$, and only finitely many $f$ are
possible. Choose one occurring infinitely often. It is
monic, all its roots have modulus at most one, and
\eqref{eq:shortvalue} gives $f(z)=0$. Every power of $z$
is then integral, of degree at most $L$, with all conjugates
in the unit disk. Its monic minimal polynomial has coefficient
sum at most $2^L$. Finiteness forces two powers to coincide,
so $z$ is a root of unity.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:finitefreq}]
Fix $w$ and the sequence for that prime. Abbreviate
$T=T_n$, $\eta=\eta_n$ and $L=\log T$. We first show
that every chosen $k$ satisfies
\begin{equation}\label{eq:linearapprox}
  t_{w,k}=\sum_{j=1}^D m_{k,j}a_{n,j}+O(e^{-L/2}),
   \qquad m_{k,j}\in\Z,\quad
                 \max_{k,j}|m_{k,j}|\le e^{o(L)} .
\end{equation}
Take $K=\lceil L^2/\eta^2\rceil$ and
\[
                 W(u)=\prod_{j=1}^D
                    \cos^{2K}(\pi[u,a_{n,j}]).
\]
The Fourier expansion of this product in the $D$
phases has nonnegative coefficients of sum one,
indices in $[-K,K]^D$, and constant coefficient at least
$(2K+1)^{-D}$ since each middle binomial coefficient
is maximal. The transform
\[
          \widehat\mu_T(\xi)=\int e^{2\pi i[u,\xi]}\,d\mu_T(u)
\]
is nonnegative as an absolute square. For $\xi\ne0$ it is
$\ll(T|\xi|)^{-2}$ by integrating in a coordinate of
modulus at least $|\xi|/\sqrt2$. Hence
$\int W\,d\mu_T\ge(2K+1)^{-D}$.

Whenever $\max_j\|[u,a_{n,j}]\|<\eta$ and the implication
holds, $c=\cos(2\pi[u,t_{w,k}])$ is nonnegative, so
\[
 c-\tfrac12\cos(4\pi[u,t_{w,k}])=\tfrac12+c(1-c)\ge\tfrac12 .
\]
Where the maximum is at least $\eta$ one has
$W(u)\le\exp(-\pi^2 K\eta^2)$ by integrating
$\tan x\ge x$ on $[0,\pi/2)$. The integral of $W$ times
the subtracted cosine is nonnegative by the same Fourier
expansion. Since $K=e^{o(L)}$ and the exceptional measure
is at most $e^{-\epsilon L}$, we obtain
\[
   \int W(u)\cos(2\pi[u,t_{w,k}])\,d\mu_T(u)
                      \ge \tfrac13(2K+1)^{-D}
\]
for all large $n$, uniformly for the chosen $k$.
The left side is a convex combination of transforms at
$\pm t_{w,k}+\sum_j m_j a_{n,j}$, with $|m_j|\le K$.
If every argument had modulus above $e^{-L/2}$ the
combination would be $O(e^{-L})$, impossible. This proves
\eqref{eq:linearapprox}.

Write $t_{w,k}=\alpha^k+\beta^k$ with $|\alpha|\ge1$.
Among consecutive chosen indices the total of the gaps
is at most $n$. Thus for
$H=\lceil 4/\delta\rceil$ at least $\delta n/2$ of
these gaps are at most $H$ for large $n$. Along a
subsequence one fixed gap $h\le H$ occurs at least
$\delta n/(2H)$ times in each block. If
$\alpha^h=\beta^h$, then
$\alpha^{2h}=d_w^h$ gives the required order bound at
once. Otherwise for all these pairs
\[
       \alpha^k=
          \frac{t_{w,k+h}-\beta^h t_{w,k}}{\alpha^h-\beta^h}.
\]
Use \eqref{eq:linearapprox} twice. This gives
\eqref{eq:rankpowers} for $z=\alpha$, $r=2D$,
$\Delta=\delta/(2H)$, $X=L/2$ and the comparison values
\[
       \frac{a_{n,j}}{\alpha^h-\beta^h},\qquad
       \frac{-\beta^h a_{n,j}}{\alpha^h-\beta^h}.
\]
The error constant may depend on $w,h$, which are fixed.
Lemma~\ref{lem:boundedrank} gives a root of unity of degree
bounded independently of $w$. The finite polynomial
argument at the end of that proof now bounds the order
uniformly. Finally $\beta=d_w/\alpha$ has bounded order
as well.
\end{proof}

For $\pi$ this criterion on any cofinite set of good places
may replace \eqref{eq:joint} in the equivalence of
Theorem~\ref{thm:joint}. One can also restrict
the comparison values. If the criterion
holds, the finite set of power traces is a set of sums
of two roots of unity, so a new list can be taken from
the traces of powers of the given primes. With a match,
Chebotarev even permits first traces at good primes.
The bounded frequency argument supplies no representation
of $G_F$ on its own.

\begin{corollary}\label{cor:samplefreq}
For each $n$ one can fix a list of $n^2$ frequencies
$|u|\le n$ independently of all the primes, traces and
comparison values, with the following property. In
Theorem~\ref{thm:finitefreq} with $T_n=n$ it suffices,
at each chosen $k$, to have \eqref{eq:finitefreq} on
this list with at most a proportion $n^{-\epsilon}$
of exceptions. Repeated frequencies are counted with
multiplicity.
\end{corollary}

\begin{proof}
For $n\ge2$ put $M=n^n$ and
$\mathcal P=M(\Z+i\Z)$. Replace the uniform square
distribution used to define $\mu_n$ by uniform measure
on the points of $M^{-1}(\Z+i\Z)$ in that square.
Let $\nu$ be the resulting difference distribution.
Its transform is nonnegative and $\mathcal P$-periodic,
with
\[
          \widehat\nu(\xi)
        \ll(n\operatorname{dist}(\xi,\mathcal P))^{-2}
                \qquad(\xi\notin\mathcal P).
\]
Indeed take a representative in $[-M/2,M/2]^2$
and sum a geometric series in a coordinate $x$ of
largest modulus, using
$|\sin(\pi x/M)|\ge2|x|/M$.

There is an empirical measure $\nu_*$ of $n^2$ points
of this difference distribution such that
\[
         \sup_\xi|\widehat{\nu_*}(\xi)-\widehat\nu(\xi)|
                          \ll n^{-1/8}.
\]
To see this choose the $n^2$ points independently. For a fixed $\xi$
the real and imaginary parts have exponentially small
tail probabilities. Indeed a centred summand $X$ satisfies
$|X|\le2$ and $\mathbb E e^{sX}\le e^{Cs^2}$ for
$|s|\le1$ by the Taylor formula. For the mean of the $n^2$ summands
apply the exponential bound with $s$ a sufficiently small
constant times $\pm n^{-1/8}$. The probability of an
absolute deviation above $n^{-1/8}$ is at most
$2e^{-c n^{7/4}}$. Take a grid of mesh at most $n^{-3}$
in the period square with $\exp(O(n\log n))$ points.
The union bound and the $O(n)$ Lipschitz bounds on
both transforms prove the claim for large $n$.
Fix any lists at the finitely many remaining $n$.

Apply the cosine argument with the empirical measure.
In each integral of $W$ or $W$ times a cosine we can
pass between the two measures with error $O(n^{-1/8})$,
since the Fourier coefficients have absolute sum at
most one. This error and the exceptional fraction are
negligible compared to $(2K+1)^{-D}=n^{-o(1)}$. We obtain
\eqref{eq:linearapprox} with error $O(n^{-1/2})$ modulo
$\mathcal P$. Reduce each $a_{n,j}$ to the period square,
which preserves its phases at all the frequencies used.
At any fixed prime $|t_{w,k}|\le e^{O_w(n)}<M$ eventually.
Thus the extra period has both integral coordinates in
the basis $M,iM$ bounded by $O(DK+1)$. Adjoin these two
generators to the reduced comparison list. This gives
\eqref{eq:linearapprox} as an ordinary complex approximation,
and the previous proof applies.
\end{proof}

\subsection{A concentration criterion for random sums}\label{ssec:powerconcentration}
\sectionopening{In this subsection, we express bounded orders in terms of the concentration of random sums. The uniform estimate in Lemma~\ref{lem:oneblock} permits the prime to vary from one block to the next.}

We next give a finite version of the polynomial argument.
The uniformity will allow a different prime for each block.

\begin{lemma}\label{lem:oneblock}
Fix $R\in\Z_{\ge1}$ and $0<\Delta\le1$. Write
\[
   L=\lceil4(R+1)/\Delta\rceil,\qquad C=2R+3,\qquad
   K=4096CL^7,\qquad A=8KL .
\]
Suppose $1\le |z|\le 2$. In an interval of $n$ consecutive
nonnegative integers suppose at least $\Delta n$ indices
satisfy
\[
   \left|z^k-\sum_{j=1}^R\frac{a_{k,j}}{b_k}v_j\right|
       \le 2n^{-3A/8},\qquad
    a_{k,j},b_k\in\Z,\quad |a_{k,j}|\le n^2,\quad
    1\le b_k\le n^2
\]
for a fixed list of complex numbers on this block.
For all sufficiently large $n$ depending only on $R,\Delta$,
some root of unity $\zeta$ of degree at most $L$ satisfies
\[
                  |z-\zeta|\le n^{-A/(3L^2)}.
\]
\end{lemma}
\begin{proof}
We give the constants to justify using one fixed power of
$n$. Follow the construction of Lemma~\ref{lem:boundedrank}
with the integer rows $(a_{k,j})_j$. In each dependence,
multiply the coefficient of a row by its $b_k$ to obtain a
dependence of the rational rows. The resulting coefficient
sum is at most $(R+1)R!\, n^{2R+2}\le n^C$ for large $n$.
Thus each polynomial $P$ or $Q$ constructed there has
value at $z$ of modulus at most $2n^{C-3A/8}\le n^{-A/3}$.
Shifting indices uses only $|z|\ge1$.

From the short relation we obtain a primitive irreducible
factor $f$ of degree $1\le d\le L$ with
\[
      |f(z)|\le n^{-A/(3L)},\qquad
      H=\|f\|_1\le n^C(2+n^C)^L\le n^{(2L+1)C}.
\]
For the second relation take
\[
           M=\left\lfloor\frac{K\log n}{1+\log H}\right\rfloor .
\]
For large $n$ this is at least $K/(2(2L+1)C)> 2L$
and at most $n$. Partitioning into lengths at most $M$
again gives a group adding no rank with last index
separated by at least $l\ge M/L$ from all earlier rows
used in the relation. Indeed there are at least
$\Delta M/2$ chosen indices in some interval, and even
the smallest of the $R+1$ groups has size at least
$\Delta M/(4(R+1))$. In the determinant estimate for
$f,Q$, the degree $m$ of $Q$ is at most $M$ and
$(2H)^m\le n^K$. Coprimality would therefore imply
\[
     1\le 2(m+d)2^d n^{K+CL-A/(3L)}=o(1).
\]
Hence $f$ divides $Q$ over $\Z$.

With $b,B$ denoting the positive leading coefficient and
the maximum of one and the root moduli of $f$, respectively,
the two gap bounds give
\[
  \log b\le d\,\frac{C\log n}{l},\qquad
  \log B\le\frac{C\log n}{l}
      \le\frac{2CL}{K}(1+\log H).
\]
Using $H\le b(2B)^d$ we get
\[
   \log H\le L\log 2+\frac{4CL^2}{K}(1+\log H)
   \qquad\Longrightarrow\qquad \log H\le L.
\]
Consequently $b=1$ and $\log B\le 1/(1024L^5)$.
No root of $f$ is zero, since otherwise $f(U)=U$.

We include the small conjugate bound needed here.
Choose a prime $4L^2<p\le32L^4$. For existence, put
$N=32L^4$. The exponent of a prime $q$ in $\binom N{N/2}$
is a sum of terms
$\lfloor N/q^j\rfloor-2\lfloor N/(2q^j)\rfloor\in\{0,1\}$
by counting multiples in factorials. Each prime therefore
contributes at most $N$. Primes up to $4L^2$ cannot suffice
since
\[
             \binom N{N/2}\ge2^N/(N+1)>N^{4L^2}
\]
(the last inequality follows from $\log_2 L\le L-1$).

Write the roots of $f$ as $\gamma_1,\ldots,\gamma_d$ and
$g(U)=\prod_i(U-\gamma_i^p)$. Symmetric polynomial
expansion gives $g\in\Z[U]$ and $g\equiv f\bmod p$ by
taking $p$th powers in characteristic $p$. The roots of $g$
are distinct. Otherwise the quotient of two different
$\gamma_i$ would have order $p$ but degree at most $d^2$.
A primitive $p$th root has degree $p-1$, since translating
$1+U+\cdots+U^{p-1}$ by one gives a monic polynomial
reducing to $U^{p-1}$ modulo $p$ with constant term $p$,
which admits no nontrivial monic integral factorization.

If $f,g$ have no common root, the absolute Vandermonde
determinant of the $2d$ roots of $fg$ is at least $p^d$.
Indeed the two within-set determinants have nonzero integral
squares and
\[
   \prod_i g(\gamma_i)
       =p^d\prod_i ((g-f)/p)(\gamma_i)
\]
is a nonzero integral multiple of $p^d$. On the other hand,
the product of the row norms bounds the absolute determinant
by orthogonalizing the rows. Thus
\[
       p^d\le (2d)^d B^{2dp(2d-1)}
              \le (2d)^d e^{d/8},
\]
a contradiction. Therefore $f\mid g$, so $f=g$. The
$p$th power map permutes the nonzero roots of $f$, making
each a root of unity. The product bound on $|f(z)|$ now
gives the assertion.
\end{proof}

We can dispense with the comparison values altogether.
For an interval of $n$ consecutive nonnegative powers take
a subset $I$ of size at least $\delta n$, where
$0<\delta\le1$. Let $\xi_k$, $k\in I$, be independent
Bernoulli variables, with probabilities $p_k$ of one. Fair
coins suffice below. More generally, for fixed $0<c\le1/4$
and $0\le\theta<1$ we allow
\[
                     p_k(1-p_k)\ge c n^{-\theta}.
\]

\begin{theorem}\label{thm:powerconcentration}
Keep the bounded determinant orders of
Theorem~\ref{thm:finitefreq}. Bounded finite order of all
the roots is equivalent to the following assertion.
For some integer $D\ge1$ and fixed $\delta,c,\theta$ as
above, at each prime $w$ there are arbitrarily large $n$
and choices as above such that
\begin{equation}\label{eq:poweratom}
 \sup_{a\in\C}
 \Pr\left(\left|\sum_{k\in I}\xi_k t_{w,k}-a\right|
                      \le n^{-A}\right)\ge n^{-D},
\end{equation}
where the exponent is that of Lemma~\ref{lem:oneblock}
for
\[
 r=\left\lfloor\frac{2D}{1-\theta}\right\rfloor+1,\quad
 H_0=\lceil 8/\delta\rceil,\quad R=2(r-1),\quad
 \Delta=\frac{\delta}{4H_0}.
\]
In the forward direction any interval works with radius
zero for large enough $D,n$, for every allowed choice
of $I$ and the probabilities. Thus one can also use radius
$e^{-(\log n)^2}$ in the equivalence.

More precisely, there is a finite set $\mathcal U$ of
roots of unity, depending only on $D,\delta,\theta$ and
the determinant order bound, with the following property.
For all sufficiently large $n$ depending only on
$D,\delta,c,\theta$, success in \emph{one} block forces
each root at $w$ to lie within $n^{-A/(4L^2)}$ of
$\mathcal U$, with $L$ as in Lemma~\ref{lem:oneblock}.
\end{theorem}

\begin{proof}
If all traces belong to a finite set of $m$ values,
then there are at most $(n+1)^m$ sums, by recording
the number of occurrences chosen at each value.
This proves necessity.

\smallskip\noindent\emph{The inverse estimate for one block.}
We use only the size and small ball condition on $I$
at this step. Write $t_k=t_{w,k}$, $T=n^A$.
Call a tuple of $r$ distinct indices separated if
\[
          \left|\sum_{i=1}^r l_i t_{k_i}\right|>T^{-1/2}
      \quad\text{for every } 0\ne l\in\Z^r,\quad
                              \|l\|_\infty\le n .
\]
We first bound the number of disjoint separated tuples.
For $S=\sum_{k\in I}\xi_k t_k$, independence gives
\[
  \left|\mathbb E e^{2\pi i[u,S]}\right|
        =\prod_{k\in I}|\phi_k([u,t_k])|,\qquad
  \phi_k(x)=1-p_k+p_k e^{2\pi i x}.
\]
The transform of $\mu_T$ is nonnegative everywhere
and bounded below by an absolute positive constant on
$|\xi|\le1/T$. Indeed in the absolute square defining
it the phases for one point of the square have absolute
angle at most $\pi\sqrt2/4<\pi/2$. Hence a ball of
mass at least $n^{-D}$ implies
\begin{equation}\label{eq:cosprod}
 n^{-D}\ll \mathbb E\widehat\mu_T(S-a)
     \le\int\prod_{k\in I}|\phi_k([u,t_k])|\,d\mu_T(u).
\end{equation}
The supremum is attained since the distribution has finite
support.

If there are $m\ge2$ disjoint separated tuples, keep
just their factors and apply H\"older with all exponents
$m$. For each tuple bound the $m$th powers above by
the $2b$th powers, $b=\lfloor m/2\rfloor$. Now
\[
    |\phi_k(x)|^{2b}=(1-4p_k(1-p_k)\sin^2(\pi x))^b
\]
has nonnegative Fourier coefficients of sum one supported
in $[-b,b]$, by expanding $\phi_k^b\overline{\phi_k}^b$.
Its constant coefficient is at most
\[
    \int_{-1/2}^{1/2} e^{-16b c n^{-\theta} x^2}\,dx
          \ll_c (n^\theta/m)^{1/2}.
\]
In the product of $r$ such expansions the terms with
at least one nonzero frequency contribute $O(T^{-1})$
together by separation and
$\widehat\mu_T(\xi)\ll(T|\xi|)^{-2}$. Thus
\[
      n^{-D}\ll_{r,c}(n^\theta/m)^{r/2}+T^{-1}.
\]
Since $A\ge D+1$, we have $m\ll_{r,c}n^{\theta+2D/r}=o(n)$.

Remove a maximal collection of disjoint separated tuples.
At least $\delta n/2$ indices remain for large $n$.
Among them choose a longest tuple satisfying the same
separation condition, now permitting any length including
zero. Its length $s$ is at most $r-1$, since any $r$
entries would also be separated. Write $v_1,\ldots,v_s$
for its traces. Adding any other trace violates separation,
and the coefficient of the added trace in the violating
relation must be nonzero. Thus for every remaining index
\begin{equation}\label{eq:almostprogression}
       t_k=\sum_{i=1}^s q_{k,i} v_i+O(T^{-1/2}),
         \qquad q_{k,i}\in\Q ,
\end{equation}
The $q_{k,i}$ in a given row have a \emph{common} positive
denominator at most $n$, with numerators of modulus at most
$n$, since one divides through by the single coefficient
of the added trace. The error has modulus at most $T^{-1/2}$.
The chosen indices themselves use coordinate vectors,
and one may pad the list by zeros to length $r-1$.

\smallskip\noindent\emph{Recovery of the two roots.}
Write $t_k=\alpha^k+\beta^k$, with $|\alpha|\ge1$ and
$\beta=d_w/\alpha$. If $|\alpha|\ge2$, discard the first
three nonnegative powers and take every fourth remaining
index of $I$ in order. There are at least $\delta n/8$ such
indices for large $n$. Their traces have moduli greater than
four and successive moduli grow by a factor at least four,
by the bounds $|\alpha|^k\pm|\alpha|^{-k}$.
The last differing term separates any two subset sums
by more than two. Conditional on all other choices, a
unit ball therefore has mass at most
$(1-cn^{-\theta})^{\delta n/8}=o(n^{-D})$, impossible
for large $n$.

Now $1\le|\alpha|<2$. Among the remaining indices in
\eqref{eq:almostprogression}, at least $\delta n/4$
consecutive gaps have size at most $H_0$, as their
total length is at most $n$. Some $h\le H_0$ therefore
occurs at least $\Delta n$ times.
If $|\alpha^h-\beta^h|<n^{-A/8}$, then
\[
        |\alpha^{2h}-d_w^h|\le2^h n^{-A/8}.
\]
Factoring shows that $\alpha$ lies within
$\sqrt{2}\,n^{-A/(16h)}$ of some $\zeta$ with
$\zeta^{2h}=d_w^h$. Otherwise
\[
        \alpha^k=\frac{t_{k+h}-\beta^h t_k}{\alpha^h-\beta^h}
\]
on the $\Delta n$ pairs gives the hypothesis of
Lemma~\ref{lem:oneblock}. Use the list
$v_i/(\alpha^h-\beta^h),-\beta^h v_i/(\alpha^h-\beta^h)$,
multiply the two row denominators to clear them and use
$|\beta|\le1$ for the error bound. We get a $\zeta$ of
degree at most $L$ within $n^{-A/(3L^2)}$ of $\alpha$.

Take $\mathcal U$ to contain the possible $\zeta$ in
both cases and all $d_w/\zeta$. This is a finite set
by the order bound on $d_w$ and the finite polynomial
argument of Lemma~\ref{lem:boundedrank}. Since $L^2>4H_0$
and $|\beta-d_w/\zeta|\le|\alpha-\zeta|$, we obtain
the asserted bound for the two roots in one block.
An unbounded sequence of successful blocks at a fixed
prime then puts its roots in $\mathcal U$.
\end{proof}

\begin{corollary}\label{cor:powerdensity}
Assume all hypotheses of Theorem~\ref{thm:compact},
including \eqref{eq:infty}. Fix $D,\delta,c,\theta$ and
the corresponding exponents as in
Theorem~\ref{thm:powerconcentration}. Let $E_N$ consist
of the good places where \eqref{eq:poweratom} succeeds
in some block of length $n\ge N$. If $\pi$ has no match,
then for all sufficiently large $N$
\[
     \overline{\mathcal M}_F(\mathbf 1_{E_N})
          \le\frac{4|\mathcal U|^2}{\pi} N^{-A/(4L^2)} .
\]
Consequently a match is equivalent to
$\lim_{N\to\infty}\overline{\mathcal M}_F(\mathbf 1_{E_N})>0$
for some fixed parameters. In this criterion both the
primes and their successful blocks may vary with $N$.
One may restrict throughout to places of residue degree one.
\end{corollary}
\begin{proof}
A match gives the full density assertion for $D$ large
enough by counting subset sums. In its absence
Theorem~\ref{thm:compact} gives a mixture of probabilities
on lines, each with density at most $1/\pi$ in arclength.
The traces on $E_N$ are contained in disks of radius
$2N^{-A/(4L^2)}$ centered at the at most $|\mathcal U|^2$
sums of two elements of $\mathcal U$, by the uniform
one-block assertion. A line cuts a disk in length at most
its diameter. To apply \eqref{eq:distribution}, majorize
the indicator of the union by continuous functions equal
to one there and decreasing linearly to zero within distance
$\epsilon$, and let $\epsilon$ tend to zero.
Higher residue degrees contribute a bounded sum as
$s\downarrow1$, by comparison with $[F:\Q]\sum_p p^{-2}$.
\end{proof}

\subsection{A determinant with one inserted entry}
\label{ssec:insertedentry}
\sectionopening{In this subsection, we control translate rank by varying one matrix entry. Lemma~\ref{lem:inserted} produces a class function of bounded rank for use on each finite group separately.}

We give another construction. Here the finite groups may change
with the range of primes. No upper bound for their orders is
required. The passage to one fixed quotient will use only
subextensions of bounded degree. We first give the matrix
calculation that permits one to work with individual Frobenius
classes even when their sizes vary greatly.

Let $H$ be a finite group and $t$ a class function on $H$.
Use independent uniform variables on $H$ in all the expectations
below. Put $K(x,y)=t(x^{-1}y)$ and for $r\ge1$ put
\[
 D_r=\mathbb E\left|\det(K(x_i,y_j))_{1\le i,j\le r}\right|^2 .
\]
Suppose $D_r>0$. For $b\in\C$ and $g\in H$ put
\begin{equation}\label{eq:inserted}
  E_r(g,b)^2=\frac1{D_r}\,
  \mathbb E\left|
  \det\begin{pmatrix}
   b & (t(y_j))_{j=1}^r\\
   (t(x_i^{-1}g))_{i=1}^r & (K(x_i,y_j))_{1\le i,j\le r}
  \end{pmatrix}\right|^2 ,
  \qquad E_r(g,b)\ge0 .
\end{equation}
Thus only the corner contains $b$. Simultaneous
conjugation of all the variables makes $E_r(g,b)$ independent of
the representative of the class of $g$.

\begin{lemma}\label{lem:inserted}
Fix a nonempty finite set $\Sigma\subset\C$ and an integer $r\ge1$.
Suppose $t(H)\subseteq\Sigma$ and $D_r>0$. There is a
class function $T:H\to\Sigma$ of translate rank at
most $r$ such that
\[
                   |b-T(g)|\ll_{r,\Sigma} E_r(g,b)
                  \qquad(g\in H,\ b\in\C).
\]
It factors through a quotient of order at most $|\Sigma|^r$.
\end{lemma}

\begin{proof}
Write $c_R$ for the coefficients of $t$ as in
Lemma~\ref{lem:translate}. In each unitary model $R$ of dimension
$d=d_R$, multiply $R(x)$ on the left by the fixed unitary
matrix $U=(d^{-1/2}e^{2\pi i jk/d})_{0\le j,k<d}$.
Take the entries of $\sqrt d\,\overline{UR(x)}$ as functions
$u_i(x)$, with $i$ running over the $d^2$ indices for $R$.
The geometric sum proves unitarity of $U$, so this is still an
orthonormal basis as $R$ varies. With $z_i=c_R/d$ and
$\lambda_i=|z_i|^2$ on this block,
\[
 K(x,y)=\sum_i z_i u_i(x)\overline{u_i(y)},\qquad
 |u_i(1)|=1,\qquad\sum_{i\text{ in }R}|u_i(g)|^2=d^2 .
\]
Let $e_j$ be the elementary symmetric function of degree $j$
in the $\lambda_i$, with $e_0=1$, and use $e_j^{(i)}$ for the
same function omitting index $i$. Write $z_A=\prod_{i\in A}z_i$
and $\lambda_A=|z_A|^2$.

For an $r$-element set $A$ let $U_A(x)$ be the determinant
of the $r$ rows of evaluations at $x_1,\ldots,x_r$ and columns
from $A$, in a fixed order. These determinants are orthogonal
with squared norm $r!$ by the permutation expansion and
orthogonality in each variable. Multilinearity gives
\[
 \det(K(x_i,y_j))_{i,j=1}^r
      =\sum_{|A|=r} z_A U_A(x)\overline{U_A(y)},\qquad
                      D_r=(r!)^2 e_r.
\]
Indeed repeated columns vanish and permuting the chosen indices
gives the determinant in the other variables.

First take $b=t(g)$ in the enlarged determinant. Use the same
expansion with $r+1$ and expand the two determinants for each
index set $J$ along the respective rows at $1,g$. For general
$b$ add $(b-t(g))$ times the original determinant. The
coefficient of $U_A(x)\overline{U_A(y)}$ is therefore
\[
      z_A\left(b-\sum_{i\in A}z_i u_i(1)\overline{u_i(g)}\right).
\]
For distinct $A,B$ the only possible term has $J=A\cup B$
of size $r+1$, contributing
$\pm z_J u_i(1)\overline{u_j(g)}$ for
$\{i\}=J\setminus A$, $\{j\}=J\setminus B$. There is no
cancellation between different $J$ in this coefficient.

Dividing the squared norm by $D_r$, the diagonal terms are an
average of squares with weights $\lambda_A/e_r$. They dominate
the squared modulus of the average. Index $i$ occurs with
probability $p_i=\lambda_i e_{r-1}^{(i)}/e_r$, constant on
each block, say $p_R$. Thus that average is $b-h(g)$ with
$h=\sum_R p_R c_R\chi_R$. The off-diagonal terms contribute
\[
 \frac1{e_r}\sum_{|J|=r+1}\lambda_J
          \sum_{\substack{i,j\in J\\i\ne j}}|u_j(g)|^2
  =\frac r{e_r}\sum_j\lambda_j e_r^{(j)}|u_j(g)|^2
  =\frac{r(r+1)e_{r+1}}{e_r}.
\]
For the last equality $\lambda_j e_r^{(j)}$ is constant on a
block, where $|u_j(g)|^2$ averages to one. Hence, writing
$\alpha^2=(r+1)e_{r+1}/e_r$, we have
\begin{equation}\label{eq:pinbound}
          E_r(g,b)^2\ge |b-h(g)|^2+r\alpha^2 .
\end{equation}

Order the $\lambda_i$ decreasingly, inserting zeros at the end
if necessary. Then
\[
 \sum_{i>r}\lambda_i\le \sum_i(1-p_i)\lambda_i
    =\alpha^2,\qquad \sum_i p_i=r .
\]
Indeed deleting any $r$ indices leaves at least the left side,
and averaging the remaining weight counts each set of size $r+1$
exactly $r+1$ times. Keep in $t_0$ just the blocks of $t$
with $\lambda_i>\lambda_{r+1}$. This gives rank at most $r$
and
\[
 \|t-t_0\|_2^2\le (r+1)\alpha^2,\qquad
                \|h-t_0\|_\infty\le 2r\alpha .
\]
For the first estimate the extra discarded indices each contribute
at most $\lambda_{r+1}\le\alpha^2$. For the second, use
$|\chi_R|\le d_R$. The discarded part of $h$ contributes at most
$\sum_{\rm discarded}p_i\sqrt{\lambda_i}\le r\alpha$. Each
retained index contributes at most
$(1-p_i)\sqrt{\lambda_i}\le\alpha$ by the preceding sum.

To round $t_0$ uniformly, on any translation invariant subspace
of dimension $k$ one has $\|f\|_\infty\le\sqrt k\|f\|_2$.
Indeed the sum of squared moduli of an orthonormal basis at a
point is basis independent, hence constant by translation,
and its average is $k$. In particular $t_0$ is bounded by
$\sqrt r\max_{z\in\Sigma}|z|$. Put $P(Z)=\prod_{z\in\Sigma}(Z-z)$.
Since $P(t)=0$, factoring differences of powers shows
$\|P(t_0)\|_2\ll_{r,\Sigma}\alpha$. All translates of $P(t_0)$
are in the span of products of $|\Sigma|$ factors from the
translate space of $t_0$ enlarged by constants. Its dimension
is at most $(r+1)^{|\Sigma|}$. Consequently
$\|P(t_0)\|_\infty\ll_{r,\Sigma}\alpha$. At a nearest root all
other factors have modulus at least half the minimum spacing
between distinct roots. For a singleton the empty product is
one. We obtain a nearest-value class function $T:H\to\Sigma$
satisfying
\[
              \|T-t_0\|_\infty\ll_{r,\Sigma}\alpha .
\]
Take a fixed order to resolve any ties. The trace estimate
follows at once from \eqref{eq:pinbound}.

Every minor of size $r+1$ for $T$ has modulus
$O_{r,\Sigma}(\alpha)$ by comparison with $t_0$ and expansion
of the determinant. The minors take values in a fixed finite
set. Thus for $\alpha$ smaller than a fixed positive threshold
depending only on $r,\Sigma$ they all vanish. For $\alpha$ above
or at this threshold take any constant value in $\Sigma$ as $T$.
Then $\|h\|_\infty\le r\max_{z\in\Sigma}|z|$ by the formula for
$h$, since $\sum_i p_i=r$ and $|c_R|\le\|t\|_2$. Hence
\eqref{eq:pinbound} still implies the asserted estimate.
Finally the distinct rows of the
translate matrix are determined by at most $r$ independent
columns, so there are at most $|\Sigma|^r$ of them. The stabilizer
of $T$ under left translation has this index bound. It is
normal because $T$ is central, as conjugating a left period
again gives a left period. This proves the quotient assertion.
\end{proof}

\subsection{Comparison on overlapping ranges of primes}
\label{ssec:overlapranges}
\sectionopening{In this subsection, we compare the finite quotients on successive intervals. Theorem~\ref{thm:windows} gives the conditions under which this yields a single Artin match.}

For $X=2^j$ let $W_j$ consist of the good degree-one primes of
$\pi$ with $X<q_v\le4X$. We may omit a fixed finite set throughout.

\begin{theorem}\label{thm:windows}
A cuspidal $\pi$ as in Section~\ref{sec:targets} has an Artin
match if and only if there are a fixed nonempty finite
$\Sigma\subset\C$ and the following data for all sufficiently
large $j$.
\begin{itemize}
\item Take a finite Galois extension $E_j/F$ of group $H_j$, a
class function $t_j:H_j\to\Sigma$ and $1\le r_j\le15$ with
$D_{r_j}>0$. Compute \eqref{eq:inserted} with these choices.
For $B_j\subset W_j$ containing the primes ramified in $E_j$,
require
\begin{equation}\label{eq:pincount}
 \sum_{v\in B_j}(1+|b_v|)
     +\sum_{v\in W_j\setminus B_j}
                E_{r_j}(\Frob_v,b_v)\le A\sqrt X/\log X ,
\end{equation}
with a constant $A$ independent of $j$.
\item For any Galois subextensions $K\subset E_j$ and
$K'\subset E_{j+1}$ of degrees over $F$ at most
$|\Sigma|^{r_j}$ and $|\Sigma|^{r_{j+1}}$ respectively, every
conjugacy class of $\Gal(KK'/F)$ occurs on at least
$c_j\sqrt X/\log X$ primes unramified there in
$W_j\cap W_{j+1}$, with $c_j\to\infty$ independent of $K,K'$.
\end{itemize}
If all the nonzero differences $|b_v-s|$ for $s\in\Sigma$ have
a uniform positive lower bound, we can replace the summands $E_{r_j}$ by their squares.
This applies in particular after \eqref{eq:joint}. We may
also require $r_j=4$ throughout in either equivalence.
\end{theorem}
\begin{proof}
For necessity take the image of a match, its character, and
$r_j=4$ for all $j$. Use Lemma~\ref{lem:translate} for the
rank, which makes $D_4>0$ and the enlarged determinant zero
when $b_v$ is the value of the character at $\Frob_v$. There are only finitely
many exceptions. The overlap condition for this fixed field
follows from the prime count below.

For sufficiency apply Lemma~\ref{lem:inserted}. We obtain $T_j$ factoring
through a field $K_j$ of the indicated degree and satisfying
\[
  \sum_{v\in W_j\setminus B_j}
         |b_v-T_j(\Frob_v)|\ll \sqrt X/\log X .
\]
In the squared version first obtain the sum of squares and
use $|z|\ll |z|^2$ for the differences by the assumed separation.
All implied constants are uniform since the ranks are bounded.

Inflate $T_j,T_{j+1}$ to $\Gal(K_jK_{j+1}/F)$. If they
differ on a class, their difference there has modulus bounded
below by a positive constant depending only on $\Sigma$. For a
singleton they cannot differ. Removing both discarded sets from
the overlap removes only $O(\sqrt X/\log X)$ primes. Summing the
triangle inequality on the remaining primes of the class
contradicts the two bounds as $c_j\to\infty$. Thus the inflated
functions agree identically for every sufficiently large $j$.

We now have one fixed finite Galois quotient and class function
$T$ on it, obtained by fixing any such late $j$ and viewing
the equality on $G_F$. At primes unramified in the fixed field
and in a later $E_i$, the same Frobenius lift computes both
functions. At the discarded primes the first sum of
\eqref{eq:pincount} covers the error, since $T$ is bounded.
Consequently, summing the estimates on the disjoint dyadic
halves gives
\[
         \sum_{\substack{f_v=1\\q_v\le Y}}|b_v-T(\Frob_v)|
                         \ll\sqrt Y/\log Y .
\]
Indeed the dyadic bounds form a geometrically decreasing tail
when counted back from the last term, apart from a fixed
initial segment. By partial summation this gives
\eqref{eq:weighted}. Theorem~\ref{thm:cyclic} and the proof of
Theorem~\ref{thm:rank}, which after the cyclic comparison uses
only the rank bound, give the match.
\end{proof}

Here is a sufficient arithmetic condition for the overlap.
There is an absolute constant $\epsilon>0$ such that it suffices
to have, uniformly for just the fields $K,K'$ in the theorem,
\begin{equation}\label{eq:tinycompositum}
                   |\operatorname{disc}(KK')|\le X^\epsilon
\end{equation}
for all sufficiently large $j$. To see this, write $L=KK'$,
$n=[L:\Q]$, $D=|\operatorname{disc}L|$, $u=2X$. The degrees $n$
are bounded by a constant depending only on $F,\Sigma$.
For $L\ne\Q$ use \cite[(1.4) and Theorem 1.1, pp.~1--2]{TZ}.
The count up to $x=u,2u$ for a class $C$ is
\[
 \frac{|C|}{[L:F]}M(x)
 \left(1+O\left(e^{-c\log x/\log(Dn^n)}
                +e^{-\sqrt{c\log x/n}}\right)\right),
 \qquad M(x)=\operatorname{Li}(x)-
                 \theta\operatorname{Li}(x^\beta).
\]
Here $c>0$ is absolute, $\theta=0$ in the absence of an
exceptional zero, when the last term in $M$ is omitted, and
$\theta=\pm1$ otherwise. The theorem requires
$x\ge(Dn^n)^{c'}$ for an absolute $c'>0$. By choosing
$\epsilon$ small enough and then $j$ sufficiently large we
satisfy this condition and can make the relative errors less
than $1/100$.

For $\theta=1$ the possible exceptional zero $1/2\le\beta<1$
gives
\[
 M(2u)-M(u)=\int_u^{2u}\frac{1-x^{\beta-1}}{\log x}\,dx
       \ge\frac{u(1-u^{\beta-1})}{\log(2u)} .
\]
On the other hand $M(2u)\le
4u(1-(2u)^{\beta-1})/\log(2u)$ by integration between $(2u)^\beta$
and $2u$. The factor $1-(2u)^{\beta-1}$ is at most
$2(1-u^{\beta-1})$ since $2u\le u^2$. Thus the relative errors
remain harmless after subtraction. By (1.4) of that reference,
\[
  1-u^{\beta-1}\gg1-\beta
       \gg (n^n\log D+D^{1/n})^{-1}\gg_{F,\Sigma} X^{-\epsilon}.
\]
The first bound follows already from $u\ge 2$ and concavity of
$1-2^{-z}$ on $[0,1]$. For $\theta=0,-1$ the increment is at
least $u/\log(2u)$ while $M(2u)\le 8u/\log(2u)$ for large $u$,
by integration of $1/\log x$. The relative errors are again
small enough. For $L=\Q$ apply the fixed-field estimate to
$\Q(i)/\Q$ and retain just the split primes. In all cases
we have $\gg_{F,\Sigma}X^{1-\epsilon}/\log X$ primes before
discarding $O_F(\sqrt X)$ primes of higher degree and a fixed
finite set. Taking $\epsilon<1/2$ proves the required assertion.

\paragraph{Why one cannot simply discard the overlap hypothesis.}
Here is an example with abstract prime data. Over $\Q$ start with a
fixed irreducible degree-two Artin representation $V$ of
solvable image, for example the representation of $\Gal(H/\Q)\simeq S_3$, where $H$ is
the Hilbert class field of $\Q(\sqrt{-23})$, induced from a nontrivial
character of $\Gal(H/\Q(\sqrt{-23}))$. Outside a finite set including $2$
multiply both Frobenius roots at $p$ by
\[
                         s_p=(-1)^{\lfloor\log_2 p\rfloor}.
\]
The determinant is unchanged. On any one finite range of primes these
data are realized by $V\otimes\psi$ for some quadratic or
trivial character $\psi$. Indeed choose a positive integer
that is a nonzero square or a nonsquare modulo every prime in
the range according to $s_p$, by the Chinese remainder theorem.
Adjoin its square root. The signs of Frobenius are as prescribed
since the primes are odd and the two roots remain distinct in
the residue field of the extension. The twist is irreducible
and all its possible traces belong to one fixed finite set.
Thus \eqref{eq:pincount} holds with zero error and $r_j=4$.

The data also satisfy \eqref{eq:joint}. For the direct product of
the image of $V$ and the two signs use the representation
$(g,s)\mapsto s g$. Each class with either sign is realized
within bounded logarithmic distance of every sufficiently large
logarithmic argument. Indeed every two consecutive sufficiently
late full dyadic intervals contain each original class in each
interval by the fixed-field count just proved, and have opposite
signs. For each of the two translated intervals in
\eqref{eq:joint}, use the corresponding class in this direct
product, exactly as in the Cayley--Hamilton calculation in
Theorem~\ref{thm:joint}. A constant width of $3\log2$ suffices.
On the other hand for any proposed fixed finite Galois
quotient, primes split in both that quotient and the field of
$V$ have traces $2$ and $-2$ on alternating dyadic intervals.
Neither set of signs can be discarded at the square-root
scale. Hence no fixed quotient works. The example does not
assert that the changing signs are automorphic.

\paperpart{Descent and analytic criteria}\label{part:descent}
\section{From a correlation to equality of local factors}\label{sec:reflection}
\sectionopening{In this section, we prove that under the positive correlation hypothesis \eqref{eq:plus}, a match is equivalent to the averaged reflection condition $(\mathcal R)$ (Theorem~\ref{thm:mirror}). Without positivity we obtain the three alternatives of Theorem~\ref{thm:sign} under $(\mathcal R)$.}

This section reconstructs a second route suggested in the formalization \cite{CT}
(credited only as a source of the idea). Its starting point is a
correlation with a character of small degree. The analytical
argument compares two ways of removing Euler factors, before and
after reflection of twisted sums. We give a finite version, keeping
only the places above one rational prime at a time. On the Galois
side we specify an averaged estimate which remains a hypothesis.
It is an estimate on Dirichlet polynomials and makes sense without
any continuation theorem for a mixed product.

\subsection{Class averages and the degree bound}
\label{ssec:classaverage}
\sectionopening{In this subsection, we compare the class average $J_H$ with two thresholds. A match through $H$ gives the limit $1/2$, while a limit superior above $1/3$ yields a degree-two candidate with upper real correlation greater than $2/3$ (Proposition~\ref{prop:gain}).}

Let $H$ be a fixed finite Galois quotient of $G_F$. In this
section $\pi$ is cuspidal of type \eqref{eq:infty}.
For a class $C_v$ of good Frobenius elements put
\[
 w_v=q_v^{-\sigma}/L_\sigma,\qquad
 P_\sigma(g)=|H|\sum_{f_v=1}w_v b_v\,
                   \frac{\mathbf1_{C_v}(g)}{|C_v|},
 \qquad
 a_R(\sigma)=\langle P_\sigma,\chi_R\rangle .
\]
As in Lemma~\ref{lem:means} omit finitely many primes throughout.
Use the convolution
\[
 f*g(z)=|H|^{-1}\sum_x f(x)g(x^{-1}z).
\]
The scalar we use is
\[
               J_H(\sigma)=
       \Re\langle P_\sigma*P_\sigma,P_\sigma\rangle .
\]
It can be computed on triples of primes by multiplying
$|H|\Re(b_u b_v\bar b_w)w_u w_v w_w$ by the probability that
three independent uniform choices in $C_u,C_v,C_w$ have the
product of the first two equal to the third, and summing.

\begin{proposition}\label{prop:gain}
If there is a match through $H$, then $J_H(\sigma)\to1/2$.
Conversely if
\begin{equation}\label{eq:gain}
                 \limsup_{\sigma\downarrow1} J_H(\sigma)>1/3 ,
\end{equation}
some irreducible $R$ of $H$ of degree two satisfies
$\limsup_{\sigma\downarrow1}\Re a_R(\sigma)>2/3$.
If such an $R$ has a cuspidal partner, $\pi$ is that partner.
\end{proposition}
\begin{proof}
The higher-degree places have zero weight in the limit by
$\sum_{f_v>1}q_v^{-1}<\infty$. Their contribution to the first
trace mean is negligible by Cauchy--Schwarz. By
Lemma~\ref{lem:means} and Cauchy--Schwarz on each class,
\[
 \sum_R|a_R(\sigma)|^2=\|P_\sigma\|_2^2
 \le\max_C\left(\frac{|H|}{|C|}
         \sum_{C_v=C,\ f_v=1} w_v\right)
                  \sum_{f_v=1}w_v|b_v|^2\le 1+o(1).
\]
The linear terms tend to zero by reciprocity and the twisted
first mean. By the matrix orthogonality proved in
Lemma~\ref{lem:translate}, $\chi_R*\chi_S$ is zero for
$R\ne S$ and is $\chi_R/d_R$ for $R=S$. Consequently
\[
 \|P_\sigma*P_\sigma\|_2^2=\sum_R\frac{|a_R|^4}{d_R^2},
       \qquad
 J_H(\sigma)=\sum_R |a_R|^2\frac{\Re a_R}{d_R}.
\]

The quantity $J_H$ determines the sign of the correlation. Indeed its terms of degree
at least three have $\Re a_R/d_R\le 1/3+o(1)$, so
\eqref{eq:gain} forces the stated degree-two correlation since
there are only finitely many $R$. For a match, $P_\sigma$
converges to its character by Chebotarev, giving $1/2$. Conversely
if the chosen $R$ has a cuspidal partner, the pairing with
$\pi$ is zero or one according as the representations differ or
agree. This uses the calculation in Proposition~\ref{prop:two},
with higher powers still summable at one since the partner
has roots of modulus one and the exponent of $\pi$ is below
$1/2$. Thus the positive correlation forces agreement.
\end{proof}

In particular \eqref{eq:gain} alone is a criterion over fields
for quotients $H$ all of whose degree-two irreducibles have cuspidal
partners, for instance $H$ solvable, or $F$ totally real with every such $R$ totally odd
(Theorem~\ref{thm:odd}, via \cite[Theorem 0.3]{PS}), or, for $F=\Q$ or
$F$ imaginary quadratic, by Theorem~\ref{thm:oneplace}.
We next give a route avoiding that reverse implication as a
hypothesis.

\subsection{Sharp prime intervals and boundary residues}
\label{ssec:residue}
\sectionopening{In this subsection, we relate correlation on sharp prime intervals to boundary residues in Proposition~\ref{prop:sharpres}.}

A second way to determine the sign uses primes in fixed
logarithmic intervals. We give the analysis in full, since
orthogonality here depends on the averaging procedure.
For data $g_v$ at the good degree-one primes use the measure
and averages
\[
 \mu_g=\sum_{f_v=1}\frac{\log q_v}{q_v}g_v\,\delta_{\log q_v},
 \quad M_{P,h}(g)=h^{-1}\mu_g([P,P+h)),\qquad
 D_g(z)=\int e^{-zx}\,d\mu_g(x).
\]
Here $P$ is real, $h>0$ is fixed, and we use $\Re z>0$.
Write $q^{i\tau}$ for the sequence $v\mapsto q_v^{i\tau}$.

\begin{proposition}\label{prop:sharpres}
Let $t_v$ be bounded with $M_{P,h}(|t|^2)\to1$ as
$P\to\infty$ for every $h>0$. Suppose that at every real
$\tau$ there is an integer $n_\tau$ such that
\begin{equation}\label{eq:rescond}
             D_{t\bar b}(z)-\frac{n_\tau}{z-i\tau}
\end{equation}
has a finite unrestricted limit from the open right half-plane at
$i\tau$. Then exactly one of the following holds.
\begin{enumerate}
\item All $n_\tau=0$ and $M_{P,h}(t\bar b)\to0$ for every $h$.
\item There is just one nonzero $n_\tau=\epsilon\in\{1,-1\}$.
For every $h$,
\begin{equation}\label{eq:reswindow}
 M_{P,h}(|t-\epsilon q^{i\tau} b|^2)\longrightarrow0,\qquad
 M_{P,h}(t\bar b)=
  \epsilon e^{i\tau P}\frac1h\int_0^h e^{i\tau x}\,dx+o(1).
\end{equation}
\end{enumerate}
If $t_v$ is the trace of an irreducible two-dimensional
Artin representation, the hypothesis on $|t|^2$ holds
automatically. In the second alternative one necessarily
has $\tau=0$, and the determinant of the representation
agrees with $\omega$.
\end{proposition}

\begin{proof}
\noindent\emph{The two positive measures.}
For $g=1,|b|^2$, $D_g(z)-1/z$ extends holomorphically
across the entire imaginary axis. Use the negative
logarithmic derivatives of $\zeta_F$ and of
$L(s,\pi\times\widetilde\pi)$ at $s=1+z$ as in
Lemma~\ref{lem:means}. The higher powers and the places
of degree at least two contribute series absolutely
convergent locally in $\Re s>1/2+2\theta$ since the extra
logarithm can be absorbed by an arbitrarily small power.
Bad factors are harmless near the line. The central
character has finite order, so the cuspidal representation
is normalized to be trivial on positive central dilations.
Hence the pole statement in \cite[Theorem 3.1, p.~6]{Thorner}
applies, with a simple pole at one as in Lemma~\ref{lem:means}.
One can also verify nonvanishing away from one directly.
For either negative logarithmic derivative the combination of its
real parts at $\sigma,\sigma+iy,\sigma+2iy$ with weights
$3,4,1$ is bounded below for $\sigma\downarrow1$.
This follows from the nonnegative good coefficients and
$3+4\cos x+\cos(2x)=2(1+\cos x)^2$. A zero at $1+iy$,
$y\ne0$, would give a coefficient at most $3-4$ of
$(\sigma-1)^{-1}$, since no pole occurs at $1+2iy$.

\paragraph{Passing to intervals.}
We give the requisite Tauberian argument, also for the
complex cross term. Let $\mu=\mu_1+\mu_{|b|^2}$.
Positivity and its Laplace transform at $1/X$ show
$\mu([0,X])=O(1+X)$ for $X\ge1$. Suppose $\nu$ is a
complex measure supported on $[0,\infty)$ dominated in
variation by a constant times $\mu+dx$ there, and its
Laplace transform has a finite limit from the right at
each point of the imaginary axis. These limits define
a continuous extension, by approximating boundary values
by nearby interior values. For every function
\[
 k(y)=\int_{-T}^T e^{ity}w(t)\,dt,\qquad
 w\ \text{continuous},\qquad k(y)\ll(1+|y|)^{-4},
\]
we have $\int k(x-P)\,d\nu(x)\to0$. Indeed insert first
$e^{-\sigma x}$ with $\sigma>0$, interchange the integrals,
and let $\sigma\downarrow0$. The left side converges for
fixed $P$ by the growth bound, and on the right the Laplace
transforms at $\sigma-it$ converge uniformly for
$|t|\le T$. The integral of the resulting continuous
function against $e^{-itP}$ tends to zero by uniform
approximation by step functions.

Apply this first with $\nu=\mu-2\,dx$ on $[0,\infty)$
and $k(y)=c(\sin y/y)^4$ continued at zero, where $c>0$
normalizes its integral to one. Its representation follows
by multiplying four integrals over $[-1,1]$, with continuous
weight given by convolution. Since $k$ is positive on
$[-1,1]$, this gives a uniform bound for the mass of $\mu$
on all unit intervals. We may now pair any such $\nu$ with
every continuous compactly supported function $\phi$.
In fact $\phi*k_L$ with $k_L(y)=Lk(Ly)$ has the displayed
representation by Fubini and converges uniformly to $\phi$
by uniform continuity and the vanishing tails of $k$.
Outside a fixed neighborhood of the support and at large
$|y|$ the bound is $O_\phi(L^{-3}|y|^{-4})$. Thus the
integrated approximation error tends to zero uniformly in
$P$ by the unit interval bound. Applying the conclusion to
$\mu_g-dx$, $g=1,|b|^2$, and squeezing an interval between
continuous upper and lower cutoffs gives $M_{P,h}(g)\to1$.
Consequently any of the complex measures $\nu$ above
also has $\nu([P,P+h))\to0$. The cutoff errors are bounded
by the masses of $\mu+dx$ in intervals around the two
endpoints, whose limiting sizes are arbitrarily small.
These proofs also permit a continuous weight in $x-P$
on the interval. In particular
\[
  M_{P,h}(|b|^2 q^{iy})=
    e^{iyP}\frac1h\int_0^h e^{iyx}\,dx+o(1).
\]
For $y\ne0$ the leading term need not have a limit.

\paragraph{The residue pairing.}
Use the positive weighted sums
\[
          (u,v)_\sigma=\sigma D_{u\bar v}(\sigma)
                       \qquad(\sigma>0).
\]
The limits on the vectors $q^{i\tau} b$ are orthonormal,
by the pole calculation for $D_{|b|^2}$. Also
$(t,t)_\sigma\to1$, since summing the unit interval means
gives $\mu_{|t|^2}([0,X])=X+o(X)$ and integration by parts
then gives the assertion. For any finite set of frequencies
$T$ expand the squared norm of
$t-\sum_{\tau\in T} n_\tau q^{i\tau}b$ and pass to the
limit using \eqref{eq:rescond}. This gives
$\sum_{\tau\in T}|n_\tau|^2\le1$, hence the asserted
restriction on the integers. If all are zero apply the
interval argument to $\mu_{t\bar b}$, dominated in
variation by a multiple of $\mu$. Otherwise apply it to
$\mu_{t\bar b q^{-i\tau}}-\epsilon\,dx$ on $[0,\infty)$.
Expanding the indicated square proves the first part of
\eqref{eq:reswindow}. Cauchy--Schwarz and the weighted
interval formula for $|b|^2$ give the second.

\paragraph{Finite image.}
Suppose $t_v=\tr R(\Frob_v)$ for such an $R$. Take the
finite extension cut out jointly by $R$ and $\omega$,
using reciprocity, and denote its Galois group by $G$.
For each conjugacy class $C$ the measure $\mu_{\mathbf1_C}$
has limiting mass $h|C|/|G|$ on the intervals. This is
partial summation of \cite[Theorem 1.1, p.~2]{TZ} over
$[e^P,e^{P+h})$ for this fixed nontrivial extension.
The counting error $o(X/\log X)$ at $X$ contributes
$o(1)$ there, and primes of higher degree contribute
$O_h((1+P)e^{-P/2})$. Subdivision permits continuous
weights as above. Character orthogonality gives the
claimed mean square of $t$.

Unitarity gives $b_v=d_v\bar b_v$ with
$d_v=\omega_v(\varpi_v)$, since the trace of the inverse
is both $\bar b_v$ and $b_v/d_v$. Thus
\[
 |t_v-d_v q_v^{2i\tau}\bar t_v|
                   \le 2|t_v-\epsilon q_v^{i\tau} b_v|.
\]
On the identity class $t_v=2$ and $d_v=1$. For $\tau\ne0$
the lower limit of the mean square on the left, even
keeping only this class, is at least
\[
         \frac{8}{|G|}\left(1-
                    \left|\frac{\sin(\tau h)}{\tau h}\right|\right)>0 .
\]
This contradicts \eqref{eq:reswindow}. With $\tau=0$ the
same inequality gives $t=d\bar t$ on all classes.
Since $t=(\det R)\bar t$, the character $d/\det R$ fixes
$t$ by multiplication. It is trivial on every
element mapping to a scalar, hence factors through the
projective image. In the nonsolvable case this is $A_5$
by Lemma~\ref{lem:classification}, so the character is
trivial. In the solvable case $R$ has a partner by
Langlands--Tunnell as used in Section~\ref{sec:split}.
Indeed whenever a partner exists, Rankin--Selberg gives
$n_0=1$ if it equals $\pi$ and $n_0=0$ otherwise. To see
this use the negative logarithmic derivative of the product
of the partner with $\widetilde\pi$ at $1+\sigma$,
as in Proposition~\ref{prop:two}. Higher powers and
higher degrees are summable as above, the first trace is
$t\bar b$, and the pole criterion and nonvanishing at one
apply. In our second alternative this forces equality,
$\epsilon=1$, and agreement of determinants.
\end{proof}

For comparison, a trace $t$ of a one-dimensional Artin
representation has $M_{P,h}(t\bar b)\to0$ for every $h$.
The mixed transform extends across the boundary by the
standard $L$-function of $\widetilde\pi$ twisted by the
associated character, as in Lemma~\ref{lem:means}, using
all imaginary norm twists. Apply the same interval argument.
For a general bounded $t$ the negative alternative in
\eqref{eq:reswindow} is a conclusion in mean square alone.
Even for the finite-image comparison the proposition has
yet to relate a positive residue to equality at an
individual prime. We next supply this implication under
a reflection estimate, deriving the residue hypothesis
from the same estimate.

\subsection{The coefficients and the twisted sums}
\label{ssec:reflcoeff}
\sectionopening{In this subsection, we define the coefficients $A$ of $R$ and $C$ of $\pi$ and the twisted sums formed from them. Lemma~\ref{lem:reflcoeffbounds} gives the size estimates needed for the averages.}

Write $n=[F:\Q]$, $N\mathfrak a$ for absolute ideal norm
and $\mathcal L(\mathfrak a)=\log N\mathfrak a$. Let $R$ be any
irreducible two-dimensional Artin representation, and let
$A(\mathfrak a),C(\mathfrak a)$ be the Dirichlet coefficients
of the finite parts of $L(s,R),L(s,\pi)$ respectively.
We use every finite factor, with two roots padded by zeros
where needed. Write $a_v,b_v$ and $\delta_v,d_v$ for the two
traces and determinants at common good primes respectively,
so $\delta_v$ denotes $\det R(\Frob_v)$.
All ideal sums are over nonzero integral ideals.

\begin{lemma}[Bounds for the coefficients]\label{lem:reflcoeffbounds}
As $Y\to\infty$,
\begin{equation}\label{eq:reflsize}
 \max_{N\mathfrak a\le Y}|A(\mathfrak a)|\le Y^{o(1)},\qquad
 \sum_{N\mathfrak a\le Y}\frac{1+|C(\mathfrak a)|^3}{N\mathfrak a}
                  \le Y^{o(1)} .
\end{equation}
\end{lemma}
\begin{proof}
The number of ideals of norm $m\le Y$, and the number of divisors
of any one of them, are each bounded by
$\prod_{p^k\parallel m}(k+1)^n\le Y^{o(1)}$.
Indeed choose the exponents at no more than $n$ places above $p$.
For each $\epsilon>0$ we have $(k+1)^n\le p^{k\epsilon}$ for
all large $p$ and all $k$, and at the remaining finitely many
$p$ a fixed extra factor suffices. The roots of $R$ have
modulus at most one, giving the first bound in \eqref{eq:reflsize}.

At a good place
\[
 |C(\pp_v^j)|\le(j+1)(1+|b_v|)\,q_v^{(j-1)\theta}
 \qquad(j\ge1)
\]
because both roots are bounded by $1+|b_v|$ as well as by
$q_v^\theta$, with $\theta\le3/10$ even at bad places by
\cite[(3.2), p.~5]{Thorner}. Thus for every $\epsilon>0$ the
Euler product for
$\sum |C(\mathfrak a)|^3/(N\mathfrak a)^{1+\epsilon}$
converges. For the first power use \eqref{eq:eighth}. For
$j\ge2$, put $u_v=q_v^{3\theta-1}\le 2^{-1/10}$. The sum of the
corresponding terms at $v$ is bounded by
\[
 (1+|b_v|)^3q_v^{3\theta-2}\sum_{j\ge2}(j+1)^3u_v^{j-2}
 \ll (1+|b_v|)^3q_v^{3\theta-2}
 \le (1+|b_v|)^3q_v^{-11/10}.
\]
Summing over $v$, use
$(1+|b_v|)^3\ll1+|b_v|^8$ and \eqref{eq:eighth} with
$\lambda=1/10$. The trivial bound $|b_v|\le2q_v^\theta$ alone would
not suffice here.
At the finitely many bad places use
$|C(\pp_v^j)|\le(j+1)q_v^{j\theta}$. This proves
\eqref{eq:reflsize} by multiplication by $Y^\epsilon$.
\end{proof}

Fix a real even smooth function $w$ supported in $[-1,1]$
with $\int_\R w^2=1$. For a unitary Hecke character $\psi$
of prime finite conductor $\mathfrak q$, write $\psi(\mathfrak m)$
for the product of its finite uniformizer values on the ideal
away from $\mathfrak q$, with value zero if
$\mathfrak q\mid\mathfrak m$. For an ideal function $D$ define
\begin{equation}\label{eq:waves}
 S_D(\psi,x)=\sum_{\mathfrak m}
 \frac{D(\mathfrak m)\psi(\mathfrak m)}
      {(N\mathfrak m)^{1/2+iT}}\,
                w\big(B(x-\mathcal L(\mathfrak m))\big).
\end{equation}
Here $B>1$ and $T$ will be large real numbers.
We use a family of twists for which the angular character is
fixed and nontrivial on $-1$, and the radial exponents are
$O(\sqrt B)$. We construct the weights explicitly.

\subsection{A positive average of twists}
\label{ssec:reflavg}
\sectionopening{In this subsection, we average over twists to separate ideal classes. Lemma~\ref{lem:unitkernel} computes the contribution within a class.}

Fix an infinite place $w_0$ and use the angular character
$\xi(z)=z_{w_0}/|z_{w_0}|$ with Euclidean modulus and a chosen
embedding, including the sign in the real case. Write
$s_F$ for the number of infinite places, $d=s_F-1$,
$\mu_F$ for the roots of unity, and $u_1,\ldots,u_d$ for a
basis of the units modulo torsion. Use logarithms
$(\log |z_v|_v)_{v\mid\infty}$, with the squared modulus at
complex places. On the sum-zero hyperplane the logarithms of
the $u_i$ are a real basis by \cite[Theorem 5.9, p.~88]{ANT}.
Let $x(z)\in\R^d$ be the coordinates in this basis after
projection parallel to the logarithms of positive real scalars.
This is additive under multiplication and $x(u_i)=e_i$.

Take a real even smooth function $\phi$ supported in
$(-1/4,1/4)^d$ with $\phi(0)=1$ and $\widehat\phi\ge0$, in
the transform convention $e(-t\cdot x)$ with $e(u)=e^{2\pi i u}$.
For example convolve a nonzero real smooth bump of sufficiently
small support with its reflection and normalize. In dimension
zero take the value one. Write
\[
                         K(z)=\xi(z)\phi(x(z)).
\]

Take $\mathfrak q$ away from a fixed finite set so that $\mu_F$
injects upon reduction. Average equally over the characters
$\rho$ of $(\OO_F/\mathfrak q)^\times$ restricting to $\xi^{-1}$
on $\mu_F$. They exist by cyclicity and all are nontrivial.
For each $\rho$ take the points
\[
       t\in t_\rho+\Z^d,\qquad
             e((t_\rho)_i)=(\rho\xi)(u_i)^{-1},
             \qquad |t|\le \sqrt B .
\]
Use the nonnegative weight $\widehat\phi(t)$, without
renormalizing. Use the archimedean character
$\xi(z)e(t\cdot x(z))$ and finite-unit character $\rho$ at
$\mathfrak q$, trivial on all other finite units. Their product
is trivial on global units. It extends trivially across
$F^\times$. The resulting subgroup of the ideles has index the
ideal class number by the ideal map \cite[Theorem 4.3]{ANT}.
Extend to the whole group by adjoining one coset generator
at a time and taking a root of a unitary value at its first
power already in the subgroup. Continuity follows from openness.
Average equally over all such extensions, which differ by
characters of the ideal class group. Denote the resulting
weighted sum by $\mathbb E_{\mathfrak q}$.

\begin{lemma}\label{lem:unitkernel}
For $\mathfrak m,\mathfrak n$ prime to $\mathfrak q$ the
average $\mathbb E_{\mathfrak q}
  \psi(\mathfrak n)\overline{\psi(\mathfrak m)}$ vanishes
if their classes differ. In the other case choose an integral ideal $\mathfrak c$
prime to $\mathfrak q$ with $\mathfrak c\mathfrak n$, hence
$\mathfrak c\mathfrak m$, principal, and a generator $\nu$ of
$\mathfrak c\mathfrak n$. Then the average
equals, for every fixed $J>0$,
\begin{equation}\label{eq:kercong}
     \sum_{\substack{(\mu)=\mathfrak c\mathfrak m\\
                  \mu\equiv\nu\bmod\mathfrak q}}
                    K(\mu/\nu)+O_J(B^{-J})
\end{equation}
uniformly in the ideals. In particular $\mathbb E_{\mathfrak q}1
=1+O_J(B^{-J})$. If $N\mathfrak m,N\mathfrak n\le Z$ with
$N\mathfrak q$ sufficiently large compared to $Z$, the average is
$\mathbf1_{\mathfrak m=\mathfrak n}+O_J(B^{-J})$.
\end{lemma}

\begin{proof}
The first assertion follows by orthogonality of class group
characters. In the second case fix one generator $\mu_0$ of
$\mathfrak c\mathfrak m$. For $\gamma=\mu_0/\nu$ the
quantity to average is
$(\rho\xi)(\gamma)e(t\cdot x(\gamma))$, by triviality on
$F^\times$. Here $\rho$ is applied to the residue at
$\mathfrak q$. The orientation, $\gamma$ rather than $\gamma^{-1}$, follows from
$\psi((\mu))=\overline{(\rho\xi)(\mu)e(t\cdot x(\mu))}$ for $\mu$ prime
to $\mathfrak q$, and $(\gamma)=\mathfrak m/\mathfrak n$. For each $\rho$ we can
remove the truncation at $\sqrt B$ with error $O_J(B^{-J})$ by
repeated integration by parts. We have
\[
  \sum_{t\in t_\rho+\Z^d}\widehat\phi(t)e(t\cdot y)
           =\sum_{m\in\Z^d}\phi(y+m)e(-m\cdot t_\rho).
\]
Indeed after multiplication by $e(-t_\rho\cdot y)$ the right
side is periodic and its Fourier coefficients, by unfolding,
are the indicated ones. Absolute convergence and uniqueness
give the formula. For uniqueness one can convolve with products
of $M^{-1}|\sum_{j=0}^{M-1}e(jx)|^2$, of integral one with mass
tending to zero off every neighborhood of the origin modulo one
by the geometric sum.

With $u^m=\prod u_i^{m_i}$ the summand now contains
$(\rho\xi)(u^m\gamma)$. Averaging over $\rho$ kills it unless
$u^m\gamma$ reduces to a root of unity $\zeta\in\mu_F$. In
that case the averaged value is $\xi(\zeta^{-1}u^m\gamma)$.
Taking $\mu=\zeta^{-1}u^m\mu_0$ gives exactly
\eqref{eq:kercong}, with the same logarithm coordinates. For
$\mathfrak m=\mathfrak n=1$, $\mathfrak c=(1)$, $\nu=1$,
the only contributing unit is $1$, by the support of $\phi$
and injectivity on torsion.

For the last assertion choose $\mathfrak c$ among a fixed
finite set of class representatives, prime to all sufficiently
large $\mathfrak q$. Choose $\nu$ with $x(\nu)$ in a fixed
fundamental cube by multiplying by a unit. This gives ordinary
absolute values at the embeddings comparable to
$(N\mathfrak n)^{1/n}$, since their weighted product is
$N\mathfrak c\,N\mathfrak n$. On the support of $K$ the same
reasoning applies to $\mu$ with $\mathfrak m$. Thus
$|N_{F/\Q}(\mu-\nu)|\ll Z$. For $N\mathfrak q$ larger than
this bound the congruence forces $\mu=\nu$.
\end{proof}

\subsection{An averaged reflection condition}
\label{ssec:reflcond}
\sectionopening{In this subsection, we formulate $(\mathcal R)$ for finite sums and state the criterion for a match under \eqref{eq:plus} in Theorem~\ref{thm:mirror}.}

Take fixed positive integers $k,\ell$ sufficiently large, in this
order. Below it suffices to take $k\ge 4n+40$ and $\ell>20k^2$.
For real $B\to\infty$ use
\[
 Q=B^\ell,\qquad U=(2\ell-2k^2)\log B,\qquad
 Y=e^U,\qquad Z=B^{4k^2},\qquad B^k\le T\le2B^k .
\]
For a fixed coefficient function $D$ we ask for the following
condition, denoted by $(\mathcal R)$.
For every sufficiently large real $B$, there are one such $T$,
a set $\mathcal Q$ of at least $Q/B$ degree-one primes with
$Q\le N\mathfrak q\le 2Q$, real numbers $\kappa_D(\mathfrak q)$
and complex $\epsilon_D(\psi)$ of modulus at most one with
\begin{align}
 |\kappa_D(\mathfrak q)-2\log N\mathfrak q|&\le k^2\log B,
    \label{eq:mirrorcenter}\\
 \frac1{|\mathcal Q|}\sum_{\mathfrak q\in\mathcal Q}
 \int_{|x-U|\le\log B}\!\!\mathbb E_{\mathfrak q}
 \left|S_D(\psi,x)-
 \epsilon_D(\psi)\overline{S_D(\psi,\kappa_D(\mathfrak q)-x)}
 \right|^2 dx&\le B^{-4}.\label{eq:mirrorcondition}
\end{align}
The center may depend on the prime but must be common to its
twists. No formula is required for $\epsilon_D$.
In particular we ask this for only one height per scale.

\begin{theorem}\label{thm:mirror}
Let $\pi,R$ be as above. Suppose
\begin{equation}\label{eq:plus}
  \limsup_{\sigma\downarrow1}
          L_\sigma^{-1}\Re\sum_{f_v=1}
                 a_v\overline{b_v}q_v^{-\sigma}>0 .
\end{equation}
Then $R$ matches $\pi$ if and only if its coefficients $A$
satisfy $(\mathcal R)$ for some such $k,\ell$.
The coefficients $C$ of $\pi$ satisfy \eqref{eq:mirrorcenter}
and \eqref{eq:mirrorcondition} with the same $T,\mathcal Q$
for \emph{any} choice of them in the stated range.
\end{theorem}

In combination with Proposition~\ref{prop:gain} this gives a
criterion for $\pi$ alone. Require some finite quotient with
\eqref{eq:gain} and prove $(\mathcal R)$ for its degree-two
irreducibles with upper real correlation greater than $2/3$.
In the presence of a match through the quotient there is
exactly one such irreducible by character orthogonality.

\subsection{Reflection for a cusp form}
\label{ssec:reflcusp}
\sectionopening{In this subsection, we deduce \eqref{eq:mirrorcenter} and \eqref{eq:mirrorcondition} for $C$ from the twisted functional equations. This proves necessity in Theorem~\ref{thm:mirror}.}

We first prove the assertion about $C$. The normalized completion
of the finite $L$-function $L_\psi(s)$ of $\pi\otimes\psi$ has
the form $D_\psi^{s/2}G_\psi(s)L_\psi(s)$ with
\[
   D_\psi=|\operatorname{disc}F|^2
              N\mathfrak f_\pi (N\mathfrak q)^2,\qquad
   G_\psi(s)=\prod_{j=1}^{2n}\Gamma_\R(s+\mu_j+i t_j).
\]
Here $\mathfrak f_\pi$ is the conductor, the $\mu_j$ belong
to a fixed finite set of nonnegative shifts, and
$|t_j|\ll\sqrt B$. In fact at the real places the parity
shifts are zero or one and at a complex place a twist of
angular exponent $m$ adds $|m|/2$ in $\Gamma_\C$.
Use the principal series formula in
\cite[(2.5)--(2.11), pp.~6--7]{Humphries} and split each
$\Gamma_\C(s)=\Gamma_\R(s)\Gamma_\R(s+1)$. At $\mathfrak q$ both unramified
inducing characters become ramified of exponent one, giving
conductor exponent two by \cite[table on p.~8]{Schmidt}.
The local $L$-factor is one by \cite[Proposition 3.5,
pp.~67--68]{JL}. At the other finite places unramified
twisting preserves the fixed-vector level. It replaces
the normalized Whittaker newvector $W_v^0(g)$ by
$\psi_v(\det g)W_v^0(g)$, multiplying the local coefficient
of exponent $j$ by $\psi_v(\varpi_v)^j$ by
\cite[Theorem 4.1]{Miy}. Thus the finite coefficients used
in \eqref{eq:waves} are those of the full twisted function.
The entire completion
has the functional equation $\Lambda(s)=\varepsilon\overline{\Lambda(1-\bar s)}$,
$|\varepsilon|=1$, recorded before Lemma~\ref{lem:boundary},
by \cite[Theorem 11.1]{JL} and \cite[\S3.1, p.~5]{Thorner},
with a norm twist handled by translation.

For the calculation take $k\ge 4n+40$. Write $s_*=1/2+iT$,
$G^*(z)=\overline{G(\bar z)}$ and
$\widehat w(z)=\int w(u)e^{-zu}\,du$. Fourier inversion gives
\[
 S_C(\psi,x)=\frac{1}{2\pi i B}
     \int_{(1)} L_\psi(s_*+s)e^{sx}\widehat w(s/B)\,ds .
\]
Here and below smooth compact Fourier inversion follows also
by inserting a Gaussian cutoff, evaluating its transform as
in the proof of Corollary~\ref{cor:rootdisc}, and taking the
limit against the resulting approximate identity. The
integral is absolutely convergent by \eqref{eq:reflsize} and
repeated integration by parts. Move to $\Re s=-1$.
For each fixed twist the finite function has polynomial growth
in this strip. Indeed its bounds on the two lines follow
from the series and the functional equation with Stirling's
formula. Divide by a sufficiently high power of $s+2$ and
multiply by $e^{\epsilon s^2}$ with $0<\epsilon<1$. The
completion has order at most one and reciprocal gamma factors
grow at most exponentially on the strip, so the maximum
principle on expanding rectangles gives a bound independent
of $\epsilon$. Let $\epsilon$ tend to zero.

Write $\omega_\psi$ for the root number. Put
\[
 \kappa_C=\log D_\psi+2n\log(T/(2\pi)),\qquad
 \gamma_\psi(s)=\omega_\psi D_\psi^{-iT-s}
           \frac{G_\psi^*(1-s_*-s)}{G_\psi(s_*+s)},
      \qquad \epsilon_C(\psi)=\gamma_\psi(0).
\]
The center satisfies \eqref{eq:mirrorcenter}, since
$\kappa_C-2\log N\mathfrak q=\log(|\mathrm{disc}\,F|^2N\mathfrak f_\pi)
+2n\log(T/2\pi)\le(2nk+o(1))\log B\le k^2\log B$ as $k\ge 2n+1$, and is
common to
all twists at the given prime. On the new line
$L_\psi(s_*+s)=\gamma_\psi(s)L_\psi^*(1-s_*-s)$, with
\[
   |\gamma_\psi(-1+it)|\ll D_\psi(1+T+|t|)^{2n}.
\]
This follows immediately from complex conjugation and
$\Gamma_\R(z+2)=z\Gamma_\R(z)/(2\pi)$.

Retain only norms $\le V=B^{9k^2}$ in the dual series.
For $|x-U|\le\log B$ the resulting error is
\[
 \ll D_\psi e^{-x}(1+T)^{2n}V^{-1/3}
       \sum_{\mathfrak m}\frac{|C(\mathfrak m)|}{(N\mathfrak m)^{7/6}}
 \ll B^{-k^2+2nk+1}.
\]
Here we used the uniform rapid decay of $\widehat w(s/B)$
in $|\Im s|/B$. In the retained finite sum move to $\Re s=0$.
No pole of the numerator gamma factors intervenes and the
ratio grows at most polynomially by Stirling. On this line
$|\gamma_\psi(it)|=1$. Uniformly for $|t|\le B^2$ we have
\[
 \gamma_\psi(it)
     =\epsilon_C(\psi)e^{-it\kappa_C}+O(B^4/T).
\]
Indeed each gamma pair contributes
$-2i\Re(\Gamma_\R'/\Gamma_\R)(1/2+\mu_j+i(T+t_j+t))$
to the logarithmic derivative in $t$. By
\cite[\S5.11(i), (5.11.1)--(5.11.2), and \S5.11(ii)]{DLMF}
this is $-i\log(T/(2\pi))+O((1+|t_j|+|t|)/T)$.
Integrating proves the estimate.

The norm in $L^2(\mathbb E_{\mathfrak q})$ of the retained
dual series on this line is $B^{o(1)}$, uniformly in $t$.
Indeed Lemma~\ref{lem:unitkernel} applies since $V=o(Q)$.
Its diagonal is bounded by \eqref{eq:reflsize} and the
uniform $O_J(B^{-J})$ error is negligible after summation,
taking $J$ larger than any of the fixed exponents needed.
Thus the triangle inequality for the integral gives a norm
error $O(B^{4+o(1)}/T)$ on replacing the multiplier. On
$|t|>B^2$ one uses the same norm bound, unit modulus and
rapid decay.

Fourier inversion and evenness now give
$\epsilon_C(\psi)\overline{S_C(\psi,\kappa_C-x)}$ exactly.
Indeed the resulting weight is $w(B(x-\kappa_C+\mathcal L(\mathfrak m)))$,
supported on norms $\le Z<V$. Squaring the norm error and
integrating over the interval proves \eqref{eq:mirrorcondition}
for every $\mathfrak q$ separately. The required sets of primes
exist by \cite[Theorem 1.1]{TZ} for any fixed quadratic
extension of $F$. Count split primes and subtract the
estimates at $Q$ and $2Q$, obtaining $\gg Q/\log Q$ for
large $Q$ since the possible exceptional zero is fixed below
one. Primes of higher degree contribute $O(n\sqrt{2Q})$ by
their underlying rational primes.

This proves necessity in Theorem~\ref{thm:mirror}, since a
match gives $A=C$ at every ideal by
\cite[Proposition 1.5]{MR}. The same calculation proves
$(\mathcal R)$ for $A$ if the corresponding completed twists
are entire of order at most one, by the functional equations
in the proof of Proposition~\ref{prop:twists}. At the new prime
the conductor again grows by its norm squared. We will only
use the averaged condition itself for sufficiency.

\subsection{An additive estimate for the cusp coefficients}
\label{ssec:refladditive}
\sectionopening{In this subsection, we use the Fourier expansion of a bounded cusp form to prove \eqref{eq:additive} uniformly in the additive character.}

\begin{lemma}[Additive twists]\label{lem:refladd}
For a fixed nonzero integral ideal $\mathfrak c$, a smooth
compactly supported function $W$ on $F_\infty^\times$,
$y\ge1$ and any unitary additive character $\vartheta$ of $\OO_F$,
we have
\begin{equation}\label{eq:additive}
 \left|\sum_{\substack{0\ne\mu\in\mathfrak c\\
                       \mathfrak m=(\mu)/\mathfrak c}}
   \frac{C(\mathfrak m)}{\sqrt{N\mathfrak m}}\,
                 W(\mu_\infty/y)\vartheta(\mu)\right|
             \ll_{\pi,W,\mathfrak c}1 .
\end{equation}
Here $F_\infty=\prod_{v\mid\infty}F_v$ in its real vector
space coordinates. We may also require $\mathfrak m$ prime
to any fixed finite set of primes, with a constant depending
on that set.
\end{lemma}
\begin{proof}
The extra indicator is periodic modulo
$\mathfrak c$ times the product of the primes, so on
$\mathfrak c$ it is a finite sum of additive characters by
finite group orthogonality, extended to $\OO_F$ by taking
roots as before.

Choose a nontrivial additive character $\lambda$ of $\A/F$.
For a cusp form $\varphi$ in $\pi$, the Fourier coefficient
of $u\mapsto\varphi(n(u)g)$ on $\A/F$ at the frequency
$u\mapsto\lambda(\mu u)$ is zero at $\mu=0$ and otherwise
$W_\varphi(D(\mu)g)$, with $D(z)=\diag(z,1)$ and $W_\varphi$
the global Whittaker function. Every restricted pure product
of local Whittaker functions, spherical and normalized almost
everywhere, is obtained this way, and $\varphi$ is bounded by
unitarity of the central character and cuspidality
\cite[p.~217 and pp.~227--228, in particular (11.1.2)]{JL}.

At each finite place take $a_v'$ generating
$\mathfrak c\OO_v$ and $c_v'$ generating the conductor ideal
of $\lambda_v$, so that $\lambda_v(c_v'\,\cdot)$ has conductor
$\OO_v$. For the latter character take the Whittaker newvector
$W_v^0$ with value one at the identity. Use the local function
$W_v(g)=W_v^0(D(1/c_v')g)$ for $\lambda_v$, and in the Fourier
calculation take $g_v=D(c_v'/a_v')$. The finite factor in the
coefficient is then
\[
       \prod_{v<\infty} W_v^0(D(\mu/a_v'))
        =\mathbf1_{\mu\in\mathfrak c}\,
                  C((\mu)/\mathfrak c)/\sqrt{N((\mu)/\mathfrak c)}
               \qquad(\mu\in F^\times),
\]
where the right side is understood as zero outside the ideal.
Indeed right multiplication by $D(\OO_v^\times)$ fixes the
newvector, the values at negative valuation vanish, and at
valuation $j\ge0$ the value is $q_v^{-j/2}$ times the complete
symmetric polynomial of degree $j$ in the two local roots by
\cite[Theorem 4.1 and Corollary 4.4, pp.~4--5]{Miy}.
This is the coefficient of the full local factor even when
one or both roots are zero.

Fix a nonzero product $W_\infty$ at infinity. Cover the support
of $W$ by finitely many open sets on each of which
$W_\infty(D(z)g_0)$ is nonzero for some fixed $g_0$. This
is possible by translating any one point of nonvanishing.
Partition $W$ accordingly and divide each part by the smooth
nonvanishing function there. This gives a finite sum
$W(z)=\sum_i W_\infty(D(z)g_i)H_i(z)$ with smooth compact
$H_i$. Use $g_\infty=D(1/y)g_i$. Multiplication of each
Fourier coefficient by $H_i(\mu_\infty/y)$ can be effected
by averaging translates in the archimedean unipotent
variable, with a bounded loss. In fact write
\[
 H_i(z)=\int_{F_\infty} h_i(t)\lambda_\infty(zt)\,dt
\]
by Euclidean Fourier inversion, with $h_i$ rapidly decreasing.
The pairing is nondegenerate since each local character
is nontrivial. Translate $u$ by $t/y$ at infinity and
integrate against $h_i(t)$. The resulting function is bounded
by $\|\varphi\|_\infty\|h_i\|_1$. It has only finitely many
nonzero coefficients, since $\mu\in\mathfrak c$ and
$\mu_\infty/y$ lies in a compact set. Hence it equals their
Fourier sum by uniqueness on $\A/F$ as used in
\cite[pp.~227--228]{JL}. Finally $\vartheta(\mu)$ is
$\lambda_\infty(\mu u_0)$ for a suitable $u_0\in F_\infty$,
by prescribing arguments on a lattice basis of $\OO_F$.
Evaluation at that argument proves \eqref{eq:additive}.
\end{proof}

\subsection{Two ways to remove Euler factors}
\label{ssec:reflremove}
\sectionopening{In this subsection, we compare removal of Euler factors before and after reflection. Lemma~\ref{lem:pairmeans} allows one auxiliary prime to serve for several arguments.}

For the rest of the proof assume $(\mathcal R)$ for $A$.
Fix a sufficiently large rational prime $p$ so that every
place of $P=\{v:v\mid p\}$ is good for both representations.
For $j\in\Z^P$ define
\[
 y_v=\log q_v,\qquad
 h(j)=\sum j_v y_v=(\deg j)\log p,\quad
 \deg j=\sum f_vj_v,\qquad
 z_\psi(j)=\prod_{v\in P}(\psi(\pp_v)q_v^{-iT})^{j_v}.
\]
For fixed $j$ and $y\in\R$ use the pairing
\[
 [f,g](j,y)=B\int_0^1 \mathbb E_{\mathfrak q}
    z_\psi(j) f(\psi,U+y+x-h(j))
                         \overline{g(\psi,U+y+x)}\,dx .
\]
Here the pairs depend on $\mathfrak q\in\mathcal Q$.
Write $S_D^+=S_D$ and
$S_D^-(\psi,x)=\epsilon_D(\psi)
 \overline{S_D(\psi,\kappa_D-x)}$ for $D=A,C$. Define $D^P$
by setting $D$ to zero on all ideals divisible by any member
of $P$. Use the \emph{same} $\epsilon_D,\kappa_D$ to form
$S_{D^P}^-$. Put
\begin{align*}
 E^\pm&=[S_A^\pm,S_C^\pm],\qquad
 L=[S_{A^P}^+,S_{C^P}^+],\qquad
 M=[S_{A^P}^-,S_{C^P}^-],\\
 I(u)&=\sum_{u<\mathcal L(\mathfrak m)\le u+1}
    \frac{A^P(\mathfrak m)\overline{C^P(\mathfrak m)}}{N\mathfrak m}.
\end{align*}

\begin{lemma}\label{lem:pairmeans}
For each fixed finite set of arguments $(j,y)$ and all
sufficiently large $B$, there is a single $\mathfrak q$ in
$\mathcal Q$ for which, with $\Delta=B^{-1/30}$,
\begin{align}
  E^+(j,y)-E^-(j,y)&=O(\Delta), \label{eq:both}\\
  L(j,y)&=\mathbf1_{j=0}I(U+y)+O(\Delta),\label{eq:long}\\
  \min\{|M(j,y)|,|M(j',y')|\}&\ll\Delta
                     \qquad(\deg j\ne\deg j').\label{eq:short}
\end{align}
The constants may depend on the finite set and on $p$.
\end{lemma}

\begin{proof}
For \eqref{eq:both} take primes where each of the two
integrals in \eqref{eq:mirrorcondition} is $\le 8B^{-4}$.
At least three quarters of $\mathcal Q$ qualify. On any of
the translated unit intervals, each $S_D^-$ has norm
$B^{o(1)}$ for the measure $B\,dx\,\mathbb E_{\mathfrak q}$.
Indeed the support gives norms at most $Z$ by
\eqref{eq:mirrorcenter}. Use Lemma~\ref{lem:unitkernel},
\eqref{eq:reflsize} and $B\int w(Bx)^2\,dx=1$, taking $J$
arbitrarily large to absorb the errors throughout. These
intervals all lie in $|x-U|\le\log B$, so each replacement
$S_D^+\mapsto S_D^-$ is a change of size $O(B^{-3/2})$ in that norm. In particular
each $S_D^+$ also has norm $B^{o(1)}$.
Cauchy--Schwarz proves \eqref{eq:both}.

\medskip\noindent
\emph{The long sums.}
We prove \eqref{eq:long} in mean absolute value over
$\mathcal Q$, with a saving $O(B^{-1/3})$. Write
$\mathfrak r,\mathfrak s$ for the coprime ideals with
$\mathfrak r/\mathfrak s=\prod_{v\in P}\pp_v^{j_v}$.
In the expansion of $L(j,y)$ the character average is
applied to $\mathfrak r\mathfrak n,\mathfrak s\mathfrak m$,
where the two coefficient ideals $\mathfrak n,\mathfrak m$
have norms comparable with $Y$ and are prime to $P$.

Group by the common ideal class and choose $\mathfrak c$
from fixed representatives of the inverse classes. Take
$(\nu)=\mathfrak c\mathfrak r\mathfrak n$ with the balanced
absolute values in the proof of Lemma~\ref{lem:unitkernel}.
Use \eqref{eq:kercong} with
$(\mu)=\mathfrak c\mathfrak s\mathfrak m$. This replacement
is valid even when one argument is divisible by $\mathfrak q$.
Indeed the congruence is then impossible or both generators
are zero modulo $\mathfrak q$, in which case $\mu,-\mu$
cancel since $K$ is odd. Both $\mu,\nu$ on the support have
all archimedean coordinates of ordinary modulus comparable
to $Y^{1/n}$. The total truncation error, even with the
factor $B$, is $O(B^{1-J}Y^{1+o(1)})$ per prime by
\eqref{eq:reflsize} and Cauchy--Schwarz.

The term $\mu=\nu$ forces $j=0$ by the restrictions at $P$,
and then $\mathfrak n=\mathfrak m$. Its kernel is one, and
its two height phases cancel. Integration gives $I(U+y)$
up to the two endpoint strips of logarithmic width $2/B$.
Each contains $\ll (Y/B+1)Y^{o(1)}$ ideals by the count
preceding \eqref{eq:reflsize}. Cauchy--Schwarz with that
equation bounds their contribution by $B^{-1/2+o(1)}$.

Fix $x\in[0,1]$. To sum the absolute values of the remaining
contributions, multiply them by suitable constants
$\lambda_{\mathfrak q}$ of modulus one before summing. For
$h$ in a fixed box of size $O(Y^{1/n})$ in the lattice
$\OO_F$ containing all differences $\mu-\nu$, put
\[
   g(h)=\mathbf1_{h\ne0}
        \sum_{\mathfrak q\in\mathcal Q,\ \mathfrak q\mid(h)}
                         \lambda_{\mathfrak q},
\]
and set it to zero elsewhere. Each nonzero $h$ has
$|N_{F/\Q}h|\ll Y<Q^2$ with $Y/Q^2\to0$, so at most one
prime occurs for large $B$. The lattice has $O(Y)$ points
in this box by comparison with a fundamental parallelepiped,
whence $\|g\|_2\ll\sqrt Y$.

The factor of the summand attached to $\nu$, consisting of
$A^P(\mathfrak n)(N\mathfrak n)^{-1/2-iT}$ with its bump
and the chosen-generator restriction, has $\ell^2$ norm
$B^{o(1)}$ by \eqref{eq:reflsize}. For $\mu$ retain
$\overline{C^P(\mathfrak m)}/\sqrt{N\mathfrak m}$ with
a fixed smooth cutoff in $\mu/Y^{1/n}$, compact in
$F_\infty^\times$ and equal to one on the support. Extend
these two functions by zero on the remaining lattice points.
The second function has Fourier transform bounded uniformly
by \eqref{eq:additive} with $\mathfrak c\mathfrak s$ in
place of $\mathfrak c$. Indeed summing over all $\mu$ in
that ideal accounts for every $\mathfrak m$ of the required
class and all its generators.

Apart from constants of modulus one, the remaining factor is
\[
 K(\mu/\nu)\, w\big(B(U+y+x-\mathcal L(\mathfrak m))\big)
                                     (N\mathfrak m)^{iT}.
\]
In the scaled real variables $\mu/Y^{1/n},\nu/Y^{1/n}$,
extend by smooth cutoffs on fixed larger compact sets away
from the coordinate zeros. The logarithm of the norm there
is a constant plus a fixed smooth function. All derivatives
through order $2n+2$ are $O(T^{2n+2})$, since $T\ge B$.
On a larger cube, periodize and expand in Fourier series.
Integration by parts $2n+2$ times in the coordinate of
largest frequency gives an absolutely summable series of
coefficient norm $O(T^{2n+2})$, representing the factor
by the uniqueness argument of Lemma~\ref{lem:unitkernel}.
Each term adds independent additive characters to the two
lattice functions, preserving the bounds just obtained.

For finite functions on the lattice one has
\[
  \left|\sum_{\nu,\mu} f_1(\nu)g(\mu-\nu)f_2(\mu)\right|
           \le \|f_1\|_2\|g\|_2\|\widehat f_2\|_\infty .
\]
Indeed integrate the product of their three finite Fourier
series on the dual torus, reversing the argument of the last,
and apply orthogonality and Cauchy--Schwarz. This bounds
the sum of off-diagonal absolute values at fixed $x$ by
$B^{o(1)}T^{2n+2}\sqrt Y$. Integrating, multiplying by $B$
and dividing by the number of primes gives
\[
       \ll B^{2+o(1)} T^{2n+2}\sqrt Y/Q
       \ll B^{2+(2n+2)k-k^2+o(1)} .
\]
Together with the preceding errors this proves the asserted
mean bound for \eqref{eq:long}.

\medskip\noindent
\emph{The short sums.}
We prove \eqref{eq:short} for every $\mathfrak q$. After
the $x$ integration the underlying sum, apart from the factor
$z_\psi(j)\epsilon_A(\psi)\overline{\epsilon_C(\psi)}$ of modulus at
most one inside $\mathbb E_{\mathfrak q}$, is
\[
      \sum_{\mathfrak n,\mathfrak m}
       W_{\mathfrak n,\mathfrak m}
           \overline{\psi(\mathfrak n)}\psi(\mathfrak m),
 \qquad
 |W_{\mathfrak n,\mathfrak m}|
 \ll\frac{|A(\mathfrak n) C(\mathfrak m)|}
            {\sqrt{N\mathfrak n\,N\mathfrak m}} .
\]
Indeed the overlap has length $\le2/B$. The coefficients
are independent of $\psi$ because the centers are common.
The norms are at most $Z$, the ideals are prime to $P$ and
\[
 \left|\mathcal L(\mathfrak m)-\mathcal L(\mathfrak n)
         -(\kappa_C-\kappa_A-h(j))\right|\le2/B .
\]

For the two different degrees in \eqref{eq:short}, at most
one such interval for the logarithmic ratio can contain
$\log(u/v)$ with $1\le u,v<B^{1/3}$ integers prime to $p$.
Otherwise the two fractions have ratio within $O(1/B)$ of
a fixed nontrivial integral power of $p$, possibly negative.
Clearing denominators, including the fixed power of $p$,
gives an integer difference of size $O(B^{-1/3})$, hence
zero, contrary to the $p$-valuations.

Use the other interval. Cauchy--Schwarz and
$\mathbb E_{\mathfrak q}1=1+o(1)$ bound the squared
modulus of $M$ by $1+o(1)$ times the mean square of the
displayed sum. Apply Lemma~\ref{lem:unitkernel} to products
of norm at most $Z^2=o(Q)$. Only equal ideal ratios remain,
up to $O(B^{-100})$ by taking $J$ sufficiently large in
terms of the fixed powers. Write the reduced pairs as
$\mathfrak n=\mathfrak g\mathfrak a$,
$\mathfrak m=\mathfrak g\mathfrak b$ with
$(\mathfrak a,\mathfrak b)=1$. The diagonal is
\[
       \sum_{(\mathfrak a,\mathfrak b)}
       \left|\sum_{\mathfrak g}
          W_{\mathfrak g\mathfrak a,\mathfrak g\mathfrak b}\right|^2 .
\]
Each contributing pair has
$\max(N\mathfrak a,N\mathfrak b)\ge B^{1/3}$ since the two
norms are prime to $p$. Over the permitted pairs,
\[
        \sum\frac1{N\mathfrak a\,N\mathfrak b}
                           \ll B^{-1/3+o(1)} .
\]
Indeed fix the smaller norm and sum over the larger in a
logarithmic interval of width $4/B$ above the threshold.
On the integers the harmonic sum there is $O(B^{-1/3}+1/B)$
by integral comparison, with only $B^{o(1)}$ ideals per norm.
The remaining harmonic sum contributes $B^{o(1)}$.

By Cauchy--Schwarz in $\mathfrak g$, using
$\sum_{N\mathfrak g\le Z}1/N\mathfrak g=B^{o(1)}$ and
\eqref{eq:reflsize}, the diagonal is at most
\[
 B^{o(1)}
 \sum_{\mathfrak a,\mathfrak b,\mathfrak g}
 \frac{|C(\mathfrak g\mathfrak b)|^2}
 {N\mathfrak a\, N\mathfrak b\, N\mathfrak g}
       \ll B^{-1/9+o(1)} .
\]
Here H\"older with exponents $3/2$ and $3$ gives the
last estimate. The weighted third moment is $B^{o(1)}$ by
grouping $\mathfrak g\mathfrak b$ and counting its divisors,
and the weight alone sums to $B^{-1/3+o(1)}$. Taking square
roots proves \eqref{eq:short}. Finally, by the mean bound for
\eqref{eq:long}, the proportion of primes failing any one
of the finitely many required long estimates with error
$\Delta$ is $o(1)$. This leaves an admissible prime for all
three assertions.
\end{proof}

\subsection{Eliminating the short sums}
\label{ssec:reflelim}
\sectionopening{In this subsection, we eliminate the short sums to obtain the two recurrences \eqref{eq:twoRecurrences}, one for each pair of local coefficients.}

Let $X_v,Y_v$ be the translations of $(j,y)$ by
$(e_v,0),(e_v,y_v)$ respectively, acting on a function by
evaluating at the translated point. At $v$ put $r=q_v^{-1/2}$
and suppress the place in
\[
 F_r(X)=1-a_v r X+\delta_v r^2 X^2,\qquad
 G_r(Y)=1-b_v r Y+d_v r^2 Y^2 .
\]
In products over $P$ the variables are $X=X_v,Y=Y_v$
and bars conjugate only the coefficients. Then
\begin{align*}
   L&=\mathcal A E^+,&
        \mathcal A&=\prod_{v\in P} F_r(X)\bar G_r(Y^{-1}),\\
   M&=\mathcal B E^-,&
        \mathcal B&=\prod_{v\in P} \bar F_r(X^{-1})G_r(Y).
\end{align*}

Indeed the first-order term in removing the Euler factor of
$A$ shifts its argument down by $y_v$ and multiplies by
$-a_v r z_\psi(e_v)$, which gives $-a_v rX_v$.
Shifting the second argument down by $y_v$ with the first
fixed changes $(j,y)$ by $(-e_v,-y_v)$ and introduces the
conjugate phase in the pairing. This gives
$-\bar b_v rY_v^{-1}$. The quadratic terms use twice the same
shifts. Reflection changes the directions of both translations
and conjugates both polynomials, giving the second identity.

Unitarity gives $\bar a_v=\bar\delta_v a_v$ and
$\bar b_v=\bar d_v b_v$, the latter because the conjugate
Satake pair is the inverse pair. It follows that
$\bar F_r(X^{-1})=\bar\delta_v r^2X^{-2}F_{1/r}(X)$,
and similarly for $G$. Consequently with
\[
  W=\prod F_{1/r}(X)G_r(Y),\qquad
  V=\prod F_r(X)G_{1/r}(Y),\qquad
  J=\prod\delta_v\bar d_v X^2Y^{-2},
\]
we have $W\mathcal A=VJ\mathcal B$. Set $M'=JM$.
The extra translation in $J$ has $j$ coordinate zero,
so \eqref{eq:short} continues to hold for $M'$. We obtain
\begin{equation}\label{eq:eliminate}
       WL-VM'=W\mathcal A(E^+-E^-)=O(\Delta)
\end{equation}
at any prescribed finite set of points, by the simultaneous
choice in Lemma~\ref{lem:pairmeans}. We give the details
that make this a finite comparison.

Fix $v\in P$. Take
\[
  H_0=\{(0,i y_v):0\le i\le2,\ i\in\Z\},\qquad
  H=H_0\cup\{(-e_v,0),(-2e_v,0)\}.
\]
Write $D$ for the union of the supports of $W,V$, containing
zero. Require \eqref{eq:eliminate} on $H+D$ and the bounds
\eqref{eq:long}, \eqref{eq:short} for $L,M'$ on $H+D+D$.
This requires only finitely many original arguments, obtained
also by adding the shifts of $W\mathcal A$ and of $J$ where
needed. All nonconstant shifts of $W,V$ have nonnegative
first coordinates and strictly positive degree. Their constant
terms are one.

For any $g\in H+D$ with some positive first coordinate,
$WL(g)=O(\Delta)$ by \eqref{eq:long}. If $|M'(g)|$ exceeds
the bound in \eqref{eq:short}, then every higher-degree term
in $VM'(g)$ is $O(\Delta)$. Thus in either case
$M'(g)=O(\Delta)$ by \eqref{eq:eliminate}. Applying the
same equation on $H_0$ now gives
\[
     M'(0,i y_v)= L(0,i y_v)+O(\Delta)
                       = I(U+i y_v)+O(\Delta).
\]
If all three $M'$ values are below the bound in
\eqref{eq:short}, all three $I$ values are $O(\Delta)$.
Otherwise all nonzero degrees of $M'$ on the specified
set are $O(\Delta)$ by \eqref{eq:short}. At the two negative
points of $H$ we can therefore discard every term except
those translated to $H_0$. In fact any remaining degree-zero
point with a nonzero first vector would have a positive
coordinate, already dealt with.

At $(-e_v,0)$ the surviving terms of $WL$ are
$-a_v r^{-1} I(U)-b_v r I(U+y_v)$ to within $O(\Delta)$,
and those of $VM'$ interchange $r$ and $r^{-1}$.
At $(-2e_v,0)$ the mixed term $a_v b_v I(U+y_v)$ is
identical on both sides. The others compare $r^2,r^{-2}$.
Since $0<r<1$ this gives in both cases above
\begin{equation}\label{eq:twoRecurrences}
 \begin{aligned}
    a_v I(U)-b_v I(U+y_v)&=O(\Delta),\\
    \delta_v I(U)-d_v I(U+2y_v)&=O(\Delta).
 \end{aligned}
\end{equation}
The bound is uniform for every sufficiently large real $U$
since $B$ ranges over the reals. In particular it is
$O(e^{-cU})$ with $c=1/(60(\ell-k^2))$.

\subsection{The conclusion from the prime sum}
\label{ssec:reflconclude}
\sectionopening{In this subsection, we use the prime correlation \eqref{eq:plus} and the two recurrences to identify both the trace and the determinant at the chosen place. This completes the proof of Theorem~\ref{thm:mirror}.}

For $\Re s>1$ put
\[
 \mathcal D(s)=\sum_{\mathfrak m}
        A^P(\mathfrak m)\overline{C^P(\mathfrak m)}
                                       (N\mathfrak m)^{-s}.
\]
This converges absolutely by \eqref{eq:reflsize} and dyadic
summation. For $z>0$ integration gives
\[
 \int_\R I(U)e^{-zU}\,dU
       =\frac{e^z-1}{z}\mathcal D(1+z).
\]
Indeed each ideal occurs on the interval
$[\mathcal L(\mathfrak m)-1,\mathcal L(\mathfrak m))$. Translations multiply
the integral by the corresponding exponential. Hence
\eqref{eq:twoRecurrences} bounds both
\[
  (a_v-b_v q_v^z)\mathcal D(1+z),\qquad
  (\delta_v-d_v q_v^{2z})\mathcal D(1+z)
\]
as $z\downarrow0$. For the integral over bounded $U$ there
are only finitely many ideals and at sufficiently negative
$U$ the integrand is zero.

At each place outside $P$ let $x,y$ be the two roots for
$A$ and $u,v'$ the conjugate roots for $C$, with zeros as
needed. For $h_j(x,y)=\sum_{i=0}^j x^iy^{j-i}$ one has
\[
 \sum_{j\ge0}h_j(x,y)h_j(u,v')t^j
       =\frac{1-xyuv't^2}
       {(1-xut)(1-xv't)(1-yut)(1-yv't)} .
\]
Indeed insert $(x^{j+1}-y^{j+1})/(x-y)$ and its analogue,
sum four geometric series and combine the two terms involving
$x$ to get $x/((x-y)(1-xut)(1-xv't))$, and likewise for
$y$ with opposite sign. Combining gives the stated numerator,
and continuity allows coincident roots. The local product is
nonzero at $t=q_v^{-1}$ even at a bad place since
$|x|,|y|\le1$ and $|u|,|v'|\le q_v^\theta$.
All higher powers in the logarithm are absolutely summable
there, with a bound $O(\sum_v q_v^{-2+2\theta})$.
Consequently
\[
 \log|\mathcal D(\sigma)|
      =\Re\sum_{f_v=1} a_v\bar b_v q_v^{-\sigma}+O(1)
          \qquad(\sigma\downarrow1).
\]
Indeed the first powers at $f_v>1$ contribute
$O(n\sum_p p^{-2+2\theta})$, and changing a fixed finite
set changes the expression by $O(1)$. By \eqref{eq:plus}
the modulus tends to infinity along a sequence. The preceding
two bounds force $a_v=b_v$ and $\delta_v=d_v$ for the
chosen $v$. Since $p$ was arbitrary outside a finite set,
the match follows, completing Theorem~\ref{thm:mirror}.
\hfill$\square$

\subsection{A trichotomy for every interval length}
\label{ssec:sign}
\sectionopening{In this subsection, we dispense with \eqref{eq:plus}. Under $(\mathcal R)$ the limiting mean in Theorem~\ref{thm:sign} has the same value in $\{-1,0,1\}$ for every interval length $h>0$.}

\begin{theorem}\label{thm:sign}
Assume $(\mathcal R)$ for $A$ as in Theorem~\ref{thm:mirror},
without assuming \eqref{eq:plus}. Then
\[
       \lim_{P\to\infty} M_{P,h}(a\bar b)=\epsilon
                      \quad\text{for every } h>0
\]
with a common $\epsilon\in\{-1,0,1\}$. The value $1$ is
equivalent to a match of $\pi$ and $R$. In particular
a positive upper limit of the real part for a single
length suffices. At the value $-1$, neither $R$ nor $\pi$
has any match, $R$ has projective image $A_5$,
$\det R=\omega$, and for some $\eta>0$
\begin{equation}\label{eq:negsaving}
           \sum_v |a_v+b_v|^2(\log q_v)q_v^{-1+\eta}<\infty
\end{equation}
over all common good primes.
\end{theorem}

\begin{proof}
For any one of the good places where
\eqref{eq:twoRecurrences} holds, the transforms
\[
 (a_v-b_vq_v^z)\frac{e^z-1}{z}\mathcal D(1+z),\qquad
 (\delta_v-d_vq_v^{2z})\frac{e^z-1}{z}\mathcal D(1+z)
\]
extend holomorphically to $\Re z>-c$ with $c$ given just
after those recurrences. Indeed integrate the two differences
against $e^{-zU}$ on the whole real line, using exponential
decay on the right and eventual vanishing on the left.
The second multiplier is not identically zero, so division
gives meromorphic continuation of $\mathcal D(1+z)$, even
at the nonzero multiples of $2\pi i$. None of these
possible singularities has been assumed removable.
The local calculation above gives
\[
          D_{a\bar b}(z)=-\mathcal D'(1+z)/\mathcal D(1+z)
                         +E(z)
\]
with $E$ holomorphic near the imaginary axis. The extra
$\log q_v$ in the higher-power and higher-degree estimates
again changes the exponent by an arbitrarily small amount.
Here $\mathcal D$ is nonzero far to the right. Consequently
\eqref{eq:rescond} holds with
$n_\tau=-\ord_{1+i\tau}\mathcal D$.

Apply Proposition~\ref{prop:sharpres} with $t=a$. In fact
$\mathcal D(s)$ is holomorphic in $\Re s>1-c$ except
possibly for a simple pole at one. The zeros of the
second multiplier are all on $\Re z=0$ since both
determinants are unitary. On that line the proposition
rules out poles and zeros at every nonzero ordinate.
At a pole at $1$ both displayed multipliers must vanish
there. More precisely, $z=0$ is a removable point of
$(e^z-1)/z$ with value one, so the trace and determinant
identities hold at $v$. The calculation works with each
eligible rational prime in turn, since deleting finitely
many different factors changes the functions by quotients
regular and nonzero at one. Thus $\epsilon=1$ implies
a match, and the converse follows by the second prime mean
on intervals.

At $\epsilon=-1$ we have already proved the assertion
on $R$ and the determinants. If $\pi$ had an Artin match
of its own, Chebotarev in the compositum of the two fields
would give a nonnegative character inner product, impossible.
In particular $R$ has nonsolvable image. To quantify the
error, let $S$ include the primes over the deletions in
$\mathcal D$, all bad primes and the archimedean places.
Write $\mathcal D^S$ for the same series with all factors
in $S$ deleted. With $A_0=\operatorname{Ad}R$ put
\begin{align}
 H(s)&=L^S(s,A_0)\mathcal D^S(s)^2,\notag\\
 V(s)&=L^S(s,\pi\times\widetilde\pi)
                 \zeta_F^S(s)\zeta_F^S(2s)^2H(s).
                 \label{eq:negV}
\end{align}
Here $\operatorname{Ad}R$ is the representation on
trace-zero endomorphisms. Its $L$-function is regular and
nonzero at one. For an explicit verification write $K/F$ for
the projective field and work in $\Gal(K/F)=A_5$.
With $J$ a Klein four subgroup and $B$ of order five,
\begin{equation}\label{eq:negAd}
       A_0+\Ind_{B}^{A_5}\lambda=\Ind_J^{A_5}\xi
\end{equation}
as characters for suitable nontrivial lines $\lambda,\xi$.
Indeed the right side takes values $15,-1,0,0$ at orders
$1,2,3,5$ by the calculation in
Subsection~\ref{ssec:singleind}. The adjoint has values
$3,-1,0$ at the first three. At order five let $z$ be
the ratio of the two eigenvalues of a lift of a generator.
The adjoint value is $1+z+z^{-1}$. Choose $\lambda$ with
value $z^2$ on the generator. Its induction gives
$z^2+z^{-2}$ there by the two fixed cosets, and the same
calculation with $z$ replaced by $z^2$ treats the other
class. At the first three orders its values are $12,0,0$.
Thus $L^S(s,A_0)$ is the quotient of two nontrivial
Hecke functions by induction, with the indicated omissions,
and the assertion follows from Lemma~\ref{lem:means} and
the analytic facts used there.

The simple zero of $\mathcal D^S$ cancels both simple
poles at one, so $V$ is regular and nonzero there. For
$v\notin S$ denote the two power traces by $a_{v,j},b_{v,j}$
with $a_{v,1}=a_v$, $b_{v,1}=b_v$. Then
\begin{equation}\label{eq:negnorm}
       -\frac{V'}V(s)=\sum_{v\notin S}\sum_{j\ge1}
         |a_{v,j}+b_{v,j}|^2(\log q_v)q_v^{-js}
                       \qquad(\Re s>1).
\end{equation}
Indeed $\zeta_F^S L^S(A_0)$ contributes $|a_{v,j}|^2$,
the Rankin--Selberg product contributes $|b_{v,j}|^2$,
and the factor $\zeta_F^S(2s)$ cancels the numerator in
the local formula for $\mathcal D^S$ by equality of
determinants. The cross product $a_{v,j}\bar b_{v,j}$
is real because both power traces satisfy
$x=d_v^j\bar x$. Absolute convergence follows by
Cauchy--Schwarz from the two squared sums.

A nonnegative Dirichlet series with finite abscissa
must be singular there. Indeed a holomorphic extension
across the abscissa would give a Taylor disk centered
slightly to the right and extending strictly to its left.
Evaluate the Taylor series at a real point to the left.
All terms after termwise differentiation on the right
have the same sign in this expansion, so summing in the
other order gives convergence of the Dirichlet series
there. This contradiction applied at one proves convergence
of \eqref{eq:negnorm} at $1-\eta$ for some $\eta>0$.
Its first powers give \eqref{eq:negsaving}.
\end{proof}

\begin{corollary}\label{cor:negpole}
In the negative case suppose the germ $H$ of
\eqref{eq:negV} admits meromorphic continuation along
the real interval $[1/2,1]$. Then $H$ has a pole in
$(1/2,1)$ or a pole of order at least two at $1/2$.
In particular the negative case is impossible if
$\mathcal D^S$ continues holomorphically along that
interval and the Hecke function for $\lambda$ over
$K^B$ has no zero on $(1/2,1)$ and at most a simple
zero at $1/2$.
\end{corollary}

\begin{proof}
If $H$ has no pole on the open interval, $V$ has none
there by \cite[Theorem 3.1, p.~6]{Thorner}. The local
factors deleted from the Rankin--Selberg product only
multiply it by polynomials. If the abscissa of
\eqref{eq:negnorm} exceeded $1/2$, it would be in this
interval and the positive series would have a pole there.
Its residue would be positive by approach from the right,
forcing a pole of $V$, impossible. Hence the series
converges for every real $\sigma>1/2$.

The terms $j=2$ give a lower bound as
$\sigma=1/2+u\downarrow1/2$. In fact
$b_{v,2}-a_{v,2}=b_v^2-a_v^2$ and, writing
$\Delta_v=b_v+a_v$, we obtain
\[
 |a_{v,2}+b_{v,2}|^2\ge
       4|a_{v,2}|^2-O(|\Delta_v|+|\Delta_v|^2)
\]
by keeping the constant and linear terms in the square
of $2a_{v,2}+\Delta_v(\Delta_v-2a_v)$. The error is
summable against $(\log q_v)/q_v$ by \eqref{eq:negsaving}
and Cauchy--Schwarz, using
$\sum_v(\log q_v)q_v^{-1-\eta}<\infty$. Also
$a_{v,2}=d_v(\tr A_0(\Frob_v)-1)$.
The character of $A_0$ has squared norm one and mean
zero, by its values in the proof of \eqref{eq:negAd}
and the class sizes $1,15,20,12,12$. Thus $|a_{v,2}|^2$
has mean two. By the interval formula for class functions
in Proposition~\ref{prop:sharpres}, also allowing the
summable higher degrees, and the passage to the residue
pairing there,
\[
 \liminf_{u\downarrow0}u
       \left(-\frac{V'}V(1/2+u)\right)
 \ \ge\ \lim_{u\downarrow0}4u
      \sum_{v\notin S}\frac{|a_{v,2}|^2\log q_v}{q_v^{1+2u}}
 \ =\ 4 .
\]
The continuation along the real axis agrees with the
series up to the endpoint by uniqueness. Hence $V$
has a pole of order at least four at $1/2$. The factor
$\zeta_F^S(2s)^2$ contributes only two, while the other
factors outside $H$ are regular there. This proves the
order assertion. The final implication follows from
\eqref{eq:negAd} since the Hecke numerator is holomorphic
and the omitted factors are nonzero and regular on this
interval.
\end{proof}

This last continuation condition goes beyond the narrow
strip obtained from the recurrences. No general exclusion
of the negative case is used.

\subsection{Reflection at sparse heights}
\label{ssec:sparsescalerefl}
\sectionopening{In this subsection, we restrict the reflection estimates to the heights $B_m=\exp(\rho^m)$ in Corollary~\ref{cor:sparseheight}.}

\begin{corollary}\label{cor:sparseheight}
In Theorem~\ref{thm:mirror} put $a=2\ell-2k^2$ and
$\rho=1+1/(2a)$. It suffices to impose $(\mathcal R)$ for
$B=B_m=\exp(\rho^m)$ at all sufficiently large positive
integers $m$. At each such scale it suffices to have
$|\mathcal Q|\ge Q B^{-k^2/2}$ and to allow the height
$T=T_{\mathfrak q}$ to vary with the modulus, remaining
common to its twists. This weaker reflection hypothesis
also suffices in Theorem~\ref{thm:sign}, without
\eqref{eq:plus}.

Suppose also that $R$ has projective image $A_5$.
In the presence of \eqref{eq:plus}, the following is an
equivalent criterion for a match. For some $k,\ell$ as before
and some fixed $0<\epsilon\le1$, for all sufficiently
large $m$ there are $T_{\mathfrak q},\mathcal Q$ as just
specified at $B=B_m$ such that for every twist
of positive weight for these primes
\begin{equation}\label{eq:band}
 \Lambda_F(s,R,\psi)\ \text{has no pole for}\quad
  1/2\le\Re s\le1,\qquad |\Im s-T_{\mathfrak q}|\le B^{1+\epsilon}.
\end{equation}
Here we use the primitive twisted completion defined in
Section~\ref{sec:analytic}. In particular the criterion only
compares zeros of the two Hecke completions of
Theorem~\ref{thm:zeros} on the indicated rectangles.
If the match fails despite \eqref{eq:plus}, then for each fixed
$k,\ell,\epsilon$ as above and infinitely many $m$, all but fewer than $Q B^{-k^2/2}$ of the degree-one
primes in the admissible interval have
$\gg B^{k-1-\epsilon}$ distinct pole ordinates among their
twists in the enlarged height interval
$[B^k/2,3B^k]$ with real parts in $[1/2,1]$.
\end{corollary}

\begin{proof}
For the moment retain the original $T,\mathcal Q$ ranges.
For $B=B_m$ the arguments giving
\eqref{eq:twoRecurrences} work uniformly with $U$ replaced
by $U'\in[U,U+\tfrac12\log B]$. All fixed translates lie
in the integration range of \eqref{eq:mirrorcondition}
and the short norms still satisfy the bound $Z$. In the
long estimate replace $Y$ throughout by $e^{U'}$, increasing
the bound on $\sqrt Y/Q$ by at most $B^{1/4}$, which leaves
the claimed saving. The chosen prime may depend on $U'$.
Since $a\log B_{m+1}=a\log B_m+\tfrac12\log B_m$, these
intervals cover a half-line. The error bound $O(B^{-1/30})$
is $O(\exp(-U'/(30(a+1/2))))$ since
$U'\le(a+1/2)\log B$. This gives the required Laplace
continuation also for Theorem~\ref{thm:sign}.

To allow the smaller family and independent heights only
the long sum estimate needs adjustment. For fixed $x$
remove $(N\mathfrak n)^{-iT_{\mathfrak q}}$ from the first
lattice function and include it with the phase
$(N\mathfrak m)^{iT_{\mathfrak q}}$ in the smooth factor.
The remaining phase from $z_\psi(j)$ is constant for each
modulus after separating the character. The same integrations
by parts bound the Fourier coefficient of each mode
$b\in\Z^{2n}$ by
\[
       C B^{(2n+2)k}(1+|b|)^{-2n-2}
\]
simultaneously for all primes. For that mode include the
coefficient in $\lambda_{\mathfrak q}$ in the definition
of $g$. As each nonzero difference still has at most one
prime divisor from $\mathcal Q$, the new bound for $\|g\|_2$
is this last display times $O(e^{U'/2})$. Summing over the
modes and dividing by the smaller family size gives an
integrated off-diagonal error
\[
 \ll B^{1+(2n+2)k+k^2/2+o(1)}e^{U'/2}/Q
 \ll B^{5/4+(2n+2)k-k^2/2+o(1)}
 \ll B^{-1/3}.
\]
At an individual prime all the other arguments use only
its own height. This proves the first assertion.

A match gives \eqref{eq:band} by
Proposition~\ref{prop:twists}. Conversely consider the
quotient of the Hecke functions in \eqref{eq:inductionanalytic},
with $r=R$ and $\chi=\psi$. Their degrees over $F$ are
twelve and ten. For the Hecke functional equations use
\cite[Theorem 5.22, p.~38, and pp.~21--24]{Poonen} with
the normalization and order bound of \cite[\S3.1, p.~5]{Thorner}.
Indeed the local dual of a unitary character times $|\cdot|^s$
is its conjugate times $|\cdot|^{1-s}$. At a finite prime
of conductor exponent $j$, the Gauss sum calculation there
gives a unit phase times $q^{j(1/2-s)}$ for additive conductor
$\OO_v$. At $j=0$ the test function $\mathbf1_{\OO_v}$
gives the same formula with phase one. Changing the additive
conductor for the trace character contributes fixed powers
from the different. At infinity the phases are constant
in $s$ by \cite[(2.18), p.~8]{Humphries}. At each finite
place over $\mathfrak q$
the fixed inducing characters are unramified, and the fields
there are unramified over $F$, for large $B$.

The pullback
of $\psi$ has conductor exponent one. Indeed reduction of
the norm on units is the surjective finite-field norm, since
the reduction of the multiplication matrix computes that
norm, and a generator maps to a generator by raising to the
ratio of the multiplicative group orders. Thus the two
conductor norms grow by $(N\mathfrak q)^{12}$ and
$(N\mathfrak q)^{10}$ respectively, by summing residue
degrees. Twisting elsewhere leaves unit restrictions unchanged.
The quotient therefore has the same functional equation
shape as in the cusp calculation with
$D_\psi=D_0(N\mathfrak q)^2$ for a fixed positive $D_0$,
and the gamma factors are of that same form with the
parities supplied by $R$. At the new prime the twisted
inertia invariants are zero, so the coefficients in
\eqref{eq:waves} are precisely the twisted finite ones.

Write $P,Q'$ for the two finite Hecke functions in this
proof only. They are entire as shown in
Theorem~\ref{thm:zeros}. On $-3\le\Re s\le7$ both satisfy
\[
        |P(s)|+|Q'(s)|\ll B^C(2+|\Im s|)^C
\]
for a fixed $C$. On the right this follows by absolute
convergence, and on the left by the Hecke functional equations
and Stirling, since the degrees are fixed, the conductors
are bounded by a fixed power of $B$ and the shifts have
imaginary parts $O(\sqrt B)$. On the full strip use the
same Gaussian and maximum principle as for the cusp, dividing
now by a power of $s+4$.

Write $T=T_{\mathfrak q}$ and $H=B^{1+\epsilon}/2$. By \eqref{eq:band}, the functional
equation and absolute convergence to the right of one, the
completed quotient has no poles at any point of
$|\Im s-T|\le2H$. The finite quotient has none either, since
the reciprocal gamma factors are entire. For
$|\tau-T|\le H$ and on disks about $2+i\tau$ of radii
between four and five the preceding bound is $O(B^{C'})$.
At the center $|Q'(2+i\tau)|\gg1$ by absolute Euler
convergence uniformly in the unitary characters. As in
Proposition~\ref{prop:twists}, the boundary mean of
$\log^+|P/Q'|$ is $O(\log B)$ on a circle avoiding zeros of
$Q'$, by the mean inequality for $\log|Q'|$.
Inside radius three the Poisson kernel is bounded by seven
times its mean. Thus $|P/Q'|\ll B^{C''}$ on the part of
$-1/2\le\Re s\le3/2$ with $|\Im s-T|\le H$.

In the proof of reflection for a cusp form, truncate the
initial integral at $|\Im s|=H$ in the variable measured
from $s_*$. Move that segment to $\Re s=-1$ and then extend
to the whole new line. The two discarded tails and the two
horizontal integrals are $O(B^{-100})$. Indeed all elementary
powers involving $x$ and the conductor are bounded by fixed
powers of $B$, the horizontal edges have the polynomial bound
just proved, and the two vertical lines have polynomial
bounds from absolute convergence and the functional equation.
The weight has arbitrarily high decay in $|\Im s|/B$, which
is at least $B^\epsilon/2$ on all four pieces. The rest of
the calculation uses only the dual series, the gamma factors,
\eqref{eq:reflsize} and Lemma~\ref{lem:unitkernel}. It gives
\eqref{eq:mirrorcondition} with these $T_{\mathfrak q},\mathcal Q$. The first
part of the corollary now gives the match.

Finally if the match fails, infinitely often fewer than
$Q B^{-k^2/2}$ primes admit any pole-free choice of
$T_{\mathfrak q}$. For each remaining prime take a grid
in $[B^k,2B^k]$ of spacing $3B^{1+\epsilon}$. At every
grid point a twist has a pole in its rectangle, and the
height intervals are disjoint. This gives the asserted
count. The fixed-field prime estimate above shows that the
exceptional fraction tends to zero along these scales.
\end{proof}

\section{Criteria for degree-two candidates by the reflection condition}\label{sec:candidates}
\sectionopening{In this section, we use the averaged reflection condition $(\mathcal R)$ defined before Theorem~\ref{thm:mirror} to determine whether a degree-two candidate matches $\pi$. A single family of equations determines whether the class function built from one character of a sextic field is the character of a two-dimensional representation, and under $(\mathcal R)$ that representation matches $\pi$ if and only if a correlation bound holds (Theorem~\ref{thm:sixtrace} and Corollary~\ref{cor:sixsignal}).
\par
We give criteria by simultaneous matrix coefficients at a few primes (Propositions~\ref{prop:sixenergy}, \ref{prop:pairedenergy} and~\ref{prop:twoadaptive}), exclude a negative comparison (Propositions~\ref{prop:adjacent} and~\ref{prop:ressign}), and treat translates of an arbitrary bounded map (Theorem~\ref{thm:seven}).}
\subsection{One sextic character and two degree-two candidates}
\label{ssec:sixline}
\sectionopening{In this subsection, we use \eqref{eq:sixcheck} to recognize a character of degree two in Theorem~\ref{thm:sixtrace}. Corollary~\ref{cor:sixsignal} then gives a criterion for a match under $(\mathcal R)$.}

Here is a finite construction for the nonsolvable
case using only one character in the degree-six
list of Lemma~\ref{lem:raylist}. The construction
uses the permutation action on the six conjugate
fields. It does not require automorphic induction
from any of them.

Let $P/F$ be Galois of group $A_5$, let $M$ be
the sextic fixed field of a normalizer of a
subgroup of order five and let $\lambda$ be a
finite-order character of $G_M$. Fix a finite
Galois quotient $G$ over $F$ recording $P$,
$U=\Ind_{G_M}^{G_F}\lambda$ and a prescribed
finite determinant $\delta$, in applications
the central character of $\pi$. Write
$N=\ker(G\to A_5)$, $A(g)=\tr U(g)$ and
$h=\ord(\bar g)$ for the order of the image
in $A_5$. The two conjugacy classes of order
five can be assigned the values
$(-1+\sqrt5)/2$ and $(-1-\sqrt5)/2$ in either
order. Denote such an assignment by $\tau$.
Define the class function
\begin{equation}\label{eq:sixtrace}
 t(g)=
 \begin{cases}
      A(g)/3 & h=1,\\
      0      & h=2,\\
      -A(g^3)/(6\delta(g)) & h=3,\\
      \tau(\bar g)A(g) & h=5 .
 \end{cases}
\end{equation}

\begin{theorem}\label{thm:sixtrace}
The single family of equations
\begin{equation}\label{eq:sixcheck}
              A(g^2)=-6\delta(g)
                         \qquad(h=2)
\end{equation}
is necessary and sufficient for $t$ to be the
character of a two-dimensional representation
of determinant $\delta$. If it holds, both
assignments give irreducible representations
of projective field $P$, and $U$ is the
normalized fifth symmetric power
$\Sym^5 V\otimes\delta^{-2}$ of either one $V$.
Every icosahedral representation of conductor
dividing $\nn$ occurs in this way from one
of the sextic entries in Lemma~\ref{lem:raylist}.
\end{theorem}
\begin{proof}
Necessity follows from $t(g)=0$ and
$t(g^2)=t(g)^2-2\delta(g)$ at an involution
of the quotient. Assume \eqref{eq:sixcheck}.
As $U$ is unitary in its coset basis, equality
in the triangle inequality gives
$U(g)^2=-\delta(g)1_6$ there. The matrices
$U(n)$ for $n\in N$ are diagonal. Applying
the last identity also to $gn$ gives
\[
       U(g)^{-1}U(n)U(g)=\delta(n)U(n)^{-1}.
\]
Thus conjugation on $U(N)$ factors through $A_5$,
and all involutions induce the same automorphism.
Since they generate the perfect group $A_5$,
the action is trivial. By transitivity on the
six lines, $U(n)=c(n)1_6$ with $c$ a conjugation
invariant character satisfying $c(n)^2=\delta(n)$.
In particular $t(ng)=c(n)t(g)$, using this
square identity also in the third line of
\eqref{eq:sixtrace}.

For $h=3,5$ let $y$ lift an involution inverting
$\bar g$. Applying \eqref{eq:sixcheck} to $yg$
and $y$ gives
\[
                   c(ygy^{-1}g)=\delta(g).
\]
If $h=5$ the permutation of the six subgroups
of order five fixes only the subgroup generated
by $\bar g$, since its normalizer has a unique
subgroup of that order. Thus $A(g)$ is the
eigenvalue $a$ on the corresponding line, which
$y$ preserves. The displayed relation gives
$a^2=\delta(g)$, and $a^5=c(g^5)$. For $h=3$
put $a=c(g^3)/\delta(g)$. Directly $a^2=\delta(g)$
and $a^3=c(g^3)$.

On the full preimage of each such cyclic subgroup,
$t$ is therefore the sum of two distinct lines.
Their values on $N$ are $c$, and on $g$ they are
$az,az^{-1}$ where $z$ is a primitive $h$th root
with $z+z^{-1}=-1$ for $h=3$ or
$z+z^{-1}=\tau(\bar g)$ for $h=5$. Indeed these
prescriptions respect the relation for $g^h$
and conjugation of $N$. For every power of $g$
of order $h$ modulo $N$, the corresponding scalar
$a$ is raised to that power. At order five this
also follows from uniqueness of the fixed line.
Squaring interchanges the two classes of order
five since the normalizer acts by identity and
inversion. This verifies \eqref{eq:sixtrace} on
the whole preimage. At $h=2$ the two values on
$g$ are opposite square roots of
$c(g^2)=-\delta(g)$.

The class sizes give
\[
       \|t\|^2=
       \frac{4+20+12\big(((-1+\sqrt5)/2)^2+
                         ((-1-\sqrt5)/2)^2\big)}{60}=1 .
\]
We now prove integrality. Only irreducibles $W$ with
$W(n)=c(n)1_W$ on $N$ can pair nontrivially
with $t$, by averaging against $\bar c$ over
$N$ and using invariance of $c$. Let $n_W$
be the dimension of such a $W$. Lifts $x,y$
of distinct commuting involutions satisfy
$c([x,y])=-1$ by comparison of the scalar matrices
$U(xy)^2$ and $U(x)^2U(y)^2$ using the three
involutions. Thus $W(x),W(y)$ anticommute,
so $n_W$ is even by determinants.

Let $\alpha,\beta$ be the inner products of
$t$ with $\chi_W$ over the preimages of cyclic
subgroups of orders three and five respectively.
They are even. In each case conjugation by $y$
interchanges the two lines just computed, since
on a value $u$ at $g$ it induces $u\mapsto
\delta(g)/u$. Their multiplicities in $W$ are
therefore equal. There are ten subgroups of
order three and six of order five, each type a
single conjugacy orbit. Subtracting the common
scalar part for each subgroup gives
\[
 \langle t,\chi_W\rangle
 =\frac{2n_W+10(3\alpha-2n_W)+6(5\beta-2n_W)}{60}
 =\frac{\alpha+\beta-n_W}{2}\in\Z .
\]
The norm and $t(1)=2$ now prove irreducibility
and positivity, and the computed lines give
the determinant and the projective kernel.

For the asserted identification of $U$ observe
that $A(g)$ vanishes at $h=2$ by anticommutation,
and at $h=3$ by the absence of fixed cosets.
At $h=1,5$ it is $6c(g),a$ respectively.
These are exactly the traces of the normalized
fifth power by the table preceding
\eqref{eq:twelvedecomp}. Conversely for a given
icosahedral representation use the sextic line
extending the scalar character constructed in
Lemma~\ref{lem:raylist}. The equation \eqref{eq:sixcheck} holds
since every lift of an involution in the given
two-dimensional representation has opposite
eigenvalues. The scalar $c$ is the original
scalar character, and at odd orders the factor
$a$ is the unique square root of the determinant
with $a^h=c(g^h)$. Thus one of the two
assignments recovers the original trace.
\end{proof}

In particular, a match of projective image
$A_5$ with given finite conductor is equivalent
to the weighted criterion \eqref{eq:weighted} for
one of the functions \eqref{eq:sixtrace} with
$\delta=\omega$ and $\nn$ that conductor of $\pi$.
Indeed the reverse implication uses
Theorem~\ref{thm:cyclic}. Its power identity
forces \eqref{eq:sixcheck} even if that equation
is not imposed, since the determinant there
equals $\omega$. At a good prime of order three
the $A(g^3)$ in this criterion uses the two primes
of relative degree three, with multiplicity
three each. This follows from the two three-cycles
in the coset action.

We next give a conditional criterion using only primes
of relative degree one in the sextic field in
the correlation. For a class function $X$ put
\[
       p_X(\sigma)=
       L_\sigma^{-1}\Re\sum_{f_v=1}
          X(\Frob_v)\overline{b_v}\,q_v^{-\sigma}.
\]
Use the notation of Theorem~\ref{thm:sixtrace},
assume \eqref{eq:sixcheck}, and let $t,t'$ denote
the two candidates. Set
\[
     D=t\,\mathbf1_{h\in\{1,5\}},\qquad
     D_0=t\,\mathbf1_{h=1}.
\]
At the primes used for $D$ the value $A(g)$ is
the sum of the values of $\lambda$ on the primes
of relative degree one by the fixed coset formula.

\begin{corollary}\label{cor:sixsignal}
The representation with trace $t$ matches $\pi$
if and only if it satisfies $(\mathcal R)$ and
\begin{equation}\label{eq:sixsignal}
         \limsup_{\sigma\downarrow1}p_D(\sigma)>
                                      \sqrt{2}/3 .
\end{equation}
If $(\mathcal R)$ is known for both candidates,
a match with $t$ is equivalent to
\begin{equation}\label{eq:sixboth}
 \limsup_{\sigma\downarrow1}p_{t-t'}(\sigma)>0,
 \qquad
 \limsup_{\sigma\downarrow1}p_{D_0}(\sigma)>-1/15 .
\end{equation}
The first comparison in \eqref{eq:sixboth} uses
only the order-five primes. In either assertion
the sparse version of reflection in
Corollary~\ref{cor:sparseheight} suffices.
\end{corollary}

\begin{proof}
By the class sizes,
$\|D\|^2=\langle D,t\rangle=2/3$ and hence
$\|D-\frac23t\|^2=2/9$. Cauchy--Schwarz, the
second moment of Lemma~\ref{lem:means} and
Chebotarev give
\[
        p_D(\sigma)\le
      \tfrac23 p_t(\sigma)+\sqrt2/3+o(1).
\]
Thus \eqref{eq:sixsignal} implies \eqref{eq:plus}
and Theorem~\ref{thm:mirror} gives the match.
Conversely a match gives reflection by that
theorem and $p_D\to 2/3$.

When both reflections hold, $p_t,p_{t'}$ tend
to their respective signs in
Theorem~\ref{thm:sign}. In fact in its proof the
order of $\mathcal D$ at one is minus the sign,
and the logarithm of its modulus divided by
$L_\sigma$ differs from the corresponding
$p$ by $o(1)$. Thus the strict inequality for
$t-t'$ forces either the sign $1$ for $t$ or
the sign $-1$ for $t'$. In the latter case
\eqref{eq:negsaving} implies
$p_{D_0}\to-\langle D_0,t'\rangle=-4/60$ by
Cauchy--Schwarz, contrary to \eqref{eq:sixboth}.
This proves sufficiency. A match with $t$ gives
limits $1$ and $1/15$ in the two conditions by
orthogonality and Chebotarev.
\end{proof}

In the use of the second condition, reflection for the
other candidate is an extra hypothesis. The
positive prime comparison in the first condition
requires no hypothesis on the other candidate.

In fact one order-five class suffices. Take the
class $\mathcal C$ in $A_5$ on which $\tau$ has
value $(-1-\sqrt5)/2$. Put $X=t\mathbf1_{\mathcal C}$,
using the inverse image in $G$. Then
\[
       c=\|X\|^2=\langle X,t\rangle
          =\frac{12}{60}\frac{3+\sqrt5}2
          =\frac{3+\sqrt5}{10}.
\]
Under $(\mathcal R)$ for $t$ a match is equivalent to
\begin{equation}\label{eq:onefifth}
      \limsup_{\sigma\downarrow1}p_X(\sigma)>
                 \frac{\sqrt{4+\sqrt5}}{5}.
\end{equation}
Indeed $\|X-ct\|=\sqrt{c(1-c)}=\sqrt{4+\sqrt5}/5$,
so the same estimate bounds $p_X$ by
$cp_t+\sqrt{c(1-c)}+o(1)$. In the matching
case $p_X\to c>1/2>\sqrt{c(1-c)}$. Thus one
can also use threshold $1/2$. Only the unique
degree-one prime of $M$ above each prime used
is needed to evaluate the character here.

\subsection{Simultaneous matrix coefficients at a few primes}
\label{ssec:fewmatrix}
\sectionopening{In this subsection, we compare matrix coefficients at several primes simultaneously, first fixing $x$ before the draws and choosing $y$ afterwards, then allowing both vectors to depend on the draws (Propositions~\ref{prop:sixenergy} and~\ref{prop:twoadaptive}).}

We give another formulation of the missing prime
comparison. We use only ordinary finite-dimensional unitary
representations. The idea of drawing primes at random, taking matrix
coefficients there and comparing signs comes from the
formalization mentioned at the start
of Section~\ref{sec:reflection}.

Draw a common good prime $v$ of absolute degree one
with probabilities proportional to $q_v^{-\sigma}$,
$\sigma>1$, and then draw $g$ uniformly in its
Frobenius class in $G$. Write $\mathbb E_\sigma$
for expectation. The total normalizing weight
is $(1+o(1))L_\sigma$ as $\sigma\downarrow1$.
In particular
\[
 \mathbb E_\sigma|b_v|^2\longrightarrow 1,\qquad
 \mathbb E_\sigma Z(g)\longrightarrow
               |G|^{-1}\sum_{g\in G} Z(g)
\]
for every fixed function $Z$ on $G$, by
Lemma~\ref{lem:means} and Chebotarev. We can omit
any fixed finite set. All inner products are
linear in the first argument.

Assume \eqref{eq:sixcheck} with $\delta=\omega$,
and write $V$ for a chosen candidate with character
$t$. Thus $t(g)\overline{b_v}$ is real. Indeed both
traces $z$ satisfy $z=\delta(g)\bar z$, by unitarity
of $V$ and the contragredient identity for $\pi_v$.
Form $A_{12}$ by the induction of degree twelve
in \eqref{eq:twelvedecomp} with degree-two
constituent $V$. We can use the same quotient
$G$, since the inducing character is an eigenline
character of $V$ on the preimage of the group of
order five. Put
\[
                 W=A_{12}\otimes 1_{\C^2}.
\]
Here the second factor is a trivial representation.
Take $m$ independent draws $(v_j,g_j)$ of the above
kind. In the unit ball of $W$ put
\begin{align}
 \mathcal E_m(\sigma)
    &=\inf_{\|x\|\le1}\mathbb E_\sigma
         \min_{\substack{\|y\|\le1\\\Re\langle x,y\rangle\ge0}}
                    \max_{1\le j\le m} e_j(x,y),\label{eq:energyfew}\\
 e_j(x,y)&=\left|\langle W(g_j)x,y\rangle
                                -b_{v_j}/2\right|^2 .\notag
\end{align}
Thus $x$ is fixed before any of the draws, whereas
one $y$ can be chosen after seeing all of them.
The minimum exists by compactness and all the
draws range over a countable set.

\begin{proposition}\label{prop:sixenergy}
Suppose $(\mathcal R)$ holds for $V$. Then $V$
matches $\pi$ if and only if
\begin{equation}\label{eq:energygap}
 \liminf_{\sigma\downarrow1}\mathcal E_6(\sigma)
                <\left(\tfrac12-\sqrt{7/32}\right)^2.
\end{equation}
The same conclusion holds for $W=V\otimes 1_{\C^2}$
with five draws and $6/25$ in place of $7/32$.
\end{proposition}
\begin{proof}
For a match choose orthonormal bases $e_i,f_i$ in
$V,\C^2$ respectively and set
$x=y=(e_1\otimes f_1+e_2\otimes f_2)/\sqrt2$.
The coefficient is $t(g_j)/2$. The maximum is
bounded by the sum and the exceptional primes
have total probability tending to zero, giving
limit zero.

For the converse put $B_\sigma=\mathbb E_\sigma
[\overline{b_v}W(g)]$. By conjugation invariance
and Schur's lemma this operator on each irreducible
summand $T$ is the scalar
\[
        \mathbb E_\sigma[\overline{b_v}\tr T(g)]/\dim T .
\]
Its modulus is at most $(1+o(1))/\dim T$ by
Cauchy--Schwarz and character orthogonality.
If there is no match, the scalar on $V$ tends
to $0$ or $-1/2$ by Theorem~\ref{thm:sign}
and the Abel limit in the proof of
Corollary~\ref{cor:sixsignal}. In the first case
$\|B_\sigma\|\le1/4+o(1)$ by
\eqref{eq:twelvedecomp}, with bound $o(1)$
if we use just the two copies of $V$. In the
second case $B_\sigma=-P/2+o(1)$ in operator
norm, where $P$ projects onto the $V$-isotypic
space. Indeed \eqref{eq:negsaving} gives
$\mathbb E_\sigma |b_v+t(g)|^2=o(1)$, so all
the other scalars tend to zero.

For a fixed $x$ set
$Y=m^{-1}\sum_j\overline{b_{v_j}}W(g_j)x$.
For any $\lambda\ge0$, independence gives
\begin{equation}\label{eq:energysecond}
 \mathbb E_\sigma\|Y+\lambda x\|^2
 =\frac{\mathbb E_\sigma|b_v|^2\|x\|^2-\|B_\sigma x\|^2}{m}
                  +\|(B_\sigma+\lambda I)x\|^2 .
\end{equation}
In the first case use $\lambda=0$. The right
side is at most $1/6+(5/6)/16+o(1)=7/32+o(1)$,
or $1/5+o(1)$ in the five-draw variant. In the
second case take $\lambda=(1-1/m)/4$. The
coefficient of $\|Px\|^2$ cancels, leaving the
upper bound $1/m+\lambda^2+o(1)$. This is at most
$7/32+o(1)$ for $m=6$, and $6/25+o(1)$ for $m=5$.

For the minimizing $y$ we have
$\Re\langle Y,y\rangle\le\|Y+\lambda x\|$.
Subtracting its left side from
$(2m)^{-1}\sum_j|b_{v_j}|^2$ and applying
Cauchy--Schwarz, first in the index and then
in the draws, gives
\[
 \tfrac12\mathbb E_\sigma |b_v|^2
 \le (\mathbb E_\sigma\|Y+\lambda x\|^2)^{1/2}
     +(\mathbb E_\sigma|b_v|^2)^{1/2}
       \left(\mathbb E_\sigma\max_j e_j(x,y)\right)^{1/2}.
\]
All bounds are uniform in the chosen $x$.
Taking the infimum proves the two assertions.
\end{proof}

There is a useful sufficient condition for
\eqref{eq:energygap} in terms of successive
choices. Start in any allowed state at depth zero,
with an assigned $x$ in the unit ball, and suppose
one can continue to depth $J$. At every state of
depth less than $J$ take six fresh independent
draws. Suppose one can assign an admissible common
$y$, a nonnegative number $r$ with conditional
expectation at most $\delta_0$ given the state
and its past, and six allowed successor states
with assigned vectors $x_j$ satisfying
\begin{equation}\label{eq:energygain}
           \|x_j\|^2\ge \|x\|^2+e_j(x,y)-r.
\end{equation}
Follow a successor with maximal $e_j$. The expected
increase of squared norm at every step is at least
$\mathcal E_6(\sigma)-\delta_0$ by the order of the
choices in \eqref{eq:energyfew}. Summing gives
$\mathcal E_6(\sigma)\le 1/J+\delta_0$.
It suffices to have this construction along
$\sigma\downarrow1$ with, for instance, $J=1000$
and $\delta_0\le 1/30000$, since their resulting
bound is strictly below \eqref{eq:energygap}.
This specifies an additional construction needed
to use an iteration. The prime second moment alone
does not give \eqref{eq:energygain}.

\begin{proposition}\label{prop:pairedenergy}
In two copies of $V$ one can instead use two
dependent group elements at a single prime, even
choosing $x$ after the draw. Given $(v,g)$, take
a conjugate $g'$ of $g$ such that
$V(g)+V(g')=t(g)I$. Use $W=V\otimes 1_{\C^2}$,
$v_1=v_2=v$, $g_1=g,g_2=g'$ and put
\[
 r(v,g)=\min_{\substack{\|x\|,\|y\|\le1\\
                         \Re\langle x,y\rangle\ge0}}
           \max_{j=1,2} e_j(x,y).
\]
Under $(\mathcal R)$ for $V$, a match is equivalent to
\begin{equation}\label{eq:pairedthreshold}
       \liminf_{\sigma\downarrow1}\mathbb E_\sigma r(v,g)
                          < (3-\sqrt5)/8 .
\end{equation}
\end{proposition}
\begin{proof}
For scalar $V(g)$ use $g'=g$. For projective
orders three and five use conjugation by a lift
of an element inverting $\bar g$. It interchanges
the two eigenlines, since it normalizes their
unordered pair and does not commute projectively
with $\bar g$. At projective order two use a
different involution in the same Klein four group.
It preserves the unordered pair and cannot fix
both lines separately, since the diagonal torus
modulo scalars has a unique element of order two.
This proves the required identity in every case.

For a minimizing pair put $z=\langle x,y\rangle$.
Addition gives $|b_v-t(g)z|\le2\sqrt{r(v,g)}$.
Since $t(g)\overline{b_v}$ is real the inequality
persists on replacing $z$ by $\Re z\in[0,1]$.
Consequently
\[
 \big(\mathbb E_\sigma|b_v-t(g)/2|^2\big)^{1/2}
 \le 2\big(\mathbb E_\sigma r(v,g)\big)^{1/2}
               +\tfrac12\big(\mathbb E_\sigma|t(g)|^2\big)^{1/2}.
\]
The left side squared is $5/4-p_t(\sigma)+o(1)$.
The right side has lower limit less than
$\sqrt5/2$ under \eqref{eq:pairedthreshold}.
This proves \eqref{eq:plus} and we apply
Theorem~\ref{thm:mirror}. Conversely the same
normalized trace realization as before gives
limit zero for a match.
\end{proof}

In both criteria a sign condition is essential. If
the given values were $b_v=-t(g)$, taking $y=-x$
in the normalized trace construction would fit
all the draws if the condition were dropped.
This remark concerns the criteria themselves
and makes no existence assertion for a cusp
with those values.

We can instead take two independent draws
and use just one copy of $V$. The following criterion
with a smaller error bound does not require a
prescribed relation between the two group elements.

\begin{proposition}\label{prop:twoadaptive}
For two independent draws in \eqref{eq:energyfew}
use $W=V$ and put
\[
 \mathcal E_{\mathrm{pair}}(\sigma)
      =\mathbb E_\sigma
        \min_{\substack{\|x\|,\|y\|\le1\\
                          \Re\langle x,y\rangle\ge0}}
                       \max_{j=1,2}e_j(x,y).
\]
Under $(\mathcal R)$ a match is equivalent to
$\liminf_{\sigma\downarrow1}
\mathcal E_{\mathrm{pair}}(\sigma)<1/640$.
\end{proposition}

\begin{proof}
For a match it suffices at good matching primes
to center the two matrices simultaneously by a
unit vector $x=y$, that is, to give each its
normalized trace as coefficient. In an orthonormal
eigenbasis for the first unitary matrix take
$x=(1,e^{i\alpha})/\sqrt2$. This centers the
first for every $\alpha$. After multiplying the
second by a scalar of modulus one to obtain
determinant one, it has the form
$\left(\begin{smallmatrix}z&w\\-\bar w&\bar z
\end{smallmatrix}\right)$. Its coefficient is
$\Re z+i\Im(we^{i\alpha})$. Choose $\alpha$ to
make this real. This proves centering, so that
the expected error tends to zero as before.

Let $q$ denote the projective image in $A_5$
of a draw. Choose $S_q\in\mathrm{SU}(2)$ lifting
each element of $A_5$ in the given projective representation.
Put $S_1=I$ and $S_{q^{-1}}=S_q^{-1}$ at orders
three and five. Write
\[
      V(g)=c_g S_q,\qquad u_q=\tr S_q,\qquad
      B=b_v/c_g\in\R .
\]
Here $|c_g|=1$ and $c_g^2=\delta(g)$.
Both sides can thus be divided by their
respective phases before comparing them.
Conditional on $q$ write $\mu_q=\mathbb E(B\mid q)$
and $s_q^2=\mathbb E((B-\mu_q)^2\mid q)$.
The probabilities of the values of $q$ are $1/60+o(1)$, so
these moments are bounded uniformly near one.

At order three or five, $B$ has the same law for
$q$ and $q^{-1}$. Indeed conjugation of the
Frobenius representative by a lift of an inverter
preserves the law of the draw and sends $S_q$ to
$S_q^{-1}$ by the exchange of lines used in
Proposition~\ref{prop:pairedenergy}. At order
two the analogous conjugation fixes $q$ and
sends $S_q$ to $-S_q$. Thus $\mu_q=0$ there.
Let $I_q$ be the closed interval between $0$
and $u_q$, and put
\[
     D_q=\operatorname{dist}(\mu_q,I_q)^2,\qquad
     S=\tfrac1{60}\sum_q s_q^2,\qquad
     D=\tfrac1{60}\sum_q D_q .
\]

On two draws with equal $q$ the normalized matrix
coefficients are equal, so the maximal squared
error is at least $(B_1-B_2)^2/16$, of conditional
mean $s_q^2/8$. On draws with mutually inverse $q$ of order three
or five the two matrices add to $u_q I$.
Taking real parts and using
$\Re\langle x,y\rangle\in[0,1]$ gives the lower
bound
$\operatorname{dist}((B_1+B_2)/2,I_q)^2/4$,
of conditional mean at least $D_q/4$ by
convexity. For order two $D_q=0$. For the identity,
both bounds can be added. Indeed the mean of
the two squared errors for the common coefficient
$z=\langle x,y\rangle$ equals
\[
    \frac{(B_1-B_2)^2}{16}
                +\left|z-\frac{B_1+B_2}{4}\right|^2 ,
\]
and the second term is at least the indicated
squared distance divided by four. Thus independence
gives
\[
         \mathcal E_{\mathrm{pair}}(\sigma)
                      \ge (S+2D)/480+o(1).
\]

If there is no match,
$\mathbb E_\sigma(Bu_q)=p_t(\sigma)+o(1)\le o(1)$
by the sign theorem. Also
$\mathbb E_\sigma B^2=1+o(1)$ and the uniform
mean of $u_q^2$ is one. With the uniform norm
on the sixty elements of $A_5$ this gives
\[
    5/4-S+o(1)\le \|\mu-u/2\|^2
                       \le(\sqrt D+1/2)^2 .
\]
For the last inequality project each $\mu_q$ to
$I_q$ and use the triangle inequality. Consequently
$S+2D\ge1+D-\sqrt D+o(1)\ge3/4+o(1)$, giving
the claimed threshold.
\end{proof}

\subsection{Excluding a negative comparison}
\label{ssec:negsplit}
\sectionopening{In this subsection, we exclude the negative alternative of Theorem~\ref{thm:sign} under additional hypotheses, by the two arguments of Propositions~\ref{prop:adjacent} and~\ref{prop:ressign}.}

Here and in the next criteria we need $(\mathcal R)$
for the specified representation $V$ and the
unsigned comparison
\begin{equation}\label{eq:unsigned}
               \limsup_{\sigma\downarrow1}
                         |p_t(\sigma)|>0 .
\end{equation}
Then only two signs remain by Theorem~\ref{thm:sign}.
For example a sufficient condition for
\eqref{eq:unsigned} is \eqref{eq:energygap}
with the constraint $\Re\langle x,y\rangle\ge0$
deleted. Indeed the proof for limiting scalar
zero used $\lambda=0$. Conversely either nonzero
sign gives limit zero in this unconstrained criterion,
using $y=x$ or $y=-x$ and \eqref{eq:negsaving}
in the latter case.

\paragraph{An obstruction even after grouping primes of equal norm.}
For a rational prime $p$ put
\[
          E_p=\sum_{\substack{v\mid p\\f_v=1}}(b_v+a_v),
                    \qquad a_v=t(\Frob_v).
\]
Omit the finitely many rational primes below bad
places. Regardless of reflection, one has
\begin{equation}\label{eq:groupminus}
 \lim_{\lambda\downarrow0}\lambda\sum_p
        |E_p|(\log p)p^{-1/2-\lambda}=\infty ,
\end{equation}
allowing infinite values. Thus there cannot be
exact cancellation up to bounded mass at the
square-root scale, even with cancellation among
the places above $p$. To see this, use the proof
of Theorem~\ref{thm:cyclic} with its class function
equal to $-t$ and only the initial twist $\eta=1$.
Explicitly $A_1$ is the sum of the two negative
logarithmic derivatives of $\pi$ and $V$, with
the latter written by induction of lines as there.
Take the difference with its twist by the norm
pullback of a real quadratic character of $\Q$
trivial at infinity. At unramified rational primes
the coefficient of $p^{-s}$ in the difference is
$(1-\chi(p))E_p\log p$. All even exponents
cancel, and exponents at least three are absolutely
summable at $1/2$ as in that proof. Hence failure
of \eqref{eq:groupminus} gives \eqref{eq:boundary}
for the grouped difference. Gamma factors agree
in the pairs, so Lemma~\ref{lem:boundary} gives
identical logarithmic derivatives. For any large
good unramified rational prime $p$ take $\chi$
from $\Q(\sqrt p)$. At $p$ all the twisted local
factors are one, as at \eqref{eq:quadshift}.
All coefficients of $A_1$ at powers of $p$ must
therefore vanish. This is impossible, since the
product of the untwisted inverse Euler polynomials
over $p$ in $p^{-s}$ has constant coefficient one
and degree $4[F:\Q]$. For $V$ this follows also
directly from the cycle formula for the good
coefficients of $D_{t,1}$.

Equation~\eqref{eq:groupminus} implies
the same divergence for
\[
 \lambda \sum_{\substack{p\\ E_p\ne0}}(\log p)
                                      p^{-1/2-\lambda}
\]
if the $b_v$ are uniformly bounded, simply by
the bound on $|E_p|$. With no boundedness
assumption, the same assertion holds with $3/7$
in place of $1/2$ by \eqref{eq:eighth} and
H\"older, since $|E_p|^8\ll_F
\sum_{v\mid p,\,f_v=1}(1+|b_v|^8)$.
The convergence in \eqref{eq:negsaving} has
a different exponent, so this obstruction leaves
a genuine range to be treated.

\paragraph{Choosing adjacent primes.}
The next criterion uses only split primes for
a fixed finite quotient and ordinary angular
characters. It isolates a common-vector and sign
requirement from a prime-counting requirement.

Let $L/F$ be a finite Galois extension of degree
$r$ through which $V$ factors. To impose also a
fixed trivial ray class one may include its ray
class field in $L$. Let $\mathcal S$ consist of
the good degree-one primes of $F$ split completely
in $L$, with weights $w(v)=(\log q_v)/q_v$.
Take $d$ unitary Hecke characters $\xi_j$ unramified
at finite places, trivial on the positive real
diagonal, such that each nontrivial integral
monomial has infinite order. One may take those
of Lemma~\ref{lem:archsep}, since the logarithmic
coordinates there are independent and the added
angle, when present, varies on a circle with the
logarithms fixed. We allow $d=0$. Set
\[
 \mathcal P=\R\times(\R/\Z)^d,\quad D=d+1,\qquad
 x_v=(\log q_v,\theta_v),\qquad
              e^{2\pi i\theta_{v,j}}=\xi_j(v).
\]
Use the maximum distance with circular distance
in each angle. For fixed $0<h\le1/4$ and fixed
angles $u$ one has
\begin{equation}\label{eq:splitbox}
 \sum_{\substack{v\in\mathcal S\\
          x_v\in(T,u)+[0,h)^D}}w(v)
                  \ \longrightarrow\ h^D/r
                           \qquad(T\to\infty).
\end{equation}

Indeed over $L$ take the pullback by norm of any
nontrivial monomial. It cannot be a norm power.
Restriction to ideles of $F$ embedded diagonally
over $F$ would make the $r$th power of the
monomial a norm power. Evaluation on the positive
real diagonal makes that norm power trivial, a
contradiction. The Hecke logarithmic derivative
therefore has no pole on $\Re s=1$ by the
analytic facts in Lemma~\ref{lem:means}, applied
also after arbitrary imaginary norm twists.
Use the passage to intervals proved in
Proposition~\ref{prop:sharpres}, with the prime
measure for $L$ as positive majorant. Higher
powers and higher absolute degrees are absolutely
summable near that line.

Thus every nonconstant
Fourier mode has limit zero in the log interval,
while the constant gives $h$. Outside ramified
primes the degree-one primes of $L$ lie precisely
over $\mathcal S$ up to our finite exclusions,
with $r$ primes giving identical angles. Division
by $r$ and trigonometric approximation give
\eqref{eq:splitbox}. In detail, bound the box
indicator by continuous periodic functions from
above and below with integrals differing
arbitrarily little by linear interpolation near
the faces. Approximate each uniformly by convolution
in each coordinate with
$n^{-1}|\sum_{j=0}^{n-1}e^{2\pi i j x}|^2$,
of integral one and uniformly tending to zero
off every neighborhood of zero.

Here is a form allowing exceptional primes to be deleted.
Fix $a=1/8$ and one or two shifts
$\zeta_i\in\mathcal P$. For an integer $n\ge1$
put $h=a/n$ and use the centers
\[
     z_j=(T,u)+hj,\qquad
       j\in\{0,\ldots,n-1\}^D.
\]
For each $i$ the boxes $z_j-\zeta_i+[0,h)^D$
are disjoint as $j$ varies and lie within a unit
log interval common to that $i$. Suppose a fixed
deletion has weight at most $\delta$ in every
sufficiently late unit log interval. Also allow
an additional deletion depending on $i,j,T$ of
weight $o(1)$ in the corresponding box, for each
fixed mesh, shifts and $u$. Then the fraction of
centers retaining weight at least $h^D/(2r)$
in every required box is at least
\begin{equation}\label{eq:meshfrac}
                    1-4r\delta/a^D-o(1).
\end{equation}
Indeed for each $i$ a failed box accounts for at least
$h^D/(2r)-o(1)$ in fixed deletions by
\eqref{eq:splitbox}. Sum over the disjoint boxes
and then both shifts. This estimate uses $n$
fixed first. A finite list of moving deletions
can be handled together by adding their weights.

\begin{proposition}\label{prop:adjacent}
Assume $(\mathcal R)$ and \eqref{eq:unsigned}.
Then a match follows from the following
condition. There is a function
$f:\mathcal P\to[-1,1]$, nonzero at some point,
for which the following choices can be made.

For each pair $\zeta_1,\zeta_2$ at distance at
most $1/8$, each $0<\varepsilon<1/8$ and
arbitrarily large $T$, choose a center $z$ with
first coordinate in $[T,T+1]$ and a joint
probability law on primes $v_i\in\mathcal S$
within $\varepsilon$ of the prescribed locations,
meaning
\[
 \operatorname{dist}(x_{v_i},z-\zeta_i)
                 \le\varepsilon,\qquad
 \Pr(v_i=v)\le Cw(v)
\]
where $C$ may depend on the pair and accuracy but
is independent of $T$. At each outcome choose
vectors $a_1,a_2,u_0,e$ of norm at most one in
the same real Hilbert space, allowed to vary with
the outcome. Require for $i=1,2$ that
\begin{align}
 \left|\mathbb E\langle a_i,e\rangle-f(\zeta_i)\right|
     &\le\varepsilon,\label{eq:neartest}\\
 \mathbb E\left(\langle a_i,u_0\rangle
                        -\tfrac12\Re b_{v_i}\right)
     &\le\varepsilon.\label{eq:fartest}
\end{align}
If $f$ is a constant $c\ne0$, require also
for one fixed pair, allowed to have equal
entries, that the choices can meet
\begin{equation}\label{eq:farsign}
       \operatorname{sgn}(c)\,
           \mathbb E\langle u_0,e\rangle\ge-\varepsilon
\end{equation}
for each such accuracy and arbitrarily large $T$.
Conversely a match supplies these data.
\end{proposition}
\begin{proof}
Assume the negative sign. By \eqref{eq:negsaving}
and $a_v=2$ on $\mathcal S$, for any such
fixed pair and accuracy we have
$\mathbb E|b_{v_i}+2|^2=o(1)$ as $T\to\infty$.
Indeed all primes drawn lie in a tail of the
convergent sum and we have a fixed bound on the
density of each marginal with respect to $w$.
By \eqref{eq:fartest},
\[
   \mathbb E\|a_i+u_0\|^2
      \le 2+2\mathbb E\langle a_i,u_0\rangle
      \le 2\varepsilon+o(1).
\]
Thus by Cauchy--Schwarz and \eqref{eq:neartest},
\[
  |f(\zeta_i)+\mathbb E\langle u_0,e\rangle|
             \le\varepsilon+\sqrt{2\varepsilon+o(1)} .
\]
The same expectation occurs twice. Taking $T$
arbitrarily large and then $\varepsilon$ arbitrarily
small proves equality of the two values of $f$.
Every two shifts are joined by a finite chain of
such pairs by lifting to $\R^D$ and subdividing
a segment. Hence $f=c$ is a nonzero constant.
For the pair in \eqref{eq:farsign} the last
inequality now gives $|c|\le2\varepsilon+
\sqrt{2\varepsilon+o(1)}$, a contradiction.
This excludes the only other sign.

For a match take $f=1$ and the same unit vector
in all four roles. Beyond finitely many primes
$b_v=2$ on $\mathcal S$. Choose boxes as above
with $h<\varepsilon$ and take the product of the
two normalized weight measures in them. The
marginal bound follows from \eqref{eq:splitbox}.
\end{proof}

In using this criterion \eqref{eq:meshfrac}
ensures that for $\delta<a^D/(4r)$ we can even
use the normalized measures on the retained
parts of both boxes for some common center,
with $C=2r/h^D$. This addresses only the prime
choice. The common vectors in
\eqref{eq:neartest}--\eqref{eq:fartest}, nonvanishing
and the sign in \eqref{eq:farsign} are additional
hypotheses. For example one can use
$a_i=W_i^*y_i$ for contractions from a common
space to two further spaces, one for each $i$, and vectors $y_i$ of
norm at most one there. The two conditions then involve
just the images of $e,u_0$ under both contractions,
and weak comparison in the one direction $e$
suffices. For the formal data $b_v=-2$ on
$\mathcal S$ the choices $a_1=a_2=e=-u_0$ of
norm one and $f=1$ satisfy both averaged conditions
but fail \eqref{eq:farsign}.

\paragraph{A sufficient inequality involving areas.}
We give the calculation that would supply
\eqref{eq:fartest} from a comparison of products
of degrees with a quadratic form. The comparison
is an extra hypothesis. Its normalization comes
from the geometric approach of the formalization
mentioned at the start of Section~\ref{sec:reflection}.
The argument below needs only a finite number of
level sets, with positive weights, and permits
errors averaged over them.

Take a probability space $(\mathcal X,\mu)$ and
a real function $\phi$ with $\int\phi=0$,
$\int\phi^2=1$. In a real Hilbert space $E$
take $X$ and two numbers $A,B\ge0$ with
\begin{equation}\label{eq:splitvolume}
       A+B\le2,\qquad
       AB-\|X\|^2\ge1-c^2-2c^3,\qquad 0<c<1/2.
\end{equation}
The same data will serve both primes $v_1,v_2$. For a
single one let $x$ be the real coordinate of its
shift, put $\ell=\Re b_v$ and write
\[
       s=e^{-x},\quad
       \lambda=\frac{\ell}{2\cosh(x/2)},\quad
       g=c\lambda\phi,\quad R_c=\sqrt{1+2c}.
\]
Let $W:E\to E'$ be a contraction between real
Hilbert spaces. Take a partition of $[-M,M]$
into equal intervals of length $\Delta$, and
let $q$ run over their midpoints. Write
\[
   U_q=\{\phi>q\},\quad p_q=\mu(U_q),\quad
   D_q=\tfrac12-\mathbf1_{U_q},\quad
   t_q=\tfrac12-p_q,\quad I_q=\int_{U_q}\phi .
\]
For each $q$ use $y_q\in E'$ and set
\begin{align}
 \mathcal A_q(z)&=\int(1+z+D_q-g)
                             (1+z-sD_q+g)\,d\mu ,
                         \label{eq:splitarea}\\
 Q(a,b,Y)&=ab-\|Y\|^2 .\notag
\end{align}
The symmetric bilinear form whose diagonal is
$2Q$ is
\[
        [(a,b,Y),(a',b',Y')]=ab'+a'b-2\langle Y,Y'\rangle .
\]
Suppose that for $z_q\ge0$ and errors $E_q\ge0$
one has
\begin{equation}\label{eq:areabound}
 \mathcal A_q(z_q)\le
 Q(A+z_q+t_q,B+z_q-st_q,WX+y_q)+E_q .
\end{equation}
Assume there is a vector $\eta\in E'$ of norm
at most one with
\begin{equation}\label{eq:averagenear}
 \left\|\eta-e^{x/2}\Delta\sum_q y_q\right\|
      \le \left\|\phi-\Delta\sum_q(\mathbf1_{U_q}-p_q)\right\|_2 .
\end{equation}
For instance \eqref{eq:averagenear} holds with
$\|y_q\|^2=sp_q(1-p_q)$ if one isometry takes
the centered indicators to $e^{x/2}y_q$ and
$\phi$ to $\eta$.

\begin{lemma}\label{lem:splitarea}
Put
\[
  \rho=\Delta/2+\big\|(|\phi|-M)_+\big\|_2,\qquad
  E'_q=E_q+\max\{0,sp_q(1-p_q)-\|y_q\|^2\}.
\]
Then $u_0=X/(cR_c)$ and $a=W^*\eta$ have norm
at most one and satisfy
\begin{align}
    \langle a,u_0\rangle-\ell/2
     &\le \rho(1+\cosh(x/2)+|\ell|/2)
                   +c|\ell|/2 \notag\\
     &\quad+\frac{e^{x/2}}{2cR_c}
                  \left(\Delta\sum_q E'_q+2M c^2\lambda^2\right).
                       \label{eq:farcontrol}
\end{align}
\end{lemma}

\begin{proof}
We have $AB\le1$ and $AB\le A(2-A),B(2-B)$.
Thus $\|X\|,|A-1|,|B-1|\le cR_c$, proving the
norm bounds as well. Since $D_q$ has variance
$p_q(1-p_q)$ and $\int D_q g=-c\lambda I_q$,
\[
 \begin{aligned}
 \mathcal A_q(z)
   &=(1+z+t_q)(1+z-st_q)-sp_q(1-p_q)\\
   &\quad -(1+s)c\lambda I_q-c^2\lambda^2 .
 \end{aligned}
\]
Subtracting from the right side of
\eqref{eq:areabound} gives
\begin{align}
 2\langle WX,y_q\rangle
 &\le t_q\big(B-1-s(A-1)\big)
           +(1+s)c\lambda I_q+E'_q+c^2\lambda^2 .
                       \label{eq:levelupper}
\end{align}
Here we discarded
$AB-1+z_q(A+B-2)-\|WX\|^2\le0$. In particular
a one-sided upper bound on the area gives the
required upper bound on the pairing. The argument
can equally well start at \eqref{eq:levelupper}.

Let $\phi_0=\Delta\sum_q\mathbf1_{U_q}-M$.
Rounding the truncation of $\phi$ to a mesh
point gives $\|\phi_0-\phi\|_2\le\rho$.
Consequently
\[
  \left|\Delta\sum_q t_q\right|
      =\left|\int\phi_0\right|\le\rho,\qquad
  \left|\Delta\sum_q I_q-1\right|
      =\left|\int\phi(\phi_0-\phi)\right|\le\rho .
\]
Also the right side of \eqref{eq:averagenear}
is at most $\rho$ by orthogonal projection off
the constants. Multiply \eqref{eq:levelupper} by
$e^{x/2}\Delta/(2cR_c)$ and sum. Replacing the
sum on the left by $\langle a,u_0\rangle$ changes it by
at most $\rho$. The first term on the right
changes by at most $\rho\cosh(x/2)$, using
$e^{x/2}(1+s)/2=\cosh(x/2)$. The second gives
$\ell/(2R_c)$ up to $\rho|\ell|/(2R_c)$.
Since $0\le1-1/R_c\le c$, this gives
\eqref{eq:farcontrol}.
\end{proof}

In particular suppose the assumptions hold at
both primes with their respective $W,y_q,\eta$
and the same $A,B,X$. Use $c\downarrow0$ and
fixed shifts. It suffices for \eqref{eq:fartest}
that $\rho\to0$, $Mc\to0$, the second moments
of the $\ell$ stay bounded and
\[
           \mathbb E\left(\Delta\sum_q E'_q\right)=o(c).
\]
For the laws of Proposition~\ref{prop:adjacent}
the second moment is bounded for fixed marginal
constant and fixed shifts by
Proposition~\ref{prop:sharpres} and its proof.
If those constants grow with the choice of
parameters, the products on the right of
\eqref{eq:farcontrol} must still tend to zero
in expectation. A concrete sufficient estimate
under bounded second moments is
\[
           E'_q\le C(c^{6/5}+c^2\lambda^2).
\]
Indeed take $M=\lceil c^{-1/10}\rceil$ and
choose the mesh with $\Delta\le c^{1/10}$. For
fixed $\phi\in L^2$ the tail tends to zero and
$M c^{1/5}\to0$. For bounded $\phi$ one can
simply fix a sufficiently large $M$. In either
case the mesh can have rational midpoints.
More generally the same conclusion holds with
$c^{2\beta}$ in place of $c^{6/5}$ for any
$\beta>1/2$ if $M$ grows sufficiently slowly.
A growth bound for $M$ together with a tail
condition is needed if $\phi$ itself varies.

For \eqref{eq:neartest} one needs the scalar
$\langle We,\eta\rangle$ at the same primes.
For \eqref{eq:farsign} one needs, in the constant
case, the corresponding lower estimate on
$\operatorname{sgn}(f)\langle X,e\rangle/c$.
Neither follows from the area upper bound.
In particular \eqref{eq:splitvolume} supplies
a norm bound and hence allows both orientations
of $X$ by itself.

\paragraph{A nonzero projection.}
Here is the elementary Hilbert space calculation
for retaining a nonzero comparison when passing
between two spaces of classes. Let $i:E_0\to E_1$
and $I:F_0\to F_1$ be isometries, with isometries
$J_j:E_j\to F_j$ such that $I J_0=J_1 i$.
For example $F_j$ can be a space of tuples in
$E_j$ with the mean square norm and $J_j$ the
constant tuples. Suppose
\[
        J_1((iE_0)^\perp)\ \perp\ I F_0 .
\]
This holds in the tuple example with $I$
acting entry by entry. Then
\[
                      I^*J_1=J_0i^* .
\]
Indeed split any $v\in E_1$ as $ii^*v$ plus
a vector perpendicular to $iE_0$. The latter
maps into the kernel of $I^*$ and the former
gives the desired value by commutation.

Suppose a drawn prime comes with a contraction
$W:E_0\to E'$ and vectors $\eta\in E'$, $v\in E_1$
with $W^*\eta=i^*v$, $\|\eta\|\le1$. If
$\kappa:T\to F_0$ is a contraction from a real
Hilbert space and $\|w\|\le1$, then
\begin{equation}\label{eq:nearproj}
   \langle I\kappa w,J_1v\rangle
        =\langle W J_0^*\kappa w,\eta\rangle
        \le \|W^*\eta\|.
\end{equation}
In particular pairings at least $1-\delta$
for arbitrarily small $\delta>0$ force supremum
one for the norms of the projected vectors in
that family. For a fixed such pairing one may use
the direction $e=J_0^*\kappa w$ of norm at most
one. If the identities hold up to errors in the
displayed pairings, the same lower bound holds
with those errors subtracted.

In applying this observation to
Proposition~\ref{prop:adjacent}, a nonzero pairing
at one shift still needs to persist in the
averages with a common direction in
\eqref{eq:neartest}. Norms alone do not ensure
this. For instance orthogonal unit vectors in a
sequence have inner products tending to zero
against every fixed vector by Bessel's inequality.

\paragraph{An arithmetic sign criterion on a subset of primes.}
There is a different sufficient condition in
terms of a single reduction of traces. Here we
can allow coincidences between distinct trace
values after reduction. For an algebraic number
$x$ let its primitive irreducible polynomial
over $\Z$ be $P_x(X)=a\prod_{j=1}^n(X-x_j)$
with $a>0$. Write
\[
           H_0(x)=n+\log a+\sum_{j=1}^n\log^+ |x_j|,
\]
taking $\log^+0=0$.

\begin{proposition}\label{prop:ressign}
Assume $(\mathcal R)$ and \eqref{eq:unsigned}.
Then $V$ matches $\pi$ if and only if there is
a set $\mathcal T$ of good degree-one primes of
upper Dirichlet density strictly greater than
$5/8$, on which $b_v$ is algebraic with
\begin{equation}\label{eq:smallheight}
             H_0(b_v)=o(\log q_v),
\end{equation}
and there exist an odd prime $\ell$, a continuous
$\bar\rho:G_F\longrightarrow
\GL_2(\overline{\mathbf F}_\ell)$ unramified
on $\mathcal T$ and a unital ring homomorphism
\[
 \nu:\Z[b_v:v\in\mathcal T]\longrightarrow
           \overline{\mathbf F}_\ell,\qquad
       \nu(b_v)=\tr\bar\rho(\Frob_v)
                                  \quad(v\in\mathcal T).
\]
No determinant condition is imposed. In particular
a finite set of algebraic values on $\mathcal T$
suffices for \eqref{eq:smallheight}.
\end{proposition}

\begin{proof}
A match gives such a comparison on a cofinite
set of degree-one primes as in
Theorem~\ref{thm:residual}. Assume the negative
sign and take $\eta$ as in \eqref{eq:negsaving}.
The primes with $|a_v+b_v|\ge q_v^{-\eta/3}$
have convergent sum of $q_v^{-1}$ by that estimate.
Outside these primes, all sufficiently large $v$
in $\mathcal T$ satisfy $b_v=-a_v$. To see this
take a fixed cyclotomic field $K$ containing the
eigenvalues of $V$. If $P_{b_v}(-a_v)\ne0$, its
norm is a nonzero rational integer of absolute
value at most
\[
         |a_v+b_v|\exp(O_K(H_0(b_v))).
\]
Indeed at the given embedding retain the factor
$-a_v-b_v$. At every other occurrence bound each
difference by $3\max(1,|x_j|)$, since every
conjugate of a trace has modulus at most two.
This upper bound tends to zero, impossible.
If the polynomial vanishes, $b_v$ belongs to
the fixed finite set of conjugates of negative
traces. The small distance then forces equality.
Restrict $\nu$ to the ring generated by these
exact values and extend the restriction to
the cyclotomic integer ring generated by the
eigenvalues, by the finite-module argument of
Theorem~\ref{thm:residual}. Write a bar for this
extended map on the sums of roots of unity.

It remains to bound the proportion in the finite
joint image $G_0$ of $V,\bar\rho$ satisfying
\begin{equation}\label{eq:negmod}
            \tr\bar\rho(g)=-\overline{t(g)}
\end{equation}
where the bar in this display means reduction.
The reduced trace of $V$ vanishes precisely on
the projective involutions. At the other orders
the eigenvalue ratio has odd order so cannot
reduce to $-1$. The involution proportion is
$15/60=1/4$.

If $\ker\bar\rho$ maps onto $A_5$ under the
projectivization of $V$, lift two distinct
involutions of one Klein four group to this
kernel. Their commutator acts by $-I$ in $V$
since the second lift interchanges the two
eigenlines of the first. Multiplication by the
commutator pairs opposite nonzero reduced traces,
with the same residual matrix. Thus at most half
of the remaining $3/4$ can satisfy \eqref{eq:negmod}.

Otherwise $\ker\bar\rho$ maps trivially by
simplicity, so the projective residual image $J$
surjects onto $A_5$. Indeed residual scalars map
to the center. This surjection is an isomorphism.
If its kernel $B$ were nontrivial, take a nontrivial
Sylow subgroup $P$ of $B$. For each $g\in J$,
$gPg^{-1}$ is conjugate to $P$ in $B$, so
$N_J(P)$ still maps onto $A_5$. Yet it normalizes
the nontrivial abelian group $Z(P)$ and is
therefore solvable by the elementary projective
group argument in the proof of
Theorem~\ref{thm:twores}. This is impossible.

The two representations now have the same
projective kernel $K_0$. On it compare the
scalar of $\bar\rho$ with the reduction of
the scalar of $V$. If the two characters differ,
\eqref{eq:negmod} holds on at most half of each
coset having nonzero reduced trace, by taking
fibers of their quotient character. If they
coincide, the determinant ratio factors through
$A_5$ and hence is trivial. At odd projective
order $m$ write $\delta_0=\det V(g)$ and
$V(g)^m=s_0 I$. Divide $V(g)$ by
$s_0/\delta_0^{(m-1)/2}$ and $\bar\rho(g)$
by its reduction.

The normalized matrices have
determinant one and $m$th power $I$ because
$s_0^2=\delta_0^m$. Their traces, taken after
reduction, cannot be opposite. At $m=1$ both
are $2$. At $m=3$ both are $-1$, since a
nonidentity unipotent in characteristic three
has trace $2=-1$. At $m=5$ both are roots of
$X^2+X-1$, obtained by adding a primitive fifth
root and its inverse, with the repeated value $2$
in characteristic five. A polynomial of this
form cannot vanish at both $x$ and $-x$ in odd
characteristic, by subtraction. These cases
exhaust the elements outside the involutions.

Thus the proportion is at most
$1/4+(3/4)/2=5/8$. By Chebotarev, deleting the
exceptional primes of convergent reciprocal sum
cannot leave the prescribed upper density.
\end{proof}

This finite-group bound is sharp for negative
trace data. Reduce $V$ at a sufficiently large
odd prime as in Theorem~\ref{thm:residual} and
multiply this reduction by the sign of an
independent group of order two on a direct
product. All elements of zero trace and exactly
half of every other fiber satisfy
\eqref{eq:negmod}. This calculation makes no
assumption of automorphy of the negative data.

\subsection{Translates of an arbitrary bounded map}
\label{ssec:seven}
\sectionopening{In this subsection, we extract a nonempty list of candidates from a sufficiently accurate comparison with translates of a bounded map. The equivalence in Theorem~\ref{thm:seven} assumes $(\mathcal R)$ for each member of the list.}

In the preceding criteria a particular representation
was available before choosing the vectors. Here
a single finite Galois quotient $H$ suffices to
formulate the criterion. This version of the argument
with random primes allows arbitrary bounded maps on the
group, including projections to a finite set of
coordinates.

We use either of two probability laws on good
degree-one primes. Take the weights
$q_v^{-\sigma}$ as above, or $(\log q_v)/q_v$
on $P\le\log q_v<P+h$ for a fixed $h>0$.
Normalize to mass one and let $\sigma\downarrow1$
or $P\to\infty$ respectively. Draw $g$ uniformly
from the class at the chosen prime. In both limits
\begin{equation}\label{eq:sevendata}
 \Pr(g=x)=1/|H|+o(1),\qquad
 \mathbb E|b_v|^2=1+o(1),\qquad
 \mathbb E|b_v|^4=O(1).
\end{equation}
The first two follow from Lemma~\ref{lem:means}
and Proposition~\ref{prop:sharpres} with its
proof. For the third we can assume the adjoint
is cuspidal, since otherwise the good roots are
bounded by the alternatives in the proof of
Theorem~\ref{thm:interval}. Use
$|b_v|^4\le 2+2(|b_v|^2-1)^2$ and
\eqref{eq:fourmom}. For the Abel law use the
logarithm of the Rankin--Selberg product of the
adjoint with its dual. For intervals take the
negative logarithmic derivative, omitting the
finitely many bad primes. Keep all powers and
degrees initially. Its positive measure has
bounded mass in these intervals by the
interval argument in Proposition~\ref{prop:sharpres}.
Indeed it has the same simple pole at one and
no other singularity on that line by
\cite[Theorem 3.1, p.~6 and (3.4)--(3.6)]{Thorner}
and the same nonnegative-coefficient argument.
Discarding terms gives the desired bound.

For $R\in\operatorname{Irr}(H)$ write
$c_R=\mathbb E(\overline{b_v}\chi_R(g))$.
Then $|c_R|\le1+o(1)$ and the values for lines
are $o(1)$. In the interval case for lines use
the same passage to intervals with the twisted
standard logarithmic derivative and Cauchy--Schwarz
domination by the two positive measures of
Proposition~\ref{prop:sharpres}. The twisted
function is entire and nonzero on $\Re s=1$ by the
ingredients of Lemma~\ref{lem:means} applied also
after imaginary norm twists. Higher powers and
degrees converge absolutely near this line.

Take a map $X:H\to\mathcal B$ to the unit ball
of any complex Hilbert space. Independently of a
uniform $y\in H$ make seven independent draws
$(v_j,g_j)$ under the chosen law. Put
\begin{equation}\label{eq:seven}
 \mathcal E=\inf_X\mathbb E
 \min_{\substack{z\in\mathcal B\\
                  \Re\langle X(y),z\rangle\ge0}}
 \max_{1\le j\le7}
             |\langle X(g_jy),z\rangle-b_{v_j}/2|^2 .
\end{equation}
Only the span of the finitely many $X(x)$ is
needed, by orthogonal projection. Hence dimension
$|H|$ suffices. Let $\mathcal E^*$ be the same
infimum without the real-part constraint. Define
\[
      c_*=\left(\tfrac12-\sqrt{5/21}\right)^2,
      \qquad
      \mathcal L=\{R\in\operatorname{Irr}(H):
                 \dim R=2,\ \limsup |c_R|>2/3\}.
\]

\begin{theorem}\label{thm:seven}
For either law the bound
$\liminf\mathcal E^*<c_*$ implies
$\mathcal L\ne\varnothing$. If $(\mathcal R)$
holds for each $R\in\mathcal L$, the following
are equivalent.
\begin{enumerate}
 \item There is a match through $H$.
 \item $\liminf\mathcal E<c_*$.
 \item $\liminf\mathcal E^*<c_*$ and the residual
 and height hypothesis of Proposition~\ref{prop:ressign}
 holds on a set of upper Dirichlet density $>5/8$.
\end{enumerate}
One may omit any set of tuples of probability
$o(1)$ from the expectations in these bounds,
including all tuples with a repeated prime.
The omitted set may depend on $X$ with the
probability estimate uniform in $X$.
\end{theorem}

\begin{proof}
Use the normalized counting norm on maps and put
\[
            (BX)(y)=\mathbb E_{v,g}
                        [\overline{b_v}X(gy)] .
\]
On the entries of each $R$ this operator is
scalar $c_R/\dim R$ by conjugation invariance
and Schur's lemma. These entries span the
scalar function space orthogonally by
representation, as in Lemma~\ref{lem:translate}.
Indeed a nonzero orthogonal complement to their
span would be translation invariant and contain
an irreducible summand of the unitary translation
representation by taking a minimal invariant
subspace. Every function in that summand is a
matrix coefficient by evaluation at the identity,
a contradiction. The scalar description extends
coordinate by coordinate to the maps being used.

If $\mathcal L$ is empty, the operator norm
is at most $1/3+o(1)$. Here dimensions at least
three use only $|c_R|\le1+o(1)$. For fixed $X$ put
\[
       Y=\tfrac17\sum_{j=1}^7
                     \overline{b_{v_j}}X(g_j y).
\]
Condition first on $y$ and then average, using
that $g_jy$ for fixed $g_j$ is uniform. The
second-moment identity becomes
\[
 \mathbb E\|Y+\lambda X(y)\|^2
   =\tfrac17\left(\mathbb E|b_v|^2\|X\|_2^2
                               -\|BX\|_2^2\right)
                      +\|(B+\lambda I)X\|_2^2 .
\]
Thus at $\lambda=0$ the bound is
$1/7+6/63+o(1)=5/21+o(1)$, uniformly in $X$.
The Cauchy--Schwarz argument following
\eqref{eq:energysecond} gives
$\liminf\mathcal E^*\ge c_*$. This proves
the first assertion without reflection.

For $R\in\mathcal L$ satisfying $(\mathcal R)$
the pairing $c_R$ tends to its sign by
Theorem~\ref{thm:sign}. For the Abel limit one
can integrate $D_{a\bar b}(z)$ from the proof
of that theorem along the positive real axis
from $\sigma-1$ to a fixed positive number.
The residue contributes its sign times
$L_\sigma+O(1)$ and the regular remainder stays
bounded. Only degree-one primes occur in this
transform. Thus the sign cannot be zero.
If it is negative, \eqref{eq:negsaving} gives
$\mathbb E |b_v+\chi_R(g)|^2=o(1)$ for either law.
In particular all other irreducible pairings
tend to zero by orthogonality.

We have
$B=-P_R/2+o(1)$ in operator norm with $P_R$
the orthogonal projection onto the entries
of $R$, extended to the map space. With
$\lambda=3/14$ in the last second moment the
$\|P_RX\|_2^2$ term cancels. The bound is
$1/7+9/196+o(1)<5/21$ eventually. Now
$\Re\langle Y,z\rangle\le\|Y+\lambda X(y)\|$
for the constrained choices of $z$. The same
Cauchy--Schwarz estimate gives
$\liminf\mathcal E\ge c_*$. This proves
(2) implies (1). Under (3) the proof of
Proposition~\ref{prop:ressign} directly rules
out this negative sign for $R$. Thus (3)
implies (1) as well.

For a match take $X(x)=R(x)/\sqrt2$ in the
matrix space with the Hilbert--Schmidt norm
and $z=X(y)$. The normalized trace identity
gives zero error at matching primes, so both
infima tend to zero. The residual hypothesis
follows from Theorem~\ref{thm:residual}.
Finally the choice $z=0$ bounds either minimum
by $\tfrac14\max_j|b_{v_j}|^2$. Its expectation
on an omitted set tends to zero by
\eqref{eq:sevendata} and Cauchy--Schwarz.
The probability of a repeated prime is at most
$21$ times the largest single-prime probability,
which tends to zero for either law.
\end{proof}

\paragraph{A sufficient condition using isometries.}
The norm increase used at \eqref{eq:energygain}
can be obtained by projecting a successive vector
onto the preceding space. More precisely use
states of depths zero through $J$, each
carrying a vector $u$ of norm at most one in a
Hilbert space $E$ and, before the draws, a map $X$
as in \eqref{eq:seven}. For every nonterminal
state and each tuple of draws, including the shift
$y$, suppose there are one common $z$ as allowed
in that criterion and seven successors $(E_j,u_j)$
with isometries $i_j:E\to E_j$ and vectors
$d_j\in E_j$ of norm at most one such that
\[
 \begin{aligned}
 i_j^*u_j&=u,\\
 \langle i_ju,d_j\rangle&=\langle X(g_jy),z\rangle,
       &\qquad \langle u_j,d_j\rangle&=b_{v_j}/2 .
 \end{aligned}
\]
One may allow exceptions of conditional probability
$o(1)$ uniformly at every step, requiring there
only a successor of at least the original norm.
In the remaining identities one may allow
an $o(1)$ error uniform over the states and
nonexceptional tuples. Indeed subtracting
the last two pairings gives
\[
  |\langle X(g_jy),z\rangle-b_{v_j}/2|^2
     \le\|u_j-i_ju\|^2+o(1)
     =\|u_j\|^2-\|u\|^2+o(1),
\]
where both norms are bounded and the last
equality uses the adjoint identity. Choose the
successor maximizing the error, and use fresh
draws at the next state. The expectation of the
increase conditional on the past is at least
$\mathcal E-o(1)$ by the fourth moment as in the
theorem. Hence $J\mathcal E\le1+o(1)$ from
any initial state. Since $1/7000<c_*$, a
construction for $J=7000$ along a sequence
approaching the limit suffices. With unrestricted
$z$ the same argument supplies the unsigned comparison.
The construction of the states is a separate
problem. In particular the map must be assigned
before the shift as well as before the primes,
and one cannot substitute seven independent
functionals for the common one.

\section{Descending auxiliary matches in rank two}\label{sec:vary}
\sectionopening{In this section, we descend matches from towers of cyclic extensions of prime degree. Theorems~\ref{thm:coprime} and~\ref{thm:coprimeforms} use $\gcd_i[E_i:F]=1$. Theorems~\ref{thm:towerres} and~\ref{thm:twores} instead use residual traces under the hypotheses stated there.}

A different way to try to supply the missing global hypothesis is to
work over a family of auxiliary fields. This section develops a
rank-two version of the varying-prime strategy of the formalization \cite{CT}
(credited only as a source of the idea). We give the descent in full. The hypothesis
requiring matches upstairs remains substantial.

Let the projective image of $r$ be $A_5$. In a tower of cyclic
prime-degree extensions every restriction of $r$ remains irreducible
with the same projective image. At one step its new projective
image is normal in the old one with cyclic quotient, and $A_5$
has no such nontrivial quotient since it is simple.
Reducibility would imply an abelian projective image by simultaneous
diagonalization. Consequently every iterated base change of a match
is a cuspidal match for the restriction.

Indeed the good powers
agree by restriction. A pair $\chi_1\boxplus\chi_2$ of unitary Hecke
characters is excluded, because the mean of $|b_v|^2$ for it is $2$ or
$4$ by Lemma~\ref{lem:means}, while for the irreducible restriction it
is $1$ by Chebotarev and the orthogonality of characters. In the same
way a cuspidal representation and a pair never have the same good
roots, and two cuspidal representations with the same good roots are
equal by strong multiplicity one. This applies also to subfields of
finite abelian extensions.

At a place unramified for the representation, the lift along a step of
residue degree $f$ raises the unramified inducing characters to the
power $f$ \cite[Ch.~2, pp.~9--10, 13]{BC}. The lifted principal series
stays irreducible because the Satake ratio of a unitary cuspidal
representation has modulus strictly between $q_v^{-1}$ and $q_v$, by
the bound $\theta=1/9$ of \cite[\S1, p.~178]{KS4} (any bound below
$1/2$ suffices), so the
lifted ratio has modulus strictly between the inverse norm and the norm
upstairs \cite[Theorem 3.3]{JL}. We use this residue-degree power
formula throughout Sections~\ref{sec:vary}--\ref{sec:inducedzeros}.

\begin{lemma}[Recovering two roots]\label{lem:recover}
Let $A=\{a,b\}$ and $B=\{c,d\}$ be multisets in $\C^\times$, with
$a/b$ of prime-power order, order one included. If $\{a^n,b^n\}=\{c^n,d^n\}$ for every $n$ in a set
$N\subseteq\Z_{>0}$ with $\gcd(N)=1$, then $A=B$.
\end{lemma}
\begin{proof}
When $a=b$ the assertion follows by taking integer combinations of
the exponents. Otherwise let $l$ be the order of $a/b$. Choose an
exponent $s$ prime to $l$, possible since $l$ is a prime power,
and order $B$ so that $a^s=c^s$ and
$b^s=d^s$. If for some other exponent $t$ the pairings are reversed,
then $(a/b)^{st}=1$, whence $l\mid t$. Thus the two pairings
actually coincide at $t$ and the same ordering works throughout.
Taking integer combinations of a finite subset with greatest common
divisor one gives the result.
\end{proof}

In our application $\{a,b\}$ are the two roots of $r(\Frob_v)$.
The order of their ratio is the projective order, hence one of
$1,2,3,5$, so Lemma~\ref{lem:recover} applies.

\begin{theorem}[Coprime degrees]\label{thm:coprime}
Let $r$ have projective image $A_5$ and let $E_i/F$ be finitely many towers of cyclic prime-degree steps
with $\gcd_i [E_i:F]=1$. If $r$ has a cuspidal match over each
$E_i$, it has a cuspidal match over $F$.
\end{theorem}
\begin{proof}
First take a cyclic extension $A/F$ of prime degree $l$ and one
tower $B/F$ of degree prime to $l$. Write $\pi_A,\pi_B$ for the
given matches. Conjugation over $F$ preserves the good polynomials
of $\pi_A$ since $r$ is defined over $F$, so $\pi_A$ is invariant
by strong multiplicity one. By cyclic descent
\cite[Ch.~2, properties A--C, p.~13]{BC} take a cuspidal descent
$\pi_0$ to $F$. Here a cuspidal lift requires a cuspidal preimage,
since a pair lifts to a pair. The central character downstairs is
finite since its norm pullback is finite and the norm subgroup
has finite index.

The fields are disjoint over $F$ by coprimality: $A\cap B$ has degree
dividing $l$ and $[B:F]$, and $A/F$ is Galois. The lifts of
$\pi_0$ and $\pi_B$ to $AB$ both agree with the cuspidal match
there. To see independence of the order of lifting, the unramified
powers along either path multiply to the same residue degree, and the
good roots determine a cuspidal representation and exclude a pair, as
explained at the beginning of this section.

In particular the lift of
$\pi_0$ to $B$ is cuspidal, since its lift to $AB$ is the cuspidal match
and a pair would remain a pair. Since $AB/B$ is cyclic
of degree $l$, property C shows that the lift of $\pi_0$ to $B$
differs from $\pi_B$ by a character of $\Gal(AB/B)$.
Identify this group with $\Gal(A/F)$ by restriction. Twisting
$\pi_0$ by the appropriate character of this last group preserves
its lift to $A$ and corrects the lift to $B$. Call the result $\pi$.

At almost all $v$ the roots of $\pi_v$ and of $r(\Frob_v)$ agree
after taking the residue degree power for each place over $v$
in $A$ or $B$. The greatest common divisor of these degrees divides
both field degrees by the degree sum formula at unramified places.
Lemma~\ref{lem:recover} proves equality downstairs.

For a general family induct on $\sum_i [E_i:F]$. A field equal to
$F$ finishes the proof. Otherwise choose the first prime-degree
step $A/F$ of any one tower. Over $A$ the fields $AE_i$ are again
towers of cyclic prime-degree steps after omitting repetitions.
Indeed each step after compositum has Galois group a subgroup
of the original cyclic group. Also $AE_i/E_i$ is cyclic or trivial,
so the restrictions have matches there. The new degrees
$[AE_i:A]$ divide $[E_i:F]$ by cyclicity of $A/F$ of prime degree,
and at least one decreases. Their greatest common divisor is still
one. Induction gives the match over $A$. Some $E_i$ has degree
prime to $[A:F]$, so the first case applies to $A$ and $B=E_i$.
\end{proof}

The same conclusion holds starting from a form.

\begin{theorem}\label{thm:coprimeforms}
Let $\pi$ be unitary cuspidal over $F$ and let $E_i/F$ be finitely many
towers of cyclic prime-degree steps with $\gcd_i[E_i:F]=1$. Suppose the
base change of $\pi$ along each tower to $E_i$ has a match $\rho_i$, and that the
restriction of $\rho_1$ to the compositum $E$ of the $E_i$ has
nonsolvable image. Then $\pi$ has a match over $F$.
\end{theorem}

\begin{proof}
Base change of a match is a match, so all $\rho_i$ restrict on $G_E$ to
the match $\rho_E$ of the base change of $\pi$ to $E$, which is unique
by Chebotarev. Its projective image is nonsolvable and finite, hence
$A_5$ by Lemma~\ref{lem:classification}. So for $F\subseteq K\subseteq E$
any representation of $G_K$ restricting to $\rho_E$ has finite
projective image containing $A_5$, hence equal to $A_5$ by
Lemma~\ref{lem:classification}, is irreducible and has no nontrivial linear self-twist.
Indeed such a twisting character is trivial where the representation
is scalar, the scalar traces being nonzero, and so factors through the
perfect group $A_5$. The base change of $\pi$ to
any such $K$ reached by a tower, with $E/K$ also a tower as for all
fields used below, is cuspidal, since its base change to
$E$ matches the irreducible $\rho_E$ and a pair would remain a pair, and
it does not depend on the tower, by the argument in the proof of
Theorem~\ref{thm:coprime}.

First let $A/F$ be cyclic of prime degree $l$ and $B/F$ a tower of
degree prime to $l$, with $A\subseteq E$ and $B$ one of the $E_i$, with matches $\rho_A,\rho_B$ of the base changes
$\pi_A,\pi_B$. Since $\pi_A$ is invariant under $\Gal(A/F)$ and its good
polynomials determine $\rho_A$, the representation $\rho_A$ is
invariant under conjugation by $G_F$. Its determinant extends to $G_F$,
being the norm pullback of $\omega_\pi$, which has finite order, as
in the proof of Corollary~\ref{cor:abelianforward} below. So the purely
group-theoretic Lemma~\ref{lem:extend} below, applied on a finite quotient with cyclic
$\Gamma/N=\Gal(A/F)$, extends $\rho_A$ to a representation $r_0$ of
$G_F$. The fields $A$ and $B$ are linearly disjoint, $AB/B$ is cyclic of
degree $l$, and restriction identifies $\Gal(AB/B)$ with $\Gal(A/F)$.
The representations $\rho_B$ and $r_0|_{G_B}$ restrict on $G_{AB}$ to
matches of the base change of $\pi$ to $AB$, hence are isomorphic there
by Chebotarev.

As in the proof of Corollary~\ref{cor:abelianforward},
Schur's lemma gives a character $\phi$ of $\Gal(AB/B)$ with
$\rho_B\simeq r_0|_{G_B}\otimes\phi$. Let $\tilde\phi$ be the
corresponding character of $\Gal(A/F)$ and $r=r_0\otimes\tilde\phi$.
Then $r|_{G_A}=\rho_A$ and $r|_{G_B}\simeq\rho_B$, so $r$ has matches
over $A$ and over $B$. Theorem~\ref{thm:coprime} gives a match $\pi_r$
of $r$ over $F$. The base changes of $\pi$ and $\pi_r$ to $A$ are
cuspidal and both match $\rho_A$, so they are equal, and
\cite[Ch.~2, property C, p.~13]{BC} gives $\pi\simeq\pi_r\otimes\omega$
for a character $\omega$ of $\Gal(A/F)$. Base change to $B$ then shows
that $\omega\circ N_{B/F}$ is a self-twist of the cuspidal $\pi_B$,
which matches $\rho_B$. As $\omega\circ N_{B/F}$ corresponds to
$\omega|_{G_B}$ \cite[Ch.~V, \S4 and Theorems 5.3, 5.5]{CFT}, Chebotarev
gives $\rho_B\simeq\rho_B\otimes\omega|_{G_B}$, so $\omega|_{G_B}=1$.
Since $G_B$ maps onto $\Gal(A/F)$, $\omega=1$ and $\pi$ matches $r$.

For a general family induct on $\sum_i[E_i:F]$ exactly as in the proof
of Theorem~\ref{thm:coprime}. Choose the first prime-degree step $A/F$
of one tower. Over $A$ the fields $AE_i$ are towers whose degrees
divide the $[E_i:F]$, with greatest common divisor one and smaller
sum. The base change of $\pi_A$ to $AE_i$ is that of $\pi$, matched by
the restriction of $\rho_i$, and the compositum is still $E$. Induction
gives a match of $\pi_A$, and the first case with $B=E_i$ of degree
prime to $l$ finishes the proof.
\end{proof}

\subsection{Varying abelian extensions of possibly even degree}
\label{ssec:rectangle}
\sectionopening{In this subsection, we apply Lemma~\ref{lem:rectangle} to the fields $F(\zeta_p)$. Theorem~\ref{thm:cyclotomic} allows the degrees of all the auxiliary fields to be even.}

For auxiliary fields all containing complex places, coprimality of
the degrees may be unavailable. One can instead arrange coprimality
of local degrees separately at each prime.

\begin{lemma}\label{lem:rectangle}
Let $A,B$ be linearly disjoint finite abelian extensions of $F$.
Suppose two unitary cuspidal representations of $\GL_2$ over $A,B$
with finite order central characters are invariant under the
respective Galois groups and have a common \emph{cuspidal}
base change to $AB$. They have a unique common cuspidal descent
to $F$.
\end{lemma}
\begin{proof}
First assume both degrees are prime. Descend from $A$ to $F$,
then adjust the lift to $B$ by a character of $\Gal(A/F)$ as in
the proof of Theorem~\ref{thm:coprime}, using the cyclic base change
of \cite[Ch.~2, properties A--C, p.~13]{BC} and the independence of
the order of lifting by the power formula and strong multiplicity one. That construction only used disjointness
at this stage. The descended central character has finite order
by the norm argument above, so the descent is unitary.
For uniqueness any two descents differ by a character
of $\Gal(A/F)$. If nontrivial it would induce a nontrivial
self-twist of the representation on $B$ by a character of $\Gal(AB/B)$. Indeed restriction identifies $\Gal(AB/B)$
with $\Gal(A/F)$ by disjointness, even when the prime degrees
are equal. If $\eta$ is this character and $\omega_B$ the
central character over $B$, then $\omega_B\eta^2=\omega_B$.
Thus $\eta$ has order two.
This would make the lift to $AB$ noncuspidal. Indeed its second
moment would be two since all inert traces vanish, by the first
paragraph of the proof of Proposition~\ref{prop:split2}, which
uses no hypothesis at infinity. The common lift is cuspidal by
assumption.

In general choose prime-step towers $A_i,B_j$ starting at $F$
and ending at $A,B$ respectively. Form the array of composita
$A_iB_j$. Its terminal row and column are prescribed by base change.
All entries there are cuspidal because a pair would remain a pair
at $AB$. They are invariant under automorphisms over $F$ by
equivariance of base change, or by the power formula and strong
multiplicity one. For each square with top field $A_{i+1}B_{j+1}$
and bottom field $A_iB_j$ the two intermediate fields are
disjoint over the bottom by the direct product of the two Galois
groups. Apply the prime-degree case to fill the bottom entry from
the other three. Its uniqueness gives invariance under automorphisms
over $F$, since all subfields in the array are stable. Induction
in decreasing $i+j$ fills the array uniquely. Any common descent
would give this array by its base changes.
\end{proof}

\begin{theorem}\label{thm:cyclotomic}
Let $r$ have projective image $A_5$, as throughout this section.
If $r$ has a cuspidal match over $F(\zeta_p)$ for every sufficiently
large rational prime $p$, then it has a cuspidal match over $F$.
\end{theorem}
\begin{proof}
For a fixed number field $L$, $\Q(\zeta_p)$ and $L$ are disjoint
over $\Q$ for all sufficiently large $p$. Indeed $L$ is unramified
at $p$ outside finitely many primes, whereas $p$ is totally
ramified in $\Q(\zeta_p)$ by \cite[Proposition 6.2]{ANT} and
therefore in every nontrivial subfield. The intersection is trivial,
which suffices since the cyclotomic extension is Galois. Taking
$L$ containing $F$ shows $F(\zeta_p)$ is disjoint from $L$ over
$F$ for all sufficiently large $p$.

Choose two such disjoint auxiliary fields $A,B$ with matches.
Their automorphic representations are invariant by uniqueness
and have the same cuspidal lift to $AB$, so
Lemma~\ref{lem:rectangle} gives a common descent $\pi$ over $F$.
For any further $D=F(\zeta_p)$ disjoint from $AB$ over $F$ with
the given match, the base change of $\pi$ to $D$ and the given
match there agree after lifting both to $AD$ and to $BD$.
Indeed the lifts to $AD$ can be computed by starting from $A$,
and likewise for $B$. Both are cuspidal by irreducibility of
the restrictions. Over $D$ the extensions $AD$ and $BD$ are
disjoint and abelian, and their lifts to $ABD$ agree and are
cuspidal. Uniqueness in the lemma gives equality already over $D$.
Thus one fixed $\pi$ works for every sufficiently large $p$.

Now fix a finite $v$ unramified for both $\pi$ and $r$, above the
rational prime $\ell$. For each sufficiently large prime $s$,
choose a prime divisor $p$ of $1+\ell+\cdots+\ell^{s-1}$.
It differs from $\ell$ and the order of $\ell$ modulo $p$ divides
$s$. If the order is one then $p=s$, by reducing this sum modulo
$p$. Otherwise $s\mid p-1$. Thus $p\ge s$ in either case.
The extension $D/F$ is unramified at $v$ and the local residue
degree divides $s$, since Frobenius acts by raising $\zeta_p$ to
$q_v$, a power of $\ell$. Indeed reduction on the $p$th roots of
unity is injective away from $p$ since $X^p-1$ has distinct roots
in the residue field after splitting. Inertia therefore fixes
these roots and the residue action determines Frobenius.

For this particular $v$ the all-place comparison
\cite[Proposition 1.5]{MR} over $D$ and the unramified local
lifting rule in \cite[Ch.~1, (1.1), and Ch.~2, p.~13]{BC} identify
the two multisets raised to this local degree, hence also raised
to $s$. The local comparison is essential because $p$ varies
after fixing $v$. Equality merely outside a different finite set
for each $p$ would not justify the step. Taking two different
large primes $s$ now proves equality by Lemma~\ref{lem:recover}.
\end{proof}

The theorems of this section descend actual cuspidal partners.
For instance it would suffice to prove the two weak inductions of
Proposition~\ref{prop:two} over the indicated auxiliary fields for
the restricted representations. A count of auxiliary modular forms
in another degree does not by itself furnish these partners.

\subsection{Positive upper density suffices}
\label{ssec:positive-density}
\sectionopening{In this subsection, we replace the requirement on all large $p$ by a density condition. Theorem~\ref{thm:positive-density} gives the general bound $2/(m+1)$ and Corollary~\ref{cor:cyclotomicdensity} treats cyclotomic fields.}

Here the auxiliary field can vary with the prescribed finite set
of local conditions. For a set $S$ of rational primes define
$\overline d(S)=\limsup_{X\to\infty}\#\{p\le X:p\in S\}/\#\{p\le X\}$,
with primes understood in the denominator. Write $o_p(l)$ for the
multiplicative order of $l$ modulo $p$ when $p\nmid l$.

\begin{lemma}\label{lem:orders}
Fix a rational prime $q$ and distinct rational primes $l_i\ne q$.
Let $S_m$ be the primes $p$ different from $l_1,\ldots,l_m$ such
that $q\mid o_p(l_i)$ for every $1\le i\le m$. Then
\[
 \overline d(S_m)\le\frac{q}{(q-1)(m+1)}\le\frac2{m+1}.
\]
\end{lemma}
\begin{proof}
For $k\ge1$ put $n=q^k$,
$K=\Q(\zeta_n)$ and $L=K(l_1^{1/n},\ldots,l_m^{1/n})$.
The group $\Gal(L/K)$ is the full $(\Z/n)^m$ via the exponents
by which the radicals are multiplied by $\zeta_n$. To prove this,
if the image were proper, its reduction modulo $q$ would be proper
as well. Indeed surjectivity modulo $q$ gives successive corrections
modulo $q^2,\ldots,q^k$ by adding multiples of elements of the image.
A nonzero vector $(a_i)$ modulo $q$ annihilating the reduced image
would give an element $\prod_i l_i^{a_i/q}$ fixed over $K$.
Taking its $q$th power and then a valuation over $l_i$ would force
$q\mid a_i$ for every $i$, since $l_i$ is unramified in $K$
by \cite[Proposition 6.2(a,c,d), pp.~96--97]{ANT}. This is a
contradiction. The same argument with $K'=\Q(\zeta_{q^{k+1}})$
in place of $K$, still taking only $n$th roots of the $l_i$, gives
$[LK':K']=[L:K]$. Thus $L$ and $K'$ are disjoint over $K$.

If $\ord_q(p-1)=k$ and $p$ is unramified in $LK'$, Frobenius lies
in $\Gal(LK'/K)=\Gal(L/K)\times\Gal(K'/K)$ with nonidentity
second component. When the $i$th radical coordinate is zero, the reduction of
$l_i^{1/n}$ lies in $\mathbf F_p^\times$, so $o_p(l_i)$ divides
$(p-1)/n$ and is prime to $q$. Thus membership in $S_m$ requires
all coordinates nonzero. This property is stable under conjugation
in $\Gal(LK'/\Q)$, since fixing one radical over $K$ means fixing
every root of its polynomial and $K'/\Q$ is abelian. By Chebotarev
the proportion with these necessary conditions is
\[
 \frac{1}{\varphi(q^k)}\frac{q-1}{q}(1-q^{-k})^m
     = q^{-k}(1-q^{-k})^m ,
\]
where $\varphi$ is Euler's totient.
The finitely many ramified primes are immaterial for each $m,k$.

There are no eligible primes with $\ord_q(p-1)=0$.
For any integer $J\ge1$ the remaining tail with
$p\equiv1\bmod q^J$ has proportion $1/\varphi(q^J)$ by Chebotarev
in $\Q(\zeta_{q^J})$. Consequently
\[
 \overline d(S_m)\le
 \frac{1}{\varphi(q^J)}+
 \sum_{k=1}^{J-1}q^{-k}(1-q^{-k})^m.
\]
The derivative of $x^{m+1}$ is increasing on $[0,1]$, whence
\[
 (1-q^{-k-1})^{m+1}-(1-q^{-k})^{m+1}
 \ \ge\ (m+1)(1-q^{-k})^m q^{-k}(1-q^{-1}).
\]
Sum this inequality and let $J$ tend to infinity.
\end{proof}

\begin{theorem}\label{thm:positive-density}
Let $r$ have projective image $A_5$. Suppose that for every finite extension $L/F$ there are arbitrarily
large integers $m$ with the following property. For each set $T$ of
$m$ rational primes, the set of rational primes $p\notin T$
admitting a finite abelian extension $D/F$ as below has upper
density strictly greater than $2/(m+1)$.
\begin{enumerate}
\item $D$ is linearly disjoint from $L$ over $F$, and $r$ has a
cuspidal match over $D$.
\item For $l\in T$ and $v\mid l$ in $F$, the extension $D/F$ is
unramified at $v$ and the residue degree divides $p^a o_p(l)$
for some integer $a\ge0$.
\end{enumerate}
Then $r$ has a cuspidal match over $F$.
\end{theorem}
\begin{proof}
Use any available $m$ and $T$ twice to choose disjoint $A,B$ with
matches, first with $L=F$, then with $L=A$. As in
Theorem~\ref{thm:cyclotomic}, there is a single descent $\pi$ whose
lift agrees with the prescribed match over every abelian $D$
disjoint from $AB$ with a match. This uses only the rectangle
lemma and irreducibility over the composita.

Discard the finitely many $v$ ramified in $A$, $\pi$ or $r$.
At each remaining $v$ the two root multisets agree after taking
the residue degree power for $A$, and also for each of these $D$
unramified at $v$, by all-place comparison. If the multisets differ
at $v$, Lemma~\ref{lem:recover} forces a common prime divisor of
all those residue degrees. It must divide $[A:F]$.
If there were infinitely many such $v$, a single prime $q\mid[A:F]$
would work for infinitely many places $v_i$ over distinct rational
primes $l_i\ne q$.

Take $L=AB$, choose an available $m$ and set $T=\{l_1,\ldots,l_m\}$.
Apart from $p=q$ every
eligible $p$ must satisfy $q\mid o_p(l_i)$ for every $i\le m$ by
the second condition. Their upper density is therefore at most
$2/(m+1)$ by Lemma~\ref{lem:orders}, a contradiction. This proves
almost-everywhere equality.
\end{proof}

\begin{corollary}\label{cor:cyclotomicdensity}
For $r$ with projective image $A_5$ it suffices to have a match over $F(\zeta_{p^{a_p}})$ for a set of
rational primes of positive upper density, with any positive integers
$a_p$.
\end{corollary}
\begin{proof}
The disjointness argument in Theorem~\ref{thm:cyclotomic} holds for
all powers $p^{a_p}$ simultaneously since $p$ is totally ramified.
At $v\mid l\ne p$ inertia is trivial and the residue degree divides
the order of $l$ modulo $p^{a_p}$. Reduction of units modulo $p$
has kernel of order $p^{a_p-1}$, so the degree divides
$p^{a_p-1}o_p(l)$. Removing finitely many primes for $T$ and $L$
does not change the upper density. For all sufficiently large $m$
it exceeds $2/(m+1)$, so Theorem~\ref{thm:positive-density} applies.
\end{proof}

\subsection{One residual comparison along a tower}
\label{ssec:towerres}
\sectionopening{In this subsection, we use a residual comparison at $\ell\nmid[E:F]$ to descend a match from $E$ in Theorem~\ref{thm:towerres}.}

Here an auxiliary match makes injectivity of the reduction
unnecessary. Only the residue characteristics dividing the
tower degree need to be avoided. The assumption about base
change of the particular representation downstairs is important.

\begin{theorem}\label{thm:towerres}
Let $r$ have projective image $A_5$ over $F$ and let $E/F$ be
a tower of cyclic prime-degree steps. Let $\pi$ be as in
Section~\ref{sec:targets}. Suppose the iterated base change of
$\pi$ to $E$ matches $r|_{G_E}$. Assume that for a rational
prime $\ell\nmid [E:F]$ there is a continuous residual
representation $\rho:G_F\to\GL_2(\overline{\mathbf F}_\ell)$
and a unital reduction with
\[
  \nu:\Z[b_v:v\notin S]\longrightarrow\overline{\mathbf F}_\ell,
  \qquad \nu(b_v)=\tr\rho(\Frob_v)\quad(v\notin S),
\]
where $S$ contains the places ramified for $\pi$, $r$ or $\rho$, and satisfies
\[
 \liminf_{\lambda\downarrow0}\lambda
 \sum_{v\in S,\ f_v=1}(\log q_v)q_v^{-1/2-\lambda}<\infty .
\]
This includes $O(\sqrt X/\log X)$ such primes up to $X$ by partial
summation.
Then $\pi$ matches $r\otimes\mu$ for a finite character $\mu$
trivial on $G_E$. In particular $r$ has a match.
\end{theorem}
\begin{proof}
All base changes along the specified tower are cuspidal since
a pair would stay a pair at the top. They have finite order
central characters by the norm formula. The roots downstairs
have bounded finite order outside finitely many places, since
raising them to the residue degree of any one place above gives
the upstairs roots. We may enlarge $S$ by finitely many places.
Take a common multiple $M$ of these orders, the exponent of
$r(G_F)$ and the degree of the normal closure $L/F$ of $E$.
Extend $\nu$ to $\Z[\zeta_M]$ by the finite-module argument of
Theorem~\ref{thm:residual}. This argument does not require
$\ell\nmid M$. Reduction remains injective on roots of unity
of each order prime to $\ell$.

\smallskip
\noindent\emph{Identifying the residual trace up to twist.}
At absolute degree-one places over $E$ the Frobenius class is
that of the absolute degree-one place below it, away from
ramification. Each exceptional prime below accounts for at most
$[E:F]$ such primes, with unchanged norm. Thus the displayed
bound persists throughout the tower along the same sequence of
$\lambda$ tending to zero. In particular the omitted degree-one
primes have summable reciprocal norms, by taking one such
$\lambda<1/2$ with finite sum. The degree-one primes outside these
exceptions still meet every conjugacy class of every finite
Galois quotient of $G_E$ by Chebotarev, as in
Theorem~\ref{thm:residual}. Hence
\begin{equation}\label{eq:tracetop}
             \tr\rho(h)=\nu(\tr r(h))\qquad (h\in G_E).
\end{equation}
The normal closure $L/F$ is solvable. At each step its formation
amounts to adjoining to the previous normal closure all conjugates
of a cyclic extension after compositum. The new group over the
previous closure embeds in a product of cyclic groups of the prime
order of that step. So every prime dividing $[L:F]$ divides $[E:F]$. Thus
$G_L$ and its commutator subgroup still map onto $A_5$.

We show that the $\rho(h)$ for $h\in G_L$ span the full matrix
algebra even when $\ell$ is two, three or five. Choose $u,v$ in
the commutator subgroup of $G_L$ mapping projectively to $(123)$
and $(14)(25)$ respectively. Their product projects to a
five-cycle. Set $U=r(u)$, $V=r(v)$ and
$a=\tr U$, $c=\tr(UV)$. The determinants are one, $a=\pm1$,
$\tr V=0$ and $c^4-3c^2+1=0$, using the possible inverse
pairs of eigenvalues. For $e=(1,u,v,uv)$ the trace pairing
matrix $\big(\tr r(e_i e_j)\big)$ is
\[
 \begin{pmatrix}
 2&a&0&c\\ a&-1&c&ac\\ 0&c&-2&-a\\ c&ac&-a&c^2-2
 \end{pmatrix}.
\]
Indeed $U^2=aU-1_2$ and $V^2=-1_2$. Its determinant by
expansion is $-(c^2-3)^2=-c^{-4}$, a unit. Thus by
\eqref{eq:tracetop} the four matrices $\rho(e_i)$ have
nonsingular trace pairing and form a basis.

Let $C$ be the projective kernel of $r$. For $g\in C$ write
$r(g)=z_g1_2$. For $h\in G_L$ we have
$\tr\rho(ghg^{-1}e_i)=\tr\rho(he_i)$ for all $i$, by normality
and \eqref{eq:tracetop}. Thus $\rho(ghg^{-1})=\rho(h)$ by the
pairing, so $\rho(g)$ commutes with every matrix and equals
$z'_g1_2$. The character $z'_g/\nu(z_g)$ of $C$ is trivial
on $C\cap G_E$ by applying \eqref{eq:tracetop} to $gu$ and
using $a=\pm1$. Since $G_F=C G_L$, this ratio on $C$ defines
a character of $G_F/G_L$ trivial on the image of $G_E$.
It lifts to a complex character $\mu$ with the required
reduction, since its order divides $[L:F]$ and is therefore prime to
$\ell$, as $\ell\nmid[E:F]$. Applying \eqref{eq:tracetop} to the $G_L$ component
of every element shows that
\[
         \tr\rho(g)=\nu(\tr r'(g))\quad(g\in G_F),
                         \qquad r'=r\otimes\mu .
\]

\smallskip
\noindent\emph{Descent through a prime step.}
The residual trace comparison therefore holds for $r'$ and
the successive base changes at every intermediate field, on
degree-one primes outside exceptions of the same size as before.
Descend from the top. At one step write $A/B$ for the cyclic
extension of prime degree $p$, $\Pi$ for the representation at
$B$ and $s=r'|_{G_B}$. The base change matches $s|_{G_A}$.
The two determinants downstairs differ by a character $\xi$ of
$\Gal(A/B)$ by norm compatibility. At almost every place the
root pairs agree on raising both roots to the $p$th power,
including at split places where they agree already. At the
unramified places of $B$ write $b_w(\Pi)$ for the trace.

For $p=2$, if $\xi\ne1$, then at an inert good prime with
Frobenius $g$ the roots of $\Pi$ differ from those of $s(g)$
by one negative and one positive sign, giving
\[
                 |b_w(\Pi)|^2=4-|\tr s(g)|^2 .
\]
The squared trace of $s$ has conditional mean one on each of
the split and inert sets. Indeed the group average on $G_A$
is one by irreducibility, and the full average is one as well.
Use Chebotarev on the joint finite quotient. Thus the second
moment of $\Pi$ would be $(1+3)/2=2$, contradicting cuspidality.

For odd $p$ choose a character $\psi$ of $\Gal(A/B)$ with
$\Pi\otimes\psi$ of determinant $\det s$. Suppose $\psi\ne1$.
Take $g\in G_B$ projecting to a generator of this cyclic group
with $s(g)=z1_2$, possible since $G_A$ still maps onto $A_5$.
Choose $h$ in the commutator subgroup of $G_A$ with projective
order three, so $T=\tr s(h)=\pm1$. For each $0\le j<p$ choose
a good degree-one prime $w_j$ outside the exceptional set in
the class of $g^j h$ in the common finite quotient of $s$ and
$\Gal(A/B)$. Chebotarev permits all these choices. Then
\[
         y_j=z^{-j}\psi(g)^j b_{w_j}(\Pi)
\]
is the sum of two roots of product one whose $p$th powers
sum to $\tr(s(h)^p)$. Thus every $y_j$ is a root of
$D_p(X)-\tr(s(h)^p)$, where $D_0=2$, $D_1=X$ and
$D_{k+2}=XD_{k+1}-D_k$. The reductions of the $y_j$ are
$\nu(\psi(g))^j\nu(T)$, all distinct since $\ell\ne p$.
The reduction of this monic polynomial would therefore equal
$X^p-\nu(T)^p$. But $D_p$ has coefficient $-p$ at $X^{p-2}$
by induction, nonzero after reduction. Thus $\psi=1$.
We have proved equality of determinants in both cases.

Write $\alpha,\beta$ for the roots of $s(g_w)$ at a good
place, $g_w$ a Frobenius. For $\Pi$ we may therefore order the
roots as $\zeta\alpha,\zeta^{-1}\beta$, $\zeta^p=1$. For
degree-one places outside the exceptional set the reduced traces
agree. Thus $(\zeta-1)(\zeta-\beta/\alpha)$ reduces to zero.
If $\nu(\zeta)=1$, then $\zeta=1$. Otherwise the reduction of
$\beta/\alpha$ has order $p$. Its complex order is one of
$1,2,3,5$, so must itself be $p$. Injectivity on the $p$th
roots gives $\zeta=\beta/\alpha$. In either case the unordered
pairs agree in characteristic zero. All roots of $\Pi$ here
have bounded order away from finitely many places by the match
at the top. The discrepancies are therefore bounded, so the
displayed hypothesis gives \eqref{eq:weighted} in
Theorem~\ref{thm:cyclic} at this step. We obtain a
match over $B$ since the determinant already agrees.
This completes the induction.
\end{proof}

\begin{corollary}\label{cor:onecyclic}
Let $K/F$ be cyclic of prime degree $p$ and suppose $r|_{G_K}$
has a match. Choose any cuspidal descent $\pi$ of it. A match
over $F$ exists if and only if $\pi$ has a residual trace
comparison as in Theorem~\ref{thm:towerres} for one $\ell\ne p$.
\end{corollary}
\begin{proof}
The match is invariant, so descent is possible as in
Theorem~\ref{thm:coprime}, with finite order central character.
Theorem~\ref{thm:towerres} gives sufficiency. Conversely a match
over $F$ yields one such descent, and any other differs from it by a
finite character $\chi$, so the chosen descent $\pi$ matches $r\otimes\chi$.
Apply Theorem~\ref{thm:residual} to the pair $(\pi,r\otimes\chi)$. Its
converse direction allows any sufficiently large reducing prime, so one
may take $\ell\ne p$. Its exceptional set is the finite set of bad
places, so the counting condition of Theorem~\ref{thm:towerres} holds
trivially.
\end{proof}
For a multistep tower, a match only at the top need not provide
the particular base change required by Theorem~\ref{thm:towerres}.
After the first descent the new automorphic representation has
yet to be identified with the restricted Galois representation.
Invariance under the next step needs justification.

\subsection{Two residual traces in arbitrary distinct characteristics}
\label{ssec:twores}
\sectionopening{In this subsection, we allow both residual characteristics to divide the common exponent $M$. Theorem~\ref{thm:twores} also specifies when one comparison suffices.}

We return to the forward direction. Here the only
result needed from base change beyond solvable
descent is Theorem~\ref{thm:towerres} for one step
at a time.

Fix a positive integer $M$ such that the two roots
of the good polynomial of $\pi$ are $M$th roots of
unity outside a set $S$. Include in $S$ all bad
primes, and assume either
\begin{equation}\label{eq:tworescount}
   \#\{v\in S:f_v=1,\ q_v\le X\}\ll X^{3/7}/\log X
\end{equation}
or that
\begin{equation*}\tag{16.2a}\label{eq:tworesweighted}
 \liminf_{\lambda\downarrow0}\lambda
 \sum_{\substack{v\in S,\ f_v=1\\ \pi_v\ \mathrm{unramified}}}
 (1+|b_v|)(\log q_v)q_v^{-1/2-\lambda}<\infty .
\end{equation*}
Either bound gives $\sum_{v\in S}q_v^{-1}<\infty$, by partial
summation or by taking one $\lambda<1/2$ with finite sum and
adding the places of higher degree. A trace comparison
at $\ell$ consists of a continuous representation
$\rho_\ell:G_F\to\GL_2(\overline{\mathbf F}_\ell)$
unramified outside $S$ and a unital ring homomorphism
\[
 \nu_\ell:\Z[b_v:v\notin S]\longrightarrow
                    \overline{\mathbf F}_\ell,\qquad
      \nu_\ell(b_v)=\tr\rho_\ell(\Frob_v)\quad(v\notin S).
\]
There is no injectivity or determinant requirement.
For two comparisons the bound is required on their union,
with the maps restricted accordingly. For \eqref{eq:tworesweighted}
separate lower limits need not give a common sequence.

\begin{theorem}\label{thm:twores}
Under these hypotheses each of the following suffices
for an Artin match.
\begin{enumerate}
\item Trace comparisons in any two distinct
characteristics $p$ and $q$, even if both divide $M$.
\item A single trace comparison at $\ell\nmid M$.
For odd $\ell$ it suffices that the orders of the
ratios of the two roots are prime to $\ell$ outside $S$.
\end{enumerate}
Conversely, given a match, one can take $M$ to be
the exponent of its image, $S$ finite, and take
comparisons at all sufficiently large primes.
\end{theorem}

\begin{proof}
The converse is the reduction in
Theorem~\ref{thm:residual}. For the last variant of
the second assertion write $\omega_\ell$ for the
$\ell$-primary part of the central character.
The two $\ell$-primary components of the roots
coincide outside $S$. Their square is
$\omega_\ell(\Frob_v)$, identifying finite
characters by reciprocity. For odd $\ell$ choose $t$
with $2t\equiv-1\bmod\ord\omega_\ell$ and twist by
$\omega_\ell^t$. The resulting roots have order
prime to $\ell$. The trace comparison persists since
$\ell$-power roots reduce to one. More explicitly,
extend the reduction to $\Z[\zeta_M]$ by the
finite-module argument in Theorem~\ref{thm:residual}.
The values of $\omega$ are $M$th roots by Chebotarev
and the determinant outside $S$. Restrict the
extended reduction to the new trace ring.
The twist preserves absolute traces at all common good places
and hence preserves \eqref{eq:tworesweighted}.
A match of the twist gives a match by untwisting.
Thus in the single-comparison case we may assume
the order bound outside $S$ is prime to $\ell$.

\paragraph{From traces to polynomials.}
For each comparison extend the reduction as above.
Let $E/F$ be the abelian extension cut out by the
characters
\[
          \det\rho_\ell/(\nu_\ell\circ\omega).
\]
In the single-comparison case $[E:F]$ is prime to
$\ell$, since the multiplicative group of the
residue field has order prime to $\ell$. Use a tower
of cyclic prime-degree steps to form the base change
to $E$. At absolute degree-one places above good
primes outside $S$, unramified in the tower, the
residue degree over $F$ is one. The trace and the
two roots are unchanged. Thus on restricting the
residual representations to $G_E$ we have full
polynomial comparisons there. All omitted
degree-one counts increase by at most the fixed
degree of the extension and a finite error. One
may omit every place of higher absolute degree.
These observations about traces and counts hold
also at intermediate steps. In particular the weighted sum in
\eqref{eq:tworesweighted} upstairs is bounded by the degree times
that downstairs plus $O(1)$ before multiplication by $\lambda$,
since both norms and traces agree at absolute degree one outside
a fixed finite set. Thus the same sequence works at every step.
For descent the weaker sum in Theorem~\ref{thm:towerres} follows
by dropping $|b_v|$, or by partial summation under \eqref{eq:tworescount}.

If the base change is a pair, both characters have
$M$th power one at all the retained places, hence
everywhere by Lemma~\ref{lem:means}. In the twisted
variant use the new order bound. Thus the pair is
of finite order and we can descend by
Lemma~\ref{lem:descent}. We now work with the
cuspidal base change over $E$.

In the single-comparison case Corollary~\ref{cor:resroots}
applies. Under \eqref{eq:tworesweighted} the reduced pair determines
the complex pair by separability. Its trace has modulus at most two,
so at omitted good places the discrepancy is at most $|b_v|+2$
in the notation of the field in question. This gives
\eqref{eq:weighted} in Theorem~\ref{thm:cyclic}. The rest of the proof of that corollary
is unchanged. For two comparisons we prove the existence
of a match over $E$ in the next three steps.

\paragraph{Comparison of projective orders.}
Let $H$ be the joint finite image over $E$ and
$J\subset J_p\times J_q$ its projective image, with
surjective projections onto the two indicated groups.
If both groups are solvable then so is $H$, since
the scalar kernel is abelian. At retained primes
split completely in the extension cut out by $H$
each complex root reduces to one in both
characteristics. A root reducing to one has order
a power of the residue characteristic by separability
on the other primary parts. Thus both complex roots
are one. The omitted primes have zero logarithmic
density and contribute zero to the first mean by
Cauchy--Schwarz and Lemma~\ref{lem:means}. The
split mean is two and Theorem~\ref{thm:split}
gives a match.

Suppose then that $J_q$ is nonsolvable. A finite
nonsolvable subgroup of $\mathrm{PGL}_2$ over an
algebraically closed field has no nontrivial solvable
normal subgroup. Indeed the last nontrivial term of
the derived series of such a normal subgroup would
be a nontrivial abelian normal subgroup $A$. If $A$
contains a nonidentity unipotent, its unique fixed
point is fixed by all of $A$ by commutativity. This
unique common fixed point is preserved by the whole
group, which is then solvable by the affine description
of a point stabilizer. Otherwise choose a nonidentity
element of $A$ with two fixed points and put these
at zero and infinity.

The group $A$ preserves this
pair. If all its members fix the points separately,
the common fixed set is the pair, whose stabilizer
is solvable. If a member swaps the points, it acts
by inversion on the diagonal subgroup, which by
commutativity has order two. In suitable coordinates
$A$ is generated by $z\mapsto-z$ and $z\mapsto1/z$
in characteristic different from two. Its centralizer
consists of the same four transformations, by
commuting first with the former and then the latter.
Conjugation into $S_3$ with abelian kernel would again
give solvability.

Now $\ker(J\to J_p)$ identifies with a
normal subgroup of $J_q$. Each element is the image of a Frobenius
at a retained prime by Chebotarev on $H$,
since the exceptional places have zero logarithmic
density. The complex ratio reduces to one at $p$,
so has $p$-power order. At $q$ a matrix with
distinct eigenvalues has projective order that of
the reduced ratio, and a repeated eigenvalue gives
projective order one or $q$ by Jordan form.
Consequently every prime divisor of
$\#\ker(J\to J_p)$ lies in $\{p,q\}$ by Cauchy's theorem, proved by
the tuple count in Theorem~\ref{thm:residual}.
The kernel is solvable by Burnside's theorem
\cite[Theorem A, p.~1]{Putman} and hence trivial.
It follows that $J_p$ is nonsolvable, and interchanging
the roles proves
\[
                         J_p\simeq J\simeq J_q .
\]
In particular the two projective orders for each
element agree. The complex ratio at a retained prime
cannot have order divisible by both $p$ and $q$.
Otherwise its $p$-reduction keeps its nontrivial
$q$-part and its $q$-reduction loses it, both
matrices being semisimple with distinct eigenvalues.

\paragraph{A class function and its restrictions.}
The two residual polynomials now determine the
unordered complex pair. Indeed if two possible pairs
can be aligned with the same permutation in both
reductions, corresponding roots agree by the
two-characteristic argument at split primes.
Otherwise, writing the pairs as $(a,b)$ and
$(a',b')$, we have $a/a',b/b'$ of $p$-power order
and $a/b',b/a'$ of $q$-power order. In particular
$a/b=(a/a')(a'/b)$ is the product of a $p$-part and
a $q$-part. One is trivial. If $a=a'$ then
$b/b'$ has both orders and is one. If $b=a'$
the same holds for $a/b'$. This proves uniqueness.

Each conjugacy class of $H$ occurs at a retained
prime. Let $t$ be the class function giving the sum
of the recovered pair. Theorem~\ref{thm:cyclic}
applies by \eqref{eq:mass} or \eqref{eq:weighted}, since again
$|t|\le2$ and discrepancies occur only at omitted places.
Thus $t$ has degree two on each cyclic subgroup
and norm one by Lemma~\ref{lem:means}. Its cyclic
roots are precisely the recovered pair, as the
determinants agree at almost all places and
Chebotarev gives a prime in each class even after finite
deletions. In particular powering the group element
raises both recovered roots to that power.

An elementary subgroup $U$ of $H$ is the direct
product of a group of prime-power order with a
cyclic group of relatively prime order. In particular
its Sylow $p$- and $q$-subgroups commute and are
direct factors. If each contained an element with
distinct cyclic roots, their product would have
ratio order divisible by both primes. Indeed the two
elements have coprime orders and are powers of their
product. Thus one Sylow subgroup, say $U_p$, has
repeated roots throughout. The common root is a
character on $U_p$. To see this, its reduction at
$q$ gives scalar matrices since every element of
$U_p$ has order prime to $q$. Lift their scalar
character by injectivity on $p$-power roots.

On the complementary factor of order prime to $p$
lift the representation in characteristic $p$ by
the matrix averaging construction of
Theorem~\ref{thm:residual}. Use the order of the
complement as exponent, extending the reduction to
the cyclotomic ring for the least common multiple
of this order and $M$ by the same finite-module
argument. The lifted pairs are the recovered ones,
by injectivity on roots of order prime to $p$.
Tensor this lift with the scalar character on $U_p$.
It has trace $t|_U$ by the cyclic power rule and
coprimality of the orders of the two factors.

\paragraph{Integrality.}
We give the final step of Brauer's criterion
\cite[Theorem 7.11, pp.~30--31]{Bump}
in the form needed here. Fix a prime $l$ dividing
$|H|$, write $l^a$ for its full power there, and
take one representative $s$ of each conjugacy class
of elements of order prime to $l$. Let $P$ be a
Sylow $l$-subgroup of $C_H(s)$
\cite[Theorem 5.2, p.~78]{GT}. Set
\[
 E_s=\langle s\rangle\times P,\qquad
 F_s=\Ind_{E_s}^H\big(\ord(s)\mathbf1_{\{s\}}\otimes1\big),
 \qquad F_*=\sum_s F_s .
\]
The inducing function is a cyclotomic-integer
combination of characters by finite Fourier
inversion, with coefficients $\overline{\xi(s)}$
for the characters $\xi$ of $\langle s\rangle$.
At $g=su$ with $u$ an $l$-element commuting with
$s$, $F_s(g)$ counts the fixed cosets of $u$ in
$C_H(s)/P$. Indeed a contributing conjugator
must centralize $s$ by taking the prime-to-$l$
part, and the weight $\ord(s)$ cancels the factor
$\ord(s)$ in $|E_s|$. The count is prime to $l$
since nontrivial orbits have size divisible by $l$
and the index is prime to $l$. No other
representative contributes. Every element is
conjugate to one of this form, so $F_*$ is
integer-valued and everywhere prime to $l$.

For $k=\varphi(l^a)$ we have $F_*^k\equiv1\bmod l^a$
pointwise. For any irreducible character $\theta$ of
$H$, the inner product $\langle tF_*^k,\theta\rangle$
is an algebraic integer. Indeed expand one factor
$F_*$ and restrict $tF_*^{k-1}$ and $\theta$ to
$E_s$ in the inner product with each induced
function. This identity follows by summing over
conjugators. The restriction of $t$ is a character
as just proved, and all other factors are
algebraic-integer combinations of characters.
By the congruence and the character sum defining
the inner product,
\[
             \frac{|H|}{l^a}\langle t,\theta\rangle
                   \quad\text{is an algebraic integer}.
\]
It is rational by Theorem~\ref{thm:cyclic}, hence
integral. Varying $l$ proves $\langle t,\theta\rangle
\in\Z$. Norm one and $t(1)=2$ now show by
Lemma~\ref{lem:translate} that $t$ is a genuine
irreducible character of degree two. This gives
the match over $E$.

\paragraph{Descent.}
Descend the fixed sequence of base changes in reverse
order. At a prime step $A/B$, a solvable match over
$A$ descends by Lemma~\ref{lem:descent}. Otherwise
the match over $A$ has projective image $A_5$ by
Lemma~\ref{lem:classification}. It is invariant
under conjugation by $G_B$ by the good polynomials
and Chebotarev. The intertwiner and scalar-root
construction in Lemma~\ref{lem:descent} extends it
to a finite representation of $G_B$. This construction
for an irreducible representation does not require
solvability. The resulting projective image contains
$A_5$ and therefore equals $A_5$ by the same
classification.

Choose a comparison of characteristic different from
$[A:B]$. In the two-comparison case this choice can
change at each step. With only one comparison it is
possible by the degree of $E/F$. Restriction to $G_B$
gives the trace hypothesis of Theorem~\ref{thm:towerres}
by the degree-one observation at the beginning,
enlarging the exceptional set by the finitely many
additional ramified places. Use that theorem for
this one step with the extension just constructed.
It gives a match for the specified representation
over $B$, possibly twisting the extension by a
character of $\Gal(A/B)$. This is exactly what is
needed for the next step and proves the theorem.
\end{proof}

\begin{iqlemma}[Two comparisons without a prescribed exponent]\label{lem:jointres}
Suppose $\omega$ has finite order and we have trace comparisons
at distinct primes $p,q$ off $S$ satisfying \eqref{eq:tworescount}.
Either of the following conditions suffices for a match.
\begin{enumerate}
\item At each $v\notin S$ the two roots are roots of unity,
with no common order bound assumed.
\item The map $b\mapsto(\nu_p(b),\nu_q(b))$ is injective on the
set of traces $b_v$ for $v\notin S$.
\end{enumerate}
In either case one may replace \eqref{eq:tworescount} by
\eqref{eq:tworesweighted}.
In particular $O(\sqrt X/\log X)$ exceptional primes of degree one
up to $X$ suffice if the good traces are bounded.
\end{iqlemma}
\begin{proof}
In the first case fix $\ell=p$ or $q$. The reduced traces lie in a
single finite field $k_\ell$ by finiteness of the residual image.
Enlarge it to contain all roots of $X^{\ord(\omega)}-1$ in
$\overline{\mathbf F}_\ell$. For each $v$ separately extend the
reduction to the ring obtained by adjoining the two roots at $v$.
This extension is integral since the roots are torsion, so lying
over and embedding the resulting algebraic residue extension into
$\overline{\mathbf F}_\ell$ suffice. The reduced product belongs to
$k_\ell$ by its order, independently of any residual determinant
comparison. Thus the reduced roots lie in the quadratic extension
of $k_\ell$. If a complex root has order $m$, its prime-to-$\ell$
part has order dividing $|k_\ell|^2-1$: reduction is injective on
roots of order prime to $\ell$, since a nonidentity root of order
$d$ reducing to one would give $d=0$ in the residue field by the
geometric sum. Consequently
\[
 m\mid\operatorname{lcm}(|k_p|^2-1,|k_q|^2-1),
\]
since each prime power dividing $m$ survives at one of the two
characteristics. Theorem~\ref{thm:twores}(1) applies.

In the second case let $H$ be the joint image. Every conjugacy
class of $H$ occurs off $S$. Indeed, under either exceptional-set
bound, $\sum_{v\in S}q_v^{-1}$ converges. For degree one use partial
summation under \eqref{eq:tworescount}, or take one $0<\lambda<1/2$
with finite weighted sum. Higher degrees contribute at most
$[F:\Q]\sum_{m\ge2}m^{-2}$. Now apply Lemma~\ref{lem:means} to
the indicator of the class.

On each class the residual traces therefore specify a unique
complex trace $t(g)$ realized off $S$. The discrepancy vanishes
off $S$ and elsewhere at good primes is bounded by
$(1+\max_H|t|)(1+|b_v|)$. Apply Theorem~\ref{thm:cyclic} using
\eqref{eq:mass} in the counting case and \eqref{eq:weighted} in
the weighted case. Outside a \emph{finite} set $S'$ containing all
ramified places we now have $b_v=t(\Frob_v)$ and both roots have
order dividing the exponent of $H$.

It is essential here that $S'$ need not contain $S$. Every $t(g)$
already belongs to $\Z[b_v:v\notin S]$ and reduces at both primes
to the traces of the corresponding projections of $g$. Thus
$\Z[b_v:v\notin S']$ is a subring of that original ring, and the
restricted maps give both comparisons even at $v\in S\setminus S'$.
Apply Theorem~\ref{thm:twores}(1) with $S'$. The last assertion
follows by partial summation, since for bounded traces the indicated
count gives a weighted sum $O(1/\lambda)$ before multiplication
by $\lambda$.
\end{proof}

\begin{iqlemma}[Different exceptional sets]\label{lem:threeholes}
Let $\omega$ have finite order. For each of three distinct rational
primes $\ell$ suppose there is a trace comparison outside $S_\ell$
with the exceptional-set bound of Theorem~\ref{thm:towerres},
separately for each $\ell$. Suppose that outside a finite set every
degree-one place admits at least two of the comparisons and both
complex roots there are roots of unity. Then $\pi$ has a match.
\end{iqlemma}
\begin{proof}
Discard that finite set and all places of higher absolute degree
from all three comparisons. The first argument of
Lemma~\ref{lem:jointres}, applied to each of the three possible
pairs on its common domain, gives a common exponent $M$ by taking
the least common multiple. Include the order of $\omega$ in $M$.
Extend each reduction from its own trace ring to $\Z[\zeta_M]$.
As in Theorem~\ref{thm:twores}, pass to the finite abelian extension
$E/F$ cut out by all three determinant discrepancies. At absolute
degree one over $E$ each available comparison now gives the full
reduced polynomial. Each exceptional set still satisfies its own
bound, since norms are unchanged and there are at most $[E:F]$
places above each prime. Their union has summable reciprocal norms,
which suffices for Chebotarev, even though the three lower limits
may use different sequences.

If the base change is a pair, the $M$th powers of its characters
are trivial by Lemma~\ref{lem:means}, so Lemma~\ref{lem:descent}
applies down the tower. Suppose it is cuspidal. Write $H$ for the
joint residual image over $E$. If all projective images are solvable,
$H$ is solvable. At degree-one primes splitting completely in the
extension cut out by $H$, outside the union, both roots reduce to
one in two characteristics and hence equal one. The omitted primes
contribute zero to the mean by Cauchy--Schwarz and
Lemma~\ref{lem:means}. Theorem~\ref{thm:split} gives a match over $E$.

Otherwise choose a nonsolvable projective image. Pairing it with
each other image, the projective-order argument of
Theorem~\ref{thm:twores} gives isomorphisms through both projections
of each paired projective image. Indeed that argument needs only a
representative of every joint conjugacy class outside the union,
which we have. Thus all three projective orders agree on each element
of $H$. Choose for each class a prime outside the union representing
it. At any other retained prime in that class, use the two available
characteristics. The reduced polynomials in those characteristics
agree with those at the chosen prime. As in the class-function step
of Theorem~\ref{thm:twores}, equality of projective orders excludes
a root ratio of order divisible by both characteristics. The two
polynomials therefore determine the same complex pair at both primes.

In particular every retained trace over $E$ is a trace from the
common domain. All three reductions on the cyclotomic ring consequently
give the correct traces even where one comparison was missing.
Theorem~\ref{thm:twores}(1) now applies over $E$ with only finitely
many degree-one exceptions. Finally at each prime-degree descent
step use Lemma~\ref{lem:descent} for solvable image. Otherwise extend
the match as in the descent step of Theorem~\ref{thm:twores} and
apply Theorem~\ref{thm:towerres} with one characteristic different
from the step degree. This uses only its own exceptional set at that
step, so no simultaneous lower-limit estimate is required.
\end{proof}

\subsection{All further towers from one cyclic match}
\label{ssec:towertest}
\sectionopening{In this subsection, we start from one match over a cyclic extension of prime degree $p$. Theorem~\ref{thm:towertest} describes the further towers giving matches by a divisibility condition on residue degrees.}

Let $A/F$ be cyclic of prime degree $p$ with a match for
$r|_{G_A}$. Consider the cuspidal descents to $F$ of that
match having central character $\det r$. Write $\mathcal D$
for the set of their isomorphism classes. For $\Pi\in\mathcal D$
write $S(\Pi)$ for the set of finite primes unramified for
both $\Pi$ and $r$ where their polynomials differ.

\begin{theorem}\label{thm:towertest}
For $p$ odd, $\mathcal D$ has one member. For $p=2$ there
are two, exchanged by the quadratic twist of $A/F$.
For a tower $D/F$ of cyclic prime-degree extensions the
following are equivalent.
\begin{enumerate}
\item The restriction $r|_{G_D}$ has a match.
\item For some $\Pi\in\mathcal D$,
\begin{equation}\label{eq:alllocaldegrees}
              p\mid f(w/v)
       \qquad(v\in S(\Pi),\ w\mid v\text{ in }D),
\end{equation}
where $f(w/v)$ is the residue degree, even at ramified primes.
\item For some $\Pi\in\mathcal D$, at most $O(\sqrt X/\log X)$
members $v$ of $S(\Pi)$ of absolute degree one with $q_v\le X$
admit a prime of relative residue degree one in $D$.
\end{enumerate}
The tower may be trivial.
\end{theorem}

\begin{proof}
A descent exists as in Corollary~\ref{cor:onecyclic}. All
descents differ by twists from $\Gal(A/F)$, and the discrepancy
of central characters also comes from this group. For odd $p$
squaring on its character group is bijective. For $p=2$ the
second-moment argument in the quadratic step of
Theorem~\ref{thm:towerres} proves equality of central characters
without using any residual comparison. The two twists in that
case are distinct since otherwise the lift to $A$ would be a
pair, as in the proof of Lemma~\ref{lem:rectangle}.

Fix one $\Pi\in\mathcal D$. At every finite $v$ unramified for
both systems their unordered pairs agree on taking $p$th
powers. Indeed on base change to $A$ they agree at every prime
unramified for both, including primes ramified in $A$, by the
all-place comparison \cite[Proposition 1.5]{MR}. The norm pullback on unramified
inducing characters raises their values to the local residue
degree by \cite[Ch.~2, pp.~9--10, 13]{BC}, and the residue
degree divides $p$.

The strict local bound on both roots ensures
that the lifted ratio has modulus strictly between the inverse
norm and the norm upstairs. Hence normalized induction stays
irreducible by \cite[Theorem 3.3]{JL}, including when the
extension is ramified. This argument also works step by step
for $D/F$ since the residue degrees multiply. At $v\in S(\Pi)$
the two pairs therefore agree on raising to a positive power
$f$ precisely when $p\mid f$. In fact two agreeing exponents
$p,f$ prime to each other would force agreement before taking
powers by Lemma~\ref{lem:recover}.

The lift $\Pi_D$ is cuspidal, since its further lift to $AD$
agrees with the cuspidal match obtained from $A$ by the good
power formula. Suppose $r|_{G_D}$ has a match. It too lifts
to that same representation. If $A\subset D$ this proves that
$\Pi_D$ is the match. Otherwise $AD/D$ is cyclic of degree
$p$, and the two representations over $D$ differ by a character
of $\Gal(AD/D)$, identified with $\Gal(A/F)$ by restriction.
This character has square one by equality of the central
characters. Twisting $\Pi$ by the corresponding character over
$F$ thus stays in $\mathcal D$ and gives the match on lifting
to $D$. For this choice, comparison at every place upstairs
gives \eqref{eq:alllocaldegrees} by the preceding paragraph.

The second assertion implies the third. Under the third, at
absolute degree-one primes upstairs a disagreement comes, up
to finitely many exceptions, from just such a prime downstairs.
Their norms agree and the count increases by at most $[D:F]$.
The roots of $\Pi$ outside a finite set have bounded order by
the $p$th-power identity. The same holds for $\Pi_D$.
Theorem~\ref{thm:cyclic} with \eqref{eq:weighted} applied over
$D$ to the character of $r|_{G_D}$ therefore gives the match
since the determinants agree.
\end{proof}

For odd $p$ this describes the other cyclic extensions of
degree $p$ giving matches. Identify the $p$th roots of unity
with the additive group of $\mathbf F_p$. Among all characters
with values in this group take the subspace unramified at
every $v\in S(\Pi)$, with $\Pi$ the unique member of
$\mathcal D$. The matching fields correspond exactly to lines
in this space that avoid every hyperplane
$\eta(\Frob_v)=0$ for $v\in S(\Pi)$. Indeed a cyclic extension
of prime degree has residue degree divisible by $p$ exactly
at inert unramified primes. Each evaluation is nonzero as a
functional, as shown by the character of $A/F$.

\begin{corollary}\label{cor:projfield}
Let $p\ge7$ and take the unique $\Pi$ above. At a prime
unramified for both systems put $x_v=|b_v(\Pi)|^2$.
Then
\[
   v\in S(\Pi)\quad\Longleftrightarrow\quad
           \Q(\zeta_p+\zeta_p^{-1})\subseteq\Q(x_v).
\]
In particular a match over $F$ is equivalent to
$[\Q(x_v):\Q]<(p-1)/2$ at degree-one primes outside
$O(\sqrt X/\log X)$ exceptions up to $X$.
\end{corollary}
\begin{proof}
Write $\alpha,\beta$ for the roots of $r(\Frob_v)$.
The roots for $\Pi$ have the form $\zeta\alpha,\zeta^{-1}\beta$
with $\zeta^p=1$ by the power and determinant identities. Thus
\[
                x_v=2+z+z^{-1},\qquad z=\zeta^2\alpha/\beta .
\]
The order $d$ of $\alpha/\beta$ belongs to $\{1,2,3,5\}$.
In case of agreement $x_v$ has degree at most two. In case
of disagreement $\zeta\ne1$ and $z^d$ has order $p$. The field
generated by $z+z^{-1}$ contains $z^d+z^{-d}$ by the recurrence
for $D_d$ in Theorem~\ref{thm:towerres}. This generates the
indicated field of degree $(p-1)/2>2$, since any primitive
$p$th root has degree $p-1$ and is quadratic over the real
field generated by its sum with its inverse. The degree is given by
\cite[Theorem 6.4(a), p.~99]{ANT}. The last assertion is the trivial
tower in Theorem~\ref{thm:towertest}.
\end{proof}

Assume $p\ge7$ for the rest of this subsection. One can equivalently ask
for one Galois conjugate of the descent. We spell out the required automorphy, as existence
of an algebraic conjugate of the coefficients alone gives no
such representation.

Twist both $r,\Pi$ by a common finite character so that the
determinant has order prime to $p$. Indeed the $p$-primary part
of the determinant admits an inverse square root among its own
powers. At common good primes this preserves membership in
$S(\Pi)$ and the value of $x_v$. The eigenvalues
of the new $r$ have orders prime to $p$ since this is true
of their products and ratios. Let $m$ be the exponent of the image
of the new $r$, which is prime to $p$ since every element is
diagonalizable with eigenvalues of order prime to $p$. Every good root for the new $\Pi$
lies in $\Q(\zeta_{mp})$ by the $p$th-power identity. Let
$\sigma$ fix $\zeta_m$ and take $\zeta_p$ to $\zeta_p^2$.
Such an automorphism exists by the Chinese remainder theorem
and \cite[Theorem 6.4(a), p.~99]{ANT}.

With $r,\Pi$ replaced by these twists, a match for $r$ exists if and
only if the traces
$\sigma(b_v(\Pi))$ at degree-one primes occur in a unitary
cuspidal representation $\Pi'$ of finite order central character,
up to $O(\sqrt X/\log X)$ exceptions up to $X$. We need no
bounds on the exceptional traces of $\Pi'$. Indeed a match
would equal $\Pi$ by uniqueness in $\mathcal D$, so the trace
system would be fixed.

Conversely, sum the Rankin--Selberg pairings of $\Pi'$ against
the $p$ twists of $\Pi$ by characters $\eta$ of $\Gal(A/F)$.
As in the proof of Proposition~\ref{prop:two}, we get
\[
 \sum_\eta \mathbf 1_{\Pi'\simeq\Pi\otimes\eta}
     =p\,{\cal M}_F\!\left(\mathbf 1_{v\ \mathrm{split\ in}\ A}\,
                   b_v(\Pi')\overline{b_v(\Pi)}\right)=1 .
\]
Here the good roots of $\Pi$ have modulus one and those of
$\Pi'$ have exponent strictly below $1/2$, so the higher
powers converge absolutely at one. For the second equality,
the exceptional set and all primes of degree at least two
give zero contribution by Cauchy--Schwarz and
Lemma~\ref{lem:means}. On the remaining split primes
$b_v(\Pi)=\tr r(\Frob_v)$ is fixed by $\sigma$. The mean of its
squared modulus on this set, with the factor $p$, is one by
Chebotarev on the common quotient and irreducibility of
$r|_{G_A}$.

Thus $\Pi'\simeq\Pi\otimes\eta$ for some $\eta$. At the good
degree-one primes apart from the allowed errors we have
$\sigma(x_v)=|\sigma(b_v(\Pi))|^2=x_v$ since complex conjugation
commutes with $\sigma$. Its action on
$\Q(\zeta_p+\zeta_p^{-1})$ is nontrivial. Apply
Corollary~\ref{cor:projfield}, which needs $p\ge7$: so $v\notin S(\Pi)$
at all but the allowed degree-one primes, and the corollary gives a
match for the twisted $r$; untwisting gives one for the original $r$. The argument uses conjugation of the
traces of the twisted descent throughout.

\section{The rank-sixteen alternative and biquadratic descent}\label{sec:ranksixteen}
\sectionopening{In this section, we show that below translate rank thirty-two the hypotheses of Theorem~\ref{thm:cyclic} give either a match or the rank-sixteen alternative (Theorem~\ref{thm:sixteen}), sharpen the square-root count at small rank (Theorem~\ref{thm:smallreal}) and deduce a discriminant range over $\Q$ (Corollary~\ref{cor:rootdisc}).
\par
We then study matches over the three quadratic subfields of a biquadratic extension (Theorem~\ref{thm:threefields}), with an exact local criterion (Proposition~\ref{prop:localbq}), three sufficient conditions for a match over $F$ (Corollary~\ref{cor:bqtest}), the set of all matching quadratic fields (Theorem~\ref{thm:affine}) and the frequency of disagreements in a prescribed class (Proposition~\ref{prop:recur} and Corollary~\ref{cor:affinefreq}). Abelian extensions of arbitrary degree are treated in Section~\ref{sec:abeliandescent}.}
\subsection{The first possible failure of the rank criterion}
\label{ssec:sixteen}
\sectionopening{In this subsection, we show that below translate rank thirty-two, failure of a match under the hypotheses of Theorem~\ref{thm:cyclic} forces the rank-sixteen formula \eqref{eq:sixteen}. Theorem~\ref{thm:sixteen} leaves open whether a cusp form realizes this alternative.}

For the range below thirty-two we obtain a dichotomy. It uses
both the cyclic characters and the automorphic origin of the
traces. Write $B=C_2\times C_2$ and put
\[
 \epsilon(1)=1,\qquad \epsilon(a)=-1\quad(a\in B\setminus\{1\}).
\]

\begin{theorem}\label{thm:sixteen}
Suppose $H,t,\pi$ satisfy the hypotheses of
Theorem~\ref{thm:cyclic}, with translate rank less than
thirty-two. Either the rank is four and $\pi$ has a match
through $H$, or the rank is sixteen and there are a
two-dimensional irreducible representation $V$ of $H$
of projective image $A_5$ and a surjection $q:H\to B$ with
\begin{equation}\label{eq:sixteen}
       t=\chi_V\,(\epsilon\circ q),\qquad d=\det V .
\end{equation}
In the latter case the unique negative coefficient of $t$ in
the character basis identifies $V$, and the other three
identify $\ker q$. There is then no Artin match for $\pi$
even through a larger quotient.
\end{theorem}

If the rank is four, the proof of Theorem~\ref{thm:rank}, which uses
only the conclusions of Theorem~\ref{thm:cyclic}, gives the match.
We prove the rest of the theorem in four steps. Throughout we divide
$H$ by the common kernel of the irreducible constituents
of $t$ in Lemma~\ref{lem:translate}, meaning those with nonzero
coefficient. The rank is unchanged. The character $d$ descends
by $2d(g)=t(g)^2-t(g^2)$. The cyclic characters descend too.
If $g^n$ lies in the common kernel, $t(g^n)=2$, so both cyclic
roots at $g$ have $n$th power one. Denote the reduced quotient
by $H$ again. Assume that the rank is not four. Then $\pi$ has no match through $H$:
a match $r$ would give $b_v=\tr r(\Frob_v)$ almost everywhere, hence
$t=\tr r$ on $H$ by Chebotarev, with $r$ irreducible since
${\cal M}_F(|b_v|^2)=1$ by Lemma~\ref{lem:means}; then $t$ would have
rank four by Lemma~\ref{lem:translate}, contrary to assumption.

\paragraph{Step one. Restricting possible constituents.}
Theorem~\ref{thm:cyclic} and Lemma~\ref{lem:means} give
\[
 t=\sum c_i\chi_i,\qquad c_i\in\Q\setminus\{0\},\qquad
 \sum c_i^2=1,\qquad \sum d_i c_i=2,\qquad
                    \sum d_i^2<32 ,
\]
where $d_i\ge2$ are the degrees. A single coefficient would
give rank four. Thus $|c_i|<1$. Since $t=d\bar t$, the
involution $R\mapsto d\otimes R^\vee$ permutes the constituents
and $c_{d\otimes R^\vee}=\overline{c_R}=c_R$, the coefficients
being rational. No degree-two term has solvable
image. Otherwise Langlands--Tunnell gives a cuspidal partner and
pairing its trace with that of $\pi$ gives $c_i$ by Chebotarev.
This is zero or one by the Rankin--Selberg calculation in the
proof of Proposition~\ref{prop:two}, since both have modulus-one
roots almost everywhere.

We will use the fact that for rational numbers $a_1,a_2,a_3$
\begin{equation}\label{eq:binary}
  3\sum a_i^2-\big(\sum a_i\big)^2=2(x^2+xy+y^2),
             \quad x=a_1-a_2,\quad y=a_2-a_3
\end{equation}
is either zero or has odd two-adic valuation. After scaling
$x,y$ by a common power of two so both have odd denominators
and at least one has odd numerator, the parenthesis is a unit.

No degree greater than five is possible. A degree-five term
requires just one further term of degree two. The two equations
give coefficients $20/29,-21/29$ respectively. For an eigenvalue
at any element let $m,n$ be the respective multiplicities.
The cyclic character requires $29\mid20m-21n$, so $0\le m\le5$,
$0\le n\le2$ give only $(0,0)$ and $(5,2)$. This would force
scalar actions.

We next prove that a faithful family is obtained by retaining
only degree-two terms and those degree-three terms fixed by the
involution. By the rank bound we discard at most a single
representation of degree four, or a pair of degree-three
representations exchanged by the involution. Denote their sum
by $W$, their number by $e$, their common coefficient by $c$ and
their total dimension by $b=4$ or $6$. Suppose the common kernel
$J$ of the retained representations is nontrivial. For any
$1\ne g\in J$ there is in $W(g)$ an eigenvalue $\lambda\ne1$
of multiplicity $m$. The cyclic character gives $cm\in\{1,2\}$,
hence $0<c<1$. The remaining degrees are either at most three
twos, or a three and at most one two. Pad absent coefficients
with zeros. In the first case by \eqref{eq:binary}
\[
        A=3(1-ec^2)-(1-bc/2)^2
\]
must vanish or have odd two-adic valuation, and be nonnegative.
In the second case with remaining coefficients $a,a'$ in order
of degrees three and two,
\[
        D=13(1-ec^2)-(2-bc)^2=(2a-3a')^2
\]
must be a rational square. Substitution of all $c$ with the
indicated multiplicity property gives
\[
\begin{array}{cc|rrrrrrr}
 b&&1/6&1/5&1/4&1/3&2/5&1/2&2/3\\ \hline
 4&A&-&-&41/16&23/9&-&9/4&14/9\\
 4&D&-&-&179/16&100/9&-&39/4&61/9\\
 6&A&31/12&13/5&41/16&7/3&2&5/4&-2/3\\
 6&D&203/18&283/25&89/8&91/9&217/25&11/2&-23/9
\end{array}
\]
Here $(4,1/3)$ survives only the condition on $D$ (it is $(10/3)^2$), while
$(4,2/3)$ and $(6,2/5)$ survive only the condition on $A$ (odd $2$-adic
valuation). In every surviving case, $c=2/(b-1)$ or $(b,c)=(4,1/3)$.
Since $cm$ must be integral, every nonidentity element of $J$
has spectrum $(1,\lambda,\ldots,\lambda)$ in $W$ with
$\lambda$ of multiplicity $b-1$. When $c=2/(b-1)$ the cyclic
roots are $\lambda,\lambda$, so $\lambda=\det W(g)/d(g)^{(b-2)/2}$.
When $(b,c)=(4,1/3)$ they are $1,\lambda$, so $\lambda=d(g)$.
Hence $\lambda$ is a character on $J$. The restriction of
$W$ is $1\oplus(b-1)\lambda$ by its character. Its fixed space
has dimension one and is $H$-stable by normality, impossible
for these constituents. This proves faithfulness of the
retained family.

\paragraph{Step two. Independent simple factors.}
In a retained degree-three representation $R$ put
$\delta=\det R/d$. The isomorphism $R\simeq d\otimes R^\vee$
implies $\delta^2=d$. Thus $\delta^{-1}R$ has determinant one
and is self-dual. Its invariant nondegenerate bilinear form
is symmetric since its transpose is proportional by irreducibility
and an alternating form would be degenerate in odd dimension.
The image therefore embeds in $\mathrm{SO}_3(\C)$ and hence
in $\mathrm{PGL}_2(\C)$. Indeed its action on the isotropic
conic is faithful since four points in general position force
a projective transformation of the plane fixing them individually
to be scalar, and the only scalar in $\mathrm{SO}_3$ is the
identity. In suitable coordinates the conic is $XZ=Y^2$,
parametrized by $[s^2:st:t^2]$ with inverse given on the two
charts by consecutive coordinates. An automorphism of the
parameter line has degree one, since degrees multiply under
composition by substitution of coprime homogeneous polynomials
and there is an inverse.

Let $N$ be the stable term of the derived series of $H$. It is
perfect and $H/N$ is solvable. If $H$ were solvable, the split
mean for its field would be $t(1)=2$ and Theorem~\ref{thm:split}
would give a match. Thus $N\ne1$. The retained representations
of solvable image kill $N$. Each of the other retained
representations has projective image $A_5$ by
Lemma~\ref{lem:classification}. Keeping one map per distinct
projective kernel gives a surjection
\[
                      H\longrightarrow A_5^m .
\]
Indeed $A_5$ is simple since no proper union of classes of
sizes $1,15,20,12,12$ containing the identity has size dividing
$60$ except the identity alone. These sizes follow from the
centralizers of the three nonidentity cycle types, of orders
four, three and five; the $24$ five-cycles form two classes of size
$12$. Induct on $m$. The kernel over the first
$m-1$ factors maps onto the last or trivially by simplicity.
In the latter case the last map factors through $A_5^{m-1}$.
Any surjection from this product onto $A_5$ comes from one
factor by simplicity and commutation of the images. This would
repeat a kernel. The map on $N$ is still onto by perfectness
of $A_5$.

For each factor $j$ let $N_j$ be the commutator group of its
preimage in $N$, with the other coordinates set equal to one.
It maps onto that factor and acts trivially in the retained
representations over every other factor, since their original
preimage actions were scalar. The $N_j$ therefore commute
and form a direct product by faithfulness. They generate $N$,
since their product surjects onto $A_5^m$ and the kernel on
$N$ acts by scalars in all retained representations and is
central. Here we used $N=[N,N]$. In particular each $N_j$
is perfect. The projective kernel in $H$ centralizes $N$,
since $N$ acts trivially in all the retained representations
of solvable image. Thus $H=C_H(N)N$, where $C_H$ denotes
the centralizer in $H$.

If the $j$th factor is seen only by the retained representations
of degree three then $N_j=A_5$, since the scalar kernel in
$\mathrm{SO}_3$ is trivial. Otherwise $N_j$ is the full inverse
image of $A_5$ in $\SL_2(\C)$ for one of its degree-two maps.
Here are the details of the possible central kernel. Every
degree-two representation over $j$ has determinant one on
$N_j$ and acts by signs on the kernel $Z_j$. Above a Klein four
group in $A_5$ take lifts of two distinct nonidentity elements.
Their commutator $z_j$ acts by the negative sign in every such
representation, by the exchange of eigenlines in
Lemma~\ref{lem:a5}. The full preimage $J_j$ is generated by
the two lifts and $Z_j$, so its commutator group is
$\langle z_j\rangle$.

The ratio of any two of the scalar
characters on $Z_j$ therefore extends to a character of $J_j$.
Indeed pass to its abelianization and extend characters of
subgroups of finite abelian groups one generator at a time,
taking an $n$th root of the prescribed value on its $n$th power
when its order modulo the subgroup is $n$. The determinant of
induction of the extension to $N_j$ restricts to the fifteenth
power of the ratio by centrality and index fifteen. It is
trivial by perfectness. The ratio is a ratio of sign characters, so
its order divides two and its fifteenth power is itself; the sign of
the coset permutation contributes nothing on central elements. Thus
the ratio is trivial too. By
faithfulness $Z_j$ consists of just the two common signs,
proving the assertion.

\paragraph{Step three. Choosing a single factor.}
Let $g$ be uniform on $N$ and write $\mathbb E$ for expectation.
We have
\begin{equation}\label{eq:basecat}
          \big(\mathbb E |t(g)|^{2j}\big)_{0\le j\le4}
                             =(1,1,2,5,14).
\end{equation}
Indeed base change to the field of $N$ is available through
$H/N$. Its good trace function is $t|_N$ by the power identities.
This base change has no solvable match, which would descend by
Lemma~\ref{lem:descent} and give a genuine character after
inflation of $t$ to a common finite quotient. By averaging over
the kernel, a genuine character inflated as a class function
has to come from the smaller quotient. More explicitly, this
kernel would act with trace two and hence trivially. The same
contradiction excludes a pair, since both characters would be
finite by the archimedean calculation in
Proposition~\ref{prop:split2}. A quadratic self-twist is also
excluded by that calculation after one more quadratic extension
and descent. Consequently \eqref{eq:Catalan} holds for the base
change by the proof of Theorem~\ref{thm:interval}. Higher powers
are negligible since the good roots have modulus one almost
everywhere. Chebotarev gives \eqref{eq:basecat}.

Write $g=g_2 g_3 g_5$ in primary parts, each in $\langle g\rangle$.
Conjugation can invert any one of these while fixing the other
two. Indeed the noncentral parts have disjoint supports among
the factors. In $A_5$ we have the inversion elements described
before Lemma~\ref{lem:a5}. In a double cover each element of odd
projective order has a unique lift of that order, so the same
inversions hold. A lift of a projective involution has order four
and is conjugate to its negative, which is its inverse. Since
$d$ is trivial on $N$, the two cyclic roots are inverse. At
most one primary part can have distinct roots. For if two had
values $a,a^{-1}$ and $b,b^{-1}$, equality of the trace on their
product before and after inverting one of them gives
$(a-a^{-1})(b-b^{-1})=0$.

Put $\tau=2\cos(2\pi/5)$ and $\tau'=2\cos(4\pi/5)$.
Thus $|t(g)|^2$ lies in $\{4,0,1,\tau^2,(\tau')^2\}$, according
to whether no primary part, the two-part, the three-part or
the five-part supplies distinct roots. For the last part there
are two possible values. The probabilities in the indicated
order are
\[
                         (1,15,20,12,12)/60.
\]
Indeed these weights give \eqref{eq:basecat} by
$\tau+\tau'=\tau\tau'=-1$, and the five distinct values give
an invertible Vandermonde matrix.

Let $A,B'$ be the indicators of distinct roots on $g_3,g_5$
respectively. Let $X_j,Y_j$ be the indicators of projective
orders three and five in factor $j$. The means of $A,X_j$
are $p=1/3$, those of $B',Y_j$ are $q_0=2/5$. Both pairs are
disjoint in the sense that $AB'=X_jY_j=0$. Therefore their
correlation coefficients are equal to
\[
       -\rho,\qquad
       \rho=\sqrt{\frac{p q_0}{(1-p)(1-q_0)}}\in(0,1).
\]
We show that $A=X_j$, $B'=Y_j$ for one common coordinate.

Conditioned on the vectors $X,Y$ the parts $g_3,g_5$ are
independent, because they use disjoint sets of independent
coordinates. Their conditional laws depend respectively only
on $X$ and only on $Y$. Standardize $A,B'$ to mean zero and
variance one. Their conditional expectations $a(X),b(Y)$
have mean zero, squared norms at most one and inner product
$-\rho$ by conditional independence. Expand each in the
orthonormal basis of products of its standardized indicators,
indexed by subsets of the coordinates. This is a basis by
independence and dimension. For two such products from the
two different bases, the mixed average is zero unless the
subsets agree, in which case it is $(-\rho)^{|S|}$ for the
common subset $S$. The empty coefficients vanish. Thus by
Cauchy--Schwarz
\[
                 \rho\le\rho\|a\|_2\|b\|_2\le\rho.
\]
Equality forces both norms to be one, so the conditional
expectations equal the original standardized variables. It also
forces both expansions to be supported on singleton subsets
with equal corresponding coefficients, since $\rho^2<\rho$.
An affine function taking only the values zero and one on a
full Boolean cube depends on at most one coordinate. Indeed
each nonzero slope must have modulus one and the range has
length the sum of their moduli. The means now fix the positive
orientation, proving the assertion.

Distinct roots on $g_2$ require a projective involution in
this same coordinate. Otherwise the two-part there is central,
and we can choose a nontrivial three-part there while preserving
$g_2$, contradicting disjointness. This uses only multiplication
by an element of order three commuting with the prescribed
two-part. The two events each have probability $1/4$, so are
equal. Moreover this coordinate must have a double cover.
Take $g$ supported there and projecting to an involution. To
give distinct inverse roots of two-power order requires order
four. Denote this binary group by $D$, its central negative
sign by $z$, and write $C=C_H(D)$. We have
$H=CD$, $C\cap D=\{1,z\}$.

\paragraph{Step four. The scalar action and the four terms.}
In $D$ choose elements $u_3,u_5$ of orders three and five.
The two cyclic roots at each are distinct by step three. For
$c\in C$ of prime power order take one of these elements $u$
of coprime order. Since $u$ is conjugate to its inverse within
$D$, we have $t(cu)=t(cu^{-1})$. On the cyclic subgroup they
generate, let the two characters have values $A_1,A_2$ on
$c$ and $b_1,b_2$ on $u$, in that order. Then
$(A_1-A_2)(b_1-b_2)=0$, so $A_1=A_2$. For arbitrary $c$
apply this to all primary parts within $\langle c\rangle$.
Consequently
\[
 t(c)=2\beta(c),\qquad |\beta(c)|=1,\qquad
          \beta(c)^2=d(c),\qquad \beta(c^k)=\beta(c)^k .
\]
For $u$ of order $m$ in $D$, the quotient $t(cu)/\beta(c)$
is a sum of inverse $m$th roots since $(cu)^m=c^m$.
Average $|t(cu)|^2$ over independent uniform $c\in C$ and
$u\in D$. We may take a single representative lift per
projective element as its negative is absorbed into $c$.
Use lifts of the same order for odd projective order, and of
order four for involutions. At projective orders $1,2,3$
the squared moduli are at least $4,0,1$ respectively. At
projective order five the normalized traces are $2,\tau,\tau'$.
The last two occur equally often in this average. Indeed raise
both $c,u$ to a power prime to $|H|$ congruent to two modulo
five, available by the Chinese remainder theorem. This permutes
the pairs and exchanges these two traces. Thus the average is
at least
\[
                (4+20+12(\tau^2+(\tau')^2))/60=1.
\]
It is exactly one by the norm of $t$ since $C\times D\to H$
is onto. Thus at projective orders $2,3,5$ the normalized
traces for these lifts are respectively $0,-1,\tau$ or $\tau'$,
with only the last order allowing a choice.

We use the rank bound on $C\times D$. Pullback does not change
rank because it just repeats rows and columns. Irreducibles
of a direct product are tensor products. Indeed their product
characters have norm one and the sum of the squares of their
degrees already gives the group order by
Lemma~\ref{lem:translate}. Hence a coefficient function $F(c)$
of an irreducible $D$-character of degree $j$ in $u\mapsto t(cu)$
contributes $j^2\rank(F)$ to the translate rank. A nonzero coefficient
function vanishing at the identity has rank at least two.

The action of $A_5$ on the six subgroups of order five, minus
its constant line, gives an irreducible character of $D$
with values $5,1,-1,0,0$ in projective orders $1,2,3,5,5$.
Indeed each normalizer has order ten and contains five
involutions, so each involution fixes $6\cdot5/15=2$ subgroups.
An element of order three fixes none and an element of order
five fixes just its own subgroup. The resulting character has
norm one. Its coefficient function is
\[
        \frac{(5\cdot 2+20)(\beta(c)+\beta(cz))}{120}
                       =\frac{\beta(c)+\beta(cz)}4 .
\]
It vanishes at $1$, since $z$ is the square of a lift with trace
zero and determinant one, so $t(z)=-2$. If nonzero it would contribute
at least $50$. Thus $\beta(cz)=-\beta(c)$.

It follows that $t(czu)=-t(cu)$ for all $u\in D$. The only
case requiring proof is an order-five lift $u$. The roots at $cu$
divided by $\beta(c)$ have fifth power one. Hence
$t((cu)^6)/\beta(c)^6=t(cu)/\beta(c)$. Apply the same identity
to $cz$ and use $(czu)^6=(cu)^6$.

The class functions on $D$ odd under $z$ have the following
orthonormal basis of characters. The columns use the odd-order
lifts above the identity, order three and the two order-five
classes. We order the latter to give the first row as shown.
\[
\begin{array}{c|rrrr}
      &1&3&5&5'\\ \hline
 \chi_2 &2&-1&\tau&\tau'\\
 \chi_2'&2&-1&\tau'&\tau\\
 \chi_4 &4&1&-1&-1\\
 \chi_6 &6&0&1&1
\end{array}
\]
These are the natural character, its companion by the character
calculation in the proof of Theorem~\ref{thm:induction}, and the
symmetric third and fifth powers of the natural representation.
Indeed a trace $x$ in
$\SL_2$ gives traces $x^3-2x$ and $x^5-4x^3+3x$ on those
symmetric powers by summing the monomials. The lifts of
involutions are conjugate to their negatives, so odd functions
vanish there, and each remaining column represents one conjugacy
class together with its negative. Thus the dimension is four.
The table gives orthonormal rows with weights $(1,20,12,12)/60$,
proving irreducibility as well.

Write the coefficient functions in row order as $A,A',W_4,W_6$.
The rank bound gives $W_6=0$. Comparing the first two columns
with $2\beta,-\beta$ now gives $A+A'=\beta$ and $W_4=0$.
At each $c$ the third column then gives
$\{A(c),A'(c)\}=\{0,\beta(c)\}$. Interchange the two characters
if necessary so $A(1)=1$.

Suppose $A'(c)\ne0$. We can take such a $c$ of five-power
order. Indeed raise $cu$ for $u$ of order five to a power
congruent to one modulo five and divisible by the prime-to-five
part of the order of $c$. This leaves the trace normalized by
the scalar unchanged. On $\langle c\rangle$ the two functions
$A/\beta,A'/\beta$ are complementary nonconstant indicators.
Each has a nonzero constant Fourier coefficient and at least
four nonconstant ones. To see this, a nonzero coefficient at
a character of order $5^j>1$ gives a nonzero coefficient at
each coprime power by cyclotomic conjugation.

For any prime $\ell$ the polynomial
$\sum_{i=0}^{\ell-1}X^{i\ell^{j-1}}$ with precisely the primitive
$\ell^j$th roots as roots is irreducible. On replacing $X$ by
$1+X$ it reduces modulo $\ell$ to a monomial and its constant
term is $\ell$. A nontrivial factorization into monic rational
polynomials would be integral, since their coefficients are
rational algebraic integers as symmetric functions of roots,
and both constant terms would be divisible by $\ell$.

Multiplying back by $\beta$, a character here, just permutes
Fourier coefficients on the cyclic group. The translate matrix
on a subgroup is a submatrix. Therefore $A,A'$ together contribute at
least $4(5+5)=40$, a contradiction. We have proved
\[
                    t(cu)=\beta(c)\chi_2(u).
\]
In particular $\beta$ has rational character coefficients, since
the nonzero coefficients are those of $t$ pulled back along
$C\times D\to H$. Its norm is one and its rank is less than eight.

If any nonlinear constituent occurs in $\beta$, there is just
one, of degree two, and at most three linear terms. Choose an
element of $[C,C]$ with nonidentity matrix in that constituent,
possible since an irreducible representation of an abelian
group has degree one by the scalar endomorphism property.
An eigenvalue other than one with multiplicity $m$ must have
$m$ times the constituent coefficient equal to one. Indeed
on the cyclic group $\beta$ is a character and every linear
term is trivial there. By the norm and the value $\beta(1)=1$
the coefficient must be $1/2$. The remaining coefficients sum
to zero and have sum of squares $3/4$, contrary to
\eqref{eq:binary} since $9/4$ has even two-adic valuation.

Thus $\beta$ factors through the abelianization $U$ of $C$.
Its restriction to $U^2$ is a character since
$\beta(x^2)=\beta(x)^2=d(x)$. Extend it to a character $\rho$
of $U$ as in step two. Then $f=\beta/\rho$ takes values in
$\{1,-1\}$ and respects powers. It depends only on the
two-primary part, since one can raise the argument to an odd
exponent killing the odd part and fixing the two-primary part.
Its at most seven nonzero Fourier coefficients are still
rational and their sum and sum of squares are both one.

Group the characters $\alpha$ occurring in $f$ according
to $\alpha^2$. In each group the coefficients sum to zero,
except for $\alpha^2=1$, where they sum to one, since
$f(x^2)=1$. A character of order $2^a\ge8$ requires a full
orbit of $2^{a-1}$ characters with the same nonzero coefficient
by cyclotomic conjugation. A nontrivial square occurring in
that orbit therefore requires a second orbit of the same size
for cancellation. Thus the orders are at most four.

A nontrivial square $\eta$ of order two requires at least
four terms, since conjugate pairs have equal coefficient.
Six or more would leave just one quadratic or trivial term with
coefficient one, exhausting the norm. So if any such square
occurs, it is the only nontrivial one and
\[
      f=Q+y(\alpha+\bar\alpha-\alpha\theta-\bar\alpha\theta)
\]
for $\alpha^2=\eta$, a quadratic character
$\theta\notin\{1,\eta\}$, $y\ne0$, and $Q$ with at most
three terms of order dividing two. Take $v$ with
$\eta(v)=1,\theta(v)=-1$ and $w$ with $\eta(w)=-1$.
Such choices exist by independence. At $v,vw^2$ the values
are $Q(v)\pm4y$ in some order. Since these are distinct signs
we get $|y|=1/4$. The coefficients in $Q$ sum to one and have
sum of squares $3/4$, contradicting \eqref{eq:binary} as
$5/4$ has even two-adic valuation.

Now all characters occurring in $f$ take values in $\{1,-1\}$.
To isolate one, say $\alpha$, among the at most seven, choose
a group element where strictly fewer than half its competitors
agree with it. This is possible whenever competitors remain,
since on average half agree and at one all agree. At most two
survive. Repeat among survivors to remove them all. On the
subgroup generated by the chosen elements the average of
$f\alpha$ is the desired coefficient. It is a half-integer,
since the function factors there through a group of exponent
two on at most two generators and takes values in $\{1,-1\}$.

The squared norm one now gives either one term or four with
coefficients $\pm1/2$. The former gives rank four, excluded.
In the latter exactly one coefficient is negative since their
sum is one. Each term of $t$ on $C\times D$ descends to $H$
by inflation and orthogonality. Write $V$ for the representation
corresponding to the negative coefficient. Its projective image
is $A_5$. The ratios of the scalar characters to its own are
trivial on the kernel of $C\times D\to H$, so descend as
characters $\psi_i$ of order dividing two. The scalar of $V$
on $c$ is $\beta(c)$ up to sign, hence $\det V=d$. Dividing
$\beta$ by this scalar gives the sign function
\[
                    \tfrac12(-1+\psi_2+\psi_3+\psi_4)
\]
on $C$, and hence on $H$ since the $\psi_i$ are trivial on $D$.
At every element either all three signs are positive or exactly
two are negative. Thus $\psi_4=\psi_2\psi_3$ and
$q=(\psi_2,\psi_3)$ gives \eqref{eq:sixteen}. The twists are
intrinsic, since a linear self-twist of $V$ is trivial on $C$
by the scalar action and on $D$ by perfectness. All these
conclusions pull back to the original quotient. The negative
coefficient persists under inflation to any larger finite
quotient. A match would give a genuine character on a common
quotient by Chebotarev, a contradiction.
\hfill\(\square\)

The step choosing the fifth-order trace has a finite group
limitation. On $D\times C_5$ take the trace $\chi_2$ on
$D\times\{1\}$ and $\chi'_2$ on every other coset. This
is a character on each cyclic subgroup. Indeed powers taking
a nonidentity second coordinate to one are multiples of five,
and the two characters agree on fifth powers. The determinant
on each cyclic group is one. The trace distributions on the
cosets are identical by the table. The two coefficient functions
on $C_5$ are complementary indicators of the identity and its
complement, each with five nonzero Fourier coefficients.
The rank is therefore forty, and the second function has
negative nonconstant coefficients. This example makes no
claim of automorphic realization.

\subsection{The square-root count at small rank}
\label{ssec:smallreal}
\sectionopening{In this subsection, we show that under \eqref{eq:sqrt} and the rank bound $<16$, failure of a match through $H$ forces four distinct real zeros of a single $\zeta_P$ (Theorem~\ref{thm:smallreal}).}

We sharpen Proposition~\ref{prop:realzeros} in the range of
Theorem~\ref{thm:rank}. There is an extra real zero, and the
field in which one must look is specified by a single
icosahedral quotient.

\begin{theorem}\label{thm:smallreal}
Assume \eqref{eq:sqrt} and translate rank less than sixteen.
If $\pi$ has no match factoring through $H$, some
two-dimensional constituent $V$ of $t$ has projective image
$A_5$ and
\[
                            |t|^2=|\chi_V|^2 .
\]
Write $P/F$ for its projective field. Then $\zeta_P$ has
four distinct real zeros at $\beta_1,\ldots,\beta_4$ with
\eqref{eq:betaj} and $2\beta_3-\beta_2\le\beta_4<1$. Their
orders in that order are at least $3,5,3,1$. If
$\zeta_F(\beta_4)\ne0$, in particular if $F=\Q$, the last
bound improves to four. All four points are zeros also
of $\zeta_{P^{C_3}}$ for any subgroup of order three in
$\Gal(P/F)$.
\end{theorem}

\begin{proof}
If Theorem~\ref{thm:cyclic} has its stated conclusion the rank
argument applies. Suppose therefore that this conclusion fails.
We are in the unbounded case of Proposition~\ref{prop:realzeros}.
The first two absolute moments of $x=|t|^2$ on $H$ are $1,2$
by \eqref{eq:linearQ}. Moreover, writing
$t=\sum c_i\chi_i$, we have no linear term, by
Lemma~\ref{lem:means}. Indeed the absolute contribution of
exceptional primes to the normalized mean is negligible by
Cauchy--Schwarz, the second moment of $\pi$ and the zero
logarithmic density of those primes, including all $f_v>1$.
The same observation excludes every degree-two constituent of
solvable image by pairing with its cuspidal partner. In that
pairing the higher powers are absolutely convergent at one
by the local bound $\theta<1/4$ for $\pi$ in
Lemma~\ref{lem:means} and boundedness of the partner's roots.
Thus the Rankin--Selberg calculation gives zero, since equality
of the partners would contradict unboundedness. Over a totally
real field this same proof excludes every totally odd degree-two
constituent, by Theorem~\ref{thm:odd}.

Enlarge $H$ by the character $d$ of $\omega$ as in
Theorem~\ref{thm:cyclic}. We have $t=d\bar t$ by unitarity,
since every class is represented outside the exceptions. The
possible degrees are twos and at most one three. Let $N$ be
the stable derived group of the enlarged quotient. We first
record that the average of $t$ on $N$ is zero.

Indeed the extension corresponding to the solvable quotient
$H/N$ is a tower of cyclic prime steps. Base change along it
stays cuspidal. Indeed a pair upstairs has unitary roots, so
the powers of the original good roots would be unitary. This
would bound the traces downstairs, which is impossible. At degree-one primes upstairs the
traces agree with $t|_N$ outside $O(\sqrt X/\log X)$ exceptions
by the power formula and the bounded number of primes above
each prime downstairs. Thus the first mean upstairs gives the
assertion by Cauchy--Schwarz as above.

If there is a degree-three term $R$ it is fixed by
$R\mapsto d\otimes R^\vee$ since it is the only term of that
degree. It cannot have solvable image. Otherwise it would
contribute $3c_R\ne0$ to the mean on $N$, while the nonsolvable
degree-two terms have no invariants there. Indeed invariants
under $N$ form an $H$-stable space and factoring through $H/N$
would give solvable image.

Factor by the common kernel of the constituents and $d$.
We now have exactly the situation of step two of the proof
of Theorem~\ref{thm:sixteen}. That group argument only used
faithfulness, the degrees, nonsolvability and self-duality
up to $d$ of the degree-three terms. The extra line $d$ kills
$N$ and does not change any commutator calculation. Thus $N$
is a product of copies of $A_5$ and its binary cover and
$H=C_H(N)N$. Each constituent restricts irreducibly to one
factor of $N$ and is trivial on the others, since $N$ supplies
the full projective image. In particular $C_H(N)$ acts by
scalars in every constituent and is abelian by faithfulness.

It follows that $H/N$ is abelian. By \eqref{eq:linearQ}
with $M$ the field of this quotient $H$ of $G_F$, and Fourier
inversion on $H/N$, the second and fourth absolute moments
of $t$ on every coset of $N$ are $1,2$. Write the coset as
$cN$ with $c\in C_H(N)$. Divide $t(cg)$ for $g\in N$ by a
square root of $d(c)$. The resulting real function is a real
linear combination of irreducible real-valued characters of
the separate factors. Reality of the coefficients follows by
combining identical characters and taking inner products.
Degree-two terms come from the characters $\chi_2,\chi_2'$ of the
table in step four of the proof of Theorem~\ref{thm:sixteen}. A degree-three term comes from a rotation
representation on the projective group, with character $R_3$
of the form
\[
         R_3(g)=1+\lambda+\lambda^{-1},
\]
where $\lambda$ has the projective order of $g$ on that
factor. Indeed the determinant-one orthogonal action has
reciprocal spectrum and a fixed eigenvalue one.

Each constituent is centered with second moment one. The
spin characters $X,Y$ on one binary factor have fourth
moments two and satisfy
\[
 \mathbb E X^3Y=\mathbb E XY^3=0,\qquad
                      \mathbb E X^2Y^2=1 .
\]
These identities follow by the table with
$\tau+\tau'=\tau\tau'=-1$. The fourth moment of $R_3$ is
three, since its values on projective classes are
$3,-1,0,1+\tau,1+\tau'$ up to exchanging the last two.
In a sum of a spin character and $R_3$ on the same factor
the terms odd in the spin character average to zero by the
central sign. Moreover $\mathbb E X^2R_3^2\ge1$, since this is
the inner product of two tensor-square characters each containing
the trivial representation. No triple of distinct characters
on one factor can occur by the rank bound.

Thus on one factor a linear combination of variance $v$
has fourth moment at least $2v^2$, with equality for $v>0$
only for one spin term. For two nonzero terms of coefficients
$a,b$ the mixed term alone contributes at least $6a^2b^2$ in
addition to the pure fourth powers. For independent centered
sums on separate factors of variances $v_i$, the mixed
contribution is $6\sum_{i<j}v_iv_j$. Since $2=2(\sum v_i)^2$
is attained on every coset, there is just one spin character
there, multiplied by a sign. In particular no degree-three
term occurs, since its coefficient could not vanish on any
coset.

The chosen spin character cannot vary with the coset.
Otherwise two distinct characters of $N$ each occur on some
coset and are absent on another. Each would require at least
two constituents of $H$, since the coefficient contributed by
a single constituent is a nonzero scalar everywhere. This
contributes rank at least sixteen. Moreover every constituent restricts to
this spin character $X$ on $N$: a character of $N$ occurring on no coset
would need the combination $\sum_i c_i\lambda_i$ of the central
characters of its constituents to vanish identically on $C_H(N)$, which
is impossible by linear independence of distinct characters, since
constituents with equal $\lambda_i$ and equal restriction to $N$ are
isomorphic as $H=C_H(N)N$. Hence for any constituent $V$
we have $|t|^2=|\chi_V|^2$, which descends to its projective
field $P$.

We finish over $G=\Gal(P/F)$. Here the values on projective
classes in order $1,2,3,5,5'$ are
\[
\begin{array}{c|rrrrr}
 u       &4&0&1&\tau^2&(\tau')^2\\
 Q_1(u)  &3&-1&0&\tau^2-1&(\tau')^2-1\\
 Q_2(u)  &5&1&-1&0&0\\
 Q_3(u)  &15&-1&0&0&0 .
\end{array}
\]
In particular $Q_4(u)=Q_2(u)^2$ has average one. Apply
Proposition~\ref{prop:realzeros}. To sharpen the orders put
\[
 A=Q_1(u),\qquad B_5=Q_2(u),\qquad
        B_{10}=Q_3(u)-Q_2(u),\qquad B_{12}=Q_3(u)-Q_1(u).
\]
The last three are each induced from a line. For $B_5$ take
a nontrivial character of $A_4$ modulo its normal Klein four
subgroup. For an involution there is one fixed letter with
value one. At order three the intersection of the conjugacy
class with $A_4$ has eight elements, four over each of the
two nontrivial elements of the quotient. Multiplying their
character sum by $3/12$ gives $-1$, and no letter is fixed
at order five. For $B_{10}$ take the sign of the order-six
normalizer of a three-cycle subgroup, trivial on rotations.
The three involutions and two elements of order three therein
give values $-3\cdot4/6=-2$ and $2\cdot3/6=1$, and order
five has no fixed coset. Finally take a line on a subgroup
of order five giving the sum $1-\tau^2$ on an inverse pair
from class $5$. This exists since $1-\tau^2=\tau$.
On the other pair the sum is $\tau'=1-(\tau')^2$.
The induced character vanishes at orders two and three and
has these sums at the last two classes by the fixed-coset
formula. This gives $B_{12}$.

If $B'_5$ is the permutation character on the five letters,
the table gives
\[
      \chi_{\rm reg}=B'_5+3B_{10}+5B_5,\qquad
      Q_3(u)=B_{10}+B_5=A+B_{12}.
\]
All the $B$ terms, including $B'_5$, have nonnegative integral
pairings with $\Theta_b$ for $0<b<1$, as each comes by
induction from a line. Pairing the regular character gives
$\ord_b\zeta_P$. At $\beta_2$ the pairing with $B_5$ is
positive by \eqref{eq:forcedorder}, giving at least five.
At $\beta_1$ or $\beta_3$ that with $Q_3(u)$ is positive,
giving at least three. At $\beta_1$ \eqref{eq:forcedorder} gives
positivity of the pairing with $A$, and $Q_3(u)=A+B_{12}$ with
$B_{12}$ pairing nonnegatively.

We can locate the zeros in proper subfields and improve the
fourth order. Take the line on the order-ten normalizer of a
subgroup of order five which is negative on the inverting
involutions. Its induction $B_6$ has values $6,-2,0,1,1$ by
counting the five involutions and the unique normalized subgroup
of each order-five element. Then
\[
\begin{aligned}
     Q_4(u)&=Q_3(u)+B'_5+B_5,\\
     \chi_{\rm reg}&=1+4(B'_5-1)+3B_6+5B_5,\\
     \chi_{\Ind_{C_3}^{A_5}1}&=B'_5+Q_3(u).
\end{aligned}
\]
The last equality follows since the left side has degree twenty
and is zero off the identity and order-three classes, with
value $2$ at order three. Thus $\zeta_{P^{C_3}}$ has all four
zeros by the nonnegative integral pairings and
\eqref{eq:forcedorder}, using $Q_3(u)=B_{10}+B_5$ and
$Q_4(u)=B_{10}+2B_5+B'_5$ at $\beta_4$.

For two further order comparisons use the incomplete functions
for the symmetric square of $\Sym^3\pi$ twisted by
$\omega^{-3}$, and for the symmetric square of $P_2$.
Here $P_2=\Sym^4\pi\otimes\omega^{-2}$ as in
Proposition~\ref{prop:realzeros}. Both representations are cuspidal
with unitary central characters. Use the same good primes as
in that proposition, removing also any places above two from the
beginning. By \cite[Theorem 7.1, p.~49 of arXiv v1]{Takeda}, with $S$ containing the
archimedean places, the places above two and the ramified places,
these partial functions are holomorphic throughout $0<s<1$,
since the twists are unitary; a pole is possible only at the endpoints,
and $\Sym^2P_2$ does have one at $s=1$ since $P_2$ is orthogonal. Only
holomorphy on $(1/2,1)$ is used below, and the zeros considered lie
strictly inside it. Any further omitted unramified
factors multiply them by polynomials in $q_v^{-s}$.

Their good power traces are respectively the polynomials
\[
              Q_3-Q_2,\qquad Q_4-Q_3+Q_2 .
\]
Indeed divide the two roots at a power by a common square
root of their product, obtaining $z,z^{-1}$, so that
$x=(z+z^{-1})^2$. The twists effect exactly this normalization
in the tensor squares. For $m=3,4$ sum $z^{2m-2i-2j}$ over
$0\le i\le j\le m$. For $m=3$ this gives
$x^3-5x^2+7x-2$, and for $m=4$ it gives
$x^4-7x^3+16x^2-13x+3$.
Subtracting the corresponding induced derivatives gives
$B_3-B_2$ and $B_4-B_3+B_2$ in the notation for differences
in Proposition~\ref{prop:realzeros}. Thus at $\beta_3$ and
$\beta_4$ respectively these have positive residues, since the
lower-index differences converge absolutely there. As the
automorphic side contributes nonpositive residues, we have
\[
    \langle B_{10},\Theta_{\beta_3}\rangle>0,\qquad
    \langle B'_5+2B_5,\Theta_{\beta_4}\rangle>0 .
\]
The character subscripts on the left denote dimensions of
induced representations.

If $\zeta_F(\beta_4)\ne0$, the pairing with $1$ is zero.
Thus the pairing with $B'_5-1$ or that with $B_5$ is a
positive integer, and the formula using $B_6$ gives order
at least four. For $F=\Q$ the alternating series
$\sum_{n\ge1}(-1)^{n-1}n^{-s}$ is positive on $0<s<1$.
By locally uniform convergence in $\Re s>0$ by partial summation,
it equals $(1-2^{1-s})\zeta(s)$ by continuation from $\Re s>1$,
proving the claim.
\end{proof}

\subsection{A discriminant range over the rationals}
\label{ssec:rootdisc}
\sectionopening{In this subsection, we use the four zeros of Theorem~\ref{thm:smallreal} to obtain a criterion over $\Q$. The bound in Corollary~\ref{cor:rootdisc} is $\delta_P\le610$ for each relevant totally real field $P$.}

For a field $K$ write $\delta_K=|\operatorname{disc}K|^{1/[K:\Q]}$.
A related use of forced real zeros against root discriminants, for
other groups, appears in the preprint
\cite[Corollary 38.15, pp.~212--214]{Liu}. We do not rely on it. Here we give the full calculation for the four zeros
above, with a Gaussian weight and without assuming any
critical-line result.

\begin{corollary}\label{cor:rootdisc}
Let $F=\Q$ and suppose the rank inequality $\mathrm{rank}<16$ of
\eqref{eq:rank} holds, together with the count \eqref{eq:sqrt} (not
the stronger count of \eqref{eq:rank}). Assume
$\delta_P\le610$ for each totally real projective field $P$
of a degree-two constituent of $t$ with projective image $A_5$.
Then $\pi$ has a match factoring through $H$.
\end{corollary}

\begin{proof}
For a general field $K$ let $n=[K:\Q]$, $r_1$ the number of
real places and $m$ the sum of orders at real zeros of
$\zeta_K$ strictly between $1/2$ and one. Put
\[
 q(t)=e^{-t^2/100},\qquad w(t)=q(t)/\cosh(t/2),\qquad
                 J(z)=\int_{\R}w(t)e^{zt}\,dt .
\]
For the Euler constant $\gamma$ we will use
\begin{align}
 \log\delta_K&\ge\gamma+\log(4\pi)-\Delta
            +\frac{r_1}n R+\frac{2mJ(0)-2J(1/2)}n+\mathcal P_K ,
                                              \label{eq:disc}\\
 \Delta&=\int_0^\infty\frac{1-q(t)}{\sinh t}\,dt,\qquad
 R=\int_0^\infty\frac{q(t)}{2\cosh^2(t/2)}\,dt .\notag
\end{align}
where
\[
 \mathcal P_K=\frac2n\sum_{\mathfrak p}\sum_{k\ge1}
   \frac{(\log N\mathfrak p)\,w(k\log N\mathfrak p)}
        {(N\mathfrak p)^{k/2}}
\]
runs over all finite primes of $K$.
First, $J$ is even, entire and rapidly decreasing in closed
vertical strips by integration by parts. On $\Re z=\pm1/2$,
$\Re J(z)$ is the Fourier transform of $q$ at $\Im z$, namely
$10\sqrt\pi\, e^{-25(\Im z)^2}$. The Gaussian transform follows
by differentiating under the integral and integrating by parts,
with its value at zero obtained by squaring and using polar
coordinates. Thus $\Re J\ge0$ throughout the intervening strip
by the minimum principle on expanding rectangles. On the real
axis $J(z)\ge J(0)$.

Write $r_2=(n-r_1)/2$ and
\[
 Z(s)=|\operatorname{disc}K|^{s/2}
       \Gamma_{\R}(s)^{r_1}\Gamma_{\C}(s)^{r_2}\zeta_K(s).
\]
This is the completion for the trivial character, before
multiplying by $s(1-s)$, in the convention of
\cite[\S3.1 and Theorem 3.1, pp.~5--6]{Thorner}, taking both
characters trivial in the latter theorem. Its only poles are simple at
zero and one. Its functional equation makes its logarithmic
derivative odd about $1/2$. Integrating $(Z'/Z)(s)J(s-1/2)$
on the lines $\Re s=2,-1$ therefore gives
\[
 \sum_\rho J(\rho-1/2)-2J(1/2)
    =\frac1{\pi i}\int_{\Re s=2}\frac{Z'}Z(s)J(s-1/2)\,ds,
\]
with zeros counted with multiplicities. They all lie in the
closed strip from zero to one by absolute convergence and
reflection. To justify the shift use the disk argument of
\eqref{eq:diskdiff}, summing over all zeros and both poles
before any restriction on their location inside the strip.
The same $O(T\log(2T))$ count holds. Choose the horizontal
sides at heights in $[T,T+1]$ and $[-T-1,-T]$ at distance
at least $T^{-3}$ from all divisor ordinates, possible by the
count.

Taking the other point fixed off the divisor in the disk
formula bounds $Z'/Z$ polynomially there. Up to height $3T$
each term is $O(T^3)$, and the tail is
$O(\sum_{|\rho|>3T}T/|\rho|^2)$, also polynomially bounded.
Rapid decay now applies.

The discriminant term on the right is $\log|\operatorname{disc}K|$
and the Euler product term is nonpositive. Indeed if
$-\zeta_K'/\zeta_K=\sum a_j j^{-s}$, $a_j\ge0$, the term is
$-2\sum a_j w(\log j)j^{-1/2}$ by Fourier inversion of
$e^{3t/2}w(t)$. All uses of inversion here involve
smooth functions of rapid decay with rapidly decreasing derivatives.
Their transforms are integrable by two integrations by parts.
In the inverse integral first insert $e^{-\epsilon |y|}$ in
frequency. Interchanging integrals gives convolution with
$\epsilon/(\pi(\epsilon^2+t^2))$, of mass one and with mass
tending to zero outside any neighborhood of zero. Inversion
follows by continuity and dominated convergence.
We may move the gamma integrals to
$\Re s=1/2$, since there are no poles en route and the
logarithmic derivatives grow at most logarithmically there.

Here are details of these integrals. Write $\psi=\Gamma'/\Gamma$.
For $\Re z>0$,
\[
 \psi(z)=-\gamma+\sum_{j\ge0}
          \left(\frac1{j+1}-\frac1{j+z}\right),\qquad
 \psi(b+iy)-\psi(b)=\int_0^\infty
          \frac{e^{-bt}(1-e^{-iyt})}{1-e^{-t}}\,dt
          \quad(b>0).
\]
For the first identity take logarithmic derivatives in
\[
 \frac{N^z N!}{z(z+1)\cdots(z+N)}
     =\int_0^N t^{z-1}(1-t/N)^N\,dt\longrightarrow\Gamma(z).
\]
Integration by parts gives the equality, and domination by
the exponential gives locally uniform convergence, including
for derivatives. The second identity follows by integrating
the reciprocal differences and summing geometrically. It gives
the asserted growth by splitting at $(1+|y|)^{-1}$ and one.

Per degree, a complex place contributes
\[
\begin{aligned}
 B_{\C}
 &=\frac1{2\pi}\int_{\R}J(iy)
          \big(-\log(2\pi)+\psi(1/2+iy)\big)\,dy\\
 &=-\log(2\pi)-\gamma-2\log 2+
                  \int_0^\infty\frac{1-w(t)}{2\sinh(t/2)}\,dt\\
 &=-\gamma-\log(4\pi)+\Delta .
\end{aligned}
\]
Here $\psi(1/2)=-\gamma-2\log2$ follows by splitting the
harmonic sum into even and odd parts. We used Fourier inversion
with $w(0)=1$, justified under the integral by the bound
$\min(2,|yt|)$ on the numerator difference and rapid decay.
For the last equality,
$\int_0^\infty(1-1/\cosh x)\,dx/\sinh x=\log 2$
by integrating the derivative of $\log(\tanh(x/2)/\tanh x)$.

The real contribution per degree uses the integrand
$-\log\pi+\psi(s/2)$ instead of $-\log(2\pi)+\psi(s)$.
By separating the two parities in the series for $\psi$,
\[
 \log2+\psi(s/2)-\psi(s)
   =\tfrac12\big(\psi(s/2)-\psi((s+1)/2)\big)
   =-\int_0^\infty\frac{e^{-st}}{1+e^{-t}}\,dt .
\]
At $s=1/2+iy$ this gives $B_{\R}-B_{\C}=-R$ by Fourier
inversion. Taking real parts in the contour identity and
retaining only the $m$ real zeros and their reflections gives
\eqref{eq:disc}.

If a match failed, Theorem~\ref{thm:smallreal} would supply a
projective field $P$ with $n=60$ and $m\ge15$. It would have
to be totally real. Otherwise complex conjugation has nontrivial
projective image, so on the constituent $V$ it has eigenvalues
$1,-1$. Theorem~\ref{thm:odd} supplies a cuspidal partner,
excluded by the pairing at the start of the proof of
Theorem~\ref{thm:smallreal}.

We give rational bounds for the archimedean terms. First
$J(1/2)=10\sqrt\pi$. Use $1-e^{-x}\le x-x^2/2+x^3/6$ for
$x\ge0$ and the exponential expansion of $1/\sinh t$. Integrating
the three terms by parts gives
\[
 \Delta\le
  0.04\sum_{j\ge0}(2j+1)^{-3}
 -0.0024\sum_{j\ge0}(2j+1)^{-5}
 +0.00024\sum_{j\ge0}(2j+1)^{-7}<0.04008 .
\]
For the first term sum four terms and use the integral from
three for the tail, giving less than $0.0422$. For the two
remaining sums use $1$ as a lower bound and $1+1/6$ as an upper
bound, respectively. Also
\[
 1-R\le \frac1{100}\int_0^\infty\frac{t^2}{2\cosh^2(t/2)}\,dt
       =0.04\sum_{k\ge1}\frac{(-1)^{k-1}}{k^2}<0.034 .
\]
Here expand $2e^{-t}/(1+e^{-t})^2$, absolutely summable after
integration against $t^2$, and take the first five terms.

For $J(0)$ put $a=\pi^2/100$. Under the probability measure
$dt/(2\pi\cosh(t/2))$ the first three moments of $X=t^2/100$
are $a,5a^2,61a^3$.
Indeed the Fourier transform of $1/\cosh(t/2)$ is
$2\pi/\cosh(\pi y)$. Integrate $e^{iyt}/\cosh(t/2)$ around a
rectangle of height $2\pi$ with vertical sides tending to
infinity. The top adds $e^{-2\pi y}$ times the bottom and the
pole at $\pi i$ contributes $4\pi e^{-\pi y}$. Differentiating
the transform through order six gives the needed moments,
using the coefficients $1,-1/2,5/24,-61/720$ of the even
powers in $1/\cosh x$.

Write
\[
  e^{-x}=1-x+x^2h(x),\qquad
  h(x)=\int_0^1(1-u)e^{-ux}\,du .
\]
Since $h$ is decreasing and convex, integrating its tangent at
$\mathbb E X^3/\mathbb E X^2$ with weight $X^2$ gives
\[
 \frac{J(0)}{2\pi}=\mathbb E e^{-X}
        \ge 1-a+5a^2 h(61a/5).
\]
We use $3.1415<\pi<3.1416$, $\sqrt\pi<1.7725$ and
$\gamma>0.577$. The first bounds
follow from $\pi=16\arctan(1/5)-4\arctan(1/239)$ by the
tangent addition formula and five terms of each alternating
series. For the last use
$\gamma\ge\sum_{k=1}^{32}1/k-5\log2-1/64$, by the trapezoid
bound for the integral of $1/x$ from $32$ to a larger integer,
and $\log2<0.693148$ from
$2\sum_{j\ge0}3^{-2j-1}/(2j+1)$ using six terms and a
geometric tail. Thus $0.09868<a<0.0987$. Integrating the cubic
Taylor lower bound for the exponential gives
\[
 h(61a/5)>h(1.205)\ge
  \tfrac12-\tfrac{1.205}6+\tfrac{1.205^2}{24}
          -\tfrac{1.205^3}{120}>0.345 ,
 \qquad J(0)/2>2.8842 .
\]

Retain the contributions to $\mathcal P_P$ at $p=2,3$.
For ramification index $e$ and residue degree $f$ the contribution
of $p$ is
\[
                \frac{4\log p}e
                    \sum_{k\ge1}\frac{q(fk\log p)}{p^{fk}+1},
\]
since there are $60/(ef)$ primes over $p$. The decomposition
group has order $ef$ and cyclic quotient of order $f$
\cite[Theorem 7.58 and Corollary 7.59, p.~131,
and Ch.~8, pp.~139--141]{ANT}. It is solvable by that corollary,
so is proper. Its index is at least five, since a smaller
nontrivial coset action would embed the simple group $A_5$
in $S_4$. Thus $ef\le12$. Lifting a generator gives
$f\in\{1,2,3,5\}$. If $f=5$, then $e=1$, since inertia of order
two would be central in a group of order ten while the centralizer
in $A_5$ of an involution has order four.

Use $0.693<\log 2<0.694$ and $1.09<\log 3<1.10$, the latter
from the same series with $1/2$ replacing $1/3$. The cubic lower
bound gives $q(5\log3)>0.738$, $q(5\log2)>0.886$ and
$q(6\log2)>0.8$. At $p=3$ we have $e(3^f+1)\le244$ in all cases.
At $p=2$ the first term for $f=5$ has denominator $33$ after
including $e$. For $f\le3$ use $e(2^f+1)\le36$ and
$e(2^{2f}+1)\le260$, with
$0.886/36+0.8/260>0.886/33$. Consequently
\[
 \mathcal P_P >
  \frac{4(1.09)(0.738)}{244}
          +\frac{4(0.693)(0.886)}{33}>0.0875.
\]
Putting everything into \eqref{eq:disc} gives
\[
 \log\delta_P-\log(4\pi)>
  0.577-0.04008+0.966+2.8842-\frac{1.7725}3+0.0875
    >3.883 .
\]
Finally $4\cdot3.1415\sum_{j=0}^{12}(3.883)^j/j!>610$,
contradicting the hypothesis.
\end{proof}

\subsection{Three quadratic subfields}
\label{ssec:threefields}
\sectionopening{In this subsection, we compare the three descents in a biquadratic extension. Theorem~\ref{thm:threefields} leaves just one alternative to a match, with good polynomials given by \eqref{eq:fake}.}

Write $K/F$ for a biquadratic extension with group $B$.
Index its nonidentity elements $a_i$, its quadratic subfields
$K_i=K^{\langle a_i\rangle}$, and its nontrivial characters
$\psi_i$ with kernels $\langle a_i\rangle$, for $1\le i\le3$.
Use the same characters on $G_F$ and on the idele class group
by reciprocity. Let $r$ have projective image $A_5$. On a
common finite quotient of $r$ and $B$ write $q$ for projection
to $B$. The map to $A_5\times B$ is onto, since the commutator
group maps onto $A_5$ and trivially to $B$. Moreover
$r$ has no nontrivial linear self-twist. Such a character would
be trivial on the scalar subgroup and would factor through the
perfect group $A_5$.

\begin{theorem}\label{thm:threefields}
Suppose $r|_{G_{K_i}}$ has a match for all $i$. Exactly one
of the following holds.
\begin{enumerate}
\item The representation $r$ has a match over $F$.
\item There is a unitary cuspidal $\pi$ over $F$ with good
polynomials almost everywhere given by
\begin{equation}\label{eq:fake}
 \det\big(X-(\epsilon\circ q)(\Frob_v)r(\Frob_v)\big).
\end{equation}
\end{enumerate}
In the second alternative the class function $\chi_r\,(\epsilon\circ q)$
has translate rank sixteen. Conversely,
each occurrence of rank sixteen in Theorem~\ref{thm:sixteen}
arises in this way. In the second case $\pi$ is unique, and for
every tower $D/F$ of cyclic prime-degree extensions,
\begin{equation}\label{eq:allfields}
 r|_{G_D}\ \text{has a match}\qquad\Longleftrightarrow\qquad
                              D\cap K\ne F .
\end{equation}
\end{theorem}
\begin{proof}
Write $\pi_i$ for the prescribed matches. They are invariant
over $F$ by strong multiplicity one, and their lifts to $K$
all give the cuspidal match there: each lift has the polynomials of
$r|_{G_K}$, which is irreducible with projective image $A_5$ since
$K/F$ is solvable, so it is cuspidal by the exclusion of pairs, and the three
lifts coincide by strong multiplicity one. By Lemma~\ref{lem:rectangle}
there is a unique common descent $\pi_0$ from $K_1,K_2$.
Its lift to $K_3$ agrees with $\pi_3$ on further base change
to $K$ (the base change to $K$ being independent of the route by the
power formula and strong multiplicity one, as in
Lemma~\ref{lem:rectangle}), so equals $\pi_3$ or its twist by the nontrivial
character of $K/K_3$ by \cite[Ch.~2, property C, p.~13]{BC}.
Every good Frobenius in $B$ belongs to some $\langle a_i\rangle$,
so each such prime splits in some $K_i$. Evaluation at these
split primes gives all polynomials of $\pi_0$ outside a finite
set. In the first case they are those of $r$. In the second
one must multiply both roots of $r$ by $-1$ over $a_3$, leaving
them unchanged on the other three classes. Then
$\pi=\pi_0\otimes\psi_3$ satisfies \eqref{eq:fake}.

Now suppose \eqref{eq:fake} holds, without assuming the three
matches. Strong multiplicity one gives uniqueness. The central
character equals the character of $\det r$ by the mean of their
quotient. Since $\epsilon(a^n)=\epsilon(a)^n$, base change to
$D$ has trace function
\[
             T_D=\chi_{r|_{G_D}}\,(\epsilon\circ q|_{G_D}).
\]
The projective image on $G_D$ is still $A_5$: the Galois closure of
$D/F$ is solvable, being the compositum of the conjugates of a tower of
cyclic steps, so the image of $G_D$ contains a normal subgroup of $A_5$
with solvable quotient, which is $A_5$ itself. In particular
there is no linear self-twist there either. The image $q(G_D)$
is $\Gal(K/(K\cap D))$, by the fixed field of this subgroup.
When it is proper, $\epsilon$ restricts to a character on it.
Twist the base change by this character to get the match.
Indeed the good polynomials agree, and a pair is excluded by
the first mean since $r|_{G_D}$ is irreducible. Over $K_i$
specifically, base change of $\pi$ matches
$(r\otimes\psi_j)|_{G_{K_i}}$ for either $j\ne i$.
When $q(G_D)=B$, the expansion
$\epsilon=(-1+\psi_1+\psi_2+\psi_3)/2$ gives four distinct
degree-two constituents of $T_D$ by the absence of self-twists.
The squared norm is one, which also excludes a pair by its
second moment. The inner product with $\chi_{r|_{G_D}}$ is
$-1/2$. If $r|_{G_D}$ had a match this would be an inner
product of two cuspidal trace systems with modulus-one roots
almost everywhere, by Chebotarev. The orthogonality of cuspidal trace systems from the proof of
Proposition~\ref{prop:two}, applied over $D$, gives the value $0$ or
$1$, a contradiction. Taking $D=F$ proves
exclusivity and gives rank sixteen by Lemma~\ref{lem:translate}.
Conversely, given \eqref{eq:sixteen}, inflate $V$ to $G_F$ as $r$ and
let $K$ be the fixed field of $\ker q$, biquadratic since $q$ is onto;
Theorem~\ref{thm:cyclic} gives $b_v=t(\Frob_v)$ almost everywhere and
$\omega=\det V$, so \eqref{eq:fake} holds, and the
preceding argument for proper images gives the three matches.
\end{proof}

In particular, among quadratic extensions giving matches for $r$,
three forming a biquadratic extension together with any fourth
suffice to give a match over $F$. The same holds with any tower
as in \eqref{eq:allfields} disjoint from $K$ in place of the
fourth quadratic extension.

\subsection{An exact criterion at a place of full local degree}
\label{ssec:localbq}
\sectionopening{In this subsection, we characterize a common local preimage of the prescribed determinant by the intersection $K_w\cap L_v$ when $D_v=B$ (Proposition~\ref{prop:localbq}).}

For a place $v$ let $D_v\subset B$ be the decomposition group.
Fix a completion $K_w$ above it and write $L_v/F_v$ for the
field cut out by the projectivization of $r_v$. Take both
fields in the same local algebraic closure. The following criterion
concerns the compatibility of the three local base changes.

\begin{proposition}\label{prop:localbq}
At a place with $D_v=B$ the local lifts prescribed by
\eqref{eq:fake} over the three quadratic subfields have a common
local preimage of determinant $\det r_v$ if and only if
\begin{equation}\label{eq:intersect}
                           K_w\cap L_v\ne F_v .
\end{equation}
Here over $K_i$ the prescription is the correspondence for
$(r\otimes\psi_j)|_{G_{K_i}}$ with $j\ne i$. If $D_v$ is proper
a preimage always exists. Whenever it exists it is unique and
its finite-image local parameter $W_v$ has trace
\begin{equation}\label{eq:localfake}
        \tr W_v(g)=\epsilon(q(g))\tr r_v(g).
\end{equation}
In particular one place of full degree violating
\eqref{eq:intersect} forces a match over $F$ under the hypotheses
of Theorem~\ref{thm:threefields}.
\end{proposition}
\begin{proof}
When $D_v$ is proper, the sign on it is a character, giving
$W_v=r_v\otimes(\epsilon\circ q)$ there. At least one $K_i$
splits at $v$, so this prescription is forced. This includes
every infinite place. The other restrictions follow by
compatibility with base change, which we detail for the finite
places.

Write $\Pi(U)$ for the local correspondent of a two-dimensional
finite-image parameter $U$ in the convention of
Section~\ref{sec:finite}. Under quadratic base change it lifts to
the correspondent of the restriction. For a pair of characters
this is normalized induction of their norm pullbacks by
\cite[Ch.~2, (i), (e), pp.~9--10]{BC}. The induction is
irreducible since the ratio has finite order
\cite[Theorem 3.3(i), p.~64]{JL}.

At an infinite place the only nonsplit extension is $\C/\R$,
already treated in Proposition~\ref{prop:split2}. For an
irreducible $U$ at a finite place use
\cite[Theorems 12.1(i)--(iv), 12.3 and 14.1(ii)--(iv), pp.~30--31, 35]{Scholze}.
In the notation there $\sigma(\Pi)=\operatorname{rec}(\Pi)((1-n)/2)$
with $n=2$, dualizing the Galois parameter if using geometric
reciprocity. Apply Theorem 12.1(iv) to the known supercuspidal
$\Pi(U)$. If the restriction splits, the two characters determine
the lift by the same irreducibility of the normalized induction.
Otherwise Theorem 12.3 identifies it. For compatibility of the
notions of lift, the tempered lift in \cite[Ch.~I, Definition 6.1
and Theorem 6.2(a), p.~51]{AC} satisfies the twisted character
identity of \cite[Ch.~2, (ii), p.~9]{BC}, hence is the same lift
by uniqueness. The normalized intertwiner gives the action of the
cyclic generator in the extension there. A supercuspidal with
finite order central character is tempered since its matrix
coefficients have compact support modulo the centre. Its central
character here corresponds to $\det U$.

Now let $D_v=B$ and write $\psi_i$ also for the three distinct
local quadratic characters. For each $i$ and the two remaining
indices $j,k$, the preimages with this determinant of the $i$th
prescribed lift are exactly
\[
                    \Pi(r_v\otimes\psi_j),\quad
                    \Pi(r_v\otimes\psi_k).
\]
Indeed the two parameters restrict identically and all possibilities
follow from \cite[Ch.~2, (a), (c), p.~10]{BC}. In the nonprincipal
case the only ambiguity is a twist by $\psi_i$. In the principal
series case each inducing character could be twisted independently
by $\psi_i$, but equality of determinants forces the two choices
to agree. We used the fibre theorem starting with a known preimage,
so the type of the unknown common preimage was unrestricted.

The three pairs have empty intersection if all three classes
are distinct. Otherwise they have precisely one common class,
the repeated one. Repetition is equivalent to a nonidentity
self-twist of $r_v$ by one of the $\psi_i$. Such a character
is trivial on the projective kernel because scalar traces are
nonzero. Conversely a quadratic character factoring through the
local projective image is negative only on elements of even
projective order. In $A_5$ these are all involutions, whose
lifts have trace zero. Thus it is a self-twist by character
equality. The characters factoring through both fields are
exactly those of the intersection, which proves
\eqref{eq:intersect}. For the common preimage, restricting to
each index-two subgroup gives \eqref{eq:localfake}, since those
subgroups together cover the whole local group.

In the second alternative of Theorem~\ref{thm:threefields} the
three global base changes give exactly these prescriptions at
\emph{every} place by \cite[Proposition 1.5]{MR}. Global base
change lifts at each place by \cite[Ch.~2, p.~13]{BC}, so the
claimed implication follows.
\end{proof}

The local condition imposes a genuine restriction when, for
example, $K_w/F_v$ is biquadratic and $r_v$ is unramified
with nonzero Frobenius trace. A ramified quadratic character
cannot fix an unramified parameter, and the unramified quadratic
character negates the trace. On the other hand, it can happen
that there is no place of full local degree. For instance take
$\Q(\sqrt{13},\sqrt{17})$. At $13$ the number $17$ is a square
modulo $13$, and at $17$ the number $13$ is $8^2$ modulo $17$.

The roots lift since their derivatives are units. At $2$ the
number $17$ is a square since it is one modulo eight. Indeed an
odd solution modulo $2^n$ for $n\ge3$ lifts after possibly
adding $2^{n-1}$ to correct its square modulo $2^{n+1}$. At the
remaining odd places both radicands are units, and nonsquare
units have square quotient by the residue field calculation
and lifting. At infinity both are positive. Thus every local
degree is at most two despite the global degree four.

\subsection{Three ways to distinguish the two alternatives}
\label{ssec:bqtest}
\sectionopening{In this subsection, we give three sufficient conditions in Corollary~\ref{cor:bqtest} for ruling out \eqref{eq:fake} when all three quadratic matches are known.}

In Theorem~\ref{thm:threefields} put $\pi_*=\pi_0\otimes\psi_3$,
where $\pi_0$ is the common descent from $K_1,K_2$. In the
first case $\pi_*$ matches $r\otimes\psi_3$, and in the second
it is the representation of \eqref{eq:fake}. The following conditions
all imply the first alternative.

\begin{corollary}\label{cor:bqtest}
With the three matches given, any one of these conditions
suffices for a match over $F$.
\begin{enumerate}
\item Let $M_0/F$ be the projective field of $r$ and
$E=M_0^{A_4}$ for a point stabilizer in $A_5$. The good roots of
$\pi_*$ raised to the corresponding local residue degrees over
$E$ occur almost everywhere there in a unitary cuspidal
representation or a pair.
\item The degree-twelve induction alone in
Proposition~\ref{prop:two} admits the indicated realization.
\item Use the common quotient $G$ cut out by $r$ and $q$.
Choose $x,y\in G$ mapping in $A_5\times B$ to
$((123),a_1)$ and $((142),a_2)$ respectively. On good primes
in just the four classes of $x,y,xy,xy^{-1}$, outside a set
of Dirichlet density zero, the traces of $\pi_*$ agree under
a unital reduction with those of a continuous two-dimensional
representation of $G_F$ over a discrete commutative ring in
which $2\ne0$. Here reduction means a homomorphism from the
ring generated over $\Z$ by these complex traces.
\end{enumerate}
\end{corollary}
\begin{proof}
Suppose the second alternative. Over $E$ in the first condition,
the combined projective and biquadratic quotient is $A_4\times B$.
The restriction $r_E$ is irreducible since its projective image
is nonabelian, and its image is solvable since the kernel over
$A_4$ is scalar. Thus it has a match by Langlands--Tunnell.
It has no twist fixing it by a nonidentity character of $B$,
since the projective kernel still maps onto $B$. The proposed
roots over $E$ have trace $\chi_{r_E}(\epsilon\circ q)$ by the
power identity of $\epsilon$. The squared mean is one, ruling
out a pair. Pairing with the match for $r_E$ gives $-1/2$,
impossible by Proposition~\ref{prop:two}. This argument requires
base change only to a particular nonnormal quintic field.

For the second condition inflate the induction to $G$. This is
induction from the preimage of $C_5$ in $G$, since the kernel
of the inflation is contained in that subgroup and acts trivially
on the inducing line. By restriction to that subgroup the
multiplicity of $r$ is one, since the two eigencharacters on
the two lines are distinct. No $r\otimes\psi_i$ occurs, because
on an element of the projective kernel with $\psi_i=-1$ its
scalar is the negative of the value on the chosen line.
Consequently the trace of $\pi_*$ paired with the induced
character has mean $-1/2$, again impossible for a sum of unitary
cuspidal trace systems with modulus-one roots.

For the third condition write $T=\chi_r(\epsilon\circ q)$.
The product $xy$ projects to a three-cycle and $xy^{-1}$ to
a double transposition in $A_5$. Hence
$\chi_r(xy^{-1})=0$, and $\chi_r(xy)$ is a root of unity
because the two eigenvalues have ratio a primitive cube root.
The identity
\[
 \tr X\tr Y=\tr(XY)+(\det Y)\tr(XY^{-1})
\]
for invertible two-by-two matrices follows from the characteristic
equation of $Y$ over any commutative ring. Applied to $r$ it
gives $\chi_r(x)\chi_r(y)=\chi_r(xy)$. Since $x,y,xy$ map to
the three nonidentity elements of $B$, we have instead
\[
               T(x)T(y)=-T(xy),\qquad T(xy^{-1})=0.
\]
The representation over the discrete ring has finite image by
compactness. Lift $x,y$ to the joint finite quotient with this
image. Chebotarev gives primes in each of the four joint classes
of the lifts and their indicated products, even after all the
exclusions. Thus the four reduced values must satisfy the matrix
identity, forcing twice the image of $T(xy)$ to vanish. This
contradicts $2\ne0$, since a root of unity remains a unit.
\end{proof}

The first and third conditions are also necessary. In the first case
the restriction of $r\otimes\psi_3$ has a solvable match over
$E$. In the third case Theorem~\ref{thm:residual} supplies an
odd-characteristic reduction. There is no injectivity assumption
in the four-class condition, and it works even in characteristic four.
In characteristic two the sign itself disappears.

\subsection{The set of all matching quadratic fields}
\label{ssec:affine}
\sectionopening{In this subsection, we classify the set $\mathcal X$ of matching quadratic characters when $|\mathcal X|\ge2$ and descent to $F$ fails (Theorem~\ref{thm:affine}).}

Write $\mathcal X$ for the set of nontrivial quadratic characters
$\xi$ of $G_F$ such that $r$ has a match over the corresponding
quadratic extension $F_\xi$. The group of characters of order
dividing two is a vector space over $\mathbf F_2$, written
multiplicatively. For a single quadratic match the common
descent below is not unique, so we require two.

\begin{theorem}\label{thm:affine}
Suppose $|\mathcal X|\ge2$ but $r$ has no match over $F$.
Then precisely one of the following holds.
\begin{enumerate}
\item $\mathcal X$ consists of the three nontrivial characters
of a biquadratic extension. This is the second case of
Theorem~\ref{thm:threefields}.
\item In the span $U$ of $\mathcal X$ there is a nonzero
linear functional $\ell:U\to\mathbf F_2$ such that
\[
                         \mathcal X=\ell^{-1}(1).
\]
All the matches are base changes of one and the same unique
cuspidal representation $\Pi$ over $F$. Its central character
is $\det r$. At every finite prime $v$ unramified for both $\Pi$ and
$r$, the two unordered root pairs agree up to a simultaneous
sign. Write $S$ for the primes where they disagree. Each
$v\in S$ is inert in every $F_\xi$ for $\xi\in\mathcal X$.
In particular all of $U$ is unramified at every such $v$ and
\begin{equation}\label{eq:affine}
                   \eta(\Frob_v)=(-1)^{\ell(\eta)}
                            \qquad(\eta\in U,\ v\in S).
\end{equation}
\end{enumerate}
In the second case $U$ is exactly the set of characters of order
dividing two which are constant on Frobenius elements of $S$
outside finitely many exceptions.
\end{theorem}

\begin{proof}
Take distinct $\xi_1,\xi_2\in\mathcal X$, and put
$A=F_{\xi_1}$, $B'=F_{\xi_2}$. If $\xi_1\xi_2\in\mathcal X$,
Theorem~\ref{thm:threefields} and \eqref{eq:allfields} give the
first case, which excludes the second by the odd relation on
the three characters. Otherwise Lemma~\ref{lem:rectangle}
supplies a unique common descent $\Pi$ from $A,B'$. Every
other $F_\xi$ with $\xi\in\mathcal X$ is disjoint from $AB'$.
As in Theorem~\ref{thm:cyclotomic}, uniqueness in the rectangle
over $F_\xi$ for $AF_\xi$ and $B'F_\xi$ identifies the lift of
$\Pi$ with the prescribed match. The quotient of the two
determinant characters downstairs is trivial on both $G_A$ and
$G_{B'}$, hence trivial on $G_F$.

Fix a finite prime $v$ unramified for $\Pi$ and $r$. Over
each $F_\xi$ the unramified parameters on restriction agree
at this very prime by \cite[Proposition 1.5]{MR} and the
local base change calculation \cite[Ch.~2, pp.~9--10,
13]{BC}. In detail, the norm pullback of an unramified
character raises its uniformizer value to the residue degree
even for a ramified extension. The principal series stays
irreducible by the strict bound on the parameters in
Lemma~\ref{lem:boundary}, since the modulus of their ratio
after this power lies strictly between the inverse norm and
the norm upstairs. Thus a split or ramified place gives equality
already at $v$. At an inert place the squared pairs agree.
Together with equality of products this proves the sign assertion.
As $r$ has no match, $S$ is infinite, and each character of
$\mathcal X$ is $-1$ on its Frobenius elements.

Conversely a quadratic character $\eta$ taking value $-1$
on these Frobenius elements up to finitely many exceptions
gives a match by base change of $\Pi$. At split primes the
polynomials agree and at inert primes their squares agree,
and the resulting lift cannot be a pair by irreducibility of
$r|_{G_{F_\eta}}$. Indeed, by Lemma~\ref{lem:means} the mean of the
squared absolute trace is $1$ for this restriction and $2$ or $4$ for
a pair of unitary characters. Hence $\eta\in\mathcal X$.
No odd product of the members of $\mathcal X$ is trivial by
evaluation on $S$. Word length modulo two therefore gives
$\ell$ and the converse just proved gives exactly its odd
coset. If a character takes value one on $S$ up to finitely
many exceptions, multiplying by $\xi_1$ puts it in $\mathcal X$.
This proves the last assertion.
\end{proof}

Thus a finite set $\mathcal X$ of size at least two in the
absence of a global match has size three or a power of two.
For instance five matching fields force at least eight if there
is no match downstairs. In the infinite case $S$ has natural
density zero. Indeed any $m$ independent characters of
$\mathcal X$ bound its upper density by $2^{-m}$ by Chebotarev.
This by itself gives no rate of decay.

\subsection{Frequency of disagreements in a prescribed class}
\label{ssec:recur}
\sectionopening{In this subsection, we restrict the sum in \eqref{eq:recur} to one conjugacy class. Proposition~\ref{prop:recur} gives the criterion used in Corollary~\ref{cor:affinefreq}.}

The disagreement set in the second case satisfies a stronger
constraint than infinitude. For this take more generally the
setting of Theorem~\ref{thm:towertest} for a cyclic extension
$A/F$ of prime degree $p$. Fix a descent $\Pi\in\mathcal D$
and put $S=S(\Pi)$. For a finite Galois extension
$L/F$ with group $G$, write $g_v$ for Frobenius in $G$.
For $a\in G$ let $\mathcal C(a)$ denote its conjugacy class.

\begin{proposition}\label{prop:recur}
Suppose $L^{\langle a\rangle}/F$ is a tower of cyclic
prime-degree extensions, allowing a trivial tower. This holds
in particular for every $a$ if $G$ is nilpotent. If
\begin{equation}\label{eq:recur}
 \liminf_{\lambda\downarrow0}\lambda
     \sum_{\substack{v\in S,\ f_v=1\\g_v\in\mathcal C(a)}}
              (\log q_v)q_v^{-1/2-\lambda}<\infty ,
\end{equation}
omitting ramification, then at all but finitely many $v\in S$
no power of $g_v$ of exponent prime to $p$ lies in
$\mathcal C(a)$. In particular, if such a power lies there for infinitely many
$v\in S$, the expression inside the limit inferior tends to
infinity. The counting function of the indicated degree-one
primes cannot be $O(\sqrt X/\log X)$.
\end{proposition}

\begin{proof}
For the assertion about nilpotent groups, if $J<G$ take the
first term $Z_j$ of the upper central series not contained in
$J$. Then $[Z_j,G]\subset Z_{j-1}\subseteq J$. Thus $J$ is
normal in $JZ_j$ with abelian quotient. Iterate from $\langle a\rangle$
and refine each step by cyclic factors of prime order.

Put $C=\langle a\rangle$, $D=L^C$. The base change $\Pi_D$ to
$D$ is cuspidal by the proof of Theorem~\ref{thm:towertest}.

Let $f=\mathbf 1_{\mathcal C(a)}$ on $G$. Then
\[
                 f=\sum_{\psi\in\widehat C}
                        h_\psi\,\chi_{\Ind_C^G\psi},
                         \qquad h_\psi\in\C.
\]
Indeed induce the indicator of $\{a\}$ on $C$. The fixed-coset
formula gives the positive constant $|Z_G(a)|/|C|$ on the
class in question, where $Z_G(a)$ is the centralizer. It
gives zero elsewhere. Expand the indicator on $C$ by finite
Fourier inversion and divide by that constant. This isolates a
single class even when it is disjoint from its inverse.

For every finite order $\eta$ over $F$ form a linear combination
$A_\eta$ over $D$ as follows. For each $\psi$ use the
logarithmic derivative difference for $\Pi_D$ and the character
of $r|_{G_D}$ in Theorem~\ref{thm:cyclic}, with both twisted by
$\psi(\eta\circ N_{D/F})$. Sum with weights $h_\psi$.

At good primes of $F$ the coefficient at the $k$th power in
$A_\eta$, before multiplication by $\log q_v$, is
\[
        f(g_v^k)\eta_v^k
        \big(\alpha_v^k+\beta_v^k-\tr r(\Frob_v^k)\big),
\]
where $\alpha_v,\beta_v$ are the roots for $\Pi$. This is the
coset computation in Theorem~\ref{thm:cyclic} with the power
trace pulled outside it, since each residue degree $d$ dividing
$k$ uses the $(k/d)$th power of the upstairs roots.

For $\xi$ pulled back from a rational quadratic character
trivial at infinity take $B=A_\eta-A_{\eta\xi}$. All good
terms of even absolute exponent cancel and all of exponent at
least three are absolutely summable at $1/2$ by bounded roots.
The finitely many omitted places satisfy the strict local
bounds. For degree-one first powers only the set in
\eqref{eq:recur} contributes, with bounded trace differences.
Thus \eqref{eq:boundary} holds. Lemma~\ref{lem:boundary} gives
$A_\eta=A_{\eta\xi}$.

For any sufficiently large rational prime $\ell$ unramified in
all the fields, apply the separation argument after
\eqref{eq:quadshift}. The character from $\Q(\sqrt\ell)$ is
ramified at every prime over $\ell$ also over $D$ and the fields
of the cyclic inductions for $r|_{G_D}$. The same choices
of $\eta$ made over $F$ work above every $v\mid\ell$, since
norm pullback preserves the required equalities. Consequently
\[
        f(g_v^k)\big(\alpha_v^k+\beta_v^k-\tr r(\Frob_v^k)\big)
                         =0\qquad(k\ge1).
\]
For $v\in S$ the power traces differ for each $k$ prime to
$p$. Indeed the power pairs differ by the proof of
Theorem~\ref{thm:towertest} and their determinants agree.
This gives the assertion. The counting consequence follows
by partial summation.
\end{proof}

\begin{corollary}\label{cor:affinefreq}
In the second case of Theorem~\ref{thm:affine}, let $\eta$ be
a quadratic character outside $U$. Both sets
$S^\pm=\{v\in S:\eta(\Frob_v)=\pm1\}$ give divergence in
\eqref{eq:recur}, even on degree-one primes alone. In particular
in that theorem the finitely many exceptions in the description
of $U$ can be replaced by an exceptional set of degree-one
primes satisfying \eqref{eq:recur}, with all primes of higher
degree left unrestricted.
\end{corollary}
\begin{proof}
Each part is infinite by the characterization of $U$. Apply
Proposition~\ref{prop:recur} to the two elements of the
quadratic Galois group, using the first power.
\end{proof}

There is a limitation to the argument with simultaneous
inertness alone. Even over $\Q$ an infinite independent family
of quadratic characters can have a set of simultaneously inert
primes with no power saving in its counting function and with
divergent reciprocal sum. This observation involves no cusp form.
To construct the family, start with any nontrivial quadratic
character. After $j$ independent characters have been chosen,
Chebotarev gives natural density $2^{-j}$ for the simultaneously
inert primes. Their reciprocal sum diverges by
Lemma~\ref{lem:means}. Protect a finite block of them, beyond
all previously chosen primes and excluding two, with reciprocal
sum at least one.

We can also ensure at least
$2^{-j-1}\#\{p\le X_j\}$ protected primes up to a sufficiently
large endpoint $X_j$, by extending the block. Take
$X_j\ge\exp(j^2)$. Choose a new odd prime beyond this block
and all previous ramification. By the Chinese remainder theorem
take a positive integer that is a nonsquare unit at every
protected prime and has valuation one at the new prime. The
quadratic character of its square root preserves all blocks,
and ramification at the new prime ensures independence.

For the claimed size, $\#\{p\le X\}\gg X/\log X$ follows
by taking $n=\lfloor X/2\rfloor$ and using
$\binom{2n}{n}\ge4^n/(2n+1)$. Each prime contributes at most
$2n$ to the product, since every power $p^k\le2n$ contributes
at most one to its exponent by subtracting the factorial
valuations. Hence at $X_j$ the count exceeds $X_j^{1-\delta}$
eventually for every fixed $\delta>0$. The protected blocks
also give divergence in the weighted criterion by comparison with
their reciprocal sums for $0<\lambda<1/2$.

\section{Descent along abelian extensions}\label{sec:abeliandescent}
\sectionopening{In this section, we descend matches of a representation of projective image $A_5$ from the subfields of a finite abelian extension $A/F$ with group $C$, up to an obstruction in $X(C)$ that comes from the Sylow $2$-subgroup (Theorem~\ref{thm:abelian} and Proposition~\ref{prop:Xstructure}).
\par
We give a symmetric cube criterion and a smallest auxiliary field (Proposition~\ref{prop:cubetest}, Theorem~\ref{thm:minimalA} and Corollary~\ref{cor:cubesym}), descend with a matched companion (Theorem~\ref{thm:compdescent}), restrict the biquadratic alternative under a quadratic symmetry by Asai factors (Theorem~\ref{thm:asaisym}), and treat the same obstruction for forms, including nilpotent extensions and the local parameters (Proposition~\ref{prop:projextend}, Corollaries~\ref{cor:ranktwo} and~\ref{cor:abelianallfields}, Theorem~\ref{thm:nilpotent}, Proposition~\ref{prop:localabelian} and Corollary~\ref{cor:abelianzeros}).}
\subsection{Abelian extensions of arbitrary degree}
\label{ssec:Xstructure}
\sectionopening{In this subsection, we describe descent up to a function $\theta$ multiplicative on each cyclic subgroup. Its class modulo characters lies in the group $X(C)$ computed in Proposition~\ref{prop:Xstructure}.}

Theorem~\ref{thm:threefields} concerns the three quadratic
subfields of one biquadratic extension. We now allow any finite
abelian extension. The biquadratic sign turns out to be the
first member of a finite family of possible obstructions, all
of which come from the Sylow $2$-subgroup.

Let $C$ be a finite abelian group. Call $\theta:C\to\C^\times$
\emph{cyclically multiplicative} if its restriction to every
cyclic subgroup is a homomorphism. Write $\widehat C$ for the
character group and
\[
 \Theta(C)=\{\theta \text{ cyclically multiplicative}:
                 \theta^2\in\widehat C\},\qquad
 X(C)=\Theta(C)/\widehat C .
\]
Pointwise multiplication makes $\Theta(C)$ a group containing
$\widehat C$. Every value of such $\theta$ at $c$ is a root of
unity of order dividing the order of $c$. Let $A/F$ be finite
abelian with group $C$ and let $q:G_F\to C$ be the projection.
For $c\in C$ put $K_c=A^{\langle c\rangle}$, so that
$\Gal(A/K_c)=\langle c\rangle$ is cyclic. Every field $K$ with
$F\subseteq K\subseteq A$ and $A/K$ cyclic is of this form. If
$\langle c\rangle\subseteq\langle c'\rangle$ then
$K_{c'}\subseteq K_c$, and a match over $K_{c'}$ base changes to one
over $K_c$, cuspidal because $r|_{G_{K_c}}$ is irreducible (a pair would
give the wrong mean of $|b_w|^2$, as at the beginning of Section~\ref{sec:vary}). So hypotheses over all $K_c$ amount to hypotheses over
the $K_c$ for the maximal cyclic subgroups.

We use two facts about base change along a cyclic extension
$K'/K$, obtained by composing prime-degree steps
\cite[Ch.~2, properties A--C, p.~13]{BC}. First,
\[
 \mathrm{BC}_{K'/K}(\sigma\otimes\phi)
   =\mathrm{BC}_{K'/K}(\sigma)\otimes(\phi\circ N_{K'/K}),
\]
where $\mathrm{BC}_{K'/K}$ is base change. This holds at the good places by
the power formula for unramified inducing characters and then
everywhere by strong multiplicity one; we use this only when the
base changes involved are cuspidal, which is the case at every
application below. Here
$\phi\circ N_{K'/K}$ corresponds to the restriction of $\phi$ by the
functoriality of class field theory.

The base change along $K'/K$ does
not depend on the chain of prime-degree steps, by the power formula at
good places and strong multiplicity one, as at the beginning of Section~\ref{sec:vary}. Second, if two unitary
cuspidal $\sigma_1,\sigma_2$ over $K$ have the same cuspidal
base change to $K'$, then $\sigma_2\simeq\sigma_1\otimes\phi$
for a character $\phi$ of $\Gal(K'/K)$. For prime degree this
is property C. In general let $K\subset K_1\subseteq K'$ with
$K_1/K$ of prime degree. By induction the base changes to $K_1$
differ by a character of $\Gal(K'/K_1)$. It extends to a
character of the cyclic group $\Gal(K'/K)$. Twisting $\sigma_1$
by the extension reduces to the prime-degree case. Intermediate
base changes are cuspidal because a pair would remain a pair.

\begin{theorem}\label{thm:abelian}
Let $r$ have projective image $A_5$ over $F$ and let $A/F$ be
finite abelian with group $C$.
\begin{enumerate}
\item Suppose $r|_{G_{K_c}}$ has a match for every $c\in C$.
Then there are $\theta\in\Theta(C)$ and a unitary cuspidal $\pi$
over $F$ with finite order central character such that for
almost all $v$
\begin{equation}\label{eq:thetatwist}
 X^2-b_vX+d_v=\det\big(X-\theta(q(\Frob_v))\,r(\Frob_v)\big).
\end{equation}
\item Conversely, if a unitary cuspidal $\pi$ and a cyclically
multiplicative $\theta$ satisfy \eqref{eq:thetatwist}, then
$\theta\in\Theta(C)$ and $r|_{G_{K_c}}$ has a match for every $c$.
\item Suppose a solution $(\pi,\theta)$ of \eqref{eq:thetatwist}
exists, as in (1) or (2). Then the class of $\theta$ in $X(C)$ depends
only on $r$ and $A$.
If $(\pi,\theta)$ is one solution, every solution is
$(\pi\otimes\psi,\theta\psi)$ for a unique character
$\psi$ of $C$, viewed as a Hecke character. The representation
$r$ has a match over $F$ if and only if this class is trivial.
\item Restriction to the Sylow $2$-subgroup $C_2$ of $C$ is an
isomorphism $X(C)\simeq X(C_2)$. In particular, if $C_2$ is
cyclic, for instance if $[A:F]$ is odd, then matches over all
the $K_c$ give a match over $F$.
\item If $C\simeq(\Z/2)^n$ then $\Theta(C)$ consists of all
functions $C\to\{\pm1\}$ with value one at the identity, and
$|X(C)|=2^{2^n-1-n}$. For $n=2$, identifying $C$ with $B$, the nontrivial class is
represented by $\epsilon$ and gives \eqref{eq:fake}.
\end{enumerate}
\end{theorem}

\begin{proof}
Throughout, the restriction of $r$ to $G_K$ for $F\subseteq K
\subseteq A$ keeps projective image $A_5$, and hence has no
nontrivial linear self-twist, as noted before
Theorem~\ref{thm:threefields}. Base changes of a match remain
cuspidal matches. As before Theorem~\ref{thm:threefields},
the map from $\Gal(MA/F)$ to $A_5\times C$ is onto, where $M$ is
cut out by $r$. Indeed the commutator subgroup maps onto the
perfect group $A_5$ and trivially to $C$.

\smallskip
\noindent\emph{Construction.}
We prove the first assertion by induction on the minimal number
$k$ of generators of $C$. If $k\le1$ take a generator $c$. Then
$K_c=F$, and the match over $F$ with $\theta=1$ works. If $k\ge2$
write $C=\langle c_1\rangle\times C'$ with $C'$ generated by
$k-1$ elements. Put $A_1=K_{c_1}$ and $A_2=A^{C'}$. These fields
satisfy $A_1\cap A_2=F$ and $A_1A_2=A$. The extension $A/A_2$
has group $C'$ and its fields $A^{\langle c\rangle}$, $c\in C'$,
are among the $K_c$. By induction there are $\theta'\in\Theta(C')$
and a unitary cuspidal $\pi'$ over $A_2$ with finite order central
character satisfying \eqref{eq:thetatwist} relative to $A/A_2$.
Its base change to $A$ matches $r|_{G_A}$. Indeed at a good place
$w$ of $A$ over $u$ of $A_2$ with $f=f(w/u)$, the image of
$\Frob_u^f$ in $C'$ is trivial, so the cyclic multiplicativity
of $\theta'$ gives
$\theta'(q(\Frob_u))^f=\theta'(q(\Frob_u)^f)=\theta'(1)=1$. The
base change is cuspidal since $r|_{G_A}$ is irreducible.

The representation $\pi'$ is invariant under $\Gal(A_2/F)$. For
$\sigma\in G_F$ the conjugate has at $u$ the polynomial of $\pi'$
at $\sigma^{-1}u$. In the common finite quotient cut out by $A$ and $r$, choose
Frobenius representatives at these places conjugate by the image of $\sigma$. As $C$ is abelian their images in $C'$ agree,
and $r$ is defined over $F$. Thus \eqref{eq:thetatwist} gives the
same polynomials at almost all places, and strong multiplicity one
gives invariance. The match $\pi_{c_1}$ over $A_1$ is invariant by
strong multiplicity one as well. Both have the same cuspidal base
change to $A_1A_2=A$, namely the match there. By
Lemma~\ref{lem:rectangle} there is a cuspidal $\pi$ over $F$ whose
base change to $A$ is this match. Its central character has finite
order as in that lemma.

Now let $c\in C$ and let $\pi_c$ be the match over $K_c$. The base
changes of $\pi$ and $\pi_c$ to $A$ agree and are cuspidal. Hence
the base change of $\pi$ to $K_c$ is $\pi_c\otimes\phi_c$ for a
character $\phi_c$ of $\langle c\rangle=\Gal(A/K_c)$. This
character is unique since $\pi_c$ has no self-twist. For $c'=c^j$
we have $K_c\subseteq K_{c'}$. Base change of $\pi_c\otimes\phi_c$
to $K_{c'}$ is $\pi_{c'}\otimes\phi_c|_{\langle c'\rangle}$, because the
base change of $\pi_c$ is cuspidal with the good polynomials of
$r|_{G_{K_{c'}}}$, hence is $\pi_{c'}$ by strong multiplicity one, and
base change from $F$ to $K_{c'}$ through $K_c$ is the direct one, so
uniqueness gives $\phi_{c'}=\phi_c|_{\langle c'\rangle}$. Define
$\theta(c)=\phi_c(c)$. Then $\theta(c^j)=\phi_c(c)^j=\theta(c)^j$,
so $\theta$ is cyclically multiplicative.

Let $v$ be a good place with $q(\Frob_v)=c$. Its decomposition group
in $C$ is $\langle c\rangle$, so $v$ splits completely in $K_c$.
For $w\mid v$ in $K_c$ the base change of $\pi$ at $w$ is $\pi_v$.
Choosing the same place above $w$ and $v$ in the common finite extension,
we have $\Frob_w=\Frob_v$ there since $f(w/v)=1$, with image $c$ in $\Gal(A/K_c)$.
Therefore the roots of $\pi_v$ are $\phi_c(c)=\theta(c)$ times the
roots of $r(\Frob_v)$. This proves \eqref{eq:thetatwist}.
That $\theta^2\in\widehat C$ follows from the next step.

\smallskip
\noindent\emph{The square and the converse.}
Assume \eqref{eq:thetatwist} for some cyclically multiplicative
$\theta$. Let $\kappa$ be the Hecke character $\omega_\pi$ divided
by the character of $\det r$. By \eqref{eq:thetatwist},
$\kappa_v(\varpi_v)=\theta(q(\Frob_v))^2$ at almost all $v$. Let
$e$ be the exponent of $C$. Then $\kappa^e$ is trivial at almost
all uniformizers. Its Hecke function therefore agrees with the
Dedekind zeta function up to finitely many factors regular and
nonzero at one, so it has a pole there. Thus $\kappa^e=1$ by
Lemma~\ref{lem:means}. Hence $\kappa$ has finite order and
corresponds to a character $\kappa'$ of $G_F$ by reciprocity
\cite[Ch.~V, \S4 and Theorems 5.3, 5.5]{CFT}. On the compositum
of $A$ with the field of $\kappa'$, every element is a Frobenius
by Chebotarev. Thus $\kappa'(g)=\theta(q(g))^2$ for all $g$. As
$q$ is onto, $\theta^2$ is a homomorphism on $C$.

For the matches over $K_c$, take a good place $w$ of $K_c$ over
$v$ with $f=f(w/v)$, and put $g=q(\Frob_v)$. Then $g^f$ is the image
of $\Frob_w$ in $\langle c\rangle$. The base change of $\pi$ to $K_c$
has at $w$ the $f$th powers of the roots of $\pi_v$. By
\eqref{eq:thetatwist} and cyclic multiplicativity on $\langle g\rangle$
these are $\theta(g^f)$ times the roots of $r(\Frob_w)$. Let
$\phi=\theta|_{\langle c\rangle}$, a character of $\Gal(A/K_c)$.
Then the base change twisted by $\phi^{-1}$ has the good polynomials
of $r|_{G_{K_c}}$. It is cuspidal: the only noncuspidal outcome of an iterated cyclic
base change on $\mathrm{GL}_2$ is a sum of two Hecke characters, which are unitary since the good
roots have modulus one at almost all places, and for such a pair the mean of $|b_w|^2$ would be
two or four instead of one, by Lemma~\ref{lem:means} over $K_c$ and
irreducibility of $r|_{G_{K_c}}$.

\smallskip
\noindent\emph{Uniqueness.}
Let $(\pi_1,\theta_1)$ and $(\pi_2,\theta_2)$ both satisfy
\eqref{eq:thetatwist}, and let $\psi\in\widehat C$. Both have
modulus-one good roots outside a finite set. The Rankin--Selberg
calculation of Proposition~\ref{prop:two} gives
\[
 {\cal M}_F\big(b_v(\pi_1)\overline{b_v(\pi_2\otimes\psi)}\big)
     =\mathbf 1_{\pi_1\simeq\pi_2\otimes\psi}.
\]
By Chebotarev on $\Gal(MA/F)$ and the surjection onto $A_5\times C$,
the left side equals
\[
 \frac1{|C|}\sum_{c\in C}\theta_1(c)\overline{\theta_2(c)\psi(c)}
 \cdot\frac1{|G|}\sum_{g\in G}|\tr g|^2
  =\langle\theta_1\overline{\theta_2},\psi\rangle_C ,
\]
where $G=r(G_F)$. Indeed $|\tr g|^2$ depends only on the image
of $g$ in $A_5$, and its mean is one by irreducibility. Thus each
inner product is zero or one. The function
$\theta_1\overline{\theta_2}$ has modulus one, so
$\sum_\psi|\langle\theta_1\overline{\theta_2},\psi\rangle_C|^2
=\|\theta_1\overline{\theta_2}\|_C^2=1$ by Parseval.
Exactly one $\psi$ has inner product one, and then
$\|\theta_1\overline{\theta_2}-\psi\|^2=0$. This gives
$\theta_1=\theta_2\psi$ and $\pi_1\simeq\pi_2\otimes\psi$.

If $r$ has a match $\pi_r$ then $(\pi_r,1)$ is a solution, so the
class is trivial. If the class is trivial, some solution has
$\theta=\psi\in\widehat C$, and $\pi\otimes\psi^{-1}$ is a match.

\smallskip
\noindent\emph{The odd part.}
Write $C=C_2\times C_o$ with $C_o$ of odd order $n_o$, and $c=c_2c_o$
accordingly. Both components are powers of $c$, so cyclic
multiplicativity gives $\theta(c)=\theta(c_2)\theta(c_o)$. On $C_o$,
values at $c$ have order dividing the order of $c$, so
$\theta^{n_o}=1$ there. Choose $u$ with $2u\equiv1\bmod n_o$. Then
$\theta|_{C_o}=(\theta^2|_{C_o})^u$ is a character $\psi_o$. Hence
$\theta=(\theta|_{C_2}\circ\mathrm{pr}_2)\cdot(\psi_o\circ\mathrm{pr}_o)$.
The first factor lies in $\Theta(C)$, since its restriction to
$\langle c\rangle$ is $c^j\mapsto\theta(c_2)^j$. More generally,
for any $\theta'\in\Theta(C_2)$ the function $\theta'\circ\mathrm{pr}_2$
is cyclically multiplicative with square a character, so it lies in
$\Theta(C)$ and restricts to $\theta'$. So restriction
$X(C)\to X(C_2)$ is onto. It is injective, because if
$\theta|_{C_2}$ is a character then so is $\theta$ by the same
factorization. A cyclic group has trivial $X$, since a cyclically
multiplicative function on it is a homomorphism.

\smallskip
\noindent\emph{Elementary abelian groups.}
If $C\simeq(\Z/2)^n$, every cyclic subgroup is $\{1,c\}$, so the
cyclically multiplicative functions are exactly the functions with
values $\pm1$ and value one at the identity. Their squares are
trivial. There are $2^{2^n-1}$ of them and $2^n$ characters. For
$n=2$ the four characters have an even number of values $-1$ on
$B\setminus\{1\}$. The function $\epsilon$ has three, so it
represents the nontrivial class.
\end{proof}

When the class is nontrivial, the representation $\pi$ of
\eqref{eq:thetatwist} has the same root ratios as $r$ at almost all
places. A self-twist $\pi\otimes\eta\simeq\pi$ has $\eta^2=1$ by
comparing central characters, so $\eta$ is a Galois character, and it would give
$\chi_r(\eta-1)=0$ on a common finite quotient by
\eqref{eq:thetatwist} and Chebotarev, hence a self-twist of $r$.
So $\operatorname{Ad}(\pi)$ is cuspidal by the Gelbart--Jacquet
criterion \cite[p.~870]{KS} and has the good parameters of $\operatorname{Ad}(r)$.
Thus $\operatorname{Ad}(r)$ has a cuspidal match on $\GL_3$, while
$r$ has none. Moreover by Ramakrishnan's theorem
\cite[Theorem 4.1.2, p.~90]{RamSL2}, every unitary cuspidal $\pi''$
with $\operatorname{Ad}(\pi''_v)\simeq\operatorname{Ad}(\pi_v)$ at
almost all $v$ is a twist $\pi\otimes\chi$ by an idele class
character. No such twist matches $r\otimes\mu$ for a finite order
character $\mu$, since then $\pi\otimes\chi\mu^{-1}$ would match $r$.
So a nontrivial class in $X(C)$ is a failure of lifting from the
adjoint to $\GL_2$, and the twist class that realizes the adjoint
is unique.

The groups $X(C)$ are determined explicitly.

\begin{proposition}\label{prop:Xstructure}
Let $C$ be finite abelian with Sylow $2$-subgroup $C_2$. Let $m$ be
the number of maximal cyclic subgroups of $C_2$ and $d$ the number of
nontrivial factors in a cyclic decomposition of $C_2$, so that
$|C_2[2]|=2^d$, with $m=d=0$ if $C_2=1$. Then $X(C)$ is an elementary
abelian $2$-group of rank $m-d$. The elements of $\Theta(C_2)$ with
values $\pm1$ form a group $T\simeq(\Z/2)^m$, and their inflations to
$C$ through the projection to $C_2$ meet every class of $X(C)$.
\end{proposition}

\begin{proof}
By Theorem~\ref{thm:abelian}(4) and its proof, where every class is
represented by a function inflated from $C_2$, we may assume $C=C_2$,
a $2$-group. Let $\theta\in\Theta(C)$. For $g\in C[2]$ we have
$\theta(g)^2=\theta(g^2)=1$, so the character $\theta^2$ is trivial on
$C[2]$. The squaring map on $\widehat C$ has kernel $\widehat C[2]$, of
order $|C[2]|$, so its image has order $|C|/|C[2]|$. The image lies in
the characters trivial on $C[2]$, which have the same order, so
$\theta^2=\psi^2$ for a character $\psi$. Then $t=\theta\psi^{-1}$ lies in
the class of $\theta$ and $t^2=1$. Let $T$ be the group of cyclically
multiplicative functions with values $\pm1$; products of cyclically
multiplicative functions are cyclically multiplicative. Two elements of $T$ in one
class differ by a character of order at most two. Hence
$X(C)\simeq T/\widehat C[2]$, and $|\widehat C[2]|=2^d$.

A function $t:C\to\{\pm1\}$ is cyclically multiplicative exactly when
its restriction to every cyclic subgroup is a character, necessarily
of order at most two. On a cyclic $2$-group $Z\ne1$ there are two such
characters, the trivial one and the one that is $-1$ exactly off the
subgroup $Z^2$ of index two. Every cyclic subgroup lies in a maximal
one, so $t$ is determined by its restrictions to the maximal cyclic
subgroups. Conversely choose any of the two characters on each maximal
cyclic subgroup. If $Z\ne Z'$ are maximal cyclic, then $Z\cap Z'$ is a
proper subgroup of $Z$ and of $Z'$, hence lies in $Z^2\cap Z'^2$, where
both choices are trivial. So the choices glue to a function on $C$,
and its restriction to any cyclic subgroup $Y$ is a character, being the
restriction from a maximal cyclic subgroup containing $Y$. Thus
$T\simeq(\Z/2)^m$, and $X(C)\simeq(\Z/2)^{m-d}$.
\end{proof}

For $C=(\Z/2)^n$ one has $m=2^n-1$ and $d=n$, recovering
Theorem~\ref{thm:abelian}(5). For $\Z/2^a\times\Z/2$ with $a\ge1$ one
finds $m=a+2$, so $|X|=2^a$, and for $\Z/4\times\Z/4$ one finds $m=6$
and $|X|=16$. A direct enumeration of the cyclically multiplicative
functions by computer is consistent with these values; it is not used.
The class of $\theta$ is decided by finitely many Hecke eigenvalues.
By the surjection of $\Gal(MA/F)$ onto $A_5\times C$ in the proof of
Theorem~\ref{thm:abelian}, for each $c\in C$ there is $g$ with
$q(g)=c$ and trivial image in $A_5$, so $r(g)$ is scalar with nonzero
trace.

By Chebotarev there are places $v$ unramified for $\pi$, $r$ and $A$
with $\Frob_v$ in the class of such a $g$. By
Proposition~\ref{prop:localabelian} below, \eqref{eq:thetatwist} holds at
every such place, so at any of them
$\theta(c)=b_v/\tr r(\Frob_v)$ by \eqref{eq:thetatwist}. One such place
for each $c$ in the Sylow $2$-subgroup determines $\theta|_{C_2}$, and
the class is trivial if and only if the resulting function is a
homomorphism on $C_2$, by Theorem~\ref{thm:abelian}(4).

For $C=(\Z/2)^3$ sort the sixteen classes by the number of characters
in the Fourier support of $\theta$, which is constant on a class since
multiplying by a character translates the support. The trivial class
has support one. For each of the seven subgroups $\langle z\rangle$ of
order two, $\epsilon$ inflated from $C/\langle z\rangle\simeq B$ has
support the subgroup $\langle z\rangle^\perp$ of characters trivial on
$z$. Representatives of its class have supports the cosets of
$\langle z\rangle^\perp$, and cosets of different subgroups of order
four differ, so these seven classes are distinct and nontrivial. The remaining eight classes have support eight. Indeed, for a
$\pm1$-valued $\theta$ with $\theta(1)=1$ and a character $\chi$ write
$N_\chi$ for the number of $x$ with $\theta(x)\chi(x)=-1$, so that
$8\hat\theta(\chi)=8-2N_\chi$. Since a nontrivial $\chi$ takes the value
$-1$ at four points, all $N_\chi$ have the parity of $N_1$.

If $N_1$ is
odd, every $|8\hat\theta(\chi)|$ is $2$ or $6$, so all eight Fourier
coefficients are nonzero. If $N_1$ is even, every value lies in $\{0,\pm4,\pm8\}$,
so the support is one or four. Each class consists of eight functions
with value one at the identity, all with the same parity of $N_1$, and
$64$ of the $128$ functions have $N_1$ even. These form the trivial
class and seven classes of support four, which are therefore the
inflated classes above, and the eight classes with $N_1$ odd have
support eight. By Lemma~\ref{lem:translate} and the absence of
self-twists, the translate rank of $\theta\cdot\chi_r$ is four times
the support, so these eight classes have rank $32$. They lie just
beyond the range of Theorem~\ref{thm:sixteen}, which is consistent
with that theorem. We have not determined which of these classes can
actually occur for automorphic $\pi$; already for $(\Z/2)^2$ this is the open
alternative of Theorem~\ref{thm:threefields}.

For abelian $C$ whose Sylow $2$-subgroup is cyclic, the theorem
replaces the coprimality in Theorem~\ref{thm:coprime} by the
condition that all $K_c$ give matches. For example, when $p$ is
odd, the $p+1$ subfields of degree $p$ of a
$(\Z/p)^2$-extension suffice. This special case can also be deduced
from Theorem~\ref{thm:towertest}. Take $A$ there to be one of the
subfields and apply the implication from its first to its second
criterion with $D$ each of the others; as $p$ is odd, $\mathcal D=\{\Pi\}$,
so the same $S(\Pi)$ serves for every $D$. A place of $S(\Pi)$ unramified
in the $(\Z/p)^2$-extension is not split in $A$, since at split places of
$A$ the polynomials agree, so it is inert in $A$, and it has residue
degree divisible by $p$ in every other subfield. Its Frobenius would
then lie outside every line, which is impossible. So $S(\Pi)$ consists
of finitely many ramified places, and the third criterion for the
trivial tower, which allows a sparse exceptional set, gives the match.

\subsection{A symmetric cube and the smallest auxiliary field}
\label{ssec:minimalA}
\sectionopening{In this subsection, we identify the smallest sufficient field as $A^{N_\theta}$ in Theorem~\ref{thm:minimalA} and relate the obstruction to the symmetric cube in Proposition~\ref{prop:cubetest}.}

The two inductions of Theorem~\ref{thm:induction} can be
verified separately once the abelian descent hypotheses hold.
We also show that any obstruction belongs to a uniquely
determined subfield, even when one varies the complex lift
of the projective field.

For a two-dimensional representation $V$ put
\[
           S(V)=\Sym^3(V)\otimes(\det V)^{-1}.
\]
A realization of a finite representation in this subsection
means a unitary cuspidal sum with the same good polynomials
almost everywhere, as in Proposition~\ref{prop:two}.

\begin{proposition}\label{prop:cubetest}
Suppose a solution $(\pi,\theta)$ of \eqref{eq:thetatwist}
exists as in Theorem~\ref{thm:abelian}. Write $V$ for the
representation of $G=r(G_F)$ given by $r$.
Then $r$ has a match if and only if $S(V)$ has a realization.
A realization of \emph{either} induction of
Lemma~\ref{lem:a5} also suffices.
\end{proposition}

\begin{proof}
At projective orders $1,2,3,5$ the trace of $S(V)$,
after dividing by the scalar in the normalization of
Lemma~\ref{lem:a5} at odd orders, is respectively
\[
                             4,\ 0,\ 1,\ -1 .
\]
Indeed for determinant one and trace $x$ the expression is
$x^3-2x$. At order three use $x=-1$ and at order five
$x^2+x-1=0$. The normalized squared norm is
$(16+20+24)/60=1$, so $S(V)$ is irreducible.
The same calculation gives
\[
  \langle \chi_{S(V)},\chi_{\Ind_J^G\eta}\rangle
       =(40+20)/60=1 .
\]
The four entries for the induced trace are $10,0,1,0$
by the fixed-coset computation in Lemma~\ref{lem:a5}.
The multiplicity in the other induction is again one by
that lemma and $\dim V=2$. All three representations
transform by the same scalar on the center $Z$ of $G$.

The symmetric cube transfer, twisted by the inverse central
character, gives a unitary cuspidal representation $S(\pi)$
on $\GL_4$. We verify the hypotheses of \cite[Theorem 6.1, pp.~870--871]{KS}:
$\pi$ has no nontrivial self-twist by the argument after
Theorem~\ref{thm:abelian}, which works also when the class is
trivial. A self-twist of the cuspidal $\operatorname{Ad}(\pi)$
would have order dividing three by central characters.
It would be a finite Galois character, trivial on the
projective kernel by Chebotarev since the adjoint trace
there equals three. Perfection of $A_5$ rules it out.
Unitarity follows also from the central character, given
by the good determinants. The good trace of $S(\pi)$ is
$\theta\,\chi_{S(V)}$ since scaling a matrix by $z$ scales
its normalized symmetric cube by $z$.

Let $D$ be any of the three finite representations considered
in the proposition. If $D$ has a realization, pair it with
$S(\pi)\otimes\bar\psi$ for every $\psi\in\widehat C$.
By the Rankin--Selberg computation of Proposition~\ref{prop:two}
each trace pairing has nonnegative integral mean. On the
finite group side $\chi_{S(V)}\overline{\chi_D}$ factors
through $A_5$ and has average one. The joint image on
$A_5\times C$ is the whole product, so these means are
\[
                 \widehat\theta(\psi)
               = |C|^{-1}\sum_{g\in C}\theta(g)\bar\psi(g).
\]
Their squared moduli sum to one. Thus $\theta$ is a
character and the match follows by Theorem~\ref{thm:abelian}.
Conversely a match for $r$ supplies $S(V)$ by the same
cuspidal transfer, with the full good multisets.
\end{proof}

For a finite abelian extension $A/F$ say that $A$ suffices
for $r$ if $r|_{G_K}$ has a match for every intermediate $K$
with $A/K$ cyclic. Write $P$ for the fixed field of the
projective kernel of $r$.

\begin{theorem}\label{thm:minimalA}
Suppose $A$ suffices for $r$ of projective image $A_5$.
Choose $(\pi,\theta)$ as in Theorem~\ref{thm:abelian}.
Put
\[
 N_\theta=\{h\in C:\theta(hg)=\theta(h)\theta(g)
                            \text{ for all }g\in C\},
             \qquad A_0=A^{N_\theta}.
\]
A finite abelian extension of $F$ suffices for $r$ if and
only if it contains $A_0$. The field $A_0$ is a $2$-extension,
trivial precisely when $r$ has a match. If it is nontrivial
its group is noncyclic.

This smallest field is the same for every two-dimensional
Artin representation with projective field $P$ for which
some finite abelian extension suffices. In particular, if
any such representation has a match over $F$, then $r$
has a match. In the nontrivial case of
Theorem~\ref{thm:threefields} we have $A_0=K$.
\end{theorem}

\begin{proof}
We first compare representations of the same projective
field. Use a common finite Galois quotient for all the
representations involved. The companion $V'$ of
Theorem~\ref{thm:induction} has the same determinant as
$V$, and eigenvalues $a^7/(ab)^3,b^7/(ab)^3$ at an element
with eigenvalues $a,b$ on $V$. Indeed the two power sums
of degrees one and two follow by applying the companion
trace formula at the element and its square. The projective
kernel is unchanged since the order of $a/b$ divides $30$.
Also $S(V')\simeq S(V)$ by the four normalized values above,
since the seventh power preserves the order of every
normalized odd-order lift.

Let $W$ be a second lift with this projective field.
The adjoint characters of $V$ and $V'$ on $A_5$ have
values $3,-1,0$ in orders $1,2,3$. At order five the
two distinct values $1+z+z^{-1}$ and $1+z^2+z^{-2}$
for a primitive fifth root $z$ are interchanged.
Indeed at an element whose two roots have ratio $z$
the trace is $1+z+z^{-1}$. There are two classes of five-cycles,
since there are $24$ such elements with centralizer of
order five, and the square exchanges the values.
Thus the adjoint character of $W$ agrees with that of
$V$ or $V'$, say of $V_0$. This adjoint is irreducible.
The two order-five values have sum one and product $-1$,
so its squared norm is $(9+15+12\cdot3)/60=1$.

The squared character norm of $W\otimes V_0^\vee$ is
therefore two, since both endomorphism characters are
one plus that adjoint character. It splits as two
distinct irreducibles. They cannot both be of dimension
two. Indeed the common projective kernel acts by scalars,
so a two-dimensional constituent would have projective
action factoring through $A_5$, necessarily faithful there
by simplicity and irreducibility. Lift two distinct
commuting involutions of $A_5$. Their commutator acts by
$-1_2$ on each of $W,V_0$ and on any such two-dimensional
constituent, by the eigenline exchange in
Lemma~\ref{lem:a5}. But it acts trivially on
$W\otimes V_0^\vee$. Hence one summand is a line, proving
$W\simeq V_0\otimes\lambda$ for a finite order character
$\lambda$. We have proved
\[
                         S(W)\simeq S(V)\otimes\lambda .
\]

Suppose $A'$ suffices for $W$ and write
$(\pi',\theta')$ for the corresponding solution. Pull the
two functions $\theta,\theta'$ back to $D=\Gal(AA'/F)$,
using the same notation. Pair $S(\pi')\otimes\bar\lambda$
with every twist $S(\pi)\otimes\psi$, $\psi\in\widehat D$.
Here $\lambda$ is viewed as a Hecke character by reciprocity.
The prime means are the Fourier coefficients of
$\theta'\bar\theta$ on $D$, since $|\chi_{S(V)}|^2$ has
mean one on $A_5$ and the joint image is $A_5\times D$.
As in Proposition~\ref{prop:cubetest} these coefficients
are nonnegative integers and their squared moduli sum to
one. Thus $\theta'\bar\theta$ is a character.

For any of the functions $\theta$, Fourier expansion shows
that
\[
    N_\theta=\bigcap_{\psi,\psi'\in\operatorname{supp}\widehat\theta}
                       \ker(\psi/\psi').
\]
In fact translating by $h$ multiplies each nonzero coefficient
by its character value at $h$. These multipliers coincide
exactly when translation scales the whole function by a
constant, necessarily $\theta(h)$ on evaluating at one.
Thus $N_\theta$ is a subgroup, unchanged on multiplying
by a character and carried to its inverse image under
inflation. Consequently the two subgroups obtained in $D$
above are equal. The two fixed fields $A^{N_\theta}$ and
$(A')^{N_{\theta'}}$ coincide inside $AA'$.

Finally $\theta|_{N_\theta}$ is a character and extends
to $C$ by adjoining generators and taking roots. Dividing
by the extension makes $\theta$ constant on cosets of
$N_\theta$, and twisting $\pi$ by the inverse extension
preserves \eqref{eq:thetatwist} with the new function.
It descends to a cyclically multiplicative function on
$C/N_\theta$ since it respects all integer powers.
Theorem~\ref{thm:abelian}(2) shows that $A_0$ suffices.
Inflating this solution shows the same for every finite
abelian extension containing $A_0$.

The comparison with $W=V$ shows that every sufficient
abelian extension contains $A_0$. Proposition~\ref{prop:Xstructure}
allows taking $\theta$ inflated from the Sylow $2$-subgroup,
so the odd part lies in $N_\theta$. A cyclic quotient would
make the descended function a character. Thus the smallest
field is either trivial, exactly in the match case, or has a
noncyclic $2$-group as Galois group. This also gives $A_0=K$
for a nontrivial obstruction with biquadratic $K$.
\end{proof}

\begin{corollary}\label{cor:cubesym}
With the hypotheses of Theorem~\ref{thm:minimalA}, every
automorphism of $F$ preserving the projective extension $P$
preserves $A_0$. In particular suppose the three quadratic
matches of Theorem~\ref{thm:threefields} are given. If such
an automorphism moves $K$, or if an abelian extension
not containing $K$ suffices for a lift of the same
projective field, then $r$ has a match.
\end{corollary}
\begin{proof}
Extend the automorphism to the algebraic closure. It carries
a solution over $A$ to one over the conjugate field for the
conjugated representation, whose projective field is $P$.
Indeed the induced isomorphism of adele groups transports the
cuspidal space by change of variables and permutes the local
unramified Hecke operators and Frobenius classes compatibly.
The construction of $N_\theta$ commutes with this transport.
Apply Theorem~\ref{thm:minimalA} to the two lifts.
\end{proof}

\subsection{Descent with a matched companion}
\label{ssec:compdescent}
\sectionopening{In this subsection, we use a match for $W$ over $F$ to descend a match for $V$ from $E$ when the two projective fields agree and $5\nmid[E:F]$ (Theorem~\ref{thm:compdescent}).}

The normalized symmetric cube also helps when there is
only one matching field, provided that a second lift is
known over the base field. Here we encounter an exception
at five, even for a cyclic step.

\begin{theorem}\label{thm:compdescent}
Let $V,W$ be two-dimensional Artin representations
over $F$ with the same $A_5$ projective field $P$.
Suppose $W$ has a match over $F$, and $V$ has a match
over a tower $E/F$ of cyclic prime-degree steps.
If $5\nmid[E:F]$ then $V$ has a match over $F$.

For a single cyclic quintic step, let $H=P^{A_4}$ be
a quintic field corresponding to a point stabilizer.
If $V$ has no match over $F$, then at some real
$\beta\in(1/2,1)$ we have
\[
              \ord_\beta\zeta_H\ge2,\qquad
              \ord_\beta\zeta_P\ge8 .
\]
\end{theorem}

Here $\beta$ may lie anywhere in $(1/2,1)$. Estimates
confined to an interval near one leave this obstruction
unresolved.

\begin{proof}
It suffices to treat one cyclic step of prime degree
$l$. Indeed $W$ has a match after base change to each
intermediate field in a tower. The projective image remains
$A_5$ at each step since a normal subgroup of index
dividing $l$ there must be the whole group. The two
projective kernels still agree, and all the lifted matches
are cuspidal by the exclusion of pairs at the beginning of
Section~\ref{sec:vary}.

The proof of Theorem~\ref{thm:minimalA} allows multiplication
of $W$ by a finite character to make it isomorphic to $V$
or its companion. A match is preserved under this adjustment
by twisting and reciprocity. The former possibility finishes
the proof, so assume the latter and let $\sigma$ match $W$.
In particular $S(V)\simeq S(W)$ and $\det V=\det W$.

Take a unitary cuspidal descent $\pi$ of the match
for $V$ over $E$ as in Theorem~\ref{thm:coprime}.
Its central character has finite order. At a good place
of residue degree $f$ in $E$ its pair of roots agrees
with that of $V$ after taking $f$th powers by
\cite[Ch.~2, pp.~9--10 and 13]{BC}. Thus all good
roots of $\pi$ have modulus one.

We prove cuspidality of $S(\pi)$. The trace of $\pi$ has
mean square one, and over the split primes alone, counted
over $F$ with the same normalization, it contributes $1/l$.
Indeed at these primes it agrees with the trace of $V$.
The squared modulus factors through $A_5$ with mean one,
and $P,E$ are disjoint by perfection. If $\pi$ had a
nontrivial self-twist, the character would be quadratic.
On split primes with trivial projective Frobenius the
trace is nonzero, so Chebotarev makes this character trivial
on $G_{PE}$.

By perfection again it factors through
$\Gal(E/F)$, and then it forces the trace to vanish on
all nonsplit good primes, contradicting the mean square.
Thus $\operatorname{Ad}(\pi)$ is cuspidal. The same
argument works for the adjoint, using its irreducible
finite comparison character at split primes and its
nonzero trace three on the projective kernel. In this case
a self-twist has order dividing three. This proves the
claimed cuspidality by \cite[pp.~870--871, Theorem 6.1
and the preceding criterion]{KS}. For $S(\sigma)$ use the
same criteria as in Proposition~\ref{prop:cubetest}.

Pair $S(\pi)$ against all $S(\sigma)\otimes\psi$ with
$\psi\in\widehat{\Gal(E/F)}$. By the Rankin--Selberg
calculation of Proposition~\ref{prop:two} these means are
zero or one. Their sum is one. Indeed the sum picks out the
split primes with weight $l$, and there the product of
traces with the second conjugated is $|\chi_{S(V)}|^2$,
of mean one on the independent projective factor.
Consequently $S(\pi)\simeq S(\sigma)\otimes\psi$ for one
of these characters. Twist $\pi$ by $\bar\psi$, preserving
its lift and making the normalized cubes equal.

The quotient of $\omega_\pi$ by $\det V$ is trivial on
$G_E$ by the lifted match. At a prime with scalar
Frobenius on $V$, equality of cubes forces equality of
the two pairs themselves. Indeed the four eigenvalues
of the normalized symmetric cube are
\begin{equation}\label{eq:cubepair}
                 b z^2,\ b z,\ b,\ b z^{-1}
        \quad\text{for an original pair } b z,b .
\end{equation}
They include the original two and here all four are
equal. Thus the quotient character is trivial on $G_P$,
and so is trivial by perfection. This also verifies the
determinant assertion independently of any ambiguity in
ordering the roots.

Take $bz,b$ from $V$, so that $z$ has order $1,2,3$ or
$5$. The pair from $\pi$ must occur among \eqref{eq:cubepair}
and have product $b^2z$. Its only possible alternatives
are the original pair and the complementary pair
$bz^2,bz^{-1}$, as is seen by matching each chosen entry
with its forced partner.

At orders one and two the complement gives the same
multiset. At order three it is scalar and would have a
scalar cube, which \eqref{eq:cubepair} is not. At order
five the complement is precisely the pair of $W$ by the
companion formula. Its $f$th powers differ from the
original ones unless $5\mid f$, since exponentiation by
$f$ otherwise permutes the five distinct powers of $z$.
This proves descent for $l\ne5$.

Suppose now $l=5$ and there is no match over $F$.
Write $\mathcal S$ for the primes, outside a fixed finite
set of exceptions, where the complementary pair occurs
and differs. Every such prime is inert in $E$, of
projective order five. Consider the representation
$Y=V\otimes W^\vee$. Its character on the projective
quotient has values $4,0,1,-1$ respectively, by the trace
formulas at the four orders, including $a a'=-1$ at five.
This is the permutation representation on five letters
minus the trivial representation, by counting fixed
letters. For a generator $\psi$ of the character group
of $E/F$ put
\[
 Q_i(s)=L^S(s,(\pi\otimes\psi^i)\times\widetilde\sigma),
 \qquad Y_i(s)=L^S(s,Y\otimes\psi^i),\quad i\in\Z/5.
\]
The superscript $S$ omits the finite exceptional set and
the archimedean factors. We only need meromorphy of $Y_i$,
which follows at once by writing it as the quotient of
the Hecke functions for $\psi^i$ pulled back to $H$ and
for $\psi^i$ over $F$, by the induced factor calculation
in Theorem~\ref{thm:zeros}.

The functions $Q_i$ have no pole on the open real
interval $(0,1)$ and are regular and nonzero at one, by
\cite[p.~1, Theorem 3.1, \S3.2]{Thorner}. For the comparison
at one, the cusps already differ over $E$, by different
traces on projective five-cycles and Chebotarev.
Omitted local factors are regular and nonzero at one,
and their removal cannot create poles on $(0,1)$.
Also $Y_0=\zeta_H^S/\zeta_F^S$ is regular and nonzero at
one by the simple poles.

Use $D_L=-L'/L$ and put $B_i=D_{Q_i}-D_{Y_i}$. At
$v\in\mathcal S$, $5\nmid j$, let $a_{v,j}$ be the
normalized trace on $W$ at $\Frob_v^j$, one of the two
real roots of $a^2+a-1=0$. Then for $\Re s>1$
\begin{equation}\label{eq:swappositive}
 B_i(s)=\sum_{v\in\mathcal S}\ \sum_{5\nmid j,\ j>0}
   \frac{\psi(\Frob_v)^{ij}(2-a_{v,j})\log q_v}{q_v^{js}} .
\end{equation}
Indeed the coefficient before the twist is the difference
$a_{v,j}^2-(-1)=2-a_{v,j}$ since the unit scalar cancels.
At multiples of five the pairs agree after powering, and
elsewhere they agree already at the first power.

For $i=0$ the coefficients on this set are positive with
$2-a_{v,j}$ bounded away from zero. Let $\beta$ be the
abscissa of convergence. If $\beta\le1/2$, evaluation at
$1/2+\lambda$ gives $O(1/\lambda)$ as $\lambda\downarrow0$
since the logarithmic derivatives have at most simple poles.

The first powers would give \eqref{eq:weighted} since the
trace differences are bounded and supported here up to
finitely many primes. Theorem~\ref{thm:cyclic} and the
determinant identity would give the excluded match.
Thus $\beta>1/2$. The positive-series Taylor argument in
Proposition~\ref{prop:realzeros} forces a pole at $\beta$.
We have $\beta\le1$ by absolute convergence, and equality
is impossible by regularity there.

Set $r_i=\ord_\beta Y_i-\ord_\beta Q_i$, the integer
residue of $B_i$. We have $r_0>0$ by positivity. Also
$r_i=r_{-i}$ by complex conjugation in
\eqref{eq:swappositive}, and $\sum_i r_i=0$ since the
sum of the five series vanishes by orthogonality, using
inertness and $5\nmid j$. Thus $r_0$ is even. In
particular $\ord_\beta Y_0\ge2$, and $\zeta_H$ has a
zero of order at least two. Here and below the omitted
factors of finite representations are regular and nonzero
at positive real arguments by their unit roots.

For the last assertion let $D_5$ be the order-ten
normalizer of a subgroup of order five in $A_5$,
$\epsilon_5$ its nontrivial quadratic character,
and $\xi_3$ a nonidentity character of $A_4$ trivial on
its normal four-group. The regular character of $A_5$
equals the character of
\[
       \mathbf1\oplus 4Y\oplus
         3\Ind_{D_5}^{A_5}\epsilon_5
            \oplus5\Ind_{A_4}^{A_5}\xi_3 .
\]

Indeed the two induced characters have values
$(6,-2,0,1)$ and $(5,1,-1,0)$ in the same order as before.
For the first, each involution belongs to two normalizers
by counting the $6\cdot5$ incidences among $15$
involutions, and each five-cycle to just one. For the
second use the five letters. At a three-cycle the two
fixed letters contribute inverse nontrivial cube roots
since swapping the fixed letters and interchanging two
of the moving letters is an even permutation conjugating
the cycle to its inverse. All other entries follow
directly from fixed letters and the kernel of $\xi_3$.
The induced terms give Hecke functions holomorphic at
$\beta$ by the induction identity. The regular term gives
$\zeta_P$ by the same identity, proving
$\ord_\beta\zeta_P\ge4\ord_\beta Y_0\ge8$.
\end{proof}

At the exceptional point in this argument the primes in
$\mathcal S$ cannot be confined to a proper subset of
the four nonidentity Frobenius classes in $E/F$, even
after neglecting sets of zero weight at $\beta$. Indeed
for $\zeta=e^{2\pi i/5}$ and $j=1,\ldots,4$ we have
\[
 \lim_{\lambda\downarrow0}\lambda
   \sum_{\substack{v\in\mathcal S\\\psi(\Frob_v)=\zeta^j}}
       \frac{(2-a_{v,1})\log q_v}{q_v^{\beta+\lambda}}
       =\frac15\sum_{i=0}^4 r_i\zeta^{-ij}>0 .
\]
Fourier inversion gives the equality since the higher
powers converge at $\beta>1/2$. The limits are nonnegative.
If one vanished, the corresponding rational polynomial
$\sum_i r_i X^i$ would be a multiple of
$1+X+\cdots+X^4$, irreducible by Eisenstein at five after
translation by one. Since the coefficients sum to zero
this would contradict $r_0>0$.

\subsection{A quadratic symmetry and Asai factors}
\label{ssec:asaisym}
\sectionopening{In this subsection, we use Asai factors under a quadratic symmetry $F/k$. Under the hypotheses of Theorem~\ref{thm:asaisym} the biquadratic obstruction requires $K/k$ to be abelian.}

In the quadratic case one can examine the action on the
smallest field itself. This excludes a nonabelian possibility
that the invariance of the field alone would allow.

\begin{theorem}\label{thm:asaisym}
Suppose $F/k$ is quadratic and the $A_5$ projective field
$P$ of $r$ is Galois over $k$. If $r$ has matches over all
three quadratic subfields of a biquadratic $K/F$, then
\[
       K/k\ \text{is not an abelian extension}
             \quad\Longrightarrow\quad r\ \text{has a match over }F .
\]
In particular no extra descent assumption is needed over $k$.

More generally keep $F/k$ quadratic and $P/k$ Galois and
take the hypotheses of
Theorem~\ref{thm:minimalA} and put
$C_0=\Gal(A_0/F)$, $D=\Gal(A_0/k)$.
Use a sign representative $\theta$ of the obstruction on
$C_0$ with the corresponding twist of $\pi$. For
$\sigma\in D\setminus C_0$ put $s=\sigma^2$ and write
$\alpha$ for conjugation by $\sigma$ on $C_0$. Then
\begin{equation}\label{eq:asaiword}
         \theta(b\,\alpha(b)s)=
            \theta(s)\theta(b)\theta(\alpha(b))
                    \qquad (b\in C_0).
\end{equation}
\end{theorem}

\begin{proof}
Theorem~\ref{thm:minimalA} and Corollary~\ref{cor:cubesym}
give normality of $A_0$ over $k$ and a solution over $A_0$.
Use Proposition~\ref{prop:Xstructure} for the signs.
The proof of Theorem~\ref{thm:minimalA}, applied to the
conjugate solution, shows that
$\lambda(b)=\theta(b)\theta(\alpha(b))$ is a character of
$C_0$. It is invariant under $\alpha$ and $\lambda(s)=1$.
It therefore extends to a character of $D$ by
$\lambda(\sigma)=1$, since these are precisely the
conjugation and square relations needed to multiply the
two cosets.

Write $U=S(r)$ and choose a lift $\gamma\in G_k$ of
$\sigma$. Put $U^\gamma(h)=U(\gamma h\gamma^{-1})$
for $h\in G_F$. Since $P$ is normal over $k$, the comparison
of projective lifts above gives
$U^\gamma\simeq U\otimes\nu$ for a finite order character
$\nu$. Also $U^\vee\simeq U\otimes(\det r)^{-1}$ by
the alternating pairing in dimension two. Hence
$U^\gamma\simeq U^\vee\otimes\nu'$ for a character $\nu'$.
Neither $U$ nor its restriction to $G_{A_0}$ admits a
nontrivial linear self-twist. Indeed any such character
would be trivial on the projective kernel of $r$, where
the trace is nonzero, and the projective images in both
cases are $A_5$. Both representations are irreducible by
the character norm calculation of
Proposition~\ref{prop:cubetest}.

On the tensor square of the space of $U$, define a
representation $R_0$ of $G_k$ by
\[
 R_0(h)=U(h)\otimes U^\gamma(h)\quad(h\in G_F),
 \qquad R_0(\gamma)=(1\otimes U(\gamma^2))\,\iota ,
\]
where $\iota$ interchanges the factors. Squaring and
conjugating the first formula verify the two coset relations.
This representation has finite image. By Schur's lemma and
the absence of self-twists, $R_0|_{G_F}$ contains just one
line affording a character, namely $\nu'$ with multiplicity
one. The line is preserved by $G_k$ since $G_F$ is normal.
Call its character $\xi_0$ and put
$R=R_0\otimes\xi_0^{-1}$. The $G_{A_0}$-invariants of $R$
are exactly this line, again by Schur's lemma. Thus
\begin{equation}\label{eq:asaifibre}
     \text{the mean of $\chi_R$ on each fibre over $D$ is one}.
\end{equation}
Indeed work in a common finite quotient and average over
the kernel of the map onto $D$ to project onto the
invariant line, on which $G_k$ acts trivially.

We use meromorphy at $1$ of the partial Asai $L$-function
of the cuspidal $S(\pi)$ over $F$ with the character
$(\xi_0\lambda)^{-1}$ over $k$ viewed by reciprocity. More
precisely, for $\operatorname{Res}_{F/k}\GL_4$ use the
representation of the dual group acting by tensor product,
with the nonidentity element of $\Gal(F/k)$ acting by
$\iota$. This is the plus choice. For the partial unramified
Euler product see \cite[pp.~3--4, Definitions 2.1, 2.4 and
Theorem 5.1(3), pp.~27--28]{FL}. Before twisting,
the unitary cuspidal representation has central character
of finite order. The twist used below is trivial on the
positive real scalars, so this gives a discrete representation
in the convention there. Enlarging a finite set of omitted
primes preserves meromorphy.

Here is a verification of the twist convention in this
application. A finite order character of the idele class
group of $k$ extends to a unitary character of the idele
class group of $F$. In fact the norm-one subgroup for
$k$ embeds as a closed subgroup $H$ of the norm-one group
$G$ for $F$. Both are compact by
\cite[Ch.~V, 4.4 and pp.~171--172]{CFT}. Injectivity
follows since an idele of $k$ principal over $F$ is
generated by an element fixed by the Galois involution.
The norm is squared under the embedding.

Continuous characters separate points in $G$. To see this,
pass to the quotient by the image of a sufficiently small
open subgroup of the finite units, avoiding a prescribed
nonidentity point. These images are compact and shrink to
one by continuity. In that quotient the image of the
connected norm-one infinite group is a torus of finite
index. Indeed the ideal classes, residue units and real
signs leave only finitely many cosets. The infinite group
has logarithmic real coordinates and compact circles.
The projected units with prescribed congruences and
positive signs form a full logarithmic lattice by
\cite[Theorem 5.9]{ANT}, since their index in the units is
finite.

On passing to the universal real cover the inverse image
of these units is a full lattice. Its projection to the
logarithmic space is a full lattice and its kernel in the
angle space contains the full lattice of periods with
finite index, the extra elements coming from roots of unity.
This proves the torus assertion. Characters of a torus
separate points by taking the coordinates in a lattice
basis, and they extend across the finite index by adjoining
generators and taking roots. Points outside the torus are
separated from one by characters of the finite quotient.

Now let $\xi$ be the character to be extended on $H$.
Take a relative neighbourhood of one on which
$\Re\xi>1/2$. Compactness of its complement and separation
give a finite product $B=\prod (1+\Re\chi)/2$, over
characters of $G$, with $0\le B\le\delta<1$ on the
complement. For $m$ large the real part of
$\int_H B^m\bar\xi$ is positive. Indeed $B>(1+\delta)/2$
on a smaller neighbourhood of positive Haar measure.
Expanding the product and using orthogonality gives a
character restricting to $\xi$. Extend it trivially on
the one-parameter group of positive real scalars at
infinity. This works on the full idele class groups
since the initial finite order character is trivial on
that group.

Twist $S(\pi)$ by such an extension of $(\xi_0\lambda)^{-1}$
before taking the Asai product. At a split place the two
parameters are tensored and the two scalar twists multiply.
At an unramified inert place the parameter for the Asai
factor is represented by $(1\otimes M)\iota$, where $M$
is the parameter upstairs. Indeed a pair of matrices in
the nonidentity coset can be conjugated to such a pair
with first entry one, and squaring gives the parameter
at the place upstairs in each coordinate. Thus the scalar twist there is the value of the extension
on the same local uniformizer. In both cases the resulting
twist is exactly the prescribed character downstairs.

Away from a finite set let $g$ be a Frobenius element over
$k$. The trace giving the first term of the logarithm
of the twisted Asai factor is, by \eqref{eq:thetatwist},
\[
 \chi_R(g)
   \begin{cases}
      1,&g\mapsto b\in C_0,\\
      \theta(b\alpha(b)s)\lambda(b)^{-1},
                             &g\mapsto b\sigma,\quad b\in C_0 .
   \end{cases}
\]
For the first line the two primes upstairs give the product
$\theta(b)\theta(\alpha(b))$. For the second line use
$\operatorname{tr}((A\otimes B)\iota)=\operatorname{tr}(AB)$
on matrix units. It gives $\chi_{R_0}(g)=\operatorname{tr}
U(g^2)$ for $g\notin G_F$, by writing $g=h\gamma$.
All roots have modulus one, as is seen by squaring in the
inert case. Higher powers contribute a bounded term at one.

By Chebotarev and \eqref{eq:asaifibre}, the logarithm of
the modulus of the product at real $u>1$, divided by
$\log(1/(u-1))$, tends as $u\downarrow1$ to
\[
         \frac12+\frac1{2|C_0|}
            \sum_{b\in C_0}\theta(b\alpha(b)s)\lambda(b)^{-1}.
\]
Meromorphy forces this to be an integer. Thus the signs
are all equal, necessarily to $\theta(s)$ by taking
$b=1$. This proves \eqref{eq:asaiword}.

In the biquadratic case without a match, $A_0=K$ and
we can take $\theta=-1$ off the identity by
Theorem~\ref{thm:threefields}. If $D$ were nonabelian,
$\alpha$ would exchange two of the three nonidentity
elements, fixing the third, say $d$. Then $\lambda=1$,
$s\in\{1,d\}$ and $b\alpha(b)$ takes both values $1,d$.
This contradicts \eqref{eq:asaiword}.
\end{proof}

\subsection{The abelian obstruction for forms}
\label{ssec:projextend}
\sectionopening{In this subsection, we study the obstruction starting with a cusp form (Proposition~\ref{prop:projextend}). We also treat nilpotent extensions in Theorem~\ref{thm:nilpotent} and identify local parameters in Proposition~\ref{prop:localabelian}.}

The same structure governs descent in the direction from forms.
We first record an extension lemma for finite groups.

\begin{lemma}\label{lem:extend}
Let $\Gamma$ be a finite group with normal subgroup $N$ such that
$\Gamma/N$ is abelian with cyclic Sylow $2$-subgroup. Let $\rho$ be
an irreducible two-dimensional representation of $N$ isomorphic to
all its $\Gamma$-conjugates, and suppose $\det\rho$ is the restriction
of a character $\lambda$ of $\Gamma$. Then $\rho$ extends to a
representation of $\Gamma$.
\end{lemma}

\begin{proof}
Write $Q=\Gamma/N$ and choose coset representatives $g_x$, $x\in Q$,
with $g_1=1$. By invariance and Schur's lemma there is an invertible
$T_x$, unique up to a scalar, with
$\rho(g_xhg_x^{-1})=T_x\rho(h)T_x^{-1}$ for $h\in N$. Rescale it so
that $\det T_x=\lambda(g_x)$, and put $T_1=1$. Define
$T(g_xh)=T_x\rho(h)$. Then $T(gh)=T(g)\rho(h)$ and
$T(hg)=\rho(h)T(g)$ for $h\in N$, the second by the intertwining
property. Hence $T(g)T(g')T(gg')^{-1}$ commutes with $\rho(N)$ and is
a scalar $\alpha(x,x')$ depending only on the cosets. Associativity
makes $\alpha$ a $2$-cocycle on $Q$ with values in $\C^\times$ and
trivial action. Moreover $\det T(g)=\lambda(g)$ for all $g$, so
taking determinants gives $\alpha^2=1$.

Thus the class of $\alpha$ in $H^2(Q,\C^\times)$ is killed by $2$.
Its restriction to the Sylow $2$-subgroup $Q_2$ vanishes. Indeed
$Q_2$ is cyclic, so $H^2(Q_2,\C^\times)$ is isomorphic to
$\C^\times/(\C^\times)^{|Q_2|}=1$
\cite[Ch.~II, Proposition 3.4, p.~81]{CFT}. Restriction to $Q_2$ is
injective on the $2$-primary part
\cite[Ch.~II, Corollary 1.33, p.~71]{CFT}. Hence
$\alpha(x,x')=\beta(x)\beta(x')\beta(xx')^{-1}$ for some
$\beta:Q\to\C^\times$, and $\beta(1)=\alpha(1,1)=1$. The map
$g\mapsto\beta(gN)^{-1}T(g)$ is then a homomorphism extending
$\rho$, since $T(h)=\rho(h)$ for $h\in N$.
\end{proof}

\begin{corollary}\label{cor:abelianforward}
Let $\pi$ be unitary cuspidal over $F$ and $A/F$ finite abelian
with group $C$. Suppose that for every $c\in C$ the base change of
$\pi$ to $K_c$ has a match $\rho_c$. Then the restrictions of the
$\rho_c$ to $G_A$ are all isomorphic, to $\rho_A$ say. Suppose that
$\rho_A$ has nonsolvable image. Then $\rho_A$ extends to a representation $r$ of
$G_F$: directly when the Sylow $2$-subgroup of $C$ is
cyclic, in particular when $[A:F]$ is odd, and in general by
Proposition~\ref{prop:projextend}(6) below. That proof uses the preliminary
properties of $\rho_A$ and $\omega'$ established here before the extension
step and is independent of the existence of $r$. Moreover $r$ has projective image $A_5$ and
$(\pi,\theta)$ satisfies \eqref{eq:thetatwist} for a
$\theta\in\Theta(C)$. Hence $\pi$ has a match over $F$ if and only if
the class of $\theta$ in $X(C)$ is trivial. In particular $\pi$ has
a match whenever the Sylow $2$-subgroup of $C$ is cyclic.
\end{corollary}

\begin{proof}
Base change of a match is a match, so all $\rho_c$ restrict to the
match of the base change to $A$. This base change is cuspidal by
the hypothesis for $c=1$, since $\rho_A$ has nonsolvable image and is therefore irreducible, whereas
a pair would have the wrong second moment by Lemma~\ref{lem:means}.
This match is unique up to
isomorphism by Chebotarev, which defines $\rho_A$. It is invariant
under conjugation by $G_F$, since the base change to $A$ is invariant
and the good polynomials determine the representation. Its projective
image is nonsolvable and finite, hence $A_5$ by
Lemma~\ref{lem:classification}.

Without any assumption on $C$, let $\omega'$ be the character of
$G_F$ corresponding to $\omega_\pi$, which has finite order because
$\omega_\pi\circ N_{A/F}$, the central character of the base change,
corresponds to $\det\rho_A$ and so has finite order, while
$\omega_\pi^{[A:F]}$ is its restriction to the ideles of $F$. Its
restriction to $G_A$ corresponds to the norm pullback
\cite[Ch.~V, \S4 and Theorems 5.3, 5.5]{CFT}, which is the central
character of the base change to $A$, so $\omega'|_{G_A}=\det\rho_A$.
For the existence of $r$ when the Sylow $2$-subgroup is cyclic, let
$N_1=\ker\rho_A\cap\ker\omega'$,
normal in $G_F$ and contained in $G_A$. Apply
Lemma~\ref{lem:extend} to $\Gamma=G_F/N_1$ and $N=G_A/N_1$, with
$\Gamma/N\simeq C$, $\rho=\rho_A$ and $\lambda=\omega'$. Inflating
gives $r$.

The projective image of $r$ contains that of $\rho_A$ as a normal
subgroup. A finite subgroup of $\mathrm{PGL}_2(\C)$ containing $A_5$
is nonsolvable, hence is $A_5$ by the same lemma. Both $\rho_c$ and
$r|_{G_{K_c}}$ extend the irreducible $\rho_A$. The space
$\operatorname{Hom}_{G_A}(r|_{G_{K_c}},\rho_c)$ is a line by Schur's
lemma, and $G_{K_c}$ acts on it through $G_{K_c}/G_A$ by a character
$\phi_c$ of $\langle c\rangle$. A nonzero element then intertwines
$r|_{G_{K_c}}\otimes\phi_c$ with $\rho_c$. Thus the base change of
$\pi$ to $K_c$ is a match for $r|_{G_{K_c}}\otimes\phi_c$.

Now $\phi_c$ is unique since $r|_{G_{K_c}}$ has no self-twist, and
restricting to $K_{c^j}$ gives $\phi_{c^j}=\phi_c|_{\langle c^j\rangle}$.
The calculation at the end of the construction in the proof of
Theorem~\ref{thm:abelian} applies verbatim with
$\theta(c)=\phi_c(c)$. It gives \eqref{eq:thetatwist} for the given
$\pi$, and the second part of that proof gives $\theta^2\in\widehat C$.
The remaining assertions are Theorem~\ref{thm:abelian}(3),(4),
once one notes that they concern $\pi$ and not only $r$. If $r_1$ is
any match of $\pi$ over $F$, then $r_1|_{G_A}\simeq\rho_A\simeq
r|_{G_A}$ by Chebotarev. This is irreducible, so as above
$r_1\simeq r\otimes\chi$ for a character $\chi$ of $C$, and
$\pi\otimes\chi^{-1}$ matches $r$. Conversely, if $\sigma$ matches $r$, then $(\sigma,1)$ solves
\eqref{eq:thetatwist}, so by Theorem~\ref{thm:abelian}(3) the class
of $\theta$ is trivial, $\theta$ is a character of $C$, and $\pi$
matches $r\otimes\theta$. So $\pi$ has a match if and only if $r$ has
one.
\end{proof}

If instead $\rho_A$ has solvable image, $\pi$ has a match without
further hypotheses. Here $\rho_A$ may be reducible, and the
hypothesis means only that the base changes of $\pi$ and $\rho_c$
have the same good polynomials almost everywhere. Let $E$ be the field cut out by $\rho_A$. It is
Galois over $F$ by invariance and solvable over $F$, being an
extension of $A$ with solvable group. At good places of $F$ split
completely in $E$, $\pi_v$ is a local component of the base change
to $A$ at a split place, so $b_v=2$. Hence $B_E(\pi)=2$, and
Theorem~\ref{thm:split} gives a match.

For noncyclic Sylow $2$-subgroups Lemma~\ref{lem:extend} does not
apply. The projective representation always extends, however, and the
remaining question concerns a single character.

\begin{proposition}\label{prop:projextend}
Let $\pi$ be unitary cuspidal over $F$ and $A/F$ finite abelian with
group $C$. Suppose that the base change of $\pi$ to every $K_c$ has a
match $\rho_c$, and that their common restriction $\rho_A$ to $G_A$, as
in Corollary~\ref{cor:abelianforward}, has nonsolvable image. No
extension of $\rho_A$ to $G_F$ is assumed. Write $\overline\rho_A$ for
the projectivization of $\rho_A$.
\begin{enumerate}
\item There is a unique homomorphism $\phi:G_F\to\mathrm{PGL}_2(\C)$
extending $\overline\rho_A$. It factors through a finite quotient and
its image is that of $\overline\rho_A$, isomorphic to $A_5$.
\item There is a representation $r'$ of $G_F$ with finite image and
projectivization $\phi$. For each such $r'$ there is a unique
character $\chi$ of $G_A$ with $\rho_A\simeq r'|_{G_A}\otimes\chi$.
It has finite order and is invariant under conjugation by $G_F$.
\item The representation $\rho_A$ extends to $G_F$ if and only if
$\chi$ is the restriction of a character of $G_F$. Whether this
holds does not depend on $r'$, and $\chi^2$ is always such a
restriction.
\item For every $c\in C$ the representation $r'|_{G_{K_c}}$ has a
match, namely the base change of $\pi$ to $K_c$ twisted by
$\chi_c^{-1}$ for a character $\chi_c$ of $G_{K_c}$ restricting to
$\chi$. Hence Theorem~\ref{thm:abelian} applies to $r'$ and gives
$(\pi',\theta')$ satisfying \eqref{eq:thetatwist} for $r'$, and the
base change of $\pi'$ to $A$ is that of $\pi$ twisted by $\chi^{-1}$.
\item The form $\pi$ has a match over $F$ if and only if $\chi$
extends to a character $\psi$ of $G_F$ and the class in $X(C)$ attached
by Corollary~\ref{cor:abelianforward} to $r=r'\otimes\psi$ is trivial.
\item In fact $\chi$ always extends to a character of $G_F$. Hence
$\rho_A$ extends to $G_F$, giving the existence assertion for $r$ in
Corollary~\ref{cor:abelianforward}.
\end{enumerate}
\end{proposition}

\begin{proof}
As noted before Theorem~\ref{thm:threefields}, a representation with
projective image $A_5$ has no nontrivial linear self-twist: such a
character is trivial on the preimage of the scalars, where the traces
are nonzero, so it factors through the perfect group $A_5$. This applies
to $\rho_A$ and to the restrictions of $\rho_A$ and $r'$ below.

For (1), let $g\in G_F$. The conjugate $h\mapsto\rho_A(ghg^{-1})$ is
isomorphic to $\rho_A$ by invariance, so there is $T_g\in\GL_2(\C)$ with
$T_g\rho_A(h)T_g^{-1}=\rho_A(ghg^{-1})$ for $h\in G_A$. By Schur's lemma
$T_g$ is unique up to a scalar. The product $T_gT_{g'}$ satisfies the
condition for $gg'$, and for $h\in G_A$ one may take $T_h=\rho_A(h)$.
So the class $\phi(g)$ of $T_g$ is a homomorphism extending
$\overline\rho_A$.

The kernel $N_0$ of $\rho_A$ is normal in $G_F$ by
invariance and open, and $\phi$ is trivial on it. So $\phi$ factors
through the finite group $G_F/N_0$. Its image is a finite subgroup of
$\mathrm{PGL}_2(\C)$ containing the image of
$\overline\rho_A$, since $\phi$ extends $\overline\rho_A$; the latter is $A_5$ as in the
proof of Corollary~\ref{cor:abelianforward}. So the image of $\phi$ is
nonsolvable, hence $A_5$ by Lemma~\ref{lem:classification}, and the two
images coincide. If
$\phi'$ is another extension, then for $g\in G_F$ the element
$\phi'(g)\phi(g)^{-1}$ centralizes the image of $\overline\rho_A$.
Lifting it to $Z\in\GL_2(\C)$ gives $Z\rho_A(h)Z^{-1}=\eta(h)\rho_A(h)$
for a character $\eta$ of $G_A$. So $\eta$ is a self-twist and is
trivial. Then $Z$ commutes with the irreducible $\rho_A$ and is scalar.
This proves uniqueness. The same argument shows that an extension of
$\overline\rho_A$ to any intermediate group $G_A\subseteq H\subseteq G_F$
is the restriction of $\phi$.

For (2), recall that $F$ is a number field. Tate's theorem
$H^2(G_F,\Q/\Z)=0$ implies $H^2(G_F,\C^\times)=0$ with $\C^\times$
discrete, since $\C^\times$ is the product of the roots of unity and a
uniquely divisible group, so every continuous projective representation
of $G_F$ into $\mathrm{PGL}_2(\C)$ lifts to $\GL_2(\C)$ \cite[\S1.1, p.~1 and Theorem 2.1.1,
p.~15]{Patrikis}. Let $r'$ be such a lift of $\phi$. Its image is
finite, because a neighbourhood of the identity in $\GL_2(\C)$ contains
no nontrivial subgroup, so $r'$ factors through a finite quotient. On
$G_A$ both $\rho_A$ and $r'$ lift $\overline\rho_A$, so after
conjugating $r'$ we have $\rho_A(h)=\chi(h)r'(h)$ for a scalar $\chi(h)$. Since scalars are
central, $\chi$ is a character, of finite order since both images are
finite. It is unique since $r'|_{G_A}$ has no self-twist. For $g\in
G_F$ the conjugates of $\rho_A$ and $r'|_{G_A}$ by $g$ are isomorphic
to $\rho_A$ and $r'|_{G_A}$, the latter by $r'(g)$. So $\rho_A\simeq
r'|_{G_A}\otimes\chi^g$ as well, and uniqueness gives $\chi^g=\chi$.

For (3), if $\chi=\psi|_{G_A}$ then $r'\otimes\psi$ extends $\rho_A$.
Conversely let $r$ extend $\rho_A$. The projectivization of $r$ extends
$\overline\rho_A$ and so equals $\phi$ by (1). Hence
$r(g)=\psi(g)r'(g)$ for a character $\psi$ of $G_F$, by the same
argument as for $\chi$, and restricting to $G_A$ gives $\chi=\psi|_{G_A}$.
Another lift of $\phi$ is $r'\otimes\psi'$ for a character $\psi'$ of
$G_F$, and it replaces $\chi$ by $\chi\psi'^{-1}|_{G_A}$. Finally let
$\omega'$ be the character of $G_F$ in the proof of
Corollary~\ref{cor:abelianforward}, with $\omega'|_{G_A}=\det\rho_A$.
It is defined there without any assumption on $C$.
Taking determinants, $\chi^2=(\omega'/\det r')|_{G_A}$.

For (4), the projectivization of $\rho_c$ extends $\overline\rho_A$ to
$G_{K_c}$, so it is $\phi|_{G_{K_c}}$ by (1). As in (2),
after conjugating $\rho_c$ so that it restricts to $\rho_A$ literally,
$\rho_c\simeq r'|_{G_{K_c}}\otimes\chi_c$ for a character $\chi_c$ of
$G_{K_c}$ of finite order, which restricts to $\chi$ by uniqueness in
(2). Twisting the base change of $\pi$ to $K_c$, whose match is
$\rho_c$, by the Hecke character corresponding to $\chi_c^{-1}$ gives a
match for $r'|_{G_{K_c}}$. The projective image of $r'$ is $A_5$ by (1), so
Theorem~\ref{thm:abelian}(1) applies. The base change of $\pi'$ to $A$
matches $r'|_{G_A}\simeq\rho_A\otimes\chi^{-1}$. Indeed at a good place
of $A$ of residue degree $f$ over $v$, with $c=q(\Frob_v)$, the scalar
is $\theta'(c)^f=\theta'(c^f)=\theta'(1)=1$ by cyclic multiplicativity,
since $c^f=1$. So does the base change of $\pi$ twisted by
$\chi^{-1}$, and strong multiplicity one identifies them.

For (5), a match $r$ of $\pi$ over $F$ restricts on $G_A$ to a
representation with the same good polynomials as $\rho_A$, hence to
$\rho_A$ by Chebotarev. So $\rho_A$ extends and $\chi$ extends to some
$\psi_0$ by (3), and by the proof of (3) $r\simeq r'\otimes\psi_0$. The
pair $(\pi,1)$ satisfies \eqref{eq:thetatwist} for $r$, so the class
attached to $r'\otimes\psi_0$ is trivial. Conversely if $\chi=\psi|_{G_A}$ then $r=r'\otimes\psi$
extends $\rho_A$, and Corollary~\ref{cor:abelianforward} applies to it.
In both directions the class attached to $r'\otimes\psi$ does not depend
on the choice of $\psi$. Another choice multiplies $r$ by a character $\psi'$ of
$C$. If $(\pi,\theta)$ satisfies \eqref{eq:thetatwist} for $r$, then
$(\pi,\theta\psi'^{-1})$ satisfies it for $r\otimes\psi'$, and the class
in $X(C)$ is unchanged.

For (6), let $(\pi',\theta')$ be as in (4). Both $\pi$ and $\pi'$ are
cuspidal on $\GL_2$. Let $v$ be a finite place of $F$ unramified in
$A$, for $\pi$, $\pi'$, $r'$ and all $\chi_c$, outside the finite sets
where the matches $\rho_c$ and \eqref{eq:thetatwist} fail, and put
$c=q(\Frob_v)$. The decomposition group of $v$ in $C$ is $\langle
c\rangle$, so $v$ splits completely in $K_c$. At a place $w$ of $K_c$
over $v$ the base change of $\pi$ has component $\pi_v$
\cite[Ch.~2, p.~13]{BC}, and the match $\rho_c\simeq
r'|_{G_{K_c}}\otimes\chi_c$ gives the Hecke polynomial
$\det(X-\chi_c(\Frob_w)r'(\Frob_v))$. By \eqref{eq:thetatwist} that of
$\pi'_v$ is $\det(X-\theta'(c)r'(\Frob_v))$. The two pairs of Satake
parameters differ by a common scalar, so $\operatorname{Ad}(\pi_v)\simeq\operatorname{Ad}(\pi'_v)$
as unramified representations of $\GL_3(F_v)$. This holds for almost
all $v$, so \cite[Theorem 4.1.2, p.~90]{RamSL2} gives an idele
class character $\mu$ with $\pi'\simeq\pi\otimes\mu$. Base change to
$A$, which is compatible with twists along each cyclic step as in the
first base-change fact before Theorem~\ref{thm:abelian}, and (4) give $\pi_A\otimes(\mu\circ N_{A/F})\simeq\pi_A\otimes\chi^{-1}$,
where $\pi_A$ is the base change of $\pi$ and $\chi$ is viewed as a Hecke
character of $A$. So $\eta=(\mu\circ N_{A/F})\chi$ is a self-twist of
the cuspidal $\pi_A$. Comparing central characters, $\eta^2=1$, so
$\mu\circ N_{A/F}$ has finite order. Since the norm subgroup has finite
index in the idele class group of $F$, $\mu$ has finite order, and we
write $\mu$ also for the corresponding character of $G_F$. Its
restriction to $G_A$ corresponds to $\mu\circ N_{A/F}$
\cite[Ch.~V, \S4 and Theorems 5.3, 5.5]{CFT}. The good polynomials of
$\pi_A$ are those of $\rho_A$, so by Chebotarev
$\rho_A\simeq\rho_A\otimes\eta$, and $\eta=1$ because $\rho_A$ has
no self-twist. Thus $\chi=\mu^{-1}|_{G_A}$, and (3) finishes the proof.
\end{proof}

Once (6) is known, the condition on $\chi$ in (5) is automatic, and
(5) reduces to Corollary~\ref{cor:abelianforward}. So in the forward
direction over an abelian $A/F$ the only obstruction is the class of $\theta$ in $X(C)\simeq X(C_2)$, exactly as
in the reverse direction. When $C_2$ is not cyclic, Lemma~\ref{lem:extend} does not apply, and
part (6) obtains the extension of $\chi$ from the automorphy of the
base changes rather than from its invariance alone. The
argument uses the cuspidal $\pi'$ of (4) over $F$ and multiplicity one
for $\mathrm{SL}(2)$. It does not use Lemma~\ref{lem:extend}, which
gives an elementary proof in the cyclic case.

The obstruction is determined by its restrictions to subgroups with two generators.

\begin{corollary}\label{cor:ranktwo}
Let $r$ have projective image $A_5$ over $F$, let $A/F$ be finite
abelian with group $C$ and Sylow $2$-subgroup $C_2$, and suppose that
$r|_{G_{K_c}}$ has a match for every $c\in C$. Then $r$ has a match
over $F$ if and only if $r|_{G_{F'}}$ has a match for every field
$F'=A^{C'}$ with $C'\subseteq C_2$ generated by two elements. If
$C_2$ is elementary abelian it suffices to take $C'\simeq(\Z/2)^2$,
and for each such $F'$ the dichotomy of Theorem~\ref{thm:threefields}
over $F'$ applies. The same holds for a cuspidal $\pi$ over $F$ under the hypotheses
of Corollary~\ref{cor:abelianforward}, with $r|_{G_{F'}}$ replaced by
the base change of $\pi$ to $F'$.
\end{corollary}

\begin{proof}
Let $(\pi,\theta)$ be as in Theorem~\ref{thm:abelian}(1), or as in
Corollary~\ref{cor:abelianforward} with $r$ supplied by
Proposition~\ref{prop:projextend}(6). Let $C'\subseteq C$ be a
subgroup and $F'=A^{C'}$, so that $A/F'$ is abelian with group $C'$
and the fields $K_c$ for $c\in C'$ are the same over $F'$ as over $F$.
The base change $\pi'$ of $\pi$ to $F'$, along cyclic prime-degree
steps \cite[Ch.~2, p.~13]{BC}, is cuspidal. Its further base change to
$A$ is that of $\pi$, which is cuspidal because its good polynomials
are those of the irreducible $r|_{G_A}$, by the computation below with
$F'=A$ and $\theta(1)=1$, and a pair would remain a pair. Let $v'$ be a good place of $F'$ over
$v$ with residue degree $f$, so that $\Frob_{v'}=\Frob_v^f$. The roots
of the polynomial of $\pi'$ at $v'$ are the $f$th powers of those at
$v$, namely of $\theta(q(\Frob_v))$ times the eigenvalues of
$r(\Frob_v)$. Since $\theta(c)^f=\theta(c^f)$ by cyclic multiplicativity,
these are $\theta(q(\Frob_{v'}))$ times the eigenvalues of
$r(\Frob_{v'})$. So $(\pi',\theta|_{C'})$ satisfies
\eqref{eq:thetatwist} for $r|_{G_{F'}}$ over $F'$. By
Theorem~\ref{thm:abelian}(3) over $F'$, or
Corollary~\ref{cor:abelianforward} over $F'$ for the form, a match over
$F'$ exists if and only if $\theta|_{C'}$ is a character of $C'$.

If $\theta$ is a character, so are its restrictions. Conversely suppose
$\theta|_{C'}$ is a character for every two-generated $C'\subseteq C_2$.
For $x,y\in C_2$ take $C'=\langle x,y\rangle$. Then
$\theta(xy)=\theta(x)\theta(y)$, so $\theta|_{C_2}$ is a homomorphism,
and the class of $\theta$ is trivial by Theorem~\ref{thm:abelian}(4).
Theorem~\ref{thm:abelian}(3), or Corollary~\ref{cor:abelianforward},
gives the match over $F$. If $C_2$ is elementary abelian, a
two-generated subgroup is cyclic, where $\theta$ is a character by
cyclic multiplicativity, or isomorphic to $(\Z/2)^2$.
\end{proof}

For $C_2=(\Z/2)^3$ the seven subgroups of order four give seven
biquadratic obstructions, one sign each, and the group-theoretic step of
the proof shows that the restriction map from the sixteen classes to
$\{\pm1\}^7$ is injective. For a $\pm1$-valued representative the sign at
a plane $\{1,x,y,xy\}$ is $\theta(x)\theta(y)\theta(xy)$. So in additive notation the map is
given by the incidence matrix of the Fano plane, whose column space is
the binary Hamming code of length seven, with one word of weight $0$,
seven of weight $3$, seven of weight $4$ and one of weight $7$. The
class of $\epsilon$ inflated from $C_2/\langle z\rangle$ to $C_2$ has weight four:
a plane containing $z$ maps onto a cyclic group of order two, where
the inflation is a character, while a plane not containing $z$ maps
isomorphically onto $B$. So the classes of weight four are the seven
classes of Fourier support four in the paragraph after
Proposition~\ref{prop:Xstructure}, and the eight classes of weights
three and seven are those of support eight. A class of weight
three, such as that of the function equal to $-1$ at a single point,
is obstructed on only three of the seven biquadratic subextensions.

The same computation describes every tower over $F$, as in
\eqref{eq:allfields}.

\begin{corollary}\label{cor:abelianallfields}
Let $r$ and $A/F$ satisfy the hypothesis of Theorem~\ref{thm:abelian}(1),
with solution $(\pi,\theta)$, and let $D/F$ be a tower of cyclic
prime-degree steps. Write $C_D\subseteq C$ for the image of $G_D$, so
that $C_D=\Gal(A/A\cap D)\simeq\Gal(AD/D)$. Then $r|_{G_D}$ has a match
if and only if $\theta|_{C_D}$ is a character of $C_D$, and if and only
if $\theta|_{C_D\cap C_2}$ is a homomorphism. The same holds for the
base change of a form $\pi$ to $D$ under the hypotheses of
Corollary~\ref{cor:abelianforward}.
\end{corollary}

\begin{proof}
The restriction $r|_{G_D}$ has projective image $A_5$, as at the beginning of Section~\ref{sec:vary}. The base change $\pi_D$ of $\pi$
to $D$ is cuspidal, since its further base change to $AD$ has the good
polynomials of the irreducible $r|_{G_{AD}}$ by the computation below
with $\theta(1)=1$, and a pair would remain a pair. Let $w$ be a good
place of $D$ over $v$ with residue degree $f$. Then $\Frob_w=\Frob_v^f$,
its image in $C_D$ is $q(\Frob_v)^f$, and the roots of $\pi_D$ at $w$
are the $f$th powers of those of $\pi$ at $v$. By cyclic
multiplicativity they are $\theta(q(\Frob_w))$ times the eigenvalues of
$r(\Frob_w)$. So $(\pi_D,\theta|_{C_D})$ satisfies
\eqref{eq:thetatwist} for $r|_{G_D}$ and the abelian extension $AD/D$
with group $C_D$. By Theorem~\ref{thm:abelian}(2) over $D$ the
hypothesis of (1) holds there, and Theorem~\ref{thm:abelian}(3),(4)
over $D$ give both equivalences, the Sylow $2$-subgroup of $C_D$ being
$C_D\cap C_2$. For a form, Corollary~\ref{cor:abelianforward} with
Proposition~\ref{prop:projextend}(6) supplies $r$ and $\theta$, and the
match of the base change of $\pi$ to $D$ is equivalent to that of
$r|_{G_D}$, by the last step of the proof of that corollary over $D$.
\end{proof}

For $C=B$ and $\theta=\epsilon$, the restriction of $\epsilon$ to a
proper subgroup of $B$ is a character, while $\epsilon$ itself is not.
So the corollary recovers \eqref{eq:allfields}: $C_D\ne B$ exactly when
$A\cap D\ne F$. In general whether $r|_{G_D}$ has a match depends only
on $C_D\cap C_2$: it holds exactly when the class restricts trivially to
$X(C_D\cap C_2)$. Every subgroup $H$ of $C$ occurs as $C_D$, for instance
for $D=A^H$.

Theorem~\ref{thm:abelian} extends to nilpotent extensions by
induction.

\begin{theorem}\label{thm:nilpotent}
Let $r$ have projective image $A_5$ over $F$ and let $A/F$ be finite
Galois with nilpotent group $G$. Suppose $r|_{G_{A^{\langle g\rangle}}}$
has a match for every $g\in G$.
\begin{enumerate}
\item If the Sylow $2$-subgroup $G_2$ of $G$ is cyclic, in particular
if $|G|$ is odd, then $r$ has a match over $F$.
\item In general $r$ has a match over $F$ if and only if it has one
over $A^{G_2}$.
\item Let $\pi$ be unitary cuspidal over $F$ and suppose $G_2$ is
cyclic. Every subgroup of $G$ is subnormal, so each
$A^{\langle g\rangle}/F$ is a tower of cyclic prime-degree steps.
Suppose that for every $g$ the base change of $\pi$ along such a tower
to $A^{\langle g\rangle}$ has a match, and that the restriction to $G_A$ of these matches has
nonsolvable image. Then $\pi$ has a match over $F$.
\item In general $r$ has a match over $F$ if and only if
$r|_{G_{A^H}}$ has a match for every subgroup $H\subseteq G_2$ generated
by two elements.
\end{enumerate}
\end{theorem}

\begin{proof}
For every field $F\subseteq K\subseteq A$ the restriction $r|_{G_K}$
still has projective image $A_5$. Indeed the image of $G_A$ in the
projective image of $r$ is a normal subgroup with solvable quotient,
a quotient of $G$, so it is all of the simple group $A_5$.

We use three facts about a finite nilpotent group $G$: subgroups and
quotients are nilpotent \cite[Proposition 6.13, p.~94]{GT}, $G$ is the
direct product of its Sylow subgroups, and every maximal subgroup is
normal \cite[Theorems 6.18, 6.23, pp.~95--96]{GT}. If a subgroup
$H$ satisfies $H[G,G]=G$ then $H=G$. Indeed otherwise $H$ lies in a
maximal subgroup $M$. Then $M$ is normal and $G/M$ has no nontrivial
proper subgroup, so it is cyclic of prime order. Hence
$[G,G]\subseteq M$ and $G=H[G,G]\subseteq M$, a contradiction. In
particular, if $G/[G,G]$ is generated by $k$ elements, then so is $G$,
by lifts of generators; for $k=1$, $G$ is cyclic.

For (1) we induct on $|G|$, for all $F$, $A$ and $r$ at once. If $G$ is
cyclic with generator $g$, then $A^{\langle g\rangle}=F$. Otherwise
$C=G/[G,G]$ is not cyclic. Put $A'=A^{[G,G]}$, abelian over $F$ with
group $C$. For $c\in C$ let $H_c\subseteq G$ be the preimage of
$\langle c\rangle$, so that $A'^{\langle c\rangle}=A^{H_c}$. As $C$ is not
cyclic, $H_c$ is a proper subgroup. The extension $A/A^{H_c}$ is
Galois with nilpotent group $H_c$, whose Sylow $2$-subgroup
$H_c\cap G_2$ is cyclic, and the fields $A^{\langle h\rangle}$ for $h\in H_c$ are among
the given ones. By induction $r|_{G_{A^{H_c}}}$ has a match. So the
hypothesis of Theorem~\ref{thm:abelian}(1) holds for $A'/F$. The Sylow
$2$-subgroup of $C$ is the image of $G_2$, hence cyclic, so $X(C)$ is trivial by
Theorem~\ref{thm:abelian}(4), and Theorem~\ref{thm:abelian}(3) gives
the match over $F$.

For (2) one direction is restriction. Conversely write $G=G_2\times
G'$ with $G'$ the product of the odd Sylow subgroups. Then $A^{G'}/F$
and $A^{G_2}/F$ are Galois with nilpotent, hence solvable, groups
$G_2$ and $G'$. So each is a tower of cyclic prime-degree steps, along
a composition series. Their degrees $|G_2|$ and $|G'|$ are coprime.
The extension $A/A^{G'}$ has odd nilpotent group $G'$, so (1) gives a
match over $A^{G'}$. Together with the match over $A^{G_2}$,
Theorem~\ref{thm:coprime} gives a match over $F$.

For (3), every subgroup $H$ of $G$ is subnormal, since $H\subsetneq
N_G(H)$ for $H\ne G$ \cite[Lemma 6.20, p.~95]{GT}. Refining a chain
$H=H_k\subset\dots\subset H_0=G$, each normal in the next, through
composition series of the nilpotent quotients $H_i/H_{i+1}$ gives steps
of prime index, each normal in the next. So $A^H/F$ is a tower of
cyclic prime-degree steps. At places unramified in $A$ and for $\pi$
the base change along such a tower is computed by the residue-degree
power formula at each step, so it does not depend on the tower there.
Under the hypotheses of (3) the base changes are cuspidal: their
further base change to $A$ has the good polynomials of $\rho_A$, which
is irreducible since its image is nonsolvable, and a pair would remain a
pair. So strong multiplicity one makes the base change independent of
the tower.

As base changes
of a match are matches, the matches over the various
$A^{\langle g\rangle}$ restrict on $G_A$ to the match $\rho_A$ of the base
change to $A$, unique by Chebotarev. Now repeat the induction of (1),
with $\pi$ replaced by its base change to $A^{H_c}$ in the inductive
step. That base change is again cuspidal, since a pair would remain a
pair at $A$.

The hypotheses for $A/A^{H_c}$ hold, because base change to
$A^{\langle h\rangle}$ through $A^{H_c}$ is base change from $F$. The
inductive step gives a match for the base change of $\pi$ to each
field $K_c=A^{H_c}$ attached to $A'/F$, and these restrict on $G_{A'}$ to the match over $A'$,
whose restriction to $G_A$ is $\rho_A$, so it has nonsolvable image.
Corollary~\ref{cor:abelianforward}, applied to $A'/F$ whose group has
cyclic Sylow $2$-subgroup, gives the match over $F$; here the extension
of $\rho_{A'}$ comes from Lemma~\ref{lem:extend}. The base case, $G$
cyclic, is the hypothesis over $A^{\langle g\rangle}=F$.

For (4) one direction is restriction. For the other, (2) reduces to
$A/A^{G_2}$, whose hypotheses are among the given ones, so we may
assume that $G$ is a $2$-group, and we induct on $|G|$. If $G$ is
generated by two elements, take $H=G$. Otherwise $C=G/[G,G]$ is not
generated by two elements, by the fact $H[G,G]=G\Rightarrow H=G$
proved above. With $A'$ and $H_c$ as in
(1), and $H_D$ the preimage of a subgroup $D\subseteq C$ generated by
two elements, all $H_c$ and $H_D$ are proper. Their subgroups generated
by one or two elements are such subgroups of $G$, so by induction $r$
has a match over every $A^{H_c}$ and every $A^{H_D}=A'^{D}$. The first
gives the hypothesis of Theorem~\ref{thm:abelian}(1) for $A'/F$, and
the second gives the criterion of Corollary~\ref{cor:ranktwo} for it.
Hence $r$ has a match over $F$.
\end{proof}

Thus over a nilpotent extension the whole obstruction sits on the
subextensions $A/A^H$ with $H$ a two-generated $2$-group, and it is
recursive. For such a noncyclic $H$, suppose $r$ has a match over $A^K$
for every proper subgroup $K\subsetneq H$. Then the fields $A^{H_c}$
attached to $A^{[H,H]}/A^H$ as in (1) all carry matches, the class in
$X(H/[H,H])$ is defined, and by Theorem~\ref{thm:abelian} a match over
$A^H$ exists if and only if that class is trivial. Since a match
restricts, $r$ has a match over $F$ if and only if the classes attached
to the two-generated subgroups of $G_2$, taken in order of size, are
successively defined and trivial; matches over the other $A^K$ then
follow from (4). The local criteria below apply to each class.

The forward versions of (2) and (4) also hold. Let $\pi$ be as in (3)
but with $G_2$ arbitrary. Then $\pi$ has a match over $F$ if and only
if its base change to $A^{G_2}$ has one, and if and only if its base
change to $A^H$ has one for every two-generated $H\subseteq G_2$. The
"only if" directions hold since base change of a match is a match. The
base change through an intermediate field is the base change from $F$,
cuspidal and independent of the tower as in the proof of (3), so the
hypotheses pass to intermediate fields.

For the first equivalence, (3) applied to $A/A^{G'}$, whose group $G'$ is
odd, gives a match of the base change to $A^{G'}$, and
Theorem~\ref{thm:coprimeforms} with $A^{G'}$ and $A^{G_2}$ gives the
match over $F$. For the second, the first equivalence reduces to $A/A^{G_2}$, and then
the induction in the proof of (4) runs verbatim with base changes of $\pi$ in place of restrictions of $r$,
using Corollary~\ref{cor:abelianforward} together with
Proposition~\ref{prop:projextend}(6) and the forward form of
Corollary~\ref{cor:ranktwo}. The hypothesis on nonsolvable image passes
to every intermediate step, since all the matches restrict to $\rho_A$.

The local components of $\pi$ give a criterion for the class. For a
place $v$, finite or infinite, fix a decomposition group in $G_F$. Write
$\Gamma_v$ for its image in $\Gal(MA/F)$, $r_v$ for the restriction
of $r$ and $D_v=q(\Gamma_v)\subseteq C$. Characters of $D_v$ are
viewed on $\Gamma_v$ through $q$.

\begin{proposition}\label{prop:localabelian}
Let $r$ and $A/F$ be as in Theorem~\ref{thm:abelian}, let
$(\pi,\theta)$, with $\pi$ unitary cuspidal and $\theta$ cyclically
multiplicative, satisfy \eqref{eq:thetatwist} (for instance a solution as in
Theorem~\ref{thm:abelian}(1) or (2)), and let $v$ be
a finite place. The finite-image local parameter of $\pi_v$, in the
convention of Section~\ref{sec:finite}, has character
\begin{equation}\label{eq:localtheta}
            f_v(g)=\theta(q(g))\,\tr r_v(g)\qquad(g\in\Gamma_v).
\end{equation}
Suppose that for distinct characters $\psi\ne\psi'$ of $D_v$ the
representations $r_v\otimes\psi$ and $r_v\otimes\psi'$ have no
common irreducible constituent. Then $\theta|_{D_v}$ is a character
of $D_v$. In particular, if some such $v$ has $D_v=C$, then
the representation $r$ has a match over $F$.
\end{proposition}

\begin{proof}
For $c\in C$ let $\pi_c$ be the twist of the base change of $\pi$
to $K_c$ by $(\theta|_{\langle c\rangle})^{-1}$. By
Theorem~\ref{thm:abelian}(2) it is a match for $r|_{G_{K_c}}$, so its
local components are the correspondents of the restrictions of $r$
at every place \cite[Proposition 1.5]{MR}. Global base change along
the abelian extension $K_c/F$ is computed place by place through
cyclic prime-degree local steps \cite[Ch.~2, p.~13]{BC}. Let $w$ be
the place of $K_c$ below our fixed decomposition group. The local
component of the base change at $w$ is $\Pi(U)$ for the finite-image
parameter $U=r_v|_{W_{(K_c)_w}}\otimes
(\theta|_{\langle c\rangle}\circ q|_{W_{(K_c)_w}})$,
in the notation of the proof of Proposition~\ref{prop:localbq},
by \cite[Theorem 12.1(iii), p.~30]{Scholze}.

Fix a chain of cyclic prime-degree global steps from $F$ to $K_c$.
At the places below $w$ the induced local steps are trivial or cyclic
of the same prime degree. Discarding the trivial ones gives a chain
$F_v=L_0\subset L_1\subset\dots\subset L_k=(K_c)_w$ of cyclic
prime-degree local steps. Write $\pi_i$ for the component at $L_i$ of
the corresponding iterated global base change, so that
$\pi_0=\pi_v$, $\pi_k=\Pi(U)$ and $\pi_{i+1}$ is the local lift of
$\pi_i$. We show by descending induction that
$\pi_i=\Pi(\sigma_i)$ for a finite-image parameter $\sigma_i$ of
$W_{L_i}$ with $\sigma_i|_{W_{L_{i+1}}}=\sigma_{i+1}$, where
$\sigma_k=U$. Suppose this holds for $i+1$.

The representation
$\pi_i$ is infinite-dimensional, being a local component of a
cuspidal representation; the intermediate base changes are cuspidal
because a pair would remain a pair, so it is supercuspidal, an irreducible
principal series $\pi(\mu,\nu)$, or special. The lift of a special
representation is special \cite[Ch.~7, Lemma 7.6, p.~64]{BC} and
\cite[Ch.~2, (a), p.~10]{BC}, while $\Pi(\sigma_{i+1})$ is
supercuspidal or an irreducible principal series: for
$\sigma_{i+1}=\mu'\oplus\nu'$ the ratio $\mu'/\nu'$ has finite order and
so is not $|\cdot|^{\pm1}$, as in the proof of
Proposition~\ref{prop:localbq}.
So $\pi_i$ is not special.

If $\pi_i=\pi(\mu,\nu)$, its lift is
$\pi((\mu\oplus\nu)|_{W_{L_{i+1}}})$ by
\cite[Ch.~2, (e), p.~10]{BC}. If $\pi_i$ is supercuspidal, the
parameter of its lift is the restriction of its parameter by
\cite[Theorem 12.1(iv), p.~30]{Scholze}. Here the base change of
that theorem is the lift of \cite{BC}, by the comparison of the two
notions of lift in the proof of Proposition~\ref{prop:localbq}. The
normalizing twist commutes with restriction, since the lift of
$\pi_i\otimes|\det|^s$ is the lift of $\pi_i$ times $|\det|_{L_{i+1}}^s$
and $|\cdot|_{L_i}^s$ restricts to $|\cdot|_{L_{i+1}}^s$ on
$W_{L_{i+1}}$. In either case the correspondence is
injective \cite[Theorem 1.2, p.~3]{Scholze}, so the parameter
$\sigma_i$ of $\pi_i$ restricts to $\sigma_{i+1}$. Its image is
finite: $W_{L_{i+1}}$ is normal of prime index in $W_{L_i}$, so
$\sigma_i(W_{L_i})$ contains the finite group
$\sigma_{i+1}(W_{L_{i+1}})$ with finite index. This completes the induction and works for
every prime degree, with no assumption on the type of $\pi_i$.

Thus $\pi_v=\Pi(\sigma)$ for a finite-image parameter $\sigma=\sigma_0$
whose restriction to $W_{(K_c)_w}$ is $U$.
Since $\pi_v$ does not depend on $c$, neither does $\sigma$.
Given $g$ in the local Weil group, take $c=q(g)$.
Then $g$ lies in the Weil group of $(K_c)_w$, and
$(\theta|_{\langle c\rangle}\circ q)(g)=\theta(q(g))$. This proves
\eqref{eq:localtheta} for all $g$, hence on $\Gamma_v$. Both sides
factor through a common finite quotient, and the local Weil group
is dense in the local Galois group.

Expand $\theta|_{D_v}=\sum_\psi a_\psi\psi$ over the characters of
$D_v$. Parseval gives $\sum|a_\psi|^2=1$, and evaluation at the
identity gives $\sum a_\psi=1$. Then
$f_v=\sum_\psi a_\psi\chi_{r_v\otimes\psi}$. By hypothesis the
irreducible constituents of the different $r_v\otimes\psi$ are
distinct. By linear independence of irreducible characters of
$\Gamma_v$, the multiplicity in $\sigma$ of a constituent $\rho$
of $r_v\otimes\psi$ is $a_\psi$ times the multiplicity
$m_\rho\in\{1,2\}$ of $\rho$ in $r_v\otimes\psi$. Hence every
$a_\psi$ is real and nonnegative. Now
$\sum a_\psi^2\le(\sum a_\psi)^2=1$, with equality only when a single
$a_\psi$ is nonzero. Thus $\theta|_{D_v}$ is a character. When
$D_v=C$ the class of $\theta$ is trivial, and
Theorem~\ref{thm:abelian}(3) gives the match.
\end{proof}

The hypothesis is explicit. If $r_v$ is irreducible it says that no
nontrivial character of $D_v$ is a self-twist of $r_v$. A self-twist
has square one by the determinant. A quadratic character factoring
through the local projective image is negative only on elements of
even order, which in subgroups of $A_5$ are involutions with lifts
of trace zero. So the condition says that no quadratic subextension
of the local extension cut out by $D_v$ is contained in the field cut
out by the projectivization of $r_v$, as in \eqref{eq:intersect}.
If $r_v=\alpha\oplus\beta$ it says that $\alpha/\beta$ is not of the
form $\psi\circ q$ for a nontrivial character $\psi$ of $D_v$. For $C=B$ and $D_v=B$
with $r_v$ irreducible this recovers the implication at the end of
Proposition~\ref{prop:localbq}.

Several places can be combined as in Corollary~\ref{cor:ranktwo}.
Assume the hypotheses of Theorem~\ref{thm:abelian}(1), or of
Corollary~\ref{cor:abelianforward} with $r$ the extension given by
Proposition~\ref{prop:projextend}(6), and let $(\pi,\theta)$ be the
resulting solution. The hypothesis of
Proposition~\ref{prop:localabelian} at $v$ does not change when $r$ is
replaced by $r\otimes\psi$ with $\psi\in\widehat C$, since it is stable
under twisting $r_v$ by a character of $D_v$. Suppose that every
noncyclic subgroup of $C_2$ generated by two elements lies in a single
$D_v$ for some finite place $v$ satisfying that hypothesis.

Then $r$ has a match over $F$, and
so does $\pi$ in the setting of Corollary~\ref{cor:abelianforward}.
Indeed for $x,y\in C_2$ with $\langle x,y\rangle$ noncyclic choose such
a $v$ with $x,y\in D_v$; on cyclic subgroups $\theta$ is already a
character. Since
$\theta|_{D_v}$ is a character, $\theta(xy)=\theta(x)\theta(y)$. So
$\theta|_{C_2}$ is a homomorphism, and Theorem~\ref{thm:abelian}(3),(4)
and Corollary~\ref{cor:abelianforward} apply. A noncyclic $D_v$ occurs
only at places ramified in $A$, since an unramified decomposition group
is cyclic. Thus for elementary abelian $C_2$ of rank $n\ge2$ the
criterion needs ramified places such that every plane of $C_2$ lies in
some single $D_v$.

\begin{corollary}\label{cor:abelianzeros}
Let $r$ and $A/F$ be as in Theorem~\ref{thm:abelian}, let
$(\pi,\theta)$, with $\pi$ unitary cuspidal and $\theta$ cyclically
multiplicative, satisfy \eqref{eq:thetatwist} (for instance a solution as in
Theorem~\ref{thm:abelian}(1) or (2)), and expand
$\overline\theta=\sum_{\psi\in\widehat C}\beta_\psi\psi$. For every
unitary idele class character $\chi$ and every $s_0$,
\begin{equation}\label{eq:abelianorders}
 \ord_{s_0}\Lambda_F(s,r,\chi)
   =\sum_{\psi}\beta_\psi\,\ord_{s_0}\Lambda_F(s,\pi\otimes\psi\chi),
\end{equation}
where the right side uses primitive completions as in
Section~\ref{sec:analytic}. If the class of $\theta$ is nontrivial,
there are $\chi$ unramified at all finite places and $s_0$ with
$1/2\le\Re s_0<1$ at which this integer is negative.
\end{corollary}

\begin{proof}
We compare logarithmic derivatives. At a good place the coefficient
of $q_v^{-ks}\log q_v$ on the left is $\chi_v(\varpi_v)^k\tr r(\Frob_v^k)$.
Since $|\theta|=1$, this equals
$\sum_\psi\beta_\psi\psi(\Frob_v^k)\chi_v(\varpi_v)^k$ times the
corresponding coefficient for $\pi$. The latter is
$\theta(q(\Frob_v^k))\tr r(\Frob_v^k)$ by \eqref{eq:thetatwist} and
cyclic multiplicativity. At a finite bad place the local factor of a
Weil representation $U$ with finite image of inertia, for instance
$\sigma\otimes\psi\chi_v$, has logarithmic derivative
\[
 -\frac{L'}{L}(s,U)=\sum_{k\ge1}\frac{\log q_v}{q_v^{ks}}
           \frac1{|I|}\sum_{i\in I}\chi_U(\phi^k i),
\]
with $I$ the image of inertia and $\phi$ a Frobenius lift. For fixed
$\chi_v$ this is linear in $\chi_U$. By Proposition~\ref{prop:localabelian} and the
compatibility of the local correspondence with twists and
$L$-factors \cite[Theorem 1.2(b),(d), p.~3]{Scholze}, together with
\cite[Theorem 3.3]{JL} in the principal series case, the
same linear relation holds there. At an infinite place $D_v$ is
cyclic, so $\theta|_{D_v}=\lambda$ is a character. For a generator
$c$ of $D_v$ the place $v$ splits completely in $K_c$. The all-place
comparison \cite[Proposition 1.5]{MR} for the match of
Theorem~\ref{thm:abelian}(2) over $K_c$ then shows that the parameter
of $\pi_v$ is $r_v\otimes\lambda$. The gamma factor of
$\pi_v\otimes\psi\chi_v$ depends only on $\psi|_{D_v}$. For each character $\mu$ of $D_v$,
$\sum_{\psi|_{D_v}=\mu}\beta_\psi$ is the Fourier coefficient of
$\overline\theta|_{D_v}=\overline\lambda$ at $\mu$. So only
$\mu=\overline\lambda$ contributes, with weight one, giving the
gamma factor of $r_v\otimes\chi_v$. Thus the logarithmic derivative of the Artin completion
and the $\beta_\psi$-weighted sum of the logarithmic derivatives of the
automorphic completions in \eqref{eq:abelianorders} agree in a right half-plane, up to an additive constant coming from conductor and
discriminant powers. Both expressions are meromorphic, the sum because each automorphic completion
is entire \cite[Theorem 11.1]{JL} and the Artin term by Brauer induction.
Comparing residues gives \eqref{eq:abelianorders}.

Suppose the class is nontrivial. Then $r$ has no match by
Theorem~\ref{thm:abelian}(3), and Proposition~\ref{prop:twists} with
$D=1$ gives some $\chi$ unramified at all finite places and a pole
of $\Lambda_F(s,r,\chi)$. For $\Re s_0\ge1$ every term on the right
of \eqref{eq:abelianorders} vanishes by the absolute convergence and
nonvanishing on $\Re s=1$ (Jacquet--Shalika; see \cite[p.~1, \S3.1]{Thorner}). A pole at
$s_0$ with $\Re s_0<1/2$ reflects to one at $1-\overline{s_0}$ for
the same $\chi$, by the functional equation with the dual, which is
the complex conjugate at $\overline s$, as in the proof of
Theorem~\ref{thm:zeros}. Since there are no poles with real part at
least one, the reflected pole has $1/2<\Re(1-\overline{s_0})<1$.
\end{proof}

Over $\Q$ the last assertion improves. If the class of $\theta$ is
nontrivial, then for every finite-order Dirichlet character $\chi$,
including $\chi=1$, the integer \eqref{eq:abelianorders} is negative
at infinitely many $s_0$ with $1/2\le\Re s_0<1$. Indeed $r$ has no
match, and Corollary~\ref{cor:booker} gives infinitely many poles of
$\Lambda_\Q(s,r,\chi)$ in that strip. So a nontrivial obstruction class
over $\Q$ is visible in the untwisted identity
\eqref{eq:abelianorders}, which expresses the orders of
$\Lambda_\Q(s,r,1)$ through the entire functions
$\Lambda_\Q(s,\pi\otimes\psi)$ with the weights $\beta_\psi$.

For $C=B$ and $\theta=\epsilon$ one has
$\overline\epsilon=(-1+\psi_1+\psi_2+\psi_3)/2$, and
\eqref{eq:abelianorders} is the second identity of
\eqref{eq:parityzeros} in Proposition~\ref{prop:bqzeros} below.

\section{Descent through a single induced representation}\label{sec:induceddescent}
\sectionopening{In this section, we reduce descent along an extension $F/K$, in either direction, to one induced system over the smaller field, compared using auxiliary characters of prime order (Theorem~\ref{thm:singleweil}). We determine what two successful comparisons give (Propositions~\ref{prop:honestind} and~\ref{prop:virtualind}, Corollaries~\ref{cor:infweil} and~\ref{cor:invariantweil}) and distinguish two conclusions for a cusp form.
\par
Under the order conditions of Theorem~\ref{thm:bigorder}, one success gives a candidate with upper natural density of discrepancies at most $D/\ell$. Successes for infinitely many distinct orders give density-one agreement (Corollary~\ref{cor:bigorder}). A set of density zero can still be infinite. The consequences of unsuccessful descent are treated in Section~\ref{sec:inducedzeros}.}
\subsection{A single induced representation in either direction}
\label{ssec:singleweildescent}
\sectionopening{In this subsection, we use auxiliary characters to recover the indexing by primes of $F$ lost in induction from $F$ to $K$. The two directions of Theorem~\ref{thm:singleweil} have different hypotheses on $F/K$.}

We give a descent which changes the rank. It works for
every finite projective image. The comparison after
induction loses the indexing by primes above the
base field. We will recover this indexing using
quadratic characters, or characters of any fixed prime
order. We first use integrality of multiplicities to
pass from an a priori unrestricted set of induced
comparisons to a single candidate over the original field.

Let $F/K$ be an extension of number fields of degree $d\ge2$.
The representation $X$ over $F$ is one of the following.
\begin{enumerate}
\item An irreducible two-dimensional Artin representation $r$.
\item A unitary cuspidal representation $\pi$ of $\GL_2$
of type \eqref{eq:infty}.
\end{enumerate}
In either case write $\mathfrak f_X$ for its finite conductor.
At a good prime $v$ use $P_v(X,t)=\prod_{j=1}^2(1-\alpha_{v,j}t)$.
For a finite-order Hecke character $\chi$ of $F$ form the
following degree $2d$ polynomials at the primes $u$ of $K$ where $F,X,\chi$
are unramified,
\begin{equation}\label{eq:inducedgood}
   I_{\chi,u}(X,t)=\prod_{v\mid u}
        P_v(X,\chi_v(\varpi_v)t^{f(v/u)}).
\end{equation}
Write $\chi(v)=\chi_v(\varpi_v)$ here. On the finite
side these are the polynomials of
$\Ind_{G_F}^{G_K}(r\otimes\chi)$. Indeed a Frobenius
cycle on the cosets has length $f(v/u)$ and its product
around the cycle acts by Frobenius at $v$. The eigenvalues
on a cycle are all the $f(v/u)$th roots of each eigenvalue
of this product, by successively solving the eigenvector
equations. We use the same notation $I_{\chi,u}$ in
arbitrary rank.

A \emph{successful comparison} has the following meaning.
\begin{enumerate}
\item For $X=r$ there is a finite integral linear
combination $W$ of unitary cuspidal representations of
general linear groups over $K$ with polynomial
$I_{\chi,u}(r,t)$ almost everywhere. For a negative
coefficient the corresponding factor is taken in the
denominator.
\item For $X=\pi$ there is a virtual character $W$ of
a finite Galois quotient of $G_K$ with
\begin{equation}\label{eq:virtualfirst}
   W(\Frob_u)=\sum_{\substack{v\mid u\\f(v/u)=1}}
                       \chi(v)b_v
\end{equation}
at almost all primes $u$ of absolute degree one.
A virtual character means an integral linear combination
of irreducible characters. One can even allow the
difference in \eqref{eq:virtualfirst} to satisfy either
\eqref{eq:weighted} or \eqref{eq:mass} with $K$ in place
of $F$.
\end{enumerate}
There is no degree or positivity hypothesis on the summands
in (2). In particular only the first traces are compared there.

Fix \emph{any} prime $\ell$, including two. Define
\[
 \mathcal V=\{\alpha\in F^\times:
         (\alpha)\text{ is an }\ell\text{th power of a fractional ideal}\},
 \qquad T=F(\mu_\ell,\sqrt[\ell]{\mathcal V}).
\]
Use the degree-one primes $\mathfrak q$ of $F$ splitting
completely in $T$ and lying over rational primes unramified
in $F$ and prime to $\ell N\mathfrak f_X$. At such an
auxiliary prime use all the characters $\chi$ of order
$\ell$, trivial at infinity and of exact finite conductor
$\mathfrak q$. Densities below are relative natural
densities among these primes ordered by norm.

\begin{theorem}\label{thm:singleweil}
In case (1) assume $F/K$ is a tower of cyclic prime-degree
extensions, each Galois over the preceding field. In
case (2) allow \emph{any} $F/K$.
\begin{enumerate}
\item If $X$ has a match, every comparison succeeds. If $X$
has no match, the auxiliary primes at which \emph{any}
of the characters gives a successful comparison have density zero.
\item A single comparison can be chosen in advance.
There is a positive-density subset defined by Frobenius
conditions in a fixed finite Galois extension of $F$ and
finitely many exclusions, on which success for one
character is equivalent to a match for $X$.
\item Outside a fixed finite set of rational auxiliary primes
every successful $W$ is a single cusp or an actual irreducible
representation, respectively, of degree $2d$. If any
successes remain, they all come from the same rank-two
object $Y$ of the other kind over $F$, in the sense that
\begin{equation}\label{eq:conjugateunion}
       I_{\chi,u}(X,t)=I_{\chi,u}(Y,t)
                        \quad\text{at almost all }u .
\end{equation}
It satisfies $N\mathfrak f_Y=N\mathfrak f_X$, and the
cuspidal member has type \eqref{eq:infty}.
\end{enumerate}
The choice uses at most one candidate over $F$
and does not require the results of any of the comparisons on
$X$. It is existential, without an effective bound for the
primes to use or exclude.
\end{theorem}

For example, starting with a cusp over a quadratic field,
one can ask just for a virtual character giving the sums
in \eqref{eq:virtualfirst} at the rational primes, with a
single quadratic twist upstairs. Starting with a finite
representation, one can use a single degree-four polynomial
comparison over $\Q$. We require the indicated signed
representation, a stronger hypothesis than a meromorphic
continuation of the degree-four function.

\begin{proof}
\noindent\emph{Character choices.}
The group $\mathcal V/F^{\times\ell}$ is finite. Mapping
$\alpha$ with $(\alpha)=\mathfrak a^\ell$ to
$[\mathfrak a]$ gives values in the $\ell$-torsion
of the ideal class group and the kernel consists of unit
classes. Use \cite[Theorems 4.4, 5.9]{ANT}. Thus $T/F$
is finite Galois and is unramified outside $\ell$ at
finite primes. Indeed after removing an $\ell$th power
locally we adjoin roots of $Z^\ell-u$ with $u$ a unit,
which has separable reduction away from $\ell$.

Choose integral ideals $\mathfrak b_1,\ldots,\mathfrak b_s$
giving a basis of $\mathrm{Cl}(F)/\mathrm{Cl}(F)^\ell$
over $\mathbf F_\ell$. Omit their rational prime supports
when needed. For any fractional ideal prime to $\mathfrak q$
write
\begin{equation}\label{eq:idealcoords}
 \mathfrak a=(\alpha)\mathfrak c^\ell
                   \prod_j\mathfrak b_j^{e_j},
 \qquad 0\le e_j<\ell .
\end{equation}
We can take $\mathfrak c$ prime to $\mathfrak q$ by
multiplying by a principal ideal and adjusting $\alpha$.
The unit $\alpha$ at $\mathfrak q$ is then well defined
modulo elements of $\mathcal V$ which are local units.
Such elements are local $\ell$th powers by splitting.
Take any order-$\ell$ character $\lambda$ of the cyclic
multiplicative group of the residue field, and arbitrary
$\beta_j\in\mu_\ell$. Then
\[
 \chi(\mathfrak a)=\lambda(\bar\alpha)\prod_j\beta_j^{e_j}
\]
is well defined and multiplicative, since changes of
exponents by multiples of $\ell$ can be absorbed in
$\mathfrak c^\ell$. It gives a ray character of exact
conductor $\mathfrak q$, by its nontrivial values on the
principal ideals there. Conversely every desired character
is obtained uniquely in this way by the ray class sequence
and reciprocity \cite[Ch.~V, Theorems 1.7, 3.5--3.6]{CFT}.
There are $(\ell-1)\ell^s$ choices. At any of the omitted
primes one can simply choose other ideal representatives
prime to $\mathfrak q$.

\paragraph{Promoting the first traces in case (2).}
We first show that $W$ gives all of \eqref{eq:inducedgood}
as an identity of rational functions at almost all $u$.
Here the factor of a virtual character is the product of
the factors of its irreducibles to the indicated integer
powers. Use the proof of Theorem~\ref{thm:cyclic}, with
the following details for the change of field.

For a finite-order character $\eta$ of $K$ take the
difference $A_\eta$ of the logarithmic derivatives in
that proof, using $\pi\chi(\eta\circ N_{F/K})$ over $F$
and $W\eta$ over $K$. On the latter side expand into
induced lines as in the proof of
Theorem~\ref{thm:cyclic}, using full Hecke functions.
For an even rational quadratic character $\xi_0$, write
$\xi=\xi_0\circ N_{K/\Q}$. At a good $u\mid p$ the
coefficient of $(\log q_u)q_u^{-ns}$ in
$A_\eta-A_{\eta\xi}$ is
\[
 (1-\xi_0(p)^{f_u n})\eta(u)^n
 \left(\sum_{\substack{v\mid u\\ f(v/u)\mid n}}
    f(v/u)\sum_{j=1}^2(\chi(v)\alpha_{v,j})^{n/f(v/u)}
                         -W(\Frob_u^n)\right)
\]
with $f_u=f(u/p)$. All even absolute degrees vanish.
For $f_un\ge3$ absolute convergence holds at $1/2$.
Indeed the roots in the induced polynomial have modulus
at most $q_u^{1/9}$ by \cite[\S1, p.~178]{KS4}. The
parenthesis is bounded by $O_W(dq_u^{n/9})$ and
$3(1/2-1/9)>1$. The finite exceptional local terms are
absolutely summable there by the strict local bounds.
For the term $f_u=n=1$ use the assumed weight. If only
\eqref{eq:mass} is given, the eighth moment
\eqref{eq:eighth} holds for the right side of
\eqref{eq:virtualfirst} by $|\sum z_i|^8\le d^7\sum|z_i|^8$
for at most $d$ terms, and for the difference since $W$
is bounded. H\"older with exponents $8,8/7$ gives the
weighted condition since $1/8+(7/8)(3/7)=1/2$.
Within each pair the gamma factors coincide, as $\xi_0$
is even. Lemma~\ref{lem:boundary} gives $A_\eta=A_{\eta\xi}$.

To isolate $u$ at an odd $p$ off the fixed bad set, take
$\xi_0$ from $\Q(\sqrt p)$. Its pullback is ramified
above $p$ on both sides, also in the fields of the
inducing lines. With $\eta=1$ the sum of the contributions
at $p$ to each coefficient of $A_1$ vanishes. Taking
$\eta$ trivial at $u$ and equal to $\xi$ at the other
places of $K$ over $p$, as in the separation step of
Theorem~\ref{thm:cyclic}, gives the same equation with
the signs of all contributions except that of $u$
reversed. Thus the parenthesis vanishes for every $n$.
These are precisely the power traces of the two sides.
Taking formal logarithms with constant term zero gives
the claimed identity. In particular $W(1)=2d$ by degrees,
even allowing cancellations. All roots of $\pi$ almost
everywhere have bounded order, since taking the indicated
residue-degree powers of roots of unity and removing
$\chi$ recovers them.

\paragraph{Induction and the prime inner products.}
For a prime list $a$ write $\langle a,b\rangle_{F,\sigma}$
for $L_\sigma^{-1}\sum_v a_v\overline{b_v}q_v^{-\sigma}$
as in Lemma~\ref{lem:means}, suppressing $\sigma$ for
the limit when it exists. We use the trace as the list
attached to a representation. Distinct irreducible finite
characters are orthonormal by that lemma. So are distinct
unitary cuspidal representations, in arbitrary ranks,
whose good roots have modulus one outside a finite set.
Indeed the logarithm of the incomplete Rankin--Selberg
product has bounded higher-power contribution near one.
Its order there is given by
\cite[Theorem 2.2.7, p.~52]{RamSL2} and nonvanishing when
regular by \cite[p.~1 and \S3.2, (3.4)]{Thorner},
including removal of finitely many places. Apply this
to one cusp and the dual of the other as in
Proposition~\ref{prop:two}. In both families
$\|\sum_i m_iZ_i\|_F^2=\sum_i m_i^2$ for $m_i\in\Z$
and pairwise nonisomorphic $Z_i$. Also $\|X\|_F^2=1$ by
Lemma~\ref{lem:means}.

Write $J_\chi$ for induction to $K$ after twisting
by $\chi$, and $R_\chi$ for restriction to $F$ followed
by twisting by $\chi^{-1}$. On the automorphic side of
case (1) use automorphic induction and base change in the
chosen tower, extended additively. At each prime cyclic
step we use \cite[Ch.~III, Definitions 4.1, 6.1 and
Theorem 6.2]{AC}, \cite[Theorem 1.3, p.~523]{Mild} and
\cite[\S2.2 and Proposition 2.3.1(2),(4), pp.~53--54]{RamSL2}
for sums of unitary cusps. To spell out the good factors,
base change raises roots to the residue-degree power.

The base change of the induction of a cusp is the sum
of its conjugates, and the induction is invariant under
the cyclic extension character. At split places the
roots are therefore the union over the places above.
At an inert place of degree $l$ the roots downstairs
are invariant with multiplicities under multiplication
by $\mu_l$, and their $l$th powers are the roots upstairs
each repeated $l$ times. This gives exactly the cycle
formula. Iteration proves \eqref{eq:inducedgood}, since
residue degrees multiply. For compatible finite and
automorphic inductions see also
\cite[Theorem 2.3, p.~103]{Wong}. This proves the assertion
of success given a match in (1). In (2) ordinary induction
does so directly. In particular we have used no
automorphic induction in case (2).

In case (1) $J_\chi r$ is irreducible. Indeed at
$u=\mathfrak q\cap K$ the inertia group in $G_K$ for a
place extending $\mathfrak q$ lies in the kernel of
the permutation of the $d$ embeddings, since the rational
prime is unramified in the normal closure $E$ of $F/K$.
In the induced space only the distinguished copy of $r$
is acted on by the nontrivial inertia character of $\chi$.
The other copies are unramified, since $\mathfrak q/u$
has degree one. An endomorphism of $J_\chi r$ therefore
preserves that copy, acts on it by a scalar by irreducibility
over $G_F$, and acts by the same scalar on all translates.
Complete reducibility gives the assertion. This proof also
applies to induction of a line ramified at $\mathfrak q$
and unramified at every other place over $u$.

We justify positivity of a successful signed sum in
case (1) before using prime orthogonality for it. Form
the product of the incomplete Rankin--Selberg functions
of every constituent with every dual constituent, with
exponents the products of their signed multiplicities.
At good places the Euler factors are those of
$J_\chi r\otimes(J_\chi r)^\vee$, by multiplying out
the signed local multisets in the half-plane of absolute
convergence. Hence this product has a simple pole at one.
Indeed on the finite side its
logarithm for real $\sigma\downarrow1$ is
$(1+o(1))L_\sigma$ by irreducibility, Chebotarev and
bounded higher powers, and the product is meromorphic.
On the cuspidal side its pole order is the sum of
squares of multiplicities by the same Rankin--Selberg
theorems, without any estimate on the individual
unramified roots. Thus $W$ is one cusp with sign plus
by the positive total degree. Its roots have modulus
one almost everywhere by success.

\paragraph{One candidate and an integer inequality.}
For any success in either case set
\[
       Z=R_\chi W,\qquad m=\|W\|_K^2.
\]
In case (2) this still allows a virtual character.
In both cases $m$ is a positive integer and
\begin{equation}\label{eq:descentnorm}
   \langle X,Z\rangle_F=m,\qquad \|Z\|_F^2\le dm.
\end{equation}
Indeed the traces of $Z$ at $v$ with $f(v/u)=1$ are the
traces of $W$ at $u$ times $\overline{\chi(v)}$.
The other primes have summable weights at one and give
zero mean, since all traces are now bounded off finitely
many primes. Thus the first pairing equals the pairing
of the induced first traces with $W$. For the second
there are at most $d$ places of relative degree one
over $u$. The same computation proves
\begin{equation}\label{eq:adjointprime}
       \langle Y,R_\chi W\rangle_F
             =\langle J_\chi Y,W\rangle_K
\end{equation}
for finite irreducibles $Y$ in (2), and for unitary cusps
$Y$ with roots of modulus one almost everywhere in (1).
Each constituent of an induced sum or base change of
such cusps has this same property by the root formula.

Consider the family of all such $Y$ over $F$ up to
isomorphism. If no member has
\begin{equation}\label{eq:chooseone}
  \limsup_{\sigma\downarrow1}
                   |\langle X,Y\rangle_{F,\sigma}|\ge 1/d,
\end{equation}
there is no successful comparison. Indeed writing
$Z=\sum n_Y Y$ we have
\[
     \sum_Y|n_Y|\le\sum_Y n_Y^2\le dm,
\]
by integrality, whereas the finite sum paired with
$X$ has limit $m$. If a member as in \eqref{eq:chooseone}
exists, choose \emph{any one}, before any comparison. Fix a
sequence $\sigma_j\downarrow1$ with
$\langle X,Y\rangle_{F,\sigma_j}\to a$, $|a|\ge1/d$.
Cauchy--Schwarz gives $|a|\le1$.

If $|\Re a|>1-1/(2d)$ take $\epsilon=\sgn(\Re a)$.
For every success, by Cauchy--Schwarz on the at most
$d$ degree-one contributions at each $u$,
\begin{equation}\label{eq:roundind}
   \|W-\epsilon J_\chi Y\|_K^2
      \le d\lim_j\|X-\epsilon Y\|_{F,\sigma_j}^2
      =2d(1-|\Re a|)<1.
\end{equation}
Here the squared norm with $\sigma_j$ means the
corresponding weighted sum. The left side is a
nonnegative integer. Hence $W=\epsilon J_\chi Y$,
and degrees give $\epsilon=1$ and rank two for $Y$.
This proves \eqref{eq:conjugateunion} for every
success in this case. In (2) the induction is now
positive. It is irreducible if $Y$ is unramified above
$p=N\mathfrak q$, by the same inertia argument as for
$J_\chi r$.

It remains to consider $|\Re a|\le1-1/(2d)$. Here
$\operatorname{dist}(a,\Z)\ge1/(2d)$, using $|a|\ge1/d$
for the distance to zero. We may suppose the good roots
of $X$ have modulus one off finitely many primes,
since otherwise there are no successes. Consider ordered
pairs $v\ne w$ over $u$ with $f(v/u)=f(w/u)=1$ and
give each pair weight $q_u^{-\sigma_j}/L_{\sigma_j}$.
Write $c_v(X),c_w(Y)$ for the traces. For a success,
expansion over $u$ gives
\begin{equation}\label{eq:offind}
 \langle W,J_\chi Y\rangle_K-a
     =\lim_j\langle\chi(v)\overline{\chi(w)},
                 \overline{c_v(X)}c_w(Y)\rangle_{{\rm pairs},\sigma_j}.
\end{equation}
The diagonal gives $a$ since higher relative degrees
have zero mean. The first term on the left is an
integer. Thus the modulus of the right side is at
least $1/(2d)$.

The first vectors in the pair space for characters at
distinct rational auxiliary primes are mutually orthogonal
in the limit. Their cross pairing is
$\|\Ind_{G_F}^{G_K}(\chi\bar\chi')\|_K^2-1=0$ by the
same diagonal computation for lines and the inertia
argument above. Their squared norm has common limit
$D=\|\Ind_{G_F}^{G_K}1\|_K^2-1\le d-1$. Indeed there
are at most $d-1$ choices for $v$ per $w$ of relative
degree one. For the same reason the second vector has
squared norm of limsup at most $4(d-1)$, since
$|c_v(X)|\le2$ off finitely many primes and
$\|Y\|_F^2=1$.

Consequently even the set of rational auxiliary primes
admitting a character for which the limit on the right
of \eqref{eq:offind} exists and has modulus at least
$1/(2d)$ has size at most
\begin{equation}\label{eq:indcount}
                   16d^2(d-1)^2 .
\end{equation}
Indeed for any $k$ of them choose one such character
for each. If $D=0$ use Cauchy--Schwarz. Otherwise
Bessel's inequality gives $k/(4d^2)\le4D(d-1)$.
Explicitly, subtract from the second vector its sum
of projections with coefficients the conjugates of
the limiting pairings divided by $D$, and use the
nonnegative limsup of the squared norm. This exceptional
set is defined entirely by $X,Y$ and the chosen sequence.
Deleting it excludes all successes in this case.

\paragraph{The conductor and fixed comparison primes.}
Suppose now \eqref{eq:conjugateunion} holds with the
chosen $Y$. Its central character in (1) has finite
order, since the good roots have bounded order by
\eqref{eq:conjugateunion} and the cycle formula. A
common power of this character is trivial by
Lemma~\ref{lem:means}.

Compare the completed degree-two functions over $F$ of
$X\chi$ and $Y\chi$, also after any simultaneous twist
by a finite-order character of $K$ pulled back by the
norm. The equality \eqref{eq:conjugateunion} persists
outside a finite set since a twist at $u$ scales $t$
in \eqref{eq:inducedgood} by its uniformizer value.
Use completions with conductor and discriminant powers
and no pole-removing factors. By the standard functional
equations the quotient satisfies
$D(s)=c\,\overline{D(1-\bar s)}$, $|c|=1$.
For the cusp use \cite[Theorem 11.1]{JL} and
\cite[\S3.1, (3.2), p.~5]{Thorner}. For a finite
representation use the functional equation as in
Proposition~\ref{prop:twists}, with the conductor
convention of \eqref{eq:art}.
No Artin holomorphy is required. After cancellation
of the common products at almost all primes of $K$,
all possible zeros and poles of the quotient lie
strictly to the left of $1/2$. Indeed the finite
roots have size below $q_v^{1/2}$ and the real gamma
shifts have real part greater than $-1/2$.
Hence there are none, by reflection.

Group the finite factors by rational prime $p$ as rational
functions of $p^{-s}$ with value one at zero. A nonconstant
one has a vertical arithmetic progression of zeros or poles.
A progression from any other prime can meet it at most
once by unique factorization, and gamma divisors have
only finitely many ordinates. Thus the grouped Euler
polynomials agree above each $p$. The total gamma shifts
agree by differencing orders as in
Subsection~\ref{ssec:infinite}, and then the reflected
identity forces the same conductor norms. The discriminant
powers agree since the rank and the field are the same.

Delete for the moment the finitely many rational primes
at which $Y$ is ramified somewhere above them.
For $p=N\mathfrak q$ now remaining both objects are
unramified above $p$ before twisting.
Twisting an unramified pair by $\chi$ at $\mathfrak q$
adds conductor exponent two, since both lines acquire
conductor one. This follows from \eqref{eq:art} for the
tame Artin twist and the principal series conductor
formula \cite[table, p.~8]{Schmidt} on the automorphic
side. All other exponents are unchanged. Thus
\begin{equation}\label{eq:inducednorm}
       p^2 N\mathfrak f_Y=p^2 N\mathfrak f_X .
\end{equation}
The cuspidal factor has type \eqref{eq:infty}. Indeed
the comparison of total gamma shifts holds also after
a quadratic twist negative at all real places of $K$,
obtained by adjoining a square root of a totally negative
element if there are real places. Its pullback toggles
all real signs of $F$. In both comparisons every
individual real gamma shift must belong to $\{0,1\}$.
The calculation of Subsection~\ref{ssec:infinite}
therefore applies, since the central character has
finite order and $\chi$ is trivial at infinity.
If we have successes over two distinct rational primes,
no deletion for ramification of $Y$ is necessary.
Indeed at any rational prime above which $X$ is
unramified, use one of those two comparisons whose character
is unramified there. The grouped degree is maximal on
the $X$ side, hence also at every place on the $Y$ side
since the weights are the positive residue degrees.
Full degree means unramified by \eqref{eq:art} on the
finite side and by the dimension of the inertia-fixed
kernel of monodromy on the cuspidal side
\cite[Theorem 1.2.2, p.~13 and \S3.2.1, p.~37]{Wed}.
Thus \eqref{eq:inducednorm} holds in this case as well.

\paragraph{Choosing the comparison.}
Consider a prime $v$ of absolute degree one away
from the rational primes dividing $\ell p N\mathfrak f_X$,
ramified in $F$, or under the $\mathfrak b_j$. Write
$u_0=v\cap K$. By
\eqref{eq:inducednorm} both pairs are unramified at
every prime over the rational prime under $v$.
The equality \eqref{eq:conjugateunion} holds at
$u_0$. Indeed on $K$ take a quadratic character trivial
at $u_0$ and ramified at every other place over the
same rational prime. This is possible by weak
approximation, prescribing a local square at $u_0$
and valuation one at each of the other places. With
no other places take the trivial twist. On pullback,
all the other factors become one, since unramified
extension preserves ramification of the character.
The grouped identity gives the asserted equality,
irrespective of the initial exceptional set.
Putting $\Delta_w=c_w(X)-c_w(Y)$, comparison of the
linear terms gives
\begin{equation}\label{eq:onecoordinate}
        \sum_{\substack{w\mid u_0\\ f(w/u_0)=1}}
                 \chi(w)\Delta_w=0 .
\end{equation}
If $Y$ does not match $X$ there are infinitely many
such $v$ with $\Delta_v\ne0$. Indeed otherwise
Theorem~\ref{thm:cyclic} applied to the finite trace
gives both traces and determinants almost everywhere,
using its second power identity. For each such $v$
at most one value of $\chi(v)$ is possible once the
other values in \eqref{eq:onecoordinate} are fixed.

Choose $m_0$ such comparison primes with distinct
underlying rational primes. This choice can be made
independently of $\mathfrak q$, omitting from the
auxiliary set the finitely many primes over the chosen
rational primes. For each $w$ occurring in these
equations take $\alpha_w$ as in \eqref{eq:idealcoords}
with $\mathfrak a=w$. The valuations of the $\alpha_w$
at these primes form the identity matrix modulo $\ell$.
As $T$ is unramified there, their classes are independent
in $T^\times/T^{\times\ell}$. The extension
\[
       T'=T(\sqrt[\ell]{\alpha_w}: w\text{ as above})
\]
is Galois over $F$ with group over $T$ the full product
of $\mu_\ell$ acting on these radicals by multiplication
\cite[Ch.~VII, Appendix, Theorem A.3]{CFT}.

At an auxiliary prime off the finitely many further
supports, choose a prime above it in $T'$. Let
$\gamma_w\in\mu_\ell$ be the coordinates of arithmetic
Frobenius. Reduction gives
$\gamma_w\equiv\alpha_w^{(p-1)/\ell}$, with the chosen
identification of roots of unity. As $\chi$ ranges over
our characters its values are exactly
\[
          \chi(w)=\gamma_w^k\prod_j\beta_j^{e_{w,j}},
  \qquad k\in\mathbf F_\ell^\times,\quad
                 (\beta_j)_j\in\mu_\ell^s .
\]
For fixed $k,(\beta_j)$ and uniform Frobenius in
$\Gal(T'/T)$ these values are independent uniform
elements of $\mu_\ell$. Thus the proportion for which
\emph{some} character satisfies all equations
\eqref{eq:onecoordinate} is at most
$(\ell-1)\ell^s\ell^{-m_0}$ by the union bound.
This event is invariant under conjugation over $F$,
since it only changes all coordinates by a common
nonzero power. By Chebotarev
\cite[Theorem 1.1, p.~2]{TZ} applied over $F$ to $T'/F$
and $T/F$, this bounds the relative natural density
of the event. The degree-one restriction removes only
$O(\sqrt Z)$ primes up to $Z$, and $F\ne\Q$.

Taking $m_0$ large enough that the bound is less than
one gives a positive-density Frobenius condition
excluding all successes if the candidate is a nonmatch.
Letting $m_0$ tend to infinity proves the density-zero
assertion. To specify the existential choice also
when there are few or no discrepancies, one may take
the entire remaining auxiliary set if there are fewer
than the required number over distinct rational primes.
In that case the candidate already matches by
Theorem~\ref{thm:cyclic}. In applying this choice
one needs only candidates of rank two and the
appropriate kind with matching conductor norm and
infinite type. A candidate failing any of those conditions
has already been excluded by the preceding arguments
after the finite deletions. This proves the theorem.
\end{proof}

In particular, in the direction from $\pi$ to a finite
representation over any $F\ne\Q$, a match is equivalent to
success for one prescribed system of first traces
over $\Q$. In this generality our proof neither constructs
an automorphic induction of $\pi$ nor produces a finite
representation with the indicated polynomials.

\subsection{What two successful comparisons determine}
\label{ssec:twoind}
\sectionopening{In this subsection, we recover one two-dimensional representation from two genuine successes at distinct rational primes (Proposition~\ref{prop:honestind}) and examine virtual representations separately in Proposition~\ref{prop:virtualind}.}

We first assume positivity of two finite characters.
No normality or solvability is needed here.

\begin{proposition}\label{prop:honestind}
In case (2) of Theorem~\ref{thm:singleweil}, suppose
there are genuine successful representations $W_i,W_j$
above different rational primes $p_i,p_j$. Then all
genuine successes arise from a single finite
representation $Y$ of $G_F$ of dimension two by
\[
                  W_i=J_{\chi_i}Y.
\]
It is unramified over every rational prime over
which $X$ is everywhere unramified and has
$N\mathfrak f_Y=N\mathfrak f_X$. If one of the
genuine successes is irreducible, so are $Y$ and all
the genuine successes. If $Y$ is reducible and there
are $k\ge2$ genuine successes above different rational
primes, then
\[
                    k\|Y\|_F^2<d-1.
\]
\end{proposition}

\begin{proof}
Let $E/K$ be the normal closure of $F/K$ and let
$\Omega$ be the set of $K$-embeddings of $F$ in $E$.
Use the joint finite quotient of $G_K$ recording
$E$, $W_i,W_j$ and both inductions of the lines
$\chi_i,\chi_j$. For $g$ in this quotient, write
$z_{i,b}(g)$ for the multiplier on an embedding
$b\in\Omega$ fixed by $g$ in the induction of
$\chi_i$. If $g$ fixes a set of embeddings and
\[
           z_{i,b}(g)=\lambda z_{j,b}(g)
                   \quad\text{for every fixed embedding},
\]
then
\begin{equation}\label{eq:sharedrow}
                  \tr W_i(g)=\lambda\tr W_j(g).
\end{equation}
Indeed the condition is invariant under conjugacy.
Realize the class by a good prime of absolute
degree one by Chebotarev and use
\eqref{eq:virtualfirst}, which has already been
promoted to all good factors outside a finite set.
The fixed embeddings correspond to the degree-one places over
that prime and the multipliers are their character
values. With no fixed embeddings both traces vanish.

\paragraph{The inertia dimension.}
Write $u_i=\mathfrak q_i\cap K$. The completed
functions for $W_i$ over $K$ and $\pi\chi_i$ over
$F$ have equal grouped Euler factors at every
rational prime. Use the reflection and vertical
progression argument preceding \eqref{eq:inducednorm},
now keeping the discriminant powers for the two
fields. These powers have no zeros or poles, and
reflection excludes all zeros and poles of the
quotient of completions. The two functional
equations used here are
\cite[\S3.3, p.~8]{Prasad} in rank $2d$ and
\cite[Theorem 11.1]{JL} in rank two. At $p_j$
the total degree is maximal, so $W_i$ is
unramified everywhere above $p_j$. At $p_i$ the
total degree loss is two, since $\chi_i$ removes
just the two roots at the degree-one prime
$\mathfrak q_i$. On the $K$ side the loss is
\[
     \sum_{u\mid p_i} f(u/p_i)
                      \operatorname{codim} W_i^{I_u}.
\]
Each term is nonnegative by genuineness. In
particular inertia at $u_i$ has fixed-space
codimension at most two.

Let $T_i$ be the normal subgroup generated by
this inertia in the joint quotient. It acts
trivially on $E$, on the induction of $\chi_j$
and on $W_j$. Its multiplier map on the induction
of $\chi_i$ surjects onto $\mu_\ell^\Omega$.
Indeed the distinguished inertia maps onto the
first coordinate alone, and all other coordinates
are obtained by conjugation. For an element of
$T_i$ with constant row $\lambda$,
\eqref{eq:sharedrow} gives trace $2d\lambda$ on
$W_i$. Every eigenvalue has modulus one, so
the action is the scalar $\lambda$. In particular
$W_i|_{T_i}$ factors through $\mu_\ell^\Omega$
and every weight has exponent sum one modulo
$\ell$.

Count the weights with multiplicity. Their total
support size is at least $2d$. On each coordinate
the number of weights with nonzero exponent is
at most two by the inertia bound and conjugacy.
Thus every weight has support one with exponent one,
and each coordinate has multiplicity two. The
entire loss at $p_i$ has now been used at $u_i$.
The group permutes these two-dimensional weight
spaces in the given action on $\Omega$. The first
space is a $G_F$-representation, say
$\chi_i\otimes Y_i$. Mapping its coset translates
onto the other spaces gives an isomorphism
$W_i\simeq J_{\chi_i}Y_i$. The representation
$Y_i$ kills $T_i$ and $T_j$ and is unramified at
all primes over $p_i,p_j$, by the degree calculation
and the action on its weight space.

\paragraph{Identifying the distinguished spaces.}
Apply the construction also to $j$. For $g\in G_F$
and each embedding $b$ fixed by $g$ write $g_b$ for
a conjugate of $g$ by a coset representative,
in $G_F$, with $g_1=g$. Multiplication of $g$ on
the left by $t_it_j$, $t_i\in T_i$, $t_j\in T_j$,
can make both multiplier rows on the fixed embeddings
equal to any common specified row $(z_b)_b$.
The values of the two $Y$-traces on the conjugates
are unchanged since both $T$'s are normal and killed
by both representations. Thus \eqref{eq:sharedrow}
gives
\[
           \sum_{b:\,gb=b} z_b
                 \big(\tr Y_i(g_b)-\tr Y_j(g_b)\big)=0
                  \qquad(z_b\in\mu_\ell).
\]
Varying just $z_1$ proves equality of characters,
hence $Y_i\simeq Y_j$. For a third success use one
of the original two with different rational prime.
The space for the distinguished inertia character
in that original representation is intrinsic, so
the same $Y$ works throughout. The grouped degree
argument for \eqref{eq:inducednorm} now gives the
asserted unramifiedness by comparing the dimensions
of the inertia invariants. Comparison of conductor
powers in the functional equations there gives
the conductor norm. Neither step requires $Y$
to be irreducible.

\paragraph{Possible reducibility.}
Evaluation on the first weight space identifies
the commuting algebra of $W_i$ with that of $Y$.
Indeed every endomorphism preserves that space,
determines its own action on all translates and,
conversely, every endomorphism there commuting
with $G_F$ induces an endomorphism. Thus
$m=\|Y\|_F^2=\|W_i\|_K^2$ for every genuine
success. The assertion on irreducibility follows.
Suppose $Y$ reducible. It is a sum of two finite
characters, so $\langle X,Y\rangle_F=0$ by
Lemma~\ref{lem:means}. Write
$Z_i=R_{\chi_i}W_i=Y\oplus S_i$ with $S_i$
the remaining cosets after removing the twist.
Every inertia element at $\mathfrak q_i$ acts
by $\chi_i^{-1}$ on $S_i$, while $Y$ and the
other $S_j$ with $p_j\ne p_i$ are unramified.
Thus these $S_i$ are mutually orthogonal and
orthogonal to $Y$. By \eqref{eq:descentnorm},
\[
           \langle X,S_i\rangle_F=m,\qquad
           \|S_i\|_F^2\le(d-1)m .
\]
Bessel gives $km\le d-1$. Equality would imply
$X=(d-1)^{-1}\sum_i S_i$ in mean square, since
every norm bound would also be an equality.
On primes splitting completely in the joint
finite field the right side has trace $2k>2$,
whereas $|b_v|\le2$ off a finite set by success.
Chebotarev excludes this equality.
\end{proof}

\begin{proposition}\label{prop:virtualind}
Keep case (2) and write $H=\Gal(E/F)$. Consider
the $H$-orbits on the embeddings different from $1$.
Omit an orbit represented by $b$ if
$L_b=F\,b(F)$ is reached from each of $F,b(F)$
by a tower whose steps are cyclic of prime degree
or arbitrary cubic extensions.
Let $D_0$ be the number of remaining orbits and
$n_0$ their total size. For successful virtual
characters $W_i$ above distinct rational primes,
\begin{equation}\label{eq:virtualexception}
 \sum_i\big(\|W_i\|_K^2-1\big)^2
       \le C_\ell D_0 n_0,\qquad
 C_\ell=\begin{cases}2&\ell=2,\\1&\ell>2.\end{cases}
\end{equation}
Every successful $W_i$ is irreducible and positive
if $D_0=0$ or if $H$ is solvable with $D_0=1$
and $n_0$ prime or four. In particular this holds
for $d\le5$ and for $d\le8$ with $H$ solvable.
\end{proposition}

\begin{proof}
If $X=\pi$ has a solvable match, its induction
after the twist is irreducible by the inertia
argument of Theorem~\ref{thm:singleweil}, using
the conductor equality for a match. Chebotarev
identifies every successful $W_i$ with this
induction. Assume henceforth there is no solvable
match and at least one success. Then the roots
at almost all places are roots of unity of
bounded order, so the central character $\omega$
has finite order by Lemma~\ref{lem:means}.
All cyclic-step base changes used below stay
cuspidal. Indeed the first pair would consist of
finite-order characters by the bounded order of
the good roots and Lemma~\ref{lem:means}. A solvable
match would then descend by Lemma~\ref{lem:descent}.
In particular there is no quadratic self-twist
by the argument in Theorem~\ref{thm:interval}.
The adjoint is cuspidal and \eqref{eq:Catalan}
gives
\begin{equation}\label{eq:fourind}
                       {\cal M}_F(|b_v|^4)=2
\end{equation}
since higher powers are negligible by boundedness.

\paragraph{The contribution of one orbit.}
On the ordered pairs in \eqref{eq:offind} write
$B(v,w)=\overline{b_v}b_w$ and, for a finite
character $\psi$ of $F$, set
$U_\psi(v,w)=\psi(v)\overline{\psi(w)}$.
Expansion of the squared trace in
\eqref{eq:virtualfirst} gives
\begin{equation}\label{eq:pairoff}
       \|W_i\|_K^2-1
                  =\langle U_{\chi_i},B\rangle_{\rm pairs}.
\end{equation}
The diagonal gives one. Each $H$-orbit in the
statement describes a single $\Gal(E/K)$-orbit
on ordered pairs of different embeddings. Its
representative $(1,b)$ has stabilizer
$\Gal(E/L_b)$. Thus at an unramified $u$ the
fixed ordered pairs in that orbit correspond
one for one to the relative degree-one places
of $L_b$ over $u$. This follows by identifying
the cosets of the stabilizer with embeddings
of $L_b$ and taking Frobenius orbits. Consequently
the pair sums on this orbit are ordinary prime
sums over $L_b$, with all larger relative degrees
negligible by boundedness.

In particular $U_\psi$ corresponds there to the
ratio of the norm pullbacks of $\psi$ from $F$
and of its transport from $b(F)$. In an omitted
orbit the pairing in \eqref{eq:pairoff} is zero.
It is the prime pairing of the base changes of
$\pi\chi_i$ and its transport along the two towers.
All steps of either tower admit cuspidal base
change here. Besides cyclic base change we use
Jacquet--Piatetski-Shapiro--Shalika's cubic theorem
as given in \cite[Theorem 1 and preceding
definition, p.~172]{MaoRallis}. This gives the
required unramified root formula almost everywhere
by composition with the local norm. The exceptional
induced cusp in that theorem has a solvable match
in our setting. Indeed it is a twist of the
induction of a finite character from a quadratic
field, and finite order of the central character
makes the twisting character of finite order too.

To treat every step, note first that the normal closure of any
such tower over its starting field is solvable.
Induct on its length, adjoining over the preceding
normal closure the compositum of the conjugate
splitting fields for the next step. Its group is
a subgroup of a product of cyclic groups or
subgroups of $S_3$. If an intermediate cusp had
a solvable match, restrict it to the normal closure
of that part of the tower. The resulting finite
representation there has the same good factors as
the successive cyclic base change from the starting
field, by transitivity of the residue-degree formula.
This would descend to a solvable match at the start
by Lemma~\ref{lem:descent}. The same argument on
further lifting excludes an intermediate sum of
characters. We may untwist throughout and then
apply the norm pullbacks of the original characters,
since their good factors give exactly the twisted
lifting rule. This proves the assertion inductively.

The two cusps on $L_b$ are different. Let $N_1,N_2$
be the normal closures of $L_b$ over $F,b(F)$,
respectively, both inside $E$. Their compositum
$N$ is solvable Galois over $L_b$. We can reach
$N$ from $F$ by cyclic steps via $N_1$, since
$N/N_1$ has group contained in $\Gal(N_2/L_b)$,
and similarly from $b(F)$ via $N_2$. Lifting
the two untwisted cusps from $L_b$ to $N$ by
cyclic steps gives the same good factors as the
respective direct cyclic towers, and hence the
same representations by prime orthogonality.
Both are unramified over the rational prime $p_i$
since the towers there are unramified and the
starting cusps are unramified.

This uses unramified
cyclic base change
\cite[Ch.~1, pp.~4--5, Ch.~2, p.~13]{BC}.
Alternatively at each cyclic step the grouped
good factors of the base change agree with those
of the product of the downstairs twists by all
extension characters, by the cycle formula. The
grouped reflection argument preceding
\eqref{eq:inducednorm} gives full degree at $p_i$
also upstairs.

At a prime of $N$ over $\mathfrak q_i$ the first
pulled-back character is ramified while the other
is unramified. Indeed at any prime of $E$ over
$\mathfrak q_i$ just the distinguished embedding pulls
back to $\mathfrak q_i$ since the latter has
relative degree one. Unramified norm pullback
preserves ramification. Thus after twisting the
two lifts to $N$ are distinct, proving the
distinction on $L_b$. Prime orthogonality proves
the desired vanishing.

\paragraph{The remaining orbits.}
Use only those orbits in the pair space from now
on. Each $U_{\chi_i}$ has squared norm $D_0$.
They are orthogonal for distinct $i$ because on
each $L_b$ the ratio of the two associated characters
is ramified above $\mathfrak q_i$ by the preceding
calculation. This uses no base change of cusps to
$L_b$. For odd $\ell$ include also
$U_{\chi_i^{-1}\omega^{-1}}$. All these vectors
remain orthogonal by the same ramification argument,
since $\omega$ is unramified above every $p_i$
and $\chi_i^2$ is ramified at $\mathfrak q_i$.
Their pairings with $B$ are the conjugates of
the original pairings, since
$b_v=\omega(v)\overline{b_v}$ by unitarity.

Each place $v$ occurs as first coordinate at
most $n_0$ times, and the same holds for the
second coordinate. For each full orbit this
follows from transitivity on the embeddings and
equality of its two fibre sizes. Hence
$2|b_vb_w|^2\le |b_v|^4+|b_w|^4$ and
\eqref{eq:fourind} give squared norm of limsup
at most $2n_0$ for $B$. Now use Bessel as in
\eqref{eq:indcount} to obtain
\eqref{eq:virtualexception}. When $D_0=0$,
\eqref{eq:pairoff} is already zero. In either
argument norm squared one implies irreducibility
with sign plus, by integrality and $W_i(1)=2d$.

\paragraph{Solvable point stabilizers.}
Suppose $H$ is solvable. This is automatic when
$d\le5$, since $H$ acts faithfully on the
remaining $d-1$ embeddings.
Over $E$ we can base change $\pi$ by successive
cyclic prime steps.
The contribution in \eqref{eq:pairoff} from each
orbit restricted to primes splitting completely
in $E/K$ is zero. Indeed use the same two
comparisons now over $E$ and sum over all
degree-one places over $K$. These occur only at
split primes, and each fixed ordered pair in the
orbit is counted $[E:L_b]$ times. The same
ramification distinction and prime orthogonality
apply. Also the contribution to
$\mathcal M_F(|b_v|^2)$ of primes of absolute degree
one splitting completely in $E/F$ is $1/|H|$,
by the prime norm one of the cuspidal base change
to $E$.

In small degrees there can be at most one
remaining orbit. Indeed an orbit of size $m$
gives degree $m$ for $L_b$ over each copy of $F$,
so sizes one, two and three are omitted. Size
six is also omitted when $H$ is solvable. To see
this, the normal closure on either side has
solvable group, as a subquotient of a conjugate
of $H$. A transitive solvable permutation group
of degree six must have a nontrivial block system.
Otherwise a minimal nontrivial normal subgroup
would be transitive, since its orbits form a
block system. That subgroup is elementary abelian,
by taking its commutator subgroup and then its
subgroup of elements killed by a suitable prime.
A transitive abelian subgroup acts regularly in
a faithful action, as all its point stabilizers
are equal and their intersection trivial. This
would make six a prime power. The block stabilizer
therefore gives a tower of degrees two and three
in some order, as required.

Suppose more generally that $H$ is solvable and
there is just one remaining orbit, of size $m$
prime or four. It is invariant under reversal of
ordered pairs since the deletion rule is symmetric.
For $v$ of absolute degree one let $h_v$ denote
the number of fixed letters on that orbit for
Frobenius at $v$ in $H$. We show
\begin{equation}\label{eq:stdind}
                      {\cal M}_F(h_v|b_v|^2)=1 ,
\end{equation}
extending $h_v$ by the same Frobenius rule at
higher degrees. This suffices. Indeed the number
of choices of $w$ paired to a given degree-one $v$
is precisely $h_v$, by taking the first embedding to
be $1$. Higher absolute degrees are negligible.
Apply $2|b_v b_w|\le |b_v|^2+|b_w|^2$ and reversal
to bound the nonsplit contribution in
\eqref{eq:pairoff} in modulus by $1-m/|H|$,
subtracting the contribution to \eqref{eq:stdind}
over split primes. This is strictly below one,
so integrality gives the result.

Let $P$ be the permutation image of $H$ on this
orbit. If $m$ is prime then $P$ has a regular normal
subgroup $A$ of order $m$, by the same minimal
normal argument, since a prime degree precludes a
nontrivial block system. Identify the letters
with $\mathbf F_m$ and $A$ with its translations.
Its normalizer acts by $x\mapsto ax+b$, as the
conjugate of translation by one determines every
successive value. Consequently the fixed-letter
count is
\[
             h=1-\mathbf1_A+m\mathbf1_{\{1\}} .
\]
Both subgroups in the indicators are normal in
$P$. For a normal subgroup $J$ of $P$ the mean
of $\mathbf1_J|b_v|^2$ is $1/[P:J]$ by the
same split-prime norm calculation in the
corresponding solvable Galois extension of $F$.
This gives \eqref{eq:stdind}.

Suppose $m=4$. Then $|P|$ is divisible by four
and divides $24$. Orders four and eight give no
remaining orbit, since every subgroup of a finite
$2$-group is subnormal by steps of index two.
Indeed a proper subgroup is properly contained
in its normalizer, by counting its fixed cosets
in the left action on the cosets. In the normalizer
quotient one can take a subgroup of order two.
This argument applies to both copies of $F$.
In detail, the reversed orbit corresponds to
the action for the other copy and is the same
orbit here, so its permutation group is conjugate
to $P$. Order twelve gives $A_4$ because
transpositions are conjugate and generate.
Thus $P=A_4$ or $S_4$.

The function $h-1$ is the character of the
three-dimensional standard representation
restricted to $P$. It has a cuspidal match.
Embed $P$ in
$\mathrm{PGL}_2(\C)$ as in Lemma~\ref{lem:solvglobal}
and lift the projective quotient to a finite
rank-two representation by the same Tate argument
\cite[Theorem 2.1.1, p.~15]{Patrikis}. This lift is
irreducible since a sum of lines would have abelian
projective image. Take the solvable cuspidal match
of Section~\ref{sec:split}. Its adjoint is cuspidal
by \cite[paragraph preceding Theorem 6.1, p.~870]{KS}.
Indeed a quadratic self-twist would give the same
self-twist on the finite side by Chebotarev, and
then a pair of lines permuted by the group, by
diagonalizing the intertwiner. The projective
image would have a cyclic subgroup of index at
most two, impossible both for $A_4$ and for $S_4$.
The adjoint character at projective eigenvalue ratio $z$
is $1+z+z^{-1}$, so on the classes of
\[
 1,\quad (12),\quad (12)(34),\quad (123),\quad (1234)
\]
it takes the values $3,-1,-1,0,1$. Multiplying
by the sign character gives exactly $h-1$.

This cuspidal match differs from
$\operatorname{Ad}\pi$. Otherwise at the split
primes $|b_v|^2-1=3$, contradicting the split
mean $1/|H|$ above by Chebotarev. Both adjoints
have bounded good roots of modulus one. Thus
prime orthogonality against $1$ and
$|b_v|^2-1$ gives
$\mathcal M_F((h_v-1)|b_v|^2)=0$.
This proves \eqref{eq:stdind} and finishes the
small-degree argument.
\end{proof}

\begin{corollary}\label{cor:infweil}
In Theorem~\ref{thm:singleweil} suppose there are
at least two successful comparisons above distinct
rational primes. In case (2) assume in addition
one of the following conditions.
\begin{enumerate}
  \item The positivity conclusion of
        Proposition~\ref{prop:virtualind} applies by
        its orbit conditions. This includes every
        Galois extension $F/K$, all $d\le5$,
        and $d\le8$ with $H$ solvable.
  \item There are more than $d-1+\log_\ell(8d)$
        irreducible successes above distinct rational
        primes. In particular it suffices to have
        more than
        $C_\ell D_0 n_0+d-1+\log_\ell(8d)$ successful
        comparisons above distinct rational primes, with no
        positivity assumption.
\end{enumerate}
Then there is a common $Y$ as there for \emph{all}
successes and every successful $W$ is positive
and irreducible or cuspidal. Given $m$
successes above distinct rational primes, the upper
natural density of prime trace discrepancies over $F$
is at most
\[
                  \min(1,\ell^{d-1-m}).
\]
If this bound is less than $1/8$, the determinant
characters coincide everywhere and the same bound holds
for polynomial discrepancies.
If infinitely many auxiliary primes give a successful
comparison, there is a unique partner of the required kind
with matching polynomials on a set of primes of natural
density one. It has the same conductor norm as $X$.
If it does not match almost everywhere, its degree-one
trace discrepancies up to $Z$ cannot number
$O(\sqrt Z/\log Z)$.
\end{corollary}

\begin{proof}
For case (1) choose two such successes, indexed by $i,j$.
Use the operators from the proof of
Theorem~\ref{thm:singleweil}. The sum $Z_i=R_{\chi_i}W_i$
has almost everywhere the root multiset of
\[
                 R_{\chi_i}J_{\chi_i}r=r\oplus S_i .
\]
Here the first summand is the distinguished coset, and
$S_i$ is the sum of the remaining coset spaces, stable
under $G_F$. At inertia over $\mathfrak q_i$ the whole
of $S_i$ acts by the nontrivial scalar character
$\chi_i^{-1}$, whereas $r,S_j$ are unramified.
Interchanging $i,j$ as well, finite orthogonality gives
$\langle Z_i,Z_j\rangle_F=1$. Thus the positive sums
share exactly one simple cuspidal constituent $Y$.
Choose an inertia element there with $\chi_i\ne1$.
At good primes realizing its conjugacy class in the
joint finite quotient, which exist by Chebotarev, all
the roots of $Z_j$ are one and exactly two roots of
$Z_i$ are one. It follows that $Y$ has rank at most two.
By \eqref{eq:adjointprime} the induction $J_{\chi_i}Y$
contains the rank-$2d$ cusp $W_i$. Hence $Y$ has rank
two and $J_{\chi_i}Y=W_i$, and likewise for $j$.

For any third success choose one of $i,j$ with different
underlying rational prime from it, say $i$. The same
argument gives a common rank-two cusp of $Z_i$ and the
new sum. At the inertia class just used, this cusp and
$Y$ each require the two available copies of one in
$Z_i$. Thus they coincide. This proves the all-success
assertion also in (1), including the conductor norm by
the argument for \eqref{eq:inducednorm}.

In case (2), Proposition~\ref{prop:virtualind}
gives the stated supply of irreducible successes.
Apply Proposition~\ref{prop:honestind} to them.
Under the first condition every success has
already been handled. For the second condition we
first use just the irreducible successes, with
the common $Y$ so obtained.

\smallskip
\noindent\emph{Counting the possible discrepancies.}
Take $m$ of the characters as specified and vary a
degree-one prime $v$ of $F$ with $u_0=v\cap K$.
All $m$ equations \eqref{eq:onecoordinate} hold outside
a finite set. We bound the frequency of a linear
dependence involving the distinguished column, without
assuming any independence of the discrepancies.

Let $E/K$ be the normal closure and $\Omega$ the set of
$d$ embeddings of $F$ over $K$, with the given embedding
denoted $1$. Take the finite quotient of $G_K$ given
by its action on $E$ and on the $m$ inductions of the
lines $\chi$. Each induced matrix permutes the lines
indexed by $\Omega$, multiplying them by scalars in
$\mu_\ell$ in a coset basis. On $G_E$ all $dm$ scalar
coordinates together are independent. Indeed inertia
at a place over one chosen auxiliary prime gives the
whole scalar group in its distinguished coordinate only,
as in the irreducibility proof, since the rational
primes are distinct. Conjugation gives every coordinate.
Fix the image in $\Gal(E/F)$ of an element of $G_F$.
In its fiber the permutation is fixed and all $dm$
scalars are uniform and independent for counting measure.

There are $h\le d$ fixed embeddings, including $1$.
Form the $m$ by $h$ matrix whose rows give the scalars
on these embeddings. Conditional on all columns except the
distinguished one, their span has dimension $j\le h-1$.
It contains at most $\ell^j$ points of $\mu_\ell^m$,
since projection onto some $j$ coordinates is injective
on the span. The probability that the distinguished
column belongs to it is therefore at most
$\min(1,\ell^{h-1-m})$. This condition is invariant under
conjugation by $G_F$, which fixes the embedding $1$ and permutes
the other fixed embeddings and their entries. At Frobenius
at $v$ the fixed embeddings correspond to the relative
degree-one primes over $u_0$, with entries exactly the
values in \eqref{eq:onecoordinate}. If $\Delta_v\ne0$,
those equations put the distinguished column in the
span of the others. Chebotarev over $F$ proves the
estimate, since the omitted higher degrees have density
zero.

In case (2) under the second condition take
$k>d-1+\log_\ell(8d)$ irreducible successes
over distinct rational primes. For any further
success $(W,\chi)$ the argument of
\eqref{eq:roundind} gives
\[
 \|W-J_\chi Y\|_K^2
 \le d\limsup_{\sigma\downarrow1}
                  \|X-Y\|_{F,\sigma}^2
 \le 16d\ell^{d-1-k}<2 .
\]
Indeed both traces have modulus at most two outside
a finite set, and the density bound for their
differences passes to the weighted mean by partial
summation. An integral virtual character of degree
zero and squared norm below two vanishes, since
a single signed irreducible has nonzero degree.
Thus $W=J_\chi Y$, which is irreducible by the
distinguished inertia argument since $Y$ is
unramified above the auxiliary rational prime.
Now the column estimate applies to \emph{all}
successes as claimed.

Suppose now the upper density of trace discrepancies is
less than $1/8$. Write $R$ for the finite member of the
pair, $\tau$ for the cusp, and $\delta=\omega_\tau/(\det R)$,
of finite order as proved above. Unitarity gives
$c_v=\omega_\tau(v)\bar c_v$ for the cuspidal trace and
the corresponding identity with $\det R$ for the finite
trace. Thus $(\delta-1)\tr R$ vanishes off the exceptional
set. Its squared mean is less than two since its modulus
is at most four, by partial summation. By character
orthogonality $R\simeq R\otimes\delta$.

If $\delta\ne1$,
then $\delta^2=1$ by determinants. An intertwiner
is nonscalar with scalar square by irreducibility.
Its two eigenspaces are therefore lines, preserved by
$\ker\delta$ and exchanged outside. It follows that $R$
is induced from a character of the quadratic extension
and has a cuspidal match by cyclic induction, the two
conjugate characters being distinct by irreducibility.
This match and $\tau$ have squared trace difference of
mean less than two by the same estimate, since both
have roots of modulus one almost everywhere. Hence
they coincide by Rankin--Selberg, contradicting
$\delta\ne1$. This proves equality of determinants.

For infinitely many successes we obtain polynomial
agreement on a set of density one by letting $m$ grow.

Two finite candidates agree by Chebotarev. For two
cuspidal candidates use the common density-one set.
The squared trace mean there is already one by the finite
member, since its bounded trace contributes zero mean
off this set by partial summation. The full squared
trace means are one by Lemma~\ref{lem:means}. The
complement therefore contributes zero also to the
cross pairing by Cauchy--Schwarz. The pairing is one,
so the cusps coincide by Rankin--Selberg, using
$\theta<1/4$ as in Lemma~\ref{lem:means} for higher powers.
Finally both members of our pair have bounded good
roots off finitely many places by \eqref{eq:conjugateunion}.
Thus the indicated count would give \eqref{eq:weighted},
and Theorem~\ref{thm:cyclic} would give a match.
\end{proof}

\begin{corollary}\label{cor:invariantweil}
Suppose $F/K$ is Galois, $\ell\nmid d$, and infinitely
many auxiliary primes give successes. If either member
of the resulting pair over $F$ is invariant under
$\Gal(F/K)$, then $X$ has a match.
\end{corollary}
\begin{proof}
Both members are invariant by uniqueness in
Corollary~\ref{cor:infweil}, since conjugation preserves
natural density. At an unramified prime of absolute
degree one the prime below splits completely in $F/K$,
and the discrepancies in \eqref{eq:onecoordinate} are
all the same. For any one successful character the sum
of its $d$ values cannot vanish. Indeed a polynomial
with integer coefficients vanishing at a primitive
$\ell$th root is divisible by $1+x+\cdots+x^{\ell-1}$,
irreducible by Eisenstein after translation by one.
Evaluating the polynomial of multiplicities at one
would give $\ell\mid d$. Thus the degree-one traces
agree off finitely many primes. Theorem~\ref{thm:cyclic}
finishes the proof.
\end{proof}

\subsection{One auxiliary character of sufficiently large prime order}
\label{ssec:bigorder}
\sectionopening{In this subsection, we bound the auxiliary prime order needed to force a successful comparison to give a genuine irreducible representation (Theorem~\ref{thm:bigorder}).}

Keep case (2) of Theorem~\ref{thm:singleweil}.
Write $D$ for the number of $H$-orbits on the
embeddings other than $1$, before omitting any orbits,
so $D=\|\Ind_{G_F}^{G_K}1\|_K^2-1$ by counting
ordered pairs of embeddings. Suppose that at almost
all places the roots of $\pi$ belong to $\mu_M$
for some $M$. This is automatic with \emph{some}
$M$ once any successful comparison is known. To apply
the result to a particular success we require
$\ell\nmid M$ for that comparison.

\begin{theorem}\label{thm:bigorder}
Let $\ell\ge5$ be prime to $M$. If
$\ell>\min(D+3D_0+2,8D_0)$, with $D_0$ as in
Proposition~\ref{prop:virtualind}, every successful
$W$ is a genuine irreducible representation.
Whenever $W$ is a genuine irreducible success,
even without this inequality, there exists an
irreducible Artin representation $Y$ of dimension
two over $F$, unramified over the auxiliary rational
prime, with
\[
       W\simeq J_\chi Y,\qquad
       N\mathfrak f_Y=N\mathfrak f_\pi,\qquad
       \det Y=\omega .
\]
All eigenvalues of $Y$ belong to $\mu_M$.
The upper natural density of prime polynomial
discrepancies between $\pi$ and $Y$ is at most
$D/\ell$. For $\ell>d$ one has the separate
identities \eqref{eq:splitorders} below. If $Y$
has a cuspidal match and $\ell>\min(4D+1,8D_0)$,
that match is $\pi$. For $Y$ of nonsolvable image
one may replace $4D$ in this last assertion by
$D+3D_0$.
\end{theorem}

\begin{proof}
\noindent\emph{Conjugating the success.}
For each $a\in\mathbf F_\ell^\times$ take an
automorphism of the cyclotomic field generated
by $\mu_M$ and the roots of unity of orders
dividing the order of the finite quotient, fixing
$\mu_M$ and acting by the $a$th power on $\mu_\ell$.
Enlarge the field to contain $\mu_\ell$ if necessary.
To recall why this is possible, use the Chinese
remainder theorem on the prime powers in the
common order. Every exponent coprime to that order
acts on the cyclotomic field. Indeed if a primitive
$N$th root and its $p$th power for $p\nmid N$
had different monic irreducible factors $f,g$ of
$X^N-1$, then $f(X)$ would divide $g(X^p)$ over
$\Z$. Modulo $p$ this forces a common factor of
$f,g$, contradicting separability of $X^N-1$.
Iterate over the prime divisors of the exponent.

Conjugating $W$ gives a virtual success for
$\chi^a$ with the same norm squared $m$. To see
integrality directly, the new character is
$g\mapsto W(g^j)$ for the chosen positive exponent
$j$. On each summand, the $j$th power sum of
the eigenvalues is an integral polynomial in the
elementary symmetric functions by the recursion in
Corollary~\ref{cor:typicalgroup}, hence a virtual
character by exterior and tensor powers. The power
map permutes the finite group since $j$ is prime
to its order. Apply the automorphism to the
promoted first trace identity to obtain success.

If $\pi$ has a solvable match then $W$ is already
irreducible by the start of
Proposition~\ref{prop:virtualind}, and the induced
match gives all the conclusions. Assume otherwise.
Sum \eqref{eq:pairoff} for all $a\ne0$. On each
remaining orbit the values $\chi(v)/\chi(w)$ are
uniform on $\mu_\ell$ in the prime limit, by
the ramification argument on $L_b$ and Chebotarev.
For $z\in\mu_\ell$ the sum of $z^a$ over $a\ne0$
is $\ell-1$ at $z=1$ and $-1$ otherwise. Its mean
absolute value is $2(\ell-1)/\ell$. Since
$|b_v b_w|\le4$ this gives
\[
                         m-1\le 8D_0/\ell .
\]
Alternatively add the off-diagonal expression
for $a=0$ on just the remaining orbits before
passing to the limit. On all $D$ orbits the
untwisted expression has lower limit at least
$-1$, since after restoring the diagonal it is
a sum of squares. Each omitted orbit contributes
zero or one to this limit, by prime orthogonality
of the two untwisted cuspidal base changes to
$L_b$ in Proposition~\ref{prop:virtualind}. Thus
the lower limit on the remaining orbits is at
least $-1-D+D_0$. The full sum of $z^a$ equals
$\ell\mathbf1_{z=1}$, of mean one. Consequently
\[
                   (\ell-1)(m-1)\le 1+D+3D_0.
\]
Either strict bound on $\ell$ gives $m=1$,
proving positivity and irreducibility.

\paragraph{The inertia spaces.}
Suppose now that $W$ is a genuine irreducible
success. Work in the joint finite quotient for $E$,
$W$, $\omega$ and the induction of $\chi$.
For $\omega$ use the intersection of the conjugates
in $G_K$ of its kernel in $G_F$.
Write $\zeta=e^{2\pi i/\ell}$. Choose an element
$t$ of $\ell$-power order in inertia at
$\mathfrak q\cap K$ with multiplier $\zeta$ at the
first embedding and one elsewhere. This exists by the
distinguished inertia argument and raising to a
power to remove the prime-to-$\ell$ part while
preserving the row. For a root of unity its
$\ell$-part means its component of $\ell$-power
order in the unique product of an $\ell$-power
root and a prime-to-$\ell$ root.

At every element fixing all embeddings the multiset
of $\ell$-parts of the eigenvalues of $W$ is
the row of multipliers with each entry repeated
twice. Indeed realize the conjugacy class by a
good prime outside the fixed exceptional sets
and use \eqref{eq:inducedgood}, since all original
roots belong to $\mu_M$. Thus for each conjugate
$x$ of $t$, in a unitary model
\[
                 W(x)=I+(\zeta-1)P_x
\]
with $P_x$ a rank-two orthogonal projection.
We prove that projections belonging to different
embeddings are orthogonal.

Let $x,y$ be conjugates for two different embeddings.
Both $W(xy)-I$ and $W(x^{-1}y)-I$ have rank at
most four. Exactly four eigenvalues in each case
have nontrivial $\ell$-part, so all remaining
eigenvalues are one. The four exceptional ones
are $\zeta$ times elements of $\mu_M$ in the
first case, and two each of $\zeta,\zeta^{-1}$
times elements of $\mu_M$ in the second case.
Writing $c=\tr(P_xP_y)$, multiplication of the
projection formulas gives, for some
$A,B,C\in\Q(\mu_M)$,
\begin{align*}
   \zeta C &= 4\zeta+(\zeta-1)^2c,\\
   \zeta A+\zeta^{-1}B
            &=2(\zeta+\zeta^{-1})+(2-\zeta-\zeta^{-1})c .
\end{align*}
Dividing the first by $\zeta$ and adding cancels
$c$. Since $1,\zeta,\zeta^{-1}$ are linearly
independent over $\Q(\mu_M)$ by the cyclotomic
argument and $\ell\ge5$, we get $C=4$ and $c=0$.
This is the squared Hilbert--Schmidt norm of
$P_x P_y$, proving orthogonality.

One space for each of the $d$ embeddings exhausts
the dimension. Thus all conjugates for a given
embedding have the same projection, since they are
orthogonal to all the other spaces.
Conjugation permutes these spaces in the given
action on the embeddings, so the first one has the
form $\chi\otimes Y$ over $G_F$ and
$W=J_\chi Y$, with $Y$ irreducible. The normal
subgroup $T$ generated by the conjugates acts by
the indicated coordinate scalars and surjects
onto $\mu_\ell^\Omega$ on the rows. Moreover $Y$
kills $T$, as does $\omega$. At the auxiliary
rational prime the whole grouped degree loss of
two is now accounted for by the two dimensions
moved by $t$, as in Proposition~\ref{prop:honestind}.
Thus all other coordinates there are unramified.
On the distinguished one the full inertia has
no invariants, but we must still show that
removing $\chi$ leaves it unramified.

Prescribe a finite character of $K$ equal to
$\chi_{\mathfrak q}^{-1}$ at $u=\mathfrak q\cap K$
using $K_u=F_{\mathfrak q}$, and trivial elsewhere
above the auxiliary rational prime, by
\cite[Theorem 2.2, p.~7]{WangGW}. Use its norm
pullback to twist simultaneously in the grouped
comparison preceding \eqref{eq:inducednorm}.
At $\mathfrak q$ the twist cancels. At the other
places over $u$ it is ramified, by unramified norm
pullback, so the two unramified objects there both
give factor one after the twist. Full degree at
$\mathfrak q$ is therefore forced by the total
degree. This proves unramifiedness there too.
Equation~\eqref{eq:inducednorm} gives the asserted
conductor norm.

\paragraph{Determinants and possible coincidences.}
Take any element $g$ of $G_F$, fixing the first
embedding. In the prescribed polynomial for its
conjugacy class, a cycle of length $f$ with
multiplier product $c\in\mu_\ell$ contributes all
$f$th roots of each of two numbers of $\ell$-part
$c$. Thus its multiset of $\ell$-parts is determined
by $c$ and $f$ alone, even if $\ell\mid f$.
Indeed a prime-to-$\ell$ root has an $f$th root
of prime-to-$\ell$ order. Use Chebotarev to
realize each class separately.

Vary just the first multiplier $z$ by multiplying
$g$ on the left by an element of $T$ whose row
is $\zeta$ there and one elsewhere. All other
cycles give unchanged multisets of $\ell$-parts.
In the induced expression $J_\chi Y$ their
matrices are unchanged as well, and the two roots
on the distinguished space are both multiplied
by $\zeta$. If $U$ is the multiset of $\ell$-parts
of the two eigenvalues of $Y(g)$, subtraction of
the two comparisons shows that $U-2[1]$ is
invariant under multiplication by $\zeta$.
Here $[1]$ denotes a point mass. This difference
is nonnegative away from one and has total mass
zero, hence vanishes.

Next prescribe the first multiplier $z$ and
choose the other multipliers so that the product
on every other cycle of length $f$ differs from
$z^f$. This can be done independently by $T$.
Then precisely the two roots at the first embedding
have $\ell$-part $z$. At a prime realizing this
class they are $z$ times the two local roots
of $\pi$ at the corresponding degree-one place.
On the finite side they are $z$ times the
eigenvalues of $Y(g)$, since $T$ is killed by
$Y$. Their untwisted product on the cuspidal
side is $\omega(g)$ since $T$ is killed by
$\omega$. This proves both assertions about
the roots and determinant.

If $\ell>d$, we can separate entire polynomials.
Each cycle of length $f$ contributes roots with
a common $\ell$-part $z$, uniquely determined by
$z^f=\chi(v)$ in $\mu_\ell$. For each $z$,
retain just the roots with that part on both
sides, then divide them by $z$. Thus
\begin{equation}\label{eq:splitorders}
 \prod_{\substack{v\mid u\\ \chi(v)=z^{f(v/u)}}}
       P_v(\pi,t^{f(v/u)})
 =
 \prod_{\substack{v\mid u\\ \chi(v)=z^{f(v/u)}}}
       P_v(Y,t^{f(v/u)}).
\end{equation}
In particular \eqref{eq:conjugateunion} holds with
every power of $\chi$, including the trivial
one, by replacing $t$ with $z^a t$ in each such
identity and multiplying. If the induced equality
is known at a specified place with all roots in
$\mu_M$ before induction, the argument works there
too.

For a sharper prime count use the first trace
alone. At a good $u$ group the fixed embeddings by
their multiplier $z$. If $c_z$ is the sum of the
untwisted trace discrepancies in that group, then
$\sum_{z\in\mu_\ell} z c_z=0$ with
$c_z\in\Q(\mu_M)$. Thus the $c_z$ are all equal
by the same cyclotomic argument. At a degree-one
prime of $F$ the distinguished discrepancy is zero
if its embedding has a unique multiplier and some
multiplier does not occur. The determinant is
already known.

Conditional on the permutation the row entries
are uniform independent elements of $\mu_\ell$
in the joint quotient over $F$, by the action
of $T$. Write $h$ for the number of fixed embeddings
including the distinguished one. The exceptional
probability is at most $(h-1)/\ell$ when $h<\ell$
by a union bound, and trivially so when $h>\ell$.
When $h=\ell$ the probability that the distinguished
multiplier is unique but some multiplier is
absent is
\[
      (1-1/\ell)^{\ell-1}
                 -(\ell-1)!/\ell^{\ell-1}\ \ge\ 1/\ell .
\]
For example the first term exceeds $1/e>1/3$
by $\log(1+x)<x$, while the second is at most
$2^{-(\ell-1)}$ by the arithmetic-geometric mean
inequality and $\ell\ge5$. Thus the same exceptional
bound holds. The event is conjugation invariant
over $F$. By Chebotarev its upper density is
at most $D/\ell$, since the mean number of fixed
embeddings other than $1$ under $H$ equals the number
$D$ of orbits, by counting stabilizers.
Higher absolute degrees have zero density.

\paragraph{If $Y$ has a match.}
Let $\tau$ be its cuspidal partner. If $\tau\ne\pi$,
pair the induced traces of $\pi\chi^a$ and
$\tau\chi^a$ for each $a\ne0$. They agree with the
same conjugate of $W$ at good primes, since the
roots of $Y$ lie in $\mu_M$, so each pairing
has mean one. The diagonal contribution is zero
by prime orthogonality over $F$. On each omitted
orbit the same two base changes as in
Proposition~\ref{prop:virtualind}, now starting
from $\pi$ and $\tau$, give zero contribution
by the ramification distinction. For $\tau$ the
argument applies without change in the absence
of a solvable match.

If $Y$ has solvable image,
use on its side the restriction of $Y$ to $L_b$,
realized by a cusp or a pair by Section~\ref{sec:split}.
In the pair case the pairing against the cusp on
the other side is zero. In the irreducible case
the local agreement for a match ensures the same
ramification distinction. The comparison is at
good primes of $L_b$ by the residue-degree formula.
Here $Y$ is unramified above the auxiliary
rational prime by the calculation already made.
Summing over $a\ne0$ gives $1\le8D_0/\ell$.
For another bound we use the simultaneous
equalities for all $a\ne0$.

Write $b,y$ for the trace vectors of $\pi,Y$
on the $h$ fixed embeddings at a good prime $u$.
Let $P$ be orthogonal projection in $\C^h$
onto the span of the vectors $(z_j^a)_j$,
$1\le a<\ell$, where $z_j$ are their multipliers.
Thus $P(y-b)=0$. The mean over $K$ of $\|y-b\|^2$
equals two and that of $\langle y-b,y\rangle$
equals one, by prime orthogonality over $F$.
Indeed the relative degrees larger than one are
negligible. Consequently Cauchy--Schwarz gives
\[
                  1/2\le {\cal M}_K\|(1-P)y\|^2 .
\]
The right side is a finite group average. Even
with the permutation and $y$ fixed, the $z_j$
are independent uniform elements of $\mu_\ell$,
by multiplication by $T$.

We prove the operator inequality
$\mathbb E(1-P)\le hI/(2\ell)$ under this
conditioning. The cases $h=0,1$ and $h\ge2\ell$
are immediate. For $2\le h<2\ell$ the expectation
has two scalar blocks by permutation symmetry,
the constants and their orthogonal complement.
Let $c$ be the number of distinct multipliers,
$p=\Pr(c=\ell)$. By finite Fourier inversion a
vector belongs to the kernel of $P$ exactly
when the sums on the $\ell$ fibers are all equal.
The trace of $1-P$ is therefore $h-c+\mathbf1_{c=\ell}$.
The eigenvalue $\lambda$ of the expectation on
constants comes entirely from $c=\ell$. In this
event the projection of the constant vector is
along the vector taking value $1/n_i$ on each
fiber of size $n_i$. Its contribution to the
Rayleigh quotient is $\ell^2/(h\sum_i 1/n_i)$,
so $p\ell/h\le\lambda\le p$.

For $h\ge\ell$ the number of missed multipliers
has mean $\mu=\ell(1-1/\ell)^h$ and variance
at most $\mu$, since the indicators for two
missed multipliers have nonpositive covariance.
Cauchy--Schwarz gives $p\le1/(1+\mu)$.
On $[\ell,2\ell]$ we have $h(1-1/\ell)^h>1$.
Indeed its logarithm is concave and the values
at the endpoints are at least $5(4/5)^5$ and
$10(4/5)^{10}$, respectively, since
$(1-1/x)^x$ increases for $x>1$ by differentiation.
Thus $\lambda\le h/(h+\ell)\le h/(2\ell)$.

For the complementary eigenvalue we need
\[
 R_h=\binom h2/\ell-h+\mathbb E c\ \ge\ p-\lambda .
\]
The left side is nonnegative since the number
of equal pairs is at least $h-c$. For $h\ge\ell$
its increments are
$R_{h+1}-R_h=h/\ell-1+(1-1/\ell)^h\ge1/\ell$.
This uses $(1-1/\ell)^\ell>1/\ell$ at the
first step. Hence $R_h\ge(h-\ell)/\ell$
in this range, whereas $p-\lambda\le1-\ell/h$.
This proves the operator bound.

It follows that
\[
 \frac12\le \frac{{\cal M}_K(h\|y\|^2)}{2\ell}
   =\frac{1+\displaystyle\sum_b
             \dim\operatorname{End}_{G_{L_b}}Y}{2\ell}
   \le\frac{1+4D}{2\ell} .
\]
Here the sum runs over all $D$ orbit representatives,
using the ordered pairs as in \eqref{eq:pairoff}
and Chebotarev for $|{\rm tr}\,Y|^2$ over $L_b$.
If the image of $Y$ is nonsolvable, then
$Y|_{G_{L_b}}$ stays irreducible for each omitted
orbit. Indeed the Galois closure of the tower
over $F$ is solvable, since each step has solvable
Galois closure and taking the compositum of its
conjugates preserves solvability. A reducible
restriction would have abelian image on the
corresponding normal subgroup, making the full
image solvable. Hence in this case one may
replace $4D$ by $D+3D_0$. This proves the
asserted implications.
\end{proof}

\begin{corollary}\label{cor:bigorder}
Suppose in case (2) there are successful comparisons
for infinitely many distinct auxiliary prime orders
$\ell$. The auxiliary primes and characters need not
be prescribed. There is a unique irreducible
rank-two Artin representation $Y$ with polynomials
matching $\pi$ on a set of natural density one.
It has the same determinant and conductor norm
as $\pi$, and gives every successful $W$ for
all sufficiently large $\ell$. Either it matches
almost everywhere or it is icosahedral and has
no cuspidal match.

More precisely, take any finite nonempty collection
of such sufficiently large distinct $\ell$. The
upper discrepancy density is bounded by
\begin{equation}\label{eq:bigdensity}
     \frac1{|H|}\sum_{g\in H}
       \prod_\ell\big(1-(1-1/\ell)^{h(g)-1}\big),
        \qquad h(g)=|\{b\in\Omega:gb=b\}|.
\end{equation}
\end{corollary}
\begin{proof}
One success supplies the fixed bound $M$ on the
orders, and hence Theorem~\ref{thm:bigorder}
applies for all sufficiently large $\ell$. Two
candidates of discrepancy densities with sum
less than $1/8$ must agree. Their squared trace
difference is at most $16$ everywhere, and its
mean would be two by Chebotarev and orthogonality
if they differed. Thus one $Y$ applies throughout,
giving the first assertion on letting $\ell$
tend to infinity. Uniqueness follows by Chebotarev.
The final alternative follows by the last assertion
of the theorem and the solvable case.

Choose one success for each chosen $\ell$ and
use the joint finite quotient. Conditional on the
permutation the different rows are independent.
Indeed over the kernel of the permutation the image
on all rows is a subgroup of the product of the
groups $\mu_\ell^\Omega$, projecting onto each
factor. As their orders are pairwise coprime,
the image is the whole product by divisibility
of its order. As $\ell>d$, a discrepancy
requires at least one of the other $h(g)-1$
fixed embeddings to have the distinguished
multiplier in each row. The conditional
probability of these simultaneous coincidences
gives \eqref{eq:bigdensity} by Chebotarev over $F$.
\end{proof}

\section{Unsuccessful induced descent and common zeros}\label{sec:inducedzeros}
\sectionopening{In this section, we keep the induced comparisons of Section~\ref{sec:induceddescent} and show what a failure of descent forces: power bounds for the successful comparisons (Theorems~\ref{thm:inducedcount} and~\ref{thm:individualorder}), many twists vanishing at a common point after passing to the normal closure (Theorem~\ref{thm:commonind} and Proposition~\ref{prop:rowlocal}), a common set of multiple zeros of positive density (Theorem~\ref{thm:multicommon}), bounds for a discrepancy lost in the normal closure (Theorem~\ref{thm:hiddenind}), and a match over $E$ when the conjugates differ by characters of coprime order (Theorem~\ref{thm:projectivecopies}, Corollaries~\ref{cor:projone} and~\ref{cor:primecommon}).}
\subsection{Power bounds for unsuccessful descent}
\label{ssec:testcount}
\sectionopening{In this subsection, we bound the count $\mathcal N_\ell(Q)$ assuming there is no match. Theorem~\ref{thm:inducedcount} treats $\ell=2$ and $\ell>2$ separately.}

Let $\mathcal N_\ell(Q)$ count the distinct rational primes
$p\le Q$ under auxiliary primes admitting a successful
comparison. We show that even among sets of relative density
zero, many possible sets of successes suffice for
descent. The conductors in the comparisons may grow without
any uniformity hypothesis on their exceptional Euler
factors.

For a fixed pair with one cuspidal and one
Artin member, both with bounded good roots,
use the following choices of $\beta$. We can
always take $\beta=1/2$. We may also take
$1/2<\beta<1$ if at a point with real part
$\beta$ the two primitive completed functions
have different orders after the same unitary
Hecke twist, possibly ramified. The point and
the twist can be fixed arbitrarily subject to
this condition.

\begin{lemma}\label{lem:manyaux}
Suppose the pair does not match and at almost
all places both root multisets lie on the unit
circle. For each such $\beta$ and all sufficiently
large $Z$, there are
\[
                  B\gg_\beta Z^\beta/\log Z
\]
distinct rational primes $\le Z$ supporting
an absolute degree-one place with nonzero trace
discrepancy. Any fixed finite set may be excluded.
\end{lemma}
\begin{proof}
At $\beta=1/2$ this is the contrapositive
of Corollary~\ref{cor:windowcyclic}, since each
rational prime supports at most $[F:\Q]$ places.
For $\beta>1/2$ apply Lemma~\ref{lem:residuewindow}
to the difference of the negative logarithmic
derivatives after the indicated twist. On the
Artin side expand into induced lines by Brauer
induction as in Proposition~\ref{prop:twists},
twisting the lines by norm pullback. This gives the
correct completed divisor, and the finite Euler
coefficients at good places. The estimates of
Lemma~\ref{lem:residuewindow} hold also for these
unitary lines by the imaginary translations in the
proof of Theorem~\ref{thm:finitehecke}. The degree-two
cuspidal twist is still unitary cuspidal.

The residue is nonzero. Thus the absolute sum
of the coefficients through $Z$ is $\gg Z^\beta$.
The powers of all primes in a fixed finite
exceptional set contribute $O(Z^\theta\log Z)$ with
some $0<\theta<1/2$ by the finite parameter
bounds preceding Lemma~\ref{lem:boundary}.
All other terms at proper rational prime powers
contribute $O(\sqrt Z\log^2 Z)$ by counting their
bases, since the roots have modulus one.
Each remaining term has modulus at most
$4[F:\Q]\log Z$ and requires a nonzero
degree-one discrepancy. This proves the claim.
\end{proof}

Put $j=1$ when $F/K$ is Galois with elementary
abelian $2$-group, including any quadratic extension.
In all other cases put $j=2$.

\begin{theorem}\label{thm:inducedcount}
Keep the assumptions of Theorem~\ref{thm:singleweil}.
If $X$ does not have a match, then for every $\epsilon>0$
and $Q\ge2$ we have
\[
 \mathcal N_\ell(Q)\ll_\epsilon
 \begin{cases}
 Q^{1-\beta/j+\epsilon} & \ell=2,\\
 (Q\log(2Q))^{2r/(2r+\beta)} &
                 \ell>2,\ r=[F(\mu_\ell):F].
 \end{cases}
\]
Here one can take $\beta=1/2$. If there are infinitely
many successes one may take any of the above choices
of $\beta$ for the resulting pair, allowing dependence
on the point and the twist.
The implied constants may depend on the fields, $X$
and $\ell$. In particular a limsup of the logarithmic
growth exponent strictly exceeding the corresponding
power suffices for an actual match.
\end{theorem}

\begin{proof}
We can suppose there are infinitely many successes.
Use the common $Y$ of Corollary~\ref{cor:infweil}.
The roots on both sides have modulus one
off a fixed finite set by the induced identity.
Apply Lemma~\ref{lem:manyaux}. For each counted
rational prime choose a prime $u$ of $K$ below
a place exhibiting the discrepancy, so that $Nu$
is this rational prime. Omit the fixed rational
supports of the ideals used below. Write $B$ for
the resulting number of $u$.

Take one successful $\chi_i$ for each of $N$ distinct
rational primes $p_i$ in $(Q,2Q]$ and assume $N$ large.
We shall also restrict to subcollections of at least a
fixed positive proportion when necessary, keeping the
letter $N$ for their size. For each $u$ counted above
choose $v\mid u$ of relative degree one with maximal
$|\Delta_v|$ among such places. Equation
\eqref{eq:onecoordinate} holds for every $i$ with
$p_i\ne Nu$ by the grouped functional equation and
the separation at $u$. This is essential since the
original finite exceptional sets could depend on $i$.
Multiplying by $\overline{\chi_i(v)}$ and summing over
these $i$ gives a $w\ne v$ of relative degree one over
$u$ with
\begin{equation}\label{eq:pairlarge}
      \left|\sum_{i:\,p_i\ne Nu}
                    \chi_i(w)\overline{\chi_i(v)}\right|
               \ge (N-1)/(d-1).
\end{equation}
Indeed the omitted column contributes at most one
index $i$ and all other discrepancies have modulus
at most $|\Delta_v|$. The pair may depend on the
subcollection.

\paragraph{Quadratic characters.}
We use the following consequence of the quadratic
large sieve over a fixed number field $k$.
For distinct odd prime ideals $\mathfrak p_i$ of norm
at most $2Q$ and primitive quadratic characters
$\nu_i$ trivial at infinity of those exact conductors,
we have for $M\ge2$
\begin{equation}\label{eq:GLsieve}
   \sum_{\substack{\mathfrak a\ {\rm squarefree}\\
        N\mathfrak a\le M,\ (\mathfrak a,\mathfrak c)=1}}
       \left|\sum_{i=1}^N \nu_i(\mathfrak a)\right|^2
     \ll_{k,\epsilon} (MQ)^\epsilon(M+Q)N
\end{equation}
with a fixed ideal $\mathfrak c$ depending on $k$, omitting
indices above its support. Characters here are zero on
ideals not coprime to the conductor.

We verify the family requirement of
\cite[Definition 1 and Theorem 1.1, pp.~1--2]{GoldLou}.
Choose a finite set $S$ of finite primes containing all
dyadic primes and generating the narrow class group.
That group is finite by the ordinary class number theorem
and the finite number of real sign patterns. For every
prime $\mathfrak p\notin S$ choose a totally positive
$\alpha_{\mathfrak p}$ generating $\mathfrak p$ outside
$S$. Extend the choice multiplicatively to ideals prime
to $S$. For squarefree $\mathfrak a$ let $\xi_{\mathfrak a}$
be the primitive quadratic character attached to
$k(\sqrt{\alpha_{\mathfrak a}})/k$, allowing the
trivial character. Its infinite type is trivial. Away
from $S$ its conductor is exactly $\mathfrak a$.
A unit gives a split or unramified quadratic extension
at an odd prime, and odd valuation gives tame ramification.
On the units the latter is the unique nontrivial
quadratic character of the residue field, since the
principal units are squares. The classes
\[
 [\mathfrak a]=(\alpha_{\mathfrak a}\bmod k_z^{\times 2})_{z\in S}
\]
give a homomorphism into a finite group. Local squares
contain a neighborhood of one by successive approximation
(or Newton iteration for $x^2-u$ with
$\operatorname{ord}_z(u-1)>2\operatorname{ord}_z(2)$),
and valuations need be taken only modulo two.
Thus one fixed $\mathfrak c$ supported on $S$, divisible
by all its primes, bounds all conductor parts there.

For coprime $\mathfrak a,\mathfrak b$, evaluate the
global character $\xi_{\mathfrak a}$ on the principal
idele $\alpha_{\mathfrak b}$. The product outside $S$
is $\xi_{\mathfrak a}(\mathfrak b)\xi_{\mathfrak b}(\mathfrak a)$.
Indeed at a prime of $\mathfrak a$ the residue symbol
of the unit $\alpha_{\mathfrak b}$ is exactly the
unramified Frobenius value of $\xi_{\mathfrak b}$.
The remaining product depends only on the two displayed
classes, by local reciprocity
\cite[Ch.~III, Theorem 4.4 and Ch.~V, Example 5.4]{CFT}.
This gives the required reciprocity law. For equal
classes, $\xi_{\mathfrak a}\xi_{\mathfrak b}$ is
trivial locally at $S$ and of exact conductor
$\mathfrak a\mathfrak b$ elsewhere. We have verified
all three properties of the family. Finally
$\nu_i/\xi_{\mathfrak p_i}$ has conductor dividing
$\mathfrak c$ and trivial infinite type, so has only
finitely many possibilities. Apply the cited theorem
in each fixed quotient class with coefficients supported
on its $\mathfrak p_i$, then apply Cauchy--Schwarz over
these finitely many classes. This proves \eqref{eq:GLsieve}.

For $j=2$ take $k=F$, $\nu_i=\chi_i$ and
$\mathfrak a=wv$ in \eqref{eq:pairlarge}, of norm at
most $Z^2$. The product gives the desired ratio since
the characters are quadratic, and distinct $u$ give
distinct squarefree ideals. When $p_i=Nu$ at most one
term of modulus at most one was omitted, which has
no effect on the lower bound $\gg_d N$ for large $N$.

For $j=1$ every $u$ under consideration splits in
$F/K$, since it has an unramified place above it
of relative degree one. Pass to a positive proportion
of the $u$ for which the same involution $\sigma$
interchanges the chosen $w,v$. Take $k=F^{\langle
\sigma\rangle}$ and $\mathfrak a=v\cap k$, of norm
$Nu$. Then $\mathfrak a\OO_F=wv$. Take
$\nu_i=\chi_i|_{\A_k^\times}$. The local degree
at $\mathfrak q_i$ is one and the other components
above its prime of $k$ are unramified. Thus the restricted
character has exact conductor $\mathfrak q_i\cap k$,
still of norm $p_i$, and takes the required product
value at $\mathfrak a$ for $p_i\ne Nu$. All exclusions
in the sieve can be made for the finitely many possible
$k$ at once. In both cases
\[
         BN^2\ll_\epsilon (MQ)^\epsilon(M+Q)N,
        \qquad M=Z^j .
\]
Take $M=Q$ and use the lower bound for $B$ to get
the two quadratic estimates, adjusting $\epsilon$
and summing geometric intervals.

\paragraph{Odd prime orders.}
We reverse the roles of the two primes and use characters
over the fixed field $L=F(\mu_\ell)$, of degree $r$ over
$F$. For each auxiliary $\mathfrak q_i$ fix a prime
$\mathfrak Q_i$ of $L$ above it. This has norm $p_i$.
For $w$ as in \eqref{eq:pairlarge} let $\rho_w$ be the
Kummer character on $G_L$ acting on an $\ell$th root of
$\alpha_w$ in \eqref{eq:idealcoords}. At
$\mathfrak Q_i$ with $p_i\ne Nu$ the element $\alpha_w$
is locally a unit after removing an $\ell$th power.
Arithmetic Frobenius on the root gives the
$(p_i-1)/\ell$ power of this unit on reduction. Thus
as before,
\[
 \chi_i(w)=\rho_w(\Frob_{\mathfrak Q_i})^{k_i}
               \prod_j\beta_{i,j}^{e_{w,j}} .
\]
Here we identify $\mu_\ell$ locally by reduction at
$\mathfrak Q_i$. If an $\ell$th power has to be removed,
one can take the power of an element of $F^\times$ of
the required valuation, so this evaluation agrees with
the ideal formula. Restrict the auxiliary primes to a
subcollection of proportion at least
$1/((\ell-1)\ell^s)$ on which the $k_i=k$ and the
$\beta_{i,j}$ are fixed, before choosing the pairs.
Take $Z<Q$ so that no index is lost at any $u$.
The character
\[
                     \eta_u=(\rho_w/\rho_v)^k
\]
then satisfies
$\left|\sum_i\eta_u(\mathfrak Q_i)\right|\gg_d N$
by \eqref{eq:pairlarge}.

Off the fixed primes over $\ell$ and the $\mathfrak b_j$,
the conductor of $\eta_u$ consists exactly of the primes
over $v$ and $w$, to exponent one. Indeed their valuations
in $\alpha_w/\alpha_v$ are $\pm1$ modulo $\ell$
since $L/F$ is unramified there. The extensions are
tamely ramified of degree $\ell$. At the other primes
away from the fixed set a unit representative gives an
unramified extension. At each fixed prime there are
only finitely many local $\ell$th power classes by
the same valuation and Newton argument as above, with
$\ell$ in place of two. In particular the norm of the
conductor is $\ll Z^{2r}$. For distinct $u,u'$ the
moving supports are disjoint, so the primitive character
inducing $\eta_u\overline{\eta_{u'}}$ is nontrivial
and has conductor norm $\ll Z^{4r}$. The difference
between the primitive and product conventions can
involve only the fixed primes.

We record the smooth character bound needed here.
For any nontrivial primitive finite-order Hecke
character $\nu$ of $L$, write $D=|d_L|N\mathfrak f_\nu$.
For fixed smooth compactly supported $\Phi$ on
$(0,\infty)$ and all $Q>0$,
\begin{equation}\label{eq:hekesmooth}
     \sum_{\mathfrak a}\nu(\mathfrak a)\Phi(N\mathfrak a/Q)
                      \ll_{\Phi,L}\sqrt D ,
\end{equation}
the sum being over integral ideals, with value zero
on ideals not prime to the conductor. To see this, note
that $L$ is totally imaginary and the gamma product is
$G(s)=\Gamma_\C(s)^{[L:\Q]/2}$. Put
$\widetilde\Phi(s)=\int_0^\infty\Phi(y)y^s\,dy/y$.
Mellin inversion on the line $2$, a shift to $-1$ and
the Hecke functional equation in Lemma~\ref{lem:boundary}
give the exact expression
\[
     \frac{\varepsilon_\nu Q}{\sqrt D}
        \sum_{\mathfrak a}\bar\nu(\mathfrak a)
                   \Psi(QN\mathfrak a/D),\qquad
 \Psi(x)=\frac1{2\pi i}\int_{(2)}
       \widetilde\Phi(1-s)\frac{G(s)}{G(1-s)}x^{-s}\,ds .
\]
There are no poles to cross for nontrivial $\nu$.
For each fixed $\nu$ the finite $L$-function has
polynomial growth in this strip. Indeed the boundary
lines have polynomial bounds by the functional equation,
absolute convergence and Stirling's estimate
\cite[\S5.11(i)--(ii)]{DLMF}. Apply the maximum
principle after division by a sufficiently high
power of $s+3$ and multiplication by $e^{\delta s^2}$,
then let $\delta\downarrow0$. The order-one bound for the
completion and Stirling justify the horizontal decay.
The Mellin transform decreases rapidly by integration
by parts. Moving the line in $\Psi$ also to $1/2$
gives $\Psi(x)\ll\min(x^{-1/2},x^{-2})$, now with
constants independent of $\nu$.

There are $O_L(y)$ ideals of norm at most $y$ for
$y\ge1$. Indeed in an integral basis, reducing a box
of more than $N\mathfrak a$ lattice points modulo
$\mathfrak a$ gives a nonzero $\alpha\in\mathfrak a$
of coordinates $O_L((N\mathfrak a)^{1/[L:\Q]})$ by
taking differences. Then $(\alpha)=\mathfrak a\mathfrak b$
with $N\mathfrak b=O_L(1)$, giving finitely many
possibilities for $\mathfrak b$ and $O_L(y)$ for
$\alpha$. Thus the sum of the absolute values of
$\Psi(QN\mathfrak a/D)$ is $O(D/Q)$ by geometric
intervals. This proves \eqref{eq:hekesmooth}.
Deleting any subset of the fixed primes preserves
the bound by inclusion-exclusion with rescaled $Q$.

Choose unit complex $c_u$ so that all
$c_u\sum_i\eta_u(\mathfrak Q_i)$ are positive real.
Take $\Phi\ge0$ as above and at least one on $[1,2]$.
Cauchy--Schwarz gives
\[
  B^2N
  \ll \sum_i\left|\sum_u c_u\eta_u(\mathfrak Q_i)\right|^2
  \le \sum_{\mathfrak a}\Phi(N\mathfrak a/Q)
               \left|\sum_u c_u\eta_u(\mathfrak a)\right|^2
  \ll BQ+B^2Z^{2r}.
\]
Here the diagonal uses the elementary ideal count and
each other term uses \eqref{eq:hekesmooth}. Therefore
$N\ll Q(\log Z)/Z^\beta+Z^{2r}$. Taking
$Z=(Q\log Q)^{1/(2r+\beta)}$ for sufficiently
large $Q$ and summing geometric intervals finishes
the proof.
\end{proof}

\begin{theorem}\label{thm:individualorder}
In case (2) suppose $\pi$ has no match.
At \emph{each} successful comparison of prime order
$\ell$ and prime conductor norm $p$ we have
\begin{equation}\label{eq:individ}
            \ell\ll p^{1-\beta/j}\log(2p)
\end{equation}
with $\beta=1/2$, uniformly in both primes.
For unbounded orders the estimate holds also
for each choice of $\beta$ in Lemma~\ref{lem:manyaux}
for the common pair, with the same dependence
as before. For $\beta=1/2$ and either $d=2$ or
$j=2$ we can replace $\log(2p)$ by
$(\log(2p))^{-A}$ for \emph{every} fixed $A>0$,
allowing dependence on $A$.
\end{theorem}
\begin{proof}
We can assume the orders are unbounded and work
only with sufficiently large $\ell$, since $p>\ell$
and $\beta<1$. Take the common $Y$ of
Corollary~\ref{cor:bigorder}. Let $\mathcal P$
be the rational primes supporting an absolute
degree-one discrepancy, omitting the fixed exceptional
primes for ramification, the roots in $\mu_M$, and
the field $F$. Given any successful $\chi$, for
every $s\in\mathcal P$ different from $p$ we can
choose distinct absolute degree-one primes $v_s,w_s$
over the same place of $K$ over $s$, such that
\begin{equation}\label{eq:collisionkernel}
                     \chi(v_s/w_s)=1 .
\end{equation}
Indeed at a discrepancy $v_s$ the grouped equation
\eqref{eq:onecoordinate} holds by the local separation
argument there, independently of the original
exceptional set for $W$. The discrepancies belong
to $\Q(\mu_M)$, and $\ell>d$ is prime to $M$.
As at \eqref{eq:splitorders}, the sum of discrepancies
at each fixed multiplier is zero, so there must be
a second occurrence. Here the first trace argument
alone suffices even without any knowledge at
relative degrees greater than one.

Put $X_0=c\,p^{1/j}$ with $0<c<1$ a sufficiently
small constant depending only on $F$. For $j=2$
retain all $s\in\mathcal P$ up to $X_0$. For $j=1$
partition them by the involution $\sigma$ carrying
$v_s$ to $w_s$ and use one part at a time. Consider
the sets $I$ of distinct retained primes with
$\prod_{s\in I}s\le X_0$. Put
\[
 V_I=\prod_{s\in I}v_s,\qquad W_I=\prod_{s\in I}w_s,
       \qquad \mathfrak a_I=V_I/W_I .
\]
We prove that the number of these sets in any
one part is $O_F((p-1)/\ell)$.

For any fractional ideal $\mathfrak a$ choose
$0\ne\gamma\in\mathfrak a$ with
$|\iota\gamma|\asymp_F(N\mathfrak a)^{1/[F:\Q]}$
at every embedding $\iota$. The upper bounds
follow by the lattice box argument following
\eqref{eq:hekesmooth}, after clearing denominators.
The lower bounds follow by multiplying, since
$|N_{F/\Q}\gamma|\ge N\mathfrak a$.
Thus $(\gamma)=\mathfrak a\mathfrak c$ with
$\mathfrak c$ integral in a fixed finite list.

For $j=2$ do this with $\mathfrak a_I$ and
take $\alpha_I=\gamma$. For $j=1$ use $V_I$ and
take $\alpha_I=\gamma/\sigma\gamma$. In both cases
all the conjugates of $\alpha_I$ are bounded,
and
\[
             (\alpha_I)=\mathfrak a_I\,\mathfrak b ,
\]
where $\mathfrak b$ belongs to a fixed finite list
of fractional ideals. Fix one value of $\mathfrak b$.
The $\alpha_I$ in this class are distinct since
their principal ideals determine the subsets $I$.
By \eqref{eq:collisionkernel} their principal
ideals all have the same $\chi$-value. Thus modulo
$\mathfrak q$ they belong to a single coset
of the kernel of the residue character $\lambda$
of order $\ell$ in the proof of
Theorem~\ref{thm:singleweil}. We have taken $p$
large enough to avoid the fixed ideals.

If two reductions coincide for $I\ne I'$, then
$\mathfrak q$ divides the integral ideal
\[
         (\alpha_I-\alpha_{I'})\, W_I W_{I'}\,
                     \mathfrak d ,
\]
where $\mathfrak d$ is a fixed common denominator
for the $\mathfrak b$. Its norm is $O_F(X_0^2)$.
For $j=1$ we also have
$\sigma\alpha_I=\alpha_I^{-1}$, so
$\sigma\mathfrak q$ divides the same ideal.
It is distinct from $\mathfrak q$ since the
completion there is $\Q_p$ and an automorphism
of $F$ fixing that place would act trivially on
this completion. In either case we obtain
$p^{2/j}\ll_F X_0^2$, impossible by choice of $c$.
Thus the reductions are distinct and their number
is at most $(p-1)/\ell$ in each class. Applying
this just to singletons and using
Lemma~\ref{lem:manyaux} gives \eqref{eq:individ}.

When $d=2$ or $j=2$ there is only one part. We
now prove that the number of allowed products
is $\gg_A\sqrt{X_0}(\log X_0)^A$. For large
integers $i$ put
\[
 H_i=\sum_{\substack{s\in\mathcal P\\
       \exp(2^{i-1})<s\le\exp(2^i)}} s^{-1/2}.
\]
We have $H_i\to\infty$. Otherwise along a bounded
subsequence the bounded discrepancies, with at
most $[F:\Q]$ places for each $s$, would give the
first estimate in \eqref{eq:wintrace} with
$Z=\exp(2^i)$ and $\delta=1/2$. This would be a
match.

Choose at most one prime from each such interval
with $2^i\le(\log X_0)/6$. Every resulting
product $m$ is at most $X_0^{1/3}$, while
\[
 \sum_m m^{-1/2}=\prod_i(1+H_i)
                         \gg_A(\log X_0)^{A+1},
\]
since eventually each factor exceeds $2^{A+1}$.
By the second criterion of \eqref{eq:wintrace}
we can append any of $\gg\sqrt{X_0/m}/\log X_0$
primes from $\mathcal P$ in
$((X_0/m)^{4/5},X_0/m]$, uniformly since
$X_0/m\ge X_0^{2/3}$. Each appended prime exceeds
$\sqrt{X_0}$, so every final product is counted
only once. Summation gives the claimed number
of products and proves the last assertion.
\end{proof}

\subsection{Common zeros forced by induced comparisons}
\label{ssec:commonind}
\sectionopening{In this subsection, we show that a discrepancy over the normal closure forces a common point $s_0$ independent of the finite collection of comparisons (Theorem~\ref{thm:commonind}).}

A successful comparison also imposes identities at a
\emph{fixed} divisor point as the twisting
character varies. We give a version in which
the field only has to be enlarged to the normal
closure. In particular for a Galois extension
no enlargement is needed.

Suppose we have a common pair $\pi,V$ over $F$
as in Corollary~\ref{cor:infweil} with infinitely
many successes or Corollary~\ref{cor:bigorder}.
Here $\pi$ is the cusp and $V$ the Artin member,
irrespective of the starting direction. The two
agree on a set of natural density one, and both
have all good roots in $\mu_M$ outside a fixed
finite set for some $M$. In the first case the
latter assertion follows by taking one successful
induced identity and raising the roots on each
cycle to the cycle length. We can use any comparisons
for which
\begin{equation}\label{eq:commonind}
       I_{\chi_i,u}(\pi,t)=I_{\chi_i,u}(V,t)
                         \qquad\text{at almost all }u .
\end{equation}
Allow different prime orders $\ell_i$, retaining
distinct underlying rational primes $p_i$.
The argument below works with just the stated
properties of the pair and the characters.

Let $E/K$ be the normal closure of $F/K$ and
assume $H=\Gal(E/F)$ solvable. Put
$R=V|_{G_E}$, and let $\Pi$ denote the base
change of $\pi$ to $E$ by cyclic steps. This
is $\pi$ itself when $F/K$ is Galois. A pair
of characters is allowed if the base change
splits.

\begin{theorem}\label{thm:commonind}
Suppose $\Pi$ and $R$ do not match. Then $R$
is icosahedral, $\Pi$ is cuspidal and neither
has a match. There exist a unitary character $\eta$
of $E$ unramified at every finite place and a
point $s_0$ with the following property. For
\emph{every} nonempty finite collection of comparisons
\eqref{eq:commonind}, form
\[
 L_*=
 \prod_{\ell_i\nmid M}\ell_i\,
 \cdot\!\!\!\prod_{\substack{\ell_i\mid M\\i\notin J}}\ell_i ,
\]
where $J$ removes the largest $d-1$ entries
from the list of orders dividing $M$, or all of
that list if it is shorter. Repeated orders are
counted with multiplicity.

At least $L_*/d$ distinct unitary twists of $R$
have a zero at $s_0$. The twists are products
of a $\Gal(E/K)$-conjugate of $\eta$ and a
finite character generated by ratios of
conjugate norm pullbacks of the $\chi_i$.
For the single positive line $(M_+,\lambda_+)$
of degree $12$ for $R$ in Lemma~\ref{lem:a5},
these yield as many distinct Hecke characters
$\lambda_+(\xi\circ N_{M_+/E})$ whose completed
functions vanish at $s_0$. In particular the
number grows at least as a fixed positive multiple
of $\prod_i\ell_i$. When every $\ell_i$ is prime
to $M$ one can take the full product as a lower
bound. More generally \eqref{eq:signedrow}
below is a second lower bound.

The same bounds hold simultaneously at
$\gg B\log B$ distinct nonreal points per
interval in the range of Theorem~\ref{thm:ampdiv},
for one fixed choice of $\eta$ unramified at all
finite places. The twists yielding zeros can
depend on the point.
\end{theorem}

\begin{proof}
For $b\in\Omega$ pull the $b$-transports of
$\pi,V,\chi_i$ over $bF$ up to $E$, obtaining
$\Pi_b,R_b,\theta_{i,b}$, respectively. Write
$1$ for the given embedding, so $\Pi_1=\Pi$
and $R_1=R$. The degree-one agreements pass
to a density-one set over $E$: each exceptional
prime of degree one downstairs accounts for at
most $[E:F]$ such primes upstairs and the
higher degrees have density zero. The same
argument applies at every intermediate field.

If $V$ has solvable image it has a match by
Section~\ref{sec:split}, necessarily $\pi$ by
the density-one uniqueness argument in
Corollary~\ref{cor:infweil}. This would give
a match over $E$. Thus the image remains
nonsolvable after restriction to $G_E$, since
the quotient by the restricted image is solvable.
In particular $R$ is irreducible with projective
image $A_5$. A first split into a pair during
base change would give two finite-order Hecke
characters by the bounded orders of the good
roots and Lemma~\ref{lem:means}, contradicting
the density-one agreement with an irreducible
finite representation by Chebotarev. Thus
$\Pi$ is cuspidal. Any match of either member
would have to be the other by the same uniqueness
argument. In particular by Proposition~\ref{prop:twists}
with polynomial one, there are $\eta$ as in the
statement and $s_0$ at which $\Lambda_E(s,R,\eta)$
has a pole. Put
\[
 D_b(\xi)=\ord_{s_0}\Lambda_E(s,\Pi_b\otimes\xi)
                  -\ord_{s_0}\Lambda_E(s,R_b,\xi).
\]
Then $D_1(\eta)>0$. Below only nonvanishing of
this integer is required.

To obtain many such points, choose a good prime
$w$ where the two polynomials differ and a
power $k=1$ or $2$ distinguishing them. At the rational
prime power $(Nw)^k$ the different places
contributing in the finite logarithmic derivative
correspond to distinct ideals of equal norm.
Thus by Lemma~\ref{lem:archsep} we can choose
a character $\eta$ unramified at all finite
places for which the coefficient of the difference
there is nonzero. As in Theorem~\ref{thm:finitehecke},
apply Theorem~\ref{thm:ampdiv} after expanding the
Artin term into Hecke lines with the norm twists.
This gives one fixed $\eta$ and the claimed number
of nonreal points with $D_1(\eta)\ne0$. This
second choice does not require the converse theorem.
The argument that follows applies to each of
these points without requiring the sign to be
the same.

\paragraph{A system of linear equations.}
For every unitary $\xi$ of $E$ we claim
\begin{equation}\label{eq:rowdivisor}
 \sum_{b\in\Omega} D_b(\xi\tau_{i,b})=0,
          \qquad \tau_{i,b}=\theta_{i,b}/\theta_{i,1}.
\end{equation}
Indeed at a good place $w$ of $E$ over $u$ of
$K$ raise all the roots in \eqref{eq:commonind}
to $f(w/u)$. A cycle of length $f=f(v/u)$
gives $f$ copies of the two twisted roots at
$v$ each raised to $f(w/u)/f$. These are exactly
the values at the $f$ embeddings in that cycle
by the residue-degree formula, since the
corresponding places of $bF$ are obtained by
restricting $w$. Now multiply all the roots by
$(\xi/\theta_{i,1})(w)$. This proves equality
of the two products of twisted Euler factors
almost everywhere on $E$. The quotient of
the corresponding completed products has no
divisor by the reflection argument preceding
\eqref{eq:inducednorm}. This argument applies
to unitary twists since the finite root bounds
and strict inequalities on real parts of gamma
shifts persist, and both functional equations
reflect across $\Re s=1/2$ as in
Proposition~\ref{prop:twists}. This proves
\eqref{eq:rowdivisor}.

Let $\Phi$ be the group generated by the
$\tau_{i,b}$ for $b\ne1$. These generators are
independent of orders $\ell_i$ for each row $i$.
Indeed in the normal closure the inertia at a
place over $\mathfrak q_i$ acts trivially on all
the $\theta$ except for $\theta_{i,1}$, on which
it has order $\ell_i$. The rational prime is
unramified in $E$ and $\mathfrak q_i$ has degree
one. The other embeddings over that prime restrict
to other primes, and unramified norm pullback
preserves ramification. Conjugating gives the
same assertion for every column. This proves
independence first for the $\theta$ and hence
for the indicated ratios. Also $\Phi$ is
stable under $\Gal(E/K)$, since it contains
every ratio in a single row.

\paragraph{Rows of orders dividing $M$.}
Use just these rows and their product group
$\Phi_0$. For $\phi\in\Phi_0$ put
$f_b(\phi)=D_b(\eta\phi)$. At each character
$\gamma$ of $\Phi_0$, finite Fourier transformation
of \eqref{eq:rowdivisor} gives
\[
        \sum_b\gamma(\tau_{i,b})\widehat f_b(\gamma)=0 ,
 \qquad \widehat f_b(\gamma)=
     \frac1{|\Phi_0|}\sum_{\phi\in\Phi_0}
                     f_b(\phi)\overline{\gamma(\phi)} .
\]
Thus on the support of $\widehat f_1$ the first
column lies in the span of the others. For
uniform $\gamma$ the first column consists of ones,
and all other entries are independent uniform
$\ell_i$th roots in their respective rows.
Multiplying each row by an independent uniform
$\ell_i$th root makes \emph{all} entries independent
uniform with no effect on the span condition.
Given the other columns, their span projects
injectively onto some at most $d-1$ coordinates
by elementary elimination. After fixing those
coordinates of the first column every other entry
is prescribed if the column lies in the span.
The probability is at most
$1/\prod_{\ell_i\mid M,\,i\notin J}\ell_i$.

For any nonzero function $f$ on a finite abelian
group $B$, the two support sizes of $f,\widehat f$
have product at least $|B|$. Indeed Fourier inversion
and Cauchy--Schwarz give
$\max|f|^2\le|\operatorname{supp}\widehat f|
\,|B|^{-1}\sum|f|^2$ by character orthogonality.
As $f_1(1)\ne0$, at least
$\prod_{\ell_i\mid M,\,i\notin J}\ell_i$ entries
of $f_1$ are nonzero. This includes the empty
list with trivial group.

\paragraph{Rows of orders prime to $M$.}
For any such row $i$ put $T_\psi D(\xi)=D(\xi\psi)$.
For each $1\le a<\ell_i$ we have
\begin{equation}\label{eq:altdivisor}
           \prod_{b\ne1}(1-T_{\tau_{i,b}^a})D_1=0 .
\end{equation}
To see this, work at good primes $w$ over $E$
after the residue-degree powers used above.
Before twisting, all roots for all embeddings
belong to $\mu_M$. Separate the twisted roots
by their $\ell_i$-parts, now simply the
$\theta_{i,b}(w)$ irrespective of the original
cycle lengths. If the first multiplier occurs
only once among embeddings then $\Pi_1$ and $R_1$
have equal roots at $w$. Otherwise
$\tau_{i,b}(w)=1$ for some $b\ne1$. In either
case the signed combination of twisted local
factors obtained on expanding the product in
\eqref{eq:altdivisor} cancels identically. In
the second case pair terms according as this
$b$ is used or omitted. Once more the quotient
of completions therefore has no divisor.
This proves \eqref{eq:altdivisor} even when
$\ell_i\le d$.

Given any $\xi$ with $D_1(\xi)\ne0$, each $a$
forces another nonzero value at some
$\xi\prod_{b\in S}\tau_{i,b}^a$, where
$\varnothing\ne S\subseteq\Omega\setminus\{1\}$:
otherwise just the constant term would survive.
The $\ell_i-1$ choices are disjoint by independence
of the column generators. Including the original
value gives at least $\ell_i$ choices. Starting
from the nonzero entries on $\eta\Phi_0$ and
applying this successively to the remaining rows
gives at least $L_*$ nonzero values on $\eta\Phi$.
The construction never identifies two earlier
choices since the rows are independent.

\paragraph{From signed orders to zeros.}
Choose one row $i$ of the full list. For each
of those $\phi$ with $D_1(\eta\phi)\ne0$ there
is a negative term in \eqref{eq:rowdivisor} with
$\xi=\eta\phi$. These give distinct indexed
pairs $(b,\eta\phi\tau_{i,b})$ because for fixed
$b$ the multiplication is injective. Each $R_b$
is a conjugate of $R$. Transport back by one
fixed automorphism for each $b$. There are at
least $L_*/d$ distinct twists of $R$ since
each twist occurs at most once per embedding.
Their orders are positive, by entireness of
the cuspidal completions.

There is another count which distinguishes signs
directly. Write $k$ for the number of rows of
order dividing $M$ and $L=\prod_{\ell_i\nmid M}\ell_i$.
We claim that for each sign there are at least
\begin{equation}\label{eq:signedrow}
 L\begin{cases}
    2^k&\text{if some }\ell_i\nmid M,\\
    2^{k-1}&\text{otherwise}
 \end{cases}
\end{equation}
distinct twists with a nonzero $D_1$ of that sign.
Indeed for any starting embedding $b$ we have
\[
      \sum_{c\in\Omega}
       D_c\big(\xi(\theta_{i,c}/\theta_{i,b})^a\big)=0
\]
for $a=1$, by \eqref{eq:rowdivisor} with a changed
twist. For $\ell_i\nmid M$ this holds for every
$a$ modulo $\ell_i$, including zero: group the
roots over $E$ by their $\ell_i$-parts as for
\eqref{eq:altdivisor}, then replace these parts
by their $a$th powers before taking the common
twist. In particular, when such a row exists
we can start with either sign among $D_b(\eta)$.

Choose a vector of exponents $a_i$, using any
residue for rows with $\ell_i\nmid M$, and either
zero or one on the others. In
a fixed order treat each nonzero entry in turn, replacing
a current indexed twist $(b,\xi)$ by
\[
      (c,\ \xi(\theta_{i,c}/\theta_{i,b})^{a_i})
\]
of opposite sign, possible by the displayed sum,
with $c\ne b$. To finish with the prescribed
sign choose the starting sign according to the
parity of the number of nonzero entries. When
there is no zero-power identity available, start
at $D_1(\eta)$ and take the half of the vectors
of the required parity.

Transport the final embedding to $1$ as above. The
resulting character determines all the exponents $a_i$.
Indeed $\eta$ and every transport of it are
unramified at the $p_i$. On inertia the independent
coordinates $\theta_{i,b}$ therefore recover the
full exponent vector after simultaneous relabelling.
Take the rows in reverse order, starting at the endpoint $1$. A
nonzero row has exponent $a_i$ at the current endpoint
and $-a_i$ at a single other embedding, the preceding
endpoint, even for order two. A zero row gives
no step. This proves injectivity and hence
\eqref{eq:signedrow}.

Finally the positive Hecke function in the statement
is, up to a nonvanishing exponential, the product
of the twisted Artin completion and the negative
Hecke function for the degree-ten entry, by
Lemma~\ref{lem:a5} and the induction formula
\eqref{eq:inductionanalytic}. The latter Hecke
function has no pole. Indeed a pole would require
the twisted line to be an imaginary norm power.
Removing that norm power downstairs, the character
of $E$ would have finite order, since its norm
pullback has finite order and restriction back to
the ideles of $E$ raises it to the tenth power.
Thus the line would extend to an abelian character
of $G_E$. This is impossible since the line takes
value $-1$ at the scalar $-1_2$, a commutator in
the image of $R$ by Lemma~\ref{lem:a5}. The line
is evaluated at a lift of this commutator that
is itself a commutator.

Also norm pullback to $M_+$ distinguishes the
twists of $E$. A character in its kernel has
order dividing twelve by the same restriction
argument and is trivial on $G_{M_+}$. It therefore
factors through the image of $R$ and is trivial
on the scalar subgroup contained in the stabilizer
of the inducing line. The quotient $A_5$ has
no nontrivial linear character. This proves
distinctness and completes the proof.
\end{proof}

At each of the negative order differences above
one can also use just the degree-sixty projective
field of $R$. Write $a$ for the cuspidal order,
$p,q$ for the positive and negative Hecke orders
in \eqref{eq:inductionanalytic}. Thus $D_1=a+q-p$.
By Proposition~\ref{prop:scalarzeros} the Hecke
function $H_\xi$ for the scalar character over the
projective field has order at least $2p$ and at
least $4q$. Indeed \eqref{eq:forced} expresses
its order both as twice the sum of three
nonnegative orders including $p$, and as $4q$
plus twice a nonnegative order. Hence
\[
     \ord_{s_0}H_\xi\ge -2D_1(\xi),\qquad
     \ord_{s_0}H_\xi+4a\ge 4D_1(\xi).
\]
Distinct twists remain distinct by perfectness
of $A_5$, as for $M_+$. In particular a negative
difference forces a multiple zero over this
fixed field, even for nonfinite unitary twists.

\begin{proposition}\label{prop:rowlocal}
Let $F/K$ be arbitrary and $\chi$ any finite
character of $F$. Suppose that at almost all $u$
\begin{equation}\label{eq:singlelocal}
             I_{\chi,u}(\pi,t)=I_{\chi,u}(V,t)
\end{equation}
for a unitary cusp $\pi$ and an irreducible
two-dimensional Artin representation $V$ over
$F$. All finite parameters $\rho_v$ of $\pi$
have finite image and zero monodromy. At $u$ finite
put $k=K_u$ and define
\[
    B_u=\bigoplus_{v\mid u}
           \Ind_{G_{F_v}}^{G_k}(\rho_v\otimes\chi_v),
    \qquad C_u=\bigoplus_{v\mid u}
           \Ind_{G_{F_v}}^{G_k}(V_v\otimes\chi_v)
\]
in the arithmetic convention. If $l/k$ is any
tower of cyclic prime-degree or arbitrary cubic extensions, then
for every representation $\sigma$ of $G_l$
of dimension two and finite image,
\begin{equation}\label{eq:lowtest}
 \langle B_u|_{G_l}-C_u|_{G_l},\sigma\rangle=0
\end{equation}
on a common finite quotient. In particular
\begin{enumerate}
 \item If $w$ lies over $u$ in the normal closure
 $E/K$ then $B_u|_{G_{E_w}}\simeq C_u|_{G_{E_w}}$.
 Equivalently at \emph{every} such $w$,
 \begin{equation}\label{eq:rowlocal}
       \bigoplus_b\rho_{b,w}\otimes\theta_{b,w}
             \ \simeq\
       \bigoplus_b V_{b,w}\otimes\theta_{b,w},
 \end{equation}
 where $b$ runs over the embeddings as before and the
 terms now denote just the local restrictions of
 the transports to $E_w$. This conclusion uses
 no global base change to $E$.
 \item If every $F_v/k$ above $u$ is such a
 tower, $B_u\simeq C_u$ already over $k$. This
 includes all $u$ for $F/K$ Galois. The same
 isomorphism holds if $D_0=0$ as defined in
 Proposition~\ref{prop:virtualind}.
 \item For arbitrary $F/K$ the restrictions
 of $B_u,C_u$ to wild inertia agree, and
 for every finite-image representation $\xi$ of
 $G_k$ of dimension at most two,
 \begin{equation}\label{eq:localrowcond}
   \sum_{v\mid u}f(v/u)c(\rho_v\otimes\chi_v\otimes\xi_v)
   =\sum_{v\mid u}f(v/u)c(V_v\otimes\chi_v\otimes\xi_v).
 \end{equation}
 Here $c$ is the Artin conductor exponent and
 $\xi_v=\xi|_{G_{F_v}}$.
\end{enumerate}
With two comparisons having disjoint rational supports
of ramification one gets the inertia comparison
in (1) and both assertions in (3) at every $u$
also with $\chi$ removed.
\end{proposition}
\begin{proof}
One equality \eqref{eq:singlelocal} already bounds
the orders of all good roots of $\pi$ off a
finite set, by the cycle formula. Its central
character has finite order by Lemma~\ref{lem:means}.
If $\pi$ has a solvable match, use its all-place
comparison with that finite representation. The
two twisted inductions to $K$ are isomorphic by
Chebotarev, so in particular $B_u\simeq C_u$ by
restriction to decomposition groups. We prove
(3) below also in this case. Otherwise all cyclic
base changes used below stay cuspidal, since a
first split would give two finite-order characters
and hence a solvable match downstairs, by
Lemma~\ref{lem:descent}.

\paragraph{The comparison after a local tower.}
First suppose every step of $l/k$ is cyclic of
prime degree. Realize it by a global cyclic tower $K'/K$
with a place $u'$ of completion $l$, by
\cite[Theorem 2.3, p.~7]{WangGW} at each step,
as in Theorem~\ref{thm:cubelocal}. Write
$F\otimes_K K'=\prod_a F_a$. Each $F_a/F$ is
again a tower of cyclic prime-degree steps after
omitting repetitions, by factoring the tensor
product at each step. Use the cuspidal base change
$\pi_a$ to $F_a$ and the restrictions $V_a,\chi_a$.
At almost every prime of $K'$ the products over
all $a$, grouped over that prime, agree for
$\pi_a\otimes\chi_a$ and $V_a\otimes\chi_a$.
Indeed raise the roots of \eqref{eq:singlelocal}
to the residue degree from $K$ to $K'$.
A cycle of length $f$ under the original Frobenius
splits under its $j$th power into $(j,f)$ cycles
of length $f/(j,f)$, each with cycle product
raised to $j/(j,f)$. This is exactly the
residue-degree formula for the factors of the
tensor product.

These grouped Euler polynomials agree also at
$u'$. We record the justification with the
extra generality used below. We may first tensor
both systems with a solvable two-dimensional
Artin representation of $G_{K'}$ restricted to
each $F_a$, using the corresponding cusp or
pair on the automorphic side. At a good prime
of $K'$ this simply multiplies every grouped
root by each of the two extra roots: on a cycle
of length $f'$ the extra local eigenvalues are
their $f'$th powers. The tensor lifts for two
cusps have the local Rankin--Selberg factors
at every finite place and are sums of unitary
cusps by \cite[Theorem M, p.~54, Theorem 2.2.4
and (2.2.5), p.~51]{RamSL2}. For a pair just
take two ordinary twists.

In either comparison twist further by the norm
pullbacks from $K'$ of the unramified characters
of Lemma~\ref{lem:archsep}. The quotient of the
completed products has zero divisor by reflection,
using the strict root and gamma bounds as in
Lemma~\ref{lem:averagelocal} and expansion of
finite characters into induced lines. The vertical
progression argument there gives the equality
grouped over each rational prime. In the
coefficient at $p^j$ a place $z$ of $K'$ over $p$
of absolute degree $f_z$ dividing $j$ contributes
with weight given by the twisting character on
$z^{j/f_z}$. These ideals are distinct of equal
norm, so interpolation over $K'$ gives equality
of the grouped logarithmic derivatives at each
$z$, hence equality of the polynomials, including
at $u'$. This uses no tensor lift between cusps
over different fields.

\paragraph{Finiteness and local comparison.}
First take $l/k$ finite Galois containing $E_w$
and killing the restrictions of all the $V_v$
and $\chi_v$ in the corresponding embeddings.
Such an $l$ is reachable by a cyclic tower since
local finite Galois groups are solvable by the
ramification filtration \cite[Corollary 7.59]{ANT}.
Over $u'$ all factors have completion $l$ and
the grouped polynomial on the finite side is
$(1-t)^{2d}$. Thus every summand on the cuspidal
side has full degree two and both roots equal to
one. This gives trivial inertia, zero monodromy
and trivial semisimple Frobenius. Descend finite
image and zero monodromy along the cyclic steps
as in the proof of Theorem~\ref{thm:cubelocal}.
Special representations remain special, and in
the principal and supercuspidal cases the parameter
restricts to the one upstairs, so finiteness
descends by finite index. We can now use the
restriction rule along any of these local towers.

Return to any prescribed $l/k$ as in
\eqref{eq:lowtest}. Globalize $\sigma^\vee$ over
$K'$ at $u'$ by Lemma~\ref{lem:solvglobal}. Use
the grouped tensor comparison above with that
solvable representation. We compute the two
multiplicities at $t=1$ in the common polynomial.
The local factors of $F\otimes_K K'$ over $u'$
are precisely those of
$\prod_{v\mid u}(F_v\otimes_k l)$. They correspond
to orbits of $G_l$ on the embeddings of the
$F_v$ over $k$. Restriction of the induced
representation on each orbit gives induction
from its stabilizer of the transported local
parameter restricted to that stabilizer. This
follows by decomposing the coset spaces in the
definition of induction. Tensoring by $\sigma^\vee$
commutes with this decomposition, with restriction
on each stabilizer.

The local tensor factors are the Weil tensor
factors by \cite[Theorem 1.2.2(2)--(5), p.~13 and
\S3.2.1, p.~37]{Wed}, since the globalized
solvable representation has its prescribed
parameters also at the ramified places by
\cite[Proposition 1.5]{MR} or the line
calculation. The order at $t=1$ of each local
inverse polynomial counts the multiplicity of
the trivial representation by taking inertia
invariants and then the eigenspace of Frobenius
of eigenvalue one. Replacing $t$ by a positive
integral power preserves this order. Thus by
Frobenius reciprocity the two orders in the
grouped comparison are exactly
$\langle B_u|_{G_l},\sigma\rangle$ and
$\langle C_u|_{G_l},\sigma\rangle$.
This proves \eqref{eq:lowtest} for cyclic steps.

\paragraph{A nonnormal cubic step.}
We verify the restriction rule at finite places
for the cubic base changes in the proof of
Proposition~\ref{prop:virtualind}, in the present
finite-parameter situation. This needs a separate
argument since \cite[Theorem 1, p.~172]{MaoRallis}
specifies the finite components by a condition
almost everywhere.

Write $M/L$ for such a nonnormal cubic step and
$Q/L$ for the quadratic subfield of its normal
closure $P/L$. Denote the cusp at the start by
$\pi_L$, its base changes by subscripts, and
fix a finite place $z$ of $L$ with local finite
parameter $\rho$. Over $P$ the cyclic base change
from $M$ coincides with the successive cyclic
base change through $Q$, since the unramified
root formulas coincide almost everywhere. All
these cusps exist and stay cuspidal by the tower
argument in Proposition~\ref{prop:virtualind}
and the bounded orders of the good roots.
Thus for each $w\mid z$ of $M$ the parameter
$\rho'_w$ of $(\pi_M)_w$ is finite, by descent
through $P/M$ as above. Put $\rho_w=\rho|_{G_{M_w}}$.
The two have the same determinant by the central
character assertion in the definition immediately
before \cite[Theorem 1]{MaoRallis} and local
reciprocity.

Globalize $\rho^\vee$ at $z$ to a solvable
two-dimensional Artin representation $\tau$ over
$L$ by Lemma~\ref{lem:solvglobal}. Use the
corresponding cusp or pair over each field by
restricting the Artin representation first. We
use a nontrivial character $\lambda$ of
$\Gal(P/Q)$, identified with a Hecke character
of $Q$. Compare the following products, the
subscript on an $L$-function denoting its field,
\[
 \begin{aligned}
  &L_M(s,\pi_M\times\tau|_{G_M}),\\
  &L_L(s,\pi_L\times\tau)\,
     L_Q(s,\pi_Q\times(\tau|_{G_Q}\otimes\lambda)).
 \end{aligned}
\]
At good places the equality grouped over $L$
is the permutation identity
\[
       \Ind_{G_M}^{G_L}1
              =1\oplus\Ind_{G_Q}^{G_L}\lambda .
\]
Indeed the permutation character on three
letters has values $3,1,0$ at the identity,
transpositions and three-cycles, as does the
right side. The root formula for induction then
gives the equality. The same grouped tensor
comparison with unramified twists and interpolation
as above gives equality of the grouped finite
polynomials at $z$. All the tensor products here
use two degree-two objects or ordinary twists.

Take multiplicities at $t=1$. The first product
gives $\sum_{w\mid z}\langle\rho'_w,\rho_w\rangle$.
In the second product the parameter of $\pi_Q$
at each place above $z$ is the restriction of
$\rho$ by cyclic base change. Hence, restricting
the permutation identity to the decomposition
group and applying Frobenius reciprocity, this
product gives $\sum_{w\mid z}\langle\rho_w,\rho_w\rangle$.
For two semisimple representations of dimension
two and the same determinant, any common irreducible
summand gives an isomorphism. A common line forces
the complementary characters to coincide.
Consequently each term in the first sum is either
zero or the corresponding term in the second,
which is positive. Equality forces
$\rho'_w\simeq\rho_w$ at every $w\mid z$.

\paragraph{Enlarging the comparisons.}
We can now allow nonnormal cubic steps as well
in the tower for $l/k$. To globalize such a step,
approximate the monic minimal polynomial of a
local generator by a monic cubic with coefficients
in the current number field. At a simple root,
sufficiently close coefficients yield a nearby
root in the local cubic field by Newton iteration.
That root still generates, since linear independence
of its first three powers starting with $1$ is
open by the determinant criterion in a fixed
local basis. Thus the new cubic is irreducible
already locally and gives the prescribed completion.
In forming the $F_a$ the resulting steps have
degrees one, two or three. The preceding paragraph
and cyclic base change therefore supply every
finite restriction rule used in \eqref{eq:lowtest}.
This proves \eqref{eq:lowtest} for the enlarged
class of towers.

We can also take $K'=F$ if $D_0=0$ in the sense
of Proposition~\ref{prop:virtualind}. Indeed
the factors of $F\otimes_K F$ are the diagonal
field and the composita $L_b$ there, with the
two embeddings of $F$ given by $1$ and $b$.
This follows from the orbits of the stabilizer of
one embedding on the whole set. The tower assumption
on each factor supplies the required base change
from the first copy. The comparison over the
second copy needs only the unramified cycle formula
and the ability to globalize a comparison at any of its
completions. We obtain \eqref{eq:lowtest} with
$l=F_v$ for every $v\mid u$, even when that local
extension does not have one of the prescribed
towers.

For (1) take $l=E_w$, which is Galois over $k$.
The two restrictions are now sums of two-dimensional
representations, one for each embedding, because
$l$ contains all local conjugate fields. Their
difference pairs to zero with every summand
and hence with itself. For (2) take each $F_v$
in place of $l$ and the two corresponding inducing
representations in place of $\sigma$. Frobenius
reciprocity again gives zero squared norm for
the difference over $k$. If $F/K$ is Galois each
completion is a solvable Galois extension of $k$,
so these comparisons are available.

\paragraph{Wild inertia and conductors.}
Work on a finite Galois quotient $\Gamma$ over
$k$ containing all the local fields and recording
the given data. We can compare restrictions to any subnormal
subgroup of $\Gamma$, since the intervening
solvable quotients admit series with cyclic
prime-order factors. Lines can be compared by
doubling them in \eqref{eq:lowtest}. In particular
we get equality of characters on the wild inertia
group $\Gamma_1$. Every cyclic subgroup of it is
subnormal, since $\Gamma_1$ is a normal $p$-group
for the residue characteristic $p$. Indeed in a
finite $p$-group every proper subgroup is properly
contained in its normalizer, as follows by letting
it act on its cosets and counting fixed points
modulo $p$. Iterate and use all the line
characters of each cyclic subgroup. This proves
the asserted isomorphism on wild inertia.

For the conductor comparison include $\xi$ in
the finite quotient. For every lower ramification
group $\Gamma_i$, $i\ge0$, use its normality and
twist by $\xi^\vee|_{\Gamma_i}$ to get
\[
       \dim(B_u\otimes\xi)^{\Gamma_i}
          =\dim(C_u\otimes\xi)^{\Gamma_i}.
\]
Let $H_v$ correspond to $F_v$. For a representation
$T_v$ of $H_v$ one has
\[
 \dim(\Ind_{H_v}^\Gamma T_v)^{\Gamma_i}
   =\frac{[\Gamma:H_v]}{[\Gamma_i:\Gamma_i\cap H_v]}
                            \dim T_v^{\Gamma_i\cap H_v}.
\]
In fact every orbit on the cosets has the indicated
common length in the denominator, and an invariant
section is determined on that orbit by one value
fixed by its stabilizer. Normality identifies its
space of choices with the stated invariant space.
Apply this to the two respective inducing
representations tensored by $\xi_v$. Subtract
and multiply by $|\Gamma_i|/|\Gamma_0|$.
The coefficient of the difference of the
$H_v$-invariant dimensions at level $i$, meaning
the dimensions fixed by $H_v\cap\Gamma_i$, is
\[
  [\Gamma:H_v]\frac{|\Gamma_i\cap H_v|}{|\Gamma_0|}
       = f(v/u)\frac{|\Gamma_i\cap H_v|}{|\Gamma_0\cap H_v|}.
\]
Here $[\Gamma_0:\Gamma_0\cap H_v]=e(v/u)$, and
the intersection gives the lower groups over
$F_v$ by their congruence definition. Since
ranks agree, summing the differences gives
\eqref{eq:localrowcond} by \eqref{eq:art}, with
$2$ there replaced by the dimension of the
representation. At a rational prime where a comparison
is unramified the twist $\chi$ is trivial on
inertia in every inducing group. Both inertia
restrictions of the induced representations are
unchanged on deleting it by the same orbit
decomposition. This proves the final assertion.
\end{proof}

\subsection{A common set of multiple zeros of positive density}
\label{ssec:multicommon}
\sectionopening{In this subsection, we pass from finite collections to an infinite family over distinct rational primes. Theorem~\ref{thm:multicommon} gives a positive density of common multiple zeros under the discrepancy hypothesis.}

We now vary the divisor point. The field in the
following theorem is fixed before any of the new
twists are taken. The characters used may have very
large conductors even compared to their orders.

\begin{theorem}\label{thm:multicommon}
In Theorem~\ref{thm:commonind} suppose that there
is an infinite family of comparisons \eqref{eq:commonind}
over distinct rational primes and that $\Pi,R$
do not match. There are an integer $1\le r\le d-1$,
a fixed finite Galois extension $N/K$ containing
$E$, a finite set of excluded indices, and a set $\mathcal Z$ of
nonreal points in $0\le\Re s\le1$ such that
\begin{equation}\label{eq:multicommon}
 \#\{s\in\mathcal Z:T<\Im s<T+B\}\gg B\log B
\end{equation}
in the range of Theorem~\ref{thm:ampdiv}
with $B$ in place of $H$. The same holds for
the lower intervals. All of the following hold
at \emph{every} $s\in\mathcal Z$.

\begin{enumerate}
 \item The function $\zeta_N$ has a zero of
 multiplicity at least two. For each nonexcluded
 $i$, so does at least one of the Hecke functions
 over $N$ for the characters
 \[
       \tau_{i,b}\circ N_{N/E},\qquad b\ne1 .
 \]
 One need only use one representative of each
 $H$-orbit, hence at most $D$ functions.
 \item For a finite set $A$ of nonexcluded indices
 let $\Phi_A$ be the group generated by all the
 $\tau_{i,b}$ for $i\in A$. Its norm pullback
 to $N$ has order $\prod_{i\in A}\ell_i^{d-1}$.
 At least $\prod_{i\in A}\ell_i^{d-r}$ of these
 characters give Hecke functions vanishing to
 order at least two at $s$. In particular the
 zeta function of the abelian extension of $N$
 cut out by this group vanishes to order at least
 $2\prod_{i\in A}\ell_i^{d-r}$ there.
\end{enumerate}
For $r=1$, in particular for $d=2$, every character
of the group in (2) works at every point in
$\mathcal Z$. Keeping $\mathcal Z$ fixed and
enlarging $N$ and the finite exclusions, one may
replace the lower multiplicity two throughout
by any prescribed integer.
\end{theorem}

\begin{proof}
\noindent\emph{Choosing a finite set of rows.}
For a prime $w$ of $E$ and $k\ge1$ write
$\Delta_b(w,k)$ for the difference of the $k$th
power traces of $\Pi_b$ and $R_b$. Use places
where all these objects are unramified. For each
fixed comparison $i$, off a finite set of places we have
\begin{equation}\label{eq:annrow}
      \sum_b\tau_{i,b}(w)^k\Delta_b(w,k)=0
                           \quad\text{for every }k\ge1
\end{equation}
by the good product identity over $E$. The
exceptional set can depend on $i$.

Among finite sets $I$ of indices choose a largest
possible \emph{rank} $r$ of a row pattern
\[
        z_i=(\tau_{i,b}(w)^k)_{b\in\Omega},
                     \qquad i\in I ,
\]
occurring at infinitely many distinct $w$ with
$\Delta_1(w,k)\ne0$, with $k$ allowed to vary.
This is possible since there are infinitely many
discrepancies, hence infinitely many such places
already with $k=1$ or $2$. Each fixed finite
list has only finitely many patterns. By
\eqref{eq:annrow} the rank is at most $d-1$
and we can take $r\ge1$. Keep just $r$ independent
rows and fix their pattern. Choose a vector
$(c_b)_b$ with $c_1\ne0$ annihilated by these rows,
possible by taking one associated discrepancy vector.

For each other fixed $i$, at all but finitely
many $w$, \emph{every} $k$ with this same pattern
and $\Delta_1(w,k)\ne0$ satisfies
\begin{equation}\label{eq:extendpattern}
                \sum_b c_b\,\tau_{i,b}(w)^k=0 .
\end{equation}
Otherwise one of the finitely many extending rows
outside the old span would occur at infinitely many
distinct places, contradicting maximality. This
is why we maximized among recurring patterns.

\paragraph{A nonzero projected difference.}
The pattern prescribes a character $\gamma$
of the finite group $\Phi_I$ by
$\gamma(\tau_{i,b})=z_{i,b}$. For variable
$s$ and any finite character $\xi$ of $E$ put
\[
 F_s(\xi)=\frac1{|\Phi_I|}
          \sum_{\nu\in\Phi_I}\overline{\gamma(\nu)}
                    D_{1,s}(\xi\nu),
\]
where $D_{b,s}$ denotes the order difference at
$s$ in place of $s_0$. In the corresponding
combination of finite negative logarithmic derivatives
the coefficient from a good $w^k$ is
\[
  \xi(w)^k\,\Delta_1(w,k)\log Nw
      \ \mathbf1_{\{\nu(w)^k=\gamma(\nu)
                                 \ \forall\nu\in\Phi_I\}}
\]
by character orthogonality. Choose a pair $w,k$ realizing
the pattern over an odd rational prime away
from all fixed bad supports. By weak approximation
take a totally even quadratic or trivial twist
$\eta_0$ locally trivial at $w$ and ramified at
every other place over that rational prime, as in
Corollary~\ref{cor:shortdiv}. Thus for $\xi=\eta_0$
the series has nonzero coefficient at $(Nw)^k$:
every other possible place contributes zero,
including after all the $\nu$ twists. Applying
Theorem~\ref{thm:ampdiv}, with the Artin terms
expanded into lines as in that corollary, gives
\eqref{eq:multicommon} for the nonreal points
where $F_s(\eta_0)\ne0$. They lie in the closed
strip by absolute convergence and the functional
equations.

For every $i\notin I$ and every finite $\xi$ we have
\begin{equation}\label{eq:rowtransfer}
                 \sum_b c_b F_s(\xi\tau_{i,b})=0 .
\end{equation}
Indeed by \eqref{eq:extendpattern} the associated
finite logarithmic derivative combination is
supported over finitely many rational primes.
Its completion has zero residues by reflection
as in Lemma~\ref{lem:averagelocal}. This argument
allows complex $c_b$ and complex projection
weights because each individual order is unchanged
by reflection in the critical line. Thus the same
set $\mathcal Z$ works for every subsequent index,
with no uniformity needed in the original exclusions.

\paragraph{Moving in one coordinate at a time.}
Fix $s\in\mathcal Z$. Equation~\eqref{eq:rowtransfer}
at $\eta_0$ gives $F_s(\eta_0\tau_{i,b})\ne0$
for some $b\ne1$, since $c_1\ne0$.
For the larger count, let $W$ be the span of
the $r$ chosen rows. The recurrence
\eqref{eq:rowtransfer} holds for \emph{every}
vector annihilating $W$, since each additional
row in \eqref{eq:extendpattern} belongs to $W$
apart from finitely many places on that pattern.
Choose $r$ coordinate positions $J$ including $1$
such that $W\to\C^J$ is an isomorphism. This is
possible since the rows have first entry one.
For every $b_*\notin J$ express coordinate $b_*$
on $W$ through the coordinates in $J$. Use this
relation in \eqref{eq:rowtransfer} at
$\xi/\tau_{i,b_*}$. Whenever $F_s(\xi)\ne0$,
some $b\in J$ gives
\[
              F_s(\xi\tau_{i,b}/\tau_{i,b_*})\ne0 .
\]
This lowers the exponent at $(i,b_*)$ by one
without changing any other exponent outside $J$.
Consequently for any simultaneous prescription of
the exponents at all $(i,b_*)$, $i\in A$, $b_*\notin J$,
there exists $\phi\in\Phi_A$ having these exponents
with $F_s(\eta_0\phi)\ne0$. Simply start at $\eta_0$
and treat the coordinates in turn. This gives
$\prod_{i\in A}\ell_i^{d-r}$ choices without any
restriction on the orders.

\paragraph{Passing to a single field.}
Fix $i_0\in I$. Whenever $F_s(\eta_0\phi)\ne0$,
there exists $\nu\in\Phi_I$ for which
$D_{1,s}(\eta_0\nu\phi)\ne0$. By
\eqref{eq:rowdivisor} with row $i_0$ there is
some $b$, possibly $1$, with
\[
        D_{b,s}(\eta_0\nu\tau_{i_0,b}\phi)<0 .
\]
In particular the Artin function for $U$ twisted
by $\phi$ has a zero there for some member of the
\emph{fixed finite list}
\[
          U=R_b\otimes\eta_0\nu\tau_{i_0,b},
                    \qquad b\in\Omega,\quad\nu\in\Phi_I .
\]
Here all the $U$ are irreducible of dimension
two. Take $N$ to be a finite Galois extension
of $K$ containing $E$ and the kernel fields of
these representations. Exclude $I$ and all indices
whose rational prime ramifies in $N$. The remaining
generators stay independent after norm pullback
by the same inertia argument, since $N/E$ is
unramified there.

We spell out the multiplicity argument, following
Heilbronn \cite[pp.~871--872]{Heilbronn}. Write
$\Gamma=\Gal(N/E)$ and form on it the class function
\[
     h_\phi=\sum_{\rho\in\operatorname{Irr}(\Gamma)}
                  \ord_s\Lambda_E(\,\cdot\,,\rho,\phi)
                               \,\chi_\rho .
\]
For a cyclic subgroup $C$ and any line $\lambda$
of $C$, the multiplicity of $\lambda$ in
$h_\phi|_C$ is the order of the Hecke function
over $N^C$ for $\lambda(\phi\circ N_{N^C/E})$.
This follows by Frobenius reciprocity, additivity
of orders and the induction calculation of
\eqref{eq:inductionanalytic}. It is nonnegative
since $s$ is nonreal and all characters here
have finite order. Thus $|h_\phi(g)|\le h_\phi(1)$
for every $g$, by taking $C=\langle g\rangle$.
For $C=1$ we get
\[
       h_\phi(1)=\ord_s\Lambda_N(\,\cdot\,,
                                   \phi\circ N_{N/E}).
\]
The positive coefficient of $U$ gives
\[
    1\le \langle h_\phi,\chi_U\rangle
         \le h_\phi(1)\frac1{|\Gamma|}
                    \sum_{g\in\Gamma}|\chi_U(g)|
         < h_\phi(1).
\]
Indeed the character has squared norm one and
nonconstant modulus since its value at the
identity is two. Hence the order is at least two.

Apply this to $\phi=1$, to the single-row
choices and then to the simultaneous choices
above. For the first assertion note that
$H$ permutes the ratios within its orbits,
and the induced conjugations of $N$ preserve
the Hecke functions. At nonreal $s$ the gamma
factors of finite-order characters are regular
and nonzero. The zeta assertion in (2) follows
by decomposing the regular character of the
abelian group into lines and applying induction.
All orders in this product are nonnegative.

Finally fix any finite set $A_0$ of nonexcluded
rows. Enlarge $N$ to the abelian extension $N'$
cut out by the norm pullback of $\Phi_{A_0}$ and
exclude the rows in $A_0$ as well. This field is
Galois over $K$ since the ratio group is stable
under conjugation. At the other rows $N'/N$ is
unramified since all the generating characters
are. Each previously obtained nonzero value
$F_s(\eta_0\phi)$ using only those other rows
gives at least $\prod_{i\in A_0}\ell_i^{d-r}$
nonzero values $F_s(\eta_0\phi\phi')$ with
$\phi'\in\Phi_{A_0}$ by the same coordinate
moves. By induction, the Hecke function for
$\phi\circ N_{N'/E}$ is the product over $\phi'$
of the functions for $(\phi\phi')\circ N_{N/E}$,
up to a nonvanishing exponential. Thus with the
same $\mathcal Z$ we have multiplied the guaranteed
multiplicity by at least
$\prod_{i\in A_0}\ell_i^{d-r}$, arbitrarily large.
For $r=1$ this factor is $[N':N]$.
\end{proof}

The conclusion concerns actual common multiple
zeros, with no assertion of independence of the
different Hecke functions at these points.
A bound excluding \eqref{eq:multicommon} for
the indicated family would therefore give a
match over $E$.

\subsection{A discrepancy lost in the normal closure}
\label{ssec:invisind}
\sectionopening{In this subsection, we consider a discrepancy over $F$ which disappears over $E$. Theorem~\ref{thm:hiddenind} attaches to it an element of prime power order fixing at least two embeddings.}

We now consider the other case. Keep the common
pair of Subsection~\ref{ssec:commonind}, including
the density-one agreement, the bound $M$ on root
orders in the sense of divisibility, solvability
of $H$ and at least one equality
\eqref{eq:commonind}. Suppose that $\pi,V$ do
not match over $F$ but that their lifts match
over $E$. The following argument needs base
change of the cusp from just one distinguished
field. In particular the other embeddings in the
trace equation can be used before establishing
any global lifting assertion for them.

Write $G=\Gal(E/K)$, $\Omega=G/H$ and
$1=H\in\Omega$. For $g\in H$ let
$S(g)=\Omega^g$. We first describe which sets
of fixed embeddings are relevant. At a good prime
$u$ of $K$ take a prime of $E$ over $u$ and let
$x\in G$ be the resulting Frobenius. At an embedding
$b$ on a cycle of length $f$ let $v_b$ be the
prime of $F$ given by restriction through that
embedding. For $g=x^n$ fixing $b$ compare the
two pairs of roots at $v_b$ raised to $n/f$.
Call $g\in H$ relevant if the comparison at
$1$ fails for infinitely many distinct $u$, with
$n$ allowed to vary. In particular some $g$ is
relevant. Indeed use a discrepant prime of $F$,
choose the prime of $E$ above it and take $n$
equal to the length of the cycle containing $1$.
There are infinitely many distinct underlying
$u$ and only finitely many $g$.

\begin{theorem}\label{thm:hiddenind}
The maximum $m$ of $|S(g)|$ for relevant $g$
satisfies $2\le m<d$. It is attained by an
element of prime-power order with prime dividing
$M$. In particular if every nonidentity element
of $H$ of such order fixes only $1$, a match
over $E$ already implies the match over $F$.

Take one maximizing $g$ of prime-power order
and set $S=S(g)$. For the remaining conclusions
suppose there is a field $L_0$ with
\begin{equation}\label{eq:visiblefield}
       b(F)\subseteq L_0\subseteq E^{\langle g\rangle}
                     \quad(b\in S),
\end{equation}
reachable from $F$ by cyclic prime-degree or
arbitrary cubic steps. Then there is a fixed
intermediate field $L$ containing $L_0$ with
the following properties.
\begin{enumerate}
\item The base change $\pi_L$ is cuspidal and
$V_L=V|_{G_L}$ is icosahedral. They fail to
match. There is one prime-order character $\nu$
of $\Gal(E/L)$ such that for the signed order
difference
\[
      D_s(\xi)=\ord_s\Lambda_L(\,\cdot\,,\pi_L\otimes\xi)
                   -\ord_s\Lambda_L(\,\cdot\,,V_L,\xi)
\]
one has
\begin{equation}\label{eq:hiddensign}
            \sum_{j=0}^{p-1}D_s(\xi\nu^j)=0,\qquad
                       p=\ord\nu,
\end{equation}
for every unitary Hecke character $\xi$ of $L$
and every $s$.
\item There is a fixed unitary $\eta$ of $L$,
unramified at finite places, and a set of
nonreal points as in \eqref{eq:multicommon}.
At each of these points and for every nonempty
finite collection of comparisons there are at least
$L_*$ twists of each sign of $D_s$, using
$m$ in place of $d$ in the definition of $L_*$
in Theorem~\ref{thm:commonind}. Write
\[
     \theta_{i,b}=(b\chi_i)\circ N_{L/b(F)},
     \qquad \tau_{i,b}=\theta_{i,b}/\theta_{i,1}
                                       \quad(b\in S).
\]
The twists are products of $\eta$, a power
of $\nu$ and a character generated by the
$\tau_{i,b}$ of the given comparisons. In particular
there are at least $L_*$ distinct twists of the
positive Hecke line of degree twelve for $V_L$
vanishing there.
\item If there are infinitely many comparisons over
distinct rational primes, the conclusions (1) and (2) of
Theorem~\ref{thm:multicommon} hold with the above
ratios over $L$, $S$ in place of $\Omega$ and
$m$ in place of $d$. The field $N$ can still be
taken Galois over $K$ containing $E$, and arbitrary
multiplicity amplification still holds. For
the single-row count it suffices to take one
representative in $S\setminus\{1\}$ for each
$H$-orbit meeting this set.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Choosing the field.}
If $V$ has solvable image its match would be
$\pi$ by density-one agreement as in
Theorem~\ref{thm:commonind}. Hence it is
icosahedral and remains so over $E$ by
solvability of $H$. The identity element cannot
be relevant. If $x^n=1$ then $\ord x\mid n$,
and equality over $E$ gives equality after
the power $\ord(x)/f$ on every cycle, off a
fixed finite set of $u$. The action on the
embeddings is faithful by the definition of $E$.
Thus $m<d$.

For a maximizing $g$ of order $a$, raise all
comparisons again by the exponents
$a/q^{\operatorname{ord}_q(a)}$ for primes
$q\mid a$. These exponents have greatest
common divisor one. The root ratio for the
Artin pair still has prime-power order or is
one. By Lemma~\ref{lem:recover} one of the
new comparisons must still fail at infinitely
many primes. The fixed set can only grow.
We can therefore use a maximizing $g$ of
prime-power order. Its prime divides $M$
since raising to $\ord g$ gives agreement and
would otherwise act bijectively on $\mu_M$.

For any relevant $g$ with $S(g)=\{1\}$ use
one comparison \eqref{eq:commonind}. The $n$th
power trace of an induced polynomial receives
contributions only from cycles whose length
divides $n$. Indeed for $z\ne0$
\[
 \sum_{y^f=z}y^n=\begin{cases}fz^{n/f},&f\mid n,\\
                                0,&f\nmid n.\end{cases}
\]
With a single fixed embedding the equation therefore
forces equality of its powered first traces.
The determinants already coincide by density-one
agreement and Chebotarev applied to the finite
central characters. Thus the pairs agree,
contradicting relevance. This proves $m\ge2$.

Start at $L_0$. For each occurrence of the chosen
discrepancy, let $w_0$ be the restriction to
$L_0$ of the chosen prime of $E$. Then
$f(w_0/u)\mid n$ since $x^n$ fixes $L_0$.
Hence a discrepancy survives there, for otherwise
there would be agreement after the further power
$n/f(w_0/u)$. Here and below we use the cuspidal
base changes from the tower argument of
Proposition~\ref{prop:virtualind}. A solvable
match of $\pi$ would force equality with $V$
by Chebotarev, so the exclusions there hold.
Every intermediate lift still agrees in density
one with the restricted Artin representation by
the absolute degree-one argument of
Theorem~\ref{thm:commonind}.

Among subgroups $U\le\Gal(E/L_0)$ such that
$L=E^U$ is reachable from $L_0$ by further
cyclic steps and the pair still fails to match
over $L$, minimize $|U|$. Since the lifts agree
over $E$ by their good powers, $U\ne1$.
For a good prime $w$ of $L$ over $u$ take $x$
using any prime of $E$ above $w$. Put $j=f(w/u)$.
For every $k\ge1$ one has $x^{jk}\in U$.
If the $k$th power pairs over $w$ differ, then,
outside finitely many $u$,
\begin{equation}\label{eq:exactfixed}
                    \Omega^{x^{jk}}=S .
\end{equation}
Indeed this set contains $S$ by \eqref{eq:visiblefield}.
Every element of $H$ with more fixed points is
irrelevant by maximality, and there are only
finitely many such elements. Deleting their
finitely many exceptional $u$ works for all $k$
at once. In particular $\Omega^U=S$.

The nontrivial solvable group $U$ has a character
$\nu$ of prime order. By minimality the pair
matches over the cyclic extension $E^{\ker\nu}/L$.
The sum of the logarithmic derivative differences
over its character group has vanishing good
coefficients by the cycle formula, also after
any common twist from $L$. Reflection gives
\eqref{eq:hiddensign} just as for
\eqref{eq:rowdivisor}. This proves (1).

In fact $U^{\mathrm{ab}}$ is cyclic of prime-power
order. Two prime quotients of coprime orders
would give matching powers with coprime residue
degrees over every good prime, which suffices by
Lemma~\ref{lem:recover}. Two independent quotients
of the same prime order would give a quotient
$\mathbf F_p^2$. Each element is killed by some
nonzero linear form on this quotient, so every
good prime would split in one of the finitely
many associated cyclic extensions, again giving
equality. Both contradict the choice of $L$.

\paragraph{The trace equation on $S$.}
For $b\in S$, at $w$ let $\Delta_b(w,k)$ be
the difference of the $k$th power traces after
raising the two original pairs at $v_b$ to
$f(w/u)/f(v_b/u)$. This is an integer power
since $b(F)\subseteq L$. For $b=1$ it is the
actual trace difference for $\pi_L,V_L$.
Whenever $\Delta_1(w,k)\ne0$, the trace equation
for the $jk$th powers in \eqref{eq:commonind}
and \eqref{eq:exactfixed} give
\begin{equation}\label{eq:hiddenrow}
            \sum_{b\in S}\tau_{i,b}(w)^k
                                   \Delta_b(w,k)=0.
\end{equation}
In fact a contributing cycle is counted once for
each embedding on it by the formula above, and these
embeddings are precisely $S$. For the characters the
same power $jk/f(v_b/u)$ evaluates the norm
pullback to the power $k$. Divide out the common
multiplier at $1$. As before the finite exclusions
may depend on the row but work for every $k$.
Every finite family of generators $\tau_{i,b}$
with $b\ne1$ is independent with the stated
orders by pulling further to $E$ and using the
inertia argument following \eqref{eq:rowdivisor}.
This remains true modulo the group generated
by $\nu$ since $\nu$ restricts trivially to $E$.

\paragraph{Many twists of each sign.}
Use the unramified interpolation and
Theorem~\ref{thm:ampdiv} as in the proof of
Theorem~\ref{thm:commonind} to obtain a fixed
$\eta$ and the requisite set of points $s$
with $D_s(\eta)\ne0$. For a fixed finite family
of rows of orders dividing $M$ let $\Phi_0$
be the group of their ratios and put
$f(\phi)=D_s(\eta\phi)$ on $\Phi_0$. On the
support of its Fourier transform the matrix
\[
               (\gamma(\tau_{i,b}))_{i,\,b\in S}
\]
has first column in the span of the others.
Indeed the corresponding combination of finite
logarithmic derivatives picks out just the powers
$w^k$ with $\phi(w)^k=\gamma(\phi)$ for all
$\phi\in\Phi_0$. At every such power with
$\Delta_1(w,k)\ne0$ the assertion follows from
\eqref{eq:hiddenrow}. If it fails there can be
only finitely many supporting rational primes,
and reflection as at \eqref{eq:rowtransfer}
makes the order combination zero. This argument
uses no order differences for $b\ne1$.
The column probability and Fourier support bound
in Theorem~\ref{thm:commonind}, now with $m$
columns, give at least
$\prod_{\ell_i\mid M,\,i\notin J}\ell_i$
nonzero values of $f$, with $J$ as specified.

For a row of order prime to $M$ we need the
analogue of \eqref{eq:altdivisor}. The
cycles not contributing to the given power trace
can still give roots of the induced polynomial.
We work instead at powers preserving the
discrepancy. For $\Delta_1(w,k)\ne0$ and
any $0\le l<\ell_i$ choose $c>0$ congruent
to $l$ modulo $\ell_i$ and to $1$ modulo $M$.
At $kc$ all the $\Delta_b$ are unchanged since
the good roots have orders dividing $M$. In
particular the first difference is still nonzero,
so \eqref{eq:exactfixed} still holds and
\eqref{eq:hiddenrow} gives
\[
                 \sum_{b\in S}\tau_{i,b}(w)^{kl}
                                    \Delta_b(w,k)=0.
\]
Averaging over $l$ leaves just the terms with
$\tau_{i,b}(w)^k=1$. Since the term for $1$ is
nonzero there is another such embedding $b\ne1$.

It follows on the coefficients, and then by
reflection on orders, that
\[
          \prod_{b\in S\setminus\{1\}}
                 (1-T_{\tau_{i,b}^{a}})D_s=0
                                  \qquad(1\le a<\ell_i).
\]
Indeed the product of the corresponding
multipliers $1-\tau_{i,b}(w)^{ka}$ kills every
nonzero first difference outside a finite set.
As in Theorem~\ref{thm:commonind} each such row
therefore multiplies the number of nonzero
values by at least $\ell_i$. This gives $L_*$
distinct twists of nonzero difference without
any powers of $\nu$. Each gives both signs on
its $\nu$-orbit by \eqref{eq:hiddensign}, and
the orbits are disjoint by independence over $E$.
The passage from negative differences to distinct
zeros of the degree-twelve line follows exactly
as at the end of Theorem~\ref{thm:commonind},
now over $L$. This proves (2).

\paragraph{The common points for infinitely many comparisons.}
Maximize the rank of a recurring pattern of the
rows $(\tau_{i,b}(w)^k)_{b\in S}$ at prime powers
with $\Delta_1(w,k)\ne0$, as in the proof of
Theorem~\ref{thm:multicommon}. The rank $r$ lies
between $1$ and $m-1$ by \eqref{eq:hiddenrow}.
Take the corresponding independent rows $I$,
the pattern character $\gamma$, and the projection
\[
         F_s(\xi)=|\Phi_I|^{-1}
               \sum_{\alpha\in\Phi_I}\overline{\gamma(\alpha)}
                                        D_s(\xi\alpha).
\]
The argument giving \eqref{eq:multicommon} for
$F_s(\eta_0)\ne0$ uses just $\Delta_1$ on that
pattern and applies over $L$ with the same
construction of a fixed quadratic or trivial
$\eta_0$. For any vector $(c_b)$ annihilating the
chosen rows, \eqref{eq:hiddenrow} and maximality
give \eqref{eq:extendpattern} on the chosen
pattern with $\Delta_1\ne0$. Thus the coefficient
proof of \eqref{eq:rowtransfer} applies verbatim.
The coordinate changes give a nonzero projected
value for some single ratio in every other row,
and for at least $\prod_{i\in A}\ell_i^{m-r}$
choices of $\phi\in\Phi_A$ in the simultaneous
comparison.

To obtain negative orders, if
$F_s(\eta_0\phi)\ne0$ take a contributing
$\alpha$ and then a power of $\nu$ using
\eqref{eq:hiddensign}. This replaces the finite
list in that proof by
\[
               V_L\otimes\eta_0\alpha\nu^j,
                  \qquad\alpha\in\Phi_I,\quad 0\le j<p .
\]
Choose $N/K$ Galois containing $E$ and all their
kernel fields. The Heilbronn argument of
Theorem~\ref{thm:multicommon} uses
$\Gal(N/L)$ here and gives the same lower
multiplicity two. Exclude the chosen indices
and all rational primes ramifying in $N$.
On pullback to $N$ the ratios first pass through
$E$, where every element of $H$ carrying $b$ to
$b'$ carries the corresponding ratio to the one
for $b'$. The element need preserve neither $S$
nor $L$. Lifting it to $\Gal(N/K)$ gives the
orbit assertion by conjugation of Hecke functions.

For amplification, when enlarging $N$ using a
finite auxiliary list of further rows, include
\emph{all} conjugates over $K$ of the pulled-back
characters on $N$. This ensures Galois normality.
The enlargement is still abelian over $N$ and
unramified at the remaining rows. The extra
characters in the product of Hecke functions
have nonnegative orders at every nonreal point,
so the original lower bound from the chosen
subgroup still applies. The same arbitrarily
large multiplicities follow. This proves (3).
\end{proof}

One may also count in the group generated by all
the conjugate ratios over $N$. If $P_A=\prod_{i\in A}
\ell_i$, at least
\[
                1+\frac d m (P_A^{m-r}-1)
\]
characters of this larger group give zeros of
order at least two at each indicated point. Indeed
in the independent coordinates $\theta_{i,b}$
pulled up to $N$ a character in the original group
is supported on $S$ and its exponents have sum
zero in each row. These coordinates are
independent even when extended to all embeddings
using $E$, by the same inertia argument. Any
nonidentity character has at least one nonzero
coordinate. A uniform element of $G$ carries
its embedding into $S$ with probability $m/d$.
Consequently at most this fraction of its orbit
can lie in the original group. The vanishing
orders are constant on orbits. Sum over the
orbits meeting the counted set of characters
and add the trivial character separately. In a
doubly transitive action the factor $d/m$ can
be increased to $d(d-1)/(m(m-1))$, by following
two distinct nonzero coordinates of a single
nonzero row.

To verify \eqref{eq:visiblefield} it suffices
that the following graph on $S$ be connected.
Join $b,c$ when the compositum $b(F)c(F)$
is reachable by the indicated steps from both
fields. Start at $1$ and adjoin the fields
along a spanning tree. At each edge, extension
of scalars preserves cyclic prime steps up to
repetitions, and a cubic step gives degree one,
two or three. The final compositum is fixed by
$g$ and gives $L_0$. In particular $D_0=0$ in
Proposition~\ref{prop:virtualind} suffices.
The condition also holds for nilpotent $H$,
since each subgroup of a finite nilpotent group
is subnormal. Indeed a proper subgroup is properly
contained in its normalizer by taking the first
term of the upper central series not contained
in it. Iterate and refine each quotient by
cyclic prime steps.

For the action
of $A_5$ on the six subgroups of order five,
$H$ is dihedral of order ten. A projective
involution fixes two embeddings, by counting the
six normalizers with five involutions each
over the class of fifteen involutions.
The common stabilizer of these two embeddings has
order two, since a subgroup of order five in
the first normalizer cannot fix a second embedding.
Consequently any $L_0$ in \eqref{eq:visiblefield}
would have degree five over $F$, nonnormal
because the subgroup of order two is not normal
in $H$. No such tower exists. This example is
an obstruction to this construction of the
comparison field, without asserting the existence
of a discrepant pair.

\subsection{Conjugates differing by characters}
\label{ssec:projind}
\sectionopening{In this subsection, we use character twists relating the conjugates to obtain a match over $E$ when $(d,e)=1$ (Theorem~\ref{thm:projectivecopies}).}

Retain the common pair and normal closure of
Subsection~\ref{ssec:commonind}. Assume that the
$R_b$ are projectively isomorphic, that is,
\begin{equation}\label{eq:projectivecopies}
        R_b\simeq R\otimes\psi_b,\qquad
                  \psi_1=1 ,
\end{equation}
for finite characters of $E$. Denote by $e$ the
least common multiple of their orders. We use
one of the comparisons \eqref{eq:commonind} of prime
order $\ell$ not dividing $d$. In the next result
a match over $E$ refers to $\Pi,R$.

\begin{theorem}\label{thm:projectivecopies}
If $(d,e)=1$ there is a match over $E$. It
suffices in particular that $d$ be prime to twice
the order of $\det V$. In general the two local
root pairs over $E$ have equal $d$th powers at
almost all places, and there is a match after
the abelian base change cutting out the primary
parts of the $\psi_b$ at primes dividing $d$.

If $d$ is prime and there is no match over $E$,
at every good discrepancy outside a finite set
the $d$ multipliers
\begin{equation}\label{eq:primemults}
                    \psi_b(w)\tau_{i,b}(w)
                             \quad(b\in\Omega)
\end{equation}
are exactly $\mu_d$, for the chosen comparison $i$.
Consequently one obtains a match already over
the cyclic field cut out by the $d$-primary part
of any one $\psi_b$, $b\ne1$.
\end{theorem}

\begin{proof}
Suppose there is no match over $E$. Then $R$ is
icosahedral. Density-one agreement gives
$\Pi_b\simeq\Pi\otimes\psi_b$ by the uniqueness
argument in Corollary~\ref{cor:infweil}. It also
gives $\omega_\Pi=\det R$ since these finite
characters agree on a set of density one, and
similarly at each embedding. In particular each
$\psi_b^2$ has order dividing the order of
$\det V$, by \eqref{eq:projectivecopies}.

Fix a good place $w$ of $E$ where the product
identity in the proof of \eqref{eq:rowdivisor}
holds. Write $a,a'$ for the roots of $R$ and
$b_1,b_2$ for the roots of $\Pi$, with
$a a'=b_1 b_2$. Put $h=b_1/a$, $k=b_2/a$, so
$hk=a'/a$. In the group algebra of the finite
cyclic group generated by the roots and multipliers
write $[x]$ for the basis element indexed by $x$,
and put $S=\sum_{b\in\Omega}[\psi_b(w)\tau_{i,b}(w)]$.
The multiset identity gives
\[
  0=S\big([a]+[a']-[b_1]-[b_2]\big)
           =S[a](1-[h])(1-[k]).
\]
If the pairs differ, $h,k$ are both nontrivial.
The order of $hk$ is $1,2,3$ or $5$ by the
projective image. Thus the orders of $h,k$
are comparable under divisibility. Indeed their
primary orders must agree at every prime except
possibly the single prime dividing the order
of $hk$. Write $J>1$ for the smaller order.

Any character nontrivial on $\mu_J$ is nontrivial
on both $h$ and $k$, so it annihilates $S$. By
Fourier inversion $S$ is invariant under $\mu_J$.
Its coefficients are nonnegative integers of sum
$d$ and it contains $[1]$. Its support lies in
$\mu_{e\ell}$, hence $J\mid d$ and $J\mid e$.
This proves the coprimality assertion. If, say,
$h$ has order $J$, then $b_1=a h$ and
$b_2=a'/h$, proving equality after taking
$d$th powers.

More precisely $S$ contains a primitive $J$th
root. Its primary parts at primes dividing $d$
are supplied entirely by the corresponding
$\psi_b(w)$ since $\ell\nmid d$. The residue
degree of $w$ in the indicated abelian extension
is therefore a multiple of $J$, as it is the
order of the Frobenius image in the product of
the primary character groups. This proves the
match over that extension by the residue-degree
formula. The finite restriction there still
has nonsolvable image, and a split cuspidal base
change is excluded as before by density-one
agreement. When $d$ is prime, $J=d$ and the
$d$ elements of $S$ have to constitute a
single orbit, containing one. Each multiplier
at $b\ne1$ now has order $d$, which gives the
last assertion by the same reasoning.
\end{proof}

\begin{corollary}\label{cor:projone}
Under Theorem~\ref{thm:bigorder}, one
successful comparison with $\ell>16|H|D$ suffices for
the coprime conclusion of
Theorem~\ref{thm:projectivecopies}, provided
$H$ is solvable, \eqref{eq:projectivecopies}
holds for the resulting candidate, and $(e,d)=1$.
In particular under these hypotheses with $F/K$
Galois the comparison gives an actual match over $F$.
\end{corollary}
\begin{proof}
Here $\ell>d$ since $d-1\le |H|D$. Take
$V=Y$ from Theorem~\ref{thm:bigorder}. The
upper discrepancy density over $E$ at each
embedding is at most $|H|D/\ell<1/16$, by counting
absolute degree-one primes. If $\pi$ already
has a solvable match, the conclusion follows
from the identification of that match in the
proof of Theorem~\ref{thm:bigorder}. Otherwise
all cyclic steps remain cuspidal since a first
split would give a solvable match by descent.
If $R$ has solvable image, so does $V$, giving
a match by Theorem~\ref{thm:bigorder}. In the
remaining case $R$ is icosahedral and each
$\Pi_b$ and $\Pi\otimes\psi_b$ have bounded
roots of modulus one almost everywhere and
differ at a set of upper density less than
$1/8$. Their squared trace difference therefore
has upper mean less than two since each term is
bounded by sixteen. This forces isomorphism by
prime orthogonality. The determinant is already
known, so the group algebra argument applies
unchanged.
\end{proof}

\begin{corollary}\label{cor:primecommon}
Suppose $d$ is prime, \eqref{eq:projectivecopies}
holds and $\Pi,R$ do not match. For this corollary
no auxiliary order prime to $d$ is required.
Take a nonempty finite family of comparisons
\eqref{eq:commonind} at the auxiliary primes
specified before Theorem~\ref{thm:singleweil},
in particular with $p_i\nmid N\mathfrak f_V$.
All the orders can be $d$. Put
\[
        m=\#\{i:\ell_i=d\},\qquad
        P=\prod_{\ell_i\ne d}\ell_i,\qquad
        C=P^{d-1}(d!)^m .
\]
At each point supplied by
Theorem~\ref{thm:commonind} at least $C/2$ distinct
unitary twists have positive order difference
for $\Pi,R$ and at least $C/2$ have negative
order difference. For $m=0$ there is even a coset
of at least $C$ twists with one common positive
difference, and another such coset for a negative
one. Every twist with negative difference gives
a zero of the positive Hecke function in that
theorem.

For an infinite family, with a possibly different
choice of $N$ and $\mathcal Z$, the number
of characters giving multiple zeros in (2) of
Theorem~\ref{thm:multicommon} can be taken at
least $C$ for the family indexed by $A$, and the
corresponding zeta multiplicity at least $2C$.
For $m=0$ this uses every character of the group.
\end{corollary}
\begin{proof}
Set $\beta_{i,b}=\psi_b\tau_{i,b}$, so
$\beta_{i,1}=1$. The proof that the multipliers
in \eqref{eq:primemults} enumerate $\mu_d$ at
a discrepancy uses only primality of $d$ since the
order $J>1$ divides $d$ irrespective of $\ell_i$.
It also gives agreement of the $d$th power pairs.
Thus these two conclusions apply to every row,
including $\ell_i=d$.

Write $D_s=D_{1,s}$. For any unitary twist $\xi$
and $\phi$ in the group $\Psi$ generated by
all $\beta_{i,b}^d$ we have
\[
                  D_s(\xi\phi)=D_s(\xi)
\]
everywhere. Indeed outside a finite set the two
quotients have the same Euler factors, since at
a discrepancy the extra twist has value one.
Use reflection as in \eqref{eq:rowdivisor}.
The group $\Psi$ has order at least $P^{d-1}$.
For each comparison the $R_b$ are unramified over $p_i$
by the auxiliary prime condition and equality
of conductor norms of the common pair. Hence
the $\psi_b$ are unramified there. In the rows
with $\ell_i\ne d$, taking $d$th powers preserves
the $\ell_i$ independent choices on inertia at
each coordinate $b\ne1$.

At the point in the statement choose $\eta$ as
in Theorem~\ref{thm:commonind}, so $D_s(\eta)\ne0$.
The equation $\sum_b D_s(\eta\beta_{i,b})=0$
follows from \eqref{eq:rowdivisor} and
$\Pi_b\simeq\Pi\otimes\psi_b$. Thus when $m=0$
we have the asserted cosets, using $\Psi$.

\paragraph{Rows of order $d$.}
Let $m\ge1$, and on the exponent array
$x=(x_{i,b})_{\ell_i=d,\,b\ne1}$ modulo $d$
consider the integer-valued function
\[
      f(x)=D_s\left(\eta\prod_{i,b}\beta_{i,b}^{x_{i,b}}\right).
\]
It is well defined by invariance under $\Psi$.
For its Fourier expansion in the variables
$X_{i,b}=\exp(2\pi i x_{i,b}/d)$ every occurring
monomial has in each row a permutation of the
exponents $1,\ldots,d-1$. Indeed take the
corresponding finite Fourier combination of
negative logarithmic derivatives. At a good
prime power $w^k$ contributing a nonzero
discrepancy, the original pairs differ and
$d\nmid k$. Hence for each row the $d-1$
multipliers $\beta_{i,b}(w)^k$ with $b\ne1$
are the nonidentity $d$th roots, each once.
The finite sum at any forbidden frequency has
no such coefficient. Reflection removes all
residues from the finite exceptional support
as at \eqref{eq:rowtransfer}, proving the claim.

We detail the count on this array. A nonzero
polynomial of individual degrees less than $d$
on a product of sets of $d$ distinct complex
numbers, with lexicographically leading exponents
$j_1,\ldots,j_t$, is nonzero at at least
$\prod_l(d-j_l)$ points. For the leading
coefficient in the first variable apply induction
to the other variables, then use the ordinary
root bound in the first variable. The assertion
includes the constant case. Dividing the Fourier
polynomial by the product of its variables leaves
exponents $0,\ldots,d-2$ in each row, so $f$
is nonzero at at least $(d!)^m$ points since
$f(0)\ne0$.

For the sign count return to the Fourier
polynomial before division. Choose one variable
in one row and one of its powers with nonzero
coefficient as a function of the other variables.
Raise all variables of this row to a common
power prime to $d$, a permutation of the grid.
After reduction of the exponents modulo $d$ we
can thus make the chosen exponent $d-1$.
In its coefficient the remaining exponents in this
row now permute $1,\ldots,d-2$. Dividing by
the remaining variables as before gives the list
$0,\ldots,d-3$ there, empty for $d=2$.

The same bound gives at least $(d!)^m/2$
nonempty fibers in the chosen variable.
On each such fiber the real values sum to zero
since no frequency is zero in that variable.
There must be both signs. Multiplying any chosen
array of twists by products of the $\beta_{i,b}^d$
from the other rows supplies the remaining
factor $P^{d-1}$, with distinctness again verified
on inertia at the respective $p_i$.

\paragraph{An infinite family.}
Choose one fixed comparison $i_0$ and a quadratic or
trivial character $\eta_0$ as in
Corollary~\ref{cor:shortdiv} with $D_s(\eta_0)\ne0$
on a fixed set $\mathcal Z$ as in
\eqref{eq:multicommon}. For a finite set
of further rows, take the nonzero array values
above, without prescribing a sign, and the
additional translations from the rows of order
different from $d$. We have at least $C$
nonzero differences. For each, the fixed comparison
gives a negative value on multiplying by some
$\beta_{i_0,b}$, possibly one. The varying
characters are products of $\tau_{i,b}$, up
to factors from the fixed finite group generated
by $\eta_0$, the $\psi_b$ and the first row.
Choose $N/K$ as in Theorem~\ref{thm:multicommon},
including the kernel fields of $R$ and those
fixed characters. Exclude $i_0$ and the finitely
many indices ramifying in $N$. The varying
products remain distinct on pullback to $N$,
since for $\ell_i=d$ the exponents were taken
modulo $d$ and for $\ell_i\ne d$ multiplication
by $d$ is invertible modulo $\ell_i$. The same
Heilbronn argument gives the multiple zeros
and the order for the zeta function. The
single-row assertion also follows by applying
the fixed row equation with a new index at
$\eta_0$ to find a nonzero difference for
some $\eta_0\beta_{i,b}$ with $b\ne1$, and
then using $i_0$ to obtain a negative one.
\end{proof}

For $d=2$ a coset count $P_0/g$ needs no
projective hypothesis, where $P_0=\prod_i\ell_i$
and $g=\gcd_i\ell_i$, allowing $\ell_i=2$.
Indeed with $\sigma$ the nonidentity automorphism
put $\alpha_i=\chi_i/\chi_i^\sigma$. The row
equation reads
\[
                D_s(\xi)+D_s(\xi^\sigma\alpha_i)=0 .
\]
Composing two such involutions gives invariance
under $\alpha_j/\alpha_i$ and one involution
reverses the sign. In the quotient of the
independent product of the cyclic groups
$\langle\alpha_i\rangle$ by the ratios, the
generators are all identified with one element
of order $g$, by mapping each onto a generator
of $\Z/g\Z$. Thus a coset for each sign has
size at least $P_0/g$.

\section{Which twists are still needed?}\label{sec:analytic}
\sectionopening{In this section, we characterize a match by entireness for all unitary twists (Proposition~\ref{prop:twists}). We then ask when finite-order twists suffice and how far we can restrict their conductors.}

We record an analytic alternative to weak induction.
Entireness for
finite-image representations and entireness after twisting by an
arbitrary unitary character have different scopes.

Write $\nu=|\cdot|_{\A}$ for the idelic norm. For a finite-image
representation $r$ of $G_F$ and a unitary idele class character
$\chi$, let $\Lambda_F(s,r,\chi)$ denote the product of the
primitive local factors, including those at infinity, with conductor
and discriminant powers on the functional equation side. Equivalently
inflate $r$ to a relative Weil group and twist by $\chi$. We use a
uniformizer with value $q_v^{-1}$ under $\nu$ and the finite
polynomial of \eqref{eq:match} for the untwisted representation.
In a convention using geometric Frobenius take the dual of $r$
\emph{before} twisting, as explained in Section~\ref{sec:finite}.
Thus at a good place the twisted roots are $\chi_v(\varpi_v)$
times the two original roots. This convention uses the same Hecke
character on both sides.

Identities between completed functions in Sections~\ref{sec:analytic}--\ref{sec:polecounts}, namely
\eqref{eq:inductionanalytic}, \eqref{eq:forced} and those in the proof
of Proposition~\ref{prop:bqzeros}, are asserted up to a factor $cA^s$
with $c\ne0$ and $A>0$. The proofs below match the Euler factors at
every finite place and the gamma factors; the remaining conductor and
discriminant powers contribute only such a factor. Since only orders of
zeros and poles are used, nothing more is needed. (With the standard
normalization the identities hold exactly, by the conductor--discriminant
formula and the additivity of Artin conductors \cite[\S3.3]{Prasad}, but
we do not use this.)

For a finite set of distinct finite primes $S$ and a nonzero
polynomial $D$ in variables $(X_v)_{v\in S}$ define
\[
    D_\chi(s)=D\big((\chi_v(\varpi_v)q_v^{1/2-s})_{v\in S}\big)
\]
for $\chi$ unramified at all finite places. In particular one
may take $D=1$. We use the following form of the converse theorem
of Booker and Krishnamurthy.

\begin{proposition}\label{prop:twists}
Let $F$ be any number field and $r$ an irreducible two-dimensional Artin
representation of $G_F$.
The following are equivalent.
\begin{enumerate}
\item The representation $r$ has a cuspidal match.
\item $\Lambda_F(s,r,\chi)$ is entire for every unitary idele
class character $\chi$.
\item There are $S,D$ as above such that $D_\chi(s)\Lambda_F(s,r,\chi)$
is entire for every unitary $\chi$ unramified at all finite places.
\end{enumerate}
\end{proposition}
\begin{proof}
A match gives agreement everywhere by \cite[Proposition 1.5]{MR}.
Twists preserve cuspidality, so the second assertion follows from
\cite[Theorem 11.1]{JL}. Taking $D=1$ gives the third.

Assume the third assertion. We verify all hypotheses in
\cite[Theorem 1.1, p.~987]{BK}. We first verify directly the
special case of \cite[Lemma 2.4]{BK} used in its proof, in view of
the correction \cite[pp.~675--676]{BKc}.
For the local parameters of $r$, after any unitary twist the
archimedean factors are products of
\[
 \Gamma_\R(s+e+it)\quad(e\in\{0,1\}),\qquad
 \Gamma_\C(s+|m|/2+it)\quad(m\in\Z),\qquad t\in\R .
\]
Indeed the real parameter splits into signs, the complex parameter
is trivial before twisting, and at a complex place the angular
character is $(z/|z|)^m$ with normalized absolute value $|z|^2$.
Thus every pole has $\Re s\le0$. For the dual with the inverse
twist evaluated at $1-s$ every pole has $\Re s\ge1$.
The two products have no common pole for any such twist.
Consequently the auxiliary character of \cite[Lemma 2.4]{BK}
may be taken trivial, which also satisfies every prescribed
unramified condition. This applies both at the initial step
and after twisting by $\omega_1$ in the induction on the modulus
in \cite[\S2.1]{BK}, since the product of unitary twists is unitary.

For the converse theorem itself, meromorphic
continuation and functional equations are required also for
ramified characters.
At each finite place take the local correspondent of the
zero-monodromy Weil representation. In the irreducible case use
\cite[Theorems 1.2(c,d) and 14.1, pp.~3, 35]{Scholze}, with
$\sigma(\pi)$ in that paper's notation. In the split case take
normalized induction of the two unitary characters, irreducible
since their ratio cannot be $|\cdot|_v^{\pm1}$
\cite[Theorem 3.3]{JL}. At infinity the parameter is a sum of
two characters with principal series \eqref{eq:infty}. For sums
of lines, compatibility of central characters, duals, twisted
$L$- and $\varepsilon$-factors is the direct sum calculation in
\cite[pp.~257--258]{JL}. Thus the restricted product is irreducible
admissible with automorphic central character corresponding to
$\det r$, and almost all local factors are unramified.

All local representations are generic. The finite principal
series and the archimedean principal series are irreducible
and infinite dimensional, and the supercuspidals are infinite
dimensional as well. Use \cite[Theorems 2.14, 5.13 and 6.3]{JL}
for their Whittaker models. At an unramified place the standard
functional can be normalized on the spherical vector outside
the support of the different \cite[Corollary 4.4]{Miy}.

The product and its dual for each unitary twist converge absolutely
for $\Re s>1$ by the modulus-one eigenvalues on inertia invariants.
They are meromorphic by Brauer induction
\cite[Theorem 1.4 and following paragraph, p.~4]{MR}.
The functional equation for $r\otimes\chi$, viewed as a
representation of a relative Weil group, has the global root number
equal to the product of the local constants of Langlands and Deligne,
taken with one global nontrivial additive character of $\A/F$, as
stated for representations of relative Weil groups in
\cite[\S12, p.~257]{JL}. This is the setting of the Weil-group converse
theorem \cite[\S12, Theorem 12.2, p.~259]{JL}, as recalled in
\cite[Theorem 1.4, p.~4]{MR}.

The local constants agree with the
$\varepsilon$-factors of the local representations chosen above, twists
included: for supercuspidals by \cite[Theorem 1.2(d), p.~3]{Scholze},
and for sums of lines by the direct sum calculation in
\cite[pp.~257--258]{JL}. So the functional equation has the form
required in \cite[Theorem 1.1]{BK}. A monomial of $D$ has ideal index
$\prod_{v\in S}\pp_v^{n_v}$ with $n_v$ its exponents. These
indices are distinct by unique factorization and all divide their
least common multiple, so we have precisely an allowed nonzero
coefficient system for the twisted polynomial in \cite{BK}.

For each of the unramified twists, the asserted entire
product has finite order. Indeed by Brauer induction the
completion is a quotient of entire functions of finite order,
and $D_\chi$ has order at most one. To verify the quotient step
write $f=g/h$ entire, take the origin with $h(0)\ne0$ and
use a disk of radius $R$ avoiding zeros on its boundary.
The mean of $\log|h|$ there is at least $\log|h(0)|$, by the
disk factors used in Lemma~\ref{lem:boundary}. Thus the boundary
mean of $\log^+|f|$ is at most the sum of the means of
$\log^+|g|$ and $\log^+|h|$ minus $\log|h(0)|$. In $|z|\le R/2$
the harmonic extension of $\log^+|f|$ bounds $\log|f|$ by the
maximum principle, and is at most three times the mean by the
Poisson kernel bound $(R+|z|)/(R-|z|)$. Choosing $R$ between
$2T$ and $3T$ gives a polynomial bound in $T$ on
$\log^+|f|$ in $|z|\le T$. The zero function is harmless.

Thus \cite[Theorem 1.1]{BK} makes the restricted product
automorphic. A noncuspidal automorphic constituent comes from
two quasicharacters by \cite[Theorem 10.10, p.~218]{JL}.
At good places their values are the two roots, since our
principal series is irreducible and infinite dimensional
\cite[Theorem 3.3]{JL}. Both characters are unitary because
these roots have modulus one. Indeed a quasicharacter is
$\chi_0\nu^\sigma$ with $\chi_0$ unitary and $\sigma\in\R$. Its modulus is a product
of real norm powers at infinity and is trivial on finite unit
groups by compactness.

The real exponents annihilate the
logarithms of global units, which span the sum-zero hyperplane
\cite[Theorem 5.9, p.~88]{ANT}. The exponents are equal, and
after removing this power of $\nu$ the remaining positive
character factors through the finite ideal class group and
is trivial. Thus modulus one at the good places forces the
power to be zero. The trace of the pair would then have
squared mean two or four, whereas the trace of $r$ has squared
mean one by irreducibility and Lemma~\ref{lem:means}. This
proves cuspidality.

For $D=1$ over fields with at least two archimedean places one
can alternatively use \cite[Theorem 1.1, pp.~1--2]{LZ}. Real
powers of $\nu$ just translate $s$, so the verifications
above for unitary twists give the assumptions for all twists unramified at every
finite place. The resulting isobaric representation has the
desired good factors, and the same argument excludes a pair. This
alternative relies on a preprint, and nothing in this paper depends
on it.
\end{proof}

\subsection{The fields with one archimedean place}
\label{ssec:twists}
\sectionopening{In this subsection, we reduce the criterion of Proposition~\ref{prop:twists} to finite-order characters when $F$ has just one archimedean place (Theorem~\ref{thm:oneplace}).}

\begin{theorem}[Converse at one archimedean place]\label{thm:oneplace}
Let $F$ be $\Q$ or an imaginary quadratic field. Every irreducible
two-dimensional Artin representation $r$ of $G_F$ has a cuspidal
match. Its minimal level, signatures and Hecke operators are those
of Theorem~\ref{thm:level}.
\end{theorem}
\begin{proof}
For any number field $F$ and finite-order idele class character
$\chi$, let $\chi^\natural$ be the Galois character corresponding by
reciprocity with $\chi^\natural(\Frob_v)=\chi_v(\varpi_v)$ at
unramified places. Take the compositum $E$ of the fields cut out by
$r$ and $\chi^\natural$. It is finite Galois over $F$, and
$r\otimes\chi^\natural$ is irreducible on $\Gal(E/F)$ since scalar
twisting preserves invariant subspaces. Its dimension excludes the
trivial representation. Applying Theorem~1.1 of \cite{CompAH}
proves entireness of $\Lambda_F(s,r,\chi)$. Indeed the finite factors
there use arithmetic Frobenius on the invariants of the twisted
representation, including at ramified places. The archimedean
factors are determined by the twisted signs at real places and
by the dimension at complex places. Any change of conductor
normalization multiplies the function by a zero-free exponential.

Over $\Q$, Corollary~\ref{cor:booker} below now applies even with
$\chi=1$. Over an imaginary quadratic field choose $p,\mathfrak l,S$
and the ideals $\mathfrak t$ as in Theorem~\ref{thm:iqfinite}.
A split prime exists by Chebotarev and one can enlarge $S$ by
the prime divisors of integral representatives of all ideal classes.
Every conductor in \eqref{eq:iqfamily} is regular by the preceding
argument. For $0\le k\le X/(2b_0)$ choose $n$ nearest to
$(X-kb_0)/a$. Then $|na+kb_0-X|\le a/2$ and
$n\ge X/(2a)-1/2$. The $n+1$ choices of $j$ for each such $k$
give $\gg X^2$ triples for each $\mathfrak t$.
Theorem~\ref{thm:iqfinite} gives a match. Its proof uses the
converse criterion in Proposition~\ref{prop:twists} independently of
the present theorem. Applying Theorem~\ref{thm:level} finishes the proof.
\end{proof}

The finite-order holomorphy used here is the result of B.~Liu
\cite{CompAH} following Alp\"oge, Anonymous and Claude. For other
approaches see \cite[Theorem~1.1]{Liu} and \cite[Theorem~1.1]{OAI}.
The proof needs no holomorphy theorem for infinite-order twists.

\subsection{A remaining comparison of two Hecke functions}
\label{ssec:zeros}
\sectionopening{In this subsection, we compare the orders of $P_\chi$ and $Q_\chi$ at the zeros of $Q_\chi$. Theorem~\ref{thm:zeros} specifies which twists and which half of the strip suffice.}

Let $F$ be any number field and $r$ have projective image $A_5$.
With $M,H,J,\lambda,\eta$ as in
Lemma~\ref{lem:a5} and the paragraph following
Proposition~\ref{prop:two}, put $E=M^H$, $L=M^J$.
View $\lambda,\eta$ as Hecke characters by arithmetic reciprocity.
For each unitary idele class character $\chi$ of $F$ put
\[
 P_\chi(s)=\Lambda_E(s,\lambda\cdot(\chi\circ N_{E/F})),\qquad
 Q_\chi(s)=\Lambda_L(s,\eta\cdot(\chi\circ N_{L/F})).
\]
Here $\Lambda$ of a character is its primitive Hecke completion,
with the same convention about conductor powers.

\begin{theorem}\label{thm:zeros}
The representation $r$ has a match if and only if for all such
$\chi$
\begin{equation}\label{eq:zeros}
 \ord_{s=s_0} P_\chi(s)\ \ge\ \ord_{s=s_0} Q_\chi(s)
                 \qquad\text{at every zero }s_0\text{ of } Q_\chi.
\end{equation}
Both functions are entire. It suffices to consider the zeros with
$1/2\le\Re s_0<1$ and the $\chi$ unramified at all finite places,
over \emph{every} number field. Given in addition
\cite[Theorem 1.1]{GW}, one may omit all $\chi$ that are imaginary
norm powers times unitary normalizations of pure algebraic characters.
\end{theorem}
\begin{proof}
Neither of the two characters in the display defining $P_\chi,Q_\chi$
can be an imaginary norm power. Otherwise, after removing that
power on $F$, one of $\lambda,\eta$ would be the norm pullback of
a character $\psi$ of $F$. Pullback to $M$ would be trivial.
The norm of the diagonal image of an idele $a$ of $F$ in $M$ is
$a^{[M:F]}$, so $\psi^{[M:F]}=1$. By reciprocity and compatibility
with restriction \cite[Ch.~V, \S4 and Theorems 5.3, 5.5]{CFT},
$\psi$ would give a character of
$G=\Gal(M/F)$ extending $\lambda$ or $\eta$. Both take $-1_2$ to
$-1$, whereas $-1_2$ is a commutator in $G$, by the conjugation
of $g$ to $-g$ in Lemma~\ref{lem:a5}. This is impossible.
The completed Hecke functions are therefore entire by Hecke's theorem
(the degree one case recalled in \cite[\S3.1, p.~5]{Thorner}) after shifting off their
norm powers.

We claim the identity of meromorphic functions
\begin{equation}\label{eq:inductionanalytic}
             P_\chi(s)=Q_\chi(s)\Lambda_F(s,r,\chi).
\end{equation}
Here are the local details, including the ramified factors.
At a finite place write $\chi_v=\xi_v\mu_v$ with $\mu_v$
unramified and $\xi_v(\varpi_v)=1$. Then $\xi_v$ has finite
order, since a continuous character of the compact profinite unit
group has finite image. Indeed a sufficiently small open subgroup
maps into a proper arc about one containing no nontrivial subgroup.
Choose a finite local Galois quotient $D$ through which the action
on the original induced lines and $\xi_v$ both factor, using
reciprocity for $\xi_v$. Tensor these lines by $\xi_v$ before
taking inertia invariants. The orbits of $D$ on the cosets of $H$
in $G$ are unchanged and index the places $u$ of $E$ over $v$.
For a line with stabilizer $D_u$, write $\theta_u$ for its
new character, the original one times the restriction of $\xi_v$.
This restriction is exactly the local norm pullback.
The inertia subgroup $I$ of $D$ has
$[D:I D_u]=f(u/v)$ orbits in that block, permuted cyclically by
Frobenius. This follows by identifying $D/I$ with the residue
Galois group and the image of $D_u$ with the subgroup for the
residue field of $E_u$ \cite[Ch.~8, pp.~139--141]{ANT}.
Equivalently one restricts embeddings
of $E$ into a local algebraic closure, on which the local Galois
group acts transitively for each fixed place.

An inertia orbit contributes no invariant if $\theta_u$ is
nontrivial on $I\cap D_u$. Otherwise it contributes one line,
since an invariant vector is determined by any one coordinate,
and every initial coordinate propagates consistently. In this
case Frobenius acts on the invariant lines as a cycle of length
$f=f(u/v)$. The product of its cycle scalars is
$\theta_u(\Frob_u)$, since the $f$th power of Frobenius can be
adjusted by an inertia element to fix the original line, and
then acts there by the Frobenius of the residue extension over
$E_u$. The unramified twist multiplies this product by
$\mu_v(\varpi_v)^f=\chi_v(\varpi_v)^f$. The characteristic factor of the cycle is
therefore
\[
  1-\theta_u(\Frob_u)\chi_v(\varpi_v)^f q_v^{-f s},
\]
the inverse local factor upstairs because the norm of the
uniformizer has valuation $f$ and the finite part $\xi_v$ was
already included in $\theta_u$. The same calculation applies to
$J$.

At a complex place $v$ the lines give one factor $\Gamma_\C$, shifted
according to $\chi_v$ composed with the norm, per place $u$ above $v$.
Above a real place each fixed line gives the corresponding real
sign, and each pair interchanged by conjugation gives the two
opposite signs. After a twist $\sgn^\delta|\cdot|^{it}$ the
latter contribute
$\Gamma_\R(s+it)\Gamma_\R(s+it+1)=\Gamma_\C(s+it)$, the single
complex factor for the norm pullback. Thus the products agree
everywhere by the character identity of Lemma~\ref{lem:a5}.
Absolute convergence and meromorphic continuation give
\eqref{eq:inductionanalytic}, up to a factor $cA^s$ as explained at the
beginning of this section.

Consequently \eqref{eq:zeros} says precisely that the quotient
in \eqref{eq:inductionanalytic} is entire. Apply
Proposition~\ref{prop:twists} with the full family or with
$D=1$ in the unramified family.
The functional equation with the dual, which is the complex
conjugate at $\bar s$, reflects any pole to $1-\bar s$ for the
same completed product. The epsilon factor is a nonzero constant
times an exponential, so it suffices to consider the closed right half.
Moreover $Q_\chi$ has no zeros with $\Re s\ge1$, by absolute
convergence of its Hecke factors for $\Re s>1$ and their nonvanishing
on $\Re s=1$ \cite[p.~1, \S3.1]{Thorner}, so only
$1/2\le\Re s_0<1$ need be considered.
Finally if $\chi=\nu^{it}\chi_0$ with $\chi_0$ the unitary
normalization of a pure algebraic character, tensor its algebraic
precursor with the finite representation. This preserves purity,
and irreducibility in dimension two gives no invariants after
normalization. Apply \cite[Theorem 1.1]{GW} and translate vertically.
\end{proof}

\paragraph{An explicit family left by the restriction.}
Let $s_F$ be the number of archimedean places and write
$\mathcal L=\{(\log |e|_v)_{v\mid\infty}:e\in\OO_F^\times\}$.
The complex absolute values are squared. By the units theorem
\cite[Theorem 5.9, p.~88]{ANT}, $\mathcal L$ is a full lattice in
$\mathcal H=\{x\in\R^{s_F}:\sum x_v=0\}$. For $s_F>1$ choose a nonzero
$t\in\mathcal H$ with $t\cdot\mathcal L\subset 2\pi\Z$ by using
a dual basis. Set $\chi_\infty(x)=\prod_{v\mid\infty}|x_v|_v^{it_v}$.
It is trivial on global units. Thus the prescription
$(a)\mapsto\chi_\infty(a)^{-1}$ defines a character on principal
fractional ideals. Extend it to all fractional ideals by adjoining
generators of the finite class group and taking roots in the circle,
as in Lemma~\ref{lem:phase}. Composing with the finite idele ideal
map and multiplying by $\chi_\infty$ gives a continuous character
trivial on $F^\times$ and unramified at every finite place.

No imaginary norm shift removes its radial exponents at all
infinite places, because $t$ is nonzero and has sum zero.
A pure algebraic character in unitary normalization is trivial on
all positive radial subgroups, as its powers there are removed by
one common norm power. Thus these twists, indexed by the nonzero
dual lattice vectors, are outside the scope of the finite-order
argument in Theorem~\ref{thm:oneplace}. This describes an actual family of
conditions in \eqref{eq:zeros}, even with all angular and sign exponents
zero.

\paragraph{Over the rationals one function suffices.}
Over $\Q$ a theorem of Booker removes all twists.

\begin{corollary}\label{cor:booker}
Let $F=\Q$ and let $r$ be an irreducible two-dimensional Artin
representation of $G_\Q$. Write $L(s,r)$
for the finite Artin function, the product of the finite Euler factors
of $\Lambda_\Q(s,r,1)$. Then $r$ has a
cuspidal match if and only if $L(s,r)$ has
only finitely many poles, and if and only if $\Lambda_\Q(s,r,1)$ is
entire. If $r$ has projective image $A_5$, these are equivalent to
\eqref{eq:zeros} for the single character $\chi=1$ at all but finitely
many zeros $s_0$ of $Q_1$ with $1/2\le\Re s_0<1$. If $r$ has no match,
then for every finite-order Dirichlet character $\chi$ the function
$\Lambda_\Q(s,r,\chi)$ has infinitely many poles with
$1/2\le\Re s<1$; for projective image $A_5$, equivalently,
\eqref{eq:zeros} fails for $\chi$ at infinitely many zeros of
$Q_\chi$ in that strip.
\end{corollary}

\begin{proof}
If $L(s,r)$ has only finitely many poles then it is automorphic, that
is $r$ has a cuspidal match, by \cite[Corollary, p.~1090]{Booker}. This
statement is proved there for every irreducible two-dimensional complex
Galois representation of $\Q$: the even case in detail, the odd case by
the modifications described there, and the non-icosahedral cases by
Langlands--Tunnell, as noted there. Conversely a match makes
$\Lambda_\Q(s,r,1)$ entire by Proposition~\ref{prop:twists}, and
$L(s,r)$ is $\Lambda_\Q(s,r,1)$ divided by its gamma factor and an
exponential $cA^s$. Since these have entire reciprocals, every pole of
$L(s,r)$ is a pole of $\Lambda_\Q(s,r,1)$. Conversely
$\Lambda_\Q(s,r,1)$ is holomorphic in $\Re s\ge1$, as $L(s,r)$ is
\cite[p.~1091]{Booker}, and by the functional equation in $\Re s\le0$,
while the gamma factor is holomorphic and nonzero in $0<\Re s<1$. So the
two functions have the same poles. Hence the first
two conditions are equivalent to a match.

Now let $\chi$ have finite order and view it as a Galois character by
reciprocity. Then $r\otimes\chi$ is irreducible of dimension two, and
it has a match if and only if $r$ has one, since twisting a match by
$\chi$ gives a match for the twist and conversely. The finite Euler
factors of $\Lambda_\Q(s,r,\chi)$ are those of the Artin function
$L(s,r\otimes\chi)$, by the construction through the relative Weil
group above. As before the two functions have the same poles. If $r$
has no match, the first part applied to $r\otimes\chi$ gives infinitely
many poles of $\Lambda_\Q(s,r,\chi)$. These lie in $0<\Re s<1$. Indeed
the Artin function is holomorphic in $\Re s\ge1$, as stated in
\cite[p.~1091]{Booker}, and the functional equation with the dual, the
complex conjugate at $\bar s$, makes the set of poles symmetric under
$s\mapsto1-\bar s$. Hence infinitely many poles have
$1/2\le\Re s<1$.

For projective image $A_5$, \eqref{eq:inductionanalytic} gives
$\ord\Lambda_\Q(s,r,\chi)=\ord P_\chi-\ord Q_\chi$ with $P_\chi$, $Q_\chi$
entire. So the poles are exactly the zeros of $Q_\chi$ at which
\eqref{eq:zeros} fails. In particular a pole is a zero of $Q_\chi$, and
none has $\Re s\ge1$ by the proof of Theorem~\ref{thm:zeros}. With $\chi=1$ and the
symmetry, finitely many failures of \eqref{eq:zeros} with
$1/2\le\Re s_0<1$ give finitely many poles, hence a match by the first
part. Conversely a match gives no poles, hence no failures.
\end{proof}

Thus over $\Q$ the twists in Proposition~\ref{prop:twists} and in
Theorem~\ref{thm:zeros} are not needed (the radial families above
require more than one archimedean place, so are empty over $\Q$). Conversely, by the last assertion, finiteness of the poles of
$\Lambda_\Q(s,r,\chi)$ for one single finite-order Dirichlet character
$\chi$ already gives a match. The corresponding statements over other fields would follow
from an analogue of \cite{Booker} there, which we do not have.

\subsection{A finite-order converse over imaginary quadratic fields}
\label{ssec:reciprocal}
\sectionopening{In this subsection, we work over an imaginary quadratic field. Theorem~\ref{thm:iqfinite} requires regularity for at least $cX^2$ triples in \eqref{eq:iqwindow} for each chosen $\mathfrak t$ and every sufficiently large $X$.}

We prove that finite-order twists suffice in this case. The
conductors in the criterion may be unbounded at just three prime ideals.
No bound for the orders or the heights of possible poles of the
other twists will be used.

\begin{theorem}\label{thm:iqfinite}
Let $F$ be imaginary quadratic and $r$ an irreducible Artin
representation of dimension two and conductor $\nn$. Take a
rational prime $p$ split as $\pp\overline\pp$ and any prime
ideal $\mathfrak l$ not above $p$. Let $S$ be a finite set
of prime ideals containing these three and all divisors of
$\nn$. Require the classes of primes in $S$ to generate
the class group. Write
$h$ for the class number. In each ideal class choose one
integral ideal $\mathfrak t$ supported on $S$ with
$\ord_v\mathfrak t\ge\ord_v\nn+2$ for all $v\in S$.
Such choices exist by adding multiples of $h$ to exponents.
For $n,k\ge0,\ 0\le j\le n$ use the exact conductors
\begin{equation}\label{eq:iqfamily}
    \mathfrak m_{\mathfrak t}(n,j,k)
       =\mathfrak t\,
           (\pp^j\overline\pp^{\,n-j}\mathfrak l^k)^h .
\end{equation}
Call a conductor regular if $\Lambda_F(s,r,\chi)$ is entire
for every finite-order idele class character $\chi$ of exactly
that conductor. Set
$a=(h/2)\log p$ and $b_0=(h/2)\log N\mathfrak l$.
The following are equivalent.
\begin{enumerate}
\item There is a cuspidal match for $r$.
\item For each chosen $\mathfrak t$, for every sufficiently
large real $X$, at least $c X^2$ of the triples satisfying
\begin{equation}\label{eq:iqwindow}
             |n a+k b_0-X|\le a/2
\end{equation}
give regular conductors, with some fixed $c>0$.
\end{enumerate}
\end{theorem}

The total number of triples in this range is comparable to
$X^2$. Indeed there are $O(X)$ choices of $k$, at most two
choices of $n$ for each, and $O(X)$ choices of $j$. For
$0\le k\le X/(2b_0)$ take $n$ nearest to $(X-kb_0)/a$, so
$n\gg X$. The triples give distinct conductors for a fixed
$\mathfrak t$. Thus in the absence of a match, for some
$\mathfrak t$ there are ranges with $X\to\infty$ in
which a proportion tending to one of the conductors each
support at least one finite-order twist having a pole.
This counts conductors, with no assertion about the
proportion of characters at any one conductor.

\begin{proof}
A match gives regularity for every conductor by
Proposition~\ref{prop:twists}. We prove the converse.
We may suppose that the projective image
is $A_5$ by the solvable case in Subsection~\ref{ssec:settled}.
Thus we have the quotient identity
\eqref{eq:inductionanalytic}. We use finite-order twists first to
obtain functional identities at reciprocals of algebraic integers.
A choice of local vectors will isolate one exact conductor
at a time. We then recover all nonzero angular frequencies, including
their possible poles, from these identities.

\paragraph{The radial function.}
Write $|\cdot|$ for ordinary complex modulus in this subsection,
so $|z|_\infty=|z|^2$. Use the global trace character with
$\psi_\infty(z)=\exp(-4\pi i\Re z)$ and conductor
$\mathfrak d^{-1}$ at finite places, for $\mathfrak d$ the
different. For $x>0$ put
\[
 K(x)=\int_0^\infty e^{-x\cosh u}\,du,\qquad
                   R(z)=|z|K(4\pi |z|).
\]
This is the integral for $K_0$ in \cite[(10.32.9)]{DLMF}.
In particular $K$ is decreasing and holomorphic for $\Re x>0$,
where $|K(x)|\le K(\Re x)$. For positive arguments it decays
exponentially at infinity, by $\cosh u\ge1+u^2/2$, and
$K(x)=\log(1/x)+O(1)$ at zero. For the latter, on
$[0,\log(1/x)]$ integrate $1-e^{-x\cosh u}\le x\cosh u$,
and on the tail use $\cosh u\ge e^u/2$. By symmetrizing the
integral and substituting $v=(x/2)e^u$ one gets
\[
 K(x)=\tfrac12\int_0^\infty e^{-v-x^2/(4v)}\,dv/v.
\]
With probability measure in angle and $dt/t$ in radius, the
Mellin integral of $R$ against $|z|_\infty^{s-1/2}$ is therefore
\begin{equation}\label{eq:iqarch}
 \int_0^\infty K(4\pi t)t^{2s}\frac{dt}{t}
    =\tfrac14(2\pi)^{-2s}\Gamma(s)^2
    =\Gamma_\C(s)^2/16 \qquad(\Re s>0).
\end{equation}
At infinity $r$ is the sum of two trivial lines. The local
epsilon factor of a trivial complex line is one, by applying
\cite[Theorem 4.18(e)]{Poonen} to $e^{-2\pi |z|^2}$, which is
self-dual for the trace pairing and twice ordinary area measure.
Its local integral is a constant times $\Gamma_\C(s)$.

\paragraph{The two sums.}
Use the finite local representations from the proof of
Proposition~\ref{prop:twists}, with central character $\omega_f$.
Let $a(z)=\diag(z,1)$, $n(z)=\matt1z01$, $m(z)=\matt10z1$ and
$w=\matt01{-1}0$. Choose a finite idele $\delta$ generating
$\mathfrak d$. Start with the product $W^{\rm new}$ of the local
newvectors for $\psi_f$, normalized as follows. At $v$ first
take the newvector $W_v^\circ(1)=1$ for the character
$x\mapsto\psi_v(\delta_v^{-1}x)$ of conductor $\OO_v$ and put
$W_v^{\rm new}(g)=W_v^\circ(a(\delta_v)g)$. Its stabilizer contains
$K_1(\nn)$ as in Section~\ref{sec:finite}. Write $A(\mathfrak a)$
for the ordinary Dirichlet coefficients of $L_f(s,r)$, extended by
zero to nonintegral ideals. By \cite[Theorem 4.1 and Corollary 4.4,
pp.~4--5]{Miy} we have
\[
  W^{\rm new}(a(y))=\frac{A((y)\mathfrak d)}{\sqrt{N((y)\mathfrak d)}} .
\]
Indeed the degree $j$ Schur polynomial for a single row is the
coefficient of $X^j$ in $\prod_i(1-\alpha_iX)^{-1}$, and the
modulus factor is $q_v^{-j/2}$.

At $v\in S$ write
$L_v(s,r)^{-1}=\sum_{i=0}^2 c_{v,i}q_v^{-is}$ and replace
this vector by
\[
 W_v(g)=\sum_{i=0}^2 c_{v,i} q_v^{-i/2}
                W_v^{\rm new}(g\,a(\varpi_v^{-i})).
\]
Keep the original vectors elsewhere and denote the resulting
finite product by $W$. Convolution of the series with its
inverse gives
\begin{equation}\label{eq:iqvector}
   W_v(a(y))=\mathbf1_{\{\ord_v y=-\ord_v\mathfrak d\}}
              \quad(v\in S),\qquad
   W(a(y))=\frac{A^S((y)\mathfrak d)}{\sqrt{N((y)\mathfrak d)}} ,
\end{equation}
where $A^S$ is obtained by setting the coefficients at ideals
meeting $S$ to zero. Indeed with $l=\ord_v(y\delta_v)$ the
$i$th term is zero for $i>l$, and otherwise contributes
$q_v^{-l/2}c_{v,i}A(v^{l-i})$. At $v\in S$ right translation
by $a(u)$ for $u\in\OO_v^\times$, by $n(x)$ for $x\in\OO_v$
and by $m(x)$ for $\ord_v x\ge\ord_v\nn+2$ fixes $W_v$.
Moving these matrices past $a(\varpi_v^{-i})$ leaves the
first unchanged, multiplies the upper entry by $\varpi_v^i$
and divides the lower entry by $\varpi_v^i$, respectively.
The assertion follows from $K_1(\nn)$ invariance before
the replacement.

For $g\in\GL_2(\A_f)$ and an idele $t$ define two functions
on the idele class group by reindexing by $F^\times$,
\begin{align*}
 U_g(t)&=\sum_{\gamma\in F^\times}
         W(a(\gamma t_f)g)R(\gamma t_\infty),\\
 V_g(t)&=\sum_{\gamma\in F^\times}
         W(w a(\gamma t_f)g)R(1/(\gamma t_\infty)).
\end{align*}
No invariance under rational matrices interchanging the two
sums is assumed. For each chosen $\mathfrak t$ fix a finite
idele $b$ generating $\mathfrak t$, and write
$\mathfrak b=(b)\mathfrak d$. Thus the $\mathfrak b$ still
represent all ideal classes. We use
\[
 g=g_q=n(-1/q)a(b)
 \qquad (0\ne q\in\OO_F,\quad
          (q)\text{ supported on }\pp,\overline\pp,\mathfrak l).
\]
Both functions are invariant under the complex unit circle and
the finite units $u$ with $u\equiv1\bmod(qb)$, since
\[
 g_q^{-1}a(u)g_q=\matt{u}{(1-u)/(qb)}01
\]
fixes $W$ on the right by the invariance just proved.
Consequently on each norm slice the functions factor through a
finite group after identifying the slice with the norm-one group.
Indeed the ideal class group and the indicated unit quotient are
finite. Split the norm by the positive real subgroup at infinity.
The characters of the finite group extend trivially on this
subgroup and are finite-order characters of conductor dividing
$(qb)$.

We give the Mellin comparison explicitly. Use multiplicative
measures giving finite local unit groups volume one, the measure
of \eqref{eq:iqarch} at infinity and quotient by counting measure
on $F^\times$. Against $\chi(t)|t|_\A^{s-1/2}$, for a finite-order
$\chi$, the integrals unfold respectively to
\[
 \frac{\Gamma_\C(s)^2}{16}\prod_{v<\infty} Z_v(s),
 \qquad
 \frac{\Gamma_\C(1-s)^2}{16}\prod_{v<\infty}\widetilde Z_v(s)
\]
with
\[
 \begin{aligned}
 Z_v(s)&=\int_{F_v^\times} W_v(a(y)g_v)
                      \chi_v(y)|y|_v^{s-1/2}\,d^\times y,\\
 \widetilde Z_v(s)&=\int_{F_v^\times} W_v(w a(y)g_v)
                      \chi_v(y)|y|_v^{s-1/2}\,d^\times y .
 \end{aligned}
\]
These integrals and the unfolded sums converge absolutely
sufficiently far to the right and left respectively. At the
finitely many special places this follows from
\cite[Theorem 2.18(ii), p.~48]{JL}, using
$w a(y)=y a(y^{-1})w$ for the second integral. Elsewhere the
newvector formula and $|A(\pp_v^j)|\le j+1$ give absolute
convergence of the products on those sides. This also proves
local uniform convergence of the sums on each positive ray.
In fact on a compact interval of radii move slightly below its
lower endpoint for $U$, above its upper endpoint for $V$.
The monotonicity of $K$ bounds each summand in absolute value
by a constant times its absolute average on that auxiliary
interval. The unfolded absolute integrals bound these averages
on each of the finitely many components.

Write $L_v(s)$ for the factor of $r\otimes\chi$, and
$L_v^\vee$ for its dual factor. Then
\begin{equation}\label{eq:iqJL}
 \frac{\widetilde Z_v(s)}{L_v^\vee(1-s)}
     =\epsilon_v(s,r\otimes\chi,\psi_v)\frac{Z_v(s)}{L_v(s)} .
\end{equation}
Indeed apply \cite[Theorem 2.18(iii)--(iv), p.~48]{JL}
to the Whittaker function $h\mapsto\chi_v(\det h)W_v(hg_v)$
of the twisted representation. In the dual integral change
$y$ to $y^{-1}$, using the central character
$\omega_v\chi_v^2$ and $\det w=1$. Local compatibility was
verified in Proposition~\ref{prop:twists}. The quotients are
entire, with the first-integral quotient $Z_v/L_v$ equal to
one outside a finite set of places. At the remaining
places it is periodic in $\Im s$ with period $2\pi/\log q_v$,
by continuation from the convergent integral. It is thus
bounded on each fixed closed vertical strip. The global
functional equation and \eqref{eq:iqarch}--\eqref{eq:iqJL}
identify the two unfolded products meromorphically.
Here we use the exact equation with the product of local
epsilon factors from Proposition~\ref{prop:twists}. Equality
up to a zero-free exponential, sufficient for the divisor
identity \eqref{eq:inductionanalytic}, would not suffice for
this inversion.

\paragraph{Choice of the conductor.}
\begin{iqlemma}[Isolation of the exact conductor]\label{lem:iqisolate}
For the vector \eqref{eq:iqvector} and $g_q$ above, each character
of the finite quotient of conductor strictly dividing $(qb)$ gives
zero in both Mellin transforms. If $(qb)$ is regular, then
$U_{g_q}=V_{g_q}$ on every norm slice.
\end{iqlemma}
\begin{proof}
For a character of the finite quotient, at $v\in S$ the
integral $Z_v$ uses $\psi_v(-y/q)W_v(a(yb_v))$.
By \eqref{eq:iqvector} only the shell
$\ord_v y=-\ord_v\mathfrak d-\ord_v b_v$ occurs. On writing
$y=y_0 u$ there with $u\in\OO_v^\times$, the additive
character $u\mapsto\psi_v(-y_0 u/q)$ on $\OO_v$ has
conductor exponent $l=\ord_v(qb)\ge2$. If the conductor
exponent of $\chi_v$ is smaller, its restriction to units
is constant on each additive coset modulo $\pp_v^{l-1}$
inside $\OO_v^\times$. The multiplicative measure there is
a constant times additive measure. More explicitly, on a unit
coset $u_0+\pp_v^{l-1}$ all factors except the additive character
are constant. Translation by $h\in\pp_v^{l-1}$ preserves this coset
and multiplies its integral by $\psi_v(-y_0 h/q)$. The conductor
calculation gives some $h$ for which this multiplier differs from
one. Thus the integral vanishes. A proper divisor drops the exponent
at some $v\in S$, so the first product is zero and \eqref{eq:iqJL}
and the global equation give zero for the second product as well. Otherwise, if no such place exists, the conductor
is exactly $(qb)$, since the character is trivial on the
units outside $S$. In this case the common transform is
entire of finite order by regularity and the quotient
argument of Proposition~\ref{prop:twists}. Indeed $Z_v$ at
$v\in S$ is a monomial times a constant, and outside $S$
the additive phase is trivial on the newvector support
and $Z_v/L_v$ is a monomial from the different. Thus the
local corrections are Laurent polynomials.

On sufficiently far right and left vertical lines the
respective integral formulas are bounded.
The common transform is bounded between them as well. Multiply
by $\exp((-1)^{j+1}\epsilon s^{2j})$ with $2j$ above its order,
use the maximum principle on growing rectangles and then let
$\epsilon\downarrow0$. Gaussian inversion now identifies
the corresponding character
components of $U_g,V_g$ on every norm slice. Explicitly multiply
by $\exp(\epsilon(s-1/2)^2-u(s-1/2))$ at log norm $u$ and shift
the line. On each side this convolves the same character
component of the respective sum with the Gaussian approximate
identity. Continuity and the weighted absolute integrals above
give the limit as $\epsilon\downarrow0$. Finite Fourier
inversion proves the claim.
\end{proof}

\paragraph{Reciprocal points.}
For $z\in\C,\ y>0$ define
\[
 f_{\mathfrak b}(z,y)=
  \frac{y}{\sqrt{N\mathfrak b}}
  \sum_{0\ne\gamma\in\mathfrak b^{-1}}
    A^S((\gamma)\mathfrak b)\psi_\infty(\gamma z)K(4\pi|\gamma|y).
\]
Evaluate the two sums at $t_f=1,\ t_\infty=y$. Then
\begin{equation}\label{eq:iqrecip}
 U_{g_q}(t)=f_{\mathfrak b}(1/q,y),\qquad
 V_{g_q}(t)=f_{\mathfrak b}(-1/q,1/(|q|^2y)).
\end{equation}
For the first, $\psi_f(-\gamma/q)=\psi_\infty(\gamma/q)$
and $N((\gamma)\mathfrak b)=|\gamma|^2N\mathfrak b$.
For the second use
\[
 w n(-1/q)=\diag(q,1/q)n(1/q)m(-q).
\]
The last factor disappears on moving past $a(b)$ since
$m(-qb)$ fixes $W$ on the right. Commuting $w$ past
$a(\gamma)$ first gives the central scalar $\gamma$, and
writing $\diag(q,1/q)=q^{-1}a(q^2)$ gives another rational
central scalar. The finite central character is trivial
on $F^\times$ because its infinite component is
trivial. The diagonal argument becomes $q^2/\gamma$ and the
additive phase has the opposite sign. Reindex by
$\gamma'=q^2/\gamma$ and note
$|1/(\gamma y)|=|\gamma'|/(|q|^2y)$.

Choose $\alpha,\lambda\in\OO_F$ with $(\alpha)=\pp^h$,
$(\lambda)=\mathfrak l^h$ and take
\[
          q=q_{n,j,k}=\alpha^j\bar\alpha^{\,n-j}\lambda^k .
\]
For $u>0$ put
\begin{align}
 H(x,\theta,u)={}&
 f_{\mathfrak b}(e^{-x+i\theta},u e^{-x})\notag\\[-2pt]
  &-f_{\mathfrak b}(-e^{-x+i\theta},e^{-x}/u).
 \label{eq:iqH}
\end{align}
By Lemma~\ref{lem:iqisolate} and \eqref{eq:iqrecip},
\begin{equation}\label{eq:iqnodes}
 H(n a+k b_0,-\arg q_{n,j,k},u)=0,\qquad
    \log |q_{n,j,k}|=n a+k b_0,
\end{equation}
for every $u>0$ whenever \eqref{eq:iqfamily} is regular.
For each $n,k$ the angles are distinct modulo $2\pi$
since $\alpha/\bar\alpha$ is not a root of unity by
its nonzero valuation at $\pp$.

\paragraph{Angular Mellin integrals.}
Write $\theta_m(z)=(z/|z|)^m$ for $m\in\Z$ and define
\[
 D_{\mathfrak b,m}(s)=\sum_{0\ne\gamma\in\mathfrak b^{-1}}
      A^S((\gamma)\mathfrak b)\theta_{-m}(\gamma)|\gamma|^{-2s}.
\]
It converges absolutely for $\Re s>1$ and is zero unless
$\theta_m$ is trivial on $\OO_F^\times$. Call such $m$
admissible. For each admissible $m$, the characters trivial
on finite units with infinite part $\theta_m$ exist by
extending the prescription $(\gamma)\mapsto\theta_{-m}(\gamma)$
from principal ideals, and differ precisely by ideal class
characters. For every one of them
\begin{equation}\label{eq:iqclasses}
 L_f^S(s,r,\chi)=\frac{1}{|\OO_F^\times|}
   \sum_{\mathfrak b}\chi_f(\mathfrak b)(N\mathfrak b)^{-s}
                                  D_{\mathfrak b,m}(s).
\end{equation}
Here $\chi_f(\mathfrak b)$ denotes its value on a finite
idele generating $\mathfrak b$, and the superscript $S$
omits those Euler factors. This follows by grouping ideals
coprime to $S$, each generator counted once for each unit.
The omitted factors have neither zeros nor poles in $\Re s>0$
by the unitary local roots. Class character orthogonality
inverts the formula. In
particular the functions $D_{\mathfrak b,m}$ are meromorphic.

For $r_0>0$ put
\[
 J_m(r_0)=\int_0^{2\pi} e^{im\phi-4\pi i r_0\cos\phi}
                                      \frac{d\phi}{2\pi}.
\]
Define for $\Re s>0$
\[
 B_m(s,u)=\int_0^\infty r_0^{2s}J_m(r_0)
  \big[uK(4\pi r_0 u)-(-1)^m u^{-1}K(4\pi r_0/u)\big]
                                        \frac{dr_0}{r_0}.
\]
For real $x$ put
\[
 H_m(x,u)=\int_0^{2\pi}e^{im\theta}H(x,\theta,u)\,\frac{d\theta}{2\pi}.
\]
By
$r_0=|\gamma|e^{-x}$ and $\phi=\theta+\arg\gamma$,
\begin{equation}\label{eq:iqMellin}
 \int_\R e^{(1-2s)x} H_m(x,u)\,dx
    =\frac{1}{\sqrt{N\mathfrak b}}
             D_{\mathfrak b,m}(s) B_m(s,u)
                   \qquad(\Re s>1).
\end{equation}
Absolute convergence follows by the same substitutions with
absolute values and \eqref{eq:iqarch}. Translation by $\pi$
accounts for $(-1)^m$. The series defining $H$ decays faster
than any exponential as $x\to-\infty$ for $u$ in a compact
positive interval, by exponential decay of $K$, polynomial
growth of the coefficients and the lattice point bound
$O_{\mathfrak b}((1+\varrho)^2)$ in a disk of radius $\varrho$ obtained
by disjoint disks at the lattice points.

There are constants $c,C>0$ such that
\begin{equation}\label{eq:iqdecay}
      |B_m(s,u)|\le C e^{-c(|m|+|\Im s|)}
              \quad(1/2\le\Re s\le2,\quad 1\le u\le2).
\end{equation}
Indeed shift $\phi$ by $i\delta\sgn(m)$, using periodicity,
and rotate the positive ray of $r_0$ through
$\delta\sgn(\Im s)$ for a sufficiently small fixed $\delta>0$.
On all intervening rays the possible exponential growth
from the cosine is at most $\exp(4\pi |r_0|O(\delta))$,
absorbed at infinity by either $K$ since both real parts
of the arguments are at least $\pi|r_0|$. At zero the
logarithmic estimate applies. The arcs therefore disappear
and the two shifts give \eqref{eq:iqdecay}.

\paragraph{An upper bound from the possible poles.}
Suppose some $D_{\mathfrak b,m}$ with $m\ne0$ has a pole in
$0<\Re s<1$. Let $\beta$ be the supremum of their real parts,
over all the chosen $\mathfrak b$ and all nonzero $m$. In this
strip the gamma factors are regular and nonvanishing. Thus
\eqref{eq:iqclasses} and its inverse identify $\beta$ with the
supremum for completions of the corresponding twists. Reflection,
as in Theorem~\ref{thm:zeros}, gives $1/2\le\beta\le1$. There
are no further poles on $\Re s\ge1$.

For each $\beta<\sigma_0<2$ we have
\begin{equation}\label{eq:iqDgrowth}
 |D_{\mathfrak b,m}(s)|\ll_{\sigma_0}
      (3+|m|+|\Im s|)^{C_{\sigma_0}}
         \qquad(\sigma_0\le\Re s\le2,\quad m\ne0).
\end{equation}
Here and below constants can depend on the fixed fields,
representation and ideals. To prove the estimate, use the finite
parts of the numerator and denominator in
\eqref{eq:inductionanalytic}. Denote them by $P,Q$ in this
paragraph. Each is entire. Its inducing field is totally
imaginary since it contains $F$. At every infinite place
the local completion is by $\Gamma_\C(s+|m|/2)$, since
the embeddings restrict to the two complex embeddings
of $F$, giving exponents
$m$ or $-m$ and finite-order characters are trivial on
$\C^\times$. The finite conductors are fixed, as the
varying characters are unramified there. Consequently
on any fixed vertical strip both finite functions satisfy
a polynomial bound in $3+|m|+|\Im s|$. Indeed on a line
$\Re s=1+j$ with $j$ a sufficiently large positive integer
use absolute convergence. On the reflected line $\Re s=-j$
the gamma ratio is bounded by a polynomial by conjugation
and $2j+1$ applications of the gamma recurrence, also at a
zero of the reciprocal gamma factor. Divide by a sufficiently
large power of $2+j+|m|+s$ and use the maximum principle
with the exponential factor used above. For each fixed
character finite order holds by the Hecke theorem used in
Theorem~\ref{thm:zeros} and the reciprocal gamma product.
The boundary constants after division are independent of
the character, so the bound is uniform.

For $t\in\R$, on the disk of radius four about $2+it$,
the positive parts of $\log |P|,\log|Q|$ are thus
$O(\log(3+|m|+|t|))$. At the center $|Q|\gg1$ by the Euler
product. The submean inequality on circles centered there
and integration in the radius give the same logarithmic
bound for the area integral of the negative part of
$\log|Q|$. On the indicated strip the quotient $P/Q$ is
holomorphic even after enlargement to the left by
$(\sigma_0-\beta)/2$. At each point of ordinate $t$ in
that strip apply the area submean inequality for
$\log|P/Q|$ on the disk of radius
$\min(1/4,(\sigma_0-\beta)/2)$. The preceding integral
bounds give a polynomial bound for $P/Q$, including at
cancellations. This is the finite part $L_f(s,r,\chi)$
by local induction. Multiply by the finitely many inverse
local factors, uniformly bounded on this strip, and invert
\eqref{eq:iqclasses} to obtain \eqref{eq:iqDgrowth}.

Let $H^\circ$ be $H$ minus its angular mean. Invert
\eqref{eq:iqMellin} for $m\ne0$ on the line at two, shift to
$\sigma_0$ and sum the nonzero angular Fourier modes. These operations
are justified by \eqref{eq:iqdecay} and \eqref{eq:iqDgrowth}.
More explicitly the ordinary Fourier frequency in the
inversion in $x$ is $2\Im s$, with inverse multiplier
$e^{(2s-1)x}$ and measure $d\Im s/\pi$. The mean has been
removed. For real arguments the continuous sum agrees
with $H^\circ$ by Fourier uniqueness.
For a fixed $\eta>0$ chosen small enough we obtain a
holomorphic extension in $x,\theta$ and
\begin{equation}\label{eq:iqstrip}
    |H^\circ(x,\theta,u)|\ll_{\sigma_0} e^{(2\sigma_0-1)\Re x}
        \qquad (|\Im x|,|\Im\theta|<\eta,\quad 1\le u\le2).
\end{equation}
In particular $\eta$ does not decrease as $\sigma_0$ tends
to $\beta$. This is why we estimated every angular
coefficient with its dependence on $m$.

\paragraph{Using the evaluation points.}
We show that for a fixed $\rho>0$ independent of $\sigma_0$
one can save $e^{-\rho x}$ in \eqref{eq:iqstrip} on the
real axis as $x\to+\infty$, with $\theta$ real and
arbitrary. Write $A=2\sigma_0-1$ and $G=e^{-Ax}H^\circ$. For
the strip $|\Im z|<\eta$ set
\[
              b_\eta(z)=\tanh(\pi z/(4\eta)).
\]
This maps the strip bijectively to the unit disk. If a
bounded holomorphic function on the strip vanishes at
distinct real $v_j$, division by the product of the
$b_\eta(z-v_j)$ preserves the bound by the disk Schwarz
lemma at each zero.

By the hypothesis for $X=x$, at least $c_0 x$ different
indices $k$ admit a choice of $n$ in \eqref{eq:iqwindow}
with at least $c_0x$ regular triples as $j$ varies, for a
fixed $c_0>0$. Indeed there are only $O(x)$ pairs $(n,k)$,
at most two per $k$, and only $O(x)$ triples per pair.
First omit the pairs contributing fewer than a sufficiently
small multiple of $x$, then count the remaining pairs.

At any of these points $x'=na+k b_0$ the values of
$G(x',\theta,u)$ at the corresponding angles in
\eqref{eq:iqnodes} are all equal, since their common
subtracted term is independent of $\theta$. Subtract
this common value. For any real $\theta$ the resulting
function has at least $c_0x$ distinct angular zeros at
distance at most $2\pi$ from $\theta$ by periodicity.
The strip factors there are bounded by
$\tanh(2\pi^2/(4\eta))<1$. The difference is therefore
$O_{\sigma_0}(e^{-c_1 x})$ on the whole real circle for
some fixed $c_1>0$. Since $G$ has mean zero in angle,
the same bound holds for $G$ itself,
\begin{equation}\label{eq:iqfirstgain}
        |G(x',\theta,u)|\ll_{\sigma_0} e^{-c_1 x}.
\end{equation}

\begin{iqlemma}[Spacing of the logarithmic radii]\label{lem:iqspacing}
For $a,b_0$ in Theorem~\ref{thm:iqfinite} there exists $C_1>0$
such that, writing $\|t\|$ for distance to the nearest integer,
\begin{equation}\label{eq:iqspacing}
        \prod_{j=1}^N \|j b_0/a\|\ \ge\ e^{-C_1 N}
                           \qquad(N\ge1).
\end{equation}
\end{iqlemma}
\begin{proof}
The number $\xi=b_0/a$ is irrational since $|\lambda|^2$
and $|\alpha|^2$ are powers of different rational primes.
Also $\|j\xi\|\ge e^{-C_2j}$, after enlarging $C_2$,
by comparing the two different integers
$|\lambda|^{2j}$ and $|\alpha|^{2l}$ for the nearest
integer $l$ to $j\xi$ and applying the mean value theorem
to their logarithms. Choose $q_*\le N$ minimizing
$\|q_*\xi\|$ among positive indices at most $N$.
For $1\le i<q_*$, the nearest integers $l_i,l_{q_*}$
satisfy $q_* l_i\ne i l_{q_*}$, since equality would
contradict minimality. Thus
\[
  1\le q_*\|i\xi\|+i\|q_*\xi\|\le 2q_*\|i\xi\|.
\]
In any block of at most $q_*$ consecutive indices the
points modulo one have pairwise separation at least
$1/(2q_*)$. In increasing order of distances from zero,
the first distance is at least $\|q_*\xi\|\ge e^{-C_2q_*}$ by the
minimality of $q_*$, and the
$r$th for $r\ge2$ is at least $(r-1)/(4q_*)$ by counting
points in an arc. Their product is at least
$e^{-C_2q_*}(q_*-1)!/(4q_*)^{q_*-1}\ge e^{-C_3q_*}$,
using the integral of $\log t$ to bound the factorial.
For a last block of length $l<q_*$ the product bound is still
valid, since the omitted factors $(r-1)/(4q_*)$ for $l<r\le q_*$
are at most one. There are at most $2N/q_*$ nonempty blocks.
Multiplication proves \eqref{eq:iqspacing}.
\end{proof}

Take $N=\lfloor\kappa x\rfloor$ for a small fixed $\kappa>0$.
The eligible indices $k$ are in $[0,C_5 x]$. Partition that
interval into blocks of $N$ consecutive integers, the last
possibly shorter. Some block contains $\ge c_2 N$ eligible
indices, with $c_2>0$ independent of $\kappa$ for large $x$.
Choose one corresponding point $x_k=n a+k b_0$ for each
such $k$ in the block. The points are distinct, and
$|x_i-x_j|\ge a\|(i-j)\xi\|$. Since $|b_\eta(t)|\gg |t|$
for real $|t|\le a$, \eqref{eq:iqspacing} applied on
each side of $j$ gives, with products over chosen indices,
\[
 \sup_{|\Im z|<\eta}
 \left|\prod_{i\ne j}
   \frac{b_\eta(z-x_i)}{b_\eta(x_j-x_i)}\right|
                       \le e^{C_4N}.
\]
Interpolate $G(\,\cdot\,,\theta,u)$ at the $x_j$ by the sum
of these products times its values there. By
\eqref{eq:iqfirstgain} the sum is bounded throughout
the strip by $O_{\sigma_0}(N e^{C_4N-c_1x})$.
Take $\kappa$ still smaller to make this exponentially
small. Subtracting the interpolant leaves a bounded
function vanishing at all $x_j$. Division by the strip
factors as before bounds its value at $x$ by
$O_{\sigma_0}(\tanh(\pi a/(8\eta))^{c_2 N})$. We have proved
the asserted saving, with $\rho$ independent of
$\sigma_0$.

\paragraph{Why a pole cannot be invisible.}
By the saving and the rapid decay at the other end,
the left side of \eqref{eq:iqMellin} is holomorphic for
$\Re s>\sigma_0-\rho/2$, for every $1\le u\le2$.
Take $\sigma_0$ sufficiently close to $\beta$ that this
half-plane contains a pole $s_*=\sigma+i\tau$ of some
$D_{\mathfrak b,m}$ with $\sigma>0$, $m\ne0$. Thus
$B_m(s_*,u)=0$ throughout this interval, and hence for
all $u>0$ by holomorphy in $\Re u>0$ from the integral.
Since
$-1$ is a global unit, $|m|\ge2$.

This contradicts the following nonvanishing statement.

\begin{iqlemma}[Visibility of a pole]\label{lem:iqvisible}
For $0<\Re s_*<1$ and $|m|\ge2$, the function
$u\mapsto B_m(s_*,u)$ cannot vanish identically on $(0,\infty)$.
\end{iqlemma}
\begin{proof}
Suppose it does and write $s_*=\sigma+i\tau$.
With $dz$ ordinary area define
\[
 L(z)=|z|^{2s_*-2}\theta_m(z)K(4\pi |z|),\qquad
       \widehat L(v)=\int_\C L(z)\psi_\infty(zv)\,dz.
\]
The function $L$ is integrable with every nonnegative
moment, and its moments of degrees zero and one vanish by
angular integration. Consequently
$\widehat L(v)=O(|v|^2)$ at zero. Its absolute value is
radial, by changing the angle. For $v>0$ put
$J(v)=\widehat L(v)/(2\pi)$. Changing radii in the two
terms of $B_m$ gives
\[
     u^{1-2s_*}J(1/u)=(-1)^m u^{2s_*-1}J(u).
\]
For $u\ge1$ this yields
$|J(u)|=u^{2-4\sigma}|J(1/u)|\ll u^{2-4\sigma}u^{-2}$.
Radiality of the modulus therefore gives
$\widehat L(v)=O(|v|^{-4\sigma})$ at infinity. Take a smooth nonnegative, nonzero function
$h_0$ supported in $(1,2)$ and set
$\varphi(z)=|z|^{-2i\tau}\theta_{-m}(z)h_0(|z|)$.
For $R_0\to\infty$, substitution and the logarithmic
estimate for $K$ give
\[
 \left|\int_\C L(z)\varphi(R_0z)\,dz\right|
                       \asymp R_0^{-2\sigma}\log R_0 .
\]
On the other hand, Fourier inversion of the smooth test
function and integration by parts bound this by a constant
times
\[
 R_0^{-2}\int_\C (1+|v|)^{-4\sigma}(1+|v|/R_0)^{-4}\,dv
       \ll R_0^{-\min(2,4\sigma)}\log R_0 .
\]
Indeed, split the radial integral at $1$ and $R_0$. On
$[1,R_0]$ the integrand including the radial Jacobian is
$O(t^{1-4\sigma})$, giving the logarithm at $\sigma=1/2$.
Beyond $R_0$ its integral is $O(R_0^{2-4\sigma})$.
Since $\min(2,4\sigma)>2\sigma$, the upper bound contradicts
the preceding lower bound.
\end{proof}

Thus Lemma~\ref{lem:iqvisible} rules out the putative pole.
By \eqref{eq:iqclasses} all the nonzero angular twists in it have
entire completions.

\paragraph{The remaining frequency.}
Choose a generator of $\pp^h$ as above. The nonzero ideal
polynomial $X_\pp^h-X_{\bar\pp}^h$ vanishes identically
after substitution for each finite-unramified character
of angular frequency zero. Indeed that character is a
class character times a power $\nu^{it}$, and the two
prime powers are principal of equal norm. At nonzero
angular frequency the required holomorphy holds by the
preceding argument, allowing a vertical translation.
Proposition~\ref{prop:twists} proves the match.
\end{proof}

The use of the circle in the first Mellin inversion was
specific to this field. In positive unit rank, finite-order
characters recover averages over the connected part of
the norm-one quotient. Even with spherical vectors at
infinity these averages include a radial torus. The
individual values in \eqref{eq:iqrecip} have
not been recovered there.

\subsection{Regularity at prime conductors only}
\label{ssec:iqprime}
\sectionopening{In this subsection, we restrict the comparison to prime conductors. Theorem~\ref{thm:iqprime} uses a lower bound of $CR\log R$ regular primes in each ideal class and each sufficiently large range \eqref{eq:iqdyad}.}

There is a second finite-order criterion. It uses no characters
unramified at all finite places, and the moving prime need
never divide the conductor of $r$. Retain the imaginary
quadratic field $F$, $r,\nn,h$ and the meaning of regular
conductor from Theorem~\ref{thm:iqfinite}. Choose a rational
prime $p=\pp\overline\pp$ split in $F$ and prime to $\nn$.
Put $\mathfrak f=\nn(p)^h$.

\begin{theorem}\label{thm:iqprime}
There exists $C>0$ such that $r$ has a match if and only
if, for each ordinary ideal class and all sufficiently
large dyadic $R=2^j$, at least $C R\log R$ of the
degree-one prime ideals $\mathfrak P$ in the class with
\begin{equation}\label{eq:iqdyad}
                  R^2\le N\mathfrak P<4R^2
\end{equation}
are regular. In particular, if there is no match, in some
ideal class and along infinitely many such intervals
all but $O(R\log R)$ of these prime ideals support a
finite-order twist of exact conductor $\mathfrak P$ having a pole.

One can also choose in advance a set of $O(\log R)$
of these prime ideals per class and interval such that
regularity of all the chosen prime ideals for all sufficiently
large $R$ suffices.
\end{theorem}

Each ideal class has an integral representative coprime to
$\mathfrak f$. Indeed choose an integral representative of
the inverse class and an element in it of exactly its
valuations at the finitely many prescribed places, by the
Chinese remainder theorem. Divide the principal ideal of this
element by the representative. The number of available primes
per class in \eqref{eq:iqdyad} is comparable to $R^2/\log R$.
Apply the ray class field theorem with trivial modulus
\cite[Ch.~V, Theorem 3.6, p.~158]{CFT} and
\cite[Theorem 1.1, p.~2]{TZ} at the endpoints for the fixed
abelian extension. Each class gives a singleton, and a possible
fixed exceptional exponent is strictly less than one. Primes
of degree two account for only $O(R)$ terms. The count here
and the size of the chosen set concern prime ideals.
Regularity at a chosen prime requires all finite-order
characters of that exact conductor.

\paragraph{A lattice estimate.}
We first give the interpolation argument used for the primes.
Let $\mathcal A$ be a closed annulus of positive inner radius
in the real plane after a fixed invertible linear change of
coordinates. For $R\ge2$ consider functions $F_R$ holomorphic
on a fixed complex neighborhood of $\mathcal A$ in $\C^2$
and bounded there by $M R^D$, for fixed $D,M$.
For any fixed $A>0$ there is a constant $C_A$ such that
\begin{equation}\label{eq:iqlattice}
 \#\{v\in\mathcal A\cap R^{-1}\Z^2:F_R(v)=0\}
      \ge C_A R\log R
      \quad\Longrightarrow\quad
         \sup_{\mathcal A}|F_R|\ll R^{-A}.
\end{equation}
Constants may depend on $\mathcal A$, the neighborhood
and $M,D$.

To prove this, divide by $M R^D$ so the bound is one.
Choose $0<\delta<1$ so the complex polydisk of radii
$10\delta$ about each point of $\mathcal A$ is available.
A bound $E\le1$ on a polydisk of radii $\delta$ centered
in $\mathcal A$ propagates throughout $\mathcal A$ with
bound $E^\tau$ for some fixed $\tau>0$. In fact on each
complex line through the center the maximum at radius
$2\delta$ is bounded by $E^{1/2}$ using the radii $\delta$
and $4\delta$, with the sup norm for distance. This follows
by majorizing the logarithm of the modulus on the intervening
annulus by the harmonic function affine in log radius with
these boundary bounds. A step of length at most $\delta$
now gives the bound on the next polydisk. A fixed finite
number of such steps suffices by bounded path lengths in
$\mathcal A$.

Cover $\mathcal A$ by a fixed finite number of closed real
squares of radius $\delta$ centered in $\mathcal A$. Some
square contains a fixed fraction of the zeros in
\eqref{eq:iqlattice}. Translate its center to zero for the
estimates. In that square there are at most $C_0 R$ rows
and at most $C_0 R$ points in each. List their zero counts
in decreasing order $b_1,b_2,\ldots$. Put $N=\lceil B\log R\rceil$
for a large fixed $B$. For any fixed $L$ we may choose
$C_A$ sufficiently large depending on $B,L$ so that
some $j\ge N$ satisfies
\begin{equation}\label{eq:iqrow}
                 b_j\ge L N(1+\log(C_0R/j)).
\end{equation}
Otherwise the total is at most $C_0RN$ plus
$LN\sum_{j\le C_0R}(1+\log(C_0R/j))\ll LN R$,
by integration, taking $L\ge1$.

On any of the first $j$ rows use the disk of radius
$8\delta$ in the first variable. Each zero $a_1$ in
$[-\delta,\delta]$ allows division by the factor
\[
           \frac{8\delta(z-a_1)}{(8\delta)^2-\bar a_1 z}
\]
without increasing the bound, by the Schwarz lemma.
At $|z|\le\delta$ its modulus is at most $16/63$.
Thus the bound on these rows is $\exp(-c b_j)$ on
the full complex disk of radius $\delta$. Sort the $j$
row ordinates by size and take $N$ of them with spacing
at least $j/(2NR)$ by taking every $\lfloor j/N\rfloor$th
ordinate. In the second variable interpolate these small
values by the Lagrange polynomial. For $|z|\le8\delta$
the numerator of any fundamental polynomial is bounded
by $(9\delta)^{N-1}$, and the denominator for index $i$
is at least
\[
              (j/(2NR))^{N-1}(i-1)!(N-i)!.
\]
The sum of their moduli is at most
$\exp(C_1N(1+\log(C_0R/j)))$ by the binomial theorem
and the integral estimate for $\log((N-1)!)$.
Choose $L$ large in \eqref{eq:iqrow}. The interpolant
is then $O(e^{-N})$ on this disk. Subtract it, and
divide out the $N$ zeros by the same disk factors as
before. This gives $O(e^{-c_2 N})$ on the polydisk of
radii $\delta$. Propagation and then the choice of $B$
prove \eqref{eq:iqlattice}.

\paragraph{Fewer points by a differential equation.}
We record a refinement of the lattice estimate. Allow an
additional variable $v_3$ in a fixed real closed interval
$I$ of positive length, with the same bound $MR^D$ on a
fixed complex neighborhood of $\mathcal A\times I$.
All the vanishing conditions are now required for every $v_3\in I$.
Assume that in the two real lattice coordinates $(v_1,v_2)$
and the additional coordinate the function satisfies a
fixed linear differential equation of order $d$, with
holomorphic coefficients near this compact set and with
the coefficient of $\partial_2^d$ nowhere zero there.
From any $\gg R^2/\log R$ available points one can choose
$O_A(\log R)$ whose vanishing implies
$F_R\ll R^{-A}$ on a fixed complex neighborhood of
$\mathcal A\times I$.

The neighborhood can be chosen
independently of $R$. Vanishing at an evaluation point holds
also for the complex third coordinate near $I$ by
holomorphy. The same conclusion on a neighborhood in
\eqref{eq:iqlattice}, without a choice of points or a differential
equation, already follows from its polydisk proof applied
at each such third coordinate.

Here are details of propagation from one row. Divide by
the leading coefficient, write $t=v_2$, $z=(v_1,v_3)$,
and put $F=F_R/(M R^D)$. In a uniform neighborhood of a
point $(t_0,z_0)$ of the compact set the equation has the
form
\[
 \partial_t^d F
     =\sum_{j<d,\ j+|\mu|\le d}
            a_{j\mu}(t,z)\partial_t^j\partial_z^\mu F.
\]
At the center every derivative of order $k$ of these
coefficients is bounded by $C D_0^k k!$, by Cauchy's
inequality, uniformly in the point. Suppose the first $d$
normal data $\partial_t^j F(t_0,z)$, $0\le j<d$, are
bounded by $\epsilon$ in a fixed complex tangential
polydisk about $z_0$. Then on another fixed polydisk in
all three variables $|F|\le2\epsilon$. Indeed at the
center we have, for $m=l+|\alpha|$,
\begin{equation}\label{eq:iqCK}
 |\partial_t^l\partial_z^\alpha F|
                 \le\epsilon K_1^l L_1^m m!
\end{equation}
for sufficiently large constants $K_1,L_1$ independent
of $\epsilon$. For $l<d$ this follows by Cauchy's
inequality. For $l\ge d$ differentiate the equation and
use induction on $l$, with all tangential orders allowed.
If $k$ of the $m-d$ derivatives fall on a coefficient,
the remaining function derivative has normal order at
most $l-1$ and total order at most $m-k$. Grouping by
$k$, the loss relative to \eqref{eq:iqCK} for a single
coefficient is at most
\[
 \frac{C}{K_1}\sum_{k=0}^{m-d}(D_0/L_1)^k
       \binom{m-d}{k}\frac{k!(m-k)!}{m!}\le\frac{2C}{K_1}
\]
for $L_1\ge2D_0$. Increase $K_1$ to absorb the finite
number of coefficients. Summing the Taylor series where
$L_1(K_1|t-t_0|+\sum |z_i-z_{0,i}|)\le1/2$
proves the assertion.

Choose a small fixed square in the preceding cover with
$\gg R^2/\log R$ available points, and partition its rows
into intervals of width $R^{-1/2}$ in the second coordinate.
One interval contains $\gg R^{3/2}/\log R$ points.
For any fixed $m_0>d$ and $B>0$, for large $R$ we can
therefore take $m_0$ different rows with
$\lceil B\log R\rceil$ chosen points on each. Indeed
there are $O(R)$ points per row and $O(\sqrt R)$ rows
in the interval. The data on each chosen row are
$O(R^{-cB})$ after normalization throughout a common
first-coordinate disk and a complex neighborhood of $I$,
by the disk factors in the proof of \eqref{eq:iqlattice}.
One may use a first-coordinate disk of radius $2\delta$
instead of $\delta$ there, since the factors are still
bounded by a constant strictly less than one.

Choose $t_0$ on one of these rows and take its first
coordinate at one of the chosen points. Interpolation
at the $m_0$ rows in the second variable loses $O_{m_0}(R^{m_0-1})$
on the disk of radius $4\delta$ about $t_0$, by separation
$1/R$. Take $B$ sufficiently large that the interpolant is
$O(R^{-m_0})$ there. Subtract it and divide by the $m_0$
disk factors of the rows. On the disk of radius $R^{-1/2}$
the factors are each $O(R^{-1/2})$, so the original
normalized function is $O_{m_0}(R^{-m_0/2})$ there.
Cauchy's inequality gives $O_{m_0}(R^{-(m_0-d+1)/2})$
for all $d$ normal data on a fixed tangential polydisk.
By \eqref{eq:iqCK} the same bound holds on a fixed
polydisk about the chosen point, with radii independent
of $m_0$ and $B$. Apply the preceding propagation by
complex lines in three variables. Choosing $m_0$ large
enough, then $B$, gives the claimed bound even after
restoring $M R^D$. The choice only uses the locations
of the points and uniform estimates.

\begin{proof}[Proof of Theorem~\ref{thm:iqprime}]
A match gives all the required holomorphy. We prove that
either criterion suffices, again assuming projective image $A_5$
in view of the solvable case. For each ordinary class take
an integral ideal $\mathfrak c$ representing it and prime
to $\mathfrak f$, and a finite idele $b$ generating
$\mathfrak c$. We keep $\mathfrak b=\mathfrak c\mathfrak d$.
For each available prime away from the fixed finitely many
divisors of $\mathfrak c\mathfrak f\mathfrak d$ choose
\[
    \mathfrak P=(q)\mathfrak c,\qquad q\in\mathfrak c^{-1}.
\]
In particular $q$ can have denominators.

\paragraph{Eliminating class characters.}
Use the two sums $U_g,V_g$ above with $g=g_q=n(-1/q)a(b)$.
Denote by $\pi_v$ the finite idele equal to a uniformizer
at $v$ and one elsewhere, and now use the vector
\begin{equation}\label{eq:iqdiff}
 W^*(g)= W^{\rm new}(g a(\pi_{\pp}^{-h}))
          -W^{\rm new}(g a(\pi_{\bar\pp}^{-h})).
\end{equation}
We use linearity in the vector for all Mellin calculations.
As before, $a(u)$ for finite units, $n(z)$ for finite integral
$z$ and $m(z)$ for $z$ divisible by $\mathfrak f$ fix $W^*$
on the right, by commuting through the two shifts. Therefore
the finite-order characters occurring on the norm slices
have conductor dividing $(qb)=\mathfrak P$. For characters of
exact conductor $\mathfrak P$, if $\mathfrak P$ is regular the
same comparison and inversion as in \eqref{eq:iqJL} apply.
As for the local corrections, outside $\mathfrak P$ the
additive phase $\psi_v(-y/q)$ is trivial on the support of
$W^{\rm new}_v(a(y b_v))$ and also after either shift.
Indeed $(qb)$ is a unit locally and any shift raises the
minimum valuation of $y$. At $\mathfrak P$ the phase is
one on every shell above the first. Thus the local series
divided by the twisted Euler factors are Laurent polynomials
as before, by summing an unramified tail or integrating a
nontrivial unit character on it.

For an everywhere unramified finite-order $\chi$, the first
integral for the term shifted at $v=\pp$ or $\bar\pp$ is
the unshifted integral times
\[
                     \chi_f(v)^h p^{-h(s-1/2)} .
\]
Here change $y$ to $\pi_v^h y$ at that finite place,
using triviality of the phase on both supports. Both
character powers equal one since $v^h$ is principal and
$\chi_\infty=1$. The two terms in \eqref{eq:iqdiff}
therefore cancel on the entire right half-plane of
convergence. By \eqref{eq:iqJL} and the exact functional
equation their difference vanishes also on the far left.
Inverting separately on the two lines gives zero in both
sums for these components. There is no contour shift
through possible poles of the class twists.
Finite Fourier inversion now gives $U_{g_q}(t)=V_{g_q}(t)$
whenever $\mathfrak P$ is regular.

\paragraph{A second finite vector.}
This time $m(-qb)$ need not stabilize $W^*$. However
\[
                   W'(g)=W^*(g\,m(-qb))
\]
depends only on the image of the integral finite adele
$qb$ modulo $\mathfrak f$, by the same lower unipotent
invariance. There are only finitely many such vectors.
For $W_1=W^*$ and any such $W_2=W'$ put
\[
 f_i(z,y)=y\sum_{\gamma\in F^\times}
       |\gamma| W_i(a(\gamma b))\psi_\infty(\gamma z)
                                K(4\pi|\gamma|y),\qquad i=1,2 .
\]
As in \eqref{eq:iqrecip}, moving the lower unipotent past
$a(b)$ and retaining it in the vector gives
\begin{equation}\label{eq:iqprimeidentity}
       f_1(1/q,y)= f_2(-1/q,1/(|q|^2 y))\qquad(y>0)
\end{equation}
for every regular $\mathfrak P$ giving this $W'$.

For either vector the nonzero terms lie on a
fixed fractional ideal, and their coefficients have at most
polynomial growth. To see the first claim, at each finite
place some open group of upper unipotents fixes the local
vector. Thus $\psi_v(\gamma b_v z)=1$ on that subgroup
whenever the diagonal value is nonzero. This bounds
$\ord_v\gamma$ below, by zero outside a finite set.
At each of the exceptional places the local integral of
the absolute value of the diagonal function against
$|y|_v^{s-1/2}$ converges for some real $s$ by
\cite[Theorem 2.18(ii), p.~48]{JL}. Right invariance by
$a(u)$ for a fixed open group of units makes the value on
each shell bounded by a constant times $|y|_v^{1/2-s}$,
by integrating on its unit coset. The newvector bound
at all other places and the fixed lower valuation bounds
thus give polynomial growth in $|\gamma|$ by the product
formula. These arguments apply separately to the two
products in each vector.

\paragraph{Interpolation in the denominator.}
For $1\le u\le2$ put
\[
 H(x,\theta,u)=
 f_1(e^{-x+i\theta},u e^{-x})
     - f_2(-e^{-x+i\theta},e^{-x}/u).
\]
For $q=R v$ use $v$ in a fixed integral basis of the
lattice $\mathfrak c^{-1}$, thus identifying $v\in\C$
with its two real coordinates. On the annulus
\[
      \mathcal A=\{v:1\le N\mathfrak c\, |v|^2\le4\}
\]
consider $F_R(v)=H(\log R+\log|v|,-\arg v,u)$.
By \eqref{eq:iqprimeidentity} the generators of regular
primes in \eqref{eq:iqdyad} giving this $W'$ give zeros
at points of $R^{-1}\Z^2$. Distinct prime ideals give
distinct points.

We verify the analytic bounds in \eqref{eq:iqlattice}.
In the two complexified coordinates replace $v$ and
$\bar v$ by their respective linear forms and choose the
positive branch of $(v\bar v)^{1/2}$ near the real annulus.
For real coordinates the phase uses
$\Re(\gamma/v)=(\gamma/v+\bar\gamma/\bar v)/2$,
which extends by this same formula. Its imaginary part
in the extension is at most $\epsilon|\gamma|$ on a
sufficiently small fixed neighborhood. The two heights
are $u/(R|v|)$ and $1/(uR|v|)$, of real part $\gg1/R$
there. Taking $\epsilon$ small enough, the decay of
$K$ absorbs $\exp(4\pi\epsilon|\gamma|/R)$ at infinity.
At small arguments its logarithmic bound suffices.
Summing using the polynomial coefficient bound and the
lattice point estimate gives $F_R\ll R^D$ on a fixed
complex neighborhood, for a fixed $D$ independent of $u$.
The series converge normally for each $R$.

\paragraph{The differential equation for the difference.}
Use $v_3=\log u$ in any fixed closed interval of positive
length inside $(0,\log 2)$. All the preceding analytic
bounds hold in a fixed complex neighborhood of this
interval by the same real-part estimates. We verify the
extra hypothesis for the choice of fewer points. Put
\[
 \begin{aligned}
   Y_+ &= e^x f_1(e^{-x+i\theta},e^{-x+v_3}),\\
   Y_- &= e^x f_2(-e^{-x+i\theta},e^{-x-v_3}),\\
   X_0&=\partial_x,\qquad T_0=\partial_\theta,\qquad
   D_3=\partial_{v_3}.
 \end{aligned}
\]
The function to which we will apply interpolation is
$Y=Y_+-Y_-=e^x H$. It loses only one more power of $R$
in the complex bound. For $\epsilon\in\{+1,-1\}$ we have
\begin{equation}\label{eq:iqoperators}
  \mathcal P_\epsilon Y_\epsilon=0,\qquad
  \mathcal P_\epsilon
     =(D_3-\epsilon)^2+
        e^{2\epsilon v_3}\big((X_0+\epsilon D_3-1)^2+T_0^2\big).
\end{equation}
Indeed $\mathcal K=K$ satisfies
$(t\partial_t)^2\mathcal K=t^2\mathcal K$ by differentiating
under the integral and integrating
$\partial_w(\sinh w\, e^{-t\cosh w})$. The plane wave in
$f_i$ has ordinary planar Laplacian eigenvalue
$-16\pi^2|\gamma|^2$. Thus for the functions $f_i(z,y)/y$
the operator $(y\partial_y)^2+y^2\Delta_z$ gives zero.
Writing $\rho=|z|$, the radial operators
$\rho\partial_\rho$ and $y\partial_y$ become
$-X_0-\epsilon D_3$ and $\epsilon D_3$ respectively.
Use $\rho^2\Delta_z=(\rho\partial_\rho)^2+T_0^2$ and
conjugate by $e^{\epsilon v_3}$ to obtain
\eqref{eq:iqoperators}. The derivatives are justified by
normal convergence.

For completeness we exhibit one equation satisfied by
both functions. Dividing $\mathcal P_\epsilon$ by the
coefficient of $D_3^2$ gives
$D_3^2+p_\epsilon D_3+q_\epsilon$ with
\[
 A_\epsilon=(1+e^{-2\epsilon v_3})^{-1},\quad
 p_\epsilon=2\epsilon(A_\epsilon X_0-1),\quad
 q_\epsilon=1+A_\epsilon(X_0^2+T_0^2-2X_0).
\]
Use the commutative ring of polynomials in $X_0,T_0$
with analytic coefficients in $v_3$. For each sign
start with $(s_0,r_0)=(1,0)$ and iterate
\[
 s_{j+1}=s_j'-q_\epsilon r_j,\qquad
 r_{j+1}=s_j+r_j'-p_\epsilon r_j,
\]
where primes differentiate the coefficients in $v_3$.
Then $D_3^j Y_\epsilon=s_jY_\epsilon+r_jD_3Y_\epsilon$.
Let $V_j$ be the column made by stacking the two pairs.
For $0\le j\le4$ let $c_j$ be $(-1)^j$ times the
determinant of the four columns remaining after removing
$V_j$ from $V_0,\ldots,V_4$. Expansion by minors gives
$\sum_j c_j V_j=0$, so
\[
                      \sum_{j=0}^4 c_j D_3^j Y=0 .
\]
The coefficients in this expression act on the left.
The degrees of $s_j,r_j$ are at most $j,j-1$, respectively.
In the minor $c_j$ the two $r$ rows thus lower the bound
to $0+1+2+3+4-j-2=8-j$, so the order is at most eight.

To examine the coefficient of the eighth derivative in the
second lattice coordinate, substitute $\xi=X_0 v_2$ and
$\eta=T_0 v_2$ into the highest homogeneous parts in
$X_0,T_0$. The $D_3$ component of the normal is zero.
The variables $v_1,v_2$ are the real lattice coordinates
of $v=e^{x-i\theta}/R$. Thus $X_0,T_0$ become vector
fields linear in those coordinates, independent of $R$,
and $\xi,\eta$ are real and not both zero. In the recursion
the top parts ignore coefficient derivatives and are the
coefficients of the remainder of $z^j$ modulo
\[
             z^2+2\epsilon A_\epsilon\xi z+
                                A_\epsilon(\xi^2+\eta^2)
\]
in the basis $1,z$. Both quadratics have strictly negative
discriminant. If $\xi\ne0$ their roots have real parts
of opposite sign. If $\xi=0$ the squared moduli differ
since $v_3>0$. The quadratics are therefore coprime,
and neither has a zero root. The four columns for
$j=1,\ldots,4$ of these top parts are independent.
Indeed a polynomial in the span of $z,\ldots,z^4$
divisible by both must be zero, since their product
has nonzero constant term. This proves that $c_0$
has nonzero symbol in the indicated direction. Hence
the equation has order eight and the required leading
coefficient on the compact set. Its holomorphic extension
is nonzero on a fixed smaller neighborhood.

At each scale group the generators by $qb\bmod\mathfrak f$,
so each group uses a single vector $W'$. With the first
hypothesis on the regular primes one group has
$\gg C R\log R$ zeros, with a constant depending only
on the finite number of residue classes. Apply \eqref{eq:iqlattice}
to $Y$ for this group with $C$ large enough. For the
last assertion, use the group with the most
\emph{available} primes before imposing regularity.
It contains $\gg R^2/\log R$ points, so the differential
equation just proved allows a choice of only
$O(\log R)$ of them. In either case we obtain
$Y\ll R^{-2}$ on a fixed complex neighborhood of the
annulus and the third-coordinate interval, by taking
the constants sufficiently large for the finitely many
possibilities. The vector $W'$ can change with the scale.
To remove it apply $\mathcal P_-$, which kills $Y_-$.
The estimates and Cauchy's inequality give, uniformly
in $\theta$ and in the indicated interval of $v_3$,
\begin{equation}\label{eq:iqflat}
             |\mathcal P_- Y_+(x,\theta,v_3)|
                       \ll e^{-2x}\qquad(x\to+\infty).
\end{equation}
Indeed $X_0,T_0$ have bounded coefficients with bounded
derivatives on the scaled annulus, and the closed annuli
for the dyadic scales meet at their endpoints. The first
function $Y_+$ is independent of the choice of group.

The integral of $\mathcal P_-Y_+$ against
$e^{-2sx+im\theta}\,dx\,d\theta/(2\pi)$ over the real
line and one period is thus holomorphic for $\Re s>0$.
At $x\to-\infty$ there is rapid decay with derivatives
by the integral for $K$. On a sufficiently far right
half-plane we may integrate by parts, replacing $X_0$
by $2s$ and $T_0^2$ by $-m^2$. The same substitution
as in \eqref{eq:iqMellin} now gives
\begin{equation}\label{eq:iqpoleoperator}
 D_1(s)\big[(D_3+1)^2+e^{-2v_3}
                  ((2s-D_3-1)^2-m^2)\big]C_m(s,e^{v_3}),
\end{equation}
where
\[
 \begin{aligned}
   C_m(s,u)&=u\int_0^\infty r_0^{2s}J_m(r_0)
                           K(4\pi r_0 u)\,\frac{dr_0}{r_0},\\
   D_1(s)&=\sum_{\gamma\in F^\times}
        |\gamma|^{1-2s}\theta_{-m}(\gamma) W_1(a(\gamma b)).
 \end{aligned}
\]
Here $C_m$ is holomorphic for $\Re s>0,\Re u>0$.
Absolute convergence and differentiation on the initial
half-plane follow from the lattice and polynomial bounds
above, or from Cauchy's inequality on the same fixed
neighborhoods.
We have a direct description of $D_1$. Let
$(\alpha)=\pp^h$ as before, and let
$D_{\mathfrak b,m}^{\,\rm full}$ be the series in
\eqref{eq:iqclasses} with $A$ in place of $A^S$ in its
definition, so the class inversion uses all finite Euler
factors. In the two terms of \eqref{eq:iqdiff} substitute
$\gamma=\alpha\gamma_0$ and $\gamma=\bar\alpha\gamma_0$,
respectively. The remaining unit ideles on the diagonal
fix the newvector and we obtain
\begin{equation}\label{eq:iqfirstD}
 D_1(s)=\frac{|\alpha|^{1-2s}}{\sqrt{N\mathfrak b}}
        \big(\theta_{-m}(\alpha)-\theta_{-m}(\bar\alpha)\big)
                    D_{\mathfrak b,m}^{\,\rm full}(s).
\end{equation}
The prefactor is nonzero for every $m\ne0$, since
$\alpha/\bar\alpha$ is not a root of unity. In particular
$D_1$ is meromorphic. The product \eqref{eq:iqpoleoperator}
is holomorphic in $\Re s>0$ for every $v_3$ in our interval.
At any pole $s_*$ of $D_1$ there with $m\ne0$, the bracketed
operator must therefore annihilate $C_m(s_*,e^{v_3})$,
first on the interval and then for every real $v_3$ by
analyticity. Since $\gamma$ and $-\gamma$ give cancelling
terms for odd $m$ by diagonal unit invariance, we have
$l=|m|\ge2$.

The angular integral gives
$J_m(r_0)=(-2\pi i)^l r_0^l/l!+O_m(r_0^{l+2})$ by expanding
the two exponentials with arguments $-2\pi i r_0 e^{\pm i\phi}$
and taking the constant term after multiplication by
$e^{im\phi}$. Substituting $t=r_0u$ yields
\[
 C_m(s,u)=
 \frac{(-2\pi i)^l}{16l!}\Gamma_\C(s+l/2)^2\,
              u^{1-2s-l}\big(1+O_{s,m}(u^{-2})\big)
              \qquad (u\to+\infty)
\]
by \eqref{eq:iqarch}. After extracting $u^{1-2s}$ this is
a convergent expansion in $1/u$ for $|1/u|<1$. Indeed
the absolute exponential series is bounded by
$e^{4\pi t |1/u|}$ against the decay of $K(4\pi t)$,
so we may integrate the series and differentiate the
result termwise. The operator in \eqref{eq:iqpoleoperator}
multiplies the leading coefficient by $(2-2s-l)^2$, since
its second term has the extra factor $u^{-2}$. At $s=s_*$
both the coefficient and the multiplier are nonzero.
This is a contradiction.

Consequently all the full partial series for $m\ne0$
have no pole in the open strip. Invert by \eqref{eq:iqclasses}
with no deletions and use the same zero-frequency polynomial
as at the end of Theorem~\ref{thm:iqfinite}. This proves
the match in both assertions.
\end{proof}

\section{Bounded and short intervals of twists over a real quadratic field}\label{sec:rqinterval}
\sectionopening{In this section, $F$ is real quadratic. We show that a cuspidal match is equivalent to entireness of the twists with one mixed sign at infinity, prescribed conductor parts and frequencies in an open interval of length greater than $2B_0$ (Theorem~\ref{thm:rq}). We then restrict the prime factors of the conductor away from a fixed set by a sieve (Theorem~\ref{thm:rqsieve}) and allow an arbitrarily short interval by varying the numerators (Theorem~\ref{thm:rqvary}). One-sided and shrinking intervals are treated in Section~\ref{sec:rqshrink}.}
\subsection{A bounded interval of twists over a real quadratic field}
\label{ssec:rq}
\sectionopening{In this subsection, we fix one mixed sign and take the frequencies in an interval of length greater than $2B_0$. Theorem~\ref{thm:rq} allows finitely many frequencies to be removed.}

For two real places the norm-one quotient contains circles.
A finite-order criterion on a circle determines just its mean. We
give a criterion using a fixed interval of frequencies, allowing the
circle to vary with the finite modulus. Frequencies are measured
in radians for the group $v\mapsto(e^v,e^{-v})$.

Let $F$ be real quadratic, with embeddings in a specified order,
and let $r$ be an irreducible Artin representation of dimension
two, conductor $\nn$ and determinant character $\omega$.
Fix a finite set $S$ of primes containing the divisors of $\nn$
and generating the class group. In each ideal class fix an
integral ideal $\mathfrak t$ supported on $S$ with
$\ord_w\mathfrak t\ge\ord_w\nn+2$ for $w\in S$, as in
Theorem~\ref{thm:iqfinite}. For a unitary Hecke character
with archimedean component
\[
 \prod_{i=1}^2 \sgn(y_i)^{d_i}|y_i|^{it_i}
 \quad\text{write}\quad d(\chi)=(d_1,d_2),\qquad
                   \tau(\chi)=t_1-t_2 .
\]
The $S$-part of its conductor is the product of the prime
powers at $S$ alone. Use $\oplus$ for addition modulo two
of signs, written as exponents. Put
\begin{equation}\label{eq:rqwidth}
                       B_0=\frac{1}{4\sqrt3}.
\end{equation}

\begin{theorem}\label{thm:rq}
Choose $d=(1,0)$ or $(0,1)$, an arbitrary open interval $I$
of length greater than $2B_0$, and any finite set $Z\subset I$.
A cuspidal match for $r$ is equivalent to entireness of
$\Lambda_F(s,r,\chi)$ for every unitary Hecke character satisfying
\begin{equation}\label{eq:rqband}
        d(\chi)=d,\qquad \tau(\chi)\in I\setminus Z,\qquad
        (\mathfrak f_\chi)_S\in\{\mathfrak t\}.
\end{equation}
The braces denote the fixed list of class representatives.
There is no bound on the conductor outside $S$.

In particular for any $B>B_0$ it suffices to take
$0<\tau(\chi)<B$ and allow the two signs $d$ and
$d\oplus d(\omega)$ with the same conductor condition.
If $\det r$ is trivial at both real places (for instance if $r$ is
even there), only the one sign $d$
is needed in this last criterion as well.
\end{theorem}

The last assertion follows from the first by applying the
functional equation with $r^\vee\simeq r\otimes\omega^{-1}$.
Replacing $\chi$ by $\omega^{-1}\chi^{-1}$ reverses its
frequency. Its prescribed conductor exponents at $S$ are
unchanged, since they exceed those of $\omega$. The latter
are at most those of $r$ by \eqref{eq:art}, as every group
acting nontrivially on the determinant acts nontrivially on $r$.
Thus one can take $I=(-B,B)$ and $Z=\{0\}$.
In particular, no frequency-zero hypothesis is used in this version.

\begin{proof}[Proof of Theorem~\ref{thm:rq}]
Necessity follows from Proposition~\ref{prop:twists}. We can
assume projective image $A_5$, by Subsection~\ref{ssec:settled}.
For sufficiency, first the
twists give exact vanishing of certain Fourier integrals at
reciprocals of algebraic integers. Averaging those points in
a logarithmic annulus will then reveal any pole of a twist
unramified at all finite places. The estimates for replacing
the integral by a sum must hold even far along the norm-one
group.

\paragraph{Real local functions.}
Write $p_i,p'_i\in\{0,1\}$ for the two signs of $r$ at the
$i$th real place, and put
\[
      a_i=p_i\oplus d_i,\quad b_i=p'_i\oplus d_i,\quad
      h_i=a_i+b_i .
\]
Use the additive character $x\mapsto e^{-2\pi i x}$ and
$d^\times y=dy/|y|$ at each real place. In the two-variable
calculation leading to \eqref{eq:twotates} below, take $\eta=1$ and
$f_i(X,Y)=X^{a_i}Y^{b_i}e^{-\pi(X^2+Y^2)}$. For $t>0$ define
\begin{equation}\label{eq:rqradial}
 \begin{aligned}
 K_i(t)&=2t^{h_i/2}K_{(a_i-b_i)/2}(2\pi t),
                      & R_i(t)&=\sqrt t\,K_i(t),\\
 W_i(a(y))&=\sgn(y)^{d_i} R_i(|y|),
      & W_i(w a(y))&=(-i)^{h_i}\sgn(y)^{d_i}R_i(1/|y|).
 \end{aligned}
\end{equation}
In the scalar $(-i)$ and in complex exponentials the letter
$i$ denotes the imaginary unit. To verify the first Whittaker
formula, put $u=\sqrt{|y|}e^{z/2}$ in the positive half of
the defining integral for $W_{f_i}$. The negative half is
equal to it. One obtains the integral
\[
       \int_\R e^{-2\pi |y|\cosh z+(b_i-a_i)z/2}\,dz
                         =2K_{(a_i-b_i)/2}(2\pi |y|)
\]
by \cite[(10.32.9)]{DLMF}. The crossed Fourier transform in the
same calculation exchanges $a_i,b_i$ with scalar $(-i)^{h_i}$
by differentiation of the Gaussian. The exchanged signs and
the central character in $w a(y)=y a(y^{-1})w$ give the second
formula. These computations use local functions only.

For a local twist with sign different from $d_i$ both Mellin
integrals vanish by parity. With sign $d_i$ and exponent $t_i$
the first integral is
$\Gamma_\R(s+it_i+a_i)\Gamma_\R(s+it_i+b_i)$
by \eqref{eq:twotates} or two Gaussian integrals. The second
is $(-i)^{h_i}$ times the analogous product at $1-s-it_i$
in place of $s+it_i$. Their local functional equation is
\eqref{eq:twogamma}. We will also use
\begin{equation}\label{eq:rqK}
  \int_0^\infty t^z K_i(t)\,\frac{dt}{t}
          =\tfrac12\Gamma_\R(z+a_i)\Gamma_\R(z+b_i)
                                    \qquad(\Re z>0).
\end{equation}
On $|\arg t|\le\pi/4$, $K_i(t)\ll1+|\log |t||$ at zero
and decays exponentially at infinity. The same estimates
hold for any fixed number of logarithmic derivatives.
Indeed for order zero use the integral argument of
Theorem~\ref{thm:iqfinite}. For order $\pm1/2$ the extra
factor $e^{|z|/2}$ in the integral contributes $O(|t|^{-1/2})$
at zero by substituting $|t|e^{|z|}$, cancelled by $t^{1/2}$.
Differentiating inserts powers of $t\cosh z$ which are absorbed
by half the real exponential decay.

\paragraph{Frequencies at reciprocal points.}
Use the finite vector $W$, the ideal $\mathfrak b=(b)\mathfrak d$
and $g_q=n(-1/q)a(b)$ of \eqref{eq:iqvector}, now over $F$,
where $b$ generates one of the chosen $\mathfrak t$ and
$\mathfrak d$ is the different. Allow all nonzero
\[
             q\in1+\mathfrak a,\qquad
             \mathfrak a=\prod_{w\in S}\pp_w .
\]
Thus each $q$ is a unit at $S$. Form the sums $U_g,V_g$
of the proof of Theorem~\ref{thm:iqfinite} with the archimedean factors respectively
$\prod_i W_i(a(\gamma_i t_i))$ and
$\prod_i W_i(w a(\gamma_i t_i))$, using $t$ here for an
idele and $\gamma_i$ for the images of $\gamma\in F^\times$.
On any norm slice they descend modulo the finite units
congruent to one modulo $(qb)$, by the same matrix
calculation. The resulting norm-one group has an open
subgroup
\[
          v\longmapsto (1_f,e^v,e^{-v})
\]
with image a circle of finite index. In fact the ideal class
group, finite unit quotient and signs give only finitely
many components, and the kernel in $\R$ is the logarithm
of the totally positive units congruent to one modulo $(qb)$.
It is a lattice by \cite[Theorem 5.9]{ANT}, since the
congruence and positivity conditions have finite index.
We split the norm by simultaneous positive real dilation.

We claim that on each translate of this circle, with coordinate
$v$ of period $L_q>0$, the integral of $U_{g_q}-V_{g_q}$
against $e^{i\tau v}$ over the period is zero for
\begin{equation}\label{eq:rqfreq}
           \tau\in (2\pi/L_q)\Z\ \cap\ (I\setminus Z).
\end{equation}
First take a character of the full quotient extending this
circle character, trivial on the norm splitting. The two
unfolded integrals are identified meromorphically by
\eqref{eq:iqJL}, \eqref{eq:twogamma} and the global functional
equation, as in the proof of Theorem~\ref{thm:iqfinite}.
Absolute convergence on the two outer lines follows there
from \cite[Theorem 2.18(ii), p.~48]{JL} at finite places
and here from \eqref{eq:rqradial}. For local uniform
convergence of the sums on compact real rectangles with
both coordinates nonzero, the absolute archimedean factors
are bounded by a fixed multiple of their average over a
fixed auxiliary rectangle. For the first sum decrease the
two absolute coordinates by fixed factors, for the second
increase them, using monotonicity of the positive Bessel
integral with respect to its positive argument and keeping
the elementary powers comparable. These rectangles have
bounded multiplicity in the quotient by the unit lattice.
Absolute unfolding, also over a finite open unit neighborhood
of the given finite data on which the summands are unchanged,
bounds the resulting averages. This justifies continuity and
the same Gaussian inversion on the norm coordinate.

If the signs differ from $d$, the common transform vanishes.
At $S$, since $q$ is a unit, the shell argument following
\eqref{eq:iqJL} gives zero unless the conductor exponent is
exactly $\ord_w\mathfrak t$ for each $w\in S$. At the other
places the quotient of the first integral by its local
$L$-factor is a Laurent polynomial. In detail, put
$m=\ord_w(y\delta_w)$ for a finite idele $\delta$ generating
the different, as in \eqref{eq:iqvector}. For
$m\ge\ord_w q$ the phase $\psi_w(-y/q)$ is trivial.
The sum on these shells is zero for a ramified twist and
is the usual local series with finitely many terms removed
and a monomial factor for an unramified twist. The remaining
shells have $0\le m<\ord_w q$ and give finitely many
monomials.

Thus in all nonzero cases \eqref{eq:rqband}
makes the common transform entire of finite order, by
the quotient argument in Proposition~\ref{prop:twists}.
The bounded strip and inversion argument following
\eqref{eq:iqJL} now identifies the character components
on every norm slice. Every character in \eqref{eq:rqfreq}
extends to the full quotient. Indeed adjoin generators of the
finite component quotient one at a time, choosing a root
of the prescribed value at the first multiple in the old
subgroup. The extensions are continuous since that subgroup
is open, and they differ by all characters of the finite
component quotient. Finite Fourier inversion therefore
isolates each translate, proving the claim.

For an arbitrary pair of nonzero real numbers
$z_i=\varepsilon_i e^{-x+(-1)^{i+1}\theta}$ with
$\varepsilon_i\in\{1,-1\}$, put
\[
 r_i=u e^{(-1)^{i+1}v},\quad u>0,\qquad
 l_i=\gamma_i z_i,\qquad
 c_\gamma=\frac{A^S((\gamma)\mathfrak b)}
                          {\sqrt{N((\gamma)\mathfrak b)}}.
\]
For $s=(s_1,s_2)$ with nonzero real entries and an integer
pair $j$ write $\sgn(s)^j=\prod_i\sgn(s_i)^{j_i}$.
Define
\begin{equation}\label{eq:rqH}
 \begin{aligned}
 H(z;u,v)=
 \sum_{0\ne\gamma\in\mathfrak b^{-1}}
 c_\gamma\sgn(\gamma)^d\Big\{&
 e^{-2\pi i(l_1+l_2)}
                    \prod_iR_i(|l_i|r_i)\\
  {}-&(-i)^{h_1+h_2}\sgn(l)^h e^{2\pi i(l_1+l_2)}
                    \prod_iR_i(|l_i|/r_i)\Big\}.
 \end{aligned}
\end{equation}
For $z_i=1/q_i$ this is $U_{g_q}-V_{g_q}$ at finite
coordinate one and real coordinates $|z_i|r_i$.
As in \eqref{eq:iqrecip} reindex the second sum by
$\gamma=q^2/\gamma_{\rm old}$. The finite central character
at $\gamma_{\rm old}/q=q/\gamma$ is now $\sgn(l)^h$
because the global character is trivial on $F^\times$.
The signs of the old and new variables agree. These are
precisely the extra signs in \eqref{eq:rqH}.

Consequently for each such $q$ and every continuous integrable
test function $T(v)$ with $T(v)=O_T((1+|v|)^{-2})$ and Fourier transform
supported in a compact subset of $I$ and zero at $Z$,
\begin{equation}\label{eq:rqgap}
                  \int_\R T(v)H(1/q;u,v)\,dv=0 .
\end{equation}
Here the transform uses $e^{-i\tau v}$. Periodize $T$
with period $L_q$. There are only finitely many nonzero
Fourier coefficients and their frequencies obey
\eqref{eq:rqfreq}. Uniqueness follows, for example, by
convolution on a circle with the normalized kernels
$n^{-1}|1+e^{it}+\cdots+e^{i(n-1)t}|^2$ of mass one for
probability measure. Their mass outside any neighborhood
of zero tends to zero.

\paragraph{The continuous integral and its poles.}
Let $U^+$ denote the totally positive units and $\ell$ the
positive generator of their logarithms in the first embedding.
For an infinity type
\[
 \kappa(y)=\sgn(y)^e |y_1/y_2|^{ik},\quad k\in\R,\qquad
                        \kappa|_{\OO_F^\times}=1 ,
\]
put $j=d\oplus e$. We have $e_1=e_2$ by evaluating at $-1$,
so exactly one $j_i$ is zero. Also $2k\ell\in 2\pi\Z$.
In this paragraph $e$ is a pair of exponents. Use the functions
\[
 \begin{aligned}
 D_{\mathfrak b,\kappa}(s)
    &=\sum_{0\ne\gamma\in\mathfrak b^{-1}/U^+}
         A^S((\gamma)\mathfrak b)\kappa(\gamma)^{-1}|N\gamma|^{-s},\\
 H_\kappa(x;u,v)
    &=\sum_{\varepsilon\in\{1,-1\}^2}
         \varepsilon^j \int_0^\ell e^{2ik\theta}H(z;u,v)\,d\theta .
 \end{aligned}
\]
The first sum is over nonzero elements modulo multiplication
by $U^+$. The second integrand is periodic in $\theta$ by
reindexing by these units. Just as in \eqref{eq:iqclasses},
extensions to characters trivial on all finite units exist
by extension on principal ideals. They differ by the ideal
class characters. For each extension $\xi$ of $\kappa$,
\begin{equation}\label{eq:rqclasses}
 L_f^S(s,r,\xi)=
    \frac1{[\OO_F^\times:U^+]}
      \sum_{\mathfrak b}\xi_f(\mathfrak b)(N\mathfrak b)^{-s}
                              D_{\mathfrak b,\kappa}(s).
\end{equation}
This system is invertible by finite character orthogonality.

Use $s_1=s+ik,\ s_2=s-ik$. For $m\in\Z$ set
\begin{align}
 B_i(z,r_0,m)&=\sqrt{r_0}\int_0^\infty t^z K_i(r_0t)
       (e^{-2\pi it}+(-1)^m e^{2\pi it})\,\frac{dt}{t},
                  \label{eq:rqB}\\
 {\cal B}(s,u,v)&=\prod_i B_i(s_i,r_i,j_i)
    -(-i)^{h_1+h_2}(-1)^{\sum_i(j_i+h_i)}
                   \prod_i B_i(s_i,1/r_i,j_i+h_i).\notag
\end{align}
Then for $\Re s>1$,
\begin{equation}\label{eq:rqM}
 \int_\R e^{(1-2s)x} H_\kappa(x;u,v)\,dx
       = \frac{D_{\mathfrak b,\kappa}(s)}{2\sqrt{N\mathfrak b}}\,
                                     {\cal B}(s,u,v).
\end{equation}
Indeed, the unit sum unfolds the period, after which use
$T_i=|\gamma_i z_i|$. The Jacobian is
$\tfrac12 dT_1dT_2/(T_1T_2)$, and
\[
 e^{(1-2s)x+2ik\theta}
    = |N\gamma|^{1/2-s}
         |\gamma_1/\gamma_2|^{-ik}
                  \prod_i T_i^{s_i-1/2}.
\]
The combined sign $\sgn(\gamma)^d\varepsilon^j$ is
$\sgn(\gamma)^e\sgn(l)^j$. Summing the signs of $l_i$
now gives \eqref{eq:rqB}, including the indicated scalar
for the second term because its exponential has opposite
sign. The same computation with absolute values converges
for $\Re s>1$, using
$\sum_{\mathfrak c}|A^S(\mathfrak c)|(N\mathfrak c)^{-\sigma}
\le\zeta_F(\sigma)^2$ for $\sigma>1$.

For $z$ on a fixed closed vertical substrip of $\Re z>0$
we have, writing $\sigma=\Re z$,
\begin{equation}\label{eq:rqBest}
 |B_i(z,r_0,m)|\ll
 \begin{cases}
 r_0^{1/2-\sigma},&r_0\ge1,\\
 e^{\pi|\Im z|/4}\sqrt{r_0}(1+|\log r_0|),&0<r_0\le1 .
 \end{cases}
\end{equation}
For the first estimate substitute $t'=r_0t$. For the second
rotate the two rays separately through $-\pi/4$ and $\pi/4$,
respectively. On the intervening arcs the exponentials have
modulus at most one and the Bessel estimates above justify
the rotations. The new exponentials give integrable decay at
infinity uniformly even for small $r_0$. In particular
\begin{equation}\label{eq:rqBdecay}
 |{\cal B}(s,u,v)|\ll_{u,k}
                 e^{C|\Im s|}(1+|v|)e^{-\sigma|v|}
                    \qquad(\sigma=\Re s).
\end{equation}
For each $0<\Re s<1$ this kernel is nonzero for some $u,v$.
In fact, as $r_0\to\infty$ the first estimate in
\eqref{eq:rqBest} has a nonzero leading term of the form
$C_i(z,m)r_0^{1/2-z-m}$ for $m=0,1$. After substitution,
expand the exponentials to their first even or odd term.
The next error is $O_z(r_0^{1/2-\sigma-m-2})$ by the integrable
moments, and the leading coefficient is a nonzero multiple
of \eqref{eq:rqK} at $z+m$. Take the coordinate with $j_i=0$
to infinity, keeping the other one sufficiently large and
fixed. The second product is $O(r_i^{-1/2}(1+\log r_i))$,
of smaller order than the first. These choices of $r_1,r_2$
correspond to $u=\sqrt{r_1r_2}$ and $v=\tfrac12\log(r_1/r_2)$.

\paragraph{Growth if a pole is present.}
Fix $\kappa$. Suppose some $D_{\mathfrak b,\kappa}$ has a pole
in the open critical strip. Let $\beta$ be the supremum of
the real parts of those poles over the finitely many
$\mathfrak b$. Equation \eqref{eq:rqclasses} identifies this
with the corresponding supremum for the completed twists.
The gamma factors and removed inverse Euler factors are
regular and nonzero in the strip. Reflection and unitarity
give $1/2\le\beta\le1$. There are no poles on $\Re s\ge1$
by the Hecke quotient \eqref{eq:inductionanalytic}.
For every fixed $\beta<\sigma_0<2$,
\begin{equation}\label{eq:rqpoly}
    D_{\mathfrak b,\kappa}(s)\ll_{\sigma_0,\kappa}
              (3+|\Im s|)^{C_{\sigma_0,\kappa}}
                             \quad(\sigma_0\le\Re s\le2).
\end{equation}
We detail the change from \eqref{eq:iqDgrowth}. The numerator
and denominator of \eqref{eq:inductionanalytic} have entire
finite parts of finite order. Their inducing characters
cannot be norm powers, since the two
finite-order lines take the value $-1$ at the central
commutator of the full Galois group, as in the proof of
Theorem~\ref{thm:zeros}.
Now all archimedean shifts are fixed. Polynomial bounds
on any fixed strip follow on a right line by absolute
convergence and on its reflection by Stirling's estimate
\cite[\S5.11]{DLMF} for the fixed gamma ratios, hence in
between by the finite-order rectangle argument.
On each disk of radius four centered at $2+it$, the negative
part of the logarithm of the absolute denominator has area
integral $O(\log(3+|t|))$, by the submean argument for
\eqref{eq:iqDgrowth}, since the Euler product bounds the
center value away from zero. On disks of radius
$\min(1/4,(\sigma_0-\beta)/2)$ about points of the smaller
strip the quotient is holomorphic, so its logarithm has
the required submean upper bound. This gives \eqref{eq:rqpoly}
by finite inversion.

Put
\[
      G_X(v)=\int_\R e^{-(x-X)^2} H_\kappa(x;u,v)\,dx
\]
with dependence on $u$ and $\mathfrak b$ understood.
Bilateral inversion in \eqref{eq:rqM} on the line at two,
with the Gaussian multiplier
$\sqrt\pi e^{(2s-1)^2/4}$, gives after shifting to $\sigma_0$
\begin{equation}\label{eq:rqG}
 |G_X(v)|\ll_{\sigma_0,u,\kappa}
       e^{(2\sigma_0-1)X}(1+|v|)e^{-\sigma_0|v|}.
\end{equation}
Indeed \eqref{eq:rqBdecay} and \eqref{eq:rqpoly} make the
horizontal integrals tend to zero. The initial inversion
also follows directly by inserting the Gaussian Fourier
integral and using the absolute convergence at two.

\paragraph{The lattice sum.}
Choose a smooth compactly supported function $\zeta(\theta)$
whose translates by $\ell\Z$ add to one, for example by
dividing a bump positive on $[-\ell,\ell]$ by its periodization.
Replace the period integral in $H_\kappa$ by integration
against $\zeta$ on $\R$. In the real coordinates $q_i=1/z_i$
write
\[
       x=\tfrac12\log|q_1q_2|,\qquad
       \theta=\tfrac12\log|q_2/q_1|,\qquad
       dx\,d\theta=\tfrac12 e^{-2x}dq_1\,dq_2 .
\]
Thus $G_X$ integrates over $\R^2$, with the axes omitted,
the function
\[
 F_X(q;v)=\tfrac12 e^{-2x-(x-X)^2}
           \sgn(q)^j e^{2ik\theta}\zeta(\theta) H(1/q;u,v).
\]
Define
\begin{equation}\label{eq:rqsample}
 G_X^\#(v)=\operatorname{covol}(\mathfrak a)
                      \sum_{0\ne q\in 1+\mathfrak a} F_X(q;v),
\end{equation}
using the lattice of the two real embeddings. We shall prove
the following three bounds. Implied constants may depend on the
fixed data $\kappa,u,\mathfrak b,F,r,\mathfrak a,\zeta$. For each
$\epsilon>0$, $X\ge1$,
\begin{equation}\label{eq:rqtriv}
        |G_X(v)|+|G_X^\#(v)|\ll_\epsilon e^{(1+\epsilon)X}
                       \qquad(v\in\R),
\end{equation}
also with absolute values before summing and integrating.
With any fixed $0<\delta<1/4$ and $C>4$ we have for every
fixed $A>0$
\begin{align}
 |G_X^\#(v)-G_X(v)|
 &\ll_{\delta,A} e^{-AX}
                 &&(|v|\le (2-\delta)X),\label{eq:rqsmall}\\
 |G_X^\#(v)|
 &\ll_{\epsilon,C} \exp\{X(\epsilon+\phi(|v|/X))\}
                 &&((2-\delta)X\le|v|\le CX),\label{eq:rqmiddle}\\
 \phi(y)&=
 \begin{cases}
 1-y/2,& y\le2,\\
 \min\{1/2,\max((y-2)/4,(y-8/3)/2)\},& y\ge2 .
 \end{cases}\notag
\end{align}
Only the indicated portion of $\phi$ will be used.
The uniform absolute summation in \eqref{eq:rqtriv}
and \eqref{eq:rqgap} give
\begin{equation}\label{eq:rqsamplegap}
             \int_\R T(v)G_X^\#(v)\,dv=0
\end{equation}
for every test function as in \eqref{eq:rqgap}.

To prove the bounds, insert a smooth partition into shells
$|x-Y|\le1$, $Y\in\Z$, with uniformly bounded derivatives,
constructed as for $\zeta$. Write $Q=e^Y$. Then
$|q_1|,|q_2|\asymp Q$. A fixed number of derivatives of
the scalar weight in normalized coordinates $q_i/Q$ are
at most $O(Q^{-2} e^{-(Y-X)^2/2})$. The factor from $H$
has absolute sum $O_\epsilon(Q^{1+\epsilon})$. Indeed,
in either term put $t_i=|\gamma_i|r_i^{\pm1}/Q$ with the
same choice of $\pm$ for both coordinates. Multiply and
divide the Bessel product by $(t_1t_2)^{(1+\epsilon)/2}$.
The numerator after multiplication is bounded by
$\prod_i O_\epsilon(\min(t_i^{1/2},t_i^{-2}))$ by
\eqref{eq:rqradial}.

This bound is summable uniformly
over totally positive unit multiples of each $\gamma$,
since just the first coordinate gives geometric tails.
The denominator contributes
$O_{u,\epsilon}(Q^{1+\epsilon}|N\gamma|^{-(1+\epsilon)/2})$.
Summing with $|c_\gamma|$ now introduces the absolutely convergent
ideal series at $1+\epsilon/2$ and a fixed unit index.
This argument also absorbs arbitrary fixed powers of
$1+t_i$ and logarithmic derivatives of $R_i$. The shell
has area $O(Q^2)$ and contains $O(Q^2)$ nonzero lattice
points, since any such point has $|Nq|\ge1$.
This proves \eqref{eq:rqtriv} after summation of the Gaussian.

For \eqref{eq:rqsmall} apply Poisson summation to each shell
and each of the two terms of $H$. In the original coordinates
the $L^1$ bound for derivatives of orders $n_1,n_2$ is
\begin{equation}\label{eq:rqder}
 O\left(e^{-(Y-X)^2/2} Q^{1+\epsilon}
          D_1^{n_1}D_2^{n_2}\right),\qquad
     D_i=Q^{-1}(1+r_i^{\mp1}).
\end{equation}
Derivatives of the reciprocal phase introduce at most
$O(Q^{-1}t_i r_i^{\mp1})$ per derivative besides the
ordinary $O(Q^{-1})$. The preceding absolute argument
bounds all resulting sums. It also justifies termwise
differentiation, since on a compact shell the same estimates
hold for the suprema before summation. For a compactly
supported smooth function the required Poisson identity
follows by periodizing on the lattice, integrating to obtain
the Fourier coefficients, and using absolute convergence
by integration by parts. The shift of the lattice multiplies
dual terms by phases of modulus one.

At nonzero dual frequencies $\xi$ we save the factor
$(1+|\xi_1|/D_1+|\xi_2|/D_2)^{-M}$ from \eqref{eq:rqder}.
The dual lattice is the trace dual of $\mathfrak a$, a
fractional ideal. It is stable under units, so by multiplying
by one totally positive unit we balance the two scales within
a fixed factor of $\sqrt{D_1D_2}$. The sum of these factors
over nonzero frequencies is $O_M((D_1D_2)^{M/2})$ for
$M>2$, by convergence of the sum of inverse $M$th powers
of nonzero lattice lengths. Since
$D_1D_2\ll_u Q^{-2}e^{|v|}$, summing on $Y$ gives a bound
$\ll_{M,\epsilon} e^{(1+\epsilon-M)X+M|v|/2}$,
proving \eqref{eq:rqsmall}.

\paragraph{A sum of phases at nearby reciprocals.}
It remains to prove \eqref{eq:rqmiddle}. We may assume
$|Y-X|\le X^{2/3}$ by the Gaussian in the absolute bound.
Write $V=e^{|v|}$ and, on this shell, $\tau_*=\log V/\log Q$,
so $3/2\le\tau_*\le 2C$ for $X$ large. In each term of $H$
replace $\gamma$ by $\alpha\gamma$ for a totally positive
unit $\alpha$ such that $\alpha_i r_i^{\pm1}\asymp_u1$.
The coefficients are unchanged. One embedding of $\alpha$
is comparable to $V$, the other to $V^{-1}$. After exchanging
coordinates if necessary denote the large one by $\alpha_1$.
Write $\Gamma=\mathfrak b^{-1}$ and
$\Gamma^*=\mathfrak d^{-1}\mathfrak b$ for the dual under
the trace pairing. With $q,q'$ among all algebraic integers
in the shell $|q_i|,|q'_i|\asymp Q$, let $\mathcal E$ count
ordered pairs for which
\begin{equation}\label{eq:rqpair}
 \left|\alpha_i/q_i-\alpha_i/q'_i-\mu_i\right|\le C_1/Q
                  \quad (i=1,2)
             \qquad\text{for some }\mu\in\Gamma^* .
\end{equation}
Here $C_1$ is a sufficiently large fixed constant, and the
shell constants are fixed. We claim the bound
\begin{equation}\label{eq:rqC}
       \ll_\epsilon Q^{-1+\epsilon}\sqrt{\mathcal E}
\end{equation}
for the contribution of this shell to $G_X^\#$.

To prove this, note that the Bessel arguments after balancing have the
form $\rho_i|\gamma_i|/Q$ with $\rho_i$ in a fixed compact
positive interval. For each fixed pair of scales the sum in
question, before the outer weight, has the form
\[
 T_q(\rho)=\sum_{0\ne\gamma\in\Gamma}
          u_\gamma(\rho)
          \exp\big(\pm2\pi i\operatorname{Tr}(\gamma\alpha/q)\big)
\]
up to a sign or phase independent of $\gamma$. For any mixed
derivative $\partial_J$ using each scale at most once,
\begin{equation}\label{eq:rqcoef}
 |\partial_J u_\gamma(\rho)|
 \ll_{\epsilon,M} Q^{-1+\epsilon}
                    (1+\max_i|\gamma_i|/Q)^{-M}.
\end{equation}
Indeed $|A^S(\mathfrak c)|\le\prod_{\pp^j\Vert\mathfrak c}(j+1)
\ll_\eta(N\mathfrak c)^\eta$ for every $\eta>0$, by
$j+1\le2^j$ for large prime norms and a fixed bound for
$(j+1)(N\pp)^{-\eta j}$ at each remaining prime. Each $R_i$
and its logarithmic derivative are bounded by
$O_{\eta,M}(t^{1/2-\eta}(1+t)^{-M})$. Taking
$\eta=\epsilon/2$ for small $\epsilon$ cancels the powers
of $|N\gamma|$ and proves \eqref{eq:rqcoef}.

Put $S(t)=\sin t/t$ with $S(0)=1$, and
\[
  W(y)=\prod_{i=1}^2 \big(S(y_i)^2+S(y_i+\pi/2)^2\big)
                          \asymp\prod_i(1+y_i^2)^{-1}.
\]
Its Fourier transform has compact support, by writing each
sinc as an average of exponentials over $[-1,1]$. For any
$|a_q|\le1$, Poisson summation gives
\[
 \sum_{\gamma\in\Gamma} W(\gamma/Q)
    \left|\sum_q a_q
        \exp\big(\pm2\pi i\operatorname{Tr}(\gamma\alpha/q)\big)
    \right|^2
                           \ll Q^2\mathcal E.
\]
In fact the periodization of the modulated weight converges
uniformly on compact sets, by its product bound and the
bounded number of lattice points per unit square. Its
Fourier coefficients vanish away from the shifted compact
support. Thus each pair contributes zero unless
\eqref{eq:rqpair} holds, and otherwise contributes $O(Q^2)$, since
only boundedly many dual points intervene. From
\eqref{eq:rqcoef},
$\sum_{\gamma\ne0}|\partial_J u_\gamma|^2/W(\gamma/Q)
\ll_\epsilon Q^{2\epsilon}$ by summing over squares of side
$Q$. Cauchy--Schwarz, choosing the phases $a_q$ separately
for the absolute values, gives
$\sum_q|\partial_J T_q(\rho)|\ll_\epsilon
Q^{1+\epsilon}\sqrt{\mathcal E}$.
The same estimate for $\sum_q|T_q(\rho(q))|$ follows by
the fundamental theorem of calculus, using one fixed corner
of the scale rectangle, the two edge integrals and the integral
of the mixed derivative over the rectangle. The weight outside
$H$ is $O(Q^{-2})$, proving \eqref{eq:rqC}.

\paragraph{Counting the pairs.}
All nonzero elements of a fixed fractional ideal have absolute
norm bounded below by a positive constant, by clearing a fixed
denominator. In particular \eqref{eq:rqpair} implies
$|\mu_2|\ll Q^{-1}$, so distinct possible $\mu_1$ have
spacing $\gg Q$. Their size is $O(V/Q)$.
If $V\le Q^2$, there are $O(1)$ possibilities. For fixed
$q,\mu$ the admissible $q'_1$ on each sign branch occupy an
interval of length $O(Q/V)$ and have spacing $\gg Q^{-1}$,
since $|q'_2|\ll Q$. Hence
\begin{equation}\label{eq:rqbelow}
                  \mathcal E\ll Q^2(1+Q^2/V)
                         \qquad(V\le Q^2).
\end{equation}

For $Q^2\le V\le Q^{2C}$ we first bound the number of
$q'$ for fixed $q$. Put $z=\alpha/q$. Choose
$0\ne b'\in\OO_F$ with $|b'_i|\ll Q^{1/2}$ and
$a'\in\Gamma^*$ such that
$|b'_i z_i-a'_i|\ll Q^{-1/2}$ at both embeddings.
For this approximation take the differences of two among
$\gg Q$ integral points in a box of side $\sqrt Q$
whose products with $z$ lie in one small box modulo $\Gamma^*$.
There are fewer such boxes than points on taking a sufficiently
large constant in their side length $O(Q^{-1/2})$, by
subdividing a fundamental parallelogram. Then
\[
 D=b'\alpha-q'(a'-b'\mu),\qquad |D_i|\ll Q^{1/2}
\]
by \eqref{eq:rqpair}. There are $O(Q)$ possibilities for $D$
in a fixed fractional ideal. For each, $b'\alpha-D$ is nonzero,
since $|b'_1|\gg Q^{-1/2}$ and $\alpha_1\gg V$.
After clearing a fixed denominator the resulting algebraic
integer has absolute norm $\ll Q^{2C+2}$ and is divisible by
$q'$. The ideal divisor bound used in \eqref{eq:rqcoef} gives
$O_{\epsilon,C}(Q^\epsilon)$ possible principal ideals, and
there are boundedly many generators per ideal in the shell,
by the unit lattice. Thus
\begin{equation}\label{eq:rqcluster}
               \mathcal E\ll_{\epsilon,C} Q^{3+\epsilon}.
\end{equation}

We need a second estimate near $V=Q^2$. The contribution
of $\mu=0$ when $V\ge Q^2$ is $O(Q^2)$ by the argument
of \eqref{eq:rqbelow}. For fixed $\mu\ne0$ set
\[
    a=\frac{Q\mu_1}{\alpha_1},\qquad
    x=\frac{q_1}Q,\qquad y=\frac{q'_1}Q,\qquad
    N_0=Q^2,\qquad \Delta=V^{-1}.
\]
Here $|a|\ll1$ and $|a|\gg Q^2/V$. The condition implies
\[
       |y-F_a(x)|\ll\Delta,\qquad F_a(x)=\frac{x}{1-ax},
                  \qquad \Delta\le N_0^{-1}.
\]
Indeed $|1/x-1/y-a|\ll\Delta$, with $|x|,|y|\asymp1$.
It suffices to work on bounded intervals with
$|1-ax|\asymp1$, since this covers all the allowed $x$
in a bounded number of pieces. There $|F_a'|\ll1$,
$|F_a''|\asymp|a|$ and $F_a''$ has fixed sign.

Both the possible $x$ and their difference set have
spacing $\gg1/N_0$ by the norm lower bound on the associated
differences of algebraic integers, whose other coordinate
is $O(Q)$. The same holds for $y$, so there are only
$O(1)$ choices of $y$ per $x$. Choose one $y$ per $x$
and let $R$ count these chosen points on one interval.
For $H=K/R$ with $K$ a sufficiently large fixed constant
there are $\gg R^2H$ ordered pairs with
$0<h=x'-x\le H$, unless $R$ is bounded. To see this
divide the interval into $O(1/H)$ pieces of length at
most $H$ and sum the squares of their occupancies,
discarding the diagonal. For a given $h$ the difference
$k'=y'-y$ satisfies $|k'|\ll h+\Delta\ll h$ and has
$O(N_0 h)$ choices. For each pair of differences
\[
          |F_a(x+h)-F_a(x)-k'|\ll\Delta
\]
allows $O(1+N_0\Delta/(|a|h))$ choices of $x$ by the
derivative lower bound $\gg|a|h$ and monotonicity.
There are $O(N_0 H)$ choices for $h$ up to $H$.
Consequently
\[
 R^2 H\ll N_0^2 H^2+N_0^3 H\Delta/|a|,\qquad
 R\ll N_0^{2/3}+N_0^{3/2}\sqrt{\Delta/|a|}.
\]
In a dyadic interval $|a|\asymp A$ the spacing of $\mu_1$
gives $O(AV/Q^2)$ choices. Summing the two bounds on $R$
over the dyadic ranges, with the zero term restored, proves
\begin{equation}\label{eq:rqbetter}
                 \mathcal E\ll Q^2+VQ^{-2/3}+Q\sqrt V
                                    \qquad(V\ge Q^2).
\end{equation}
Combining \eqref{eq:rqC}, \eqref{eq:rqbelow},
\eqref{eq:rqcluster} and \eqref{eq:rqbetter} yields
$O_{\epsilon,C}(\exp\{Y(\epsilon+\phi(\tau_*))\})$.
The function $\phi$ is Lipschitz. On $|Y-X|\le X^{2/3}$
the change from $Y\phi(\tau_*)$ to $X\phi(|v|/X)$
is $O_C(X^{2/3})$. Taking a smaller initial $\epsilon$
absorbs this loss and the number of shells. This proves
\eqref{eq:rqmiddle}.

\paragraph{A test function supported in the prescribed frequencies.}
Take $c=2\sqrt3$ and define
\[
                    \Phi(y)=c-\sqrt{(c^2-y^2)_+}.
\]
The choice of \eqref{eq:rqwidth} follows from
\begin{equation}\label{eq:rqmargin}
                   \phi(y)\le B_0\Phi(y) \qquad(y\ge2).
\end{equation}
For $2\le y\le c$ the required inequalities for the two
linear terms are
$\sqrt{4-y^2/3}\le4-y$ and
$\sqrt{4-y^2/3}\le22/3-2y$. The first follows on squaring
from $4(y-3)^2/3\ge0$, the second from
$13y^2/3-88y/3+448/9>0$. Above $c$ use the cap $1/2$.

Choose $b>B_0$ and $\nu>0$ so that for frequencies $t$
on some bounded nonempty open interval $J$ the closed
interval $[t-b-2\nu,t+b+2\nu]$ lies inside $I$.
Since $\Phi$ is uniformly continuous, positive at two and
constant for $y\ge c$, we may choose fixed
$0<\delta<1/4$, $0<\rho<1/4$ and $\eta>0$ such that
\begin{equation}\label{eq:rqstrict}
 b\Phi((y-2\rho)_+)\ge\phi(y)+4\eta\qquad(y\ge2-\delta).
\end{equation}
For large $X$ set $L=cX,\ n=\lfloor X\rfloor$ and
\begin{equation}\label{eq:rqJ}
 J_X(v)=
 \frac{\sinh(b\sqrt{L^2-v^2})}{b\sqrt{L^2-v^2}}\,
 \frac{bL}{\sinh(bL)}
                  \left(\frac{\sin(\nu v/X)}{\nu v/X}\right)^{2n}.
\end{equation}
Use the continuous values at zero arguments. The first
two factors together are the average of $e^{ibv\omega_2}$
on the unit sphere in $\R^3$ for probability proportional
to $e^{bL\omega_1}$ times surface area. For real vectors
the formula for the average of $e^{z\cdot\omega}$ follows
by rotation and the uniform first coordinate on $[-1,1]$
by polar integration. Its power series in $z\cdot z$
extends the identity to the indicated complex vector.
Thus $|J_X|\le1$, and its transform is supported in
$[-b-2\nu,b+2\nu]$ by the sinc formula. Equivalently it
is the Fourier integral of a measure supported there,
with continuous density by the sinc convolutions. We have
\begin{equation}\label{eq:rqJbound}
 |J_X(v)|\ll X e^{-bX\Phi(|v|/X)}
             \min\{1,X/(\nu|v|)\}^{2n}
\end{equation}
directly from \eqref{eq:rqJ}, including $|v|\ge L$ by
$|\sin x/x|\le1$. It is nonnegative on $[-L,L]$ and tends
uniformly to one on $[-1,1]$, while its integral in absolute
value outside $[-L,L]$ is $O(X^2 e^{-bL})$.
It follows that $\int_\R J_X\gg1$. Now let
\begin{equation}\label{eq:rqwindow}
       W_X(v)=\frac{\int_{-\rho X}^{\rho X}J_X(v-w)\,dw}
                         {\int_\R J_X(w)\,dw}.
\end{equation}
This preserves Fourier support and gives $W_X\ll1$,
since the negative mass is exponentially small. For
$|v|\le\rho X/2$ the numerator misses only part of the range
$|v-w|\ge\rho X/2$, so $W_X(v)=1+O(e^{-\eta_1 X})$
for some $\eta_1>0$ by \eqref{eq:rqJbound}. Also, for
every bounded shift $a$ and all sufficiently large $X$,
\begin{equation}\label{eq:rqtail}
 |W_X(v+a)|\ll X^2
 e^{-bX\Phi((|v|/X-2\rho)_+)}
      \min\{1, X/(\nu(|v|-2\rho X)_+)\}^{2n},
\end{equation}
using one in the minimum if the denominator is zero.

To allow the omitted frequencies $Z$, let $\mathcal S$
denote translation $f(v)\mapsto f(v+1)$ and put
$P(z)=\prod_{\tau\in Z}(z-e^{i\tau})$. Apply
\eqref{eq:rqsamplegap} with
\[
              T(v)=P(\mathcal S)(e^{itv}W_X(v)).
\]
The Fourier multiplier is $P(e^{i\tau})$ at frequency $\tau$,
so the required deletions hold exactly. Shrink $J$ to a
nonempty interval on which $|P(e^{it})|$ is bounded below
by a positive constant. On $|v|\le\rho X/3$ this gives
\begin{equation}\label{eq:rqflat}
           T(v)=P(e^{it})e^{itv}+O(e^{-\eta_1 X}),
\end{equation}
and $T$ satisfies \eqref{eq:rqtail} up to a fixed factor
everywhere.

\paragraph{Exclusion of a pole.}
Use \eqref{eq:rqmiddle}, \eqref{eq:rqstrict} and
\eqref{eq:rqtail} with $\epsilon<\eta$. For any sufficiently
large fixed $C$ the part of \eqref{eq:rqsamplegap} on
$(2-\delta)X\le|v|\le CX$ is $O(e^{-2\eta X})$.
The part with $|v|>CX$ has the same bound, since
\eqref{eq:rqtriv} gives only $e^{(1+\epsilon)X}$ and the
integral of the last factor of \eqref{eq:rqtail} there is
\[
      \frac{2X(C-2\rho)}{2n-1}\{\nu(C-2\rho)\}^{-2n}.
\]
Choose $C$ large before taking the limit, so this decays
sufficiently fast. In the central region replace $G_X^\#$
by $G_X$ using \eqref{eq:rqsmall}. By \eqref{eq:rqG}
the contribution of $G_X$ with $|v|\ge\rho X/3$ against
a bounded function is $O_{\sigma_0}(e^{(2\sigma_0-1-\eta_2)X})$
for some $\eta_2>0$ independent of $\sigma_0>\beta$, since
$\sigma_0\ge1/2$. Using \eqref{eq:rqflat} therefore gives
\[
 \left|\int_\R e^{itv}G_X(v)\,dv\right|
   \ll_{\sigma_0} e^{-2\eta X}
               +e^{(2\sigma_0-1-\min(\eta_1,\eta_2))X}.
\]
Fix $\sigma_0$ sufficiently close to $\beta$. Since
$\beta\ge1/2$, the right hand side is
$O(e^{(2\beta-1-\eta_3)X})$ with some $\eta_3>0$.
We may use the same $\eta_3$ for every $u>0$ and each
$\mathfrak b$, as these affect only the constants in the
estimates. In particular $C,\rho,\delta$ and the frequency
interval are independent of them.

Take the bilateral transform in $X$ against $e^{(1-2s)X}$.
The estimate at $X\to-\infty$ follows from the original
inversion on the line at two, which gives
$G_X(v)\ll e^{3X}(1+|v|)e^{-2|v|}$. Thus the transform
is holomorphic in $\beta-\eta_3/2<\Re s<2$, shrinking
$\eta_3$ if necessary so the left endpoint is positive.
On $1<\Re s<2$ it equals
\begin{equation}\label{eq:rqdetect}
  \frac{\sqrt\pi\,e^{(2s-1)^2/4}}{2\sqrt{N\mathfrak b}}\,
       D_{\mathfrak b,\kappa}(s)
               \int_\R e^{itv}{\cal B}(s,u,v)\,dv.
\end{equation}
Indeed for each fixed $v$ use the Gaussian convolution and
\eqref{eq:rqM}. For the interchange of $X$ and $v$ use
the preceding estimate at $-\infty$ and \eqref{eq:rqG}
with $\beta<\sigma_0<\Re s$ at $+\infty$. The kernel
integral in \eqref{eq:rqdetect} is holomorphic for
$\Re s>0$ by \eqref{eq:rqBdecay}.

By the definition of $\beta$ there is a pole $s_*$ of some
$D_{\mathfrak b,\kappa}$ with $\beta-\eta_3/2<\Re s_*<1$.
Consequently the last integral in \eqref{eq:rqdetect}
at $s_*$ vanishes for every $t\in J$ and every $u>0$.
It is holomorphic for $|\Im t|<\Re s_*$ by the same decay,
hence vanishes for every real $t$. Fourier uniqueness now
forces $\mathcal B(s_*,u,v)=0$ for all $u,v$. For example
multiply the zero transform by a Gaussian, invert that
Gaussian and let its physical width tend to zero, using
continuity and integrability. This contradicts the
nonvanishing proved after \eqref{eq:rqBdecay}.

Thus no such pole exists for any $\kappa$. Invert
\eqref{eq:rqclasses}. Simultaneous norm twists just translate
$s$, so every twist unramified at the finite places is
holomorphic throughout the open critical strip. The argument
of Theorem~\ref{thm:zeros} excludes all other poles.
Proposition~\ref{prop:twists} with constant polynomial one
gives the match.
\end{proof}

\paragraph{What the test functions leave open.}
The interval in Theorem~\ref{thm:rq} cannot simply be replaced
by the single frequency zero in this proof. If a test function $T$
has constant periodization modulo $L$ and an interval $J'$
has length $h<L$, then
\[
           \int_{J'} |T|\le\frac{L}{L-h}
                        \int_{\R\setminus J'}|T|.
\]
Indeed if the periodization equals $c_0$, integration on the
complement of the projected interval gives
$(L-h)|c_0|\le\int_{\R\setminus J'}|T|$. On $J'$ itself
subtract all the other translates and use this bound.
For all but $e^{o(X)}$ denominators $q$ in a fixed shell
$|q_i|\asymp e^X$, the period $L_q$ exceeds any prescribed
constant times $X$. In fact, otherwise $(q)$ divides some
$(\varepsilon^j-1)$ for a fixed generator $\varepsilon$
of $U^+$ and $1\le j\ll X$. There are $O(X)$ such nonzero
differences of absolute norm at most $e^{O(X)}$. Apply
the ideal divisor bound with arbitrarily small exponent and
the bounded number of generators per shell. Thus the local
test functions above, concentrated in $|v|\le CX$, do not follow by
taking only a circle average. This is a limitation of the
lattice-sum argument. It gives no counterexample to a converse
using only finite-order twists.

\subsection{Restricting the prime factors of the conductor}
\label{ssec:rqsieve}
\sectionopening{In this subsection, we impose $N\pp\ge(N\mathfrak c)^\alpha$ at every prime divisor of the conductor part $\mathfrak c$ away from $S$. Theorem~\ref{thm:rqsieve} gives a fixed $\alpha>0$.}

We can impose a further condition on the conductor, including
in the one-sided criterion. For any integral ideal $\mathfrak f$
write $\mathfrak f^S$ for the part away from $S$.
The power in the following condition may be small.

\begin{theorem}\label{thm:rqsieve}
In Theorem~\ref{thm:rq} there is a fixed $\alpha>0$ such
that it suffices to use the indicated characters with
$\mathfrak c=(\mathfrak f_\chi)^S$ satisfying
\begin{equation}\label{eq:rqsieve}
    N\mathfrak c>M,\qquad
        N\pp\ge(N\mathfrak c)^\alpha
                         \quad\text{for every }\pp\mid\mathfrak c .
\end{equation}
Here $M$ is any fixed positive number. In particular at most
$1/\alpha$ prime factors, counted with multiplicities, are
needed outside the fixed set. The assertion concerns an
unbounded family of conductors.
\end{theorem}

We need weights on algebraic integers with no small
prime divisor. They must be independent of $v$, since the
frequency hypothesis is used only after an integral in $v$.
The two terms in \eqref{eq:rqH} have complementary ranges
of oscillation in the two real coordinates. We construct a
single set of weights for the union of those ranges.

\begin{lemma}\label{lem:rqweights}
Fix $0<\delta<1/4$ and $\epsilon>0$. For a fixed ideal
$\mathfrak a$ divisible by all primes of sufficiently small
norm, identify the translate $1+\mathfrak a$ with the lattice
$\mathfrak a$ by subtracting one. Its dual torus of frequencies
is $\R^2/\mathfrak a^*$, in the convention
$e^{2\pi i x\cdot\xi}$, with probability measure.
Let $Q\to\infty$, put
\[
              s_1=Q^{-1+\delta/4},\qquad
              s_2=Q^{1-3\delta/4},
\]
and take the images of the rectangles
$|\xi_i|\le s_i$ and $|\xi_i|\le s_{3-i}$.
Write $\mathcal R$ for their union and $\mathcal R'$
for the analogous union with both widths divided by two.
There exists a fixed $\theta>0$ such that for any function
$U$ on $1+\mathfrak a$ of absolute value at most one
and supported in $|q_i|\ll Q$ there are weights $w$ with
\begin{equation}\label{eq:rqweights}
 \begin{split}
 & w(q)=0\quad\text{if some }\pp\mid(q)
                                 \text{ has }N\pp\le Q^\theta,\\
 &\|w\|_\infty\ll Q^\epsilon,\qquad \|w\|_2\ll Q^{1+\epsilon},\\
 &\widehat w=\widehat U\qquad\text{a.e.\ on }\mathcal R'.
 \end{split}
\end{equation}
More generally for each $\pp\nmid\mathfrak a$ with
$N\pp\le Q^\theta$ one may independently prescribe one
residue class to avoid in place of zero, or none, with the
same bounds. The weights here may extend over the full lattice. We only
use them on the support of the function being summed.
\end{lemma}

\begin{proof}
Use Fourier series for this lattice, with the transform using
the negative sign. The $\ell^2$ identity follows for finite
sequences by orthogonality and extends by completion. The
products of the circle kernels used after \eqref{eq:rqgap}
approximate the identity in lattice basis coordinates,
so the trigonometric polynomials are dense in $L^2$.

\smallskip\noindent\emph{Two finite sieve polynomials.}
Take a small number $\eta>0$ to be specified. We require
$\mathfrak a$ to contain all primes with $N\pp\le1+\eta^{-1}$
as divisors. Put $z=Q^\theta$ with $\theta>0$ to be chosen,
let $\mathcal P$ consist of the primes of norm at most $z$
not dividing $\mathfrak a$ for which a class is excluded,
and set
\[
       m(q)=\prod_{\pp\in\mathcal P}(1-\mathbf1_{\pp\mid q}),
                  \qquad
       \mu=\prod_{\pp\in\mathcal P}(1-1/N\pp).
\]
In this proof $\pp\mid q$ means that the excluded class
at $\pp$ occurs, with the analogous meaning for a squarefree
product of such primes. Use the uniform distribution on the
residues modulo the
product of $\mathcal P$. By the Chinese remainder theorem
this is the distribution for our translate and has independent
indicators of means $1/N\pp$. We will use real linear
combinations $m^-,m^+$ of $\mathbf1_{\mathfrak d\mid q}$
for squarefree products of these primes with
$N\mathfrak d\le Q^{\delta/10}$ such that
\begin{equation}\label{eq:rqsandwich}
 m^-\le m\le m^+,\qquad
 \mathbb E(m^+-m^-)\le\eta\mu,\qquad
                           \mu^{-1}\ll(\log Q)^{O(1)}.
\end{equation}

Here is an elementary construction. Partition the primes into
blocks $z^{2^{-j-1}}<N\pp\le z^{2^{-j}}$ for $j\ge0$.
Only $O(1+\log\log z)$ are nonempty. The sum of $1/N\pp$
on each block is bounded by an absolute constant $C_0$.
Indeed the rational primes in $(n,2n]$ divide
$\binom{2n}{n}\le4^n$, so a dyadic interval $(y,2y]$
with $y\ge2$ contains $O(y/\log y)$ primes. Summing
this bound with reciprocal weights from $\sqrt y$ to
$y$ contributes $O(1)$, by subdividing into dyadic intervals.
There are at most two primes of $F$ above a rational prime
and all terms with residue degree two are bounded in total
by $2\sum_{n\ge2} n^{-2}$. Each block product $\mu_j$
of $1-1/N\pp$ is therefore $\ge e^{-2C_0}$, proving the
last bound in \eqref{eq:rqsandwich}.

On block $j$ truncate the expansion of the indicator $m_j$
of avoiding its primes at degrees $2L+2j$ and $2L+2j+1$,
respectively, with a large fixed integer $L$. Call the
results $u_j,l_j$. If exactly $n>0$ primes in the block
divide $q$, truncation at degree $k$ gives
$\sum_{i=0}^k(-1)^i\binom ni=(-1)^k\binom{n-1}k$.
Thus $l_j\le m_j\le u_j$ and
\[
   \mathbb E(u_j-l_j)\le
        C_0^{2L+2j+1}/(2L+2j+1)!=:e_j
\]
by independence. Set
\[
    m^+=\prod_j u_j,\qquad
    m^-=m^+-\sum_j(u_j-l_j)\prod_{i\ne j}u_i.
\]
The lower bound on $m$ follows by telescoping the two
nonnegative products $\prod u_j,\prod m_j$. The expected
difference divided by $\mu$ is at most
$\prod_j(1+e_j/\mu_j)\sum_j e_j/\mu_j$, at most $\eta$
for $L$ sufficiently large. The supporting ideals have norms
at most $z^{\sum_{j\ge0}2^{-j}(2L+2j+1)}=z^{4L+6}$.
Choose $\theta>0$ with $(4L+6)\theta\le\delta/10$.
This proves \eqref{eq:rqsandwich}.

\smallskip\noindent\emph{Frequency shifts on the two rectangles.}
Every frequency of $m^\pm$ is represented modulo
$\mathfrak a^*$ by an element of
$\mathfrak d^{-1}\mathfrak a^*$ for one of the above ideals.
Here $\mathfrak d$ denotes a sieve divisor only in this proof.
Indeed the period lattice of $\mathbf1_{\mathfrak d\mid q}$
in $\mathfrak a$ is $\mathfrak a\mathfrak d$. The constant
coefficients are within $\eta\mu$ of $\mu$. Every nonconstant
coefficient has modulus $\le2\eta\mu$. To see this for $m$
itself, a nontrivial additive character modulo $\pp$ sums
to a number of modulus one over the allowed residues. Thus each nontrivial factor
of the coefficient, relative to the constant coefficient, has
modulus $1/(N\pp-1)\le\eta$ by the choice of $\mathfrak a$.
For $m^\pm$ the additional error is at most $\eta\mu$ by
\eqref{eq:rqsandwich}.

For every frequency $\xi$ there is at most one such
shift $\lambda$ with $\xi+\lambda$ in the first rectangle
on the torus, and at most one for the second. Indeed two
lifts in the same rectangle would differ by an element
of $(\mathfrak d_1\mathfrak d_2)^{-1}\mathfrak a^*$.
Every nonzero such element has absolute norm
$\gg_{\mathfrak a,F} Q^{-\delta/5}$,
whereas the coordinate bounds give at most
$4s_1s_2=4Q^{-\delta/2}$. This also proves that each
rectangle maps injectively to the torus. It follows for
$f\in\ell^2$ with transform supported in $\mathcal R$ that
\begin{equation}\label{eq:rqframe}
             \left|\sum_q(m(q)-\mu)|f(q)|^2\right|
                               \le 5\eta\mu\,\|f\|_2^2 .
\end{equation}
In fact with $m^\pm$ each nonconstant term is an integral
of a product of $\widehat f$ with a translate of its
conjugate, times the indicated coefficient. Bound the
absolute product by the average of the squared moduli.
Each point is counted at most twice for either direction
of translation, since the set of allowed shifts is symmetric.
Include the constant error and use the two pointwise
inequalities in \eqref{eq:rqsandwich}. Thus on the Fourier
subspace of $\mathcal R$ the compression of multiplication
by $1-m/\mu$ has operator norm at most $10\eta$,
by polarization. This last statement follows also by
applying \eqref{eq:rqframe} to the sum and difference
of two unit vectors after a phase change to make the
mixed pairing real.

\smallskip\noindent\emph{A smooth multiplier and iteration.}
Take a fixed even smooth bump on $[-1,1]^2$, valued in $[0,1]$,
equal to one on the inner half. Scale it to the two rectangles
and periodize on the torus. Write $K_1,K_2$ for the corresponding
multipliers and put $K=K_1+K_2-K_1K_2$. Its symbol lies in
$[0,1]$, equals one on $\mathcal R'$ and is supported in
$\mathcal R$. We claim that $K$ and $K(m/\mu)$, the latter
denoting composition with multiplication by $m/\mu$, have
$\ell^\infty$ operator norms bounded by an absolute $C_1$
independent of $\eta$ and $\mathfrak a$ for $Q$ sufficiently
large in terms of the fixed data.

For $K_1$ the convolution kernel on $\mathfrak a$ is
$\operatorname{covol}(\mathfrak a)s_1s_2$ times the inverse
Fourier transform of the bump at $(s_1 x_1,s_2 x_2)$.
This follows by unfolding the torus integral with probability
measure. Its absolute value is bounded by a fixed multiple of
\[
       J(x)=\operatorname{covol}(\mathfrak a)s_1s_2
                              W(s_1 x_1,s_2 x_2)
\]
using the product of sinc squares in the proof of \eqref{eq:rqC}
and rapid decay. The transform of $J$ is supported on a fixed
dilate of the first rectangle and its value at zero is
$\int_{\R^2}W$. Indeed apply the same absolutely convergent
periodization calculation as there. Only the origin of
$\mathfrak a^*$ occurs in the dilate by the norm bound above.
Nor does any nonzero shift of $m^+$ occur there.
Consequently
\[
     \sum_{x\in\mathfrak a} J(x)m(q-x)
       \le\sum_{x\in\mathfrak a} J(x)m^+(q-x)
       =(\mathbb E m^+)\int_{\R^2}W .
\]
The same estimates with exchanged coordinates hold for
$K_2$. Composing these bounds gives the claim also for
$K_1K_2(m/\mu)$.

Define functions on the translate by
\[
    U_0=KU,\qquad U_{n+1}=K(1-m/\mu)U_n,\qquad
                     w=(m/\mu)\sum_{n\ge0}U_n .
\]
All $U_n$ have Fourier support in $\mathcal R$.
The compression bound of \eqref{eq:rqframe} gives
$\|U_n\|_2\ll Q(10\eta)^n$, and
$\|U_n\|_\infty\le(2C_1)^{n+1}$, increasing $C_1$ to
at least two. With $10\eta<1$, split the sum at
$N=\lceil2\log Q/|\log(10\eta)|\rceil$.
The tail in both norms is $O(Q^{-1})$ before multiplication
by $m/\mu$. For the initial segment the supremum bound
is $O((2C_1)^{N+1})$, which is $O(Q^{\epsilon/2})$
on choosing $\eta$ sufficiently small in terms of $\epsilon$.
Using \eqref{eq:rqsandwich} gives both bounds in
\eqref{eq:rqweights}. On $\mathcal R'$ the recurrence reads
$\widehat U_{n+1}=\widehat U_n-\widehat{(m/\mu)U_n}$.
Telescoping in $L^2$ proves the Fourier identity.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rqsieve}]
Take a bounded interval strictly inside $I$ still of length
$>2B_0$. In addition to the original deletions exclude the
frequencies there from all characters on the list with
$N\mathfrak c\le M$, increasing $M$ to at least one.
For each of these finitely many possible conductors the
frequencies lie on a fixed lattice by the norm-one circle
calculation, so there are only finitely many extra deletions.
The one-sided statement follows again by reflection since
$\omega$ is unramified outside $S$.

In the proof of Theorem~\ref{thm:rq}, fix the parameters
of \eqref{eq:rqstrict} and choose $\epsilon>0$ small in
terms of its margin. Enlarge the lattice modulus
$\mathfrak a$ by the fixed small primes required by
Lemma~\ref{lem:rqweights}, leaving $S$ and all $\mathfrak t$
unchanged. We show that each shell $Y$ contributing to
$G_X^\#$ admits the weights of that lemma,
with $Q=e^Y$. Only $|Y-X|\le X^{2/3}$ is needed since
the other shells are negligible to every exponential order
by the Gaussian. Use $U$ equal to the indicator of the
possible lattice points on the support of the shell, with
both $|q_i|\asymp Q$. Choose $w$ once for each $Y$,
independently of $v$. Each retained point has all prime
divisors of norm $>Q^\theta$. Hence any $\mathfrak c\mid(q)$
has $N\mathfrak c\ll Q^2$. If $N\mathfrak c>M$, it satisfies
\eqref{eq:rqsieve} with $\alpha=\theta/3$ for large $Q$.
All other frequencies in the interval were already removed.
This proves \eqref{eq:rqsamplegap} for the weighted sums
since the outside conductor divides $(q)$.

The bounds \eqref{eq:rqtriv} for the lattice sum and
\eqref{eq:rqmiddle} lose at most a factor $O(Q^\epsilon)$
per shell, since the estimates were made with absolute
values in the outer lattice sum, including the free phases
in \eqref{eq:rqC}. This can be absorbed by choosing
$\epsilon$ sufficiently small. We verify that
\eqref{eq:rqsmall} is preserved to every order.

Indeed for $|v|\le(2-\delta)X$ and the retained shells
we have $e^{|v|}\le Q^{2-7\delta/8}$ for $X$ large.
For each of the two terms in \eqref{eq:rqder}, one $D_i$
is $O(Q^{-1})$ and the other $O(Q^{1-7\delta/8})$.
In particular their respective ratios to the two widths of
the corresponding rectangle are $O(Q^{-\delta/8})$. For
the smooth function of two real coordinates on this shell,
inequality \eqref{eq:rqder} and integration by parts bound
its Fourier transform at $\xi$ by
\[
    C_n Q^{1+\epsilon}
          (1+|\xi_1|/D_1+|\xi_2|/D_2)^{-n}
\]
for every fixed $n$. Periodize this transform as in the
proof of \eqref{eq:rqsmall} to obtain the transform on
the lattice, up to phases and a fixed volume factor.
Outside $\mathcal R'$ every translated argument has at
least one normalized coordinate $\gg Q^{\delta/8}$.
Taking $n$ large gives $O_A(Q^{-A})$ for every $A$ also
after summation. In detail, keeping four powers for the
sum contributes $O((1+D_1)(1+D_2))$, by counting in boxes of
sides $1+D_i$ and summing the inverse fourth powers of
the box distances in those units. All constants are uniform
for the stated $v$.

Pair with $w-U$ and apply \eqref{eq:rqweights} and
Cauchy--Schwarz on the torus, using symmetry of
$\mathcal R'$ under negation. The difference from the
original lattice sum on this shell is smaller than every
fixed power of $Q^{-1}$. The ordinary unweighted sum
still satisfies \eqref{eq:rqsmall} with the enlarged fixed
ideal. This proves the claimed replacement. The transform
argument \eqref{eq:rqwindow}--\eqref{eq:rqdetect}
now proves the theorem.
\end{proof}

\subsection{An arbitrarily short interval by varying the numerators}
\label{ssec:rqvary}
\sectionopening{In this subsection, we vary the numerators to remove the lower bound on the length of $I$. In Theorem~\ref{thm:rqvary} the exponent $\alpha$ may depend on $I$.}

The positive lower bound for the interval length in
Theorem~\ref{thm:rq} came from evaluating only at reciprocals.
We can remove it by varying both entries of the fraction.
The second term of the functional equation is then evaluated
at modular inverses. A complete
average over the inverses permits an exact cancellation of
the second term by three fixed dilations.
For the sums before this complete average we count close
pairs by factoring a difference of two products.

\begin{theorem}\label{thm:rqvary}
In Theorem~\ref{thm:rq} one can use any nonempty open
interval $I$, without a lower bound for its length.
The condition \eqref{eq:rqsieve} of
Theorem~\ref{thm:rqsieve} can be imposed simultaneously
with some $\alpha>0$ depending on the chosen interval.
Any one fixed sign $d\in\{0,1\}^2$, the same list of exact $S$-parts,
any finite set of frequency deletions and any fixed lower
bound $M$ for the outside conductor are allowed.
\end{theorem}

\begin{proof}
Choose a bounded interval with closure in $I$ and continue
to call it $I$. Use $c=2\sqrt3$ as before, and now take
\emph{any} $b>0$ small enough for the frequency construction,
so that $[t-b-2\nu,t+b+2\nu]\subset I$ on a smaller
interval, for some $\nu>0$. Choose
$0<\delta,\rho<1/4$ and $\eta>0$ so small that
\begin{equation}\label{eq:rqvarmargin}
                    b\Phi(2-\delta-2\rho)>\delta/2+10\eta .
\end{equation}
This is possible since $\Phi(2)>0$. Take $C>4$ large enough
for \eqref{eq:rqtail} integrated against $e^{(1+2\eta)X}$
over $|v|>CX$ to contribute $O(e^{-2\eta X})$, as in the proof of
Theorem~\ref{thm:rq}. Fix $K>C+2$.
Use Lemma~\ref{lem:rqweights} with this $\delta$ and a fixed
$0<\epsilon<\eta/4$. Enlarge the ideal $\mathfrak a$ of
the lattice congruence as in Theorem~\ref{thm:rqsieve}
and let $\theta_0>0$ be the saving in the prime divisor
condition of the lemma, denoted there by $\theta$.
We will be able to use
\[
                     \alpha=\theta_0/(4K+10).
\]
Add to the finite deletions all frequencies of the indicated
sign and conductor parts with outside conductor norm at most
$\max(1,M)$, as before. Take the test functions $T$ of
\eqref{eq:rqwindow}--\eqref{eq:rqflat}, with these deletions.
The positive parameter $b$ in those test functions is unrelated to
the fixed finite idele generating $\mathfrak t$, for which
we write $b_f$ in this proof.

\paragraph{Using a numerator prime to the denominator.}
Fix a class representative $\mathfrak t$ and
$\mathfrak b=\mathfrak t\mathfrak d$, now again writing
$\mathfrak d$ for the different. Let $a$ be a totally
positive algebraic integer congruent to one modulo
$\mathfrak t$ and coprime to $\mathfrak a$. Take
$q\in1+\mathfrak a$ with $(q,a)=1$ and put
\[
          g=n(-a/q)a(b_f),\qquad
 h\in\mathfrak t,\quad hq\equiv-1\pmod a,\quad
                 d'=(1+hq)/a .
\]
Such $h$ exists by the Chinese remainder theorem, uniquely
modulo $a\mathfrak t$. The congruence stabilizer of $g$
for finite diagonal units still contains those congruent
to one modulo $(q)\mathfrak t$. The additive character on
the single shell at each prime of $S$ still has the specified
conductor because $a$ and $q$ are units there.
At primes outside $S$ the same finite Laurent polynomial
argument applies. The character projection preceding
\eqref{eq:rqgap} is valid for any prescribed sign $d$
when the real functions have been chosen for that sign.

Set $z_i=a_i/q_i$, where in this proof $a_i$ denotes the
$i$th embedding of the numerator when used in a fraction.
Use $x,\theta,\varepsilon$ as in \eqref{eq:rqH}, with
$z_i=\varepsilon_i e^{-x+(-1)^{i+1}\theta}$. For the second
sum the relevant identity is
\begin{equation}\label{eq:rqvarweyl}
 w n(-a/q)=
     \diag(q,1/q)n(d'/q)\matt{d'}{-h}{-q}{a}.
\end{equation}
After moving the last matrix past $a(b_f)$ its upper-right
entry is $-h/b_f$, its lower-left entry $-qb_f$ and its
bottom-right entry $a$. At $S$ it fixes the depleted vectors
since conjugating it by $a(\varpi_w^i)$ for $0\le i\le2$
leaves it in $K_1(\nn_w)$. Elsewhere it is integral of
determinant one. Thus upon reindexing by $q^2/\gamma_{\rm old}$
as before, the new difference $H_{a,q}(u,v)$ is exactly
\eqref{eq:rqH} with the following changes only in its
second product and phase:
\begin{equation}\label{eq:rqvarsecond}
      \frac{|l_i|}{r_i}\ \longmapsto\
               \frac{|\gamma_i z_i|}{a_i^2r_i},
       \qquad l_i\ \longmapsto\
         \gamma_i d'_i/q_i
          =\gamma_i(h_i'/a_i+z_i/a_i^2).
\end{equation}
Here $h_i'$ denotes the embedding of $h$ in the last formula.
The sign $\sgn(l)^h$ of \eqref{eq:rqH} uses the original
pair of parity exponents and $l_i=\gamma_i z_i$ throughout,
since the numerator is totally positive. The change in
Bessel argument follows by substituting the new variable in
$1/(|\gamma_{{\rm old},i}||z_i|r_i)$.

\paragraph{The weighted average.}
Fix a rational prime $p$ inert in $F$ and not below
$\mathfrak a$ or $S$, by Chebotarev \cite[Theorem 8.31]{ANT}.
Write $\pp=(p)$. Fix an integer $e_0>0$ such that
$p^{e_0}\equiv1\bmod\mathfrak t\mathfrak a$ and both local
roots of $r$ at $\pp$ have $e_0$th power one. This is
possible by finiteness. Put
\[
 P_j=p^{je_0},\qquad \lambda_j=(-1)^j\binom2j P_j
                                  \qquad(0\le j\le2).
\]
For large $X$ put $A=e^{KX}$ and take all
\[
 a_0\in1+p\mathfrak t\mathfrak a,\qquad
                      A\le(a_0)_i\le2A .
\]
Use their exact count $M_X\asymp A^2$ for normalization.
Indeed translating a fixed lattice parallelogram gives the
area divided by its covolume up to $O(A)$ boundary cells.
For each $j$ take $a=P_j a_0$. In the following sum use coordinates
\[
       z_i=(a_0)_i/q_i,\quad
       x=\tfrac12\log|(q_1q_2)/N a_0|,\quad
       \theta=\tfrac12\log|z_1/z_2|.
\]
Thus the argument used in $H_{a,q}$ above is now $P_j z$,
with the same $\theta$ and $x$ replaced by $x-\log P_j$.
Write $j_0=d\oplus e$ for the sign pair formerly denoted
by $j$ in \eqref{eq:rqM}. With the same compact angular
partition $\zeta$, write
\[
 \mathcal W_X(z)=\tfrac12 e^{-2x-(x-X)^2}
               \sgn(z)^{j_0}e^{2ik\theta}\zeta(\theta).
\]
Split this weight into shells $|x-Y|\le1$ with the partition
used for \eqref{eq:rqder}, writing $\mathcal W_{X,Y}$
for the individual terms. Keep $|Y-X|\le X^{2/3}$.
For $\varphi(a)=|(\OO_F/(a))^\times|$ form the sum
\begin{equation}\label{eq:rqvarsum}
 \begin{aligned}
  \mathcal G_X(v)=\frac1{M_X}\sum_{a_0}
    \sum_{j=0}^2\frac{\lambda_j P_j^2\operatorname{covol}(\mathfrak a)}
                                {\varphi(a)}
    \sum_Y\ 
    \sum_{\substack{q\in1+\mathfrak a\\(q,a)=1}}
     w_{Y,a}(q)\,\mathcal W_{X,Y}(z)\,H_{a,q}(u,v).
 \end{aligned}
\end{equation}

Here is how to choose the weights. Write $R=e^Y$ and
$Q=AR$, $D=A^2R$, so $|q_i|\asymp Q$ and $|z_i|\asymp1/R$.
Split the inner sum into the $\varphi(a)$ allowed residue
classes modulo $a\mathfrak a$. On each class $q/a_0$
ranges through a translate of $P_j\mathfrak a$.
We apply Lemma~\ref{lem:rqweights} in coordinates $q/a$,
a translate of $\mathfrak a$, with scale $R$ and $U$ the
indicator of the shell support. The lemma is unchanged by
an arbitrary shift of the lattice origin, which only changes
the phases of the transform. After choosing one integral
representative $q_0$ write $q=q_0+a y$, $y\in\mathfrak a$.
For $\mathfrak p\nmid a\mathfrak a$ the condition
$\mathfrak p\mid q$ excludes exactly one residue of $y$.
Primes dividing $a\mathfrak a$ are already excluded.
Thus the weights, with $|w_{Y,a}|\ll R^\epsilon$,
ensure $N\mathfrak p>R^{\theta_0}$ for every prime factor
of $(q)$. They can depend on the residue class but are
independent of $v$. For large $X$,
$|Nq|\ll Q^2\le R^{4K+4}$ on all retained shells.
Consequently the frequency and conductor argument used
after \eqref{eq:rqweights} applies to all these points,
giving
\begin{equation}\label{eq:rqvarzero}
                          \int_\R T(v)\mathcal G_X(v)\,dv=0 .
\end{equation}

\paragraph{The continuous terms.}
For $|v|\le(2-\delta)X$ replace each weighted sum on a
residue class by the unweighted integral in $q/a$, divided
by $\operatorname{covol}(\mathfrak a)$. The error after
averaging and summing the shells is $O_N(e^{-NX})$
for every fixed $N$. Here are the uniform estimates.
In these coordinates both real coordinates have magnitude
$\asymp R$. On the residue class the value $h\bmod a\mathfrak t$
in \eqref{eq:rqvarsecond} is constant. The corresponding
additive phase for fixed $\gamma$ is therefore constant,
since $\mathfrak t^*=\mathfrak b^{-1}$. The remaining
phases have the same scales as their respective Bessel
arguments apart from $r_i$ or $1/r_i$, as before.

Thus \eqref{eq:rqder} holds with derivative scales
$R^{-1}(1+r_i^{\mp1})$, and with absolute baselines
$O_\epsilon(R^{1+\epsilon})$ and
$O_\epsilon(D^{1+\epsilon})$, respectively. Indeed in
the second term $|a_i|^2\asymp A^2$, so the two arguments
now have product comparable to $|N\gamma|/D^2$.
The larger baseline is at most a fixed power of $R$ because
$K$ is fixed. Increasing the order of integration by parts
in the proof of Theorem~\ref{thm:rqsieve} gives the asserted
error for both the weights and the ordinary Poisson formula,
uniformly in the residue class. The number of classes and
numerators is cancelled by the normalizations in
\eqref{eq:rqvarsum}.

The Jacobian in $q/a$ is $2P_j^{-2}e^{2x}\,dx\,d\theta$.
The factor $P_j^2$ in \eqref{eq:rqvarsum} therefore makes
the continuous integral use $dx\,d\theta$ and the Gaussian
and angular factors alone.
For the second term the sum over residue classes makes the
additional phase into
\begin{equation}\label{eq:rqvarRam}
  \mathcal R_a(\gamma)=
   \frac1{\varphi(a)}
          \sum_{\substack{h\in\mathfrak t/a\mathfrak t\\(h,a)=1}}
                    \exp(2\pi i\operatorname{Tr}(\gamma h/a)).
\end{equation}
Indeed the residue of $h$ runs over the units modulo $a$
by $hq\equiv-1\bmod a$ and $\mathfrak t$ is prime to $a$.
For $\gamma\in\mathfrak b^{-1}$ and
$\mathfrak p^n\Vert(a)$ put
$m=\ord_{\mathfrak p}((\gamma)\mathfrak b)$.
The local factor of \eqref{eq:rqvarRam} is
\begin{equation}\label{eq:rqvarlocal}
    \begin{cases}
       1,&m\ge n,\\
       -1/(N\mathfrak p-1),&m=n-1,\\
       0,&m<n-1.
    \end{cases}
\end{equation}
In fact the unrestricted average on the prime-power
factor is one precisely when $m\ge n$ and zero otherwise
by trace duality. The average over multiples of $\mathfrak p$
is one precisely when $m\ge n-1$ and zero otherwise.
Subtract with proportions and divide by the proportion of
units. The Chinese remainder theorem gives the product.

\paragraph{Cancellation by the three dilations.}
In each continuous second term put $\gamma=P_j\lambda$.
All phases remaining after \eqref{eq:rqvarRam} and all
Bessel arguments become independent of $j$, since
$P_j z_i/(P_j(a_0)_i)^2=z_i/(P_j(a_0)_i^2)$.
The signs are also unchanged. Multiplication by $P_j$ in
$\lambda_j$ cancels the factor $P_j^{-1}$ from
$1/\sqrt{N((\gamma)\mathfrak b)}$. All valuations outside
$\pp$ of the coefficient ideal are unchanged, and all
factors of \eqref{eq:rqvarlocal} outside $\pp$ are unchanged.
On putting $m=\ord_\pp((\lambda)\mathfrak b)$ and writing
$A_l=A(\pp^l)$ for $l\ge0$, $A_{-1}=0$, the remaining
local coefficient for $j=0,1,2$ before the signed binomial
weight is
\[
     \begin{cases}
       A_{m+je_0},&m\ge0,\\
       -A_{je_0-1}/(p^2-1),&m=-1,\\
       0,&m<-1 .
     \end{cases}
\]
Here for $j=0$ there is no local factor from the numerator
and nonintegral ideals give zero. Each row is affine in $j$.
For distinct roots $u_1,u_2$ use
$A_l=(u_1^{l+1}-u_2^{l+1})/(u_1-u_2)$, valid even for
$l=-1$. For a repeated root $u_1$ use
$A_l=(l+1)u_1^l$. The choice of $e_0$ proves the claim
in both cases. Thus the signed binomial sum of the second
terms is identically zero, already on each continuous shell.
Absolute convergence on the shells justifies the reindexing
also for the terms with denominators at $\pp$.

Let $G_X^+(v)$ be $G_X(v)$ with only the first product of
\eqref{eq:rqH}. The first continuous term uses $P_j z$,
and shifting $x$ by $-\log P_j$ gives the corresponding
shift of the Gaussian center. We may complete its Gaussian
integrals to all shells with error $O_N(e^{-NX})$ for
every $N$, by the first baseline bound with the Gaussian.
We have therefore proved
\begin{equation}\label{eq:rqvarmain}
 \mathcal G_X(v)=
      \sum_{j=0}^2\lambda_j G^+_{X-\log P_j}(v)
                      +O_N(e^{-NX})\qquad (|v|\le(2-\delta)X).
\end{equation}
This cancellation is useful because it requires no prior
upper bound smaller than one for the real parts of the poles.

\paragraph{The two sets of phases.}
We prove the bounds
\begin{align}
 |\mathcal G_X(v)|&\ll e^{(1+2\eta)X}
                                    &&(v\in\R),\label{eq:rqvarfar}\\
 |\mathcal G_X(v)|&\ll e^{(\delta/2+2\eta)X}
                     &&((2-\delta)X\le|v|\le CX).\label{eq:rqvarmid}
\end{align}
Fix $j$ and a shell. There are $O(A^2Q^2)=O(D^2)$ pairs
$(a,q)$, with outer weights
$O_\varepsilon(R^\epsilon D^{-2+\varepsilon})$
for every $\varepsilon>0$. In fact
$\varphi(a)^{-1}\ll_\varepsilon
(Na)^{-1+\varepsilon}$ by the ideal divisor bound and
$\prod_{\mathfrak p\mid a}(1-1/N\mathfrak p)^{-1}
\le2^{\#\{\mathfrak p\mid a\}}$.
Here $\epsilon$ is the small fixed loss in Lemma~\ref{lem:rqweights}.
The exponent $\varepsilon$ in estimates on this shell can
be chosen as small as necessary after fixing $K$.

Balance the summation variable by a totally positive unit
$\xi$ as before, with $\xi_1\asymp V=e^{|v|}$ and
$\xi_2\asymp1/V$ after exchanging embeddings if needed.
This is done separately for the two products. The phases and
scales in the two cases are
\begin{equation}\label{eq:rqvarphases}
              (\xi a/q,R),\qquad (\xi d'/q,D).
\end{equation}
These are the points paired with $\gamma\in\mathfrak b^{-1}$
under the trace. The Bessel arguments have the form
$\rho_i|\gamma_i|/D_0$ with $\rho_i$ in fixed compact
positive intervals for the respective scales $D_0=R,D$.
For either set of points write $\mathcal E_{D_0}$ for the
number of ordered pairs of points at distance
$O(1/D_0)$ modulo $\mathfrak t=\Gamma^*$, with a fixed
sufficiently large constant as in \eqref{eq:rqpair}.
The proof of \eqref{eq:rqC}, using the free phases and the
same argument with the scale derivatives, gives the bound
\begin{equation}\label{eq:rqvarC}
                 \ll_\varepsilon R^\epsilon D^{-2+\varepsilon}
                                   D_0\sqrt{\mathcal E_{D_0}}
\end{equation}
for the contribution, after reducing the initial
$\varepsilon$. In particular this includes the sum over
numerators. The balancing unit depends on the product and
$v$ but can be taken the same for all the points.

For \eqref{eq:rqvarfar} the absolute bound for the first
product gives $O_\varepsilon(R^{1+\epsilon}D^\varepsilon)$.
For the second, distinct phase points modulo $\mathfrak t$
are separated by $\gg Q^{-2}$ in Euclidean distance.
Indeed multiplication of a translated difference by $qq'$
gives a nonzero integral element, of absolute norm at least
one. Moreover any phase has bounded multiplicity. Equality
forces the denominators to be associates since $(d',q)=1$
and $\xi$ is a unit. There are boundedly many generators
in the shell. For a fixed denominator it determines $d'$
modulo $q$, hence $a$ modulo $q$ from $ad'\equiv1\bmod q$.
Two distinct numerators in the given box cannot agree
modulo $q$ since their difference has absolute norm
$O(A^2)<|Nq|$. Thus there are $O((1+Q^2/D)^2)=O(R^2)$
neighbors per point and $\mathcal E_D\ll D^2 R^2$.
This gives the same bound by \eqref{eq:rqvarC}.

For \eqref{eq:rqvarmid} we have $R^{3/2}\le V\le A^2$.
For the first product and any fixed $q$, the number of
numerators whose phase lies in a prescribed box of side
$O(1/R)$ modulo $\mathfrak t$ is
\[
                    \ll(1+V/R^2)(1+A^2/V).
\]
Indeed the possible translates have second coordinate
in an interval of length $O(1/R)$ and first coordinate
in one of length $O(V/R)$. The norm lower bound gives
the first factor. For each translate the first coordinate
of $a$ ranges over length $O(A/V)$ and its second over
length $O(A)$, giving the second factor. With $O(Q^2)$
denominators this yields
\[
 \mathcal E_R\ll D^2 Q^2 (1+V/R^2)A^2/V,\qquad
 R D^{-2}\sqrt{\mathcal E_R}\ll (1+R^2/V)^{1/2}.
\]

\paragraph{A factorization for the inverse phases.}
Take a close pair in the second product, denoting the two
sets of data by $(a,q,h,d')$ and
$(\tilde a,\tilde q,\tilde h,\tilde d')$.
For the lattice translation $\mu\in\mathfrak t$ put
\[
 \begin{aligned}
  \Delta&=\xi(h\tilde a-\tilde h a)-\mu a\tilde a,\\
  M'&=\xi(d'\tilde q-\tilde d' q)-\mu q\tilde q.
 \end{aligned}
\]
Both are integral. Since the translated difference is
$M'/(q\tilde q)$ and
$d'/q=h/a+1/(aq)$, we get
\begin{equation}\label{eq:rqvarbox}
 |\Delta_1|\ll V/R,\qquad |\Delta_2|\ll1/R,\qquad
                            |M'_i|\ll R .
\end{equation}
In fact the small errors in the two coordinates contribute
$O(A^2/D)=O(1/R)$ in $\Delta$ and $O(Q^2/D)=O(R)$ in $M'$.
For $\Delta$ there is also the term
$\xi a\tilde a(1/(aq)-1/(\tilde a\tilde q))$.

If $\Delta=0$, coprimality of $h,a$ and of
$\tilde h,\tilde a$ implies $\tilde a=u'a$ for a unit
$u'$ with both embeddings bounded above and away from
zero. Then $\tilde h\equiv u'h\bmod a$ and
$\tilde q\equiv (u')^{-1}q\bmod a$. The first coordinate
of $\tilde q-(u')^{-1}q$ has size $O(Q/V)$ by the close
pair condition. Dividing by $a$ leaves an integral element
in a box of sides $O(R/V)$ and $O(R)$.
The norm spacing bound gives $O(1+R^2/V)$ possibilities,
and there are only boundedly many $u'$.

If $\Delta\ne0$, form
\begin{equation}\label{eq:rqvarfactor}
 k_1'=\frac{\Delta q+\xi\tilde a}{a},\qquad
 k_2'=\frac{\Delta\tilde q-\xi a}{\tilde a},\qquad
                   k_1'k_2'=\Delta M'-\xi^2 .
\end{equation}
The subscripts here index two elements of $\OO_F$. Integrality follows from $hq+1=ad'$ and the
corresponding identity for the second set of points. The product
follows by expanding and using
\[
      M'=\frac{\Delta q\tilde q}{a\tilde a}
                         +\xi(\tilde q/a-q/\tilde a).
\]
Neither factor is zero since otherwise $|Nq|\le|N\tilde a|$
or $|N\tilde q|\le|Na|$, impossible on these shells.
Their first coordinates are $O(V)$ and their second
$O(1)$ by \eqref{eq:rqvarbox}. For fixed $\Delta,M'$
the product has absolute norm $O(V^2)$.
The ideal divisor bound therefore gives
$O_\varepsilon(D^\varepsilon)$ possibilities for the two
elements. Indeed for each ideal the possible generators
of the first factor differ by units in an interval of
logarithmic length $O(1+\log V)$, since absolute norms
are at least one. The other factor is then determined.

For given $a,\Delta,k_1'$ we have
$\tilde a\equiv \xi^{-1}k_1'a\bmod\Delta$. This gives
$O(1+A^2/|N\Delta|)$ possibilities by norm spacing,
since differences of two candidates have absolute norm
at least $|N\Delta|$. Now $q,\tilde q$ are determined by
\eqref{eq:rqvarfactor}. There are $O(R^2)$ choices of
$M'$ and $O(A^2)$ of $a$, and
\[
    \sum_{\substack{\Delta\ne0\\
            |\Delta_1|\ll V/R,\ |\Delta_2|\ll1/R}}
                             \frac1{|N\Delta|}
                                \ll (1+\log V)^2 .
\]
Indeed divide into dyadic boxes in each absolute coordinate.
In a nonempty box the product of the upper endpoints is
at least one, so the norm bound gives at most a constant
times that product in points. Each box contributes $O(1)$,
and there are $O((1+\log V)^2)$ of them. Since
$|N\Delta|\ll V/R^2\ll A^2$, summing gives
$O_\varepsilon(A^4 R^2 D^\varepsilon)$ pairs with
$\Delta\ne0$.

In all,
\begin{equation}\label{eq:rqvarcount}
                    \mathcal E_D
                \ll_\varepsilon D^{2+\varepsilon}(1+R^2/V).
\end{equation}
This gives the required estimates. More explicitly,
$D=\exp((2K+1)X+O(X^{2/3}))$ and
$R=\exp(X+O(X^{2/3}))$. Choose $\varepsilon$ small
enough in terms of $K,\eta$, absorb the number of shells
and use $1+R^2/V\le\exp(\delta X+O(X^{2/3}))$ in
the middle range. This proves \eqref{eq:rqvarfar} and
\eqref{eq:rqvarmid}. The exponent required for the far
tail in \eqref{eq:rqvarfar} was fixed independently of
$K$, so the earlier choice of $C$ is valid.

\paragraph{Finishing the argument.}
For each unramified infinity type $\kappa$ of
\eqref{eq:rqclasses}, use $G_X^+$ as above. Its transform
is \eqref{eq:rqM} with the Gaussian multiplier and with
\[
                    {\cal B}^+(s,u,v)
                          =\prod_i B_i(s_i,r_i,(j_0)_i)
\]
in place of $\mathcal B$. This product satisfies
\eqref{eq:rqBdecay}. It is nonzero for some $u,v$ at any
given $s$ in the open strip, by taking both $r_i$ sufficiently
large: $\mathcal B^+(s,u,v)=\prod_i C_i(s_i,(j_0)_i)\,r_i^{1/2-s_i-(j_0)_i}(1+o(1))$
as $r_1,r_2\to\infty$, with $C_i(z,m)$ a nonzero multiple of
$\Gamma_\R(z+m+a_i)\Gamma_\R(z+m+b_i)$ by \eqref{eq:rqK}, as proved after
\eqref{eq:rqBdecay}. No second product is present, so no comparison of
two products and no restriction on $d$ is needed. If there is a pole, define $\beta$ as before and
use \eqref{eq:rqG} for $G_X^+$, which holds by the identical
contour shift.

In \eqref{eq:rqvarzero} the part with
$(2-\delta)X\le |v|\le CX$ is exponentially small by
\eqref{eq:rqvarmid}, \eqref{eq:rqtail} and
\eqref{eq:rqvarmargin}. The remaining tail is exponentially
small by \eqref{eq:rqvarfar} and the choice of $C$.
In the central part use \eqref{eq:rqvarmain}.
Exactly the estimate using \eqref{eq:rqflat} in the proof
of Theorem~\ref{thm:rq} therefore gives
\[
  \int_\R e^{itv}\sum_{j=0}^2\lambda_j G^+_{X-\log P_j}(v)\,dv
                  \ll e^{(2\beta-1-\eta_3)X}
\]
for some $\eta_3>0$ independent of $u$ and the class
representative, throughout a nonempty interval of $t$.
The three fixed shifts affect only the implied constants.
The corresponding transform in $X$ is \eqref{eq:rqdetect}
with $\mathcal B^+$ and the additional multiplier
\[
       \sum_{j=0}^2\lambda_j P_j^{1-2s}
                         =(1-p^{2e_0(1-s)})^2 .
\]
This multiplier is nonzero in the open strip. The same
continuation and Fourier uniqueness argument yields a
contradiction at any pole with real part sufficiently
close to $\beta$. Hence all the twists unramified at
finite places are entire, and Proposition~\ref{prop:twists}
gives the match.
\end{proof}

In particular the argument allows one to discard every
twist of any bounded finite conductor, and all frequencies
outside any chosen open interval as well. The size of the
permitted prime factors in \eqref{eq:rqsieve} depends on that
interval. The proof uses a positive bandwidth fixed before
the conductor tends to infinity.

\section{Shrinking intervals and poles at small height over a real quadratic field}\label{sec:rqshrink}
\sectionopening{In this section, we continue the real quadratic criteria of Section~\ref{sec:rqinterval}. We let a one-sided interval of frequencies shrink with the conductor (Theorem~\ref{thm:rqshrink}), narrow it further by estimates for exponential sums (Theorem~\ref{thm:rqexp}), and show that without a match many twists with frequencies in a fixed interval have a pole at small height, even after deleting a sparse set of them (Theorem~\ref{thm:rqsparse} and Corollary~\ref{cor:rqspdelete}).}
\subsection{A one-sided interval shrinking with the conductor}
\label{ssec:rqshrink}
\sectionopening{In this subsection, we let the interval shrink towards a prescribed $\tau_0$ from one side and keep a single sign $d$ throughout (Theorem~\ref{thm:rqshrink}).}

We now let the interval depend on the conductor. In this
version we put no restriction on the number of prime factors.
For $t\ge1$ write
\[
              \mathcal D(t)
                  =\sqrt{\frac{\log\log(10+t)}{\log(10+t)}} .
\]

\begin{theorem}\label{thm:rqshrink}
Keep $F,S,r$ and the exact $S$-parts of the real quadratic
criterion. Fix any sign $d\in\{0,1\}^2$, any $\tau_0\in\R$, any
$M>0$ and any finite set $Z\subset\R$. For a sufficiently
large fixed $C_*>0$, a cuspidal match is equivalent to
entireness for all unitary twists on this list with
$d(\chi)=d$, $N\mathfrak f_\chi>M$, $\tau(\chi)\notin Z$ and
\begin{equation}\label{eq:rqshrink}
       0<\tau(\chi)-\tau_0<C_*\,\mathcal D(N\mathfrak f_\chi).
\end{equation}
In particular any upper endpoint of the form
$\tau_0+(\log(10+N\mathfrak f_\chi))^{-a}$ for fixed
$0<a<1/2$ suffices, with the lower endpoint still excluded.
\end{theorem}

\begin{proof}
Necessity is clear from Proposition~\ref{prop:twists}.
For the last assertion increase the lower bound on
$N\mathfrak f_\chi$ in the first assertion. We prove
sufficiency. We can again use the Hecke quotient for
projective image $A_5$. Retain the notation of the preceding
proof, with $X\to+\infty$, but take
\begin{equation}\label{eq:rqshrparams}
 L=X^2/\log X,\qquad A=e^L,\qquad
 X/2\le Y\le 2X,\quad R=e^Y,\quad Q=AR,\quad D=A^2R .
\end{equation}
The estimates must now lose at most fixed powers of $X$,
since even an arbitrarily small fixed power of $A$ would
dominate $e^X$. We first give the refinements of the
lattice-sum estimates and then isolate a single pole.

\paragraph{The parameters and the test functions.}
In \eqref{eq:rqvarsum} omit the sieve weights, using
$w_{Y,a}=1$ on all the residue classes. Use any fixed
$\mathfrak a$ divisible by the primes in $S$, prime to
the auxiliary inert prime. In the weight replace
$e^{-(x-X)^2}$ by
\begin{equation}\label{eq:rqshrGauss}
       g_X(x)=
    \exp\left(-\frac{(x-X)^2}{4\lambda X}-2it_c(x-X)\right),
\end{equation}
where $\lambda>0$ is a sufficiently small fixed constant,
say $1/1000$, and $t_c$ is any fixed real number.
The three shifts in \eqref{eq:rqvarmain} are shifts of
the argument of the function being evaluated. Equivalently
shift the center in \eqref{eq:rqshrGauss} without changing
the variance. The partitions of unity in $x,\theta$ are
chosen below. Denote the new sum by $\mathcal H_X(v)$.

Write $S_0(t)=\sin(t)/t$ with $S_0(0)=1$. For a large
fixed $D_1$ put
\begin{equation}\label{eq:rqshrtest}
 \begin{aligned}
  n_1&=\lfloor D_1\log X\rfloor,\qquad n_2=\lfloor X\rfloor,
      & b_X&=2n_1/X+8n_2/L,\\
  T_X(v)&=e^{i(\tau_0+2b_X)v}
       S_0(v/X)^{2n_1} S_0(4v/L)^{2n_2}.
 \end{aligned}
\end{equation}
This test function has modulus at most one, tends pointwise to
$e^{i\tau_0 v}$ and has transform supported on
$[\tau_0+b_X,\tau_0+3b_X]$. At the evaluation points every
contributing character has
$\log N\mathfrak f_\chi\le 2L+O(X)$ by the congruence
stabilizer, since its conductor divides $(q)\mathfrak t$.
The function $\mathcal D$ is eventually decreasing and
$\mathcal D(e^{3L})\asymp(\log X)/X$. The displayed
support therefore lies in \eqref{eq:rqshrink} for large
enough $C_*$ depending on $D_1$. It misses the fixed
deletions for large $X$. The frequencies in a bounded
neighborhood of $\tau_0$ from conductors of bounded norm
form a finite set, by the circle argument already used.
This includes those of norm $\le M$. We conclude from
\eqref{eq:rqgap} and \eqref{eq:rqvarweyl} that
\begin{equation}\label{eq:rqshrzero}
                \int_\R T_X(v)\mathcal H_X(v)\,dv=0 .
\end{equation}

\paragraph{Divisor averages in thin rectangles.}
Let $\tau(\mathfrak l)$ count ideal divisors in this paragraph.
For each fixed positive integer $k$ and $H\ge2$,
\begin{equation}\label{eq:rqshrdiv}
         \sum_{N\mathfrak l\le H}
              \frac{\tau(\mathfrak l)^k}{N\mathfrak l}
                                  \ll_k(\log(3H))^{O_k(1)} .
\end{equation}
At a prime power of exponent $m$,
$(m+1)^k\le\binom{m+2^k-1}{m}$. This follows by induction
using $(1+1/(m+1))^k\le1+(2^k-1)/(m+1)$.
Sum the resulting bound by the coefficients of
$\zeta_F(s)^{2^k}$ at $s=1+1/\log H$, where
$\zeta_F(s)\le\zeta(s)^2\ll(\log(3H))^2$.
The change of weight loses at most a factor $e$.
Also $(Na)/\varphi(a)\ll (\log(3Na))^{O(1)}$.
Indeed for $u=1/\log(3Na)$ the ratio of the product of
$(1-1/N\pp)^{-1}$ over $\pp\mid a$ to that with exponent
$1+u$ is bounded by
$\exp(u\sum_{\pp\mid a}\log(N\pp)/(N\pp-1))\le e$.

Here is an additional consequence we will need. Consider an
axis-parallel rectangle of side product $H\ge2$ in the two
embeddings. Let $b\in\OO_F$ be fixed for the rectangle and
$\xi$ any unit. Over the integral points $x$ in this
rectangle for which $z'=bx-\xi^2$ is nonzero and
$|Nz'|\le H^{C_0}$ with $C_0$ fixed, one has
\begin{equation}\label{eq:rqshrbox}
           \sum_x\tau((z'))\ll_{C_0}
                    H(\log(3H))^{O_{C_0}(1)} .
\end{equation}
To prove this, remove first the prime factors of $(z')$
of norm above $\sqrt H$. There are at most $2C_0$ counting
multiplicities. Form batches of the remaining factors,
multiplying until the norm reaches $\sqrt H$, then starting
a new batch. Each batch has norm at most $H$ and there are
at most $2C_0+1$ batches including a possible final smaller
one. The divisor count is submultiplicative, so it is bounded
by a constant depending only on $C_0$ times
\[
       \sum_{\substack{\mathfrak l\mid(z')\\N\mathfrak l\le H}}
                      \tau(\mathfrak l)^{\lceil2C_0+1\rceil}.
\]
For any such divisor, $b$ is invertible modulo $\mathfrak l$
since $\xi$ is a unit. Thus the congruence forces one residue
of $x$. Norm spacing gives $O(1+H/N\mathfrak l)$ points in
that class even in an arbitrarily thin rectangle. Indeed,
the second-coordinate range times the first-coordinate
distance between two points is at least $N\mathfrak l$.
Now use \eqref{eq:rqshrdiv}. The estimate also holds for
$H$ in a fixed positive range below two, provided the norm
bound is replaced by a fixed constant.

\paragraph{Counting pairs with logarithmic losses.}
In \eqref{eq:rqvarC} we now have the estimate
\begin{equation}\label{eq:rqshrC}
             \ll X^{O(1)}D^{-2}D_0\sqrt{\mathcal E_{D_0}}
\end{equation}
on each shell with $D_0=R$ or $D$. Here and in the next
bounds the exponents of $X$ can be fixed independently
of $\kappa,u,t_c$. Indeed the outer loss is at most a
fixed power of $\log(3Na)$ as just shown. In the inner
Cauchy--Schwarz estimate let
$H_0\ge D_0$ and sum first on a box $|\gamma_i|\le H_0$.
The coefficients before the Bessel factors have the bound
$\tau((\gamma)\mathfrak b)/\sqrt{N((\gamma)\mathfrak b)}$.
Using now the bound
$t^{1/2}(1+|\log t|)(1+t)^{-m}$ for $R_i$ and the
required logarithmic derivatives, the square roots cancel
the norm denominator and leave the factor $D_0^{-1}$.
The logarithms are $O(\log(3H_0))$ on the box since
$|N\gamma|\gg1$. Any fixed ideal has
$O(\log(3H_0))$ generators for $(\gamma)\mathfrak b$
there by the unit lattice. Thus the sum of squared ideal
divisor counts on this box is
$O(H_0^2(\log(3H_0))^{O(1)})$ by \eqref{eq:rqshrdiv}
with $k=2$. Apply this to $H_0=2^jD_0$ on successive
dyadic shells. The arbitrary fixed powers of decay absorb
the factors $2^{2j}$ and $1/W(\gamma/D_0)\ll 2^{4j}$,
where $W$ is the weight in the proof of \eqref{eq:rqC}.
This proves \eqref{eq:rqshrC} by the same two scale
integrations, since $\log D\ll X^2$.

We claim the sharper version of \eqref{eq:rqvarcount}
\begin{equation}\label{eq:rqshrD}
 \mathcal E_D\ll X^{O(1)}D^2(1+R^2/V)
                           \qquad(R^{3/2}\le V\le A).
\end{equation}
The contribution with $\Delta=0$ has already been proved
with no divisor loss. That with $M'=0$ counts equal phase
points in the torus, so contributes $O(D^2)$ by bounded
multiplicity. Assume now $\Delta M'\ne0$. For each such
pair of algebraic integers the number of factorizations
in \eqref{eq:rqvarfactor} is
\[
           O\big((1+\log V)\tau((\Delta M'-\xi^2))\big)
\]
by the same unit bound, and
$|\!N(\Delta M'-\xi^2)|\ll V^2$.
Split $\Delta$ into the dyadic boxes used after
\eqref{eq:rqvarfactor}, writing
$|\Delta_1|\asymp P$, $|\Delta_2|\asymp T'$, and
$H=PT'\gg1$. There are $O(H)$ such $\Delta$ per box
and $O((1+\log V)^2)$ boxes. For each factorization there
are $O(A^2)$ choices of $a$ and, by the congruence in
that argument, $O(A^2/H)$ choices of $\tilde a$.

If $V\le R^{10}$, sum \eqref{eq:rqshrbox} in $M'$ for
each $\Delta$ with side product comparable to $R^2$.
If $V>R^{10}$ and $H\ge V^{1/2}$, sum it instead in
$\Delta$ for each $M'$. Both applications have an
absolute exponent $C_0$ since the factored element has
absolute norm $O(V^2)$. In each case the sum of divisor
counts on a box is $O(H R^2 X^{O(1)})$. The total number
of pairs on this box is therefore $O(A^4 R^2 X^{O(1)})$.

Suppose finally $V>R^{10}$ and $H<V^{1/2}$.
The first coordinate of
$\xi\tilde a=k_1'a-\Delta q$ now confines the first
coordinate of $\tilde a$ to an interval of length
$O(PAR/V)$ for fixed $a,k_1',\Delta$. Combining this
with the same congruence as before gives
\begin{equation}\label{eq:rqshrnarrow}
 \#\{\tilde a\}\ll 1+\frac{A^2}{H}\frac{RP}{V}
                    \ll\frac{A^2}{H}\frac{RP}{V}.
\end{equation}
In fact $T'\ll1/R$ and $V\le A$. Also $T'\gg R/V$
since $PT'\gg1$ and $P\ll V/R$. The second coordinates
of both factors in \eqref{eq:rqvarfactor} are
$O(RT'+V^{-1})=O(RT')$. Comparing the second coordinate
in the product then gives $|M'_2|\ll R^2 T'$.
Consequently there are $O(R^3T')$ nonzero choices for
$M'$. If the bounding box has side product less than a
sufficiently small constant, no nonzero integral point
is possible. Otherwise this follows from norm spacing.
The individual divisor bound
$\tau((\Delta M'-\xi^2))\ll V^{1/10}$ suffices here.
Relative to $A^4R^2$, the resulting count loses at most
a factor
\[
          O\left((1+\log V)
               \frac{RP}{V}\cdot RT'\cdot V^{1/10}\right)
                  \ll(1+\log V) R^2 H V^{-9/10}\ll1 .
\]
Summing over the boxes proves \eqref{eq:rqshrD}.

For the first product the pair bound in the proof of
\eqref{eq:rqvarmid} has no divisor loss, and above $V=A$
the spacing argument for the second product still applies.
For the first product at arbitrary $v$ its absolute sum
on a shell is $O(X^{O(1)}R)$. Indeed use the proof of
\eqref{eq:rqtriv} with the exponent $1/\log R$ in place
of $\epsilon$, contributing at most $\zeta_F(1+1/(2\log R))^2$
in the ideal series. The Bessel and unit estimates there
are uniform for $0<\epsilon\le1$.
Thus for the contribution $\mathcal H_{X,Y}$ of each shell
and any fixed $C_2>0$ we have
\begin{align}
 |\mathcal H_{X,Y}(v)|&\ll X^{O(1)}e^{2X}
                                         &&(v\in\R),\label{eq:rqshrfar}\\
 |\mathcal H_{X,Y}(v)|&\ll X^{O_{C_2}(1)}
       &&(2Y-C_2\log X\le |v|\le L).\label{eq:rqshrmid}
\end{align}
For the second line use $R^2/V\le X^{C_2}$ and
$V\ge R^{3/2}$ for large $X$.

\paragraph{Poisson summation of growing order.}
We prove that on each shell and for
$|v|\le2Y-C_2\log X$ one may pass to the continuous
terms as in \eqref{eq:rqvarmain} with error $O(e^{-L})$,
taking $C_2$ an absolute sufficiently large constant.
Because $D$ is now exponentially larger than any fixed
power of $R$, one must control the dependence on the
order of differentiation.

Use smooth partitions whose cutoffs have derivatives of
order $n$ bounded by $C^{n+1}(n!)^2$. For example convolve
the indicator of a fundamental interval with a compact
nonnegative bump of integral one, supported in a smaller
interval. The translates still sum to one and the support
can be centered as required. For the bump one can scale
a constant multiple of $\exp(-1/(1-t^2))$ on $|t|<1$,
extended by zero. At distance $h=1-|t|$ from an endpoint,
Cauchy's estimate on a complex disk of radius $h/10$
gives $n!(10/h)^n e^{-c/h}$. Indeed the real part of
$1/(1-z^2)$ is $\gg 1/h$ there, by the two simple
fractions with poles at the endpoints. Taking the supremum
gives the stated derivative bound, and the extension is
smooth since all derivatives tend to zero at both ends.

Use $q/a$ as the real coordinates on each residue class.
Let $F$ in the next estimate denote one of the two full
summands as a function of these coordinates, including
its shell and angular cutoffs, with the phase constant on
the class extracted separately for each coefficient.
For differentiation in either coordinate $l=1,2$ we have
\begin{equation}\label{eq:rqshrder}
 \|\partial_l^n F\|_1
       \le C^{n+1}(n!)^4 e^{C L}
                 \big(R^{-1}(1+r_l^{\mp1})\big)^n .
\end{equation}
The constant can depend on the fixed data including $t_c$.
To prove this, first normalize the coordinates by $R$, so
they range in a fixed compact set away from zero in each
sign quadrant. The logarithms defining $x-Y$ and $\theta$
are analytic on fixed neighborhoods there. Composition
of either cutoff with such a logarithm obeys the same
factorial-squared bound with changed constants. Indeed
in the Taylor expansion to order $n$ at a point, the
coefficient of degree $n$ in the $m$th power of the
logarithm increment is bounded by $C^{n+1}$ for $m\le n$
by Cauchy's formula on a fixed disk. Multiply by the
$m$th derivative of the cutoff divided by $m!$, sum up
to $n$ and multiply by $n!$. This proves the assertion
using finite Taylor formulas only.

For the remaining analytic factors vary just the normalized
coordinate $l$ in a complex disk of radius
$c_0/(1+r_l^{\mp1})$ with a sufficiently small fixed
$c_0>0$. On a real sign quadrant use the corresponding
signed analytic functions in place of absolute values.
The complex Bessel arguments stay within a fixed sector
$|\arg t|\le\pi/4$ and their moduli are comparable to the
original ones. The reciprocal phase in this coordinate has
absolute value at most $\exp(C c_0 |t|)$, where $t$ is its
Bessel argument, by the denominator in the disk radius.

This growth is absorbed by half the Bessel decay. The
constant phase involving $h/a$ has modulus one.
Also $|g_X(x)|\ll_{t_c,\lambda}1$ on these disks since
$\Im x$ is bounded. The ideal series argument for
\eqref{eq:rqder} with a fixed positive exponent now bounds
the sum of the absolute analytic factors on the disk by
$O(R^{-2}e^{C L})$, including $e^{-2x}$ and both choices
of scale $R,D$. This gives analytic continuation there by
normal convergence. Applying Cauchy's derivative bound,
using the product rule with the two cutoffs and restoring
the scale of the coordinates proves \eqref{eq:rqshrder}
after integration over area $O(R^2)$.

For each nonzero dual point choose the coordinate of largest
frequency relative to the corresponding derivative scale.
After $n=\lceil L\rceil$ integrations by parts and the same
balancing by units as in \eqref{eq:rqder}, the total error
is bounded by
\[
    C^{n+1}(n!)^4 e^{C L}
                (e^{|v|}/R^2)^{n/2}.
\]
Here the sum of the inverse $n$th powers of nonzero
balanced lattice lengths is at most $C^{n+1}$ for
$n\ge3$, by the positive shortest length and convergence
for $n=3$. In the given range the last factor is at most
$X^{-C_2 n/2}$. Since $\log n\le 2\log X$ for large $X$,
$C_2=100$ suffices. All residue classes and numerators
are averaged with their reciprocal counts. This proves
the stated $O(e^{-L})$ error, with a constant independent
of the shell and class.

The second continuous term still cancels exactly for
each shell by \eqref{eq:rqvarlocal}. For the first let
$\mathcal I_{X,Y}(v)$ denote the complete continuous
expression on that shell with the three dilations.
When $|v|\ge2Y-C_2\log X$, we need a bound on this
continuous expression as well as on the lattice sum. We have
\begin{equation}\label{eq:rqshrctail}
                   |\mathcal I_{X,Y}(v)|
                              \ll R^{3/2}e^{-|v|}.
\end{equation}
To see this, choose the coordinate $l$ in which
$r_l=u e^{-|v|}$, and use $x,\theta$ as variables
of integration. Differentiate along the logarithm of
$|z_l|$, keeping the other coordinate fixed. This is
a fixed linear combination of the two coordinate
derivatives. The derivative of the phase argument
has absolute value comparable to $e^{|v|}t_l$ for
$t_l=|\gamma_l|P_j r_l/R$.
Integrating by parts once introduces a factor $(e^{|v|}t_l)^{-1}$
besides derivatives of the smooth weight, the reciprocal
of the phase derivative, and the Bessel factor.
The first logarithmic derivatives of the weights contribute
bounded factors on the retained shells, using
$|x-X|=O(X)$ in \eqref{eq:rqshrGauss}. The logarithmic
derivative of the absolute phase derivative is one.
To sum the resulting estimates multiply and divide
the product of radial factors by $(t_1t_2)^{3/4}$ as
in \eqref{eq:rqtriv}. The extra $t_l^{-1}$ leaves
$t_l^{1/4}(1+|\log t_l|)$ at zero in that coordinate
after multiplication, still bounded. The other coordinate
alone suffices for the geometric sum over units. Division
contributes $O(R^{3/2}|N\gamma|^{-3/4})$ and the ideal series
converges at $5/4$. This proves \eqref{eq:rqshrctail}.

\paragraph{Passing from the lattice sums to a pole.}
On $2Y-C_2\log X\le|v|\le L$ we have $|v|\ge X/2$
eventually, so
$\sup |S_0(v/X)|\le\vartheta<1$ uniformly. Now take
$D_1$ large enough in \eqref{eq:rqshrtest} to dominate
the polynomial in \eqref{eq:rqshrmid}, the number of
shells and the length of this interval, giving total
integral $o(1)$ there. This choice does not depend on
$\kappa,u,t_c$. For $|v|\ge L$ the absolute integral of
$S_0(4v/L)^{2n_2}$ is $O(L4^{-2n_2})$, which dominates
the loss in \eqref{eq:rqshrfar}, since $2\log4>2$.
On the central part for each shell replace the sum by
$\mathcal I_{X,Y}$ using the $O(e^{-L})$ error. The omitted
tails of $\mathcal I_{X,Y}$ contribute $O(X^{C_2}e^{-Y/2})$
per shell by \eqref{eq:rqshrctail}. Finally recover the
whole Gaussian integral in $x$. The omitted shells for
the first product have absolute bound
\[
  \ll \sum_{Y<X/2\ {\rm or}\ Y>2X}
       \exp\left(\tfrac32Y-
              \frac{(|Y-X|-1)^2}{4\lambda X}\right)
                                      \ll e^{-c_3 X}
\]
with $c_3>0$, by \eqref{eq:rqtriv} on each shell with
exponent $1/2$, and the choice of $\lambda$.
This is uniform in $v$, and $\int|T_X|\ll L$.

Let $H_\kappa^+$ denote the first product contribution
to $H_\kappa$, including its signs, integral and sum.
We have proved from \eqref{eq:rqshrzero} that
\begin{equation}\label{eq:rqshrsmall}
 \int_\R T_X(v)\int_\R g_X(x)
             \sum_{j=0}^2\lambda_j
               H_\kappa^+(x-\log P_j;u,v)\,dx\,dv=o(1).
\end{equation}
Bilateral inversion as in \eqref{eq:rqG}, initially on the
line at two, writes the left side as
\begin{equation}\label{eq:rqshrres}
 \frac{\sqrt{4\pi\lambda X}}{2\sqrt{N\mathfrak b}}
  \int_{\Re s=2} e^{X\Psi(s)}
    (1-p^{2e_0(1-s)})^2
      D_{\mathfrak b,\kappa}(s) B_X(s,u)\,\frac{ds}{\pi i},
\end{equation}
where
\[
 \begin{aligned}
   \Psi(s)&=2s-1+\lambda(2s-1-2it_c)^2,\\
   B_X(s,u)&=\int_\R T_X(v)
                 \prod_i B_i(s_i,r_i,(j_0)_i)\,dv .
 \end{aligned}
\]
This follows by the Gaussian integral with center $X$ and
the same variance in all three dilations. Inversion and
interchange on this line are allowed by
\eqref{eq:rqBdecay} and the Gaussian decay in $\Im s$.
On compact subsets of $\Re s>0$ the functions $B_X$ converge
locally uniformly, with every fixed derivative in $s$, to
$B_\infty$ defined by replacing $T_X$ by $e^{i\tau_0 v}$.
Indeed use dominated convergence with \eqref{eq:rqBdecay},
then Cauchy's formula.

At each fixed $s$ in the open strip,
$B_\infty(s,u)$ is nonzero for some $u>0$. Indeed put
\[
       M_i(z)=\int_0^\infty B_i(s_i,r,(j_0)_i)r^z\,\frac{dr}{r}.
\]
By \eqref{eq:rqBest} these are absolutely convergent and
holomorphic for $-1/2<\Re z<\Re s-1/2$. Neither vanishes
identically by Mellin uniqueness, which is Fourier uniqueness
after taking the logarithm, since the large-$r$ leading
terms after \eqref{eq:rqBdecay} are nonzero. Changing variables
$r_1=u e^v$, $r_2=u e^{-v}$ gives
\[
    \int_0^\infty B_\infty(s,u)u^w\,\frac{du}{u}
       =\tfrac12 M_1((w+i\tau_0)/2) M_2((w-i\tau_0)/2)
                           \qquad(-1<\Re w<2\Re s-1).
\]
The change of variables is absolutely convergent there, and
the product cannot vanish identically on the strip.

Suppose there is a pole for this $\kappa$ and some class.
By \eqref{eq:rqclasses} and reflection we can choose a
$\mathfrak b$ with a pole of real part at least $1/2$,
choosing one strictly to the right if there is such a pole.
Take $t_c$ initially at its ordinate. For $s=\sigma+it$
we have
\[
       \Re\Psi(s)=2\sigma-1+
                 \lambda(2\sigma-1)^2-4\lambda(t-t_c)^2 .
\]
Choose horizontal edges sufficiently far above and below
$t_c$ and a left edge at $\sigma_*\in(1/4,1/2)$, avoiding
poles on all three segments up to the line at two.
On those segments $\Re\Psi$ is bounded above by a negative
constant, as it is on the exterior parts of the line at
two, where it also tends quadratically to $-\infty$.
These bounds persist for small perturbations of $t_c$.
The function $D_{\mathfrak b,\kappa}$ is bounded on the
three compact segments and on the right line by absolute
convergence there. The kernel bound \eqref{eq:rqBdecay}
allows exponential growth in $|t|$, uniformly in $X$,
so shifting this finite rectangle leaves only an exponentially
small error besides the residues.

There are finitely many enclosed poles. If the chosen one
is to the right of the critical line, perturb $t_c$ slightly
to make the maximum real rate $\Re\Psi(\rho)$ unique and
positive. Indeed equal rates at different ordinates exclude
only one $t_c$ per pair. At equal ordinates the rate is
strictly increasing in the real part. If all poles lie
on the critical line, retain the original center, giving
a unique maximum of zero. Write $\rho$ for the maximizing
pole, of order $m$, and choose $u$ with
$B_\infty(\rho,u)\ne0$ as above.

At $\rho$, the derivative
$\Psi'(\rho)=2+4\lambda(2\rho-1-2it_c)$ and the dilation
multiplier are nonzero. In the residue of \eqref{eq:rqshrres}
the term with $m-1$ differentiations of the exponential
therefore gives a nonzero leading coefficient. More precisely,
if $a_{-m}$ is the leading Laurent coefficient of
$D_{\mathfrak b,\kappa}$ there, the residue contribution
including the outside factors is
\[
 \frac{\sqrt{4\pi\lambda}}{\sqrt{N\mathfrak b}}\,
   X^{m-1/2}e^{X\Psi(\rho)}
   \left(
    \frac{a_{-m}\Psi'(\rho)^{m-1}}{(m-1)!}
       (1-p^{2e_0(1-\rho)})^2 B_\infty(\rho,u)+o(1)\right).
\]
All terms with a lower power of $X$ have bounded remaining
factors by the local derivative convergence. Every other
pole has a strictly smaller exponential rate, hence gives
a negligible contribution. This contradicts
\eqref{eq:rqshrsmall} even when the largest rate is zero.
As in Theorem~\ref{thm:rqvary}, the absence of poles for
all these $\kappa$ proves the match.
\end{proof}

\subsection{A narrower interval by exponential sums}
\label{ssec:rqexp}
\sectionopening{In this subsection, we improve the width in Theorem~\ref{thm:rqshrink} by estimating exponential sums. The resulting exponent in Theorem~\ref{thm:rqexp} is $3/5$.}

The estimate \eqref{eq:rqshrD} only has to cover
$V\le A$ in Theorem~\ref{thm:rqshrink}. Increasing
the range beyond $A$ permits a shorter frequency
interval. The argument here uses estimates for
polynomials of growing degree.

\begin{theorem}\label{thm:rqexp}
The assertion of Theorem~\ref{thm:rqshrink} holds with
\[
       \mathcal D_1(t)=
          \left(\frac{\log\log(10+t)}{\log(10+t)}\right)^{3/5}
\]
in place of $\mathcal D(t)$, with a possibly different
constant $C_*$. The assertion about the simpler upper
endpoint holds for every $0<a<3/5$.
\end{theorem}

\begin{proof}
Change the scales of \eqref{eq:rqshrparams} to
\begin{equation}\label{eq:rqexpscales}
     L=10^6 X^{5/3}(\log X)^{-2/3},\qquad
     J=X^2/\log X,\qquad A=e^L .
\end{equation}
Keep $R,Q,D$ as before and change $L$ to $J$ only
in the sinc factor and bandwidth in
\eqref{eq:rqshrtest}. The support has width
$O((\log X)/X)$ at a positive displacement of this
order, and $\mathcal D_1(e^{3L})\asymp(\log X)/X$.
Since the log conductor still does not exceed $3L$
at our evaluation points, the vanishing \eqref{eq:rqshrzero}
follows from the present hypothesis in exactly the
same way.

The divisor estimates and \eqref{eq:rqshrC} use
$\log D=O(X^2)$ and still hold, as does
\eqref{eq:rqshrD} through $V=A$. The new point is to
prove
\begin{equation}\label{eq:rqexpgoal}
        R D^{-2}\sqrt{\mathcal E_R}
               +D^{-1}\sqrt{\mathcal E_D}\ll X^{O(1)}
                   \qquad (A<V=e^{|v|}\le e^J).
\end{equation}
This extends \eqref{eq:rqshrmid} to $|v|\le J$.
We first reduce \eqref{eq:rqexpgoal} to cancellation
on ordinary integer intervals.

\paragraph{A positive trigonometric majorant.}
Write $e(t)=e^{2\pi it}$. For either lattice
$\Lambda=\OO_F$ or $\mathfrak t$, the number of translates
of $z\in\R^2$ by $\Lambda$ in a box
$|z_i|\le C_3/R$ centered at zero is majorized by
\[
        K_\Lambda(z)=C_4\sum_{b\in\Lambda}
                       \prod_{i=1}^2 S_0(cR(z_i+b_i))^2 .
\]
Here choose $c>0$ so small that $cC_3\le1$ and then
$C_4$ sufficiently large. By the periodization argument
for \eqref{eq:rqC}, its Fourier expansion has
$O(R^2)$ terms $e(\operatorname{Tr}(hz))$ with
$h\in\Lambda^*$ and $|h_i|\ll R$, each coefficient
$O(R^{-2})$ by scaling. For a nonzero such $h$,
both $|h_i|\gg R^{-1}$ by the norm bound. The trace
in this expansion denotes the real coordinate pairing.

\paragraph{The inverse phases.}
Keep $M=M'$ of \eqref{eq:rqvarbox}, so $|M_i|\ll R$.
The case $M=0$ contributes $O(D^2)$ by bounded multiplicity.
For $M\ne0$, reduction of its defining equation modulo
$q$ and $\tilde q$ respectively gives, since
$ad'\equiv1\bmod q$ and $\tilde a\tilde d'\equiv1\bmod\tilde q$,
\[
       Ma=\xi\tilde q+bq,\qquad
       M\tilde a=-\xi q+\tilde b\tilde q
                  \qquad(b,\tilde b\in\OO_F).
\]
Thus modulo $M$ the possible $b,\tilde b$ satisfy
\[
       bq\equiv-\xi\tilde q,\qquad
       \tilde b\tilde q\equiv\xi q .
\]
The numbers of allowed classes are at most
$N((q)+(M))$ and $N((\tilde q)+(M))$, respectively,
by the kernel sizes of multiplication on $\OO_F/(M)$.
For each pair of classes with any fixed representatives
the numerator count is bounded by
\begin{equation}\label{eq:rqexpkernel}
 K_{\OO_F}\left(\frac bM+\frac{\xi\tilde q}{Mq}\right)
 K_{\OO_F}\left(\frac{\tilde b}M-\frac{\xi q}{M\tilde q}\right).
\end{equation}
Indeed changing the representatives by multiples of $M$
translates the two ratios $a/q,\tilde a/\tilde q$ by
arbitrary algebraic integers, while each original ratio
has coordinates $O(1/R)$. This bound only uses necessary
conditions for a pair, so the two denominators can now be
summed over full fixed sign rectangles
$|q_i|,|\tilde q_i|\asymp Q$, dropping all other restrictions
before expanding the nonnegative product.

For fixed $M$ the zero Fourier term in both factors
contributes in total
\[
      \ll R^{-4}\left(\sum_{q}N((q)+(M))\right)^2
      \ll R^{-4}Q^4 d_F((M))^2 ,
\]
where $d_F$ counts ideal divisors. To see the last
inequality, sum $N\mathfrak l$ over the common divisors
$\mathfrak l$ with $\mathfrak l\mid(M)$ and
$q\in\mathfrak l$, using
$O(Q^2/N\mathfrak l)$ points in the box by norm spacing,
since $N\mathfrak l\ll R^2$. The sum of $d_F((M))^2$
over the indicated nonzero $M$ is $O(R^2 X^{O(1)})$
by \eqref{eq:rqshrdiv} and the $O(1+\log R)$ bound
for generators per ideal. Consequently the total
zero term is $O(D^2 X^{O(1)})$.

For a pair of frequencies $(h,\tilde h)\ne(0,0)$
take $h\ne0$, interchanging the two denominators and
changing signs if necessary. Outside a constant depending
on the two denominator residue classes, the phase is
\begin{equation}\label{eq:rqexpphase}
    f=\operatorname{Tr}\left(\frac{\xi}{M}
               \left(h\frac{\tilde q}{q}
                       -\tilde h\frac q{\tilde q}\right)\right).
\end{equation}
Fix $\tilde q$ and set $m=|NM|$, $N_0=Q/m$.
Using an integral basis $1,\omega_0$ write
$q=q_0+mn$ along lines with $n\in\Z$, by fixing
the second coefficient and the first modulo $m$.
There are $O(Qm)$ such lines, on each of which
the box gives intervals of length $O(N_0)$.
Since $m\in(M)$, the allowed residue classes for
$b,\tilde b$ are fixed on each line. We will prove
that on any such interval $\mathcal J$,
\begin{equation}\label{eq:rqexpline}
          \left|\sum_{n\in\mathcal J}e(f(n))\right|
                           \ll N_0e^{-100X} .
\end{equation}

Assuming \eqref{eq:rqexpline}, the total of the
nonzero Fourier terms in absolute value after the line
sums is bounded by
\[
 \ll R^2\cdot R^{-4}\cdot R^4\cdot R^4\cdot
      Q^2\cdot (Qm)N_0 e^{-100X}
     \ll D^2 e^{-84X}.
\]
The factors count $M$, bound Fourier coefficients,
count frequencies, bound class pairs by $m^2\ll R^4$,
count $\tilde q$ and sum the line estimates, respectively.
Here $mN_0=Q$ for every $M$ and $R\le e^{2X}$.
This proves the required estimate for $\mathcal E_D$.

\paragraph{The first phases.}
For a prescribed point modulo $\mathfrak t$ and a fixed
numerator $a$, apply $K_{\mathfrak t}$ to count the
denominators for which $\xi a/q$ is within $O(1/R)$
of this point. Again use full sign rectangles.
The zero frequency contributes $O(Q^2/R^2)$. For the rest
we will use \eqref{eq:rqexpline} with $m=1$ and
\begin{equation}\label{eq:rqexpfirst}
             f=\operatorname{Tr}(\xi ha/q),\qquad h\ne0.
\end{equation}
This contributes $O(Q^2e^{-100X})$ since the absolute Fourier
coefficients sum to $O(1)$. There are $O(A^2)$ choices
of $a$ and $O(D^2)$ original points. Hence
$\mathcal E_R\ll D^4/R^2$, giving the rest of
\eqref{eq:rqexpgoal}.

\paragraph{The line estimate.}
We prove \eqref{eq:rqexpline} in the two cases
\eqref{eq:rqexpphase} and \eqref{eq:rqexpfirst}. Write
\[
    P=N_0^{1/2000},\qquad r_*=\frac{\log V}{\log P},
       \qquad d_*=\lceil 2r_*+4\rceil,\qquad
    W_0=\lfloor P^{1/4}\rfloor,\qquad a_*=\lfloor N_0/P\rfloor .
\]
We have $\log N_0=L+O(X)$ uniformly, and for large $X$
\[
       r_*\ge1000,\qquad d_*=O(1+J/L),\qquad
                          X+d_*\log d_*=o(\log P).
\]
Translate the summation interval by $a_*xy$ for
$1\le x,y\le W_0$ and average. Each translation changes
the sum by at most $2a_*W_0^2\le2N_0P^{-1/2}$ from
the endpoints, even for shorter intervals. This is the
shift estimate of \cite[Lemma 2.4, p.~6]{MeSh}.
All shifted arguments remain in slightly larger rectangles
away from the coordinate axes since $ma_*W_0^2\le QP^{-1/2}$.

For a fixed $n$ of the original interval expand
$f(n+a_*xy)$ in powers of $xy$ through degree $d_*$.
Assume as before that $\xi_1\asymp V$ by ordering the
embeddings. Apart from affine terms only the two reciprocals
of the embeddings of $q$ occur. Thus for $2\le j\le d_*$
the coefficient is
\[
    \alpha_j=\sum_{i=1}^2 C_i(-ma_*/q_i)^j,\qquad
     C_i=\frac{\xi_i h_i\tilde q_i}{M_i q_i}
          \quad\text{or}\quad
     C_i=\frac{\xi_i h_i a_i}{q_i},
\]
respectively, with $q=q_0+mn$. Here $a_i$ denotes the
embedded numerator in the second formula. The bounds on
$h_i,M_i$ give
\[
  VR^{-2}\ll |C_1|\ll VR^2,\quad
  |C_2|\ll V^{-1}R^2,\quad |ma_*/q_i|\asymp P^{-1}.
\]

In particular the relative contribution of the second
embedding is $O(V^{-2}R^4\exp(O(d_*)))=o(1)$, so
\[
             |\alpha_j|=P^{r_*-j+o(1)}
                          \qquad (2\le j\le d_*)
\]
uniformly. The geometric remainders are
$O(VR^2(CP^{-1/2})^{d_*+1})=O(P^{-2})$ by the choice
of $d_*$. Hence it suffices to bound the double sum with
phase $\sum_{j=1}^{d_*}\alpha_j(xy)^j$, ignoring the
constant term.

Use the explicit form of Ford's mean-value bound and
Korobov's double-sum inequality in
\cite[Lemmas 2.2--2.3, p.~5]{MeSh}. We give the complete
substitution, since a constant depending arbitrarily
on the degree would be insufficient. For each $j$ choose
a reduced rational $p_j/q_j$ within $q_j^{-2}$ of
$\alpha_j$. Write $q_{\max}=\max q_j$ and $S$ for the
double sum over $1\le x,y\le W_0$. In the notation of
those lemmas take $n=d_*\ge129$ and $M=W_0$. The number
of pairs of $k$-tuples from $[1,W_0]$ with the first
$d_*$ sums of powers equal is at most
$d_*^{3d_*^3}W_0^{2k-0.499d_*^2}$ for some integer
$2d_*^2\le k\le4d_*^2$. Inserting this into the double-sum
inequality and dividing each factor in its product by
$W_0^j$ gives
\begin{align}
 \left(\frac{|S|}{W_0^2}\right)^{2k^2}
   &\le (64 k^2\log(3q_{\max}))^{d_*/2}
       d_*^{3d_*^3} W_0^{0.001d_*^2+d_*/2}
         \notag\\
   &\hspace{8mm}\cdot
       \prod_{j=1}^{d_*}
        \min\big\{1,W_0^{-j}\sqrt{q_j}+q_j^{-1/2}\big\}.
                          \label{eq:rqexpdouble}
\end{align}

For $1.2r_*\le j\le1.5r_*$ take
$q_j=\lfloor1/|\alpha_j|\rfloor$ and
$p_j=\sgn(\alpha_j)$. This gives the required error since
$1/(q_j+1)<|\alpha_j|\le1/q_j$. For the other indices
take a nearest integer with denominator one. On each
chosen index the factor in \eqref{eq:rqexpdouble} is
bounded by
\[
       P^{j/4-r_*/2+o(1)}
                  +P^{-(j-r_*)/2+o(1)}
                               \le P^{-0.09r_*}.
\]
The floor in $W_0$ causes only a factor
$\exp(O(d_*P^{-1/4}))$. There are at least
$0.29r_*$ chosen indices. The first two factors on
the right of \eqref{eq:rqexpdouble} together are
$P^{o(r_*^2)}$, using $d_*\log d_*=o(\log P)$ and
$\log q_{\max}=O(r_*\log P)$. The power of $W_0$ is
at most $P^{0.002r_*^2}$ since $d_*\le2r_*+5$.
Thus \eqref{eq:rqexpdouble} is at most $P^{-0.02r_*^2}$.
Because $2k^2\le32d_*^4\le520r_*^4$, we obtain
\[
     |S|/W_0^2\le P^{-10^{-5}/r_*^2},\qquad
     10^{-5}\frac{\log P}{r_*^2}
       \ge10^{-5}\frac{(L/2100)^3}{J^2}>1000X .
\]
Here the last inequality uses \eqref{eq:rqexpscales}
and the first lower bound uses $\log V\le J$.
Summing the normalized estimate over $O(N_0)$ values
of $n$, and adding both the shift and Taylor errors,
proves \eqref{eq:rqexpline}.

\paragraph{Completion of the argument.}
Now \eqref{eq:rqexpgoal} and \eqref{eq:rqshrC} give
\eqref{eq:rqshrmid} with endpoint $J$. The Poisson
estimate uses $n=\lceil L\rceil$ and $\log n\le2\log X$
as before, with error $O(e^{-L})$. Throughout the
enlarged middle interval the first sinc power again
gives an arbitrary polynomial saving for sufficiently
large fixed $D_1$, since the length is only $O(X^2)$.
For $|v|\ge J$ the absolute integral of the second
sinc power is $O(J4^{-2\lfloor X\rfloor})$,
which absorbs \eqref{eq:rqshrfar}. The continuous tail
estimate \eqref{eq:rqshrctail} is unchanged, and the
absolute integral of our test function is $O(J)$. Therefore
\eqref{eq:rqshrsmall} follows with this test function.
Its pointwise limit is still $e^{i\tau_0v}$. The
nonvanishing Mellin transform and isolated-pole
argument from \eqref{eq:rqshrres} apply without change.
This proves the theorem.
\end{proof}

\subsection{Many twists with poles at small height}
\label{ssec:rqsparse}
\sectionopening{In this subsection, we assume there is no match and count distinct normalized twists with poles at small height. Theorem~\ref{thm:rqsparse} gives a lower bound of $H^2/(\log H)^C$.}

There is also a quantitative conclusion in a fixed interval.
We count twists up to imaginary norm powers by taking the
unique representative with $t_1+t_2=0$, called normalized
here. Write
\[
       n(\chi)=N\big(\mathfrak f_\chi/(\mathfrak f_\chi)_S\big).
\]
Height always refers to the completed function of the
normalized character. In particular the height restriction
below has content even though our underlying converse
theorem allows all norm powers.

\begin{theorem}\label{thm:rqsparse}
Use the field, representation, $S$ and list of conductor
parts of Theorem~\ref{thm:rq}. Fix any sign $d$, a nonempty
bounded open interval $I$ and a finite set of deleted
frequencies $Z$. Suppose $r$ has no cuspidal match.
There is a constant $C>0$ such that, for every sufficiently
large $H$, at least $H^2/(\log H)^C$ distinct normalized
unitary Hecke characters with
\begin{equation}\label{eq:rqspcond}
 \begin{gathered}
 d(\chi)=d,\qquad\tau(\chi)\in I\setminus Z,\qquad
 (\mathfrak f_\chi)_S\in\{\mathfrak t\},\\
               H/(\log H)^C\le n(\chi)\le H
 \end{gathered}
\end{equation}
have a pole of $\Lambda_F(s,r,\chi)$ at some point of
\begin{equation}\label{eq:rqspheight}
    \tfrac12\le\Re s<1,\qquad |\Im s|\le C\log\log H .
\end{equation}
Conversely if $r$ has a match there are no such poles.
\end{theorem}

In particular even $O_\epsilon(H^{2-\epsilon})$
exceptions to holomorphy in this rectangle for some fixed
$\epsilon>0$ would suffice along an unbounded sequence of
$H$, provided $C$ is large enough. We prove this without
estimating the sizes of individual residues of the
ramified twists.

\begin{proof}
The last assertion follows from Proposition~\ref{prop:twists}.
Suppose the match fails. As before one can assume projective
image $A_5$. By the same proposition with $D=1$, an unramified
finite part occurs in a twist with a pole. Normalize the
twist. Its poles are in the open critical strip by
\eqref{eq:inductionanalytic}, nonvanishing on the right
boundary and the functional equation. Reflection about the
critical line preserves the poles of this same twist by
unitarity. By \eqref{eq:rqclasses} fix $\kappa$ and
$\mathfrak b=\mathfrak t\mathfrak d$ for which
$D_{\mathfrak b,\kappa}$ has a pole of real part at least
$1/2$. As in the proof of Theorem~\ref{thm:rqshrink}, choose
one to the right if possible.

\paragraph{The weighted lattice sum.}
Keep the auxiliary data $\mathfrak a,p,e_0,P_j,\lambda_j$ of
\eqref{eq:rqvarsum}, with $\mathfrak a$ supported on $S$.
Put $\mathfrak g=p\mathfrak t\mathfrak a$. For a nonzero
ideal $\mathfrak c$ denote by $\eta_{\mathfrak c}$ the
totally positive unit congruent to one modulo $\mathfrak c$
whose first logarithm $P_{\mathfrak c}$ is the positive
generator of the corresponding logarithm lattice. Fix
$t_*\in I$ and $b_*>0$ so that
\begin{equation}\label{eq:rqspband}
 [t_*-2b_*,t_*+2b_*]\subset I\setminus
         \big(Z\cup(2\pi/P_{\mathfrak g})\Z\big).
\end{equation}
Use the parameters
\begin{equation}\label{eq:rqspdata}
 \begin{gathered}
   L=\log H,\qquad X=J\log L,\qquad A=H^{1/2}e^{-3X},\\
   X/2\le Y\le2X,\qquad R=e^Y,\quad Q=AR,\quad D=A^2R ,
 \end{gathered}
\end{equation}
where $J$ will be sufficiently large and fixed. In particular
$Q^2\le H e^{-2X}$, so $|Nq|\le H$ on the support for
large $H$.

Use \eqref{eq:rqvarsum} with the replacements in
\eqref{eq:rqshrGauss}, the same smooth partitions as in
\eqref{eq:rqshrder} and no sieve weights. In addition take
a smooth nonnegative weight $\psi(a_0/A)$, where $\psi$
is nonzero and compactly supported in $(1,2)^2$ and the
argument is in the two embeddings. Normalize by its exact
sum $M_X$ over $a_0\in1+\mathfrak g$. This is comparable
to $A^2$, by using a rectangle of strict positivity for
the lower bound. Write $\mathcal H_X(u,v)$ for this version
of the sum. The exact cancellation of the second continuous
term holds for each $a_0$ and is unchanged by this weight.

Use
\[
 T_X(v)=e^{it_*v}S_0(v/X)^{2\lfloor b_* X\rfloor},
 \qquad
 w(y)=\frac1{2\pi}\int_\R
             \exp\big(-\cosh(\gamma t)\big)e^{ity}\,dt ,
\]
where $S_0$ is the sinc of \eqref{eq:rqshrtest} and
$\gamma>0$ here is a small constant. The transform
$\widehat T_X$ is supported in \eqref{eq:rqspband} and
$\|T_X\|_1\ll X$. Given any fixed $d_0>0$ we can take
$\gamma$ small enough that
\begin{equation}\label{eq:rqspw}
 \begin{aligned}
  |w(y)|&\ll e^{-d_0|y|},\\
  \widehat w(t)&=\exp\big(-\cosh(\gamma t)\big),\\
  |\widehat w(t)|&\le
    \exp\big(-c\exp(\gamma|\Re t|)\big)
                                   &&(|\Im t|\le4).
 \end{aligned}
\end{equation}
Indeed shift the line in the integral by
$i d_0\sgn(y)$ with $\gamma(d_0+5)<\pi/2$, using
$\Re\cosh(\gamma t)=
\cosh(\gamma\Re t)\cos(\gamma\Im t)$.
Fourier inversion and continuation give the second
identity on $|\Im t|<d_0$. We will take $d_0>5$.
The transform has no zeros there.

\paragraph{A lower bound independent of ramified residues.}
For suitable fixed $u>0,t_c$ the lattice sum satisfies
\begin{equation}\label{eq:rqspmain}
 \left|\mathcal A_H\right|\gg\sqrt X,\qquad
 \mathcal A_H=
     \int_\R w(y)\int_\R T_X(v)
                         \mathcal H_X(ue^y,v)\,dv\,dy .
\end{equation}
We give details of the uniform estimates because now
$\log A$ grows exponentially in $X/J$. In
\eqref{eq:rqshrC}, \eqref{eq:rqshrD} and
\eqref{eq:rqshrfar} the factors $X^{O(1)}$ can be
replaced by $L^{C_1}e^{C_1|y|}$ for some fixed $C_1$.
For \eqref{eq:rqshrD} only the middle range
$R^{3/2}\le V=e^{|v|}\le e^{C_0X}$ is needed, where
$C_0$ is fixed, so $V\le A$ for large $H$. The counting
arguments use only powers of $1+\log V+\log D$ there.
For the analytic estimates, after balancing by a unit,
the change in each Bessel argument is multiplication
by $e^{\pm y}$. For every fixed $m$ the majorant
$t^{1/2}(1+|\log t|)(1+t)^{-m}$ changes by at most
a factor $O_m(e^{(m+2)|y|})$. This applies also to all
needed logarithmic derivatives. Thus the proof of
\eqref{eq:rqshrC} works unchanged except for these factors
and $\log(3D)\ll L$. The absolute estimate for the first
product in \eqref{eq:rqshrfar} also allows this extra
factor, by the same Bessel majorant or the proof of
\eqref{eq:rqtriv}. None of the exponents used here depends
on $J$.

In particular the bound for a shell on all of $\R$
is $O(L^{C_1}e^{C_1|y|}e^{2X})$. On
$(2-\delta)Y\le|v|\le C_0 X$, $0<\delta<1/4$, we get
\[
        \ll L^{C_1}e^{C_1|y|}
                        (1+R^2/V)^{1/2}
        \ll L^{C_1}e^{C_1|y|}e^{\delta X}
\]
by the two pair counts. Take $C_0$ sufficiently large
that the integral of $|T_X|$ over $|v|\ge C_0X$ is
$O(e^{-5X})$, using $|S_0(t)|\le1/|t|$. On the middle
range $|v|\ge X/2$ the bound
$\sup_{|t|\ge1/2}|S_0(t)|<1$ gives $|T_X(v)|\ll e^{-c_*X}$
for some $c_*>0$. Fix $\delta<c_*/2$. Take $d_0$ so large
that $d_0>C_1+100/\delta$, increasing it also for the
fixed derivative estimates below. The parts with
$|y|>\delta X/16$ can now be dropped even with the
all-$v$ bound. Since $L^{C_1}=e^{C_1X/J}$, taking $J$
large makes the combined errors $o(1)$ after summing
over the $O(X)$ shells.

On $|v|\le(2-\delta)Y$, $|y|\le\delta X/16$ we use
\eqref{eq:rqshrder} with $n=\lceil L\rceil$. Here the
absolute prefactor besides $C^{n+1}(n!)^4$ is
$O(e^{C L})$, as $\log D+|y|\ll L$. The product of
the two derivative scales is at most
\[
    C_u R^{-2} e^{|v|+2|y|}
                         \ll_u e^{-3\delta X/8}.
\]
Thus the bound for nonzero frequencies is at most
$C^{n+1}(n!)^4 e^{C L} e^{-3\delta X n/16}$,
which is $O(e^{-L})$ for sufficiently large $J$ by
$\log n=\log L+o(1)$.

Recover the continuous first product on all $v$ using
\eqref{eq:rqshrctail} with the extra factor $e^{C_1|y|}$,
increasing $C_1,d_0$ if necessary. Indeed the inverse
phase derivative there contributes at most the additional factor
$e^{|y|}$ and the same Bessel estimates apply. The omitted
tail in $v$ thus contributes $O(R^{-1/2+\delta}e^{C_1|y|})$.
To restore the deleted $y$ range use the absolute
bound $O(R^{3/2}e^{C_1|y|})$ for a continuous shell.
The same bound times the Gaussian supremum restores
the shells omitted in $x$, exactly as before
\eqref{eq:rqshrsmall}. The integrals of all these
errors are $o(1)$.

It follows that $\mathcal A_H$ equals
\eqref{eq:rqshrres} up to $o(1)$, with $B_X(s,u)$ there
formed from our present $T_X$ and replaced by
\[
               \int_\R w(y)B_X(s,ue^y)\,dy .
\]
On $1/4\le\Re s\le2$ the first product alone in
\eqref{eq:rqBdecay} satisfies that estimate with a
factor $O(e^{C|y|})$ by \eqref{eq:rqBest}. This justifies
inversion and the same local convergence including
derivatives, since $T_X(v)\to e^{it_*v}$ pointwise.
At any $s$ in the open critical strip with $\Re s\ge1/2$
the Mellin transform in $u$ of the limiting kernel is
\[
  \tfrac12\widehat w(-iz)
              M_1((z+it_*)/2)M_2((z-it_*)/2)
               \qquad(-1<\Re z<2\Re s-1),
\]
by the absolutely convergent calculation after
\eqref{eq:rqshrres}. The extra factor has no zeros.
Choose $t_c$ to isolate a unique pole of maximal real
exponential rate $\ge0$ as in that calculation, and
$u$ making the limiting kernel nonzero there. The same
rectangle shift and leading derivative term give
\eqref{eq:rqspmain}, including for a simple pole of
real part $1/2$.

\paragraph{The character components at each denominator.}
Fix a shell and $q$ in its range. Write
$\mathcal U_q=(\OO_F/(q))^\times$ and
$P=P_{\mathfrak t}$. For $l\in\mathcal U_q$ take a finite
unit lifting $l$ at the primes of $(q)$ and equal to one
elsewhere. For $\rho=(\rho_1,\rho_2)$ positive let
$F_q(l,v;\rho)$ be $U_{g_q}-V_{g_q}$ at this finite
coordinate and real coordinates
$(\rho_1e^v/R,\rho_2e^{-v}/R)$, with $g_q$ as in
\eqref{eq:rqfreq}. The function is independent of the
lift and is unchanged under
\[
               (l,v)\longmapsto(\eta_{\mathfrak t}l,v+P).
\]
In fact on the norm-one idele class group modulo the
finite units congruent to one modulo $(q)\mathfrak t$
the image of $\mathcal U_q\times\R$ has precisely this
cyclic relation. A principal relation must be a totally
positive unit congruent to one modulo $\mathfrak t$.
The index is at most $4h_F\varphi(\mathfrak t)$ by
separating the ideal class, signs and remaining finite
units, where $h_F$ is the class number and $\varphi$
on ideals counts invertible residues.

Take characters $\lambda$ of $\mathcal U_q$ and
$\tau\in\operatorname{supp}\widehat T_X$ with
$\lambda(\eta_{\mathfrak t})e^{i\tau P}=1$. There are
$O(1)$ choices of $\tau$ for each $\lambda$. Put
\begin{equation}\label{eq:rqspcoeff}
  C_{q,\lambda,\tau}(\rho)
   =\frac1{P\varphi(q)}\sum_{l\in\mathcal U_q}\lambda(l)
     \int_0^P e^{i\tau v}
        \int_\R w(y)F_q(l,v;e^y\rho)\,dy\,dv .
\end{equation}
The dependence on the shell is understood. For $a=P_j a_0$
coprime to $q$ and $\rho_i=Ru|a_i/q_i|$ we have
\begin{equation}\label{eq:rqspsynth}
 \int_\R w(y)\int_\R T_X(v)H_{a,q}(ue^y,v)\,dv\,dy
   =\sum_{\lambda,\tau}\overline{\lambda(a)}
             \widehat T_X(\tau) C_{q,\lambda,\tau}(\rho).
\end{equation}
Indeed if $l=a\bmod q$ and $\tilde l$ denotes the lift,
then $a(\tilde l)g_q$ and $n(-a/q)a(b_f)$ differ on the
right by a matrix with diagonal $\tilde l,1$ and
upper-right entry $(a-\tilde l)/(qb_f)$, integral also
at $S$ by $a\equiv1\bmod\mathfrak t$. It fixes the finite
vector by the same stabilizer calculation as in
\eqref{eq:rqvarweyl}. This gives the claimed formula.
For each $\lambda$, the finite Fourier coefficient in
$l$ becomes periodic with period $P$ on multiplication
by $e^{i\tau v}$ for any one frequency in its full
arithmetic progression. Periodizing the test function as for
\eqref{eq:rqgap} now gives \eqref{eq:rqspsynth}.
The convergence needed here follows also from the
Bessel bounds below on $0\le v\le P$ and periodicity
up to a permutation of $l$.

\paragraph{Removing characters with no low poles.}
As after \eqref{eq:rqfreq}, extend the character
$\lambda(l)e^{i\tau v}$ to the whole norm-one quotient
and then trivially on the norm splitting. There are at
most $4h_F\varphi(\mathfrak t)$ extensions. The conductor
away from $S$ of each is the conductor $\mathfrak f$
of $\lambda$, and its frequency is $\tau$. Call a triple
$(q,\lambda,\tau)$ exceptional on this shell if some
extension has sign $d$, exact $S$-part $\mathfrak t$,
and a pole as in \eqref{eq:rqspheight} with $C=C_2$,
where $C_2$ is sufficiently large and fixed. We claim
\begin{equation}\label{eq:rqspnegligible}
  |C_{q,\lambda,\tau}(\rho)|\ll H^{-20}
              \quad\text{for every other triple},
\end{equation}
uniformly on the fixed compact positive scale rectangle
needed for \eqref{eq:rqspsynth}.

Indeed, by orthogonality on the component quotient
\eqref{eq:rqspcoeff} is the sum of the full projections
with probability measure on norm slices, up to phases
from translating the slice. For this assertion translate
the entire function by the base point
$(1_f,\rho_1/R,\rho_2/R)$ and apply character orthogonality
on the subgroup. The factors from its norm-one part have
modulus one. Write $N_0=\rho_1\rho_2/R^2$. The common
Mellin transform for each extension is the one in the
proof of \eqref{eq:rqfreq}. Its normalization changes by
a fixed factor on using probability measure, since the
pushforward of Haar probability under every compact
quotient is Haar probability. The projections of the
two terms convolved in $y$ are given by inverse integrals
on the lines at $2$ and $-1/2$, respectively, with
the same additional multiplier
\begin{equation}\label{eq:rqsphmult}
     N_0^{1/2-s}\widehat w(-i(2s-1)).
\end{equation}
This follows by inserting $(N_0e^{2y})^{1/2-s}$
and integrating in $y$. Absolute unfolding on these
lines holds by the newvector shells and
\eqref{eq:rqradial}. More explicitly at the finite
places take $a=d'=1$, $h=0$ in \eqref{eq:rqvarweyl}.
The unipotent phase and central character have modulus
one, giving
\[
  |W(w a(z)g_q)|=|W(a(q^2/z)a(b_f))| .
\]
Substitution of $q^2/z$ in the second integral gives
the absolute shell series of \eqref{eq:iqvector} at
$1-\Re s=3/2$, convergent since the coefficient at a
prime power of exponent $j$ has modulus at most $j+1$.
Fourier inversion on the log norm is legitimate
by absolute integrability after the convolution.
Transforms with incorrect signs or $S$-parts vanish.

For the remaining extensions the common transform is the
product of the finite $L$-function, the real gamma
factors and the finitely many corrections $Z_w/L_w$
of the first integral. On $-1/2\le\Re s\le2$ the
corrections together are $H^{O(1)}$. In fact at $S$
this follows from the fixed single shell. For
$m=\ord_w q>0$ use the Laurent polynomial description
preceding \eqref{eq:rqgap}. The at most $m$ initial
shells, with coefficients of absolute value at most
$j+1$ on shell $j$, the removed polynomial of the same
length for the tail and multiplication by the inverse
Euler factor contribute at most
$O((m+1)^2 q_w^{O(m)})$ besides the fixed different
powers. Their product is polynomial in $|Nq|$.
At all remaining places only fixed different powers occur.

Set $T=C_2\log L-5$. We have a polynomial bound in
$H(3+|\Im s|)$ for the finite $L$-function on the
horizontal segments of height $\pm T$ between these
lines and on the exterior parts of the outer lines.
To see this, use the finite Hecke numerator and
denominator in \eqref{eq:inductionanalytic}. Their
conductors have norm $H^{O(1)}$. At a prime of
ramification index $e$ above a conductor exponent $m>0$
the norm pullback has exponent at most $em$, since
a unit congruent to one modulo the extended ideal
has norm congruent to one modulo the original ideal
by the determinant formula. A fixed factor accounts
for the inducing lines.

The infinity shifts are bounded
since $\tau$ is bounded and the twists are normalized.
As in \eqref{eq:rqpoly}, neither inducing character is
a norm power. The two finite functions are entire
of finite order, and each has polynomial bounds in
$H(3+|\Im s|)$ on any fixed vertical strip. Indeed
the conductor contributes only a fixed power on the
reflected line, and the gamma ratios and finite-order
rectangle argument are exactly as for \eqref{eq:rqpoly}.

By the pole exclusion and reflection the finite quotient
is holomorphic at $|\Im s|\le T+4$. Apply the area
argument of \eqref{eq:iqDgrowth} at ordinates $\pm T$
with disks of radius four centered on the line at two,
and disks of radius $1/4$ on the segments. The denominator
at either center is bounded below by the absolutely
convergent Euler product. Thus the area integrals of the
negative logarithms, truncated at zero, are
$O(\log(H(3+T)))$, giving the asserted polynomial
bound, including at cancellations. For the exterior
vertical rays use absolute convergence on the right
and the two degree-one functional equations on the
left, with Euler products bounded above and away from
zero on the reflected line and with polynomial gamma
ratios there. The remaining real gamma factors are
bounded at these large heights by
\cite[\S5.11]{DLMF}.

Now shift the truncated integrals across this pole-free
rectangle for the common transform, using entireness of
the corrections. By \eqref{eq:rqspw} the multiplier
\eqref{eq:rqsphmult} contributes at most
\[
          H^{O(1)}\exp\big(-c\exp(2\gamma|\Im s|)\big).
\]
Taking $2\gamma C_2>1$ makes the two horizontal integrals
and both pairs of vertical tails $O_B(H^{-B})$ for every
fixed $B$. This proves \eqref{eq:rqspnegligible}.
There are only polynomially many summands, so these
terms can be dropped with error $o(1)$ in
\eqref{eq:rqspmain}. More explicitly there are
$O(XA^2H^2)$ choices of shell, numerator, denominator
and character there, and the weights and $\widehat T_X$
are $O(L^{O(1)})$.

\paragraph{A mean square over all characters.}
For a fixed shell put
\[
 \|C\|_4=\max_{|\alpha|\le4}\ \sup_{\rho\in\mathcal K}
          |\partial_\rho^\alpha C(\rho)|,
\]
with multi-indices $\alpha$, $\alpha=0$ included, and
$\mathcal K$ a fixed compact positive rectangle containing
the scales in \eqref{eq:rqspsynth}. We claim
\begin{equation}\label{eq:rqspenergy}
           \sum_{q,\lambda,\tau}\|C_{q,\lambda,\tau}\|_4^2
                                      \ll Q^2 L^{O(1)} .
\end{equation}
The sum includes all the characters under consideration,
with $q\in1+\mathfrak a$, $|q_i|\asymp Q$.

First fix $y$ and $0\le v\le P$. Choose a totally
positive integral representative $a\equiv l\bmod q$,
$a\equiv1\bmod\mathfrak t$, by the Chinese remainder
theorem and addition of positive rational integer
multiples of the modulus. By \eqref{eq:rqvarweyl}
the two phases are $a/q,d'/q$ modulo $\mathfrak t$
with the signs of the exponentials as before.
Putting $s_i'=\rho_i e^{y+(-1)^{i+1}v}$, the two
Bessel arguments are now
\[
        |\gamma_i|s_i'/R,\qquad
               |\gamma_i|R/(q_i^2s_i').
\]
Here $\gamma_i$ denotes an embedding of the coefficient
index. These formulas follow by taking $|z_i|r_i=s_i'/R$
in \eqref{eq:rqvarsecond}. Thus the scales are
$D_0=R,D$, since $Q^2/R=D$. Apart from $e^{\pm y}$
the scale variables range in fixed compact positive
intervals, and any factors of signs of $q$ can be
handled in four separate quadrants.

In each phase set, indexed by $(q,l)$, distinct
points are separated by $\gg Q^{-2}$ and multiplicity
is bounded. The proof after \eqref{eq:rqvarC} applies
since the residue of the numerator of the phase
modulo $q$ is respectively $l$ or $l^{-1}$.
Each point has $O((1+Q^2/D_0)^2)$ neighbors at distance
$O(1/D_0)$. For arbitrary coefficients $b_{q,l}$ the
Poisson estimate in the proof of \eqref{eq:rqC} now gives
\[
 \sum_{\gamma\in\Gamma}W(\gamma/D_0)
      \left|\sum_{q,l}b_{q,l}
             e^{2\pi i\operatorname{Tr}(\gamma z_{q,l})}\right|^2
     \ll D_0^2(1+Q^2/D_0)^2\sum_{q,l}|b_{q,l}|^2 ,
\]
where $z_{q,l}$ denotes either phase with its sign.
Indeed use $2|bb'|\le |b|^2+|b'|^2$ on neighboring
pairs. For fixed scale variables the inner coefficients
$u_\gamma$ of the original sums satisfy
\[
 \sum_{\gamma\ne0}
     |\partial^\nu u_\gamma|^2/W(\gamma/D_0)
                        \ll e^{C|y|}L^{O(1)}\qquad (|\nu|\le8)
\]
for scale derivatives by the dyadic argument of
\eqref{eq:rqshrC}. Cauchy--Schwarz followed by duality
therefore bounds the sum of squares of these derivatives
of the exponential sums over $(q,l)$ by
$O(Q^4e^{C|y|}L^{O(1)})$, since $D_0\le Q^2$.
The same bound holds for the sum of the squared
suprema through order six. Use the fundamental theorem
of calculus on a two-dimensional scale rectangle from
one corner, including the mixed derivative, and apply
Cauchy--Schwarz to each integral. This permits the scales
to vary with $q$, and taking derivatives in $\rho$ introduces
only bounded factors by the chain rule with $e^{\pm y}$
already included in the inner coefficients.

At fixed $\rho$, apply Bessel's inequality to
\eqref{eq:rqspcoeff} through order six. The characters
are orthonormal for probability measure on
$\mathcal U_q\times[0,P]$, since for the same finite
character the frequencies differ by multiples of
$2\pi/P$. The integral against $w$ is bounded in
mean square by Cauchy--Schwarz with weight $|w|$,
using $d_0>C$ in the preceding bound. The factor
$\varphi(q)^{-1}\ll Q^{-2}L^{O(1)}$ in the probability
measure reduces the estimate to $O(Q^2L^{O(1)})$.
A second application of the rectangle argument in
$\rho$ gives \eqref{eq:rqspenergy}. All differentiations
and integrations are justified by the displayed estimates
or by absolute Bessel decay for fixed scales, with the
fixed exponential loss in $|y|$ absorbed by $w$.

\paragraph{Cancellation in the numerator.}
In the contribution to \eqref{eq:rqspmain} of one triple
and one $j$, remove a scalar bounded by $O(X/(A^2Q^2))$.
The remaining sum has the form
\begin{equation}\label{eq:rqspnum}
 \sum_{\substack{a_0\in1+\mathfrak g\\(a_0,q)=1}}
       \frac{Na_0}{\varphi(a_0)}
       \overline{\lambda(a_0)}\,f(a_0/A),
      \qquad
       \|f\|_{C^4}\ll\|C_{q,\lambda,\tau}\|_4 .
\end{equation}
If $P_j$ is not prime to $q$ the contribution is zero.
Otherwise this follows from \eqref{eq:rqvarsum},
\eqref{eq:rqspsynth}, $M_X\asymp A^2$ and
$\varphi(P_j a_0)=\varphi(P_j)\varphi(a_0)$.
Indeed $e^{-2x}=Na_0/|Nq|$, the remaining weight
is smooth on the fixed support of $\psi$, and
$\rho_i=RuP_j(a_0)_i/|q_i|$ there is linear in
$(a_0)_i/A$ with bounded slope. Derivatives of the
Gaussian and the partitions through order four are
uniformly bounded.

Write $d_F(\mathfrak c)$ for the ideal divisor count.
We claim that the absolute value of \eqref{eq:rqspnum}
is at most
\begin{equation}\label{eq:rqspnumest}
       L^{O(1)}d_F((q))\sqrt{N\mathfrak f}\,
                            \|C_{q,\lambda,\tau}\|_4 .
\end{equation}
To see this, let $\lambda^*$ be the primitive character
of conductor $\mathfrak f$ inducing $\lambda$, extended
by zero off the units. Apply the two divisor expansions
\[
 \frac{Na_0}{\varphi(a_0)}
   =\sum_{\mathfrak d'\mid(a_0)}
        \frac{\mu(\mathfrak d')^2}{\varphi(\mathfrak d')},
 \qquad
 1_{(a_0,q)=1}=\sum_{\substack{\mathfrak e\mid(q)\\
                                  \mathfrak e\mid(a_0)}}
                                 \mu(\mathfrak e).
\]
Both follow prime by prime, with $\mu$ the ideal
Möbius function. For each pair put
$\mathfrak l=[\mathfrak d',\mathfrak e]$ for their
least common multiple. If it meets $\mathfrak f\mathfrak g$
the contribution vanishes. Otherwise the function of
the integral variable $z$
\[
    \overline{\lambda^*(z)}\,
             1_{z\equiv1\bmod\mathfrak g}1_{z\in\mathfrak l}
\]
is periodic modulo
$\mathfrak m=\mathfrak l[\mathfrak f,\mathfrak g]$.
Its normalized additive Fourier coefficients have modulus
at most $(N\mathfrak l\sqrt{N\mathfrak f})^{-1}$.
Indeed the $\mathfrak l$ factor separates by the Chinese
remainder theorem. Expanding the congruence modulo
$\mathfrak g$ does not increase the sum of absolute coefficients,
even when $\mathfrak f$ and $\mathfrak g$ intersect.
Lifting an additive Fourier expansion to a larger modulus
only inserts zeros.

For the primitive multiplicative character, an additive
character factoring through a proper divisor has Fourier
coefficient zero. Multiply the variable by a unit in the
kernel of reduction to that divisor on which $\lambda^*$
is nontrivial. Such a unit exists by primitivity,
since reduction on units is surjective. The primitive
additive characters form a single orbit of the units,
of size $\varphi(\mathfrak f)$. In fact at each prime
power $\pp^n$ the additive dual is
$\pp^{-n}\mathfrak d_w^{-1}/\mathfrak d_w^{-1}$ under
the local trace pairing, and primitivity singles out its
generators as a cyclic module. Here $\mathfrak d_w$ is
the local different. All these coefficients have the
same modulus by multiplication by units, so Parseval
gives $1/\sqrt{N\mathfrak f}$. This proves the stated
bound. Moreover the constant coefficient of the indicated
periodic function is zero. Multiplication by
$\eta_{\mathfrak g}$ preserves the two restrictions and
\[
     \lambda^*(\eta_{\mathfrak g})=
            e^{-i\tau P_{\mathfrak g}}\ne1
\]
by \eqref{eq:rqspband} and
$\eta_{\mathfrak g}=\eta_{\mathfrak t}^{P_{\mathfrak g}/P}$.

Poisson summation now bounds the contribution of this
pair of divisors before its scalar weight by
\[
 \ll\frac{A^2\|f\|_{C^4}}{N\mathfrak l\sqrt{N\mathfrak f}}
       \sum_{0\ne\xi\in\mathfrak m^*}(1+A|\xi|)^{-4}
       \ll_{\mathfrak g}\sqrt{N\mathfrak f}\,\|f\|_{C^4}.
\]
Indeed Fourier decay follows by four integrations by
parts in a coordinate of largest frequency. Periodizing
on $\mathfrak m$ gives an absolutely convergent Fourier
series, with covolume factor $1/N\mathfrak m$ absorbed
in the normalized coefficients up to the fixed field
constant. In its trace dual $\mathfrak m^*$ the spacing
is $\gg(N\mathfrak m)^{-1/2}$ by the norm lower bound.
Consequently the sum in the middle is $O(N\mathfrak m/A^2)$
by counting in dyadic annuli from this spacing onwards.
Use $N\mathfrak m\le N\mathfrak l N\mathfrak g N\mathfrak f$.
Finally $\sum_{N\mathfrak d'\ll A^2}1/\varphi(\mathfrak d')
\ll L^{O(1)}$ by \eqref{eq:rqshrdiv} and the estimate
following it, and there are $d_F((q))$ choices of
$\mathfrak e$. This proves \eqref{eq:rqspnumest}.

\paragraph{Counting distinct twists.}
Let $\mathcal B$ consist of the exceptional triples,
counted with their shell. Inserting \eqref{eq:rqspnumest}
in \eqref{eq:rqspsynth} for each such term and using
$\sqrt{N\mathfrak f}\ll Q$, the bound on the lattice sum is
\begin{equation}\label{eq:rqspcount}
   \sqrt X\ll|\mathcal A_H|\ll
      o(1)+\frac{L^{O(1)}}{A^2}
          \left(\sum_{\mathcal B} d_F((q))^2\right)^{1/2}.
\end{equation}
Here Cauchy--Schwarz on each shell uses
\eqref{eq:rqspenergy}, whose square root cancels the
remaining $Q^{-1}$, and $X\ll L$. We also have
\[
     \sum_{\text{all shells and triples}} d_F((q))^4
                                      \ll H^2 L^{O(1)} .
\]
There are boundedly many balanced generators of each
ideal on each shell, at most $O(H)$ pairs
$(\lambda,\tau)$ per denominator, and
\eqref{eq:rqshrdiv} bounds the fourth moment over ideals
of norm at most $H$ by $HL^{O(1)}$. Since
$A^2=H/L^{6J}$, a second Cauchy--Schwarz gives
$\#\mathcal B\gg H^2/L^{C_3}$ for some fixed $C_3$.

For a fixed outside conductor $\mathfrak f$ the number
of triples in all shells is $O(HL^{C_4})$ for an
absolute exponent $C_4$ independent of $\mathfrak f$.
Indeed there are at most $N\mathfrak f$ choices of
primitive finite character, boundedly many frequencies
per character and $O(HL^{O(1)}/N\mathfrak f)$ possible
denominators, by counting ideal multiples as just above.
Consequently for large fixed $C_5$ the triples with
$N\mathfrak f<H/L^{C_5}$ account for
$o(H^2/L^{C_3})$. Among the others each normalized global
character occurs at most $L^{O(1)}$ times, since for each
such multiple and generator it fixes both $\lambda$ and
$\tau$. Choose one such extension per remaining
triple. Increasing $C$ to absorb the losses proves
\eqref{eq:rqspcond}--\eqref{eq:rqspheight}.
\end{proof}

\begin{corollary}\label{cor:rqspdelete}
In Theorem~\ref{thm:rqsparse}, with $C$ increased if
necessary, one can delete an arbitrary set of up to
\begin{equation}\label{eq:rqspdelete}
      H^{1/2}\exp\big(-C'(\log\log H)^3\big)
\end{equation}
frequencies, chosen separately at each $H$, for some
fixed $C'>0$. In particular $H^{1/2-\epsilon}$ deletions
are allowed for any fixed $\epsilon>0$ and sufficiently
large $H$.
\end{corollary}

\begin{proof}
We first prove an estimate for the order of a nontorsion
unit $\eta$ modulo integral ideals $\mathfrak f$ with
$N\mathfrak f\le H$. Put $L=\log H$ and $l=\log L$.
For any fixed $B>0$, apart from $O_B(HL^{-B})$ such ideals,
\begin{equation}\label{eq:rqsporder}
  \ord_{\mathfrak f}(\eta)
            \ge H^{1/2}\exp(-K_B l^3)
\end{equation}
for a constant $K_B$ which may also depend on the field
and the unit. The order here is in the multiplicative
group of invertible residues.

In a quadratic field there are at most $d(n)$ ideals
of norm $n$, where $d$ is the ordinary divisor function.
This follows by counting prime powers, with largest
count at split primes. Thus there are at most
$x(1+\log x)$ ideals of norm at most $x\ge1$ by summing
$\lfloor x/j\rfloor$ over $j\le x$. Multiples of an
ideal of norm $m\le H$ number $O(HL/m)$. Discard ideals
of norm below $H/L^{B+3}$, and those with more than
$(B+6)l/\log 2$ distinct prime factors. For the latter
use
\[
       \sum_{N\mathfrak f\le H}2^{\omega(\mathfrak f)}
          \le\sum_{n\le H}d_4(n)\le H(1+\log H)^3 ,
\]
where $\omega$ counts distinct prime ideals. Indeed the
first weight is at most the ideal divisor count, which
on summing over a fixed norm is bounded by the convolution
$d*d=d_4$. The last inequality follows by summing over
the first three factors.

Let $D_1=\lceil2B+12\rceil$ and $Y=L^{D_1}$. Discard
ideals divisible by an inert prime ideal of norm above
$Y$, by the square of a split prime ideal of norm above
$Y$ or by both primes over any split rational prime
$p>Y$. This contributes $O(HL/\sqrt Y)$ by summing $p^{-2}$
over $p>\sqrt Y$. The ramified primes all have norm
below $Y$ for large $H$.

The part of each remaining ideal supported on primes
of norm at most $Y$ may be assumed to have norm at most
$\exp(Kl^2)$. In fact, summing multiples of larger such
parts and putting $\theta=1/\log Y$, the contribution is
\[
 \ll HL\,e^{-\theta K l^2}
       \prod_{N\pp\le Y}\big(1-(N\pp)^{-1+\theta}\big)^{-1}
 \ll HL\, e^{-\theta K l^2}Y^{22}.
\]
For large $H$ the logarithm of the product is at most
$8e\log Y$, since at most two prime ideals have any
given norm and $-\log(1-u)\le4u$ for $0\le u\le1/\sqrt2$.
Take $K>D_1(B+2+22D_1)$.

At any remaining large split prime ideal of norm $p$
we also require the order to be at least
$\sqrt p/L^{D_1}$. In $T<p\le2T$, each prime ideal
violating this divides
\[
                 \prod_{1\le j\le\sqrt{2T}/L^{D_1}}
                                   (\eta^j-1).
\]
Every factor is nonzero and its logarithmic absolute
norm is $O_\eta(j)$ by the two embeddings. There are
therefore $O_\eta(T/(L^{2D_1}\log T))$ such prime ideals.
Summing their multiples over $O(L)$ dyadic intervals
contributes $O_\eta(H L^{2-2D_1})$.

Finally discard the ideals containing two distinct
large rational prime norms $p,p'$ with
$\gcd(p-1,p'-1)>Y$. The sum of reciprocal products
of the two prime ideal norms is at most
\[
   4\sum_{j>Y}\left(\sum_{\substack{1<n\le H\\n\equiv1\bmod j}}
                                    \frac1n\right)^2
              \ll L^2/Y ,
\]
using $(1+\log H)/j$ for the inner sum. Thus the contribution
is $O(HL^3/Y)$. All exclusions together contribute
$O_B(HL^{-B})$.

The remaining large prime factors have distinct
rational prime norms $p_i$, $1\le i\le s$ with
$s=O_B(l)$ and $\prod p_i\ge H L^{-B-3}\exp(-Kl^2)$.
Their individual orders $r_i$ divide $p_i-1$, so
\[
  \ord_{\mathfrak f}(\eta)\ge\operatorname{lcm}_i r_i
       \ge\frac{\prod_i r_i}{\prod_{i<j}\gcd(r_i,r_j)}
       \ge\frac{(\prod_i p_i)^{1/2}}
                    {L^{D_1s}Y^{s(s-1)/2}} .
\]
For the middle inequality at each rational prime,
pair the largest valuation with each of the others
in the denominator. This proves \eqref{eq:rqsporder}.

Apply the estimate to $\eta=\eta_{\mathfrak t}$ for
each of the fixed conductor parts. For any outside
conductor $\mathfrak f$ and fixed $\tau$, the condition
$\lambda(\eta_{\mathfrak t})=e^{-i\tau P_{\mathfrak t}}$
allows at most $\varphi(\mathfrak f)/
\ord_{\mathfrak f}(\eta_{\mathfrak t})$ characters of
$(\OO_F/\mathfrak f)^\times$. Indeed evaluation at that
unit maps the dual onto the roots of unity of the
specified order by extension from the cyclic subgroup.
Each pair $(\lambda,\tau)$ gives only boundedly many
normalized characters by the same finite index argument
as in \eqref{eq:rqspcoeff}, now with modulus $\mathfrak f$
in place of $(q)$. On the exceptional ideals use the
bound $O_I(N\mathfrak f)$ for \emph{all} frequencies in
$I$, since each $\lambda$ allows only a bounded number
of them. The number lost by deletion is therefore
\[
      \ll_B H^2L^{-B}
             + H^2 L\exp\big(-(C'-K_B)l^3\big).
\]
Choose $B$ larger than the exponent in the original
lower bound, then $C'>K_B$ for the finite list.
The loss is of smaller order than that lower bound.
\end{proof}

\section{Signed orders from prime sums and criteria by averages over real arguments}\label{sec:primesums}
\sectionopening{In this section, for $r$ of projective image $A_5$ over any number field, we recover the signed order of each twisted function at a point from prime sums (Theorem~\ref{thm:gausspr}) and give a one-sided criterion on a finite frequency grid (Theorem~\ref{thm:tent}). For an irreducible two-dimensional $r$ we then give a criterion by averages over a sequence of real arguments (Theorem~\ref{thm:thetasample}, Corollaries~\ref{cor:sampledamping} and~\ref{cor:logblock}); its transform is evaluated numerically in Subsection~\ref{ssec:theta1951}.}
\subsection{Recovering each order from prime sums}
\label{ssec:primeorders}
\sectionopening{In this subsection, we recover $m_\chi(s_0)$ from prime sums. The correction $\delta(s_0)/2$ in \eqref{eq:gausslimit} enters the criterion of Theorem~\ref{thm:gausspr}.}

We first determine an individual signed order,
allowing zeros anywhere in the strip. It is important
to distinguish locating the divisor from proving
the sign of each order. Compare the
finite image argument of \cite[\S\S3--5]{OAI},
especially the use of a one-sided bound and then
a choice of frequency. We give proofs below for arbitrary
unitary twists. The arithmetic inequality on indexed
intervals in \cite[\S3]{OAI} is not used.

For the following prime-sum criteria assume that $r$ has projective
image $A_5$. Fix a unitary idele class character $\chi$
unramified at every finite place and set
\[
 b(v,j)=\tr r(\Frob_v^j)\chi_v(\varpi_v)^j,\qquad
 m_\chi(s)=\ord_s\Lambda_F(\,\cdot\,,r,\chi).
\]
Sums with these coefficients run over the unramified
places of $r$, with any additional fixed finite
deletions allowed. Orders are positive for zeros and
negative for poles. Write $\omega=\det r$, using
arithmetic reciprocity. For $s_0=\sigma+i\gamma$,
$1/2\le\sigma<1$, set
\[
 \delta(s_0)=
   \mathbf1_{\{\sigma=1/2,\ \omega\chi^2\nu^{2i\gamma}=1\}},
 \qquad
 G_n(x)=\frac{\exp(-(x-n)^2/(4n))}{\sqrt{4\pi n}} .
\]
Here $\nu_v(\varpi_v)=q_v^{-1}$. For positive integers $n$ put
\begin{equation}\label{eq:gausspr}
 S_n=\Re\sum_{n/5<\log q_v\le5n}(\log q_v)
                   b(v,1)q_v^{-s_0}G_n(\log q_v).
\end{equation}

Choose $k=\lceil\log(2n)\rceil$. For a real vector
$c=(c_0,\ldots,c_k)$ set $A_\ell(c)=\sum_{j=0}^k c_j S_{n+\ell+j}$.
Choose any minimizer $c(n)$ of
\begin{equation}\label{eq:flat}
   \max_{1\le\ell\le k}|A_\ell(c)-A_0(c)|
   \qquad\text{subject to}\qquad
     \sum_{j=0}^k c_j=1,\quad \sum_{j=0}^k |c_j|\le n .
\end{equation}
Minimizers exist by compactness, and this is a finite
linear optimization problem by introducing upper
bounds for the absolute values.

\begin{theorem}\label{thm:gausspr}
For some $a>0$ depending on the fixed data including $s_0$,
every choice of minimizers satisfies
\begin{equation}\label{eq:gausslimit}
       A_0(c(n))=-m_\chi(s_0)+\tfrac12\delta(s_0)+O(e^{-an}).
\end{equation}
Consequently $r$ has a cuspidal match if and only if
for every such $\chi$ and every zero $s_0$ of $Q_\chi$
in the indicated half strip,
\[
                    \liminf_{n\to\infty} A_0(c(n))<1 .
\]
For $F=\Q$ the single character $\chi=1$ suffices.
\end{theorem}

\begin{proof}
We start with two logarithmic derivatives. Consider
\[
 \begin{split}
 D(s)&=\sum_{v,j\ge1}(\log q_v)b(v,j)q_v^{-js},\\
 D_2(s)&=\sum_{v,j\ge1}(\log q_v)b(v,2j)q_v^{-js}.
 \end{split}
\]
Both converge absolutely for $\Re s>1$. The first
is the negative logarithmic derivative of the incomplete
finite product. It continues meromorphically by
\eqref{eq:inductionanalytic}. On $\Re s>0$ its residues
are $-m_\chi(s)$, since gamma factors with unitary
parameters and the omitted local factors have neither
zeros nor poles there. All singularities are simple.

For the second use the virtual representation
$U=\Sym^2 r-\det r$ with twist $\chi^2$, since
$\tr U(g)=\tr r(g^2)$. We give details at the
boundary. Write $G$ for the finite image of $r$,
$M$ for the field it cuts out and $\theta$ for
the character of $U$. For cyclic subgroups $C$ of
$G$ use weights $d_C$ defined in descending order by
$d_C=1-\sum_{C'\supsetneq C}d_{C'}$, the sum over
cyclic subgroups. Then
\begin{equation}\label{eq:cycder}
           \theta=\sum_C\frac{d_C}{[G:C]}
                             \Ind_C^G(\theta|_C).
\end{equation}
Indeed each conjugate of any $g$ belongs to cyclic
subgroups with total weight one, by applying the
recursion to the subgroup it generates. Averaging
over conjugators proves the formula. On $C$ the
restriction is an integral combination of lines.
Apply the finite-place calculation in the proof of
Theorem~\ref{thm:zeros} to their inductions. Thus
$D_2$ is a rational combination of negative logarithmic
derivatives of Hecke functions over $M^C$ twisted by
the pullback of $\chi^2$, with the same finite deletions.
It continues meromorphically.

At $1+2iu$ the only possible poles come from lines
which become trivial after the further twist by
$\nu^{2iu}$, by \cite[p.~1 and \S3.1, p.~5]{Thorner}.
If any such line occurs then
$\psi=\chi^2\nu^{2iu}$ pulls back trivially to $M$,
since the original line is trivial there. Hence
$\psi$ factors through $G$ by reciprocity, as in
Theorem~\ref{thm:zeros}. Each trivial Hecke factor
contributes residue one. By \eqref{eq:cycder} the
resulting residue of $D_2$ is the average of
$\theta\psi$ over $G$. Indeed the average of an
induced character equals that of the inducing
character, by summing over all fixed cosets.

The representation $\Sym^2 r$ has no line constituent.
Such a line would give a binary quadratic form on
the dual space, preserved up to scalars. Its zero
set on the projective line has one or two points.
In either case the group fixes a point, as $A_5$
has no quotient of order two. This contradicts
irreducibility. We have proved that
\begin{equation}\label{eq:gausssquare}
         \operatorname*{res}_{s=1+2iu}D_2(s)
                         =-\mathbf1_{\{\omega\chi^2\nu^{2iu}=1\}} .
\end{equation}
There is at most one such $u$ because imaginary norm
powers are distinct on positive real ideles.

\paragraph{The finite number of growing terms.}
First include every prime power, using
$G_n(j\log q_v)$. Before taking real parts the result is
\[
  \frac1{2\pi i}\int_{(3/5)}
              D(s_0+z)e^{n(z+z^2)}\,dz .
\]
This follows by absolute convergence and the Gaussian
integral
$\int_\R G_n(x)e^{zx}\,dx=e^{n(z+z^2)}$,
or by completing the square in its inverse.
Choose $1/8<b<1/4$ and $2<h<3$ so that the
rectangle with real endpoints $-b,3/5$ and
imaginary endpoints $-h,h$ has no singularity on
its boundary. The real part of $z+z^2$ is strictly
negative on the left and horizontal edges. The
tails of the original integral beyond those heights
are exponentially small by the absolute series.
Thus, with errors $O(e^{-an})$ for some $a>0$,
the result is
\begin{equation}\label{eq:gaussnodes}
    -\sum_\rho m_\chi(\rho) \exp\big(n(w+w^2)\big),
             \qquad w=\rho-s_0,
\end{equation}
where $w$ lies inside the rectangle and
$\Re(w+w^2)\ge0$. Finitely many negative real
exponents were absorbed into the error. Here and
below we can decrease $a$ finitely many times.
For every retained term
\[
       0\le\Re w\le1/2,\qquad |\Im w|\le\sqrt{3/4},
           \qquad |\Im(w+w^2)|<2\pi .
\]
In this range $\exp(w+w^2)=1$ forces $w=0$.

\paragraph{Removing powers.}
For $j\ge3$ the sum is exponentially small. Indeed
$G_n(x)\ll e^{-n/16}$ for $x<n/2$, and on the
complement we can extract $e^{-n/32}$ from
$q_v^{-j\sigma}$ leaving an absolutely summable
series with exponent $7j/16$. To sum the squares
use instead the integral of
$D_2(2s_0+2z)e^{n(z+z^2)}$ on the same line with
the same measure. The terms of exponent at least
four in it have just been bounded. Shift a fixed
rectangle as before, reselecting $b,h$ if necessary.
Only $z=0$ can contribute without exponential decay,
since $D_2$ has no singularities to the right of
one. Its residue after the change of variable is
$-\delta(s_0)/2$ by \eqref{eq:gausssquare}.

Finally restrict the first powers to the interval
in \eqref{eq:gausspr}. For $x=\log q_v$ the number
of places in $[x,x+1]$ is $O_F(e^x)$, by counting
rational integers and bounding the number of places
above each. Thus the tails contribute an exponentially
small amount, by summing on unit intervals using
\[
            x/2-(x-n)^2/(4n).
\]
This exponent is at most $-3n/50$ for $0\le x\le n/5$
and at most $-3n/2$ at $5n$, decreasing at least
linearly thereafter. In using unit intervals one may
take the supremum of the displayed exponent there,
since the counting factor varies by at most $e$.

\paragraph{The minimization.}
Taking the real part in \eqref{eq:gaussnodes},
subtracting the squares and combining terms gives
\[
  S_n=C+\sum_{z\in\mathcal Z} a_z z^n +O(e^{-an}),
      \qquad C=-m_\chi(s_0)+\tfrac12\delta(s_0),
\]
for a finite conjugation-stable set $\mathcal Z$ of
distinct points of modulus at least one, none equal
to one. This expression is used only to prove the
limit. The minimization does not use the points.

The polynomial $\prod_{z\in\mathcal Z}(X-z)/(1-z)$
has real coefficients and value one at one. Its
coefficients padded by zeros are feasible in
\eqref{eq:flat} for all sufficiently large $n$,
and give objective $O(e^{-an})$. For any minimizer
write $p(X)=\sum_{j=0}^k c_j X^j$. For $1\le\ell\le k$
we therefore have
\[
      \sum_{z\in\mathcal Z} a_z z^n p(z)(z^\ell-1)
                                            = O(n e^{-an}).
\]
If $d=|\mathcal Z|>0$, use $\ell=1,\dots,d$.
After factoring $z-1$ from each column, the rows
evaluate monic polynomials of degrees $0,\dots,d-1$
at distinct points. This fixed matrix is invertible.
It follows that every $a_z z^n p(z)$ is $O(n e^{-an})$.
Thus \eqref{eq:gausslimit} holds, with a smaller
$a$, also when $\mathcal Z$ is empty. A pole gives
a limit at least one and regularity gives a limit
at most $1/2$. The assertion now follows from
Theorem~\ref{thm:zeros} and Corollary~\ref{cor:booker}.
\end{proof}

At a nonparallel radial twist as constructed after
Theorem~\ref{thm:zeros} the correction is zero at
every argument. Indeed the radial parameters of
$\chi^2\nu^{2i\gamma}$ cannot vanish simultaneously.
The convergence in \eqref{eq:gausslimit} gives no
effective starting point uniform in the zeros considered.
The required upper bound on the limit remains open.

\subsection{A one-sided criterion on a finite frequency grid}
\label{ssec:tent}
\sectionopening{In this subsection, we determine the exponential rate of $1+B_T$ in \eqref{eq:tentrate}. Theorem~\ref{thm:tent} also gives a criterion for entireness together with the assertion that every zero lies on the critical line.}

Retain $r,\chi,b(v,j),D,D_2$ from
Subsection~\ref{ssec:primeorders}. In the next criterion
one needs neither candidate zeros nor the Hecke
functions $P_\chi,Q_\chi$ as data. The conclusion
includes a Riemann hypothesis for the twist and is
therefore stronger than the holomorphy needed for
the correspondence. For an integer $T\ge2$ put
\[
  w_T(x)=(1-|x|/T)_+,\qquad
  S_T(u)=\Re\sum_v\frac{(\log q_v)b(v,1)}{q_v^{1/2+iu}}
                                 w_T(\log q_v).
\]
Here $y_+=\max(y,0)$ for real $y$, and the
argument $u$ distinguishes this sum from
\eqref{eq:gausspr}. Let $L=L(T)$ be a positive integer
equal to $T$ or $T^2$. On the grid $u_k=\pi k/L$
put
\begin{equation}\label{eq:tentgrid}
 B_T=\max_{\substack{k\in\Z\\ |u_k|\le16T}} S_T(u_k)_+,
 \qquad
 \beta=\sup\big(\{1/2\}\cup\{\Re s:m_\chi(s)\ne0\}\big).
\end{equation}

\begin{theorem}\label{thm:tent}
For each fixed $\chi$ and either grid,
\begin{equation}\label{eq:tentrate}
         \lim_{T\to\infty}\frac{\log(1+B_T)}{T}=\beta-1/2 .
\end{equation}
Furthermore the following are equivalent.
\begin{enumerate}
\item The completion $\Lambda_F(s,r,\chi)$ is entire
and every zero lies on $\Re s=1/2$.
\item $\displaystyle\liminf_{T\to\infty} B_T/T<c_L$,
where $c_L=4/\pi^2$ for $L=T$ and $c_L=1/2$ for $L=T^2$.
\item $B_T\le T/4+O(\log^2 T)$.
\end{enumerate}
In the third assertion $T/4$ may be omitted if
$\omega\chi^2$ is not an imaginary norm power. Any
of these assertions for all unitary characters
unramified at finite places implies that $r$ has a
cuspidal match.
\end{theorem}

\begin{proof}
We first prove the lower bound for the growth
rate. For this step the sign of the order plays no role.

\paragraph{From upper bounds to absolute bounds.}
Write $\operatorname{sinc}(x)=\sin(x)/x$ with value
one at zero. Fix $\tau\in\R$, and put
\[
       K_T(u)=\operatorname{sinc}\big((u-\tau)/(4T)\big)^{2T}.
\]
This nonnegative function is the Fourier transform,
in the convention $e^{-iux}$, of the convolution of
$2T$ uniform probability densities on
$[-1/(4T),1/(4T)]$, multiplied after convolution by
$e^{i\tau x}$. The continuous density before modulation
is supported in $[-1/2,1/2]$. Its modulated
periodization with period $2L$ has coefficients
$K_T(u_k)/(2L)$. The Fourier series converges
absolutely, so evaluating at either sign of $\log q_v$
for $\log 2\le\log q_v<T$ gives
\[
                     \sum_{k\in\Z}K_T(u_k)S_T(u_k)=0 .
\]
Here and below one can verify the Fourier inversion for
a continuous periodic function with summable coefficients
by taking the arithmetic means of its partial sums.
On a circle of length $2\pi$ this is convolution with
$N^{-1}|\sum_{j=0}^{N-1}e^{ijx}|^2$ for normalized
measure. These kernels have mass one and tend to
zero uniformly outside any neighborhood of zero.

At every real frequency $|S_T(u)|\ll_F T e^{T/2}$
by counting rational integers. For large $T$ and
$|u_k|>16T$ we have
$K_T(u_k)\le(5T/|u_k|)^{2T}$. Summing by integral
comparison gives a total contribution of these terms
to the last identity of $O(T^4 e^{T/2}(5/16)^{2T})$.
On the remaining $O(T^3)$ terms the positive part
of $S_T$ is at most $B_T$. By the identity, the sum
with absolute values is $O(T^3(1+B_T))$.
For each fixed $R>0$, Taylor's formula gives
$K_T(u)\gg_R 1$ on $|u-\tau|\le R$ as $T\to\infty$.
Consequently
\begin{equation}\label{eq:tentlocal}
          \sum_{|u_k-\tau|\le R}|S_T(u_k)|\ll_{\tau,R} T^3(1+B_T).
\end{equation}

\paragraph{A growing exponential.}
Fix $1/2<a<1$, $0<\eta<(1-a)^2/8$, and choose
$R$ large enough that $\eta R^2>2$. Set
\[
  g_T(x)=\frac{\exp(-(x-aT)^2/(4\eta T))}{\sqrt{4\pi\eta T}},
                  \qquad f(z)=az+\eta z^2.
\]
Periodizing $g_T(x)e^{-i\tau x}$ with period $2L$
gives the expansion $\sum_k c_k e^{-iu_k x}$ with
\[
       c_k=(2L)^{-1}
           \exp\big(i(u_k-\tau)aT-\eta T(u_k-\tau)^2\big),
\]
by the Gaussian integral. The sum $2\sum_k c_k S_T(u_k)$
is $O(T^3(1+B_T))$ by \eqref{eq:tentlocal}, since for
$|u_k-\tau|>R$ the Gaussian tail absorbs even the
bound $O_F(T e^{T/2})$. For $0\le x\le T$ the positive
argument contributes $g_T(x)e^{-i\tau x}$ with error
$O(e^{-2T})$, and the periodization at $-x$ is
$O(e^{-2T})$. Indeed all the unwanted translates have
distance at least $(1-a)T$ from the center. Thus we have
bounded the complex sum over first powers with weight
$(1-x/T)g_T(x)$ and twist $q_v^{-i\tau}$.

We may extend $1-x/T$ without clipping to $x>T$.
The added tail is exponentially small by summing
over unit intervals, since
$x/2-(x-aT)^2/(4\eta T)$ is at most $-3T/2$ at $T$ and decreases
at least linearly afterwards. We may also add prime
powers $j\ge2$ with $x=j\log q_v$, losing a polynomial factor.
For $x\le T$ the squares contribute $O_F(T^2)$ by the
harmonic sum up to $e^{T/2}$, the higher powers
are absolutely summable without the Gaussian,
and for $x>T$ the preceding tail bound still applies
with an extra polynomial factor for the possible $j$.
Hence the integral
\begin{equation}\label{eq:tentgauss}
 \frac1{2\pi i}\int_{(3/5)}
          D(1/2+i\tau+z)(1-f'(z))e^{Tf(z)}\,dz
\end{equation}
is $O(T^3(1+B_T))$. Indeed the
bilateral transform of $g_T$ is $e^{Tf(z)}$, and
multiplication by $x/T$ differentiates this transform
and divides by $T$.

Suppose $\rho$ is a zero or pole of the completion with
$\Re\rho>1/2$. Choose $\tau$ close enough to $\Im\rho$
that $\Re f(\rho-1/2-i\tau)>0$, and so that all distinct
zeros and poles in the strip have distinct real
exponents $\Re f(\rho'-1/2-i\tau)$. For ordinates
which differ, equality excludes at most one value of
$\tau$ per pair. For equal ordinates use strict
monotonicity of $ab+\eta b^2$ for $|b|\le1/2$.
Only a countable set need be avoided.

Shift the rectangle as for \eqref{eq:gaussnodes}, now
with heights $\pm h$, $R<h<R+1$. On the left and
horizontal edges $\Re f$ is strictly negative, and
the two original tails again decay exponentially.
Each crossed point gives, with $z=\rho'-1/2-i\tau$,
\[
             -m_\chi(\rho')(1-f'(z))e^{Tf(z)} .
\]
The coefficient is nonzero since $\Re f'(z)<1$.
The finite sum has a unique term of largest real
exponent, at least $\Re f(\rho-1/2-i\tau)>0$.
Indeed the chosen $\rho$ is inside the rectangle.
Thus \eqref{eq:tentgauss} gives
\[
        \liminf_{T\to\infty}\frac{\log(1+B_T)}T
                                \ge\Re f(\rho-1/2-i\tau).
\]
Let $\tau$ approach $\Im\rho$ through allowed
values and then let $a\uparrow1$, $\eta\downarrow0$.
Taking the supremum over $\rho$ gives the lower
bound, also valid trivially when $\beta=1/2$.

\paragraph{Upper bound for the growth rate.}
Write $S_T^*(u)$ for $S_T(u)$ with all powers,
\[
 S_T^*(u)=\Re\sum_v\sum_{j\ge1}
   (\log q_v)b(v,j)q_v^{-j(1/2+iu)}w_T(j\log q_v).
\]

Here are details that allow arbitrary cancellation
between the two Hecke divisors. For $Z=P_\chi,Q_\chi$
the completed Hecke function is entire of order one
by \cite[\S3.1, p.~5]{Thorner} after a vertical shift.
Its zeros are in the open strip by the argument for
Theorem~\ref{thm:zeros}. Hadamard factorization
\cite[Theorem 22]{Tao} gives
\[
            Z'/Z(s)=b+\sum_{\rho:Z(\rho)=0}
                     \left((s-\rho)^{-1}+\rho^{-1}\right)
\]
with multiplicities and $\sum_\rho|\rho|^{-2}<\infty$.
In the real part the constant comprising $b$ and
the real parts of $\rho^{-1}$ vanishes. Indeed
on the line away from zeros the logarithmic
derivative has zero real part by reflection, and
the real parts of $(s-\rho)^{-1}$ cancel in
reflected pairs. This uses the standard completion
including conductor powers. At $s=2+it$ the remaining
real parts are positive and bounded below by a fixed
positive constant for $|\Im\rho-t|\le1$. Hence
the number of such zeros is $O(\log(2+|t|))$ by
absolute convergence and the digamma estimate
\cite[(5.11.2)]{DLMF}. All implied constants here
may depend on the fixed functions.

Subtract the two expansions before evaluating. All
terms for common zeros cancel, including those off
the line. Going from the completed logarithmic
derivative to $D$ introduces an error $O(\log(2+|t|))$ for
$1/2\le\Re s\le2$ by the same digamma estimate and
the local bounds for the finitely many deletions.
On closed vertical strips strictly to the right
of $\beta$, $D(s)$ itself is $O(\log^2(2+|\Im s|))$.
Indeed for $|\rho|>2|s|$ use the grouped bound
$2|s|/|\rho|^2$ and the unit interval count. For the
remaining terms use the same count and sum the two
reciprocal bounds by unit intervals, using the
positive horizontal distance from every surviving
point for the first reciprocal.

For $c>\beta-1/2$ we have
\[
        S_T^*(u)=\Re\frac1{2\pi i}
             \int_{(c)}D(1/2+iu+z)\frac{e^{Tz}}{Tz^2}\,dz .
\]
For $c>1/2$ this follows by absolute convergence and
inversion of $1/z^2$, the bilateral Laplace transform
$\int_0^\infty x e^{-zx}\,dx$. Equivalently the
inverse on a line $c>0$ follows by closing the
contour for $e^{yz}/z^2$ to the left for $y\ge0$
and right for $y<0$, with semicircle contribution $O_y(1/R)$
at radius $R$. Move to the stated $c$ by the
vertical bound. Thus
\[
        |S_T^*(u)|\ll_c T^{-1} e^{cT}\log^2(2+|u|).
\]
The higher powers contribute $O_F(T^2)$ as in the proof
of \eqref{eq:tentgauss}. On $|u|\le16T$ this proves
the upper bound in \eqref{eq:tentrate} by taking
$c\downarrow\beta-1/2$.

\paragraph{The signed order at each ordinate.}
If $B_T=O(T)$ along any subsequence,
\eqref{eq:tentrate} gives $\beta=1/2$.
Assume now that $\beta=1/2$, so by reflection
every zero and pole of the quotient is on the line.
Put $m_\gamma=m_\chi(1/2+i\gamma)$. We claim that
\begin{equation}\label{eq:tentfull}
 S_T^*(u)=-\tfrac12\sum_\gamma m_\gamma W_T(\gamma-u)
                              + O\big(\log(2+|u|)\big),
 \qquad W_T(y)=T\operatorname{sinc}^2(Ty/2),
\end{equation}
uniformly for $T\ge2$. From the real-part expansion
above we have for $0<\epsilon\le1$
\begin{equation}\label{eq:tentpoisson}
 \Re D(1/2+\epsilon+it)
    =-\sum_\gamma m_\gamma
                  \frac{\epsilon}{\epsilon^2+(t-\gamma)^2}
                                   +O\big(\log(2+|t|)\big).
\end{equation}

The transform of $w_T$ is $W_T$ by convolution of
two interval indicators. It is nonnegative, has
integral $2\pi$ and is at most $4/(Ty^2)$ for
$y\ne0$. For inversion one may first multiply by
$e^{-\delta y^2}$, giving the convolution of $w_T$
with a Gaussian of mass one, and let $\delta\downarrow0$.
For $\epsilon>1/2$, the damped complex sum before
taking the real part in $S_T^*$, with exponent
$1/2+\epsilon+iu$, equals
\[
       \frac1{2\pi}\int_\R W_T(t-u)D(1/2+\epsilon+it)\,dt .
\]
Both sides are holomorphic for $\Re\epsilon>0$ by
the vertical bound just proved, so this holds for
all positive $\epsilon$. Take real parts and let
$\epsilon\downarrow0$ in \eqref{eq:tentpoisson}
under the integral. Each Poisson kernel has mass
$\pi$ and concentrates at its center. For fixed
$T,u$, its integral against $W_T(t-u)$ is
$O_{T,u}((1+\gamma^2)^{-1})$ uniformly for
$0<\epsilon\le1$. For large $|\gamma|$ split at
$|t-\gamma|=|\gamma|/2$ and bound one or the other
factor by its inverse-square tail. This justifies
the limit over the signed sum. The integral of
the logarithmic error is $O(\log(2+|u|))$
uniformly in $T$, by the mass and tail bounds
for $W_T$. This proves \eqref{eq:tentfull}.

\paragraph{The square term and the threshold.}
All powers $j\ge3$ contribute $O(1)$. Denote the square
contribution by $R_T(u)$. We need the uniform estimate
\begin{equation}\label{eq:tentsquare}
              R_T(u)=-\tfrac12 W_{T/2}(2u-2u_0)
                               +O\big(\log^2(2+|u|)\big),
\end{equation}
omitting the main term when no $u_0$ satisfies
$\omega\chi^2\nu^{2iu_0}=1$.

Consider any of the finitely many fixed unitary
Hecke characters $\lambda$ occurring in $D_2$ via
\eqref{eq:cycder}. Let $D_\lambda$ be its finite
negative logarithmic derivative with the indicated
deletions. We verify that on $1\le\sigma\le2$
\[
       \Re D_\lambda(\sigma+it)\ll_{\lambda}
                    \log^2(2+|t|)
                 \qquad (|t|\text{ sufficiently large}),
\]
where the bound is in absolute value. The expansion
of the completed function used above gives
\[
 \Re D_\lambda(\sigma+it)
        =-\sum_{\rho}\Re\frac1{\sigma+it-\rho}
                         +O_\lambda(\log(2+|t|))
\]
at large $|t|$, and the same unit-interval count.
For a norm power, remove the two poles of the
completion by the shifted polynomial $s(s-1)$
before applying Hadamard factorization. Its logarithmic
derivative is bounded at large height. The same
statements apply to the trivial character and
$\lambda^2$, with a common finite set of deletions.

For a zero $\rho=b+it$ at large height and $0<a<1$
the nonnegative polynomial
$3+4\cos x+\cos(2x)=2(1+\cos x)^2$ applied to
each remaining prime power gives
\[
 \begin{split}
  0&\le 3 D_1(1+a)+4\Re D_\lambda(1+a+it)
                      +\Re D_{\lambda^2}(1+a+2it)\\
   &\le 3/a-4/(1+a-b)+O_\lambda(\log(2+|t|)).
 \end{split}
\]
The trivial function has a simple pole before
logarithmic differentiation, and all discarded
zero terms have nonpositive sign. Take
$a=c/\log(2+|t|)$ with $c>0$ sufficiently small.
If $1-b\le a/10$, the second line is negative.
This proves $1-b\gg_\lambda1/\log(2+|t|)$.
In the real-part expansion the zeros within
one unit of $t$ now contribute $O_\lambda(\log^2(2+|t|))$.
The others contribute $O_\lambda(\log(2+|t|))$ by the
inverse-square bound and unit-interval count.
This proves the stated estimate.

Consequently on $1<\sigma\le2$ the real part
of $D_2(\sigma+it)$ after subtracting the
possible term $-1/(\sigma-1+i(t-2u_0))$ is
$O(\log^2(2+|t|))$, by \eqref{eq:gausssquare}
and compactness at bounded height. Insert
$q_v^{-\epsilon}$ into the square terms for
$0<\epsilon\le1$ and add the higher powers
of $D_2$ with an error $O(1)$. By inversion this gives
\[
       \frac1{2\pi}\int_\R W_{T/2}(t-2u)
                               \Re D_2(1+\epsilon+it)\,dt .
\]
The pole term gives the main term of
\eqref{eq:tentsquare} as $\epsilon\downarrow0$ by
the Poisson kernel calculation above. The remaining
part has the asserted bound by the mass and tail
estimates for $W_{T/2}$.

If all $m_\gamma\ge0$, then \eqref{eq:tentfull}
bounds $S_T^*$ above by its logarithmic error.
Thus \eqref{eq:tentsquare} gives the third assertion,
including the improvement when $u_0$ does not exist.
The third implies the second since $1/4<4/\pi^2$.

Conversely suppose the second assertion holds, so
$\beta=1/2$. If $m_{\gamma_0}=-h<0$, take $u_k$
nearest to $\gamma_0$. It lies on the prescribed grid
for all large $T$, and $|T(u_k-\gamma_0)/2|\le\pi T/(4L)$.
All other terms of the sum in \eqref{eq:tentfull}
contribute $O_{\gamma_0}(T^{-1})$ by discreteness and
the summability of inverse squared distances with
multiplicities. Since $\operatorname{sinc}(x)$
decreases on $[0,\pi/4]$ and the main term of the
squares is nonpositive, we get
\[
  S_T(u_k)\ge \tfrac12 h T\operatorname{sinc}^2(\pi T/(4L))
                                      -O_{\gamma_0}(1).
\]
The lower limit of $B_T/T$ is therefore at least
$h c_L$, a contradiction. This proves the first
assertion. Finally apply
Theorem~\ref{thm:zeros}.
\end{proof}

If both inducing Hecke functions satisfy the Riemann
hypothesis, the argument excluding off-line points
is unnecessary and \eqref{eq:tentfull} holds directly.
Even then the upper bound in \eqref{eq:tentgrid} is
a separate assertion. For instance, if the orders at
a common zero are $b$ and $b+1$, the two individual
Hecke functions have only zeros there but the signed
order is $-1$. In that situation the last displayed
lower bound would violate the required estimate for
all large $T$. No existence of such a zero is asserted.

\subsection{A criterion by averages over a sequence of real arguments}\label{ssec:thetasample}
\sectionopening{In this subsection, we evaluate $\Theta_\chi$ at the points $e^{-c\sqrt j}$. The convergence in Theorem~\ref{thm:thetasample} is required separately for each twist, with no uniformity in $\chi$.}

We give a criterion involving absolutely convergent integrals.
The arguments can be very sparse in the original variable.
This also specifies the limitation of evaluating at a finite list
of arguments, as we do in Subsection~\ref{ssec:theta1951}.

Let $d=[F:\Q]$ and let $r$ be an irreducible two-dimensional
Artin representation. For a fixed unitary $\chi$ put
\[
 \mathcal L_\chi(s)=A_\chi^{s/2}\Lambda_F(s,r,\chi),\qquad
 \Theta_\chi(t)=\frac1{2\pi i}
         \int_{(2)}\mathcal L_\chi(s)t^{-s}\,ds\quad(t>0).
\]
Here $A_\chi>0$ can be any fixed scale for this character.
For example one may take the arithmetic conductor including
discriminant factors.

\begin{theorem}\label{thm:thetasample}
Fix any $c>0$. Then $r$ has a match if and only if for
each unitary $\chi$ unramified at the finite places
we have
\begin{equation}\label{eq:thetasample}
 \frac1J\sum_{j=1}^J
   e^{-c\sqrt j/2}\left|\Theta_\chi(e^{-c\sqrt j})\right|
       \longrightarrow 0 .
\end{equation}
No uniformity in $\chi$ is required. For $F=\Q$ the
single choice $\chi=1$ suffices.

In fact put $H(y)=e^{-y/2}\Theta_\chi(e^{-y})$,
$y_j=c\sqrt j$ for $j\ge1$, and fix $R>5d$. It suffices
for each required character to have an unbounded sequence
of $Y$ along which
\begin{equation}\label{eq:sampleblock}
 \sum_{\ell\in\Z}
  \ \max_{u\in[\ell,\ell+1]}
    \left|\sum_{\substack{|y_j-Y|\le R\log Y\\
                    \ell\le y_j<u}} H(y_j)\right|
                          =o(Y\log Y).
\end{equation}
Thus even a vanishing mean of $|H|$ on these isolated
blocks, of size $\asymp Y\log Y$, suffices. The spacing
constant, block width constant and sequence may depend on
$\chi$.
\end{theorem}

\begin{proof}
We first record strip bounds. The integral for $H$
defines a holomorphic function in $|\Im y|<\pi d/2$.
Indeed the archimedean factors consist of $2d$ real
gamma factors after splitting each complex factor into
two real ones, with fixed shifts. Stirling's formula
\cite[\S5.11(i)--(ii)]{DLMF} gives exponential decay
$e^{-\pi d|\Im s|/2}$ times a fixed polynomial on every
fixed line to the right of one. The Euler product at
the finite places converges absolutely there by unitarity.
In particular, for $0<a<\pi d/2$,
\[
       |H(y)|\ll_a e^{3\Re y/2}\qquad (|\Im y|\le a).
\]
All constants here may depend on the representation and
the fixed twist.

If $\mathcal L_\chi$ is entire it is of finite order by
the quotient argument in Proposition~\ref{prop:twists}.
The functional equation and Stirling's formula give
exponential decay up to polynomial factors also on
$\Re s=-1$. The function decays faster than every negative
power of $|\Im s|$ throughout the closed strip between
$-1$ and $2$. To see this multiply by $(3+s)^m$ and
$\exp(\epsilon(-1)^{k+1}s^{2k})$ with $2k$ above the
order and $0<\epsilon<1$. On the vertical edges the latter
factor is bounded uniformly in $\epsilon$ because the
real part of $(-1)^{k+1}s^{2k}$ is bounded above there.

It dominates the growth on the horizontal edges of
expanding rectangles for fixed $\epsilon$. Apply the
maximum principle, let $\epsilon\downarrow0$, and take
$m$ arbitrarily large. Thus shifting to $-1$ gives
$H(y)\ll e^{-3y/2}$ as $y\to+\infty$. This proves
necessity of both estimates by Proposition~\ref{prop:twists}.
Conversely \eqref{eq:thetasample} implies
\eqref{eq:sampleblock} on some sequence. Indeed, partition
$[X,2X]$ into $\gg X/\log X$ equal intervals of lengths
between $3R\log X$ and $4R\log X$. The total of $|H(y_j)|$
on them is $o(X^2)$, so take $Y$ at the centre of an
interval with least sum, assigning any endpoints just once.
For large $X$ its interior contains the desired block.

\smallskip\noindent\emph{Growth to the right of the poles.}
Suppose now that $\mathcal L_\chi$ has poles. By
Lemma~\ref{lem:classification}, Langlands--Tunnell and
Proposition~\ref{prop:twists} the projective image must
be $A_5$. Use \eqref{eq:inductionanalytic}, writing
\[
              \mathcal L_\chi(s)=b B^s P_\chi(s)/Q_\chi(s)
              \qquad(b\ne0,\ B>0).
\]
By Theorem~\ref{thm:zeros} and its proof the functions
in the ratio are entire Hecke completions of absolute
degrees $12d,10d$. Put $\beta=\sup_\rho\Re\rho$ over poles
of $\mathcal L_\chi$. They are in $0<\Re s<1$ and reflection
gives $1/2\le\beta\le1$.

For any $0<\eta<1/4$ we claim that in
$\beta+\eta\le\Re s\le2$
\begin{equation}\label{eq:thetaquot}
       |\mathcal L_\chi(s)|
        \ll_\eta (2+|\Im s|)^C e^{-\pi d|\Im s|/2}.
\end{equation}
For either Hecke completion of degree $n$ we have the
analogous upper bound with exponential $e^{-\pi n|\Im s|/4}$
in any fixed strip. Indeed each has finite order
\cite[\S3.1, p.~5]{Thorner}, after a fixed translation
removing a norm power. On the two edges of a larger
strip, lying to the right of one and to the left of
zero respectively, use absolute convergence, the
functional equation and Stirling's formula. For the
interior apply the rectangle argument above to the
completion times $e^{\pm i\pi n s/4}(s+C_0)^{-m}$
for $-C_0$ outside the larger strip and $m$ sufficiently
large. On $\Re s=2$ we have a lower bound of the same
exponential size up to polynomial losses, since the
inverse Euler product is absolutely convergent there
and the gamma factors are nonzero.

On a disk centred at $2+iT$, multiply the two completions
by $e^{\pi n |T|/4}$ for their respective degrees.
Use an outer radius between $2-\beta-\eta/2$ and
$2-\beta-\eta/4$ avoiding zeros on the circumference.
The scaled functions are bounded by powers of $2+|T|$
and the scaled denominator at the centre is bounded
below by a negative power. Their quotient is holomorphic
throughout the disk by definition of $\beta$, even at
common zeros. Its boundary mean of $\log^+$ is
$O_\eta(\log(2+|T|))$ by the mean inequality for the
logarithm of the denominator, exactly as in the proof of
Proposition~\ref{prop:twists}. The Poisson bound on the
concentric disk of radius $2-\beta-\eta$ therefore
bounds the scaled quotient by a power of $2+|T|$ there.
Undoing the scalings proves \eqref{eq:thetaquot}. Moving
the line to $\beta+\eta$ proves
\begin{equation}\label{eq:striptheta}
 |H(y)|\ll_{a,\eta}e^{(\beta-1/2+\eta)\Re y}
                 \qquad(|\Im y|\le a<\pi d/2).
\end{equation}

\smallskip\noindent\emph{Isolating one pole.}
Fix $a\in(0,\min(\pi d/2,c/3))$ and put $g=4\pi a/c^2$.
Take $\eta<\min(1/4,g/4)$ and choose a pole $\rho$
with $\Re\rho\ge1/2$ and $\Re\rho>\beta-g/4$.
Write $m=\ord_\rho Q_\chi$ and let $k$ be the pole order
of $\mathcal L_\chi$ at $\rho$, so $m\ge k\ge1$.
Use the entire function $D(s)=Q_\chi(s)/(s-\rho)^m$
and its transform
\[
              K(w)=\frac1{2\pi i}\int_{(2)}
                            D(s)e^{(s-1/2)w}\,ds .
\]
For $|\Im w|\le a$ both $K$ and $K'$ decay faster than any
exponential in $|\Re w|$ by moving the contour to arbitrary
fixed lines. Quantitatively, for $U\ge2$ large,
\begin{equation}\label{eq:sampletail}
 |K(w)|+|K'(w)|
 \ \le\ \exp\big(5dU\log U+O(U)-(U-1/2)|\Re w|\big).
\end{equation}
Use the line $U$ or $1-U$ according to the sign of
$\Re w$, and the functional equation on the latter.
On the right line the Euler product is uniformly bounded.
Each real gamma factor with fixed shift at $U+iv$ is
$\ll e^{O(U)}(U+|v|)^{U/2+O(1)}e^{-\pi |v|/4}$
by Stirling's formula, using
$|v|(\pi/2-\arctan(|v|/U))\le U$. The conductor and
functional equation factors contribute $e^{O(U)}$. After taking
all $10d$ factors there remains exponential decay in
$|v|$ even with the weight $e^{a|v|}$. For any fixed
$\epsilon>0$,
\[
 (U+|v|)^{5dU+O(1)} e^{-\epsilon |v|}
          \le \exp(5dU\log U+O_\epsilon(U))
\]
by maximizing in $|v|/U$. Keeping a small part of this
decay for integration proves the estimate, including
the derivative.

The convolution on the real line satisfies
\begin{align*}
 (H*K)(x)
  &=\frac1{2\pi i}\int_{(2)}
       bB^s \frac{P_\chi(s)}{(s-\rho)^m}e^{(s-1/2)x}\,ds\\
  &=e^{(\rho-1/2)x}W(x)+O(e^{-3x/2})\qquad(x\to+\infty),
\end{align*}
where $W$ is a nonzero polynomial of degree $k-1$. For
the first equality insert the integral for $H$ and use
$\int_\R K(u)e^{-(s-1/2)u}du=D(s)$ on $\Re s=2$.
For this inversion insert $e^{-\epsilon u^2}$ and use
the defining integral for $K$. The resulting convolution
in $\Im s$ is against
$e^{-v^2/(4\epsilon)}/\sqrt{4\pi\epsilon}$, which has
mass one and concentrates at zero. The Gaussian formula
follows from the real Gaussian integral by differentiation
in frequency and integration by parts. All interchanges
are absolutely convergent with the inserted factor, and
the limit follows by the bounds already proved. For the
second equality shift to $-1$. There is only the pole
at $\rho$, of order $m-\ord_\rho P_\chi=k$. In particular
for $\lambda=\Re\rho-1/2$,
\begin{equation}\label{eq:thetalower}
          |(H*K)(x)|\gg e^{\lambda x}x^{k-1}.
\end{equation}

\smallskip\noindent\emph{Quadrature on just one block.}
Fix $0<\delta<R-5d$. Take $Y$ large and
$|x-Y|\le\delta\log Y$. Put $J_Y=\{j:|y_j-Y|\le R\log Y\}$.
We claim, uniformly in this range, that for some $\alpha>0$
\begin{equation}\label{eq:sampleres}
 (H*K)(x)=
 \sum_{j\in J_Y} \frac{c^2}{2y_j}H(y_j)K(x-y_j)
                        +O(e^{(\lambda-\alpha)Y}).
\end{equation}
Take left and right endpoints $u_-,u_+$ of the form
$c\sqrt{l+1/2}$, $l$ integral, just before the first and
just after the last point $y_j$ with $j\in J_Y$, respectively.
They are $Y\pm R\log Y+O(1/Y)$. The convolution tails
outside these endpoints and the integrals along the
end segments $u_\pm+i[-a,a]$ are
$O(e^{-\alpha_0Y\log Y})$ for some $\alpha_0>0$.
Indeed take $U=Y$ in \eqref{eq:sampletail}. At the
ends the real distance to $x$ is at least
$(R-\delta)\log Y-O(1/Y)$ and $R-\delta>5d$.
Farther out on the real line the extra decay rate
$Y-1/2$ absorbs the growth of $H$ in \eqref{eq:striptheta}.

Integrate
\[
       \pi\cot(\pi w^2/c^2) H(w)K(x-w)
\]
counterclockwise around this rectangle, dividing by
$2\pi i$. Its residues are the summands in
\eqref{eq:sampleres}. On the end segments the cotangent
is bounded since $\Re(w^2/c^2)$ stays within $1/9$ of
a half-integer. On the bottom and top at $w=u\mp ia$
it is respectively $i+O(e^{-gu})$ and $-i+O(e^{-gu})$
by the exponential formula. The constant terms give
half the convolution each by moving back to the real
segment. The error is at most
\[
     O\big(\exp((\beta-1/2+\eta-g)Y+O(\log Y))\big)
\]
by \eqref{eq:striptheta} and boundedness of $K$ in the
strip. Since $\beta-1/2+\eta-g<\lambda-g/2$ this proves
\eqref{eq:sampleres}.

Write $M_\ell$ for the maximum in
\eqref{eq:sampleblock}. On $[\ell,\ell+1]$ meeting
the block, the function
$c^2K(x-u)/(2u)$ and its derivative in $u$ are
$\ll Y^{-1}e^{-|x-\ell|}$ by \eqref{eq:sampletail}
with $U$ fixed. Partial summation thus bounds the
absolute value of the discrete sum in
\eqref{eq:sampleres} by
\[
                 \frac{C}{Y}\sum_\ell
                         M_\ell e^{-|x-\ell|}.
\]
On the other hand its modulus is
$\gg e^{\lambda x}Y^{k-1}$ by \eqref{eq:thetalower},
since the error in \eqref{eq:sampleres} is smaller
uniformly. Integrate over $Y\le x\le Y+\delta\log Y$
to conclude
\begin{equation}\label{eq:sampleobstruction}
            \sum_\ell M_\ell
                  \gg e^{\lambda Y} Y^k\log Y .
\end{equation}
This contradicts \eqref{eq:sampleblock} even for
a simple pole with real part $1/2$. Thus each such
completion is entire. Apply Proposition~\ref{prop:twists}
with $D=1$, or Corollary~\ref{cor:booker} for the single
character $\chi=1$ over $\Q$.
\end{proof}

The argument proves more for any fixed twist admitting
poles. For each $c>0$ and $R>5d$,
\[
     \lim_{Y\to\infty}\frac1Y\log\!
       \left(\frac{\sum_\ell M_\ell}{Y\log Y}\right)
                      =\beta-\tfrac12 .
\]
Indeed the upper bound follows from \eqref{eq:striptheta}
with $\eta$ arbitrarily small and the lower bound from
\eqref{eq:sampleobstruction} with $\Re\rho$ arbitrarily
close to $\beta$. Neither attainment of the supremum
nor a bound for individual residues is needed.

\begin{corollary}\label{cor:sampledamping}
In \eqref{eq:sampleblock} one can instead use the condition
\[
  \sum_{j\in J_Y}|A_j|=o(Y^2\log Y),\qquad
  A_j=\sum_{\substack{i\in J_Y\\i\le j}}
                   e^{y_i-y_j}H(y_i).
\]
\end{corollary}
\begin{proof}
In case of a match the estimates in the proof of
Theorem~\ref{thm:thetasample} imply the condition.
In fact \eqref{eq:sampleblock} alone implies it. Partition
each inner sum at the integers. Partial summation in each
piece gives $|A_j|\ll\sum_{\ell\le y_j}
e^{\ell-y_j}M_\ell$. Each unit interval has $O(Y)$
points $y_j$, so the sum over $j$ is
$O(Y\sum_\ell M_\ell)$.

For the converse use \eqref{eq:sampleres} in the presence
of a pole. Put $f_j=c^2K(x-y_j)/(2y_j)$ and $b=\max J_Y$.
Then the discrete sum in that formula equals
\[
    A_b f_b+\sum_{\substack{j\in J_Y\\j<b}}
       A_j\big(f_j-e^{y_j-y_{j+1}}f_{j+1}\big).
\]
The first term is $O(e^{-\epsilon Y\log Y})$ for some
$\epsilon>0$ by the endpoint estimate, since $A_b$
grows at most exponentially in $Y$ by \eqref{eq:striptheta}.
The difference in parentheses is
$O(Y^{-2}e^{-|x-y_j|})$, using the derivative estimate
before \eqref{eq:sampleobstruction} and the spacing
$y_{j+1}-y_j=O(1/Y)$. Integration as there gives
$\sum_{j\in J_Y}|A_j|\gg e^{\lambda Y}Y^{k+1}\log Y$,
a contradiction.
\end{proof}

\begin{corollary}\label{cor:logblock}
In Theorem~\ref{thm:thetasample} and
Corollary~\ref{cor:sampledamping} the endpoint $R=5d$
also suffices. For an individual twist for which the
supremum of real parts of poles, if poles exist, is
attained, it suffices to take a block of radius
$R\log\log Y$, $R>5d$, replacing the normalizing
$\log Y$ on the right of each condition also by $\log\log Y$.
This last case includes any twist whose poles all lie on
$\Re s=1/2$.
\end{corollary}
\begin{proof}
We sharpen the bound for $H$ near its abscissa. On the
disk with centre $2+iT$ and radius four, use the scaled
numerator and denominator of the proof of
\eqref{eq:thetaquot} and write $z=s-2-iT$. Put
$L=\log(2+|T|)$. Both functions have modulus at most
$e^{CL}$, and the denominator has modulus at least
$e^{-CL}$ at zero. It has $O(L)$ zeros in $|z|\le3$,
counted with multiplicity. Indeed each such zero $b$
contributes at least $\log(4/3)$ to the difference
between the log upper bound and the log value at
zero by removing the factors $4(z-b)/(16-\bar b z)$
and applying the maximum principle.

Choose $r$ between $5/2$ and $3$ with no denominator
zero on the circumference. Remove from the denominator
all factors $r(z-b)/(r^2-\bar b z)$ for zeros inside this
disk. The quotient $Q_0$ has modulus at most $e^{CL}$ by
the boundary bound and has no zeros. The nonnegative
harmonic function $CL-\log|Q_0|$ is $O(L)$ at zero
and hence throughout $|z|\le2$ by the Poisson formula
with kernel bounded by $(r+2)/(r-2)$. Thus
$|Q_0|\ge e^{-C'L}$ there. Remove the common factors
from the numerator as well. Its corresponding upper
bound persists. For a remaining denominator factor
the associated zero is a pole, so on $|z|\le2$ and
$\Re s\ge\beta+\eta$ the factor has modulus at least
$\eta/5$. Consequently the power on $2+|\Im s|$ in
\eqref{eq:thetaquot} can be taken as
$C''(1+\log(1/\eta))$, with uniform implied constant.

Taking $\eta=1/Y$ gives, throughout $|\Im w|\le a$,
\[
 |H(w)|\le
 \exp\big((\beta-1/2+1/Y)\Re w+O(\log Y\log\log Y)\big).
\]
Indeed the remaining vertical integral is bounded by
integrating $(2+|t|)^{O(\log Y)}e^{-(\pi d/2-a)|t|}$,
which gives this estimate by maximizing against half
the exponential decay.

If the supremum is attained take $\Re\rho=\beta$.
For the smaller radius choose $p>1$ and $\delta>0$
with $5dp<R-\delta$. Repeat the quadrature using
$|x-Y|\le\delta\log\log Y$ and $U=(\log Y)^p$ in
\eqref{eq:sampletail}. On the end segments the
exponent there is at most
\[
      (5dp-R+\delta)U\log\log Y+O(U).
\]
Thus, including $H$, the ends and tails are
$o(e^{(\beta-1/2)x})$, uniformly. For example,
on the real tails one integrates an additional
$e^{-(U-2)l}$ at distance $l$ past an endpoint.
The horizontal errors still save an exponential in $Y$.
This is sufficient for the same discrete lower bound
since $\lambda=\beta-1/2$. Integrating over the
shorter interval gives \eqref{eq:sampleobstruction}
and its damped analogue with the stated change of
normalization. The same proof with $U=(\log Y)^2$
and $|x-Y|\le d\log Y$ covers radius $5d\log Y$
in this attained case.

If the supremum is not attained then $\beta>1/2$ by
reflection. For radius $5d\log Y$ take $x=Y$ and
$U=qY$, with $q>0$ a sufficiently small fixed constant.
On the end segments the exponent in \eqref{eq:sampletail}
is at most
\[
                (5d\log q+C)qY+O(\log Y).
\]
Here $C$ may be fixed before choosing $\rho$, since on
the two displaced lines $|s-\rho|\ge1$ and the factor
$(s-\rho)^{-m}$ can be bounded by one. Choose $q$ to
make the coefficient negative. Hence for some
$\epsilon>0$ independent of $\rho$ the ends and tails,
including $H$, have size at most
$e^{(\beta-1/2-\epsilon)Y}$. The same estimate, after
decreasing $\epsilon$, holds for the last damped term
$A_b f_b$ by the identical kernel bound at the last
point and the growth bound for the $O(Y\log Y)$
summands. Choose $\rho$ with $\lambda>0$ sufficiently
close to $\beta-1/2$ to absorb these errors and the
horizontal error. Now \eqref{eq:thetalower} at $x=Y$
alone gives $\sum M_\ell\gg e^{\lambda Y}Y^k$ and
$\sum|A_j|\gg e^{\lambda Y}Y^{k+1}$. Exponential
growth contradicts either proposed estimate.
\end{proof}

One may use only one representative per family
$\chi\nu^{i\tau}$, since translating preserves entireness.
The countability modulo these translations follows by
recording the finitely many real signs, the integral
angular exponents at the complex places and the values
of the logarithmic linear functional modulo $2\pi$
prescribed by these choices on a basis of the unit lattice.
For fixed angles the radial vectors thus differ, after
removing the common norm direction, by the dual lattice
times $2\pi$. Each full archimedean prescription has
only finitely many finite-unramified extensions, since
their ratios factor through the class group.

For instance $c=\pi$ works over every number field.
For that choice only $O(1+\log^2 X)$ arguments in
$[X^{-1},1]$ enter the criterion for each fixed character.
The criterion requires the limiting bound as $X$ grows.

\section{Radial and angular exponents of the twists}\label{sec:exponents}
\sectionopening{In this section, we determine which archimedean exponents of the twists must be considered. When $F$ has at least two archimedean places, the twists with exponents in finitely many translates of the subspaces attached to subfields with fewer archimedean places may be omitted (Theorem~\ref{thm:radial}).
\par
A twist with nonparallel radial exponents is separated from parallel comparisons on rational primes (Theorem~\ref{thm:parallel} and Corollary~\ref{cor:paralleldiv}), also by comparisons with algebraic Weil parameters (Proposition~\ref{prop:weilcost} and Corollary~\ref{cor:parallelcone}). We then show that without a match the twists with a pole have Zariski dense radial and angular exponents, and give the criterion with polynomial multipliers (Theorems~\ref{thm:zarpoles} and~\ref{thm:polymult}), whose proof at one archimedean place is completed in Subsection~\ref{ssec:germcriterion}.}
\subsection{Which radial exponents are needed?}
\label{ssec:radial}
\sectionopening{In this subsection, we omit radial parameters in finitely many translates of subspaces arising from subfields with fewer archimedean places. Theorem~\ref{thm:radial} applies when $s_F\ge2$.}

There is a further restriction independent of the holomorphy
preprints. Let $\Omega$ be the group of unitary idele class
characters unramified at all finite places. Write $s_F$ for
the number of archimedean places. On each positive radial
subgroup a unitary character $\chi$ has the form $|x|_v^{it_v}$, with $|\cdot|_v$
normalized (so $|z|_v=z\bar z$ at complex $v$).
Its vector of exponents modulo simultaneous translation is
\[
       t(\chi)=[(t_v)_{v\mid\infty}]
        \ \in\ V_F=\R^{s_F}/\R(1,\ldots,1).
\]
For a subfield $F_0\subset F$ let $V(F_0)\subset V_F$ consist
of the vectors constant over each archimedean place of $F_0$.
This is the image of $V_{F_0}$ under the linear map on radial
exponent spaces induced by the norm.

\begin{theorem}\label{thm:radial}
Assume $s_F\ge2$. Fix any unitary idele class character $\eta$
and a finite union $W$ of translates of $V(F_0)$ with
$s_{F_0}<s_F$, allowing different $F_0$. For any irreducible
two-dimensional $r$ the following condition is equivalent to
a cuspidal match. The function $\Lambda_F(s,r,\eta\chi)$
is entire for every $\chi\in\Omega$ with $t(\eta\chi)\notin W$.
In particular one may omit any finite list of vectors in $V_F$
with all possible angular characters above them.

If there is no match, there must be poles for infinitely many
distinct vectors outside $W$, for each prescribed $\eta$.
One may also include a common polynomial $D_\chi$ as in
Proposition~\ref{prop:twists} in the condition on entireness.
\end{theorem}
\noindent In the proof below the polynomial $D(s,\omega)$ of
\cite[Theorem 1.1]{BK} (built from the polynomials $D_\chi$ of
Proposition~\ref{prop:twists}) vanishes identically at the omitted
twists, typically for infinitely many $\omega$.
\cite[Theorem 1.1]{BK} allows this as stated. Its only condition on the
coefficients, in the notation of \cite{BK}, is that $A(\mathfrak c)\ne0$ for at least one
$\mathfrak c\supseteq\mathfrak m$, and its holomorphy hypothesis is that
$D(s,\omega)\Lambda(s,\pi\otimes\omega)$ continue to an entire function
of finite order whenever $\omega$ is unramified at every finite place
\cite[Theorem 1.1, p.~987]{BK}. The proof works linearly with the test
vector $\xi_D=\sum A(\mathfrak c)\xi_{\mathfrak c}$, whose Mellin
transforms are $D(s,\omega)\Lambda(s,\pi\otimes\omega)$ times an
archimedean factor \cite[\S3.2]{BK}, and never divides by
$D(s,\omega)$. The pole separation required in \cite[Lemma 2.4]{BK}
is proved directly for these parameters in the proof of
Proposition~\ref{prop:twists}, including after twisting by $\eta$.
Theorem~\ref{thm:radial}, and the results below that apply it, use \cite[Theorem 1.1]{BK} in exactly the form just described. In particular they use that $D$ may vanish identically at the omitted twists. This is the form proved in \cite{BK} (accepted version, Theorem 1.1 and \S\S2.1, 3.2): the proof inducts on the level and only assumes that some coefficient $A(\mathfrak c)$ is nonzero.

\begin{proof}
First one may replace $\Lambda_F(s,r,\chi)$ in criterion
(3) of Proposition~\ref{prop:twists} by
$\Lambda_F(s,r,\eta\chi)$. Apply the converse theorem to
the same local representations twisted throughout by $\eta$.
These remain irreducible, admissible and generic, their central
character is multiplied by the automorphic character $\eta^2$,
and the analytic hypotheses for arbitrary twists simply
reindex by $\eta$. The argument for finite order of an entire
product is unchanged. Untwist the automorphic conclusion before
using the mean to exclude a pair.

Consider one translate in $W$ and put $d=[F:F_0]$. We shall
construct distinct integral ideals $\mathfrak a,\mathfrak b$
with equal absolute norms such that for all $\theta\in\Omega$,
\begin{equation}\label{eq:annihilator}
   t(\theta)\in V(F_0)\quad\Longrightarrow\quad
                \theta(\mathfrak a/\mathfrak b)^{2d}=1 .
\end{equation}
For an unramified character its value on a fractional ideal
is given by its finite part on an idele with that ideal.

Take a normal closure $M\subset\C$ of $F$ over $\Q$, with
group $G$ and complex conjugation $c$. Choose a rational prime
splitting completely in $M$, a prime $\mathfrak P$ above it
and $\alpha$ generating $\mathfrak P^h$ for $h$ the class
number of $M$ \cite[Theorems 8.31 and 4.3]{ANT}. For $a\in G$
write $\mathfrak p_a$ for $a^{-1}\mathfrak P$ contracted to
$F$. Choose $a,b$ whose restrictions to $F$ represent distinct
archimedean places over a common archimedean place of $F_0$,
possible by $s_{F_0}<s_F$. Put
\[
       \mathfrak a=(\mathfrak p_a\mathfrak p_{ca})^h,\qquad
       \mathfrak b=(\mathfrak p_b\mathfrak p_{cb})^h .
\]

These ideals have the same norm to $F_0$ and are distinct,
since the prime has trivial decomposition group and the pairs
$\{a|_F,ca|_F\}$ and $\{b|_F,cb|_F\}$ are distinct as archimedean
places of $F$ but have the same restriction to $F_0$. In detail, equality of two contractions
to a subfield is equivalent to equality of the respective
embeddings on that subfield, since the primes above the
contraction are conjugate over it and have trivial stabilizer.
All the residue degrees are one.

Here is the angular calculation needed for \eqref{eq:annihilator}.
If $\lambda\in\Omega$ has radial exponents all zero, then
for $y\in M^\times$,
\[
          \lambda\big(N_{M/F}((y))\big)^2
                      =\prod_{g\in G}g(y)^{n_g},
   \qquad n_g\in\Z,\quad n_{cg}=-n_g .
\]
Indeed on principal ideals the finite value is inverse to the
archimedean value. Squaring eliminates real signs and replaces
each angular factor by an integral power of the ratio of a
complex embedding to its conjugate. On units the displayed
monomial equals one. Apply any $\sigma\in G$ to this unit
identity and take logs of absolute values. The unit logarithms
of $M$ span the sum-zero hyperplane, with complex coordinates
counted twice \cite[Theorem 5.9, p.~88]{ANT}. Since the sum of
the $n_g$ is zero, in the totally imaginary case this gives
\[
         n_{\sigma^{-1}c\sigma g}=-n_g
                         \quad(g,\sigma\in G).
\]
Indeed the sums of the exponents on each conjugate pair after
applying $\sigma$ must be constant, and hence zero. In the
totally real case all $n_g$ already vanish. Thus multiplication
on the right by any conjugate of $c$ also negates the exponent,
by conjugating that element by $g$.

Take $y=a^{-1}(\alpha\,c(\alpha))$. It is fixed by
$a^{-1}ca$, so the monomial is one by pairing right translates,
or directly if $c=1$. As $N_{M/F}((y))=\mathfrak a$, this
shows $\lambda(\mathfrak a)^2=1$, and likewise for
$\mathfrak b$.

For $\theta$ as in \eqref{eq:annihilator} apply this to
\[
          \lambda=\theta^d/
            \big((\theta|_{\A_{F_0}^{\times}})\circ N_{F/F_0}\big).
\]
The radial exponents of $\lambda$ vanish. At an archimedean
place of $F_0$ the restricted exponent is the sum of those
above, weighted by the local degrees, hence is $d$ times the
common value there. This also explains the use of the squared
complex absolute value. Since $\mathfrak a,\mathfrak b$ have
equal norm to $F_0$, we obtain \eqref{eq:annihilator}.

If $\chi_0\in\Omega$ is such that $t(\eta\chi_0)$ lies in
the chosen translate, apply \eqref{eq:annihilator} to
$\theta=\chi/\chi_0$ for every other $\chi$ giving a vector
in that translate. With $X_{\mathfrak a}$ the monomial
indexed by the prime factorization of $\mathfrak a$, form
\[
           X_{\mathfrak a}^{2d}
              -\chi_0(\mathfrak a/\mathfrak b)^{2d}
                                      X_{\mathfrak b}^{2d}.
\]
This is a nonzero polynomial, and its substitution for every
such $\chi$ vanishes identically in $s$ because the two norms
are equal. A translate containing no such vector needs no factor.
Multiply these polynomials over the finitely many translates
and by any original $D$.

The result meets the nonvanishing condition in
\cite[Theorem 1.1, p.~987]{BK}, which concerns the ideal
coefficients before substitution. At omitted twists the product
with the meromorphic completion is identically zero, hence
entire. This proves sufficiency. Necessity follows by twisting
a match. To see the infinitude assertion, add finitely many
vectors to $W$ as translates of $V(\Q)=0$.
\end{proof}

\subsection{Separating a missing twist on rational primes}\label{ssec:parallel}
\sectionopening{In this subsection, we use the decay in \eqref{eq:parallelcross} to distinguish a missing twist from the comparison sums of Theorem~\ref{thm:parallel}.}

We show that the nonparallel directions in Theorem~\ref{thm:radial}
are already visible after grouping primes of the same absolute
norm. We allow the comparison field, the characters and the
coefficients to vary with the interval. In particular, a comparison
may use subfields and overfields that change in every interval.

Fix an irreducible two-dimensional Artin representation $r$ over
$F$, and a unitary Hecke character $\chi$ with
$t(\chi)\ne0$ in $V_F$. Write $d=[F:\Q]$. For a number field $K$
and a unitary Hecke character $\lambda$ of $K$ put
\[
  b_p(K,\lambda)=\sum_{\substack{w\mid p\\ f_w=1}}\lambda(w),
  \qquad
  A_p=\sum_{\substack{v\mid p\text{ in }F\\ f_v=1}}
                    \tr r(\Frob_v)\chi(v).
\]
Here $\lambda(w)$ denotes the value on a uniformizer,
and one may put each sum equal to zero at the rational primes
ramified in its data, including the discriminant of the field.
The comparison sequences are
\begin{equation}\label{eq:parallelclass}
     B_p=\sum_j c_j b_p(K_j,\lambda_j),\qquad
           c_j\in\C,\quad t(\lambda_j)=0\text{ in }V_{K_j},
\end{equation}
with finitely many terms. Common imaginary norm powers,
real signs and arbitrary complex angular exponents are permitted.
This class contains the degree-one prime traces of all Artin
representations over all number fields up to finitely many primes.
Indeed the cyclic induction argument in the proof of
Theorem~\ref{thm:cyclic} gives such an expression, as does the
same argument after a twist by any one of the permitted characters.

For $l>0$ fixed use the positive functional
\[
  E_P(U)=\frac{Pe^{-P}}{e^l-1}
               \sum_{P\le\log p<P+l}U_p .
\]
The height used below employs the primitive finite conductor
$\mathfrak f_\lambda$ and $[K:\Q]$ real gamma shifts $\mu_\nu$,
splitting each complex factor in two. With $d_K$ the absolute
discriminant, take
\begin{equation}\label{eq:parallelheight}
 \begin{aligned}
 h&\ge\max_j[K_j:\Q],\qquad H\ge\max\{h,1\},\\
 H&\ge 1+\log(d_{K_j}N\mathfrak f_{\lambda_j})
             +\sum_\nu\log(3+|\mu_{\nu,j}|)\quad\text{for each }j,\\
 R&=\min\{P/H,\sqrt{P/(h+1)}\},\qquad C_B=\sum_j|c_j|.
 \end{aligned}
\end{equation}

\begin{theorem}\label{thm:parallel}
There is a constant $m\ge1$, with $m=1$ for real quadratic $F$,
such that $E_P(|A|^2)\to m$. For $R$ sufficiently large,
\begin{equation}\label{eq:parallelcross}
         |E_P(A\overline B)|\ll C_B e^{-cR}
\end{equation}
with $c>0$ and all constants depending only on $F,r,\chi,l$.
Consequently whenever $R\to\infty$ and $\log(1+C_B)=o(R)$,
\begin{equation}\label{eq:paralleldist}
 \begin{aligned}
  E_P(|A-B|^2)&=m+E_P(|B|^2)+o(1),\\
  E_P(|A-B|)&\ge m/(2d)-o(1).
 \end{aligned}
\end{equation}
Over a real quadratic field there is a stronger optimal comparison,
valid for every fixed $1\le q<\infty$ under the same conditions,
\begin{equation}\label{eq:parallelbest}
     \liminf_{P\to\infty}
      \big\{E_P(|A-B|^q)-E_P(|A|^q)\big\}\ge0 .
\end{equation}
In particular setting $B=0$ attains this bound even when the
comparison is allowed to depend on the interval.
\end{theorem}

\begin{proof}
\emph{An estimate for one line.}
Let $D$ be any field and $\xi$ a unitary Hecke character of $D$
whose square is not an imaginary norm power. Use $h,H$ as in
\eqref{eq:parallelheight} for this one character. We claim
\begin{equation}\label{eq:oneunequal}
       E_P(b(D,\xi))\ll_l e^{-c_l R}.
\end{equation}
In this estimate and below a subscript $p$ is suppressed inside
$E_P$. We give the uniformity argument since the possible real
zeros of the comparison functions themselves need no bound.

Apply Theorem~\ref{thm:sharpinterval}, proved below, with
$L=L_D(s,\xi)$ and positive majorant $\zeta_D$. The logarithmic
coefficients of \eqref{eq:dscomp} are
$\xi(w)^k(Nw)^{-k}/k$ at $k\log Nw$ for $k\ge1$, using zero
at ramified places. One may take the exceptional list empty
and $\epsilon_0=1$. The primitive completions have the required
order, reflection and nonvanishing at the endpoints by
\cite[\S3.1, p.~5]{Thorner} and the vertical translation
described in the proof of Lemma~\ref{lem:means}. In particular
there is no pole for either $\xi$ or $\xi^2$. For $\xi^2$
the conductor divides that of $\xi$, and the absolute values
of its gamma shifts are at most twice those for $\xi$ plus two.
Indeed a real sign may disappear and each angular and imaginary
exponent doubles. The parameters of \eqref{eq:dsheight} for
all three functions can therefore be taken to be $O(H),h$.

To verify a gap also for real zeros, put
$U(y)=H+(h+1)\log(3+|y|)$. If $\beta+iy$ is a zero for $\xi$,
use $s=1+u$, $0<u<1$, and write $D_\psi=-L_D'/L_D$ for
the finite logarithmic derivative with character $\psi$.
The identity in \eqref{eq:movder}, applied to each of the three
completions, gives
\[
 0\le 3D_1(s)+4\Re D_\xi(s+iy)+\Re D_{\xi^2}(s+2iy)
  \le \frac3u-\frac4{1+u-\beta}+O(U(y)).
\]
At the unramified powers the lower bound follows from
$3+4\cos x+\cos(2x)\ge0$. At a ramified power of $\xi$ the
zeta coefficient still dominates the last term. In the upper
bound every discarded zero has the same favorable sign, by the
real-part identity there, which uses reflection with complex
conjugation and works for nonreal characters. Take $u=c_0/U(y)$
with $c_0>0$ sufficiently small. This excludes
$1-\beta\le u/10$, even for $y=0$. Thus a fixed sufficiently
small $a$ leaves the real-zero sum of \eqref{eq:sharpinterval}
empty. In that formula terms with $kf(w/p)\ge2$ have
$p\le e^{(P+l)/2}$ and total absolute contribution
$O_l(hP^2 e^{-P/2})$, by counting the places and powers
over each such prime. Primes dividing $d_D N\mathfrak f_\xi$
have $\log p\le H<P$. This proves \eqref{eq:oneunequal}.

\smallskip\noindent\emph{Products and a change of field.}
For two characters $\alpha,\lambda$ over $E,K$, respectively,
\begin{equation}\label{eq:paralleltensor}
 b_p(E,\alpha)b_p(K,\lambda)=
 \sum_{D} b_p(D,\alpha_D\lambda_D),
 \qquad E\otimes_\Q K=\prod_D D,
\end{equation}
away from the primes dividing the two discriminants or finite
conductors. Each factor comes with its two maps from $E,K$,
and the subscript denotes pullback by the corresponding norm.
Indeed unital $\Q$-algebra maps from the tensor product to
$\Q_p$ are pairs of maps from the
two factors $E,K$ to $\Q_p$. Each map factors through a unique
field $D$. At the primes considered these maps of fields
correspond to primes with completion $\Q_p$. This is exactly
the degree-one condition, and the local norms preserve the
uniformizer $p$ there. The same argument works with Artin traces,
restricting the representations along the two maps and tensoring.
Different choices of separable closures give the same traces.

If $E,\alpha$ are fixed and $K,\lambda$ are one of the terms
in \eqref{eq:parallelclass}, the number of factors is at most
$[E:\Q]$ and their degrees are at most $[E:\Q]h$.
For $\alpha_D\overline{\lambda_D}$ one may take heights
$O_{E,\alpha}(H)$ uniformly. In fact
\[
 \prod_D d_D\le d_E^{[K:\Q]}d_K^{[E:\Q]},\qquad
 \mathfrak f_{\alpha_D\overline{\lambda_D}}
           \mid(\mathfrak f_\alpha\OO_D)(\mathfrak f_\lambda\OO_D).
\]
For the first inequality the tensor of the rings of integers
is an order in the product. Its trace matrix on the product basis
is a Kronecker product, and passage from the maximal order
multiplies the absolute discriminant by the square of the index.
For the second, the local norm of a unit congruent to one modulo
the extended ideal is congruent to one modulo the original ideal,
by taking the determinant of multiplication on the free local
integer module. Norms of units are units. Taking ideal norms
now gives the required bound for finite conductors. At infinity
radial exponents repeat without a factor of two, since the
complex absolute value in the idelic norm is the square of
ordinary modulus. A real sign may disappear, and angular
exponents at complex places are preserved up to sign. Each
place of $K$ is repeated at most $[E:\Q]$ times and the fixed
character shifts these exponents by bounded amounts. The claimed
bound follows for the sum over gamma factors as well.

Expand $A$ by cyclic induction as a fixed sum of lines
$b(E,\alpha)$, with coefficients. Each $\alpha$ is the product
of a finite-order character with $\chi\circ N_{E/F}$.
In \eqref{eq:paralleltensor} for $A\bar B$, each field $D$
has places over every archimedean place of $F$. Thus the
exponents of $\alpha_D\overline{\lambda_D}$ are unequal,
and even its square is not an imaginary norm power.
The excluded primes of the fixed data and of the comparison
are below the interval once $R$ is sufficiently large.
The estimates just proved and \eqref{eq:oneunequal}
give \eqref{eq:parallelcross}.

\smallskip\noindent\emph{The second moment.}
Use \eqref{eq:paralleltensor} for $F\otimes_\Q F$ with the
two restrictions $r_1,r_2$ of $r$ and the character
$\xi_D=\chi_1\overline{\chi_2}$ on each field factor. The
contribution is the degree-one trace of
$r_1\otimes r_2^\vee$ multiplied locally by $\xi_D$ before
summing over primes above $p$. The sum of the radial exponents
of $\xi_D$, counting a complex place twice, is zero. Indeed
each map repeats the corresponding weighted sum for $\chi$
exactly $[D:F]$ times. Thus either $\xi_D$ is finite order
or some radial or angular exponent is nonzero, by the ray class
argument above. In the second case the same holds on every
finite extension of $D$, still with weighted sum zero, so that
after cyclic induction each resulting line satisfies the
condition of \eqref{eq:oneunequal}. Its contribution tends to zero.

In the finite-order case the limiting contribution is
\[
         \dim\big(r_1\otimes r_2^\vee\otimes\xi_D\big)^{G_D}.
\]
Indeed the prime count for $D$ in the normalization $E_P$
tends to one by Corollary~\ref{cor:sharpfield} with base
$\Q$ and $D$ fixed. Any fixed real zero below one in that
formula contributes $o(1)$. Chebotarev
\cite[Theorem 8.31]{ANT} supplies the conjugacy proportions
also on these intervals. To see the passage from initial
segments, the same interval count, summed on successive
intervals of length $l$ back to $P/2$, is $O_l(e^P/P)$
by a geometric series. The smaller primes contribute
$O_D(e^{P/2})$, and prime ideals of residue degree at least
two are negligible by the same elementary count. The
Chebotarev errors at both endpoints therefore tend to zero
after normalization. Averaging a character gives the dimension
of the fixed space since the group average is the projection
onto that space.

All these contributions are nonnegative and the multiplication
map $F\otimes_\Q F\to F$ contributes one by irreducibility.
For real quadratic $F$ the other map pairs the two conjugate
exponents, so contributes zero. This proves the assertion on
$m$. Now expand the square and use
\[
  2d\,E_P(|A-B|)\ \ge\ \Re E_P\big(A\overline{A-B}\big)
\]
to obtain \eqref{eq:paralleldist}.

\smallskip\noindent\emph{Optimality in the quadratic case.}
If $F$ is real quadratic, then for every fixed pair $a,b$ of
nonnegative integers with $a+b$ odd,
\begin{equation}\label{eq:parallelodd}
               E_P(A^a\bar A^b\bar B)=o(1)
\end{equation}
under the indicated conditions on $R,C_B$. To see this, first
expand the fixed factors into lines and take their tensor product.
On any one of its field factors choose the first embedding of
$F$ as reference. All the maps from $F$ are this embedding
or its conjugate. The radial exponent difference between the two
sets of places above $F$ is therefore $t_1-t_2$ times a sum
of $a+b$ numbers in $\{1,-1\}$. Here $t_1,t_2$ are the two
exponents of $\chi$, with either ordering. The sum is odd, so
the proof of \eqref{eq:parallelcross} applies to each resulting
fixed line in place of the original lines. Its constants may
depend on $a,b$, which are fixed before passing to the limit.

For $q>1$ use the scalar inequality
\[
         |x|^q\ge q\Re(\bar u x)-(q-1)|u|^{q/(q-1)}
                                      \qquad (x,u\in\C),
\]
obtained by maximizing in $u$. For $q=1$ use
$|x|\ge\Re(\bar u x)$ when $|u|\le1$.
For any $\epsilon>0$ we can choose a polynomial test function
$u(z)=z\,p(|z|^2)$ so that at $x=z$, $|z|\le4$,
the right side is at least $|z|^q-\epsilon$, and
$|u|\le1$ on the disk if $q=1$.
In fact the optimizer is $z|z|^{q-2}$ at $z\ne0$. Replace the
second factor by $\max\{\delta,|z|\}^{q-2}$. On the smaller
disk $|z|<\delta$ this contributes $O_q(\delta^q)$, since $|u|$
there is at most $\delta^{q-1}$. Uniformly approximate
the resulting continuous function of $|z|^2$ by a polynomial,
rescaling $u$ by $\max\{1,\sup|u|\}$ in the case $q=1$.
On rescaling the interval to $[0,1]$, for continuous $g$,
\[
 \sum_{k=0}^n g(k/n)\binom nk x^k(1-x)^{n-k}\longrightarrow g(x)
 \qquad\text{uniformly in }x\in[0,1].
\]
The weights with $|k/n-x|\ge\eta$ have total at most
$1/(4n\eta^2)$ by the variance $x(1-x)/n$, and inside use
uniform continuity. This gives the required approximation.

Apply the inequality at $x=A_p-B_p$ with $u=u(A_p)$.
By \eqref{eq:parallelodd} the term involving $B$ tends to
zero on averaging, for each fixed test function. Since $E_P(1)\to1$,
the limit inferior in \eqref{eq:parallelbest} is at least
$-\epsilon$. Let $\epsilon$ decrease to zero.
\end{proof}

\begin{corollary}\label{cor:paralleldiv}
For a fixed comparison \eqref{eq:parallelclass},
\[
 {\cal M}_\Q(A\overline B)=0,\qquad
 {\cal M}_\Q(|A|^2)=m,\qquad
 {\cal M}_\Q(|A-B|^2)\ge m .
\]
Form the difference of the completed negative logarithmic
derivative for $r\otimes\chi$ and the combination with coefficients
$c_j$ for the $\lambda_j$. It has $\gg H_0\log H_0$ distinct
poles in each interval of ordinates $(T,T+H_0)$ or
$(-T-H_0,-T)$ with $T,H_0$ as in Theorem~\ref{thm:ampdiv}.
This counts uncancelled orders in the difference, allowing
complex weights. It makes no assertion of a pole of the
completed function for $r\otimes\chi$.
\end{corollary}
\begin{proof}
Use \eqref{eq:paralleltensor} again. Lemma~\ref{lem:means}
gives the asserted means, with the same contribution from every
finite-order term and zero from every nonparallel term.
Higher residue degrees contribute bounded series at one.
The mean for $|B|^2$ exists by the same expansion even when
some factors are imaginary norm powers. For the pole count,
expand the finite logarithmic derivative of $r\otimes\chi$
by induction into the fixed Hecke functions. The identity
holds up to an additive constant also for the completed
derivatives, by \cite[(2.3.5), pp.~12--13 and \S3.3,
p.~14]{TateNT} applied to $r^\vee$ with the same $\chi$
in the geometric convention. Its difference from the comparison
has coefficients $(A_p-B_p)\log p$ at good rational primes,
so is nonzero. Apply Theorem~\ref{thm:ampdiv} with the unitary
extension in the proof of Theorem~\ref{thm:finitehecke}.
\end{proof}

\subsection{Comparisons with algebraic Weil parameters}
\label{ssec:weilcost}
\sectionopening{In this subsection, we extend Theorem~\ref{thm:parallel} to sums involving parallel Weil parameters. In Proposition~\ref{prop:weilcost} the dimensions are bounded by a fixed $n_0$.}

We give a uniform version of the reduction to lines. A Weil
parameter here is a continuous finite-dimensional unitary
representation $V$ of the global Weil group $W_K$. Use
\cite[\S\S1.1, 1.4, 1.6, pp.~3--8]{TateNT} for the Weil groups,
their open finite-index subgroups $W_D$ and the maps from local
groups. We use Tate's inverse Frobenius in this subsection,
so that one uses the dual of any Artin representation specified
with arithmetic Frobenius. Characters on $W_K$ are then identified
with Hecke characters, and their degree-one values are as in
\eqref{eq:parallelclass}.

Call $V$ parallel if, on positive radial subgroups at all
archimedean places, every exponent is one common $t$.
More explicitly on $\C^\times$ at a complex place, and on the
index-two subgroup $\C^\times$ of a real Weil group, we require
the restrictions to have constituents
\[
                   (z/|z|)^a |z|^{2it},\qquad a\in\Z .
\]
This incorporates the norm map $z\mapsto |z|^2$ at a real
place. In particular, unitary normalizations of pure algebraic
parameters, and their common vertical translates, are included.
Indeed on those subgroups the algebraic types are $z^b\bar z^c$
with $b+c$ constant, and division by the norm to half that
power removes the entire radial part. No assertion concerning
holomorphy of their $L$-functions is needed.

For parallel $V$ of dimension $n$, write $b_p(K,V)$ for the
analogous sum of traces at the degree-one primes of $K$.
Define $\mathfrak f_V$ by the Artin conductor with zero
monodromy, i.e., \eqref{eq:art} with dimension $n$. For an
archimedean place $v$ let $a_v^*$ be the largest $|a|$ of
the displayed constituents. Put
\begin{equation}\label{eq:weilh}
 H(K,V)=1+\log(d_K N\mathfrak f_V)
            +\sum_{v\mid\infty}\log(3+a_v^*+|t|).
\end{equation}

\begin{proposition}\label{prop:weilcost}
Fix $n_0$. In Theorem~\ref{thm:parallel} and
Corollary~\ref{cor:paralleldiv}, the comparisons may instead be
sums of $c_j b_p(K_j,V_j)$ for parallel $V_j$ of dimensions
$1\le n_j\le n_0$. Use $H\ge H(K_j,V_j)$ in place of the
single-line height bound, still taking $H\ge h$ and
$h\ge\max_j[K_j:\Q]$. The constants may also depend on $n_0$.
\end{proposition}

\begin{proof}
We construct a linear combination of induced lines in which
the total absolute coefficient, number of terms and relative
degrees are bounded in terms of $n_0$. We will also estimate the
conductors of the actual lines that occur. Without these bounds,
the qualitative induction statement of
\cite[Proposition~2.3.1, p.~11]{TateNT} would give no uniformity
as the parameters vary.

\smallskip\noindent\emph{A bound on the projective image.}
Decompose $V$ into irreducibles by orthogonal complements.
Each irreducible is induced from a primitive irreducible $U$
of some $W_E$, $[E:K]\le n_0$, where primitive means that no
induction from a proper open finite-index subgroup is possible.
Indeed if induced, its inducing space occurs in its restriction
and so admits a unitary form and must itself be irreducible.
Iterate in strictly smaller dimensions, using
\cite[(1.4.5), p.~7 and \S2.1, pp.~9--10]{TateNT}.
The induced summands are unitary with respect to the direct
sum of the translated unitary forms.

The projective image $J$ of $U$ is finite. As in
\cite[(2.2.3), p.~10]{TateNT}, $U$ factors through a relative
Weil group, with an abelian normal subgroup of finite index.
In detail, the inverse limit description (W4) on p.~4 there
places the kernel of some relative projection inside any
given neighborhood of the identity. A sufficiently small
neighborhood in the unitary group contains no nontrivial
subgroup, since some power of any eigenvalue different
from one has nonpositive real part. The abelian subgroup
in the relative group acts by scalars. Otherwise its joint
eigenspaces are permuted transitively by irreducibility, and
the representation is induced from a proper stabilizer,
contrary to primitivity. The stabilizer is open because the
permuted finite set of subspaces is discrete. This reasoning
also shows that any commuting family in the image stable
under conjugation consists of scalars.

We bound $|J|$ without a classification. Put $m=\dim U$.
If $J$ is nontrivial, $m\ge2$. Let
\[
        \delta=\min_{g\in{\rm im}\,U,\ g\ {\rm nonscalar}}
                     \ \min_{|z|=1}\|g-zI\|
\]
in the operator norm, a positive minimum by finiteness of
$J$. For a minimizing $g$ and any conjugate $g'$ in the
image, the same $z$ works. Thus
\[
 \|gg'g^{-1}g'^{-1}-I\|
   =\|gg'-g'g\|
   \le2\|g-zI\|\,\|g'-zI\|=2\delta^2.
\]
If $2\delta^2<\min(\delta,2\sin(\pi/m))$, the commutator
is scalar by minimality and is one because its determinant is
one. All conjugates would commute, which has just been excluded.
Consequently $\delta$ is bounded below in terms of $n_0$.
Matrices representing distinct projective classes are separated
by at least $\delta$. Compactness of the unitary group bounds
the size of this set as required.

\smallskip\noindent\emph{Lines on subfields.}
For each cyclic subgroup $C\le J$ put
$b_C=1-\sum_{C'\supsetneq C}b_{C'}$, summing over cyclic
subgroups in decreasing order of size. Write $W_D$ for its
inverse image in $W_E$. The restriction of $U$ to $W_D$
is a sum of $m$ lines, since its matrices are scalar
multiples of powers of one unitary matrix. There is an
identity of characters
\begin{equation}\label{eq:weilinduce}
       U=\sum_{C\le J\ {\rm cyclic}}\frac{b_C}{[J:C]}
                    \Ind_{W_D}^{W_E}(U|_{W_D}).
\end{equation}
For $g\in W_E$ with image $x\in J$, each induced trace is
$\tr U(g)$ times the number of cosets fixed by $x$. Dividing
that count by $[J:C]$ averages the indicator of
$y^{-1}xy\in C$ over $y\in J$. The weighted sum of these
indicators is one at every $y$ by the recursion. This proves
the formula. It also gives equality in the complexified
representation ring. Indeed,
on $W_E$ the elements in the kernel of the map to $J$ act by
the same scalars on every summand since $\Ind\operatorname{Res} U=U\otimes\C[J/C]$.
The conjugation action on each space of linear maps between
summands therefore factors through $J$. Averaging its trace
counts intertwiners, which determines each multiplicity.

Now induce to $K$. The degree $[D:K]=[E:K][J:C]$ and
the number and coefficients of the lines are bounded as claimed.
Each line $\lambda$ is a constituent of $V|_{W_D}$.
Also $\ker V$ lies in $W_D$. Indeed it acts trivially on the
permuted spaces of the original induction, so lies in $W_E$
and acts trivially on $U$. By normality it acts trivially on
the entire coset space $W_K/W_D$.

\smallskip\noindent\emph{Ramification.}
At a finite place $v$ the inertia action of $V$ has finite
image. Indeed inertia is profinite and the same small
neighborhood argument applies to an open subgroup. Choose a
finite local Galois extension splitting this inertia action
and containing all conjugates of the local fields above $v$
in $D$. Such extensions exist since an open subgroup of inertia
contains the intersection of inertia with some open normal
subgroup of the absolute local Galois group. Use the lower
groups $I_i$ in this extension to compute the conductor exponent
\[
 \sum_{i\ge0}\frac{|I_i|}{|I_0|}\dim\big(V/V^{I_i}\big)
\]
of $V$, the usual formula
\cite[(4.1), pp.~2--3]{Ulmer}, \cite[(3.4.5), p.~15]{TateNT}.
One can also see independence of the choice directly by writing
the sum as the inertia codimension plus the integral of the
codimensions on the positive upper groups, using the defining
change of variable whose slope on $(i-1,i)$ is $|I_i|/|I_0|$
for $i\ge1$. These groups are compatible under quotient
as in the proof of Lemma~\ref{lem:raylist}.

If $w\mid v$ in $D$, an element of the $i$th lower group over
$D_w$ acting nontrivially on $\lambda$ acts nontrivially
on $V$. The argument of \eqref{eq:raybound} gives
$a_w(\lambda)\le e(w/v)a_v(V)$. For the permutation
representation $P_D=\Ind_{W_D}^{W_K}1$, the kernel inclusion
proved above gives
$a_v(P_D)\le [D:K]a_v(V)$, term by term. This representation
has finite Galois image by \cite[(1.4.4)--(1.4.5)]{TateNT}.
Consequently
\[
 N\mathfrak f_\lambda\le (N\mathfrak f_V)^{[D:K]},
 \qquad d_D=d_K^{[D:K]}N\mathfrak f_{P_D}
                   \le (d_K N\mathfrak f_V)^{[D:K]} .
\]
The middle identity is the induction formula for the trivial
character \cite[\S3.3, p.~8]{Prasad} and discriminant
transitivity. For the latter, work over $\Z_p$ and take an
integral basis for the product of the completions of $K$,
then a relative integral basis for those of $D$ over this
product. The relative trace matrix followed by the trace
pairing of $K$ on each coordinate gives the absolute pairing.
Its determinant is the norm of the relative determinant times
the $[D:K]$th power of the base determinant. This proves the
formula at every $p$.

\smallskip\noindent\emph{Infinity and the prime coefficients.}
By the local restriction maps of
\cite[Proposition~1.6.1, p.~8]{TateNT}, the archimedean
constituents of $\lambda$ have the same $t$ and angular
exponents bounded by $a_v^*$ in absolute value. Thus the
gamma shifts of $\lambda$ have absolute values
$\le1+a_v^*+|t|$ by the degree-one formulas
\cite[\S3.1, pp.~12--13]{TateNT}. This includes complex places
over real ones. Together the estimates give
\eqref{eq:parallelheight} for the expanded list with $H,h$
increased by at most a factor depending on $n_0$.

By \cite[(2.3.5), p.~12 and \S3.3, p.~14]{TateNT}, induction
gives equality of the corresponding logarithmic derivatives,
up to constant terms from the completion. At good rational
primes the coefficients divided by $\log p$ are precisely
the indicated sums. Primes excluded in passing to the lines
lie over rational primes dividing $d_K N\mathfrak f_V$,
which are below the interval for $R$ large. The expanded
absolute coefficient sum is $O_{n_0}(C_B)$ and the new $R$
is bounded below by a positive multiple of the old one.
Apply Theorem~\ref{thm:parallel} and, for a fixed list,
Corollary~\ref{cor:paralleldiv}.
\end{proof}

There is an analogous formal obstruction to deducing positivity
of individual orders by induction. We state it in terms of
multiplicities, so no existence of zeros is implicit.

\begin{corollary}\label{cor:parallelcone}
Suppose $r$ has projective image $A_5$ and $t(\chi)\ne0$.
In the notation of Proposition~\ref{prop:ordercone} below
take $A=r$ and $D=\Sym^5 r\otimes(\det r)^{-2}$.
The virtual unitary Weil representation
\[
                    \Theta=(D^\vee-A^\vee)\otimes\chi
\]
has multiplicity $-1$ at $A^\vee\otimes\chi$. Yet on every
$W_E$ of finite index in $W_F$ it satisfies the following conditions.
\begin{enumerate}
\item Its restriction is genuine if the projective image of
$r|_{G_E}$ is proper in $A_5$.
\item Its pairing with any parallel parameter over $E$ is zero.
\item Its pairing with any finite representation of solvable
image over $E$ twisted by any unitary Hecke character of $E$
is nonnegative.
\end{enumerate}
Here the pairing is $\dim\operatorname{Hom}(\,\cdot\,,\,\cdot\,)$,
extended additively in the virtual argument. The same statements
about pairings hold against the corresponding inductions to $F$.
\end{corollary}
\begin{proof}
Proposition~\ref{prop:ordercone} gives the negative coefficient
and the first assertion before dualizing and twisting. The
restriction of $\chi$ has at least two radial exponents since
norm pullback retains every exponent of $\chi$. Its products
with the finite parameters therefore have no common summand
with a parallel parameter. For the third condition remove this
restricted twist from both arguments. If the remaining twist
of that representation has infinite image, there is no intertwining with
a finite representation. On the common kernel of the two
finite images the twist is nontrivial, since this kernel has
finite index. Otherwise its image is finite, and the twisted
representation still has solvable image, being a quotient of a subgroup
of a product of two solvable groups. Take a common finite
Galois quotient over $E$ for that representation and the restriction of
$r$. By taking a Galois closure over $F$ it can be realized
as a quotient of a subgroup in a finite enlargement of
the original group of $r$. Apply Proposition~\ref{prop:ordercone}
to its dual there. Finally, evaluation at the identity
coset identifies maps to an induced representation with
intertwiners on the subgroup, by translating that component
to all cosets. This proves the assertion on inductions.
\end{proof}

\subsection{A polynomial restriction on radial and angular twists}
\label{ssec:zarpoles}
\sectionopening{In this subsection, we show that in the absence of a match the exponents giving poles remain Zariski dense after multiplication by the prescribed $D_\chi$ (Theorem~\ref{thm:zarpoles}).}

We strengthen Theorem~\ref{thm:radial}. If even one
pole survives a fixed choice of ideal coefficients, then
poles survive for a Zariski dense set of archimedean
exponents. This conclusion is about the twists, with no
restriction on how far up the strip their poles may lie.

At a complex place write
\[
    \chi_v(x)=|x|_v^{it_v}(x/|x|_{\rm ord})^{m_v},
    \qquad |x|_v=x\bar x,\quad |x|_{\rm ord}=\sqrt{x\bar x}.
\]
Here $m_v\in\Z$. At a real place retain the radial exponent
$t_v$ and leave the sign unspecified. With $r_2$ complex
places let
\[
        \mathcal T=V_F\times\R^{r_2},\qquad
        \tau(\chi)=(t(\chi),(m_v)_{v\ {\rm complex}}).
\]

\begin{theorem}\label{thm:zarpoles}
Fix an irreducible two-dimensional Artin representation $r$,
a unitary idele class character $\eta$ and a nonzero
polynomial $D$ as in Proposition~\ref{prop:twists}.
If $r$ has no match, the set
\[
 \mathcal S=\left\{\tau(\chi):\chi\in\Omega,\quad
    D_\chi(s)\Lambda_F(s,r,\eta\chi)
            \text{ has a pole}\right\}
\]
is Zariski dense in $\mathcal T$. In other words, no
nonzero real polynomial on $\mathcal T$ vanishes on
$\mathcal S$. In the criterion for a match by entireness in
this family, one can therefore omit the zeros of any
fixed nonzero polynomial in $\tau(\eta\chi)$.
\end{theorem}

Since $\tau(\eta\chi)=\tau(\eta)+\tau(\chi)$, the last
assertion follows by translation and Proposition~\ref{prop:twists}.
If $F=\Q$ the assertion is just nonemptiness, proved by
Proposition~\ref{prop:twists} after twisting by $\eta$ as in the first
paragraph of the proof of Theorem~\ref{thm:radial}. For imaginary
quadratic $F$ a proper polynomial zero set in the angular
line contains finitely many integers. Each supports
finitely many $\chi$ modulo powers $\nu^{it}$, by
finiteness of the class group. Choose a rational prime
splitting as $\mathfrak p\bar{\mathfrak p}$ by
\cite[Theorem 8.31]{ANT}. For each chosen representative
$\chi_0$, multiplying $D$ by
\[
        X_{\mathfrak p}-
              \chi_{0,f}(\mathfrak p/\bar{\mathfrak p})
                            X_{\bar{\mathfrak p}}
\]
kills the entire corresponding family identically, since
the norms coincide. As in Theorem~\ref{thm:radial}, if
these are all the possible pole families, the modified
polynomial gives a match.

We now include the variable of the functional equation
in the polynomial criterion. Put $n=[F:\Q]$, use one index per real
place and a pair of indices per complex place, and set
\begin{equation}\label{eq:polyz}
 \begin{aligned}
 z_v&=s-\tfrac12+it_v &&(v\text{ real}),\\
 z_{v,\pm}&=s-\tfrac12+it_v\pm m_v/2 &&(v\text{ complex}),\\
 X_\mathfrak p&=\chi_f(\mathfrak p)(N\mathfrak p)^{1/2-s}
                                  &&(\mathfrak p\text{ finite}).
 \end{aligned}
\end{equation}
All character coordinates here are those of $\chi$.
Write $Q_\chi(s)$ for substitution in a polynomial
$Q(z,X)$ with complex coefficients in the $n$ variables
$z_j$ and finitely many $X_\mathfrak p$. Laurent powers
of the $X_\mathfrak p$ can always be cleared by a
monomial that is nowhere zero after substitution.

\begin{theorem}\label{thm:polymult}
Fix $r,\eta$ as in
Theorem~\ref{thm:zarpoles}. Then $r$ has a match if
and only if for some nonzero polynomial $Q(z,X)$
\begin{equation}\label{eq:polycancel}
          Q_\chi(s)\Lambda_F(s,r,\eta\chi)
             \quad\text{is entire for all }\chi\in\Omega .
\end{equation}
\end{theorem}

This includes polynomial dependence on the variable
of the functional equation. For instance if the
poles for each $\chi$ obey a fixed algebraic equation
in \eqref{eq:polyz} and their orders are bounded
uniformly in $\chi$ and $s$, a fixed power of the
equation suffices. Without a bound on orders the
vanishing multiplicities in \eqref{eq:polycancel}
matter.

To deduce Theorem~\ref{thm:zarpoles}, any polynomial
in $\tau(\chi)$ is a polynomial in the differences
of the $z_j$. Indeed take means within complex pairs
for the radial variables and differences within pairs
for the angular variables. After subtracting one common
radial coordinate the resulting change of variables
is invertible over $\C$ on the quotient. A nonzero
polynomial vanishing on $\mathcal S$, multiplied by $D$,
would thus give \eqref{eq:polycancel}. The factor
from $\tau(\chi)$ is constant in $s$, so it kills the
whole meromorphic function at every exceptional twist.

\begin{proof}[Proof of Theorem~\ref{thm:polymult}, first part]
A match gives entireness with $Q=1$ by
Proposition~\ref{prop:twists}. For the converse we
allow a further factor $D_\chi(s)$ from an arbitrary
nonzero ideal polynomial $D(X)$, so that our hypothesis is
\[
      Q_\chi(s)D_\chi(s)\Lambda_F(s,r,\eta\chi)
                  \quad\text{entire for every }\chi\in\Omega.
\]
One may begin with $D=1$. We compare two
functions associated with opposite unipotent subgroups,
as in the converse theorem method of
\cite[\S\S3.1--3.2]{BK} and \cite[\S\S3.2, 4.1]{LZ}.
We give the construction and all the required identities.
The hypothesis gives a differential equation with
ideal shifts for the difference over any number field.
For $s_F\ge2$ a matrix identity involving a unit gives
three translates of that equation. We eliminate the
translates and determine the orders of vanishing forced
by each pole. For $s_F=1$ we will use a comparison at
rational points in Subsection~\ref{ssec:germcriterion}.

\paragraph{The two local variables.}
Write $\sigma=r\otimes\eta$ in the convention of
Section~\ref{sec:analytic}. At infinity this is the sum
of two unitary characters $\mu_1,\mu_2$ at each place.
They are $\eta_v$ times real signs at a real place and
are both $\eta_v$ at a complex place. In the following
local calculation suppress $v$ and put $k=F_v$.
Use the additive character
$\psi(x)=\exp(-2\pi i\,{\rm Tr}_{k/\R}x)$, the self-dual
measure and any fixed multiplicative Haar measure. Write
\[
 a(y)=\matt{y}{0}{0}{1},\quad
 n(b)=\matt{1}{b}{0}{1},\quad
 m(b)=\matt{1}{0}{b}{1},\quad
 w=\matt{0}{1}{-1}{0}.
\]
On Schwartz functions $\Phi$ on $k^2$ use the action
\[
  (R(g)\Phi)(x,u)=\mu_1(\det g)|\det g|_v^{1/2}\,
                             \Phi((x,u)g).
\]
Write $f(x,t)=\int_k\Phi(x,u)\psi(-tu)\,du$ and denote
the corresponding action on $f$ by $R$ also. Define
\[
 W_f(g)=\int_{k^\times}
    (R(g)f)(t^{-1},t)(\mu_2/\mu_1)(t)\,d^\times t .
\]
The integral converges by rapid decay at both ends.
We have $R(n(b))f(x,t)=\psi(bxt)f(x,t)$ and
\[
 R(a(y))f(x,t)=\mu_1(y)|y|_v^{1/2}f(yx,t),\qquad
 R(zI)f(x,t)=\mu_1(z)^2 f(zx,t/z).
\]
Thus $W_f(n(b)g)=\psi(b)W_f(g)$ and
$W_f(zg)=(\mu_1\mu_2)(z)W_f(g)$ for scalar $z$.
Also
\[
         R(w)f(x,t)=\int_{k^2}f(y,u)\psi(yt+xu)\,dy\,du,
\]
by partial Fourier inversion. The skew sign in $w$ is
used here.

For a unitary $\chi_v$ define the local Mellin integrals
$Z_v,\widetilde Z_v$ using $W_f(a(y)),W_f(w a(y))$
respectively, against
$\chi_v(y)|y|_v^{s-1/2}\,d^\times y$. Substituting $x=y/t$
gives
\begin{equation}\label{eq:twotates}
 Z_v(s,f)=\int_{(k^\times)^2}f(x,t)(\mu_1\chi_v)(x)
     (\mu_2\chi_v)(t)|xt|_v^s\,d^\times x\,d^\times t .
\end{equation}
This converges absolutely for $\Re s>0$. Using
$w a(y)=y a(y^{-1})w$ gives the same formula for
$\widetilde Z_v$ with $R(w)f$, exponent $1-s$ and
characters $(\mu_2\chi_v)^{-1},(\mu_1\chi_v)^{-1}$.
Consequently in $0<\Re s<1$
\begin{equation}\label{eq:twogamma}
  \widetilde Z_v(s,f)=
    \prod_{j=1}^2
       \frac{\epsilon_v(s,\mu_j\chi_v,\psi)
                     L_v(1-s,(\mu_j\chi_v)^{-1})}
            {L_v(s,\mu_j\chi_v)}
           \,Z_v(s,f).
\end{equation}
Indeed apply the one-variable functional equation
\cite[Definition 4.7, Proposition 4.8 and Theorem 4.18(e),
pp.~16, 19--20]{Poonen} twice. Each partial Fourier
transform is Schwartz, so successive integrations are
justified by absolute convergence in this strip. The
interchange of the variables in $R(w)$ accounts for the
interchanged characters.

\paragraph{The two global functions.}
Let $\mathfrak d$ be the different and
$\mathfrak h=\mathfrak d^2\mathfrak n(\sigma)$, with
$\mathfrak n(\sigma)$ the finite Artin conductor.
Write $A(\mathfrak a),\widetilde A(\mathfrak a)$ for
the ordinary Dirichlet coefficients of the finite
products of $\sigma,\sigma^\vee$, extended by zero
to nonintegral fractional ideals. In particular
\[
    L_f(s,\sigma\chi)=
       \sum_{\mathfrak a}A(\mathfrak a)\chi_f(\mathfrak a)
                                       (N\mathfrak a)^{-s}
                  \qquad(\Re s>1,\ \chi\in\Omega).
\]
Use the self-dual finite additive measures, with
$\operatorname{vol}(\OO_v)=q_v^{-\ord_v(\mathfrak d)/2}$.
Denote the finite product of local epsilon factors of
$\sigma$ at $1/2$ by $\epsilon_f$. For the global trace
character with the signs just fixed, the finite epsilon
product for $\sigma\chi$ at $s$ is exactly
\begin{equation}\label{eq:epsfamily}
        \epsilon_f\,\chi_f(\mathfrak h)(N\mathfrak h)^{1/2-s}.
\end{equation}
In fact apply \cite[Theorem 2.1(iii), p.~6]{Bisatt}
in the variable-free convention there to
$\sigma_v|\cdot|_v^{1/2}$ and the unramified character
$\chi_v|\cdot|_v^{s-1/2}$. The first twist leaves the
Artin conductor unchanged since it is trivial on inertia.
The additive exponent in that formula is
$\ord_v\mathfrak d$, since the annihilator of
$\OO_v$ is $\mathfrak d_v^{-1}$
\cite[Proposition 4.8 and its proof, p.~16]{Poonen}.
This gives the conductor exponent plus twice the
different exponent. The inversion of the global additive
character relative to the other common sign convention
is made at \emph{all} places. We use the same global
functional equation and local compatibility as in
Proposition~\ref{prop:twists}.

For a fractional ideal $\mathfrak b$ and
$g\in\GL_2(F_\infty)$ put $W_f=\prod_{v\mid\infty} W_{f_v}$
for $f=\bigotimes_{v\mid\infty} f_v$. Define
\begin{align*}
 U_{\mathfrak b}(g;f)
   &=\sum_{\gamma\in F^\times}
        \frac{A((\gamma)\mathfrak b)}
             {\sqrt{N((\gamma)\mathfrak b)}} W_f(a(\gamma)g),\\
 V_{\mathfrak b}(g;f)
   &=\epsilon_f\sum_{\gamma\in F^\times}
        \frac{\widetilde A(\mathfrak h/((\gamma)\mathfrak b))}
             {\sqrt{N(\mathfrak h/((\gamma)\mathfrak b))}}
                                     W_f(w a(\gamma)g).
\end{align*}
The functions are smooth with locally uniform convergence
of all differentiated sums. Indeed on compact sets of
$g$, the $R(g)f_v$ and their derivatives have uniformly
bounded Schwartz seminorms, directly by the linear change
of variables before Fourier transformation and integration
by parts. For any $B\ge0$,
$|y|_v^B W_{f_v}(a(y)g_v)$ is bounded uniformly, by
putting the factors $|y/t|_v^{B+1/2}|t|_v^{B+1/2}$
inside the integral and using rapid decay in both
variables. The second sum has the same bound with
$y$ replaced by $1/y$ using the central character.
Thus we have rapid decay on the additive lattice
$\gamma\in\mathfrak b^{-1}$ in the first sum, and on
$\gamma^{-1}\in\mathfrak b/\mathfrak h$ in the second.
The coefficients have at most polynomial growth since
at each prime power of exponent $j$ their modulus is
at most $j+1$ by unitarity of the local roots. The
same proof applies to the derivatives.

For the additional ideal polynomial write
$D_\chi(s)=\sum_{\mathfrak l}c_{\mathfrak l}
 \chi_f(\mathfrak l)(N\mathfrak l)^{1/2-s}$, a finite sum.
Replace $U_{\mathfrak b}$ by
$U^D_{\mathfrak b}=\sum c_{\mathfrak l}
 U_{\mathfrak b/\mathfrak l}$ and likewise for $V$.
Set $B_{\mathfrak b}=U^D_{\mathfrak b}-V^D_{\mathfrak b}$,
suppressing $f$ when convenient. At $g=a(y)$, these
functions are defined on
\[
 C=F^\times\backslash\big(F_\infty^\times
                 \times\{\text{fractional ideals of }F\}\big),
 \qquad |(y,\mathfrak b)|=|y|_\infty/N\mathfrak b .
\]
Multiplication by $(\gamma,(\gamma))$ simply reindexes
the sums. This is the idele class group modulo finite
units. Use the quotient of multiplicative measure times
counting measure by counting measure on $F^\times$.

For $U^D$ the Mellin integral against $\chi|\cdot|^{s-1/2}$
on $C$ equals
\begin{equation}\label{eq:archfirst}
    D_\chi(s)L_f(s,\sigma\chi)
                         \prod_{v\mid\infty}Z_v(s,f_v)
                         \qquad(\Re s>1).
\end{equation}
For $V^D$ it equals
\begin{equation}\label{eq:archsecond}
 D_\chi(s)\epsilon_f\chi_f(\mathfrak h)
 (N\mathfrak h)^{1/2-s}
 L_f(1-s,\sigma^\vee\chi^{-1})
                         \prod_{v\mid\infty}\widetilde Z_v(s,f_v)
                         \qquad(\Re s<0).
\end{equation}
Indeed unfolding removes the sum over $\gamma$. For
$D=1$ the finite sums then have indices $\mathfrak b$
and $\mathfrak h/\mathfrak b$ respectively, giving
the indicated powers and characters. Shifting the
argument to $\mathfrak b/\mathfrak l$ supplies the
stated multiplier. Unfolding with absolute values
converges by \eqref{eq:twotates} and the two absolutely
convergent Dirichlet series on the indicated sides.

The right sides define the same meromorphic function.
Each is defined beyond its initial domain up to the
opposite edge of the open strip. They agree inside
by \eqref{eq:twogamma}, \eqref{eq:epsfamily} and the
global functional equation.

Let $d(X)h(g)=\left.\frac{d}{du}h(\exp(-uX)g)\right|_{u=0}$
for a real Lie algebra element, extended complex linearly.
It preserves Lie brackets since it differentiates left
translation by the inverse. Use matrix units
$H=e_{11}, E=e_{12}, F'=e_{21}$ at real places.
At a complex place take the two copies of these units,
writing $X^\pm=(X_{\R}\mp i X_{i})/2$ for $X=H,E,F'$,
where $X_{\R},X_i$ are the directions $X,iX$.
The copies commute by complex bilinearity of matrix
multiplication before restriction of scalars. Write
$\mathbf H=(H_j)_j$ for the diagonal generators with
one index per real place and two per complex place.
Write $E_j,F_j$ for the corresponding upper and lower
generators. We suppress $d$ in products of these operators.
For an ideal $\mathfrak l$ let
\[
   (\mathcal A_\mathfrak l U)_{\mathfrak b}
                         = U_{\mathfrak b/\mathfrak l}
\]
and similarly for any ideal-indexed family. These
operators commute with all archimedean operators.
Apply $Q(\mathbf H,\mathcal A)$ to each of $U^D,V^D$
before the Mellin integrals. The two right sides
\eqref{eq:archfirst} and \eqref{eq:archsecond} are then
each multiplied by $Q_\chi(s)$. Indeed $\mathcal A_\mathfrak p$
contributes $X_\mathfrak p$ by a change of ideal, and
each $H_j$ gives $z_j$ by differentiating a multiplicative
change of variable at infinity in
$\chi|\cdot|^{s-1/2}$. For instance the real radial
derivative at a complex place gives $2s-1+2it_v$,
and the angular one gives $i m_v$.

All the differentiated integrals still converge
absolutely in their initial half-planes. Each diagonal
translation commutes with $a(y)$, so at $a(y)$ it
can act instead on the test function on the right.
The same holds for differentiation. The unfolding
bounds are uniform for Schwartz functions in bounded
sets by the estimates in \eqref{eq:twotates} and its
dual, permitting differentiation under the integral.

By hypothesis the common continuation after this
multiplication is entire and bounded on each fixed
closed vertical strip. Here are the details.
For $\Re s\ge1/2$ divide the entire product
$Q_\chi D_\chi\Lambda_F$ by its
archimedean factors and use \eqref{eq:archfirst}.
For $\Re s\le1/2$ use the functional equation and
\eqref{eq:archsecond} in the same way, with the inverse
archimedean epsilon factor as well. These local
integrals are bounded on their respective closed
substrips by absolute convergence. The archimedean epsilon
factors are nonzero exponentials of linear functions
\cite[Theorem 4.18(e)]{Poonen}. The entire product
has finite order by the quotient argument of
Proposition~\ref{prop:twists}, since $Q_\chi$ also
has finite order. For the reciprocal gamma factors, all gamma
arguments used have real part in a compact subinterval
of $(0,\infty)$. For $a$ in such an interval,
\[
   \frac{\Gamma(a)}{|\Gamma(a+it)|}
       =\prod_{j\ge0}(1+t^2/(a+j)^2)^{1/2}
       \le e^{O(t^2)} .
\]
For the equality integrate $x^{z-1}(1-x/n)^n$ on
$[0,n]$ by parts to obtain $n^z n!/\prod_{j=0}^n(z+j)$,
let $n\to\infty$ by dominated convergence for $\Re z>0$
and take the ratio for $a,a+it$.
Thus the common continuation has growth at most
$\exp(O(1+|s|^M))$ there for some $M$. On two bounding
lines chosen in $\Re s>1$ and $\Re s<0$ it is bounded
by the absolutely convergent integrals. Multiply by
$\exp(\epsilon(-1)^{k+1}s^{2k})$ for $2k>M$ and
$\epsilon>0$. The multiplier decays at both ends of
the strip and is bounded on its sides independently
of $0<\epsilon\le1$. The maximum principle on expanding
rectangles, followed by $\epsilon\downarrow0$, gives
the assertion.

\paragraph{The differential equation.}
Put $C^1=\ker|\cdot|$ in $C$. It is compact. Indeed,
for fixed ideal class a choice of representative leaves
the archimedean norm slice modulo global units. Its
logarithmic coordinates are compact modulo the unit
lattice by \cite[Theorem 5.9]{ANT}, and the signs and
angles form a compact group. There are finitely many
ideal classes. Split off the norm by a positive
one-parameter subgroup of $F_\infty^\times$, writing
$c=c_1 a_u$ in $C$ with $c_1\in C^1$, $|a_u|=e^u$.
Normalize the measure on $C^1$ by $dc=dc_1\,du$.

For every $\chi\in\Omega$, integration of the restriction
of $Q(\mathbf H,\mathcal A)B$ to $c_1a_u$ against
$\chi(c_1)$ on $C^1$ gives zero for each $u$.
Here we restrict to $g=a(y)$ as above. To see this,
multiply the common Mellin transform after application
of $Q(\mathbf H,\mathcal A)$ by
\[
       \exp\big(\epsilon(s-1/2)^2-u(s-1/2)\big)
\]
and shift from $\Re s=2$ to $\Re s=-1$. The bounds just
proved justify the shift. On either side interchange
integrals by absolute convergence. Integrating in
$\Im s$ with measure $d\Im s/(2\pi)$ gives, at the
log norm $u'$, the same kernel
\[
      (4\pi\epsilon)^{-1/2}
          \exp\big(-(u'-u)^2/(4\epsilon)\big).
\]
Let $\epsilon\downarrow0$. Both norm-slice integrals
are continuous and have integrable tails after the
respective exponential weight of their initial vertical
line. Hence the Gaussian tails tend to zero off any
neighborhood of $u$, and the two values at $u$ agree.
The common factor $\chi(a_u)$ cancels. This argument
applies with $f$ replaced by $R(g)f$ for every
$g\in\GL_2(F_\infty)$, so it applies at $a(y)g$ also.

It follows that
\begin{equation}\label{eq:defectpoly}
       \big(Q(\mathbf H,\mathcal A) B\big)_{\mathfrak b}(g;f)=0
             \qquad\text{for every }\mathfrak b,g,f .
\end{equation}
Indeed all characters of $C^1$ occur since we split
off the norm. For completeness, characters
determine continuous functions on this group. On its
subgroup of principal ideal class one has a quotient
of the log hyperplane times angles and signs by units.
Passing to even powers of free unit generators, subtract
from the angles the linear extension of their chosen
angle lifts on the log lattice. This gives a product
of tori and a finite group before taking the remaining
finite quotient. Fourier uniqueness there follows by
convolving with products of the kernels
$N^{-1}|\sum_{j=0}^{N-1}e^{2\pi i jx}|^2$, of integral
one and tending uniformly to zero off neighborhoods of
zero, and finite character orthogonality. Only characters
trivial on the remaining finite subgroup contribute.
Each character extends to $C^1$ by taking roots across
finitely many cosets. Averaging over extensions separates
the ideal classes. This proves \eqref{eq:defectpoly},
since we may evaluate at $y=1$ with arbitrary $g$.

\paragraph{Three translates.}
Assume now that $s_F\ge2$.
If $Q$ is independent of $z$, the assertion follows
from Proposition~\ref{prop:twists} applied to $QD$
after twisting by $\eta$ as in the first paragraph of the proof of Theorem~\ref{thm:radial}.
Suppose $h=\deg_z Q>0$. We work with all ideal
components at once, and will require a matrix identity
at any prescribed finite list of components.

Fix $\mathfrak b$ and write $B=B_{\mathfrak b}$.
For $(h_0|\gamma)(g)=h_0(\gamma g)$ the formulas for
the sums give
\[
      U^D_{\mathfrak b}|n(a)=U^D_{\mathfrak b},\qquad
      V^D_{\mathfrak b}|m(b)=V^D_{\mathfrak b}
      \qquad (a\in J,\ b\in J')
\]
for fractional ideals $J,J'$ of full rank. Indeed
take the intersections of $\mathfrak b/\mathfrak l$
and of $\mathfrak h\mathfrak l/\mathfrak b$ respectively
over the support of $D$. The phases have arguments
$\gamma a$ and $-b/\gamma$ in $\OO_F$, so their global
archimedean products are one. Both functions are
invariant on the left by $\diag(e,e^{-1})$ when $e$
is a unit with $(\det\sigma)_\infty(e)=1$. This follows
by reindexing with $e^2$ and using the central character.
The condition holds for all units congruent to one
modulo a fixed nonzero ideal, by the finite conductor
of the finite part of $\det\sigma$.

Given any finite set of nonzero $a\in J$ we can take a
single unit $e\ne1$ as above such that $b=(e-1)/a\in J'$
for every one of them. Indeed the intersection of
the congruence ideal with all $aJ'$ contains a nonzero
integral ideal, and the units have positive rank.
For each pair we have
\[
       n(a)m(b)=m(b/e)\diag(e,e^{-1})n(a/e).
\]
Thus, with
$\gamma_1=m(b),\ \gamma_2=n(a/e),\
\gamma_3=n(a)m(b)$,
\begin{equation}\label{eq:fourdefect}
             B-B|\gamma_1-B|\gamma_2+B|\gamma_3=0.
\end{equation}
In fact the two terms of $B|\gamma_3$ are
$U^D_{\mathfrak b}|\gamma_1$ and
$-V^D_{\mathfrak b}|\gamma_2$.

Put $\mathbf X_l=\operatorname{Ad}(\gamma_l^{-1})\mathbf H$
for $l=1,2,3$. Then $Q(\mathbf X_l,\mathcal A)$ kills
the family $B|\gamma_l$ by \eqref{eq:defectpoly}. We
eliminate these families in order. Start with the
identity operator $T_0$. If $T_{l-1}$ is a sum of
products of length at most $k$ in Lie algebra elements
with coefficients in the commuting ideal shifts, put
\begin{equation}\label{eq:polysteps}
     T_l=P_l T_{l-1},\qquad
     P_l=\prod_{\mu\in\{-k,\ldots,k\}^{n}}
                      Q(\mathbf X_l-\mu,\mathcal A).
\end{equation}
Fix these formal degree bounds before choosing $a,e$.
Starting with $k=0$, after each step use
$k+(2k+1)^n h$ as the next bound.
Each tuple has commuting entries. To see why the step works, expand
$T_{l-1}$ in products of the conjugates by $\gamma_l^{-1}$
of the matrix units, including the second diagonal unit.
Each product $Y$ has $[X_{l,j},Y]=\mu_jY$ for some
$\mu$ in the indicated box, since single matrix units
have weights $0,\pm1$. Thus
$Q(\mathbf X_l-\mu,\mathcal A)Y=YQ(\mathbf X_l,\mathcal A)$,
and the matching
factor can be moved next to $Y$ within this step.
It follows that $T_l$ kills $B|\gamma_i$ for $i\le l$.

Choose one fractional ideal $\mathfrak b$ from each
ideal class. For these finitely many $\mathfrak b$
and all their shifts occurring formally in $T_3$, use
common $J,J'$ by intersection. This choice is possible
before specifying $a,e$ by \eqref{eq:polysteps}.
Requiring \eqref{eq:fourdefect} at these components and
then applying $T_3$ gives
\begin{equation}\label{eq:elimdefect}
            (T_3 B)_{\mathfrak b}=0
                    \qquad\text{at each representative}.
\end{equation}

\paragraph{Keeping all the coefficients.}
Let $a_j,e_j$ range over the real embeddings and both
members of each complex pair. In the $j$th matrix copy
the three entries $X_{l,j}$ are
\begin{align*}
 X_{1,j}&=H_j-(e_j-1)a_j^{-1}F_j,\\
 X_{2,j}&=H_j+e_j^{-1}a_jE_j,\\
 X_{3,j}&=e_jH_j-(e_j-1)(I_j-H_j)
             +a_jE_j-e_j(e_j-1)a_j^{-1}F_j ,
\end{align*}
where $I_j$ is the scalar matrix in that copy. This
follows by conjugation of $e_{11}$. No $e_j$ equals one.
Thus $T_3$ is a Laurent polynomial in the $a_j$ with
operator coefficients and bounded exponents depending
only on $Q$ and the field degree. Each coefficient
annihilates $B$ on the representatives for a common choice of $e$. Indeed
choose finitely many $a\in J\setminus\{0\}$ on which
evaluation determines all Laurent polynomials with
the given exponent bounds, and only then choose $e$.
Such points exist because $J$ is a full lattice in
$F_\infty$. The coordinates using both $a_j,\bar a_j$
at complex places are an invertible complex linear
change of the real coordinates after complexification.
After clearing monomials a polynomial vanishing on
the nonzero lattice is zero, by successive one-variable
interpolation in a lattice basis. Hence point evaluations
span the dual in the finite-dimensional space in
question. This proves the coefficient assertion from
\eqref{eq:elimdefect}.

Write $T_3=\sum_{\mathbf b} a^{\mathbf b}Y_{\mathbf b}$
where $\mathbf b\in\Z^n$ and $a^{\mathbf b}=\prod a_j^{b_j}$.
The operator $Y_{\mathbf b}$ has weight $\mathbf b$
under the diagonal torus. In fact every term is a
product of generators and ideal shifts, with $b_j$
counting the occurrences of $E_j$ minus those of $F_j$.
Thus for $y\in F_\infty^\times$,
\[
       \operatorname{Ad}(a(y))Y_{\mathbf b}
                         =y^{\mathbf b}Y_{\mathbf b},
\]
with both $y_v,\bar y_v$ used at a complex place.
The same identity shows that $Y_{\mathbf b}B=0$ on
\emph{all} components. Indeed
$B_{(\gamma)\mathfrak b}(g)=B_{\mathfrak b}(a(\gamma)^{-1}g)$
by reindexing. After applying $Y_{\mathbf b}$, the
right side transforms with the additional scalar
$\gamma^{-\mathbf b}$. Likewise
\[
     y^{\mathbf b}(Y_{\mathbf b}U^D)_{\mathfrak b}(a(y);f),
        \qquad
     y^{\mathbf b}(Y_{\mathbf b}V^D)_{\mathfrak b}(a(y);f)
\]
descend to $C$ and agree everywhere.

For each weight the common function has an entire
Mellin transform for every $\chi$. To see this, a
word in the Lie generators $X_1\cdots X_p$ of this
weight acting at $a(y)$ can be moved to the test
function after multiplication by $y^{\mathbf b}$,
where it acts by
\[
          (-dR(X_p))\cdots(-dR(X_1)).
\]
Indeed move the product of exponentials across $a(y)$
before differentiating. The adjoint factors contribute
$y^{-\mathbf b}$, and the order reverses because the
original differentiations act on the left. The new
Schwartz functions are independent of $y$. For positive
log norm use the absolute convergence of the $U^D$
integral on any line far enough to the right. For
negative log norm use the $V^D$ integral far to the
left. These bounds give locally uniform convergence
for every $s$.

\paragraph{Mellin transforms of the coefficients.}
Take each $f_v$ smooth and compactly supported in
$(F_v^\times)^2$. For $\mathbf b\in\Z^n$ denote by
$Z_{\mathbf b}(s,f)$ the product of the integrals
\eqref{eq:twotates} with the additional factor
$\prod_j (x_j t_j)^{b_j}$ in the integrand. Here
$x_j,t_j$ mean the two local integration variables or
their conjugates. In particular these integrals are
entire even for negative powers. For any prescribed
$s_0$ we may make $Z_{\mathbf b}(s_0,f)$ nonzero by
taking small nonnegative smooth bumps around $(1,1)$.

Put $\lambda_j=it_v(\eta)$ at a real place and
$\lambda_{v,\pm}=it_v(\eta)\pm m_v(\eta)/2$ at a
complex place. In the space with basis vectors
$e_{\mathbf b}$ indexed by $\Z^n$ and coordinate
increments $\mathbf u_j$, apply the following rules
to the operators of \eqref{eq:polysteps}.
\begin{equation}\label{eq:polybasis}
\begin{aligned}
 H_j e_{\mathbf b}&=(z_j+b_j)e_{\mathbf b},&
 I_j e_{\mathbf b}&=-2\lambda_j e_{\mathbf b},\\
 E_j e_{\mathbf b}&= 2\pi i\,e_{\mathbf b+\mathbf u_j},&
 F_j e_{\mathbf b}&= -\frac{(z_j+b_j+\lambda_j-1/2)^2}
                            {2\pi i}\,e_{\mathbf b-\mathbf u_j}.
\end{aligned}
\end{equation}
Ideal shifts $\mathcal A_\mathfrak p$ act by
$X_\mathfrak p$. Let $C_{\mathbf b}(z,X)$ be the scalar
obtained by applying $Y_{\mathbf b}$ to $e_{\mathbf0}$
and taking the coefficient of $e_{\mathbf b}$. The
entire Mellin transform just proved equals
\begin{equation}\label{eq:polyentire}
    D_\chi(s)L_f(s,\sigma\chi)
       C_{\mathbf b}(z,X)\,Z_{\mathbf b}(s,f)
\end{equation}
at the parameters \eqref{eq:polyz}.

Here is a direct verification. Starting with a word
of weight $\mathbf b$, adjoining a generator $X_0$
on its left inserts $-dR(X_0)$ on the original $f$
in $Z_{\mathbf b}$. In the real copy
\[
 dR(E)=-2\pi i xt,\qquad
 dR(F')=(2\pi i)^{-1}\partial_x\partial_t,\qquad
 dR(H)=\lambda_j+\tfrac12+x\partial_x .
\]
The middle formula follows by differentiating
$\Phi(x+bu,u)$ and taking the partial Fourier transform.
At a complex place the plus copy uses $x,t$ and the
corresponding complex derivatives, and the minus
copy uses the conjugate variables and derivatives,
since $\mathrm{Tr}_{\C/\R}(xt)=xt+\bar x\bar t$.
In each copy the density in each variable relative
to additive measure has exponent
$z_j+\lambda_j+b_j-1/2$. Indeed the two inducing
characters have the same differential, and the
multiplicative measure contributes exponent $-1$.
At a complex place this means a product of local
powers in the variable and its conjugate. Integration
by parts now gives \eqref{eq:polybasis}, including
the two equal factors in the lower entry. For $I_j$
use the central character directly, since the added
powers of $xt$ are invariant under $(x,t)\mapsto
(zx,t/z)$. This proves \eqref{eq:polyentire} by
induction using \eqref{eq:archfirst}.

\paragraph{Elimination at a pole.}
Let $s_0$ be any pole of $D_\chi\Lambda_F(s,r,\eta\chi)$,
of order $p>0$. Such poles lie in $0<\Re s_0<1$:
by Brauer induction $\Lambda_F(s,r,\eta\chi)$ is a quotient of
products of Hecke $L$-functions. The quotient is holomorphic and
nonzero on $\Re s\ge1$. Indeed, at $1+iu$ absorb $\nu^{iu}$ into
the twist. The resulting representation is still irreducible of
dimension two, so the trivial character has net multiplicity zero
by Frobenius reciprocity. The other Hecke factors are regular and
nonzero at one. The functional equation gives holomorphy on
$\Re s\le0$. The archimedean factors are finite and nonzero
in the open critical strip. By \eqref{eq:polyentire} and the possible
choice of $f$ with $Z_{\mathbf b}(s_0,f)\ne0$, every
$C_{\mathbf b}$ vanishes at least to order $p$ after
substitution. Work in the ring of holomorphic germs
at $s_0$ modulo $(s-s_0)^p$. In this ring, applying
\eqref{eq:polybasis} and putting all the Laurent
variables $a_j$ equal to one gives
\begin{equation}\label{eq:polyrel}
                     P_3P_2P_1 e_{\mathbf0}=0.
\end{equation}
This formal substitution is possible because we kept
\emph{all} the coefficients. The unit $e$ remains fixed.

Order the vectors $\mathbf b\in\Z^n$ lexicographically
by $(\sum_j b_j,b_1,\ldots,b_n)$, using the signed sum.
This order is preserved by translation. Write $c(X)z^\alpha$ for the leading
$z$-term of $Q$, with $|\alpha|=h$. For $l=2,3$ each
factor of $P_l$ shifts a basis index by at most $\alpha$
in this order. Its coefficient at displacement $\alpha$
is a nonzero scalar times $c(X)$, independently of the
starting index. Indeed only the upper generators can
supply total displacement $h$, and their coefficients
in $X_{l,j}$ after the substitution are $e_j^{-1}$
and $1$ respectively. In particular this statement
remains valid as a polynomial identity even when
$c(X)$ specializes to zero at the pole.

Let $N_l$ be the number of factors in $P_l$. Its
top displacement is $N_l\alpha$, with coefficient a
nonzero scalar times $c(X)^{N_l}$. If $P_l v=0$
and the support of $v$ has at most $N$ possible
indices, then
\[
                         c(X)^{N_lN}v=0.
\]
To prove this, look at the largest possible index
of $v$ plus $N_l\alpha$. Only that index of $v$ can
contribute. Hence multiplication by $c(X)^{N_l}$
kills its coefficient and commutes with $P_l$.
Induction removes the remaining indices. This argument
uses no division in the ring of germs.

The supports of $P_2P_1e_{\mathbf0}$ and
$P_1e_{\mathbf0}$ lie in a fixed finite box, since
each Lie generator shifts by at most one and the
formal degree bounds in \eqref{eq:polysteps} depend
only on $n,h$. Applying the preceding observation
twice to \eqref{eq:polyrel} gives
$c(X)^K P_1e_{\mathbf0}=0$ for a fixed $K$ independent
of the twist and pole. Explicitly one may take
$K=N_3^2+N_2^2$, where $N_2=(2h+1)^n$ and
$N_3=(2h(1+N_2)+1)^n$. Indeed these are upper
bounds for the numbers of indices in the supports
of $P_1e_{\mathbf0}$ and $P_2P_1e_{\mathbf0}$
respectively.

Now $P_1=Q(\mathbf X_1,\mathcal A)$. In
$P_1e_{\mathbf0}$ only the pure lower terms from
$c(X)z^\alpha$ contribute to the coefficient at
$-\alpha$. All $e_j-1$ are nonzero. Consequently
\begin{equation}\label{eq:polyfactor}
 c(X)^{K+1}\prod_j\prod_{b=1}^{\alpha_j}
                 (z_j+\lambda_j+1/2-b)^2
                  =0\pmod{(s-s_0)^p}.
\end{equation}
At a real place no factor in the product vanishes.
At a complex place vanishing requires
$\Re s_0=1/2$ and
$\pm m_v(\eta\chi)=2b-1$ in the corresponding copy.
Thus the nonzero ideal polynomial
$D'=D c^{K+1}$ cancels all poles to their full orders
apart from twists having some complex angular exponent
in the finite list $\{\pm1,\pm3,\ldots,\pm(2h-1)\}$.

\paragraph{Removing the angular exceptions.}
If there are complex places apply the same argument
with $D'$ in place of $D$ and
\[
     Q'(z)=\prod_{v\ {\rm complex}}
          \prod_{b=1}^{h}
      \big((z_{v,+}-z_{v,-}+m_v(\eta))^2-(2b-1)^2\big).
\]
This new multiplier vanishes identically in $s$ at
each exceptional twist, so $Q'_\chi D'_\chi\Lambda_F$
is entire for all $\chi$. For any putative residual
pole we can now order the coordinates within each
pair after fixing $\chi$. Give priority to the minus
index for $m_v(\eta\chi)\ge0$ and the plus index
otherwise. The leading monomial of $Q'$ then has
coefficient one and within each pair uses only the
prioritized coordinate. For it none of the lowering
factors in \eqref{eq:polyfactor} can vanish, since
the signed angular exponent is nonpositive. This
contradicts \eqref{eq:polyfactor} for any positive
pole order. In the absence of complex places the
first application had no exceptions. Thus in all
cases $D'_\chi\Lambda_F(s,r,\eta\chi)$ is entire for
every $\chi$, and Proposition~\ref{prop:twists} after
twisting by $\eta$ proves the theorem for $s_F\ge2$.
\end{proof}

\subsection{The polynomial criterion at one archimedean place}
\label{ssec:germcriterion}
\sectionopening{In this subsection, we complete the proof of the polynomial criterion for fields with one archimedean place and include character values on ideals of norm one in Corollary~\ref{cor:mixedpoles}.}

We finish the proof of Theorem~\ref{thm:polymult}.
When $s_F=1$ the congruence unit used in
\eqref{eq:fourdefect} need not exist. Instead we will use
all common periods of some Fourier series. Near each
period there are two coordinates related by inversion.
The corresponding Mellin integrals can have poles in
only a finite-width strip in either coordinate. Comparing
their principal parts at all the periods determines the
top coefficient of $Q$.

\begin{proof}[Proof of Theorem~\ref{thm:polymult} for $s_F=1$]
Let $k=F_\infty=\R$ or $\C$, $n=[k:\R]$ and
$|x|_v=|x|_{\rm ord}^n$. Use $d^\times x=dx/|x|_v$
with the self-dual additive measure above.
Absorb any ideal polynomial $D$ into $Q$ and use
\eqref{eq:defectpoly} with $D=1$. Its proof up to that
identity used no assumption on the number of units.
Write
\[
      Q(z,X)=\sum_{\mathfrak l} Q_{\mathfrak l}(z)
                     X_{\mathfrak l},\qquad
      X_{\mathfrak l}=\prod_{\mathfrak p}
                X_{\mathfrak p}^{\ord_{\mathfrak p}\mathfrak l}.
\]
Put $h=\deg_z Q$. For $h=0$ use
Proposition~\ref{prop:twists} after twisting by $\eta$.
Assume $h>0$ and choose any $z^\alpha$ of total degree
$h$ in $Q$ with nonzero coefficient $c_\alpha(X)$.

\paragraph{Fourier series as distributions.}
Put $\xi=\mu_2/\mu_1$, either a real sign character or
trivial. For the local test function $\Phi$ set
\[
              H(x)=\int_k \xi(u)^{-1}\Phi(u,ux)\,du .
\]
Every $H\in C_c^\infty(k^\times)$ occurs. Indeed take
$\Phi(u,t)=\xi(u)\varphi(u)H(t/u)$ with $\varphi$
smooth of integral one supported in a compact set away
from zero. For these functions the definition of $W_f$
by the partial Fourier transform gives
\begin{align*}
 W_f(a(y))&=\mu_2(y)|y|_v^{1/2}
                       \int_k H(x)\psi(-yx)\,dx,\\
 W_f(w a(y))&=\mu_1(y)|y|_v^{-1/2}
       \int_k H(x)\xi(x)^{-1}|x|_v^{-1}\psi(1/(yx))\,dx .
\end{align*}
In the first integral substitute $u=y/t$ for the
multiplicative integration and $ux$ for the second
argument of $\Phi$. For the second use $w a(y)=
y a(y^{-1})w$ and observe that $R(w)\Phi$ gives
$\xi(-x)|x|_v^{-1}H(-1/x)$ in place of $H(x)$.

For each fractional ideal $\mathfrak b$ put
\begin{align*}
 P_{\mathfrak b}(x)&=(N\mathfrak b)^{-1/2}
       \sum_{\gamma\in F^\times} A((\gamma)\mathfrak b)
                     \mu_2(\gamma)\psi(-\gamma x),\\
 \widetilde P_{\mathfrak b}(x)&=
        \epsilon_f(N\mathfrak b/N\mathfrak h)^{1/2}
       \sum_{\delta\in F^\times}
        \widetilde A((\delta)\mathfrak h/\mathfrak b)
                     \mu_1^{-1}(\delta)\psi(\delta x).
\end{align*}
These sums define periodic distributions on $k$.
The frequencies lie in the full lattices
$\mathfrak b^{-1},\mathfrak b/\mathfrak h$, and the
coefficients grow at most polynomially. Pairing against
a compactly supported smooth function gives an absolutely
convergent series, by repeated integration by parts in
a coordinate of maximal frequency. On each compact set
this bounds the pairing by a constant times a finite
sum of derivative suprema, so we may also use functions
of sufficiently high finite differentiability. The
periods include $\mathfrak b,\mathfrak h/\mathfrak b$
respectively by integrality of traces. All pairings are
linear in the test function, without conjugation.

Our formulas for $W_f$ give $U_{\mathfrak b}(a(y))$
by pairing $H(x)$ with
$\mu_2(y)|y|_v^{1/2}P_{\mathfrak b}(yx)$, since
$|N_{F/\Q}\gamma|=|\gamma|_v$. They give
$V_{\mathfrak b}(a(y))$ with $P_{\mathfrak b}(yx)$
replaced by
\[
         \xi(yx)^{-1}|yx|_v^{-1}\widetilde P_{\mathfrak b}(1/(yx)),
\]
by putting $\delta=\gamma^{-1}$. A composition of a
distribution with a smooth change of variable means
the pairing after the inverse substitution, including
its absolute Jacobian. Thus these substitutions and
differentiations can equally be made on test functions.

Use coordinates $x_j=x$ over $\R$ and $x_+=x$,
$x_-=\bar x$ over $\C$. Use ordinary differentiation
in the first case and the two Wirtinger derivatives
in the second. With $\lambda_j$ as in
\eqref{eq:polybasis} set
$\mathcal D_j=-x_j\partial_j-\lambda_j-1/2$.
Applying the left derivatives at $a(y)$ and then
setting $y=1$ shows that \eqref{eq:defectpoly} is the
following identity of distributions on $k^\times$:
\begin{equation}\label{eq:germdefect}
 \sum_{\mathfrak l} Q_{\mathfrak l}(\mathcal D)
                 P_{\mathfrak b/\mathfrak l}(x)
 =
 \sum_{\mathfrak l} Q_{\mathfrak l}(\mathcal D)
   \left(\xi(x)^{-1}|x|_v^{-1}
               \widetilde P_{\mathfrak b/\mathfrak l}(1/x)\right).
\end{equation}
The common scalar in the pairing is responsible for
$-\lambda_j-1/2$.

\paragraph{Local Mellin integrals.}
Write $\theta_m(x)=\sgn(x)^m$ for $m\bmod 2$ over $\R$,
and $\theta_m(x)=(x/|x|_{\rm ord})^m$ for $m\in\Z$
over $\C$. For a distribution $P$ near zero of finite
order on compact sets define
\[
       M_m P(s)=
       \big\langle P(t),\rho(t)\theta_m(t)|t|_v^{s-1}\big\rangle ,
\]
where $\rho$ is smooth, compactly supported in that
neighborhood and equal to one near zero. Initially
$\Re s$ is large enough that all required derivatives
of the test function exist and vanish at zero. Changes
of cutoff add entire functions. We write $\equiv$ for
equality modulo entire functions.

We claim that for $P=P_\mathfrak b,\widetilde P_\mathfrak b$
and any $b\in F$, the transform of $P(b+t)$ continues
meromorphically with poles only in $0<\Re s<1$.
First, if the Fourier series of the translated
distribution is $\sum_{\gamma\ne0} a_\gamma
\psi_\pm(\gamma t)$ with $\psi_\pm(x)=\psi(\pm x)$,
then
\begin{equation}\label{eq:germgamma}
 M_m(P(b+\cdot))(s)
       \equiv G_\pm(s,m)
          \sum_{\gamma\ne0}a_\gamma
                  \theta_m^{-1}(\gamma)|\gamma|_v^{-s},
 \qquad
 G_\pm(s,m)=
  \epsilon_v(1-s,\theta_m^{-1},\psi_\pm)
          \frac{L_v(s,\theta_m)}{L_v(1-s,\theta_m^{-1})}.
\end{equation}
To verify this, apply \cite[Theorem 4.18(e)]{Poonen}
to a smooth function compactly supported away from
zero with quasicharacter $\theta_m^{-1}|\cdot|_v^{1-s}$.
It gives the Fourier transform of the homogeneous
density $\theta_m(t)|t|_v^{s-1}$ away from frequency
zero, with precisely the displayed scalar and powers.
Away from zero this equality holds for $\Re s>0$ by
the local functional equation, since the density is
integrable at zero and the transformed test function
is Schwartz. We need no assertion about terms supported at frequency
zero. Either sign of the additive character
has the same self-dual measure.

Subtracting the Fourier transform of
$(1-\rho(t))\theta_m(t)|t|_v^{s-1}$ adds an entire,
rapidly decreasing correction at large frequencies,
locally uniformly in $s$. Indeed for $s$ in a compact
set, derivatives of sufficiently high order $l$ of
this tail are integrable. At ordinary radius $R\ge1$
outside the cutoff they are
$O(R^{n(\Re s-1)-l})$, with the same integrability
after inserting fixed powers of $\log R$ if $l$
is chosen large enough.

On a cone where one
coordinate of the frequency in the trace pairing
has modulus comparable to the whole frequency,
differentiate $l$ times in the dual coordinate,
transform the integrable derivative and divide by the
$l$th power of the corresponding nonzero Fourier
multiplier. This computes the distributional transform
there by integration by parts on Schwartz test functions. We
may take $l$ arbitrarily large. Thus the correction
can be summed against the polynomially bounded
coefficients. In the initial half-plane the compactly
supported density has continuous Fourier transform,
so the equalities there hold pointwise at the lattice
frequencies. This proves \eqref{eq:germgamma}.

We explain the meromorphic continuation of the series
on the right, including the translation by $b$. Apart
from a constant, the coefficients have the form
\[
 A'((\gamma)\mathfrak a_0)\,\mu(\gamma)
                                      \psi_\pm(b\gamma)
\]
with $(A',\mu,\mathfrak a_0)$ equal to
$(A,\mu_2,\mathfrak b)$ or
$(\widetilde A,\mu_1^{-1},\mathfrak h/\mathfrak b)$.
Write $\sigma'$ for $\sigma$ or $\sigma^\vee$
accordingly. Thus $\mu$ occurs in $\sigma'_v$.
For the ideal $\mathfrak a=(\gamma)\mathfrak a_0$
put $k_{\mathfrak p}=\ord_{\mathfrak p}\mathfrak a$.
Use fixed uniformizers and write
$\gamma=\varpi^{k_{\mathfrak p}-\ord_{\mathfrak p}\mathfrak a_0}
 u_{\mathfrak p}$ locally. By global additivity the
archimedean phase equals a product of the opposite
finite phases, trivial outside a fixed finite set of
primes. At each of these primes it is a function of
$k_{\mathfrak p}\ge0$ and of $u_{\mathfrak p}$ modulo
a fixed unit congruence subgroup. For large $k_{\mathfrak p}$
it is one. Expand it on the finite unit group as
\[
        \sum_{\rho_{\mathfrak p}}
             c_{\rho_{\mathfrak p}}(k_{\mathfrak p})
                                    \rho_{\mathfrak p}(u_{\mathfrak p}).
\]
In particular the coefficients for nontrivial
$\rho_{\mathfrak p}$ eventually vanish and that for
the trivial character is eventually one.

Set $\chi_\infty=\theta_m/\mu$. On summing over
generators of $\mathfrak a/\mathfrak a_0$, a term
survives only if
$\prod_{\mathfrak p}\rho_{\mathfrak p}(\varepsilon)
=\chi_\infty(\varepsilon)$ on the finite group of
global units. In that case prescribe the finite unit
characters $\rho_{\mathfrak p}^{-1}$ and the indicated
infinite character. Their product extends trivially
over $F^\times$ by this compatibility and then to an
idele class character $\chi$ by taking roots across
the finite ideal class group. Write $\chi_f(\mathfrak a)$
using only powers of the chosen uniformizers at the
finite places. Triviality on $F^\times$ gives
\[
  \mu(\gamma)\theta_m^{-1}(\gamma)
            \prod_{\mathfrak p}\rho_{\mathfrak p}(u_{\mathfrak p})
       =\chi_f(\mathfrak a)\chi_f(\mathfrak a_0)^{-1}.
\]
Also $|\gamma|_v=N\mathfrak a/N\mathfrak a_0$.
Separate the class $[\mathfrak a_0]$ by finite
character orthogonality, absorbing class characters
into $\chi$. The resulting Dirichlet series are
$L_f(s,\sigma'\chi)$ times entire factors. In fact
at a prime with nontrivial unit character the modified
local series is a polynomial, and division by the
local $L$-factor multiplies it by another polynomial.
With trivial unit character the modified series
differs from that local factor by a polynomial. The
remaining constants and norm powers are entire.

Since $\mu\chi_\infty=\theta_m$, the numerator
$L_v(s,\theta_m)$ of \eqref{eq:germgamma} is one
of the two factors at infinity. Thus each term is
a completed twist multiplied by entire factors, using
that reciprocal archimedean factors are entire.
The strip assertion now follows from the solvable
case and the proof of Theorem~\ref{thm:zeros} for
both $r$ and its dual. In particular we have used
meromorphic continuation for twists ramified at the
finite places, with no extra holomorphy assumption.

We will use the unshifted formula in the following
form. For $\chi\in\Omega$ with
$\chi_\infty=\theta_m/\mu_2$, and one $\mathfrak b$
per ideal class,
\begin{equation}\label{eq:germclass}
 \sum_{[\mathfrak b]}(N\mathfrak b)^{1/2-s}
      \chi_f(\mathfrak b) M_m P_{\mathfrak b/\mathfrak l}(s)
 \equiv
 |\mathcal O_F^\times| G_-(s,m)
                   X_{\mathfrak l} L_f(s,\sigma\chi).
\end{equation}
Indeed each integral ideal
$\mathfrak a=(\gamma)\mathfrak b/\mathfrak l$
occurs once per unit in this sum, with
$\mu_2(\gamma)\theta_m^{-1}(\gamma)=\chi_f((\gamma))$.
The archimedean factors and $G_-$ are holomorphic and
nonvanishing in the open strip. Every $\chi\in\Omega$
can be brought to this normalization by replacing
$(\chi,s)$ by $(\chi\nu^{it},s-it)$, which preserves
$z,X$ and the pole orders.

\paragraph{Two coordinates at a period.}
Fix $\mathfrak b$ and let $c$ range over the nonzero
elements of the full lattice
$\bigcap_{\mathfrak l}\mathfrak b/\mathfrak l$,
intersecting over the support of $Q$. At $x=c+t$
the left side of \eqref{eq:germdefect} is
\[
             \mathcal F_c(t)=\sum_{|\beta|\le h} c^\beta F_\beta(t),
   \qquad c^\beta=\prod_j c_j^{\beta_j}.
\]
Indeed we have applied $Q_{\mathfrak l}$ with
$\mathcal D_j$ replaced by
$-(c_j+t_j)\partial_{t_j}-\lambda_j-1/2$
to $P_{\mathfrak b/\mathfrak l}(t)$ by periodicity.
Here $F_\beta$ is independent of $c$, and for our
chosen index of top degree,
\begin{equation}\label{eq:germtop}
 F_\alpha=(-1)^h\partial^\alpha
            \sum_{\mathfrak l}c_{\alpha,\mathfrak l}
                          P_{\mathfrak b/\mathfrak l},
 \qquad c_\alpha(X)=\sum_{\mathfrak l}
                        c_{\alpha,\mathfrak l}X_{\mathfrak l}.
\end{equation}

For the right side use $u=t/(1+t/c)$, so that
$y=1/x=1/c-u/c^2$. Pulling $\xi(x)^{-1}|x|_v^{-1}$
outside $\mathcal D_j$ replaces this operator by
\[
     y_j\partial_{y_j}+1/2-\lambda_j
        =(u_j-c_j)\partial_{u_j}+1/2-\lambda_j .
\]
Since $x=c/(1-u/c)$ we have the identity near zero
\begin{equation}\label{eq:germchart}
     |1-u/c|_v^{-1} \mathcal F_c\big(u/(1-u/c)\big) = J_c(u),
\end{equation}
where $J_c$ is the sum of the $Q_{\mathfrak l}$
applied with these new operators to
\[
  \xi(c)^{-1}|c|_v^{-1}\,
         \widetilde P_{\mathfrak b/\mathfrak l}(1/c-u/c^2).
\]
In particular all the $M_m F_\beta$ and $M_m J_c$
have poles only in
\begin{equation}\label{eq:germstrip}
                       0<\Re s<1+h/n .
\end{equation}
In fact $1/c\in F$, and scaling the argument by a
nonzero constant only introduces a nonvanishing
entire factor modulo changes of cutoff. Multiplication
by one coordinate shifts the argument of $M$ by
$1/n$, and differentiation shifts it by $-1/n$
with a linear multiplier, by integration by parts.
The angular exponent shifts by one in one direction
or the other. Differentiating the cutoff adds an
entire term. Thus each displayed affine differential
operator can preserve the strip or enlarge it on
the right by $1/n$, proving \eqref{eq:germstrip}.

\paragraph{Comparing the principal parts.}
Fix $s_0$ with $0<\Re s_0<1$ and an angular index $m_0$.
Use $p=s_0$ over $\R$ and $p_\pm=s_0\pm m_0/2$
over $\C$. For $\mathbf j\in\Z^n$ set
\[
 S_{\mathbf j}=s_0+\frac1n\sum_i j_i,\qquad
 m_{\mathbf j}=
 \begin{cases}
       m_0+j\bmod 2 & (k=\R),\\
       m_0+j_+-j_- & (k=\C).
 \end{cases}
\]
Retain the principal parts
\[
 A_{\mathbf j,\beta}(w)=
     M_{m_{\mathbf j}}F_\beta(S_{\mathbf j}+w)
                      \pmod{\mathcal O_{w=0}} .
\]
These take values in the module of meromorphic germs
modulo holomorphic germs, so multiplication by a
holomorphic function of $w$ is well defined.
By \eqref{eq:germstrip} only
$-n<\sum_i j_i<h+n$ can contribute.

Suppose $\sum_i j_i\le -n$. Then
$M_{m_{\mathbf j}} J_c(S_{\mathbf j}+w)$ is holomorphic
at zero. Compute this same transform on the left of
\eqref{eq:germchart} by changing variables from $u$ to $t$.
The factor $|1-u/c|_v^{-1}$ cancels the Jacobian
in $d^\times u=|1+t/c|_v^{-1}d^\times t$.
The angular and radial powers give the original weights
in $t$ multiplied by
\[
           \prod_i(1+t_i/c_i)^{-p_i-w-j_i},
\]
with branches at one. In the real case the factor
$1+t/c$ is positive on a sufficiently small neighborhood.
Expand in powers of $t_i$ and use
$\theta_{m_{\mathbf j}}(t)|t|_v^{S_{\mathbf j}}
 t^{\mathbf a}=
 \theta_{m_{\mathbf j+\mathbf a}}(t)|t|_v^{S_{\mathbf j+\mathbf a}}$.
We get, modulo holomorphic germs,
\begin{equation}\label{eq:germlaurent}
     0=\sum_{\beta,\,\mathbf a\ge0}
        c^{\beta-\mathbf a}
        \prod_i\left((-1)^{a_i}
                   \binom{p_i+w+j_i+a_i-1}{a_i}\right)
                   A_{\mathbf j+\mathbf a,\beta}(w).
\end{equation}

Indeed the substitution holds first far to the right.
For each $\mathbf j,c$ one may expand to a sufficiently
large finite order $L$. The remainder vanishes to order
$L+1$ at zero, and each derivative of order $l\le L$
loses at most $l$ powers of the ordinary radius,
uniformly on compact sets of $w$. Hence after inserting
the Mellin density, for $L$ large it is a holomorphic
family of test functions of the required finite differentiability
on a half-plane containing $w=0$. This justifies the
continuation, and terms with $\sum_i(j_i+a_i)\ge h+n$
give zero principal part. Thus the displayed sum is
finite for each $\mathbf j$, with no bound needed on
the pole orders as the angular index varies.

All Laurent coefficients in $c$ in \eqref{eq:germlaurent}
vanish. In fact we can clear negative powers and compare
each polar coefficient on the full lattice with its
origin removed. After an invertible linear change of
coordinates the assertion is polynomial interpolation
on $\Z^n\setminus\{0\}$, by ordinary one-variable
interpolation in succession. This change is invertible
also for $c,\bar c$, since a real basis of $\C$
and its conjugates give a matrix of nonzero determinant.

In particular take the coefficient of $c^{\mathbf j}$.
Then $\mathbf a=\beta-\mathbf j$. This is exactly the
coefficient of $T^{-\mathbf j}$ in the formal series
\begin{equation}\label{eq:germgen}
       \prod_i(1-T_i)^{p_i+w-1}
       \sum_\beta A_{\beta,\beta}(w)
             \prod_i\left(\frac{1-T_i}{T_i}\right)^{\beta_i}.
\end{equation}
Indeed the exponent in the binomial coefficient is
now $p_i+w+\beta_i-1$. We have proved that every
term of total degree at least $n$ in \eqref{eq:germgen}
vanishes. Since the individual exponents are bounded
below by $-h$, this series is a Laurent polynomial
with coefficients in the principal part module.

If any $A_{\beta,\beta}$ is nonzero, take the highest
pole order among this finite set and denote the
coefficients at that order by $a_\beta$. Then
\[
     \prod_i(1-T_i)^{p_i-1} R(T)
        \quad\text{is a Laurent polynomial},\qquad
     R(T)=\sum_\beta a_\beta
                  \prod_i\left(\frac{1-T_i}{T_i}\right)^{\beta_i}
        \ne 0 .
\]
Nonvanishing follows by the invertible rational
substitution $T_i\mapsto T_i^{-1}-1$. Take the
logarithmic derivative in $T_i$. This gives an equality
of rational functions since the other binomial factors
drop out. At $T_i=1$ its residue on the product side
is $p_i-1+\ord_{T_i=1} R$. It must be a nonnegative
integer. Also $0\le\ord_{T_i=1}R\le h$, since
$T_i^h R$ has degree at most $h$ in $T_i$ over the
field of the other variables. This is impossible over
$\R$ by $0<\Re s_0<1$. Over $\C$ it is impossible for
$|m_0|>2h+2$, since then one $p_i-1$ has real part
less than $-h$.

\paragraph{Conclusion from the top coefficient.}
In these cases $A_{\alpha,\alpha}=0$.
By \eqref{eq:germtop} and integration by parts this
means the following germ is holomorphic:
\[
     \left(\prod_i\prod_{a=0}^{\alpha_i-1}(p_i+w+a)\right)
       \sum_{\mathfrak l} c_{\alpha,\mathfrak l}
              M_{m_0}P_{\mathfrak b/\mathfrak l}(s_0+w).
\]
Indeed each differentiation of the Mellin density
lowers one individual exponent by one and multiplies
by its previous exponent. The signs cancel. The
prefactor is nonzero at zero over $\R$ and also over
$\C$ in the indicated range of $m_0$. Thus summing
over ideal classes in \eqref{eq:germclass} gives
\[
            c_\alpha(X)\Lambda_F(s,r,\eta\chi)
                  \quad\text{holomorphic at }s=s_0 .
\]
This holds for all $s_0$ in the strip and, by the
norm translation, for every $\chi\in\Omega$ except
possibly finitely many families modulo norm powers
in the imaginary quadratic case. Indeed in that
case we omitted only bounded angular indices and
the remaining ambiguity at fixed infinity type is
a class group character. Multiply $c_\alpha$ by
the equal-norm factors constructed before
\eqref{eq:polyz} for these families, obtaining
a nonzero ideal polynomial. There are no poles
outside the strip. Proposition~\ref{prop:twists}
after twisting by $\eta$ proves the assertion.
\end{proof}

The theorem allows simultaneous algebraic exceptions in
the radial and angular coordinates. For $s_F>1$ it
does not reduce the criterion to finite-order twists. Those
lie on the subspace $t=0$, and the complement is not
among the permitted exceptional sets.

We may retain finitely many values of the unramified
character as well as the archimedean exponents.

\begin{corollary}\label{cor:mixedpoles}
Under the hypotheses of Theorem~\ref{thm:zarpoles} take
multiplicatively independent fractional ideals
$\mathfrak l_1,\ldots,\mathfrak l_b$ of absolute norm
one. If there is no match, the pairs
\[
       (\tau(\chi),\xi(\chi)),\qquad
       \xi(\chi)=\big(\chi_f(\mathfrak l_j)\big)_{1\le j\le b},
       \qquad D_\chi(s)\Lambda_F(s,r,\eta\chi)
                         \text{ having a pole},
\]
for $\chi\in\Omega$ are Zariski dense in
$\mathcal T\times(S^1)^b$. Thus no nonzero polynomial
in the archimedean coordinates with Laurent polynomial
coefficients in $\xi$ vanishes on all these pairs.
\end{corollary}
\begin{proof}
Replace each $\xi_j$ by the Laurent monomial in
the prime variables given by the factorization of
$\mathfrak l_j$. Distinct monomials remain distinct
by independence, and under substitution at $\chi,s$
we get $\xi_j(\chi)$ because $N\mathfrak l_j=1$.
In any proposed nonzero relation also use differences of
the $z$ coordinates for the polynomial variables of
$\mathcal T$ as in the deduction of
Theorem~\ref{thm:zarpoles}. These two substitutions
together are injective since they use disjoint sets
of indeterminates. After multiplying by $D$ and clearing
Laurent monomials we obtain a nonzero multiplier
satisfying \eqref{eq:polycancel}. Indeed before clearing
denominators the extra factor is constant in $s$ at
each $\chi$, and is zero at each twist having a surviving
pole. Theorem~\ref{thm:polymult} gives a contradiction.
\end{proof}

\section{Pole gaps, test functions and zero multiplicities}\label{sec:polecounts}
\sectionopening{In this section, we bound the gaps between pole ordinates over $\Q$ when $r$ has no match (Theorem~\ref{thm:polegaps}), record restrictions on the archimedean test functions (Proposition~\ref{prop:translatedmellin} and Corollary~\ref{cor:affineq}), give a criterion by multiple zeros over the projective field (Proposition~\ref{prop:scalarzeros}) and determine what the subgroup conditions allow (Proposition~\ref{prop:ordercone}).
\par
We end with a zero-multiplicity consequence of the rank-sixteen alternative (Proposition~\ref{prop:bqzeros}) and a count of the twists that must have a pole when the abelian obstruction of Theorem~\ref{thm:abelian} is nontrivial (Theorem~\ref{thm:crowd}).}
\subsection{Gaps between pole ordinates over the rationals}
\label{ssec:polegaps}
\sectionopening{In this subsection, we assume there is no match over $\Q$. For either sign, Theorem~\ref{thm:polegaps} gives an interval about $X$ on a logarithmic scale containing a pole ordinate for all sufficiently large $X$.}

Booker gives the qualitative dichotomy in
Corollary~\ref{cor:booker} and mentions a slowly growing
lower bound for the number of poles in
\cite[Remark 2, p.~1092]{Booker}. We give quantitative
bounds. The first concerns one function, even after
multiplication by a Dirichlet polynomial. The second
uses a fixed finite family and gives a power bound.
Both count distinct ordinates, without multiplicity.

Let $r$ be irreducible of dimension two over $\Q$ with
Artin conductor $N$. Take a nonzero polynomial
\[
         D(s)=\sum_{\ell\mid L}d_\ell\ell^{1/2-s}
\]
with $L$ a positive integer. Set $M=NL$. For an interval
$I\subset(0,\infty)$ and $\delta\in\{1,-1\}$ let
$P_\delta(I)$ count the distinct $t\in I$ such that
$D(s)L(s,r)$ has a pole with imaginary part $\delta t$.
Write
\[
 S_M(Y)=\sum_{\chi\bmod M}
     \#\{t\in[-Y,Y]:L(s,r\otimes\chi)
                 \text{ has a pole with imaginary part }t\}.
\]
Use primitive local factors for every character, including
those induced from proper divisors of $M$. Let $\varphi$
denote Euler's totient function.

\begin{theorem}\label{thm:polegaps}
Suppose $r$ has no match. Then for either sign $\delta$
the following assertions hold.
\begin{enumerate}
\item With $a=5\varphi(M)$, there is a constant $C>1$ such
that for all sufficiently large $X$,
\begin{equation}\label{eq:gaplog}
 P_\delta\left(\left[
     \frac{X}{C(\log X)^a},\,CX(\log X)^a\right]\right)\ge1 .
\end{equation}
In particular
\[
     \liminf_{X\to\infty}
        \frac{\log\log X}{\log X}\,P_\delta([1,X])
                                   \ \ge\ \frac1{2a}.
\]
\item For any $0<b<\beta<1/2$ and $0<\eta<1$,
\begin{equation}\label{eq:gappower}
             P_\delta([X^\eta,X])\, S_M(X^\beta)
                                 \gg_{b,\beta,\eta,r,D,L} X^b
\end{equation}
for all sufficiently large $X$. In particular
\[
      \liminf_{X\to\infty}
         \frac{\log(1+S_M(X))}{\log X}\ \ge\ \frac14 ,
      \qquad
      \limsup_{X\to\infty}
         \frac{\log(1+S_M(X))}{\log X}\ \ge\ \frac13 .
\]
\end{enumerate}
\end{theorem}

We can take $D=1$, $M=N$. Thus it suffices for a match
that all the finitely many twists modulo $N$ have
$O(X^{1/3-\varepsilon})$ pole ordinates up to height $X$,
for some $\varepsilon>0$. The theorem does not assert a
power bound for each individual twist. If $r$ has no match, there are only
$\varphi(N)$ twists, and the pigeonhole principle applied to
$\varepsilon=1/n$, $n=1,2,\ldots$, gives one character $\chi$ modulo
$N$ such that, for every $\varepsilon>0$, the function
$L(s,r\otimes\chi)$ has more than $X^{1/3-\varepsilon}$ pole ordinates
in $[-X,X]$ for arbitrarily large $X$.

\begin{proof}
The proof has two frequency variables. At a fixed
multiplicative scale $T$, localize the Fourier series
near the period $1$ and to additive frequencies near
$\pm T$. A gap in pole heights near $2\pi T$ makes
the resulting integral negligible by moving a contour.
On the other hand, as a function of $\log T$, the
integral is approximated by an exponential polynomial
coming from the twists modulo $M$. We will compare
the ranks of matrices of translates of this polynomial.

\paragraph{The two contours.}
If the projective image is solvable, $r$ has a match by
Langlands--Tunnell (Subsection~\ref{ssec:settled}, item~1), so we may
assume projective image $A_5$.
Use the notation of Subsection~\ref{ssec:germcriterion}
with $\sigma=r$, $\mu_j=\sgn^{e_j}$ and
$e(x)=\exp(2\pi i x)$. The Fourier distributions we
need are
\begin{align*}
 P(x)&=\sum_{\ell\mid L} d_\ell\sqrt\ell
         \sum_{n\ne0} A(|n|)\sgn(n)^{e_2}e(n\ell x),\\
 \widetilde P(x)&=\epsilon_f\sum_{\ell\mid L}
       \frac{d_\ell}{\sqrt{N\ell}}
           \sum_{n\ne0}\widetilde A(|n|)
                          \sgn(n)^{e_1}e(-nx/(N\ell)).
\end{align*}
They are the same linear combinations of
$P_{1/\ell}$ and $\widetilde P_{1/\ell}$, using
positive generators for ideals. On $x>0$ put
$B(x)=P(x)-x^{-1}\widetilde P(1/x)$.
For $g\in C_c^\infty(0,\infty)$,
\begin{equation}\label{eq:gapcontours}
 \langle B,g\rangle
   =\frac1{2\pi i}\left(\int_{(2)}-\int_{(-1)}\right)
            U(s)\int_0^\infty x^{-s}g(x)\,dx\,ds ,
 \qquad U(s)=G_-(s,e_2)D(s)L(s,r).
\end{equation}
Indeed for one pair of opposite frequencies, insert
Mellin inversion of its pairing against $g$ in the
positive frequency parameter. The transform is
$G_-(s,e_2)\int x^{-s}g(x)\,dx$ by the homogeneous
Fourier identity used in \eqref{eq:germgamma}. The
two signs in the frequency sum account for both
halves of the real line in that identity. The pairing
is bounded at zero and rapidly decreasing at infinity
with its Euler derivatives, so inversion is valid on
the line $2$, by ordinary Fourier inversion in the
logarithm, that is, Mellin inversion. The sum converges
absolutely there. For the second integral the same
calculation at $1-s$ gives
\[
 G_+(1-s,e_1)\epsilon_f N^{1/2-s}D(s)L(1-s,r^\vee)=U(s)
\]
by the functional equation and \eqref{eq:epsfamily}.
Indeed the two one-dimensional epsilon factors at
$s$ and $1-s$ with opposite additive characters and
dual multiplicative characters multiply to one, by
applying the local functional equation twice and
Fourier inversion. This proves \eqref{eq:gapcontours}
without any shift through poles.

The poles of $U$ are exactly those of $D(s)L(s,r)$.
Indeed the gamma quotient is nonzero and regular in the
open strip, and outside it $U$ is the completed function
times entire factors. On both integration lines $U$
has polynomial growth by the two formulas and Stirling's
estimate \cite[\S5.11(i)--(ii)]{DLMF}. On $-1\le\Re s\le2$
it also has polynomial growth at large heights where
there are no such poles within distance $6$ in ordinate.
To see this use the disk argument of \eqref{eq:thetaquot}
on a disk of radius between $4$ and $5$ centred at $2+i\tau$,
including $D$ in the numerator. The scaled quotient is
holomorphic there and the denominator has the same
lower bound at the centre. The Poisson bound applies
on the disk of radius $3$. The exponential gamma
factors cancel on passing from the scaled quotient to
$U$, leaving only polynomial factors. The exponent is
independent of the pole-free height.

\paragraph{What a gap implies.}
Fix $H\ge0$ smooth, supported in $(-1,1)$, of integral
one. For $0<\Delta<1/100$ write
\[
 H_\Delta(v)=\Delta^{-1}H((v-1)/\Delta),\qquad
 h_\Delta(u)=\int H_\Delta(v)e(-uv)\,dv .
\]
Choose a smooth $\rho$ supported in $(-1/4,1/4)$ and
one near zero. Put $\epsilon=-\delta$ and set
\[
         W_\Delta(T)=\langle B(1+t),
                           T h_\Delta(\epsilon Tt)\rho(t)\rangle .
\]
For any fixed $\kappa>0$, $J>0$, if $T\Delta^2\ge T^\kappa$
and
\begin{equation}\label{eq:gapwidth}
       P_\delta([2\pi T(1-6\Delta),\,2\pi T(1+6\Delta)])=0,
\end{equation}
then $W_\Delta(T)\ll_{\kappa,J}T^{-J}$ as $T\to\infty$.

Indeed the inner transform in \eqref{eq:gapcontours}
is rapidly decreasing in $T+|\tau|$, for $s=\sigma+i\tau$,
$-1\le\sigma\le2$, outside
\[
           |\delta\tau/(2\pi T)-1|<5\Delta .
\]
For $|\tau|\le20T$ first cut smoothly to $|t|\le\Delta$
with the cutoff one up to $\Delta/2$. The omitted part
is rapidly decreasing in $T$ since
$|h_\Delta(u)|\ll_j(1+\Delta|u|)^{-j}$ for every $j$.
Insert the Fourier integral for $h_\Delta$. The phase
derivative
\[
            -2\pi\epsilon Tv-\tau/(1+t)
\]
has modulus $\gg T\Delta$ on this support, since
$|v(1+t)-1|\le3\Delta$. In the variable $t/\Delta$
the first derivative is therefore $\gg T\Delta^2$
in modulus and all higher derivatives are $O_j(T\Delta^2)$.
Each integration by parts saves a factor $(T\Delta^2)^{-1}$,
as the rescaled amplitude after removing the outside
$T\Delta$ has bounded derivatives. The $v$-weight has
mass one. For $|\tau|>20T$ on the original support,
the first derivative is $\gg |\tau|$ in modulus and
the higher ones are $O_j(|\tau|)$, giving the required
decay directly. Now move one contour to the other
over the indicated interval in $\delta\tau$. The
hypothesis \eqref{eq:gapwidth} excludes poles there
and gives the margin required by the polynomial bound
at the endpoints. Both horizontal integrals and both
vertical tails are $O_{\kappa,J}(T^{-J})$.

\paragraph{Expansion in the scale.}
For a smooth compactly supported $f$ on $(0,\infty)$
write $f^*(s)=\int f(v)v^{s-1}\,dv$. Put
\begin{align*}
 A_0(s)&=\epsilon^{e_2}D(s)L(s,r),\\
 C_0(s)&=\epsilon^{e_1}\epsilon_f\sum_{\ell\mid L}
   d_\ell (N\ell)^{s-1/2}
      \sum_{n\ge1}\widetilde A(n)e(-\epsilon n/(N\ell))n^{-s},\\
 F_0(s)&= A_0(s)-C_0(s),\qquad
 F_k(s)=-\frac1{k!}\left(\frac{-\epsilon}{2\pi i}\right)^k
             \prod_{j=1}^k(s-j)^2\, C_0(s)\qquad(k\ge1).
\end{align*}
For any integer $K\ge1$ and $T\ge2$ we have
\begin{equation}\label{eq:gapexp}
 \begin{split}
 W_\Delta(T)={}&
     \sum_{k=0}^K\frac1{2\pi i}\int_{(2)}
                F_k(s)H_\Delta^*(s-k)T^{s-k}\,ds\\
   &+O_K\big(T^{-K}\Delta^{-2K-3}\log(2T)\big).
 \end{split}
\end{equation}

To verify this, note that the $P$ term uses $u=Tt$ and the
integrality of $n\ell$. Dropping $\rho(u/T)$ gives
$H_\Delta(\epsilon n\ell/T)$ after Fourier inversion.
For the term subtracted from it use $z=Tt/(1+t)$.
With $q=1/T$ the amplitude for the $n$th term becomes
\[
       f_q(z)=\rho\left(\frac{qz}{1-qz}\right)
            \frac1{1-qz}\,h_\Delta\left(\frac{\epsilon z}{1-qz}\right)
\]
and the phase is $e(-n/(N\ell))e(nz/(N\ell T))$.
Extend by zero outside $|qz|<1/2$, which contains
the support since $|t|<1/4$.

Take the Taylor polynomial in $q$ at zero to degree $K$.
The $k$th derivative there equals
$(z^2\partial_z+z)^k h_\Delta(\epsilon z)$.
Indeed without $\rho$ the derivative in $q$ is the
action of $z^2\partial_z+z$ and all positive derivatives
of $\rho$ at zero vanish. For the Fourier transform
with kernel $e(vz)$ this operator corresponds to
$-(2\pi i)^{-1}\partial_v(v\partial_v)$, by integration
by parts. Consequently the signs of the contributing
$n$ are precisely restricted to $\sgn n=\epsilon$.
On replacing $v$ by $\epsilon v$ the operator acquires
the additional factor $\epsilon$. Finally
\[
           ((v f')')^*(s)=(s-1)^2 f^*(s-1).
\]
Mellin inversion gives the displayed integrals, with
absolute convergence on the stated line.

For the error, uniformly for $0\le q\le 1/T$,
\[
 |\partial_z^l\partial_q^j f_q(z)|
      \ll_{l,j,B} (1+|z|)^{2j}(1+\Delta |z|)^{-B}.
\]
Indeed the derivatives of $h_\Delta$ have the same
decay as $h_\Delta$, by its Fourier formula, and
$1-qz$ stays bounded away from zero. The same bound
holds for the first amplitude $\rho(qz)h_\Delta(\epsilon z)$,
whose Taylor polynomial is just $h_\Delta(\epsilon z)$.
Using Taylor's formula and integrating by parts, both
Fourier remainders at frequency $v$ are
\[
       \ll_{K,l} T^{-K-1}\Delta^{-2K-3}(1+|v|)^{-l}.
\]
This gives the error in \eqref{eq:gapexp}, since the
absolute coefficients are at most the divisor function
and $\sum_{n\le x}\sum_{d\mid n}1\le x(1+\log x)$.
The same argument holds, with the $\Delta$ losses
omitted, for any family of weights with common compact
support in $(0,\infty)$ and uniformly bounded derivatives.

\paragraph{Which denominators occur.}
Both $A_0$ and $C_0$ are linear combinations of
$L(s,r\otimes\chi)$, $\chi\bmod M$, with coefficients
finite sums of exponentials $cB^s$, $B>0$.
Indeed expand the additive twists exactly as in
\eqref{eq:germgamma}, here on positive integers.
At $p^u\Vert N\ell$ the phases for each valuation of
$n$ require only characters modulo $p^u$, with only
the trivial character occurring from valuation $u$
onward. The resulting local polynomial corrections
introduce no new denominator. The dual representation
is $r\otimes(\det r)^{-1}$ by the exterior pairing,
and the conductor of $\det r$ divides $N$. For this
last point the local correspondents used in
Proposition~\ref{prop:twists} have central character
$\det r$ in our conventions and conductor exponent
$\ord_p N$ by the local calculation following
\eqref{eq:art}. A scalar unit congruent to one modulo
$p^{\ord_p N}$ fixes the newvector by
Lemma~\ref{lem:old}, as required. This uses no global
automorphy.

Thus
\[
              Q_*(s)=\prod_{\chi\bmod M} Q_\chi(s)
\]
is an entire common denominator by
\eqref{eq:inductionanalytic}. The products with $Q_*$
are entire of finite order. Indeed they are finite
sums of products of Hecke completions, exponentials
and reciprocal gamma factors. On fixed vertical strips
these products decay as
$\exp(-\pi(10\varphi(M))|\Im s|/4)$ up to polynomial
factors, by the same argument as in
\eqref{eq:thetaquot}. For one term the degrees are
$12+10(\varphi(M)-1)$ with two real gamma factors
removed. All poles of $A_0,C_0$ lie in $0<\Re s<1$.

\paragraph{A lower bound at some nearby scale.}
We prove that for some fixed $C_1>0$, for all large
$Y$ and every sufficiently small $\Delta>0$,
there is a $y$ such that
\begin{equation}\label{eq:gaplower}
        |y-Y|\le a\log Y+C_1,\qquad
                       |W_\Delta(e^y)|\ge e^{-2Y}.
\end{equation}
The threshold for $Y$ will be independent of $\Delta$.
First smooth in scale with a fixed smooth nonnegative
$f$ of integral one supported close to $1$:
\[
        V_\Delta(T)=\int f(v)W_\Delta(Tv)\,\frac{dv}{v}.
\]
The new Fourier weight is
$\int f(v)H_\Delta(u/v)\,dv/v$ at $u$, since scaling
$T$ by $v$ replaces $h_\Delta(t)$ by $v h_\Delta(vt)$.
By the substitution $v\mapsto u/v$ it has uniformly
bounded derivatives of every order on a common compact
support away from zero. Its Mellin transform is
$f^*(s)H_\Delta^*(s)$, with $H_\Delta^*(s)\to1$ locally
uniformly as $\Delta\to0$. In particular $V_\Delta(T)$
is $O(T\log(2T))$ for $T\ge2$ by the expansion with
this regular weight and the divisor bound. It is
$O(T)$ for $0<T\le2$, by applying the fixed distribution to functions
supported in a fixed compact set with derivatives of size $O(T)$.

The function $A_0$ has a pole. Otherwise the completion
times $D$ is entire by the strip result. Unramified
unitary characters over $\Q$ are just norm powers,
and both factors translate together under such twists.
This would give a match by Proposition~\ref{prop:twists}. For $D=1$
we have $A_0=\pm L(s,r)$, and Corollary~\ref{cor:booker} gives the
match directly; for general $D$ the route through
Proposition~\ref{prop:twists} uses \cite[Theorem 1.1]{BK}.
If $F_0$ has a pole, put $j=0$. Otherwise put $j=1$.
Then $F_j$ has a pole $\omega$ in the open strip,
since in the second case $C_0=A_0-F_0$ has one and
$(\omega-1)^2\ne0$. Take the support of $f$ so close
to $1$ that $f^*(\omega-j)\ne0$. Let $d$ be the order
of the zero of $Q_*$ at $\omega$ and $k$ the order
of this pole.

Use the kernel
\[
    K_j(u)=\frac1{2\pi i}\int_{(2)}
           \frac{Q_*(s)}{(s-\omega)^d}e^{(s-j)u}\,ds .
\]
As in \eqref{eq:sampletail}, moving to the line $U$
or $1-U$ gives, for $U$ sufficiently large,
\begin{equation}\label{eq:gaptail}
     |K_j(u)|\le \exp\{aU\log U+O(U)-(U-1)|u|\}.
\end{equation}
In particular the kernel has every exponential moment.
The proof uses $10\varphi(M)$ real gamma factors and
hence $a=5\varphi(M)$.

In the expansion for $V_\Delta(T)$ with $K=1$ we may
retain just the $j$th integral, with error
$O(T^{\gamma-j})$ for $T\ge2$ and any fixed
$0<\gamma<\Re\omega$. If $j=0$, the first correction
is $O(\log(2T))$ by the divisor bound. If $j=1$, the
entire $F_0$ has polynomial growth on $-2\le\Re s\le2$.
Indeed it is of finite order by the quotient argument
in Proposition~\ref{prop:twists} and has polynomial
growth on the edges by absolute convergence and the
rank-two functional equations. Apply the maximum
principle as in Theorem~\ref{thm:thetasample} after
division by a sufficiently high power of $3+s$.
Shifting the zeroth term to $-2$ bounds it by
$O(T^{-2})$. The Taylor remainder in either case is
$O(T^{-1}\log(2T))$. For $0<T\le2$ the same error
bound $O(T^{\gamma-j})$ follows from $V_\Delta(T)=O(T)$
and the original line of integration for the retained
term.

Convolve $V_\Delta(e^y)$ in $y$ against $K_j$ at $Y$.
The error is $O(e^{(\gamma-j)Y})$. The retained term
becomes
\[
    \frac1{2\pi i}\int_{(2)}
       \frac{Q_*(s)F_j(s)}{(s-\omega)^d}
         f^*(s-j)H_\Delta^*(s-j)e^{(s-j)Y}\,ds
\]
by inversion as in the proof of \eqref{eq:thetalower}.
Shift to $-1$. The product estimate above and uniform
bounds for the Mellin transforms on this strip justify
the shift. There is just one residue. It is
$e^{(\omega-j)Y}$ times a polynomial in $Y$ of degree
$k-1$ whose coefficients are uniformly bounded and
whose leading coefficient is bounded away from zero
for small $\Delta$, by the choice of $f$. The resulting
convolution has modulus $\gg e^{(\Re\omega-j)Y}Y^{k-1}$.

By \eqref{eq:gaptail} with $U=Y$ the contribution of
$|u|>a\log Y+C_2$ is $O(e^{-3Y})$ for a sufficiently
large fixed $C_2$. Indeed the exponent at the endpoints
is at most $-C_2Y+O(Y)$, with the remaining decay of
rate $Y-1$ absorbing the growth
$O(e^{2Y+2|u|})$ of $V_\Delta(e^{Y-u})$.
The integral of $|K_j|$ is bounded, and the extra
scale average shifts the logarithm by a bounded amount.
This proves \eqref{eq:gaplower}.

Take a fixed sufficiently small $\Delta$ and $Y=\log X$.
Then \eqref{eq:gaplower} contradicts the consequence of
\eqref{eq:gapwidth} at $T=e^y$ for large $X$, with
$J=4$. This gives \eqref{eq:gaplog}. For its counting
consequence choose disjoint logarithmic intervals
centred between $\sqrt{\log X}$ and
$\log X-a\log\log X-\log C$, spacing the centres by
$2a\log\log X+2\log C+1$. Each contains a logarithm
of a different pole height by \eqref{eq:gaplog}.

\paragraph{A finite sum of exponentials in $\log T$.}
For \eqref{eq:gappower} choose fixed $\lambda,\mu$ with
\[
     \max(2b,\eta)<\lambda<\mu<1,\qquad
     X^\lambda\le T\le X^\mu,\qquad \Delta=X^{-b}.
\]
In this range we claim that
\begin{equation}\label{eq:gaprank}
 \begin{aligned}
 W_\Delta(e^y)&=E_X(y)+O(X^{-8}),\quad
       E_X(y)=\sum_\nu e^{\zeta_\nu y} p_\nu(y),\\
 n_X&:=\sum_\nu(1+\deg p_\nu)
                 \ll S_M(X^\beta)\log X ,
 \end{aligned}
\end{equation}
where $y=\log T$ and the $p_\nu$ are nonzero polynomials.
Use \eqref{eq:gapexp} with $K$ fixed so large that
$K(\lambda-2b)>10+3b$. We will truncate at ordinates
near $\pm X^\beta/2$ and shift to $\Re s=-B$ for a
large fixed integer $B$.

Here are details ensuring polynomial bounds on the
horizontal lines and the dimension estimate. At height
$R$ with $|R|$ large, use disks centred at $2+iR$.
Scale $Q_*$ by $\exp(\pi(10\varphi(M))|R|/4)$.
On every disk of fixed radius the scaled function is
bounded by a power of $|R|$, and at its centre it is
bounded below by an inverse power by absolute convergence
on $\Re s=2$ and Stirling's formula. Consequently in
every disk of fixed radius it has $O(\log |R|)$ zeros
with multiplicity. Indeed apply the mean inequality
to its logarithm after dividing out the disk factors
for these zeros on a disk of twice the radius. Each
factor has boundary modulus one and central modulus
at most $1/2$.

Take a disk of radius $r_0$ between $2(B+5)$ and
$3(B+5)$ avoiding boundary zeros, and remove all the
interior zeros of the scaled denominator using factors
\[
               \frac{r_0(z-z_0)}{r_0^2-\bar z_0 z}
\]
in coordinates centred there. The logarithm of the
remaining absolute value is harmonic, bounded above by
$O_B(\log |R|)$, with central value bounded below by
$-O_B(\log |R|)$. On the half-radius disk it is also
bounded below by $-O_B(\log |R|)$ by the Poisson bound
applied to its difference from an upper bound. Along
a segment $[-B,2]+i\tau$, $R\le\tau\le R+1$, each
removed factor has modulus at least
$|\tau-\gamma|/(2r_0)$ for the corresponding zero
ordinate $\gamma$. The integral of
$\log(2r_0/|\tau-\gamma|)$ over this range is $O_B(1)$.
By averaging the sum, some such segment has the scaled
denominator bounded below by an inverse power of $|R|$
throughout. On it $F_k$ for $k\le K$ are bounded by
powers of $|R|$ by the numerator estimates above.
Take $R=\pm X^\beta/2$.

On every fixed strip,
\[
       H_\Delta^*(s-k)\ll_{j,K,B}
                        (1+\Delta |\Im s|)^{-j}
\]
for all $j$, by integration by parts with the Euler
derivative. Since $\beta>b$, the truncation on $2$
and horizontal integrals contribute $O(X^{-9})$ by taking
$j$ large. On $-B$ the rank-two functional equation,
Stirling's estimate and absolute convergence at
$1+B$ give
\[
          F_k(-B+i\tau)\ll_{B,K}
                          (1+|\tau|)^{1+2B+2k}.
\]
The two real gamma factors in the functional equation
each contribute a power $B+1/2$. Thus the new vertical
integrals are
\[
           \ll T^{-B-k}\Delta^{-2-2B-2k}
           \le X^{2b-(B+k)(\lambda-2b)}
\]
and we choose $B$ large enough for $O(X^{-9})$.

Only residues remain. At a pole $\omega$ of order $m$
a residue is $e^{(\omega-k)y}$ times a polynomial of
degree at most $m-1$. Every such ordinate occurs in
$S_M(X^\beta)$, and at any one ordinate the sum of
orders is $O_K(\log X)$ by the disk count for $Q_*$
and compactness at bounded height. This proves
\eqref{eq:gaprank}. The same count in successive unit
intervals also gives $n_X\ll X^\beta\log X$.

\paragraph{Comparing ranks.}
Let $I=[\lambda\log X,\mu\log X]$ and let $\mathcal B$
be the set of $y\in I$ where \eqref{eq:gapwidth}
fails for $T=e^y$. Each counted ordinate excludes
an interval of length $O(\Delta)$ and all the relevant
heights lie in $[X^\eta,X]$ for large $X$. Thus
\[
        |\mathcal B|\ll \Delta P_\delta([X^\eta,X]).
\]
Outside $\mathcal B$ we have $|E_X(y)|\ll X^{-8}$,
since $T\Delta^2\ge T^{1-2b/\lambda}$ and we can take
$J$ arbitrarily large. In the middle half of $I$,
\eqref{eq:gaplower} at the midpoint $Y$ gives a $y_0$
with $|E_X(y_0)|\ge X^{-2}/2$.

If $2n_X|\mathcal B|<|I|/4$, choose $n_X+1$ points
$u_i$ in $[0,|I|/4]$ with
$y_0+u_i-u_j\notin\mathcal B$ whenever $i\ne j$.
Inductively each previous point forbids length at most
$2|\mathcal B|$ for the next one. All arguments belong
to $I$. The square matrix
\[
                  \big(E_X(y_0+u_i-u_j)\big)_{i,j}
\]
is invertible by strict diagonal dominance, since
$n_X\ll X^\beta\log X$. Indeed in a nonzero kernel
vector consider a coordinate of maximal modulus.
But its rank is at most $n_X$ by \eqref{eq:gaprank},
since translating $e^{\zeta y}p(y)$ preserves the span
of $e^{\zeta y}y^l$ for $0\le l\le\deg p$. This is
impossible. Hence
\[
    \log X\ll n_X|\mathcal B|
       \ll S_M(X^\beta)\log X \cdot X^{-b} P_\delta([X^\eta,X]),
\]
proving \eqref{eq:gappower}.

Finally $P_\delta([X^\eta,X])\le S_M(X)$ by taking
the trivial character. Since $S_M(X^\beta)\le S_M(X)$
as well, \eqref{eq:gappower} bounds the liminf below by
$b/2$. If the limsup in the statement were less than
$b/(1+\beta)$, inserting the corresponding upper bounds
at both arguments would contradict
\eqref{eq:gappower}. Let $b,\beta$ tend to $1/2$.
\end{proof}

\subsection{Restrictions on the choice of test functions}
\label{ssec:translatedmellin}
\sectionopening{In this subsection, we vary the archimedean translation in \eqref{eq:translatedmellin}. The dense set of translations in Proposition~\ref{prop:translatedmellin} may depend on $\chi$.}

\paragraph{The restriction imposed by unipotent translations.}
It is tempting to choose the test function at infinity so
that only parallel exponents occur. We explain what is
required when the Mellin identities must hold for all
archimedean unipotent translations, as in the step
preceding \cite[(3.12), \S3.2]{BK}.

Fix an irreducible two-dimensional Artin representation $r$ over $F$. Let $U=F_\infty^\times$ inside the real vector space
$F_\infty$, write $|y|_\infty=\prod_{v\mid\infty}|y_v|_v$,
and put $e_\infty(x)=\exp(2\pi i\,\operatorname{Tr}_{F_\infty/\R}x)$.
For a finite set $\mathcal I$ of distinct integral ideals
take continuous functions $W_\mathfrak a$ on $U$, not all
zero, with
\[
    \int_U |W_\mathfrak a(y)|\,|y|_\infty^{\sigma-1/2}
               \,d^\times y<\infty
               \qquad(0<\sigma<1).
\]
Indeed the restrictions of the local archimedean Whittaker
functions in that argument to the diagonal satisfy the
corresponding bounds by \cite[Lemma 3.1, \S3.1]{BK}.
Our parameters are sums of unitary characters at infinity,
so the tempered range there applies. Right translation by
$\matt{1}{t}{0}{1}$ introduces the factor $e_\infty(ty)$
by the Whittaker law, up to a fixed invertible scaling of
$t$. Write
\[
 D_{\mathfrak a,\chi}(s)=
      \chi_f(\mathfrak a)(N\mathfrak a)^{1/2-s},
 \qquad
 W_\chi(s,y)=\sum_{\mathfrak a\in\mathcal I}
                 D_{\mathfrak a,\chi}(s)W_\mathfrak a(y)
\]
for $\chi\in\Omega$, using uniformizers to evaluate
$\chi_f$. Define
\begin{equation}\label{eq:translatedmellin}
 T_\chi(s,t)=\Lambda_F(s,r,\chi)\!
       \int_U W_\chi(s,y)e_\infty(ty)
                \chi_\infty(y)|y|_\infty^{s-1/2}\,d^\times y .
\end{equation}
Dividing out the archimedean local factors has no effect
on holomorphy in the open strip. Their real gamma factors
there have arguments of positive real part by unitarity
of the inducing characters.

\begin{proposition}\label{prop:translatedmellin}
For any one such family $W_\mathfrak a$, a match exists
if and only if \eqref{eq:translatedmellin} is holomorphic
in $0<\Re s<1$ for all $\chi\in\Omega$ and all $t$ in
a dense subset of $F_\infty$. The dense subset may depend
on $\chi$. In particular a single archimedean factor with
one ideal cannot cancel even one pole for all translations.

If for each $\mathfrak a$ and $\sigma$ as above the
integral remains finite with an additional factor
$e^{\delta\|y\|}$ for some $\delta>0$, then for almost
every fixed $t$ the same equivalence holds with just
that $t$ and all $\chi\in\Omega$. Here the family is
fixed before choosing $t$.
\end{proposition}

\begin{proof}
All Mellin integrals in the strip are holomorphic and
continuous in $t$. For complex differentiation on compact
substrips, powers of $\log |y|_\infty$ are absorbed by
the same weights at two slightly wider real exponents.
Necessity thus follows from Proposition~\ref{prop:twists}.

For sufficiency, fix $\chi$ and a pole $s_0$ of order $h$.
Suppose $j<h$ is least such that
$\partial_s^jW_\chi(s_0,\cdot)$ is not identically zero.
The $j$th derivative of the integral in
\eqref{eq:translatedmellin} is the additive Fourier
transform at $t$ of the nonzero finite measure
\[
        \partial_s^j W_\chi(s_0,y)
             \chi_\infty(y)|y|_\infty^{s_0-1/2}\,d^\times y .
\]
Here the lower derivatives vanish by minimality, and
nonvanishing of the measure follows by continuity at a
point of nonvanishing. Holomorphy forces this transform
to vanish on the prescribed dense set, hence everywhere.
This is impossible by Fourier uniqueness. Indeed the
trace pairing is nondegenerate, so this is Euclidean
Fourier transformation after an invertible linear change.
Convolving with a Gaussian gives zero by its Fourier
integral and Fubini. Unit-mass Gaussians shrinking to
the origin approximate the identity on compactly supported
continuous test functions, forcing the measure to be zero.

Consequently each $W_\chi(s,y)$ vanishes to order at
least $h$ at $s_0$, for every $y$. Pick one $y_0$ at
which at least one $W_\mathfrak a$ is nonzero.
Then $W_\chi(s,y_0)$ realizes a common nonzero polynomial
of Proposition~\ref{prop:twists} since distinct ideals
give distinct monomials before substitution. It cancels
every pole. There are no poles outside the open strip:
by Brauer induction $\Lambda_F(s,r,\chi)$ is a quotient of
products of Hecke $L$-functions. The quotient is holomorphic and
nonzero on $\Re s\ge1$. Indeed, at $1+iu$ absorb $\nu^{iu}$ into
the twist. The resulting representation is still irreducible of
dimension two, so the trivial character has net multiplicity zero
by Frobenius reciprocity. The other Hecke factors are regular and
nonzero at one. The functional equation gives holomorphy on
$\Re s\le0$. This proves the first assertion.

Under the extra decay, each nonzero Fourier transform
just considered is real analytic in $t$ by locally
expanding the exponential and using the exponential
majorant. It has a null zero set. To see this induct on
the real dimension, using isolated zeros in dimension
one. In higher dimension choose a nonzero slice with
the last coordinate fixed. Outside its null set of
zeros in the other coordinates the function of the last
coordinate is nonzero as an analytic function, so Fubini
applies. There are only countably many pairs to consider modulo
the simultaneous translations
$(\chi,s_0)\mapsto(\chi\nu^{i\tau},s_0-i\tau)$, by the
countability after Theorem~\ref{thm:thetasample} and
discreteness of the poles. These translations leave
the integral and its derivatives unchanged at the
translated argument. Excluding the union of the null
sets gives the stated assertion for one $t$.
\end{proof}

With a prescribed finite conductor we can also avoid arbitrary
proper affine subspaces. We use the unit argument underlying
the correction \cite[pp.~675--676]{BKc}.

\begin{corollary}\label{cor:affineq}
Let $s_F\ge2$ and let $W$ be any finite union of proper affine
subspaces of $V_F$. For every finite prime $\mathfrak p$ outside
a finite set depending on $F,W$, fix any faithful character
$\kappa$ of its multiplicative residue field. In the criterion for a
match by entireness it suffices to consider twists whose restriction
to finite units is $\kappa$ at $\mathfrak p$ and trivial elsewhere.
Every such twist avoids $W$. Failure of a match forces poles
at infinitely many distinct radial vectors in this same family.
\end{corollary}
\begin{proof}
Choose units $u_i$, $1\le i\le l=s_F-1$, forming a basis
modulo roots of unity. The map
\[
 L:V_F\longrightarrow\R^l,\qquad
 L(t)_i=(2\pi)^{-1}\sum_{v\mid\infty}t_v\log |u_i|_v
\]
is an isomorphism by \cite[Theorem 5.9]{ANT}. We express angles
in turns, so the exponential is $e^{2\pi i x}$. Evaluating all
possible sign and integral angular factors on the $u_i$ gives
vectors which, modulo $\Z^l$, are in a fixed finitely generated
group. Indeed take the vectors for the individual real signs and
a single generator of the character lattice at each complex
place.

Write $L(W)$ as a finite union of translates $x_i+W_i$.
Let $B$ be the additive subgroup of $\R^l$ generated by
the $x_i$, the angular vectors and $\Z^l$. If a twist as
specified has radial vector in $W$, the unit equations require
a rational lift $b$ of the angles of $(\kappa(u_j))_j$ to
lie in some
\[
                         (W_i+B)\cap\Q^l.
\]
Here $\kappa(u_j)$ means reduction at $\mathfrak p$ followed
by $\kappa$. For each $i$ there is a nonzero $a_i\in\Z^l$
whose scalar product with every vector of this intersection is
integral. To see this, take a nonzero rational linear functional
killing $W_i\cap\Q^l$, possible since $W_i$ is proper. The
intersection modulo $W_i\cap\Q^l$ embeds in the finitely
generated abelian group $(W_i+B)/W_i$, so it too is finitely
generated. This elementary subgroup property follows by lifting
to $\Z^k$ and inducting on $k$ by the first-coordinate image
and kernel. Clear denominators of the functional and its values
on a set of generators.

Thus some $\prod_j u_j^{a_{i,j}}$ must reduce to one by
faithfulness of $\kappa$. These are finitely many fixed units
different from one, so only finitely many primes are possible.
This proves avoidance.

It remains to realize the prescribed finite unit character.
First choose a sign or angular factor cancelling its restriction
to roots of unity. If there is a real embedding the roots are
$\{\pm1\}$, and otherwise their images at one complex embedding
form a cyclic group on which every character is an angular power.
Next use the isomorphism $L$ to cancel the values on the free
units by real norm exponents multiplied by $i$. The resulting
character on finite units times $F_\infty^\times$ extends
trivially across $F^\times$ because the intersection consists
of the diagonal units. The subgroup obtained is open of finite
index, the index being the ideal class number. Extend the
character to the ideles by adjoining one coset at a time and
taking roots of unitary values. It is continuous by openness.
Calling the extension $\eta$, the prescribed family is exactly
$\eta\Omega$. Apply Theorem~\ref{thm:radial} with the empty
excluded set.
\end{proof}

In Theorem~\ref{thm:zeros} and these two results the remaining
task is a comparison for characters with genuinely varying
exponents. Pullback to a finite extension repeats each radial
exponent at every place above the original one. Thus a vector
nonzero modulo common shifts stays nonzero after every such
pullback.

\subsection{Multiple zeros over the projective field}
\label{ssec:scalarzeros}
\sectionopening{In this subsection, we use the factorizations \eqref{eq:forced} to deduce a condition on zero multiplicities over the projective field (Proposition~\ref{prop:scalarzeros}).}

For projective image $A_5$ put $Z=\ker(G\to A_5)$ and $P=M^Z$.
Write $\sigma$ for the scalar character of $Z$ on $V$. The
following gives a criterion on the zeros of just one Hecke function
per twist. The multiplicity threshold accounts for forced
repetition.

Let $T$ be the inverse image of a point stabilizer $A_4$ and
$J_5$ the inverse image of the normalizer of $C_5$. Write
$U=V|_T$. This is irreducible by noncommutativity of the
projective image and has solvable image. Let $\lambda'$ be
the eigencharacter for the companion representation obtained
as follows. Write each element of $H$ uniquely
as $cA^a$ with $c\in\C^\times$, $0\le a<5$, and $A$ a
determinant-one lift of order five, after a scalar normalization.
If $\lambda(cA^a)=c\zeta^a$ take $\lambda'(cA^a)=c\zeta^{2a}$.
Define $\eta_5$ on $J_5$ by $\eta_5(cA^a B^b)=c\,i^b$
for a normalized inverting lift $B$ with $B^2=-1_2$ and
$0\le b<2$. The normalizations and the character computations are
those in Lemma~\ref{lem:a5} with five in place of three.
In particular $BAB^{-1}=A^{-1}$ since a possible negative
sign is excluded on taking fifth powers.

For $\chi$ as in Theorem~\ref{thm:zeros}, use norm pullback
of $\chi$ to twist each of the following completions. Denote by
$H_\chi,P'_\chi,S_\chi$ the resulting primitive Hecke completions
of $\sigma,\lambda',\eta_5$ over $P,M^H,M^{J_5}$, respectively.
Write $R_\chi$ for the twisted completion of $U$ over $M^T$.
\begin{proposition}\label{prop:scalarzeros}
All four functions are entire, and
\begin{equation}\label{eq:forced}
 H_\chi=Q_\chi^4 R_\chi^2,\qquad
 P_\chi P'_\chi S_\chi=Q_\chi^2 R_\chi .
\end{equation}
If $r$ has no match, there are infinitely many pairs
$(\chi,s_0)$, modulo simultaneous translation
$(\chi,s_0)\mapsto(\chi\nu^{it},s_0-it)$, with $\chi$ unitary
and unramified at all finite places and $1/2\le\Re s_0<1$
for which
\[
 h=\ord_{s_0}Q_\chi-\ord_{s_0}P_\chi>0.
\]
At every such pair
\[
             \ord_{s_0}H_\chi\ge4h,\qquad
             \ord_{s_0}(P'_\chi S_\chi)\ge2h.
\]
Thus it suffices to verify \eqref{eq:zeros} at zeros of $H_\chi$
of order at least four for which $P'_\chi S_\chi$ has order at
least two, even allowing finitely many exceptional pairs modulo
translation.
\end{proposition}
\begin{proof}
For the three characters the argument at the beginning of
Theorem~\ref{thm:zeros} applies since they all take $-1_2$ to
$-1$. For $U$ use Langlands--Tunnell and
Proposition~\ref{prop:twists}. We compute the characters of the
six representations induced up to $G$. In the table the column
names stand for the inducing representations. For each odd
projective order, divide the entries by the scalar $c$ in the
decomposition of a lift as $c$ times a determinant-one matrix
of that order. This is unambiguous even if the normalized matrix
does not lie in $G$. At order five let $a$ be the normalized
trace on $V$ and $a'$ the other fifth-root trace, so $a+a'=-1$.
\[
 \begin{array}{c|rrrrrr}
  \text{projective order}&\sigma&\lambda&\lambda'&\eta&\eta_5& U\\
  \hline
  1&60&12&12&10&6&10\\
  2&0&0&0&0&0&0\\
  3&0&0&0&1&0&-2\\
  5&0&a&a'&0&1&0
 \end{array}
\]
The first row is dimension. The second is zero because the
element is conjugate to its negative, and $-1_2$ acts by $-1$.
The scalar subgroup has no fixed cosets off the first row.
For $\lambda,\lambda',\eta$ use the fixed cosets in
Lemma~\ref{lem:a5}. For $\eta_5$ an order-five element fixes
exactly the coset corresponding to its own cyclic subgroup,
since each normalizer has only one such subgroup. There the
normalized value is one. There is no fixed coset for order
three. Finally the induced character for $U$ is $\chi_V$ times
the number of fixed letters on five points, by the fixed-coset
formula and $U=V|_T$.

Column comparison gives \eqref{eq:forced} by the induction
calculation of Theorem~\ref{thm:zeros}. For the two-dimensional
$U$ the same calculation transports invariant vectors in place
of the one-dimensional coordinates. On an inertia orbit the
initial vector ranges over the invariants of the stabilizer in
that fibre. Around a Frobenius cycle of length $f$ the composite
is the upstairs Frobenius $A_u$ on those invariants. Identifying
successive fibres by the first $f-1$ maps yields identity arrows
followed by $A_u$, whose cycle determinant is
$\det(1-X^f A_u)$ by eliminating the intermediate coordinates.
The scalar part of the twist and the archimedean factors work
as before.
At a pole of $\Lambda_F(s,r,\chi)$ of order $h$ we have
$\ord Q_\chi\ge h$ since $P_\chi$ is entire. The two identities
give the first inequality and
\[
             \ord(P'_\chi S_\chi)=\ord Q_\chi+\ord R_\chi+h,
\]
which gives the second. The poles are all in $0<\Re s<1$ by
the functional equation and Hecke nonvanishing on $\Re s\ge1$.
If there were only finitely many exceptional pairs in the
indicated half-strip, there would be only finitely many pairs
modulo translation altogether, by reflection. Choose one
finite prime $v$. For each representative $(\chi,s_0)$ take
the factor
\[
             \big(X_v-\chi_v(\varpi_v)q_v^{1/2-s_0}\big)^h .
\]
The product of the factors is a nonzero polynomial $D$.
The substituted variable has nonzero derivative there and the
substitution is invariant under simultaneous translation.
Thus $D_\chi$ cancels every pole with sufficient multiplicity,
contradicting Proposition~\ref{prop:twists} if there is no match.
\end{proof}

More generally, if $r$ has no match, for any fixed list of distinct primes the
points $(\chi_v(\varpi_v)q_v^{1/2-s_0})_v$ obtained from all
poles with $\chi$ unramified at finite places cannot lie on the
zero set of any one nonzero polynomial with enough multiplicity
to cancel the poles. For bounded pole orders a single polynomial
vanishing at all the points suffices by taking a fixed power.
This consequence does not place an upper bound on multiplicities.

\subsection{What the subgroup conditions allow}\label{ssec:block}
\sectionopening{In this subsection, we determine the virtual characters allowed by the subgroup conditions in the specified class. Proposition~\ref{prop:ordercone} gives nine generators and proves that none can be omitted.}

The constant $4$ in Proposition~\ref{prop:scalarzeros}
is best possible at the level of character inequalities.
We determine all the integral possibilities under these
inequalities. This does not assert the existence of any
zero with the indicated orders.

Use the notation preceding that proposition. Write
\[
 A=V,\qquad B=V',\qquad
 C=\Sym^3 V\otimes(\det V)^{-1},\qquad
 D=\Sym^5 V\otimes(\det V)^{-2}
\]
as characters. Consider the class of virtual characters of
$G$ whose irreducible constituents have central character
$\sigma$ on $Z$. We say a virtual character satisfies the
subgroup conditions if its restriction to every subgroup of
proper projective image is a genuine character, allowing
the zero character.

\begin{proposition}\label{prop:ordercone}
In this class, the virtual characters satisfying the
subgroup conditions are exactly the nonnegative integral sums
of the following nine characters:
\[
\begin{gathered}
 A,\quad B,\quad D-C,\quad C,\quad
 C+A-B,\quad C+B-A,\\
 D-A,\quad D-B,\quad 2D-C-A-B .
\end{gathered}
\]
No entry is redundant. The same list suffices even if one
also requires nonnegative inner product after inflation
to every finite group surjecting onto $G$, against every
representation induced from a representation of solvable
image on any subgroup there.

If the coefficient of $A$ is $-h<0$, the dimension is at
least $4h$. Equality occurs precisely for sums of $h$
terms from
\[
                 C+B-A,\qquad D-A,\qquad 2D-C-A-B .
\]
\end{proposition}

\begin{proof}
The normalized traces at projective orders $1,2,3,5$
of these four positive representations are as follows,
with $a,a'$ as in Proposition~\ref{prop:scalarzeros}:
\[
 \begin{array}{c|rrrr}
  &1&2&3&5\\\hline
 A&2&0&-1&a\\
 B&2&0&-1&a'\\
 C&4&0&1&-1\\
 D&6&0&0&1
 \end{array}
\]
The first two rows follow from Theorem~\ref{thm:induction}.
For the last two sum $\xi^j,\xi^{j-2},\ldots,\xi^{-j}$
for eigenvalues $\xi,\xi^{-1}$ of the normalized lift and
$j=3,5$. At a double transposition these eigenvalues are
$i,-i$, and the odd symmetric powers have trace zero.
All four representations have the required scalar action.
For $C,D$ the squared norms are respectively
$(16+20+24)/60$ and $(36+24)/60$. Thus the four are
distinct irreducibles. They exhaust the possibilities since
$\Ind_Z^G\sigma$ has dimension $60$ and contains each
irreducible with this scalar action with multiplicity its
dimension, while $2^2+2^2+4^2+6^2=60$.

For $\Theta=uA+vB+wC+tD$ put
\[
      p=u+w+t,\qquad p'=v+w+t,\qquad q=w+t,\qquad
      s=t,\qquad r_0=u+v+t.
\]
Thus
\begin{equation}\label{eq:ordercone}
       p+p'+s=2q+r_0,\qquad
       \Theta(1)=4q+2r_0 .
\end{equation}
These five parameters are its inner products with
the characters induced from $\lambda,\lambda',\eta,\eta_5,U$,
respectively. Indeed the earlier table gives these columns
as $A+C+D,B+C+D,C+D,D,A+B+D$.
In particular the subgroup conditions require all five
parameters to be nonnegative by Frobenius reciprocity.

Conversely suppose they are nonnegative. On elements whose
projective orders are not five, the table gives
$\Theta=r_0 A+qC$. If a proper subgroup of $A_5$ contains
a subgroup of order five, it must normalize one. Indeed
otherwise it has six Sylow five subgroups, forcing its order
to be divisible by $30$, and $A_5$ has no subgroup of index
two. Thus we only need to consider $J_5$ and its conjugates.
Let $\eta'_5$ be given by the same formula as $\eta_5$ with
$i$ replaced by $-i$. On $J_5$ one has
\[
 \Theta|_{J_5}
       =p A|_{J_5}+p' B|_{J_5}+s(\eta_5+\eta'_5).
\]
Indeed on a lift of a five-cycle the two extra lines give
the normalized value two and $a+a'=-1$. At order two
they cancel and both other traces vanish. The dimensions
agree by \eqref{eq:ordercone}. This proves the converse.

For the inflation assertion, let $G'\twoheadrightarrow G$
and let $L'\le G'$ be any subgroup. If its image projects
to a proper subgroup of $A_5$, the restriction is genuine.
Otherwise the projective map of each of $A,B,C,D$ on
$L'$ has image isomorphic to $A_5$. Indeed on $G$ it
factors through $A_5$ and is nontrivial by irreducibility
and dimension, so it is injective on $A_5$ by simplicity.
Each restriction is still irreducible since the image
of $L'$ times $Z$ is $G$. Thus no constituent of a
solvable-image representation on $L'$ occurs in any of
these four restrictions. Apply Frobenius reciprocity in
both cases.

It remains to solve \eqref{eq:ordercone} in nonnegative
integers. Think of $p,p',s$ as counts of three letters.
Partition the multiset into $r_0$ singletons and $q$ unordered
pairs. Each singleton gives one of $A,B,D-C$. Each of the six
possible pairs gives one of the last six entries in the
statement by
\[
              (u,v,w,t)=(p-q,p'-q,q-s,s).
\]
No such entry can decompose further because $q+r_0=1$.
Finally $u=-h$ implies $q=p+h\ge h$, with dimension
$4h$ precisely when $p=r_0=0$. This permits only pairs
using the last two letters, as asserted.
\end{proof}

To connect this calculation with the analytic orders, fix
a unitary twist and a point $s_0$ with $0<\Re s_0<1$.
For each of $A,B,C,D$ take the order of its twisted
completion there as its coefficient in $\Theta$. The
orders exist by Brauer induction with the norm pullback
of the twist, as in Proposition~\ref{prop:twists}.
Then $p,p',q,s,r_0$ are the orders of
$P_\chi,P'_\chi,Q_\chi,S_\chi,R_\chi$, respectively.
This follows by the character identities just used and
the induction calculation of Theorem~\ref{thm:zeros}.
Moreover $\Theta(1)=\ord_{s_0}H_\chi$ by induction
from $Z$. Hence these actual order characters satisfy
the conditions. For example the virtual possibility $D-A$
would give
\[
       (p,p',q,s,r_0)=(0,1,1,1,0).
\]
It satisfies all the same conditions with a negative multiplicity
of $A$. Excluding this and the other negative possibilities
requires more than the inequalities of
Proposition~\ref{prop:ordercone}.

\subsection{A zero-multiplicity consequence of rank sixteen}
\label{ssec:bqzeros}
\sectionopening{In this subsection, we derive the parity relation \eqref{eq:parityzeros} among four orders of vanishing under the biquadratic alternative \eqref{eq:fake} (Proposition~\ref{prop:bqzeros}).}

A separate criterion is available for the exceptional alternative
of Theorem~\ref{thm:threefields}. It uses only the four twists
of a known cuspidal representation. Set $\psi_0=1$ and denote
the primitive completion of $\pi\otimes\chi\psi_i$ by $Z_i(s)$,
using the same convention about conductor powers as above.

\begin{proposition}\label{prop:bqzeros}
Let $r,K,\epsilon$ be as in Theorem~\ref{thm:threefields} and suppose
\eqref{eq:fake} holds. For every unitary character
$\chi$ and every $s_0$, put $m_i=\ord_{s_0}Z_i$. Then
\begin{equation}\label{eq:parityzeros}
    m_0+m_1+m_2+m_3\ \text{is even},\qquad
    \ord_{s_0}\Lambda_F(s,r,\chi)=
                    (m_1+m_2+m_3-m_0)/2 .
\end{equation}
There must be some $\chi$ and $s_0$ with
$1/2\le\Re s_0<1$ such that
\[
                         m_0\ge m_1+m_2+m_3+2.
\]
One may always require $\chi$ to be unramified at all finite places.
\end{proposition}
\begin{proof}
At every place use the local parameter $W_v$ of $\pi_v$, with trace
\eqref{eq:localfake}. It exists at every place: by \eqref{eq:fake} and
\cite[Proposition 1.5]{MR} the base changes of $\pi$ to the $K_i$
correspond locally to the prescribed restrictions at every place, and
$\pi_v$ is a common local preimage, so Proposition~\ref{prop:localbq}
applies when $D_v=B$, while when some $K_i$ splits at $v$ the
prescription determines $\pi_v$ directly.
In characters of a common finite local quotient we have
\[
              2r_v\oplus W_v
           \ \simeq\ \bigoplus_{i=1}^3 W_v\otimes\psi_{i,v}.
\]
Indeed $2+\epsilon=\epsilon(\psi_1+\psi_2+\psi_3)$ on $B$.
Equality of characters gives the direct sum isomorphism by
Lemma~\ref{lem:translate}. Tensor by the same $\chi_v$ on
both sides. At finite places take inertia invariants and then
Frobenius determinants. At infinity take the gamma factors of
the summands. The local correspondence and its twist compatibility
as in Proposition~\ref{prop:twists} therefore give
\[
              \Lambda_F(s,r,\chi)^2 Z_0(s)=Z_1(s)Z_2(s)Z_3(s)
\]
in absolute convergence and hence meromorphically, by the argument
of \eqref{eq:inductionanalytic}. This includes the originally
omitted places. Even if conductor powers are included in the
completions, they do not affect any order of vanishing.
All four $Z_i$ are entire by cuspidality. Since the order of
a meromorphic function is integral, \eqref{eq:parityzeros}
follows.

By Theorem~\ref{thm:threefields} there is no match for $r$.
Proposition~\ref{prop:twists} forces a pole for some $\chi$ in
the indicated family. The functional equation permits taking
$\Re s_0\ge1/2$ as in Theorem~\ref{thm:zeros}. No pole can
occur in $\Re s_0\ge1$, since there every $m_i=0$ by absolute
convergence and nonvanishing of the cuspidal $Z_i$ on $\Re s=1$
\cite[p.~1, \S3.1]{Thorner}, also after norm translation. Thus the negative integer in
\eqref{eq:parityzeros} gives the claimed inequality.
\end{proof}

For example, one zero of odd total multiplicity for the four
twists of $\pi_*$ in Corollary~\ref{cor:bqtest} would force a
match for $r$. We have no general way to produce such a zero.

Over $\Q$ the proof gives more. Under \eqref{eq:fake} there is no
match, so by Corollary~\ref{cor:booker}
$\Lambda_\Q(s,r,1)$ has infinitely many poles with $1/2\le\Re s<1$, and
at a pole of order $k\ge1$ \eqref{eq:parityzeros} gives
$m_0=m_1+m_2+m_3+2k$. So under \eqref{eq:fake} over $\Q$ the inequality
$m_0\ge m_1+m_2+m_3+2$ holds with $\chi=1$ at infinitely many $s_0$ in
that strip. Hence a unitary cuspidal $\pi$ over $\Q$ for which this
inequality with $\chi=1$ holds at only finitely many $s_0$ does not
satisfy \eqref{eq:fake} for any $r$, $K$ and $\epsilon$ as in
Theorem~\ref{thm:threefields} over $\Q$.

\subsection{How many twists must have a pole?}\label{sec:crowd}
\sectionopening{In this subsection, we count twists with a pole under \eqref{eq:thetatwist} and $[\theta]\ne1$ in $X(C)$. Theorem~\ref{thm:crowd} uses the sieve estimate of Lemma~\ref{lem:primesieve}.}

We strengthen the alternative in Corollary~\ref{cor:abelianzeros}.
The finite trace law in \eqref{eq:thetatwist} makes it possible
to treat each large scale separately. A large sieve estimate will
also let us count exceptional characters individually.

\begin{lemma}\label{lem:primesieve}
Let $Q$ be large and fix $1<\gamma<2$. Set
$Y_0=Q^\gamma$, and let $\mathfrak q$ range over any
subset of the prime ideals with norms in $[Q,2Q]$.
For coefficients $c_\nu$ on $\OO_F$ in a box of side
$O(Y_0^{1/n})$ in a fixed integral basis, $n=[F:\Q]$,
\begin{equation}\label{eq:largesievediscrete}
 \sum_{\mathfrak q}
 \ \sum_{\substack{\rho\bmod\mathfrak q\\\rho\ne1}}
       \left|\sum_{\nu\in\OO_F}c_\nu\rho(\nu)\right|^2
             \ll \frac{Q^2\log\log Q}{\log Q}
                                     \sum_\nu|c_\nu|^2 ,
\end{equation}
where the multiplicative characters are zero at residue
zero. The constant can depend on $F,\gamma$ and the
constant in the box size.
\end{lemma}

\begin{proof}
For one prime let $A_z$ be the sum of coefficients
of residue $z$. By finite group orthogonality, replacing
the nontrivial multiplicative characters by all nontrivial
additive characters increases the expression by
$\sum_{z\ne0}|A_z-A_0|^2$.

Write linear functionals in the form
$\nu\mapsto\operatorname{Tr}_{F/\Q}(\alpha\nu)$, with
$\alpha$ in $F_\infty$ and the trace extended by real
linearity. The pairing is nondegenerate and the dual lattice
is the fractional ideal
$\mathfrak d^{-1}=\{z\in F:\operatorname{Tr}(z\OO_F)
\subseteq\Z\}$, as is seen also by inverting the trace
matrix of the basis.

The additive characters modulo $\mathfrak q$ are exactly
$\mathfrak q^{-1}\mathfrak d^{-1}/\mathfrak d^{-1}$,
since triviality on $\mathfrak q$ is equivalent to
$\alpha\mathfrak q\subseteq\mathfrak d^{-1}$. Nontrivial
characters for distinct primes are distinct by the Chinese
remainder theorem.

Put $D=Q/\sqrt{Y_0}$. We show that every ball of radius
$Y_0^{-1/n}$ in the frequency torus contains
\begin{equation}\label{eq:freqcount}
                  O(D^2\log\log Q/\log Q)
\end{equation}
of the nontrivial frequencies. Use a fixed lift $\alpha$
of its center. Fix the ideal class of $\mathfrak q$,
take an integral ideal $\mathfrak c$ in the inverse class
and fix a balanced generator $(w)=\mathfrak q\mathfrak c$,
as in Lemma~\ref{lem:unitkernel}. Each frequency in the
ball lifts to a fraction $v/w$, $v\in\mathfrak c\mathfrak
d^{-1}$, and the pairs lie in
\[
 \mathcal B=\left\{(w,v):
 \ |w|_\infty\le c_3Q^{1/n},\
 |v-\alpha w|_\infty\le c_3(Q/Y_0)^{1/n}\right\}.
\]
Here $|\cdot|_\infty$ is the largest ordinary embedding
modulus and $c_3$ is fixed sufficiently large by equivalence
of norms. Each pair determines the frequency and the prime.
The volume of $\mathcal B$ is $\asymp D^2$ by the shear
in the second coordinate. Work in the fixed lattice
$\Lambda=\OO_F\times\mathfrak c\mathfrak d^{-1}$.

If there is at most one frequency in this class we are
done. Otherwise two of these pairs are independent over
$F$. Multiplying both by all members of an integral basis
gives $2n$ independent real vectors in a fixed dilate of
$\mathcal B$ and in $\Lambda$. They generate a sublattice
with fundamental parallelepiped in another fixed dilate.
Within each coset, translates of that parallelepiped by
the points in a given fixed dilate are disjoint up to their
boundaries and lie in a further fixed dilate. Thus the
number of points per coset is $O(D^2)$ divided by the
index. Summing proves that any such dilate contains
$O(D^2)$ points of $\Lambda$.

Write $R=D^{1/n}$. There is a nonzero lattice vector
$(w_1,v_1)$ in $(c_4/R)\mathcal B$ for a fixed $c_4$.
Indeed take $c_4$ so large that the half-sized region has
volume greater than the covolume. Cutting it by translates
of a fundamental cell and stacking in one cell produces an
overlap, giving the required difference. We have $w_1\ne0$,
since otherwise $v_1$ would be a nonzero element of a fixed
lattice of length $o(1)$.

Translate every prime pair by $\ell(w_1,v_1)$ as $\ell$
ranges over the integral basis cube of side $\lfloor R\rfloor$
based at zero, with the upper faces excluded. All resulting
pairs lie in one fixed dilate. At any such pair $(w',v')$
we bound the number of possible returning shifts. Put
$z=R^{1/10}$ and allow squarefree ideals $\mathfrak b$
of norm $\le z$ coprime to $(w_1)\mathfrak c$, including
$(1)$. For any returning shift no allowed prime can divide
$(w'-\ell w_1)$, since this is the product of $\mathfrak c$
and a prime of norm at least $Q$.

For real numbers $\rho_{\mathfrak b}$ on the allowed
ideals with $\rho_{(1)}=1$, the number is therefore at most
\[
 \sum_{\ell}
 \left(\sum_{\mathfrak b\mid(w'-\ell w_1)}
                         \rho_{\mathfrak b}\right)^2
 =\lfloor R\rfloor^n
    \sum_{\mathfrak b,\mathfrak e}
     \frac{\rho_{\mathfrak b}\rho_{\mathfrak e}}
          {N[\mathfrak b,\mathfrak e]}
 +O\left(R^{n-1}\Big(\sum_{\mathfrak b}|\rho_{\mathfrak b}|\Big)^2
   \right),
\]
where brackets denote least common multiple. Modulo any such
multiple of norm $m\le z^2$ there is exactly one residue
class, since $w_1$ is invertible there. A cube of side $m$
contains $m^{n-1}$ representatives since the rational integer
$m$ is in the ideal. Tiling by such cubes gives the displayed
error, with $O((R/m)^{n-1})$ boundary cubes.

Set $\varphi(\mathfrak a)=\prod_{\pp\mid\mathfrak a}
(N\pp-1)$ and $\mu(\mathfrak a)=(-1)^{\#\{\pp:\pp\mid\mathfrak a\}}$
on the allowed ideals. The quadratic form above equals
\[
 \sum_{\mathfrak a}\varphi(\mathfrak a)u_{\mathfrak a}^2,
 \qquad
 u_{\mathfrak a}=\sum_{\mathfrak a\mid\mathfrak b}
                                 \rho_{\mathfrak b}/N\mathfrak b .
\]
Indeed the sum of $\varphi$ over divisors of a squarefree
ideal equals its norm. Take
$G=\sum_{\mathfrak a}1/\varphi(\mathfrak a)$ and
$u_{\mathfrak a}=\mu(\mathfrak a)/(\varphi(\mathfrak a)G)$.
Then the form is $1/G$. Inverting on the divisor lattice,
\[
 \rho_{\mathfrak b}
     =N\mathfrak b\sum_{\mathfrak b\mid\mathfrak a}
           \mu(\mathfrak a/\mathfrak b)u_{\mathfrak a}.
\]
This gives $\rho_{(1)}=1$ and $|\rho_{\mathfrak b}|\le z$,
with inversion following from $(1-1)^j=0$ for $j>0$.
By the elementary ideal count of \eqref{eq:reflsize}
the error is $O(R^{n-1}z^{4+o(1)})$.

Finally $G$ dominates the harmonic sum over ideals of norm
$\le z$ coprime to $(w_1)\mathfrak c$, by grouping by the
product of the distinct prime divisors and extending the
geometric series. The unrestricted harmonic sum is
$\gg\log z$. For instance, in the embedding space take
dilates of a fixed open box with all ordinary moduli in
$(1,3/2)$. For dyadic dilates of large side comparable
to $H$, there are $\gg H^n$ lattice points of $\OO_F$
by fitting translates of a fixed fundamental cell. At most
a bounded number generate the same ideal within that box
since their ratios are units in a fixed compact set.
The norm ranges for distinct dyadic scales are disjoint,
so summing the scales up to $(3/2)H\le z^{1/n}$ suffices.

Restoring the removed primes loses at most a factor
\[
 \prod_{\pp\mid(w_1)\mathfrak c}(1-1/N\pp)^{-1}
                          \ll \log\log Q .
\]
The primes of norm $\le\log Q$ satisfy this by partial
summation of the prime estimate of
\cite[Theorem 1.1]{TZ} over the fixed field, giving
$\sum_{N\pp\le x}1/N\pp=\log\log x+O(1)$ as in
Theorem~\ref{thm:mirror}. One can take the identity
extension of $F$ for $F\ne\Q$ and sum over the classes of
a fixed quadratic extension for $F=\Q$. The remaining
factors contribute $O(1)$ since $N((w_1)\mathfrak c)\ll Q$
has $O(\log Q)$ prime factors. Separating the supported
part of each ideal in the unrestricted sum proves
$G\gg\log Q/\log\log Q$, since $\log z\asymp\log Q$.
There are therefore $O(R^n\log\log Q/\log Q)$ returning
shifts per point. Counting the translates in both ways,
and dividing by $\lfloor R\rfloor^n$, proves
\eqref{eq:freqcount}.

To conclude put $R_0=Y_0^{1/n}$. After translation,
majorize the indicator of the box by $\Phi(\nu/R_0)$ for a
fixed nonnegative smooth compactly supported function.
In the dual inequality for the additive characters the
Gram entry at frequency difference $\delta$ is
\[
 \sum_{\nu\in\Z^n}\Phi(\nu/R_0)e(\nu\cdot\delta)
    =R_0^n\sum_{j\in\Z^n}\widehat\Phi(R_0(j-\delta)).
\]
This follows by periodization as in
Lemma~\ref{lem:unitkernel}. By \eqref{eq:freqcount} the
scaled differences with translates have
$O(D^2\log\log Q/\log Q)$ points in each unit ball for a
fixed row. Decay of order $2n+2$ and a covering by unit balls
give an absolute row sum $O(R_0^n D^2\log\log Q/\log Q)$,
and the same for columns. Using $2|ab|\le |a|^2+|b|^2$
and taking a supremum against unit vectors proves
\eqref{eq:largesievediscrete}, since $R_0^nD^2=Q^2$.
\end{proof}

\begin{theorem}\label{thm:crowd}
Suppose \eqref{eq:thetatwist} holds in the setting of
Theorem~\ref{thm:abelian}, with $[\theta]\ne1$ in $X(C)$.
Choose a positive Fourier coefficient $c$ of $\bar\theta$.
Such a coefficient always exists and is less than one.
Fix an infinite place $w_0$ as in Section~\ref{sec:reflection}.
For $n=[F:\Q]$, set
\[
 a=10(n+1),\qquad L=\log X,\qquad Q=X^{100a}.
\]
Fix $0\le\alpha\le1$, $0<\delta\le1$ and $0<\varepsilon<1/4$.
Put
\[
       h=5-4c-\alpha+2\delta+\varepsilon,\qquad
       \kappa=(7-4c+3\delta)/2+\varepsilon .
\]
There is a constant $c_0>0$ such that for all sufficiently
large real $X$ and every $T\in[X,2X]$, all but fewer than
$Q/L^{1+\delta}$ of the degree-one primes $\mathfrak q$ of
norm in $[Q,2Q]$ have the following property.

There are $\gg Q/L^h$ distinct unitary Hecke characters
$\psi$ of finite conductor $\mathfrak q$ and infinite part
$\xi(z)e(t\cdot x(z))$ with $|t|\le c_0\log L$ such that
$\Lambda_F(s,r,\psi)$ has a pole in
\begin{equation}\label{eq:crowdband}
   \frac12\le\Re s<\frac12+\kappa\frac{\log L}{\log Q},
           \qquad |\Im s-T|\le c_0 L^\alpha.
\end{equation}
These characters remain distinct modulo imaginary norm powers.
For all but $O(Q/L^{1+\delta})$ of the same primes there are
$\gg Q X/L^{h+\alpha}$ distinct pairs of such a character and
a pole ordinate in $[X/2,3X]$ with the same real-part bounds.

At each of the poles the order sum in
\eqref{eq:abelianorders} is strictly negative. In particular,
under \eqref{eq:fake}, all the counts hold with $c=1/2$
and with the pole condition replaced by
$m_0\ge m_1+m_2+m_3+2$ for the four cuspidal twists in
Proposition~\ref{prop:bqzeros}.
\end{theorem}

For example in the biquadratic case, given any small
$\epsilon>0$, one obtains $\gg Q/L^{3+\epsilon}$ characters
in an interval of fixed length centered at $T$, or $\gg Q/L^{2+\epsilon}$ in an
interval of length $O(L)$. Both assertions hold with
$\kappa=5/2+\epsilon$ outside a proportion tending to zero
of the primes, by taking $\delta,\varepsilon$ small enough.

\begin{proof}
\noindent\emph{Choosing the cuspidal comparison.}
The Fourier coefficients $\beta_\eta$ of $\bar\theta$ are
real since $\theta(g^{-1})=\overline{\theta(g)}$. They sum to
one and their squares sum to one. Some $\beta_\eta$ is
positive, and none equals one because $\theta$ is not a
character. Fix $\eta$ with $\beta_\eta=c$ and put $\Pi=\pi\otimes\eta$.
Write $A,C$ for the coefficients of $r,\Pi$ as in
Section~\ref{sec:reflection}, using $C$ for the abelian group
only in $X(C)$ and $\widehat C$. At every place the local
parameter of $\Pi$ has finite image by
Proposition~\ref{prop:localabelian} and the infinite-place
argument of Corollary~\ref{cor:abelianzeros}. In particular
$\Pi$ has type \eqref{eq:infty} and
\[
            |A(\mathfrak m)|,\ |C(\mathfrak m)|
                    \le \tau(\mathfrak m),
\]
the number of ideal divisors. As a function on a common finite
quotient, the product of traces $a_v\overline{b_v}$ has
average
\[
 c=\beta_\eta\in(0,1).
\]
In fact it is $|\chi_r|^2\bar\theta\bar\eta$, with
$|\chi_r|^2$ factoring through $A_5$ and having average one.
The joint quotient onto $A_5$ and the abelian group is
surjective by the commutator argument of
Theorem~\ref{thm:abelian}. The same facts show that
$|a_v|^2,|b_v|^2$ have average one. Fix a common good place
$v$ with $a_v\ne b_v$, above a rational prime $p$ with just
good places above it. Such a choice is possible by
Chebotarev since $c<1$. Fix $P$ and $I$ as in the pairings
of Section~\ref{sec:reflection} at this $p$.

\medskip\noindent
\emph{The size of the long coefficients.}
For any of the class functions $f$ just used, of average $b$, we
have uniformly as $z\to0$ in the open right half-plane
\begin{equation}\label{eq:fixedAbel}
        \sum_w f(\Frob_w)q_w^{-1-z}
             =b\log(1/z)+c_f+o(1)
\end{equation}
with finitely many primes omitted and the usual branch real
on the positive axis. Indeed, by \cite[Theorem 1.1]{TZ}
on the fixed common Galois extension the cumulative count is
$b\operatorname{Li}(t)+O(t/\log^3 t)$, absorbing any fixed
exceptional zero. This extension contains the projective
field, so is different from $\Q$. Partial summation leaves
an error continuous at zero by absolute domination. The
main integral from $2$ to infinity of
$t^{-1-z}/\log t$ has derivative $-2^{-z}/z$, proving the
formula.

For $D=A,C$ define
\[
 F_D(\mathfrak m)=\sum_{\mathfrak d\mid\mathfrak m}
                 \frac{|D(\mathfrak m/\mathfrak d)|}
                      {(N\mathfrak d)^{1/4}} .
\]
For $g=|D|^2,F_D^2$ and $W\ge1$ we claim
\begin{equation}\label{eq:threeweights}
 \sum_{N\mathfrak m\le W}\frac{g(\mathfrak m)}{N\mathfrak m}
       \ll \log(2W),\qquad
 \sum_{W\le N\mathfrak m\le e^3W}
                 \frac{g(\mathfrak m)}{N\mathfrak m}\ll1 .
\end{equation}
The functions are nonnegative and multiplicative with
$g(\pp_w^j)\ll(j+1)^2$ by geometric summation, and
$g(\pp_w)=|D(\pp_w)|^2+O(q_w^{-1/4})$. The first bound
follows from the series at $1+1/\log(2W)$ by
\eqref{eq:fixedAbel} since the prime mean is one and the
other terms in the Euler logarithm are uniformly summable.
Also
\[
              \sum_{q_w^j\le t}g(\pp_w^j) j\log q_w\ll t
\]
by the fixed-field prime estimate for first powers and
$O(\sqrt t\log^5(2t))$ for higher powers. Insert
$\log N\mathfrak m=\sum_{\pp_w^j\parallel\mathfrak m}j\log q_w$
in the unweighted count up to $e^3 W$, where the symbol
means exact prime-power divisibility. Fix the cofactor,
drop coprimality and apply the last bound to the prime
powers. This gives
$\sum_{N\mathfrak m\le e^3 W}g(\mathfrak m)\log N\mathfrak m
\ll W\log(2W)$ by the first part of \eqref{eq:threeweights}.
Division by $W\log W$ proves the second for $W\ge2$, and
bounded $W$ is immediate.

For the product $\mathcal D$ after \eqref{eq:twoRecurrences}
the same local calculation, now using the nonvanishing of
each factor there, gives
\begin{equation}\label{eq:cbranch}
 \mathcal D(1+z)\sim c_1 z^{-c}\quad
          (z\to0,\ \Re z>0),\qquad c_1\ne0 .
\end{equation}
Absolute convergence of the logarithms beyond first powers
allows taking their limits by domination.

Put
\[
 B=2L^\alpha,\qquad U=2\log Q-2aL,\qquad
 Z=X^{3a},\qquad V=X^{10a}.
\]
We will use a real even smooth $w=w_X$ of square integral
one supported on $[-L,L]$ and uniformly rapidly decreasing
with all derivatives. Replace the sharp diagonal $I$ by
\[
            I_w(u)=\int_{\R} B w(Bx)^2 I(u-x)\,dx .
\]
For all sufficiently large $X$ the estimate
\begin{equation}\label{eq:forbidden}
       a_v I_w(u)-b_v I_w(u+y_v)=O(L^{-1+c-\varepsilon/8})
                   \qquad(U\le u\le U+L)
\end{equation}
is impossible with a fixed implied constant.
To see this take a smooth nonnegative, nonzero function $w_1$
compactly supported in $(198a,198a+1)$, with transform
$\widehat w_1(t)=\int w_1(x)e^{-itx}\,dx$. Integrate the left
side against $e^{-u/L}w_1(u/L)\,du$ on the line. By Fourier
inversion and the Laplace calculation of
Section~\ref{sec:reflection} the answer is
\[
 \frac1{2\pi}\int_\R \widehat w_1(t)
   (a_v-b_v q_v^z)\frac{e^z-1}{z}\mathcal D(1+z)
       J_w(z)\,dt,\qquad z=(1-it)/L,
\]
where $J_w(z)=\int_\R w(x)^2 e^{-zx/B}\,dx$.
This factor is uniformly bounded since $|x|\le L$ on
the support, and tends to one at fixed $t$ by uniform
rapid decay and the normalization.
Absolute integration is justified by the first estimate in
\eqref{eq:threeweights}, or its full series proof, and
Cauchy--Schwarz. On $|t|>\sqrt L$ this gives a negligible
tail by $|\mathcal D(1+z)|\ll L$ and rapid decay. Elsewhere
\eqref{eq:cbranch} applies uniformly. Dividing by $L^c$
and passing to the limit gives
\[
 \frac{c_1(a_v-b_v)}{\Gamma(c)}
       \int_0^\infty w_1(x)e^{-x}x^{c-1}\,dx\ne0,
\]
by the gamma integral for $(1-it)^{-c}$ and Fourier inversion.
But \eqref{eq:forbidden} would bound the original integral by
$O(L^{c-\varepsilon/8})$, which is impossible.

\medskip\noindent
\emph{Choice of smooth functions.}
We use the proof of Theorem~\ref{thm:mirror} at these shorter
values of $B$. All estimates must now save powers of $L$,
and the Fourier tails used in two places must save large
powers of $X$. Here is a choice that meets both requirements.

Fix $M\ge2000a$ sufficiently large and $m=\lceil L\rceil$.
To make $w$ take the inverse Fourier transform of a fixed
real even nonnegative nonzero smooth function supported on
$[-1,1]$. Multiply it by the convolution of
$\mathbf1_{[-m/2,m/2]}$ with $m$ probability densities
uniform on $[-1/4,1/4]$. This multiplier lies between zero
and one, equals one on $[-m/4,m/4]$ and vanishes off
$[-3m/4,3m/4]$. Its derivatives of orders $j\le m$ are
bounded by $4^j$ in the weak sense, since we can differentiate
$j$ different boxes, each giving the difference of two
point masses of weight two.

For smoothness convolve the
multiplier once more with a fixed even smooth probability
density supported in $[-1/4,1/4]$. The resulting product
normalized to square integral one satisfies the stated
support and uniform decay bounds for large $X$. The
normalizing factor is bounded since the original inverse
transform is nonzero at zero. By differentiating that
transform under the integral its derivatives of orders
$j\le m$ have suprema $\ll c_5^j$ for a fixed $c_5$.
Thus the corresponding bound for $w$ is $\ll(c_5+4)^j$.

For $\phi$ of Lemma~\ref{lem:unitkernel} use products of
normalized autocorrelations in the $d$ unit coordinates.
Start in each coordinate with a fixed nonnegative nonzero
smooth function of small support and convolve with $m$
probability densities uniform on $[-b/m,b/m]$. Also
convolve with $\lceil\log L\rceil$ such densities with
$m$ replaced by $\lceil\log L\rceil$. Choose $b>0$ so
small that both convolutions together keep the support in
$(-1/8,1/8)$. The integral stays positive and fixed, so
the square integral is bounded below. This gives uniformly
bounded normalization when setting the autocorrelation to
one at zero. All fixed derivatives remain uniformly bounded.

For $|\Re z|\le1$, integration by parts $m$ times bounds
the bilateral transform of $w$ by
$O(L e^L ((c_5+4)/|\Im z|)^m)$ for $|\Im z|>0$.
Each group of $m$ boxes in the unit construction supplies
a Fourier factor bounded by
$\min(1,m/(2\pi b |t_i|))^m$ at frequency $t_i$, with
the corresponding replacement for the second group.
Thus with $c_0$ sufficiently large we have for each fixed $j$
\[
 \begin{aligned}
 |\widehat w(z)|&\ll_j X^{-M}(1+|\Im z|)^{-j}
            &&(|\Re z|\le1,\ |\Im z|\ge c_0/4),\\
 |\widehat\phi(t)|&\ll_j X^{-M}(1+|t|)^{-j}
            &&(|t|\ge c_0 L),\\
 |\widehat\phi(t)|&\ll_j L^{-M}(1+|t|)^{-j}
            &&(|t|\ge c_0\log L).
 \end{aligned}
\]
For $\phi$ use a largest coordinate when $d>0$, and the
two estimates hold trivially otherwise. On $\Re z=0$ we
also have uniform rapid decay of $\widehat w$ everywhere
by the fixed derivative bounds.

Truncate the twist average at $|t|\le c_0L$. The proof of
Lemma~\ref{lem:unitkernel} now gives a uniform error
$O(X^{-M})$ and the same short orthogonality for norms up
to $V^2=o(Q)$. The weight of each twist is $O(1/Q)$ by
cyclicity of the residue group and the bounded transform.
Different choices in the average give different characters
by their restrictions to units, infinite components and
choices on the class group. They all take the value one on
positive real scalars at infinity, proving distinctness
also modulo imaginary norm powers.

Call a twist exceptional if its completion for $r$ has a
pole with $1/2\le\Re s<1$ and $|\Im s-T|\le c_0 L^\alpha$.
We will narrow the horizontal range only at the end.
At fixed $T$ let $f_{\mathfrak q}$ be the total weight
of these twists. Suppose a set $\mathcal Q$ of at least
$Q/L^{1+\delta}$ of the indicated primes has
\begin{equation}\label{eq:smallfraction}
     \frac{1}{|\mathcal Q|}\sum_{\mathfrak q\in\mathcal Q}
                              f_{\mathfrak q}\le L^{-h}.
\end{equation}
We will obtain \eqref{eq:forbidden} with a constant
independent of $T,\mathcal Q,X$.

\medskip\noindent
\emph{Reflection away from exceptional twists.}
Use the pairings of Section~\ref{sec:reflection} with $U$
replaced by $u\in[U,U+L]$, and write $Y=e^u$.
The centers of reflection for $A,C$ have the form
$2\log N\mathfrak q+2n\log(T/(2\pi))+O(1)$ with only
fixed constants in the last term. The dual sums at
$u+O(1)$ thus involve norms between $X^a$ and $Z$, even
with the enlarged logarithmic support of radius $L/B$.
Use the full reflection multipliers at all twists.
For nonexceptional twists we claim that at any fixed shift
of $u$, the error in reflecting $S_A^+$ has norm
$O(X^{-1/2})$ in $L^2(\mathbb E_{\mathfrak q})$ restricted
to the nonexceptional set. This is also the bound for $C$
without any restriction.

Indeed apply the contour calculation in
Corollary~\ref{cor:sparseheight} with $H=c_0B/4$, using
Hecke nonvanishing on $\Re s=1$ as in
Theorem~\ref{thm:zeros} and \cite[p.~1]{Thorner}.
Its horizontal polynomial
bounds hold with $X$ in place of $B$ as the large parameter,
since the two conductors are fixed powers of $X$ up to
constant factors and $10<H=o(X)$. We chose $M$ large enough,
before choosing $c_0$, to make the contour tails
and edges $O(X^{-10})$ by the displayed Fourier bounds.
The powers needed in the polynomial bounds are independent
of $c_0$, as the shifts and heights are at most $3X$ for
large $X$. On the left line the dual truncation at $V$ contributes
\[
      \ll X^{2a+2n+1}V^{-1/3}\ll X^{-a}
\]
by the same absolute series estimate as in the cusp proof,
allowing an extra $X$ since $|\widehat w(z)|\ll e^{L/B}$
for $|\Re z|\le1/B$.
On the central line the gamma approximation introduces an error
$O((BL)^2/X)$ for $|\Im s|\le H$ in the variable measured
from $1/2+iT$, by integrating the digamma estimate with
radial shifts $O(L)$. The truncated dual polynomial has
norm $O(\sqrt L)$ by \eqref{eq:threeweights} and short
orthogonality. Its restricted norm can only decrease. This
proves the claim, using again the tail bound beyond $H$.
Throughout, the errors $X^{-M}$ in character averages are
negligible even after expanding products, since the lengths
are $\le X^{201a}$ and at most four factors occur, with
coefficients $O(X^{o(1)})$.

\medskip\noindent
\emph{A large sieve for the long sum.}
For a fixed shift $h'$ we shall need
\begin{equation}\label{eq:largesieveA}
 \frac{B}{|\mathcal Q|}\sum_{\mathfrak q\in\mathcal Q}
       \int_0^1\mathbb E_{\mathfrak q}
              |S_A^+(\psi,u+h'+x)|^2\,dx
                    \ll \frac {Q\log L}{L|\mathcal Q|} .
\end{equation}
More generally take the unnormalized sum of the
truncated twist measures,
\[
            \mathcal E=\sum_{\mathfrak q}\mathbb E_{\mathfrak q},
\]
over all indicated primes of the scale, and denote the
corresponding $L^j$ norms by $\|\cdot\|_j$. Its mass is
$O(Q)$. For arbitrary complex coefficients supported on
$N\mathfrak m\le Q^\gamma$ for a fixed $1<\gamma<2$ we have
\begin{equation}\label{eq:twistmean}
 \left\|\sum_{\mathfrak m}b_{\mathfrak m}
                     \psi(\mathfrak m)\right\|_2^2
             \ll_\gamma \frac{Q\log L}{L}
                                      \sum_{\mathfrak m}|b_{\mathfrak m}|^2 .
\end{equation}

Split the sum into the finitely many ideal
classes. Choose a fixed integral ideal $\mathfrak c$ in
the inverse class and balanced generators
$(\nu)=\mathfrak c\mathfrak m$ as in
Lemma~\ref{lem:unitkernel}, once for each ideal,
independently of $\mathfrak q$. They are in a box of
side $O(Q^{\gamma/n})$. Within a class the factor
$\psi(\mathfrak m)$ is, up to a common unit scalar,
\[
       \overline{\rho(\nu)\xi(\nu)e(t\cdot x(\nu))}.
\]
This follows by triviality on the principal idele of $\nu$
and remains true at residue zero. Here $x(\nu)$ denotes
the unit coordinates, distinct from the integration variable.

On the fixed bounded cube of these coordinates expand the
last exponential with a smooth cutoff in a Fourier series on
a larger cube. The coefficients in mode $j\in\Z^d$ are
$\ll (1+|t|)^{2d+2}(1+|j|)^{-2d-2}$ by differentiation.
Cauchy--Schwarz bounds the square by the sum of the squared
mode sums, weighted by $(1+|j|)^{-2d-2}$ times
$O((1+|t|)^{4d+4})$. Summing the last factor against
$\widehat\phi(t)$ over any shifted integer lattice gives a
bounded constant by uniform smoothness. We can now enlarge
the residue sum to all nontrivial $\rho$, with weight
$O(1/Q)$ each, and apply \eqref{eq:largesievediscrete} to
each mode. Its coefficients are independent of the primes
and characters and have absolute values $|b_{\mathfrak m}|$.
Summing proves \eqref{eq:twistmean}.

For \eqref{eq:largesieveA}, take the coefficients in
\eqref{eq:waves} at fixed $x$, using here that $T$ is fixed
across the primes. The norms are at most
$Q^2X^{2-2a}\le Q^{1.99}$. After the estimate integrate
the bump squares against $B\,dx$ over $[0,1]$.
The resulting weight is bounded by one and decreases
rapidly in the distance of $\mathcal L(\mathfrak m)$ from
$u+h'$, uniformly since $B\ge2$ and $w$ has uniform rapid
decay. Applying the second estimate of \eqref{eq:threeweights}
on successive logarithmic unit intervals gives
\eqref{eq:largesieveA}.

\medskip\noindent
\emph{Short intervals for multiplicative weights.}
For any of the functions $g$ of \eqref{eq:threeweights},
any fixed $c_2>0$ and $c_2 B\le W\le X^{202a}$,
\begin{equation}\label{eq:crowdstrip}
 H_g(W)=\sum_{W\le N\mathfrak m\le W e^{4/B}}
       \frac{g(\mathfrak m)}{N\mathfrak m}\le B^{-1+o(1)}.
\end{equation}
Here and below the estimates with $B^{o(1)}$ are
understood with an absolute constant for bounded $B$.
In that range \eqref{eq:crowdstrip} follows directly from
the second bound in \eqref{eq:threeweights}.
Assume henceforth in its proof that $B$ grows with $X$.
For $W\le B^J$, $J$ any fixed constant, count by integer
norm. The multiplicity is $B^{o(1)}$ by the proof of
\eqref{eq:reflsize}. So is $g$ in that range, by its
prime-power bound, or by $F_D\le\tau^2$. The harmonic
sum over integers is $O(1/B+1/W)$.

For larger $W$ write $H_*$ for the supremum over the whole
stated range. Insert $\log N\mathfrak m$ as above.
For $q_w^j\le B^4$ sum first over the cofactor, dropping
coprimality. Its interval starts at $W/q_w^j\gg B$ if
$J>6$. The total for these terms is $O(H_*\log B)$ by
partial summation of the prime-power estimate above.
For $q_w^j>B^4$ fix the cofactor instead. On
$[Y',Y'e^{4/B}]$ with $Y'\ge B^4/2$ we have
\[
 \sum_{Y'\le q_w^j\le Y'e^{4/B}} g(\pp_w^j)j\log q_w
                         \ll Y'(\log B)/B .
\]
For rational prime norms with $j=1$ this follows by taking
$N=\lfloor Y'e^{4/B}\rfloor$, $h=\lceil6Y'/B\rceil$.
Each rational prime in the interval exceeds $h$, lies in
$(N-h,N]$ and divides $\binom Nh$. Their log sum is
bounded by $h\log(eN/h)$, using
$\log h!\ge\int_1^h\log x\,dx$. There are at most $n$
places per prime. Higher rational powers contribute
$O(\sqrt{Y'}\log^5(2Y'))$ as above, within the bound.

Dividing by $Y'$ and applying \eqref{eq:threeweights} to
the cofactors now yields
\[
   H_g(W)\log W
       \ll H_*\log B+\frac{\log B}{B}\log(2W).
\]
The constant is independent of $J$. Choose $J$ so large
that after division by $\log W$ the first term is at most
$H_*/2$. Taking the supremum and using the small-$W$ bound
proves \eqref{eq:crowdstrip}.

We will apply these estimates also with a factor fixed in
the ideal argument. For $D=A,C$ and fixed $\mathfrak b$,
\begin{equation}\label{eq:cmultiple}
 \left(\sum_{W\le N\mathfrak g\le We^\delta}
      \frac{|D(\mathfrak g\mathfrak b)|^2}{N\mathfrak g}\right)^{1/2}
 \ll F_D(\mathfrak b)
 \begin{cases}
     1 & (0<\delta\le3),\\
     B^{-1/2+o(1)} & (0<\delta\le4/B,\ W\gg B^3).
 \end{cases}
\end{equation}
We use $0<W\le X^{202a}$. Write $d_D$ for the multiplicative
function with values on primes equal to the products of the
two local roots, padded with zeros as usual. Then
\[
 D(\mathfrak g\mathfrak b)=
 \sum_{\mathfrak d\mid(\mathfrak g,\mathfrak b)}
 \mu_F^*(\mathfrak d)d_D(\mathfrak d)
  D(\mathfrak g/\mathfrak d)D(\mathfrak b/\mathfrak d),
\]
where $\mu_F^*$ is the ideal M\"obius function, zero at
nonsquarefree ideals and $(-1)^j$ at products of $j$
distinct primes. At one prime this says
$h_{i+j}=h_i h_j-xy h_{i-1}h_{j-1}$ for the two-root
polynomials of Section~\ref{sec:reflection}, with $h_{-1}=0$,
which follows by subtracting the overlapping terms of the
two products.

Use the triangle inequality for the norm on the left of
\eqref{eq:cmultiple}. A divisor $\mathfrak d$ contributes at
most $|D(\mathfrak b/\mathfrak d)|/\sqrt{N\mathfrak d}$
times the norm for $\mathfrak b=(1)$ with $W$ replaced
by $W/N\mathfrak d$. The latter is bounded by
\eqref{eq:threeweights}, also when the lower endpoint is
below one. In the shorter interval use \eqref{eq:crowdstrip}
for $N\mathfrak d\le B^2$. For larger divisors use
$(N\mathfrak d)^{-1/2}\le B^{-1/2}(N\mathfrak d)^{-1/4}$.
This gives \eqref{eq:cmultiple}.

\medskip\noindent
\emph{Fourth moment in narrow intervals.}
At each modulus one has at any fixed shift of $u$,
uniformly also in a further translate $x\in[0,1]$,
\begin{equation}\label{eq:crowdfour}
         (\mathbb E_{\mathfrak q}|S_C^-|^4)^{1/2}
               \ll B^{-1}(1+L/B)^{1/2} L^{o(1)} .
\end{equation}
Split the reflected sum into logarithmic intervals of
width $1/B$ according to the integer part of the argument
of $w$. By uniform rapid decay each interval of index
$j$ carries weights $O((1+|j|)^{-2})$. It suffices to
prove the bound with arbitrary weights of modulus at most
one on any one interval and use the triangle inequality
in the fourth norm. The norms in such an interval lie in
$[W,We^{2/B}]$ for $W$ between $X^a$ and $Z$.
After removing the unit multiplier and squaring the
absolute value, group terms according to their reduced ideal
ratio $\mathfrak a/\mathfrak b$.
Short orthogonality for products of norm at most $Z^2$
bounds the left side, up to negligible error, by the
$\ell^2$ norm in $\mathfrak a,\mathfrak b$ of
\[
 \frac{1}{\sqrt{N\mathfrak a\,N\mathfrak b}}
 \sum_{\mathfrak g}
   \frac{|C(\mathfrak g\mathfrak a)
           C(\mathfrak g\mathfrak b)|}{N\mathfrak g},
\]
times a bounded constant for the smooth weights. The two
product norms in this sum must lie in the indicated interval.

For $N\mathfrak g\le B^3$ take the outer norm first with
$\mathfrak g$ fixed, dropping coprimality. The squared sums
over each of the two independent variables satisfy
\eqref{eq:cmultiple} on the short interval starting at
$W/N\mathfrak g$. Thus these terms contribute
\[
      \ll B^{-1+o(1)}
          \sum_{N\mathfrak g\le B^3}
            \frac{F_C(\mathfrak g)^2}{N\mathfrak g}
      \le B^{-1+o(1)}
\]
by \eqref{eq:threeweights}. For $N\mathfrak g>B^3$ the
intersection of the intervals for $\mathfrak g$ has
logarithmic length at most $2/B$ and lower endpoint at
least $B^3$ after restriction. Cauchy--Schwarz and
\eqref{eq:cmultiple} bound the inner sum by
$B^{-1+o(1)} F_C(\mathfrak a) F_C(\mathfrak b)$.
The remaining squared norm is at most
\[
 \sum_{\substack{N\mathfrak a,N\mathfrak b\le Z\\
       |\log(N\mathfrak a/N\mathfrak b)|\le 2/B}}
 \frac{F_C(\mathfrak a)^2 F_C(\mathfrak b)^2}
      {N\mathfrak a\,N\mathfrak b}
             \ll 1+L B^{-1+o(1)} .
\]
For equal integer norms the sum is bounded by a constant
times $\sum_m m^{-2+o(1)}$ using the elementary divisor
bounds. For unequal norms both are $\gg B$ by integer
spacing. Fix the first ideal and apply \eqref{eq:crowdstrip}
to the second and \eqref{eq:threeweights} to the first.
This proves \eqref{eq:crowdfour}.

\medskip\noindent
\emph{The loss on exceptional twists.}
For \eqref{eq:both} first replace $S_C^+$ by $S_C^-$
everywhere. The mean absolute error over $\mathcal Q$ is
$\ll (Q/|\mathcal Q|)^{1/2}\sqrt B\,X^{-1/2}$ by
\eqref{eq:largesieveA} and Cauchy--Schwarz. On the
nonexceptional set replace $S_A^+$ by $S_A^-$ using the
reflection error above and the bounded norm of $S_C^-$
in $B\,dx\,\mathbb E_{\mathfrak q}$ by short orthogonality
and the interval estimate of \eqref{eq:threeweights}.
On the exceptional set, estimate the difference
$S_A^+-S_A^-$ directly. Its norm on the full set with the
prime average included is $O(1+(Q\log L/(L|\mathcal Q|))^{1/2})$
by \eqref{eq:largesieveA} and short orthogonality for
$S_A^-$. For both reflected sums one integrates the bump
square as in the proof of \eqref{eq:largesieveA}.
By Cauchy--Schwarz on the characters and \eqref{eq:crowdfour}
the squared norm of the restricted $S_C^-$ is at most
$f_{\mathfrak q}^{1/2}(1+L/B)^{1/2} L^{o(1)}$ after
integration with $B\,dx$. Thus the exceptional contribution
in mean absolute value over the primes is
\[
 \ll L^{\delta/2+o(1)}(1+L/B)^{1/4}
      \left(\frac1{|\mathcal Q|}\sum_{\mathfrak q\in\mathcal Q}
                                   f_{\mathfrak q}\right)^{1/4}
       \ll L^{-1+c-\varepsilon/4+o(1)}
\]
by \eqref{eq:smallfraction} and the choice of $h$.
Consequently \eqref{eq:both} holds with error
$O(L^{-1+c-\varepsilon/8})$ for all but an $o(1)$ proportion
of the chosen primes.

\medskip\noindent
\emph{The long deleted pairing.}
For \eqref{eq:long} the diagonal now gives exactly
$\mathbf1_{j=0} I_w(u+y)$, by the change of variables
in $B\int_0^1 w(B(u+y+x-\mathcal L(\mathfrak m)))^2\,dx$.
The two endpoint errors have disappeared.

For the off-diagonal argument the two norms can now
be at different scales. Split each separately into
$O(L)$ dyadic intervals by a smooth partition of unity
in the logarithm. One can divide a compact smooth bump
positive on $[0,\log 2]$ by the sum of its translates
by multiples of $\log 2$ and take the translates of that
quotient. For scales $Y_1,Y_2$, write the two generators in
variables $\nu/Y_1^{1/n},\mu/Y_2^{1/n}$. They stay in fixed
compact sets away from coordinate zeros, since $K(\mu/\nu)$
bounds the difference of the two unit coordinates. Moreover
$K$ is invariant under positive scalar multiplication. Thus
the derivatives of the smooth factor in the rescaled
variables through order $2n+2$ are $O(T^{2n+2})$ as
before, using the fixed derivative bounds on $w$ and $\phi$.
The lattice function for the first ideal has $\ell^2$ norm
$O(1)$ by the second estimate of \eqref{eq:threeweights}.
The one for $\Pi$ has the same additive bound as before,
at its own scale. In the difference lattice use the larger
of the two scales, at most $Y_*=Q^2X^{2-2a}$, so each
nonzero difference is still divisible by at most one of
the primes. Thus the mean absolute off-diagonal error is
\[
  \ll \frac{L^2 B\,T^{2n+2}\sqrt{Y_*}}{|\mathcal Q|}
       \ll L^5 X^{2n+3-a}.
\]
This proves \eqref{eq:long} with $I_w$ and error
$O(L^{-1+c-\varepsilon/8})$ on a proportion $1-o(1)$
of the primes.

\medskip\noindent
\emph{The short deleted pairing.}
Here the precise phases simplify the argument. Write
$\mathfrak f_A,\mathfrak f_C$ for the fixed conductor
ideals of $r,\Pi$. With the full multipliers as in the
proof of Theorem~\ref{thm:mirror} we have
\begin{equation}\label{eq:phaseideal}
 \epsilon_A(\psi)\overline{\epsilon_C(\psi)}
   =u_{\mathfrak q,T}\psi(\mathfrak f_A/\mathfrak f_C)
                                     +O(X^{-1}),
       \qquad |u_{\mathfrak q,T}|=1 ,
\end{equation}
where the scalar is independent of the twist at a given
modulus.

To verify this, take a common global trace additive
character. Use the products of local epsilon factors at
$1/2$ for the two root numbers, with the compatibility
explained in Proposition~\ref{prop:twists} for $r$ and
the cuspidal functional equation
\cite[Theorem 11.1]{JL} for $\Pi$. Outside $\mathfrak q$
the finite twists are unramified. For either representation,
if $j_v$ is the conductor exponent and $d_v'$ is the
additive conductor in the convention of
\cite[(9)--(11), p.~5]{Schmidt}, the local root number
is multiplied by $\psi_v(\varpi_v)^{j_v-2d_v'}$.
Indeed write the unramified twist as a power of the norm
and translate the variable. Section~\ref{sec:finite}
identifies $j_v$ for the local counterpart of $r_v$.
The terms from the additive conductor cancel in the ratio.

At $\mathfrak q$ both original parameters are sums of
two unramified lines and the additive character has
conductor the integers. Each line $\chi$ contributes the
epsilon factor of $\psi_{\mathfrak q}$ times
$\chi(\varpi_{\mathfrak q})$, since $\psi_{\mathfrak q}$
has conductor exponent one. Use
\cite[(6), p.~3]{Schmidt} and the principal series product
\cite[(2.16), p.~7]{Humphries}. The common two epsilon
factors cancel. At infinity the root numbers depend only
on the fixed angular characters by
\cite[(2.16), (2.18), pp.~7--8]{Humphries}.
Taking the opposite sign for the trace character merely
changes fixed signs in this ratio.

Finally the conductor powers at $iT$ are constant across
these twists. In the quotient of the two gamma products
match the imaginary shifts place by place. They agree
because the original parameters are finite. For real
shifts $a_1,a_2$ in our fixed finite set and
$z=1/2+i(T+t_j)$, Stirling gives
\[
 \frac{\Gamma_\R(z+a_1)}{\Gamma_\R(z+a_2)}
        =(z/(2\pi))^{(a_1-a_2)/2}(1+O(X^{-1})).
\]
The argument of $z$ is $\pi/2+O(X^{-1})$ since
$|t_j|\ll L$. Taking the conjugate divided by the
original removes the varying absolute value and proves
\eqref{eq:phaseideal}.

In $M(j,y)$ the error term in \eqref{eq:phaseideal}
contributes $O(X^{-1})$ by Cauchy--Schwarz and the two short
norm bounds, which still hold after deleting the primes.
For the main term write
$\prod_{v\in P}\pp_v^{j_v}=\mathfrak r/\mathfrak s$
in lowest terms. Short orthogonality now requires
\[
      \mathfrak r\,\mathfrak m\,\mathfrak f_A
              =\mathfrak s\,\mathfrak n\,\mathfrak f_C
\]
for the indices $\mathfrak n,\mathfrak m$ of $A^P,C^P$,
respectively. The fixed ideal factors do not affect the
range $V^2$ and the error is negligible. Since the two
indices and both conductor ideals are prime to $P$, this
forces $j=0$. Thus $M(j,y)=O(X^{-1})$ whenever $j\ne0$,
which gives \eqref{eq:short} at every modulus.

\medskip\noindent
\emph{Conclusion.}
For each $u$ in the asserted interval we can choose one
prime good for the finitely many required estimates,
since the proportions just obtained are uniform in $u$.
The finite elimination in \eqref{eq:eliminate} now gives
\eqref{eq:forbidden}. This contradicts the nonzero smoothed
limit above. Hence \eqref{eq:smallfraction} is impossible.

\medskip\noindent
\emph{Restriction to a neighbourhood of the critical line.}
We next show that the poles just forced cannot all be
farther to the right.
Take any of the finitely many cusps $\Pi=\pi\otimes\eta$
in \eqref{eq:abelianorders}. Write $L_\psi$ for the
finite function of $\Pi\otimes\psi$, with conductor
factor $D_\psi\asymp Q^2$ and gamma product $G_\psi$ as
in the proof of Theorem~\ref{thm:mirror}. The local
parameter and mean assertions for $|C(\pp_v)|^2$ above
apply to every such $\Pi$.

Let $\mu_\Pi$ be the coefficients of the reciprocal of the
finite function for $\Pi$ and choose
$1<\lambda<\lambda'<2$ with $\lambda\kappa>7-4c+3\delta+\varepsilon$.
Define
\[
        M_\psi(s)=\sum_{N\mathfrak m\le Q^{\lambda'}}
                \frac{\mu_\Pi(\mathfrak m)\psi(\mathfrak m)}
                     {(N\mathfrak m)^s}.
\]
This is the exact reciprocal series through the cutoff.
At $\mathfrak q$ the twisted local factor is one and the
ideal character vanishes on multiples of $\mathfrak q$.
The squared absolute values of $\mu_\Pi$ agree with
$|C|^2$ on primes and are at most one on higher prime
powers, by the local polynomials. Thus
\eqref{eq:threeweights} applies unchanged. We claim
for $s_*=1/2+i\tau$, $X/2\le\tau\le3X$, that
\begin{equation}\label{eq:twistedsecond}
   \|M_\psi(s_*)\|_2\ll\sqrt{Q\log L},\qquad
   \|L_\psi(s_*)\|_2\ll\sqrt{Q\log L}\log L .
\end{equation}
The first follows immediately by \eqref{eq:twistmean}.

For the second consider
\[
 J_\psi=\frac{1}{2\pi i}\int_{(5)}
       D_\psi^{z/2}\frac{G_\psi(s_*+z)}{G_\psi(s_*)}
                      L_\psi(s_*+z)e^{z^2}\frac{dz}{z}.
\]
Moving to $-5$ gives $L_\psi(s_*)$ as residue.
By the functional equation and $z\mapsto-z$ the new
integral equals $-\overline{J_\psi}$ times a unit scalar.
These shifts are valid by the order bound on the entire
completion as in Theorem~\ref{thm:mirror}.

On the original line truncate the series at $Q^{3/2}$.
The error is
\[
       \ll Q^5 X^{5n} Q^{-27/4+o(1)}\ll Q^{-1}.
\]
Indeed the divisor bound gives the last power of $Q$ by
absolute convergence at $1+\epsilon$ for each $\epsilon>0$.
By Stirling, for $z=b+iv$, $0\le b\le5$,
\[
 \left|e^{z^2}G_\psi(s_*+z)/G_\psi(s_*)\right|
                       \ll X^{nb} e^{-v^2/2}.
\]
For $|v|\le X/4$ each of the $2n$ real gamma factors
contributes at most $O(X^{b/2}e^{\pi |v|/4})$ since its
imaginary shift is $O(L)$. For larger $|v|$ the Gaussian
absorbs every extra polynomial and exponential of bounded
linear rate. In the truncated integral move back to
$b=1/\log Q$, crossing no pole. The conductor power and
$X^{nb}$ are now bounded. At fixed $v$ the polynomial
has norm $O(\sqrt{Q\log L})$ by \eqref{eq:twistmean} and
\eqref{eq:threeweights}. The uniform gamma bound and the
triangle inequality for the integral prove
\eqref{eq:twistedsecond}, since
$\int_\R e^{-v^2/2}|b+iv|^{-1}\,dv\ll\log L$.

For $s=1/2+d+i\tau$ with
$1/\log Q\le d\le1$ and $|\tau-T|\le 2c_0 L^\alpha$ we deduce
\begin{equation}\label{eq:mollified}
 \|L_\psi(s) M_\psi(s)-1\|_1
             \ll Q L^{o(1)} Q^{-\lambda d}+O(Q^{-10}).
\end{equation}

To see this evaluate
\[
 \frac1{2\pi i}\int_{(2)} L_\psi(s+z)M_\psi(s+z)
                        Q^{\lambda z}e^{z^2}\frac{dz}{z}.
\]
It is $1+O_A(Q^{-A})$ pointwise for any $A>0$. For the
constant coefficient move the kernel as far left as needed
past its pole. All other nonzero coefficients have
$N\mathfrak m>Q^{\lambda'}$ by exact cancellation. For
these move the absolutely convergent series integral to
a sufficiently large fixed $b>2$. Its bound is
$O_b(Q^{\lambda b-\lambda'(b-2)})$, using the majorant
$\tau*\tau$ at exponent two. This proves the evaluation
since $\lambda'>\lambda$.

Moving the original integral left to $\Re z=-d$ gives
$L_\psi(s)M_\psi(s)$ as residue. For $|\Im z|\le X/4$
the norm of the product on the new line is
$O(Q(\log L)^2)$ in $L^1$ by \eqref{eq:twistedsecond} and
Cauchy--Schwarz. The remaining integral of
$|e^{z^2}/z|$ contributes $O(\log L)$ as before. At larger
$|\Im z|$ the Gaussian makes the contribution negligible
by polynomial bounds in $X,Q,|\Im z|$, using the
maximum principle on the finite cusp function as in the
proof of Theorem~\ref{thm:mirror} and the elementary
bound on the polynomial $M_\psi$. This also justifies the
shift and proves \eqref{eq:mollified}.

If $L_\psi$ has a zero with
\[
 d\ge d_0=\kappa\log L/\log Q,\qquad
 d\le1/2,\qquad |\tau-T|\le c_0 L^\alpha,
\]
the absolute error in \eqref{eq:mollified} equals one
there. The mean of that absolute error over the disk of
radius $1/\log Q$ about the zero is at least one, by
integrating the mean-value formula on concentric circles.
Thus the total weight of twists having any such zero is
bounded by $(\log Q)^2/\pi$ times the integral of the
left side of \eqref{eq:mollified} on the enlarged rectangle
$d_0-1/\log Q\le d\le1$, $|\tau-T|\le 2c_0 L^\alpha$.
Integrating the decaying factor in $d$ saves a further
$1/\log Q$, so this weight is
\[
      \ll Q L^{1+\alpha-\lambda\kappa+o(1)}
             =o(Q L^{-1-\delta-h}).
\]
Here $1+\alpha+1+\delta+h=7-4c+3\delta+\varepsilon$
explains the choice of $\lambda$.

By \eqref{eq:abelianorders} every exceptional twist whose
pole lies this far to the right has such a zero for at
least one of the finitely many cusps. The completions of
these cusps are entire and their gamma factors are regular
and nonzero here. The same total weight estimate follows
on taking their union. Thus on any $\mathcal Q$ of the
asserted size such poles contribute $o(L^{-h})$ in average
weight. Twists with $|t|>c_0\log L$ contribute $O(L^{-M})$ at
each prime by the second unit convolution and summation
on shifted integer lattices. If on every prime in
$\mathcal Q$ the remaining twists with poles in
\eqref{eq:crowdband} had weight at most $L^{-h}/2$,
we would obtain \eqref{eq:smallfraction}. This is
impossible. Consequently fewer than $Q/L^{1+\delta}$
primes can fail this last lower bound. The individual
weight bound $O(1/Q)$ proves the first count.
The fixed-field prime estimate in the proof of
Theorem~\ref{thm:mirror} gives $\gg Q/L$ admissible
primes in total.

For the pair count choose $\gg X/L^\alpha$ equally spaced
heights with spacing $3c_0 L^\alpha$ in $[X,2X]$.
By counting bad incidences, at most $2Q/L^{1+\delta}$
primes are exceptional at more than half of these heights.
For every other prime the disjoint height intervals give
the asserted count with distinct ordinates for each fixed
character. Finally \eqref{eq:abelianorders} and
\eqref{eq:parityzeros} give the multiplicity statements.
\end{proof}

In particular a possible failure of biquadratic descent
would force many multiple zeros of actual cusp forms. In
this deduction we used neither a critical-line hypothesis
for the twists nor any density, spacing or correlation estimate for the zeros of the cusp forms.
An upper bound excluding this concentration of multiple
zeros is still needed for descent by this method.

\paperpart{The main theorem}\label{part:main}
\section{The forward direction in the formalization}\label{sec:forward}
\sectionopening{In this section, we give two proofs of (C4). Theorem~\ref{thm:fwdsource} uses a representation of a global group. Theorem~\ref{thm:c4ten} uses the image assertion \eqref{eq:imtwo}, obtained by applying (SH) and (Grp).}

The argument suggested in \cite{CT} under Hypothesis~\ref{hyp:W}
passes through three representations,
\[
 \varphi\ \longmapsto\ \pi\ \longmapsto\
 \rho\colon\mathcal L_F\longrightarrow U(2),\qquad
 \rho=r\circ p|_{\mathcal L_F}
\]
where the last formula describes the version with a comparison map
$p$ in Theorem~\ref{thm:fwdsource}(3).
The passage to $\rho$ requires a global hypothesis.
Once $\rho$ is given, the restriction at infinity controls finiteness
of its image under the group hypotheses below. Lemma~\ref{lem:fwdallv}
then gives agreement at every prime away from the level.
Proposition~\ref{prop:fwdpub} lists the cases available from
published results, as in Subsection~\ref{ssec:settled}.

Throughout, $F\subset\overline\Q\subset\C$ is a number field, Frobenius
elements are arithmetic, and Satake parameters are unitary-normalized, as in
Section~\ref{sec:targets}.

\subsection{Langlands-group data}\label{ssec:fwddata}
\sectionopening{In this subsection, we identify the subgroup on which a trace condition forces triviality. For a unitary $\rho$ of degree $d$, Lemmas~\ref{lem:fwdopen} and~\ref{lem:fwdtrace} give
\[
 \tr\rho|_{C(\iota)}=d\quad\Longrightarrow\quad
 \mathcal L^\iota\subseteq\ker\rho .
\]}

\begin{definition*}[Langlands-group datum]
A \emph{Langlands-group datum} $\mathfrak D$ consists of
\begin{itemize}
\item a topological group $\mathcal L$ and a continuous
homomorphism $\iota\colon\C^\times\to\mathcal L$;
\item for each number field $F$, an open subgroup $\mathcal L_F\subset\mathcal L$;
\item for each $F$ and each finite place $v$ of $F$ outside a finite set, a
nonempty set $\mathrm{Fr}_v\subset\mathcal L_F$ of \emph{Frobenius
elements} that is stable under conjugation by $\mathcal L_F$.
\end{itemize}
Write
\[
 C(\iota)=\bigcup_{g\in\mathcal L}g\,\iota(\C^\times)g^{-1},\qquad
 \mathcal L^\iota=\overline{\langle C(\iota)\rangle},
\]
so that $\mathcal L^\iota$ is the closure of the normal subgroup generated
by $\iota(\C^\times)$, and write $\mathcal L^\circ$ for the connected
component of $1$.
\end{definition*}

The two global hypotheses of Subsection~\ref{ssec:inputs} that carry
Galois-type groups give data of this kind.
\begin{itemize}
\item[(W)] Under Hypothesis~\ref{hyp:W}, $\mathfrak D_{\mathrm W}$ takes
$\mathcal L=\mathcal Z$, takes $\iota$ to be the restriction of
$\iota\colon W_\R\to\mathcal Z$ to $\C^\times\subset W_\R$, takes
$\mathcal L_F=\mathcal Z_F$, and takes $\mathrm{Fr}_\pp$ to be the set of
$\mathcal Z_F$-conjugates of $u_\pp$.
\item[(LG)] Under Hypothesis~\ref{hyp:LGglob}, $\mathfrak D_{\mathrm{LG}}$
takes $\mathcal L$ and the restriction $\iota$ of its homomorphism of
$W_\R$ to $\C^\times$, and takes $\mathcal L_F$ to be the preimage of
$G_F$. For $v\mid p$, let $\lambda_v\colon W_{F_v}\times\mathrm{SU}(2)\to
\mathcal L_F$ be the local homomorphism at $v$. It is obtained from the
homomorphism at $p$ by conjugation in $\mathcal L$ and restriction to the
Weil group of $F_v$. Take $\mathrm{Fr}_v$ to be the set of
$\mathcal L_F$-conjugates of the elements $\lambda_v(\Phi,1)$, where $\Phi$
runs over the lifts of Frobenius in $W_{F_v}$.
\end{itemize}
We interpret the compatibility part of Hypothesis~\ref{hyp:LGglob} as: the
composite $W_{\Q_p}\times\mathrm{SU}(2)\to\mathcal L\to G_\Q$ is
$(\Phi,h)\mapsto$ the image of $\Phi$ in a decomposition group at $p$; this
interpretation is part of the hypothesis as used here.
The subgroup $\mathcal L_F$ is open in case (W) by hypothesis. In case (LG)
it is open because the stabilizers of elements of $\overline\Q$ are open
and $F$ is generated by one element.

\begin{lemma}\label{lem:fwdopen}
Let $\mathfrak D$ be a Langlands-group datum.
\begin{enumerate}
\item Every open subgroup $H$ of $\mathcal L$ is closed and contains
$\mathcal L^\circ$.
\item $\mathcal L^\iota$ is connected. Hence $C(\iota)\subset
\mathcal L^\iota\subset\mathcal L^\circ\subset H$ for every open subgroup
$H$, and in particular for $H=\mathcal L_F$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The complement of $H$ is a union of cosets $xH$, each of them open, so
$H$ is closed. Then $H\cap\mathcal L^\circ$ is open and closed in the
connected space $\mathcal L^\circ$, and it contains $1$, so it is all of
$\mathcal L^\circ$.

(2) For $g\in\mathcal L$, the set $A_g=g\,\iota(\C^\times)g^{-1}$ is a
subgroup containing $1$. It is connected, being a continuous image of the
connected group $\C^\times$. The subgroup generated by $C(\iota)$ is the
union, over all $n$ and all $g_1,\dots,g_n$, of the products
$A_{g_1}\cdots A_{g_n}$. Each product is the image of the connected space
$A_{g_1}\times\cdots\times A_{g_n}$ under multiplication. It is therefore
connected, and it contains $1$. A union of connected sets with a common
point is connected, and so is the closure of a connected set. So
$\mathcal L^\iota$ is connected and contains $1$, hence lies in
$\mathcal L^\circ$. The rest follows from (1).
\end{proof}

\begin{lemma}\label{lem:fwdtrace}
Let $H\subset\mathcal L$ be an open subgroup and $\rho\colon H\to U(d)$ a
continuous homomorphism with $\tr\rho(x)=d$ for every $x\in C(\iota)$. Then
$\rho$ is trivial on $\mathcal L^\iota$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:fwdopen}, $C(\iota)\subset H$. Let $x\in C(\iota)$. The
eigenvalues $\lambda_i$ of the unitary matrix $\rho(x)$ satisfy
$|\lambda_i|=1$ and $\sum_i\mathrm{Re}\,\lambda_i=d$. Hence every $\lambda_i=1$, and
$\rho(x)=1$ because unitary matrices are diagonalizable. For $d=2$ this is
the argument in the proof of Proposition~\ref{prop:gap}. Thus
$C(\iota)\subset\ker\rho$. Now $\ker\rho$ is closed in $H$, and $H$ is
closed in $\mathcal L$ by Lemma~\ref{lem:fwdopen}. So $\ker\rho$ is a
closed subgroup of $\mathcal L$ containing $C(\iota)$, and it contains
$\mathcal L^\iota$.
\end{proof}

\subsection{The represented-form hypothesis}\label{ssec:fwdRF}
\sectionopening{In this subsection, we separate the Frobenius condition (RF1) from the trace condition (RF2). Proposition~\ref{prop:fwdRF} explains how each of the two global hypotheses supplies both conditions.}

The existence assertion below remains a hypothesis for a general
datum $\mathfrak D$ and number field $F$.

\begin{hypothesis}[$\mathrm{RF}(\mathfrak D,F)$]\label{hyp:RF}
For every Artin-type eigenform over $F$, of level $\nn$ and with Satake
parameters $\{\alpha_v,\beta_v\}$ at $v\nmid\nn$, there is a continuous
homomorphism $\rho\colon\mathcal L_F\to U(2)$ such that:
\begin{enumerate}
\item[(RF1)] for almost all finite $v$ and every $u\in\mathrm{Fr}_v$,
$\det(X-\rho(u))=(X-\alpha_v)(X-\beta_v)$;
\item[(RF2)] $\tr\rho(x)=2$ for every $x\in C(\iota)$.
\end{enumerate}
\end{hypothesis}

In the terms of Hypothesis~\ref{hyp:LGglob}, (RF1) is laws (A) and (U),
restricted to cuspidal representations of $\GL_2$ of type \eqref{eq:infty}.
(RF2) is law (Inf) for these representations. Indeed, the infinitesimal
character is $0$ at every embedding, and the corresponding archimedean
parameter is trivial on $\C^\times$. At a real place the parameter of
$I(\sgn^{e_1},\sgn^{e_2})$ is $\sgn^{e_1}\oplus\sgn^{e_2}$ on
$W_\R^{\mathrm{ab}}\cong\R^\times$, and $\C^\times\subset W_\R$ maps to
$\R_{>0}$ by the norm \cite[\S1.4]{TateNT}. At a complex place the
parameter of $I(1,1)$ is trivial. So the trace prescribed on every
conjugate of $\iota(\C^\times)$ is $2$.

By Lemma~\ref{lem:fwdtrace},
(RF2) says exactly that $\rho$ is trivial on $\mathcal L^\iota$. Since
$\rho$ is unitary, (RF1) gives $|\alpha_v|=|\beta_v|=1$ at almost all
$v$. Hypothesis~\ref{hyp:RF} therefore contains the Ramanujan bound
at almost all places for Artin-type eigenforms, which holds by Theorem~\ref{hyp:Ram}. No published construction of
such a group is known for $\GL_2$.
By Proposition~\ref{prop:fwdarch}, (RF1)
implies (RF2) under Hypotheses~\ref{hyp:Ind} and \ref{hyp:Einf}. We keep (RF2)
in the definition because (W1) contains it.

\begin{lemma}\label{lem:archcentre}
Let $w$ be an archimedean place of $F$ and $\sigma$ an infinite-dimensional
irreducible admissible representation of the Hecke algebra of $\GL_2(F_w)$
in the sense of \cite[\S\S5--6]{JL}. Suppose that at every embedding
$\tau\colon F\to\C$ inducing $w$, the centre and the Casimir element of the
complexified Lie algebra at $\tau$ act on $\sigma$ by $0$ and $-1/2$. Then
$\sigma\simeq I(\sgn^{e_1},\sgn^{e_2})$ with $e_i\in\{0,1\}$ if $w$ is real,
and $\sigma\simeq I(1,1)$ if $w$ is complex. In particular, at a complex
place $\sigma$ has a nonzero vector fixed by $\mathrm U(2)$, and no
nonspherical representation of $\GL_2(\C)$ satisfies the hypothesis.
\end{lemma}

\begin{proof}
\emph{Notation.} Write $\mathfrak g$ for the real Lie algebra of
$\GL_2(F_w)$ and $\mathfrak g_\C=\mathfrak g\otimes_\R\C$. If $w$ is real,
$\mathfrak g_\C=\mathfrak{gl}_2(\C)$, there is one embedding, and we put
$T^{(1)}=T$. If $w$ is complex, then, as in the proof of
Lemma~\ref{lem:arch}, put $T^\pm=(T\mp iT')/2$, where $T'$ is the real
Lie algebra element $iT$. Then $T\mapsto T^+$ and $T\mapsto(\overline T)^-$,
with $\overline T$ the entrywise complex conjugate, are complex-linear Lie
algebra embeddings of $\mathfrak{gl}_2(\C)$ into $\mathfrak g_\C$ with
commuting images, and $\mathfrak g_\C$ is the direct sum of the two images.
On real matrices, such as the $E_{ij}$ used below, the second is
$T\mapsto T^-$. The two embeddings
inducing $w$ correspond to the two copies. For one copy, write $T^\star$ for
$T^{(1)}$, $T^+$ or $T^-$. The centre and the Casimir element at that
embedding are
\[
 Z^\star=E_{11}^\star+E_{22}^\star,\qquad
 \Omega^\star=\sum_{i,j}E_{ij}^\star E_{ji}^\star .
\]
Both are invariant under the adjoint action of $\GL_2(F_w)$. Hence they
commute with every right translation $R(g)$, $g\in\GL_2(F_w)$.

\emph{Reduction to principal series.} The infinite-dimensional irreducible
admissible representations are constituents of the representations
$\rho(\mu_1,\mu_2)$ of \cite[\S5]{JL} if $w$ is real
\cite[Theorem~5.11]{JL}, and of \cite[\S6]{JL} if $w$ is complex
\cite[Theorem~6.2]{JL}. Here $\mu_1,\mu_2$ are quasicharacters of
$F_w^\times$. By the conventions recalled in
Subsection~\ref{ssec:ramsel}, $\rho(\mu_1,\mu_2)$ is the normalized
induction $I(\mu_1,\mu_2)$. At a complex place, alternatively,
\cite[Theorem~4(a),(b), p.~405]{Knapp} exhibits every irreducible
admissible representation as a quotient of some $I(\sigma_1,\sigma_2)$. So
$\sigma$ is a subquotient of some $I(\mu_1,\mu_2)$. We show that
$Z^\star$ and $\Omega^\star$ act on all of $I(\mu_1,\mu_2)$ by scalars, and we
compute these scalars. A subquotient inherits them.

Write every quasicharacter of $F_w^\times$ as follows. If $w$ is real,
$\mu_j(a)=\sgn(a)^{e_j}|a|^{p_j}$ with $e_j\in\{0,1\}$ and $p_j\in\C$. If $w$
is complex, $\mu_j(a)=a^{p_j}\bar a^{q_j}$ with $p_j,q_j\in\C$,
$p_j-q_j\in\Z$, interpreted as $|a|^{p_j+q_j}(a/|a|)^{p_j-q_j}$; this is
\cite[(4.1), p.~405]{Knapp} with $l=p_j-q_j$ and $t=(p_j+q_j)/2$. A smooth
vector $h$ of $I(\mu_1,\mu_2)$ is a smooth function with
\[
 h\Bigl(\matt{a_1}{x}{0}{a_2}g\Bigr)=\mu_1(a_1)\mu_2(a_2)
 \Bigl|\frac{a_1}{a_2}\Bigr|_w^{1/2}h(g),
\]
with $|\cdot|_w$ the normalized absolute value: the ordinary one at a real
place and its square at a complex place. The group acts by right
translation, and $\mathfrak g_\C$ acts by the complex-linear extension of
$R(X)h(g)=\frac{d}{dt}h(g\exp tX)|_{t=0}$.

\emph{Evaluation at the identity.} Let $h$ be a smooth vector and $Y$ an
element of the enveloping algebra. Then $R(Y)h$ is again a smooth vector,
because left and right translations commute.
\begin{enumerate}
\item[(a)] If $X$ lies in the real Lie algebra of the upper unipotent
group, then $(R(X)R(Y)h)(1)=\frac{d}{dt}(R(Y)h)(\exp tX)|_{t=0}=0$, since
$R(Y)h$ is left invariant under that group. By complex linearity the same
holds for $X=E_{12}^\star$.
\item[(b)] Let $X$ lie in the diagonal real Lie algebra. Then
$(R(X)R(Y)h)(1)=\lambda(X)(R(Y)h)(1)$, where $\lambda$ is the differential
of the character $\mathrm{diag}(a_1,a_2)\mapsto\mu_1(a_1)\mu_2(a_2)|a_1/a_2|_w^{1/2}$.
Explicitly: if $w$ is real, $\lambda(E_{11})=p_1+\tfrac12$ and
$\lambda(E_{22})=p_2-\tfrac12$. If $w$ is complex, differentiate along
$\mathrm{diag}(e^t,1)$ and $\mathrm{diag}(e^{it},1)$. This gives
$\lambda(E_{11})=p_1+q_1+1$ and $\lambda(E_{11}')=i(p_1-q_1)$, hence
\[
 \lambda(E_{11}^+)=p_1+\tfrac12,\quad \lambda(E_{11}^-)=q_1+\tfrac12,
 \quad \lambda(E_{22}^+)=p_2-\tfrac12,\quad \lambda(E_{22}^-)=q_2-\tfrac12 .
\]
\end{enumerate}
Since $[E_{12},E_{21}]=E_{11}-E_{22}$ and $T\mapsto T^\star$ is a Lie algebra
homomorphism,
\[
 \Omega^\star=(E_{11}^\star)^2+(E_{22}^\star)^2+2E_{12}^\star E_{21}^\star
 -E_{11}^\star+E_{22}^\star .
\]
By (a) the term $2E_{12}^\star E_{21}^\star$ contributes $0$ at the identity,
and by (b) the diagonal terms act through $\lambda$. Write $(s,t)$ for the
pair $(p_1,p_2)$ if $w$ is real or $\star=+$, and for $(q_1,q_2)$ if
$\star=-$. Then
\[
 (R(Z^\star)h)(1)=(s+t)\,h(1),\qquad
 (R(\Omega^\star)h)(1)=\bigl((s+\tfrac12)(s-\tfrac12)+(t-\tfrac12)(t+\tfrac12)\bigr)h(1)
 =\bigl(s^2+t^2-\tfrac12\bigr)h(1).
\]
Let $D$ be $Z^\star$ or $\Omega^\star$ and $c$ the corresponding constant. For
every $g$, $R(D)$ commutes with $R(g)$, so
\[
 (R(D)h)(g)=(R(g)R(D)h)(1)=(R(D)R(g)h)(1)=c\,(R(g)h)(1)=c\,h(g).
\]
Thus $D$ acts on $I(\mu_1,\mu_2)$, and on each of its subquotients, by $c$.

\emph{Conclusion.} The hypothesis gives $s+t=0$ and $s^2+t^2=0$ for every
copy, hence $s=t=0$. If $w$ is real, $p_1=p_2=0$, so $\mu_j=\sgn^{e_j}$ and
$\sigma$ is a subquotient of $I(\sgn^{e_1},\sgn^{e_2})$. This representation
is irreducible by Lemma~\ref{lem:arch} (the reducibility condition of
\cite[Theorem~5.11]{JL} requires a nonzero integral power), so
$\sigma\simeq I(\sgn^{e_1},\sgn^{e_2})$. If $w$ is complex, both copies give
$p_1=p_2=q_1=q_2=0$, so $\mu_1=\mu_2=1$. Then $\sigma$ is a subquotient of
$I(1,1)$, which is irreducible by Lemma~\ref{lem:arch}, resting on
\cite[Theorem~6.2]{JL}, so $\sigma\simeq I(1,1)$. The function
$h(nak)=|a_1/a_2|_\C^{1/2}$, in Iwasawa coordinates, constant on $\mathrm U(2)$, is a nonzero
$\mathrm U(2)$-fixed vector of $I(1,1)$. In particular, a principal series
$I(\mu,\mu^{-1})$ with $\mu(a)=(a/|a|)^l$, $l\ne0$, has $(s,t)=(l/2,-l/2)$ in one copy, and so
Casimir eigenvalue $l^2/2-\tfrac12\ne-\tfrac12$. Unitarity is not used.
\end{proof}

\begin{lemma}\label{lem:fwdconstituent}
Let $\varphi$ be an Artin-type eigenform over $F$ of level $\nn$, with Satake
parameters $\{\alpha_v,\beta_v\}$ at $v\nmid\nn$. Then there is a unitary
cuspidal representation $\pi$ of $\GL_2(\A_F)$ of type \eqref{eq:infty}
such that $\pi_v$ is unramified with Satake parameters $\{\alpha_v,\beta_v\}$
for every $v\nmid\nn$.
\end{lemma}

\begin{proof}
Let $K_\infty$ be the standard maximal compact subgroup at infinity. Since
$\varphi$ is continuous and nonzero, some $K_\infty$-isotypic projection
$\varphi_\delta(g)=\dim\delta\int_{K_\infty}\overline{\xi_\delta(k)}\,
\varphi(gk)\,dk$ is nonzero. Here $\xi_\delta$ is the character of an
irreducible representation $\delta$ of $K_\infty$, and we use the
Peter--Weyl theorem for the nonzero continuous function $k\mapsto\varphi(gk)$
with $\varphi(g)\ne0$. The projection commutes with right translation at
the finite places, with the Hecke operators $T_v$, with the centre, and
with the Casimir elements. The last holds because these are invariant
under the adjoint action. Integration over $K_\infty$ preserves vanishing
constant terms, by Fubini. So $\varphi_\delta$ is a $K_\infty$-finite cusp
form. It is finite under the centre of the enveloping algebra at every
embedding, since that centre is generated by the centre of $\mathfrak{gl}_2$
and the Casimir element. It has level $\nn$, the unitary central character
of $\varphi$, and the $T_v$-eigenvalues of $\varphi$.

As in the subsection ``Growth and decomposition'' of
Section~\ref{sec:classical}, \cite[Propositions 10.9 and 11.1.1]{JL}
decomposes the space of such cusp forms as a direct sum of irreducible
representations, each occurring once. Choose a summand $\pi$ on which the
component of $\varphi_\delta$ is nonzero. The projection onto $\pi$
commutes with the Hecke algebra. Hence for $v\nmid\nn$ the component is
fixed by $\GL_2(\OO_v)$ and has the same eigenvalue under $T_v$ and the
same central character. So $\pi_v$ is unramified with Satake parameters
$\{\alpha_v,\beta_v\}$. The centre and the Casimir element at each embedding act on $\pi$ by $0$ and
$-1/2$. Write $\pi=\bigotimes_v'\pi_v$ \cite[Proposition~9.1, p.~199]{JL},
with infinite-dimensional local factors \cite[Proposition~11.1.1 and the
preceding paragraph]{JL}. The centre and the Casimir element at an
embedding inducing $w$ act through the factor $\pi_w$. By
Lemma~\ref{lem:archcentre}, applied at every archimedean place $w$,
$\pi_w$ is as in \eqref{eq:infty}. In particular $\pi_w$ is spherical at
every complex place, whichever $K_\infty$-type $\delta$ was used above. Finally, $\pi$ is unitary for the Petersson inner
product: cusp forms with unitary central character are bounded, as
recalled in the same subsection.
\end{proof}

\begin{proposition}\label{prop:fwdRF}
\begin{enumerate}
\item Hypothesis~\ref{hyp:W} implies $\mathrm{RF}(\mathfrak D_{\mathrm W},F)$
for every $F$.
\item Hypothesis~\ref{hyp:LGglob} implies
$\mathrm{RF}(\mathfrak D_{\mathrm{LG}},F)$ for every $F$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) (W1) gives $\rho$ and the identity of (RF1) at $u_\pp$. Characteristic
polynomials are invariant under conjugation, so the identity holds on all
of $\mathrm{Fr}_\pp$. Also $\rho$ is trivial on every conjugate of
$\iota(\C^\times)$, so its trace there is $2$.

(2) Let $\pi$ be as in Lemma~\ref{lem:fwdconstituent}. It is a cuspidal
isobaric sum with exponent $0$. By (C), (A), there is an attached continuous
$\rho\colon\mathcal L_F\to U(2)$. At almost every $v$, its unramified
parameter is the Satake parameter of $\pi_v$. This means that
$\rho\circ\lambda_v$ is trivial on the inertia subgroup of $W_{F_v}$ and on
$\mathrm{SU}(2)$, and that $\rho(\lambda_v(\Phi,1))$ has eigenvalues
$\{\alpha_v,\beta_v\}$ for every lift $\Phi$ of Frobenius. With
conjugation invariance this gives (RF1). (U) gives the same at every
$v\nmid\nn$. By (Inf) and the discussion after
Hypothesis~\ref{hyp:RF}, the trace of $\rho$ on every conjugate of
$\iota(\C^\times)$ is $2$, which is (RF2).
\end{proof}

\subsection{The abelian case}\label{ssec:fwdgl1}
\sectionopening{In this subsection, we prove the rank-one assertion by class field theory. Triviality on the connected component at infinity gives a finite-order character in Proposition~\ref{prop:fwdgl1}.}

This argument also gives the finite order of the central character
in the classical construction.

\begin{proposition}\label{prop:fwdgl1}
Let $\chi\colon F^\times\backslash\A_F^\times\to\C^\times$ be a continuous
unitary character that is trivial on the connected component
$\prod_{v\mid\infty}(F_v^\times)^\circ$. Equivalently, $\chi_v\in\{1,\sgn\}$
at every real place and $\chi_v=1$ at every complex place; that is, the
archimedean parameters of $\chi$ are trivial on $\C^\times$.
\begin{enumerate}
\item $\chi$ has finite order.
\item There are a finite abelian extension $L/F$ and an injective character
$r_\chi\colon\Gal(L/F)\to\C^\times$ with the following property. For every
finite $v$ with $\chi_v(\OO_v^\times)=1$, the extension $L/F$ is
unramified at $v$ and $r_\chi(\Frob_v)=\chi_v(\varpi_v)$. Viewed as a
character of $G_F$, $r_\chi$ is a one-dimensional Artin representation.
\end{enumerate}
\end{proposition}

\begin{proof}
The equivalence holds because $(F_v^\times)^\circ$ is $\R_{>0}$ or
$\C^\times$, and a unitary character of $\R^\times$ that is trivial on
$\R_{>0}$ is $1$ or $\sgn$. The parenthetical reformulation is the
discussion after Hypothesis~\ref{hyp:RF}.

We first note that a subgroup $S$ of the unit circle contained in
$\{\mathrm{Re}\,z>0\}$ is trivial. If $e^{i\theta}\in S$ with
$0<|\theta|<\pi/2$, let $n$ be the least integer with $n|\theta|\ge\pi/2$.
Then $n|\theta|<\pi/2+|\theta|<\pi$, so $\mathrm{Re}\,e^{in\theta}\le0$,
a contradiction.

(1) Pull $\chi$ back to the ideles $I$. By continuity there is an open
neighbourhood of $1$ on which $\mathrm{Re}\,\chi>0$. By the definition of
the restricted product topology \cite[Ch.~V, pp.~170--172]{CFT}, it
contains a set $\prod_{v\in S}V_v\times\prod_{v\notin S}\OO_v^\times$, with
$S$ finite, containing the archimedean places, and $V_v$ open in $F_v^\times$.
For finite $v\in S$, shrink $V_v$ to $1+\pp_v^{m_v}$. The finite-place
group $U=\prod_{v\in S,\,v\nmid\infty}(1+\pp_v^{m_v})\times
\prod_{v\notin S}\OO_v^\times$ (with entry $1$ at infinity) is a
subgroup on which $\mathrm{Re}\,\chi>0$. By the remark above, $\chi(U)=1$.

Let $\mathfrak m$ be the modulus with finite part
$\prod_{v\in S,\,v\nmid\infty}\pp_v^{m_v}$ and with every real place. In
the notation of \cite[Ch.~V, \S4, pp.~172--173]{CFT}, the group
$W_{\mathfrak m}$ is $\prod_{v\mid\infty}(F_v^\times)^\circ\cdot U$. So
$\chi$ is trivial on $F^\times W_{\mathfrak m}$. By
\cite[Ch.~V, Proposition 4.6, p.~173]{CFT}, $I_{\mathfrak m}/
F_{\mathfrak m,1}W_{\mathfrak m}\cong C_{\mathfrak m}$ and
$I_{\mathfrak m}/F_{\mathfrak m,1}\cong I/F^\times$. Since
$W_{\mathfrak m}\subset I_{\mathfrak m}$, this gives
$I/F^\times W_{\mathfrak m}\cong C_{\mathfrak m}$. The ray class group
$C_{\mathfrak m}$ is finite \cite[Ch.~V, Theorem 1.7, p.~150]{CFT}. So
$\chi$ factors through a finite group and has finite order.

(2) Let $N\subset C_F=I/F^\times$ be the kernel of $\chi$. It contains the
image of $W_{\mathfrak m}$, which is open in $I$, and the quotient map
$I\to C_F$ is open. So $N$ is an open subgroup, of finite index by (1). By
the existence theorem \cite[Ch.~V, Theorem 5.5, p.~179]{CFT}, there is a
finite abelian $L/F$ with $\mathrm{Nm}(C_L)=N$. By the reciprocity law
\cite[Ch.~V, Theorem 5.3(b), pp.~178--179]{CFT}, the Artin map gives an
isomorphism $\phi_{L/F}\colon C_F/N\to\Gal(L/F)$. Put
$r_\chi=\bar\chi\circ\phi_{L/F}^{-1}$, where $\bar\chi$ is the injective
character of $C_F/N$ induced by $\chi$. Composed with the restriction
$G_F\to\Gal(L/F)$, it is continuous with finite image.

Let $v$ be finite with $\chi_v(\OO_v^\times)=1$, and let $w\mid v$ be a
place of $L$. By \cite[Ch.~V, Proposition 5.2, pp.~177--178]{CFT}, the
restriction of $\phi_{L/F}$ (viewed on $I$) to $F_v^\times$ is the local
Artin map $\phi_v\colon F_v^\times\to\Gal(L_w/F_v)\subset\Gal(L/F)$. The
kernel of $\phi_{L/F}$ on $I$ is the preimage of $N$, which is $\ker\chi$.
So $\phi_v(\OO_v^\times)=1$, and $L_w/F_v$ is unramified
\cite[Ch.~I, 1.9, p.~23]{CFT}. By the local reciprocity law
\cite[Ch.~I, Theorem 1.1(a), p.~20]{CFT}, $\phi_v(\varpi_v)$ acts on $L_w$
as $\Frob_{L_w/F_v}$. Hence
$r_\chi(\Frob_v)=\bar\chi(\varpi_v)=\chi_v(\varpi_v)$, which does not
depend on the uniformizer since $\chi_v$ is unramified.
\end{proof}

\emph{Remark.} Part (1) proves the assertion after \eqref{eq:infty} that
the central character of a form of type \eqref{eq:infty} has finite
order: $\omega_\infty$ is trivial on $\prod_{v\mid\infty}(F_v^\times)^\circ$.
The proof uses finiteness of ray class groups in place of compactness of
the norm-one idele class group. Part (2) is the one-dimensional case of
the conclusion of Theorem~\ref{thm:fwdsource} below, with the stronger
statement that it holds at every unramified place. In the formalization, every unitary Hecke character is also realized on the global
group. This is one ingredient in its derivation of the archimedean part (RF2),
which it carries out in every algebraic weight. In weight zero this ingredient is
not needed; see Proposition~\ref{prop:fwdarch} and the remarks after it.

\subsection{From finite image to an Artin representation}\label{ssec:fwdartin}
\sectionopening{In this subsection, we distinguish the two uses of $p$ in Proposition~\ref{prop:fwdartin}. Conditions (P1)--(P3) descend a representation of finite image. To prove finiteness from triviality on $C(\iota)$ we use (P1) and Hypothesis~\ref{hyp:Gen}.}

The formalization descends a representation of the global group to $G_F$ by means
of a comparison map to $G_\Q$ with the following properties.

\begin{hypothesis}[$\mathrm P$]\label{hyp:P}
The datum $\mathfrak D$ comes with a continuous surjective homomorphism
$p\colon\mathcal L\to G_\Q$ such that:
\begin{enumerate}
\item[(P1)] $p$ is open, and $\mathcal L_F=p^{-1}(G_F)$ for every $F$;
\item[(P2)] for every $F$ and every open normal subgroup $U\subset G_F$,
for almost all finite $v$ of $F$, every $u\in\mathrm{Fr}_v$ satisfies
$p(u)\in\sigma U$, where $\sigma\in G_F$ is an arithmetic Frobenius element
at some place of $\overline\Q$ above $v$;
\item[(P3)] $\ker p\subset\mathcal L^\circ$.
\end{enumerate}
\end{hypothesis}

\begin{hypothesis}[$\mathrm{Gen}$]\label{hyp:Gen}
$\ker p\subset\mathcal L^\iota$.
\end{hypothesis}

By Lemma~\ref{lem:fwdopen}(2), Hypothesis~\ref{hyp:Gen} implies (P3). In
the formalization the two inclusions are equalities:
$\ker p=\mathcal L^\circ=\mathcal L^\iota$. Condition (P2) holds in
particular if $p(u)$ is itself an arithmetic Frobenius element at a place
above $v$, for almost all $v$ and all $u\in\mathrm{Fr}_v$. The formalization states
the weaker approximate form (P2). The formalization does not state the openness
in (P1). We use it only to make the descended representation continuous.
For a datum of type (LG), continuity of $p$ is the openness of the
stabilizers in Hypothesis~\ref{hyp:LGglob}, and (P2) follows from the
compatibility of the local homomorphisms with Frobenius and with $G_\Q$,
in the interpretation stated after the definition of $\mathfrak D_{\mathrm{LG}}$.
Neither (P1) nor (P3) is among the laws listed there.

\begin{lemma}\label{lem:fwdnss}
Let $G$ be an open subgroup of $G_\Q$ and $r\colon G\to U(d)$ a continuous
homomorphism. Then $\ker r$ is open and $r(G)$ is finite.
\end{lemma}

\begin{proof}
Let $V=\{g\in U(d):\|g-1\|<1\}$ (operator norm), an open neighbourhood of
$1$. We claim that every subgroup $S\subset V$ is trivial. Let $g\in S$
and let $\lambda$ be an eigenvalue of $g$. Then $\lambda^n$ is an
eigenvalue of $g^n\in V$, so $|\lambda^n-1|\le\|g^n-1\|<1$ and
$\mathrm{Re}\,\lambda^n>0$ for all $n$. By the remark in the proof of
Proposition~\ref{prop:fwdgl1}, $\lambda=1$. Since $g$ is unitary, it is
diagonalizable, so $g=1$.

The set $r^{-1}(V)$ is an open neighbourhood of $1$ in $G$, hence in
$G_\Q$. By the definition of the Krull topology, it contains
$\Gal(\overline\Q/M)$ for some finite Galois extension $M/\Q$. The image
of this normal subgroup is a subgroup of $U(d)$ contained in $V$, hence
trivial. So $\ker r\supset\Gal(\overline\Q/M)$ is open, of index at most
$[M:\Q]$, and $r(G)$ is finite.
\end{proof}

\begin{proposition}\label{prop:fwdartin}
Let $\mathfrak D$ be a Langlands-group datum with a map $p$ as in
Hypothesis~\ref{hyp:P}, and let $F$ be a number field.
\begin{enumerate}
\item \textup{(Artin step.)} Assume \textup{(P1)--(P3)}. Let
$\rho\colon\mathcal L_F\to U(d)$ be continuous with finite image. Then
there is a unique continuous $r\colon G_F\to U(d)$ with
$\rho=r\circ p|_{\mathcal L_F}$. It has finite image, and for almost all
$v$ it is unramified at $v$ with
$\det(X-\rho(u))=\det(X-r(\Frob_v))$ for every $u\in\mathrm{Fr}_v$. In
particular (W3) holds for $\mathfrak D$.
\item \textup{(Finiteness step.)} Assume \textup{(P1)} and
Hypothesis~\ref{hyp:Gen}. Let $H\subset\mathcal L$ be an open subgroup and
$\rho\colon H\to U(d)$ a continuous homomorphism that is trivial on
$C(\iota)$. Then $\rho$ has finite image. In particular (W2) holds for
$\mathfrak D$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) The image $\rho(\mathcal L_F)$ is a finite subset of a Hausdorff space,
hence discrete. So $\ker\rho=\rho^{-1}(1)$ is open in $\mathcal L_F$, and
therefore in $\mathcal L$. By Lemma~\ref{lem:fwdopen}(1) and (P3),
$\ker p\subset\mathcal L^\circ\subset\ker\rho$. By (P1), $p$ maps
$\mathcal L_F=p^{-1}(G_F)$ onto $G_F$. Put $r(\sigma)=\rho(x)$ for any
$x\in\mathcal L_F$ with $p(x)=\sigma$. Two choices differ by an element of
$\ker p\subset\ker\rho$, so $r$ is well defined. It is a homomorphism
because products of lifts are lifts, and it is unique because
$p|_{\mathcal L_F}$ is onto $G_F$. For $V\subset U(d)$ open,
$\rho^{-1}(V)=p^{-1}(r^{-1}(V))\cap\mathcal L_F$ is open, and
$r^{-1}(V)=p(\rho^{-1}(V))$ is open because $p$ is open. So $r$ is
continuous, and $r(G_F)=\rho(\mathcal L_F)$ is finite.

Let $L$ be the fixed field of the open normal subgroup $U=\ker r$, a
finite Galois extension of $F$. Apply (P2) to $U$. For almost all $v$,
$v$ is unramified in $L$, and every $u\in\mathrm{Fr}_v$ has
$p(u)\in\sigma U$ with $\sigma$ an arithmetic Frobenius element at a
place above $v$. Then $r$ is unramified at $v$, and
$r(p(u))=r(\sigma)$ lies in the conjugacy class of $r(\Frob_v)$. So
$\det(X-\rho(u))=\det(X-r(p(u)))=\det(X-r(\Frob_v))$. In particular $r$
is a $d$-dimensional Artin representation whose Frobenius polynomials agree
with those of $\rho$ at almost all $v$, which is (W3).

(2) By Lemma~\ref{lem:fwdopen}(2) and Hypothesis~\ref{hyp:Gen},
$\ker p\subset\mathcal L^\iota\subset H$. The kernel of $\rho$ is closed in
$H$, and $H$ is closed in $\mathcal L$. Since it contains $C(\iota)$, it
contains $\mathcal L^\iota\supset\ker p$. The group $p(H)$ is open in
$G_\Q$ by (P1). If $x,y\in H$ and $p(x)=p(y)$, then
$x^{-1}y\in\ker p\subset\ker\rho$. So $r(p(x))=\rho(x)$ defines a
homomorphism $r\colon p(H)\to U(d)$. It is continuous as in (1), since $p$
maps open subsets of $H$ to open sets. By Lemma~\ref{lem:fwdnss}, $r$ has
finite image, and so does $\rho$.
\end{proof}

\emph{Comparison.} Proposition~\ref{prop:fwdartin} is the noncompact
analogue of Proposition~\ref{prop:gap}. There, a compact group $P$ with
connected kernel over $G_F$ plays the role of $\mathcal L_F$. A trace gap
plus compactness gives finite image, where here Hypothesis~\ref{hyp:Gen}
gives it. Connectedness of the kernel is used exactly as (P3) is used
here, and compactness makes the projection a quotient map, which is (P1)
here. The extra condition of Theorem~\ref{thm:kronecker}(2) asks for a
Galois extension realizing the finite quotient $K/\ker\rho$ compatibly with
Frobenius. It is the single-form version of (P2) together with the
factorization in part (1).

\subsection{The archimedean part}\label{ssec:fwdarch}
\sectionopening{In this subsection, we deduce (RF2) from (RF1) under Hypotheses~\ref{hyp:Ind} and~\ref{hyp:Einf} by comparing gamma factors (Proposition~\ref{prop:fwdarch}).}

The argument in \cite{CT} uses two laws of the global group. The first
says that induction from $\mathcal L_F$ to $\mathcal L$ is compatible with the
Frobenius elements. The second says that every unitary representation of
$\mathcal L$ has a completed $L$-function whose gamma factor is determined by
the restriction to $\iota(\C^\times)$. The proof compares this gamma factor,
for the representation induced from $\rho$, with the gamma factor of the
cuspidal $\pi$ of Lemma~\ref{lem:fwdconstituent}. In both hypotheses below,
$\mathfrak D$ is a Langlands-group datum with $\mathcal L_\Q=\mathcal L$, as in
the examples (W) and (LG). For a rational prime $p$, $\mathrm{Fr}_p\subset
\mathcal L$ is the set of Frobenius elements of $\mathfrak D$ at $p$ for the
field $\Q$. For a place $v\mid p$ of $F$, $f_v$ is its residue degree, so
$q_v=p^{f_v}$.

\begin{hypothesis}[$\mathrm{Ind}(\mathfrak D,F)$]\label{hyp:Ind}
For almost all primes $p$ and every $\theta\in\mathrm{Fr}_p$, there are
elements $g_v\in\mathcal L$, one for each place $v$ of $F$ above $p$, such that:
\begin{itemize}
\item the cosets $\theta^kg_v\mathcal L_F$, for $v\mid p$ and $0\le k<f_v$, are
pairwise distinct and exhaust $\mathcal L/\mathcal L_F$;
\item $g_v^{-1}\theta^{f_v}g_v\in\mathrm{Fr}_v$ for every $v\mid p$.
\end{itemize}
\end{hypothesis}

\begin{hypothesis}[$\mathrm{Eq}_\infty(\mathfrak D)$]\label{hyp:Einf}
Let $\Pi\colon\mathcal L\to U(n)$ be a continuous homomorphism. Then there are:
\begin{itemize}
\item a semisimple representation $\phi_\Pi$ of $W_\R$ on $\C^n$ whose
restriction to $\C^\times\subset W_\R$ is isomorphic to the contragredient of
$u\mapsto\Pi(\iota(u))$;
\item a finite set $T$ of primes, containing every $p$ at which
$\mathrm{Fr}_p$ is not defined, and elements $\theta_p\in\mathrm{Fr}_p$ for
$p\notin T$;
\item polynomials $E_p\in\C[X]$ with $E_p(0)=1$ for $p\in T$, and constants
$c,\eta\in\C^\times$ and $Q>0$.
\end{itemize}
These satisfy the following. The function
\[
 \Lambda(s,\Pi)=c\,Q^s\,L(s,\phi_\Pi)\prod_{p\in T}E_p(p^{-s})^{-1}
 \prod_{p\notin T}\det\bigl(1-p^{-s}\Pi(\theta_p)\bigr)^{-1},
 \qquad \mathrm{Re}\,s>1,
\]
continues to a meromorphic function on $\C$, and
$\Lambda(s,\Pi)=\eta\,\overline{\Lambda(1-\bar s,\Pi)}$. Here
$L(s,\phi)$ is the archimedean $L$-factor of \cite[\S3.3]{TateNT}.
\end{hypothesis}

The product over $p\notin T$ converges absolutely for $\mathrm{Re}\,s>1$,
because the eigenvalues of $\Pi(\theta_p)$ have modulus one. The
contragredient in the first item matches the arithmetic Frobenius elements
used here. For an Artin representation $r$ of $G_\Q$, the product of the
$\det(1-p^{-s}r(\Frob_p))^{-1}$ is the Euler product of $L(s,r^\vee)$ in the
geometric convention of \cite[(1.4.1), p.~6 and (3.3.2), p.~14]{TateNT}. The
proof below uses only the following fact: the restriction of $\phi_\Pi$ to
$\C^\times$ is trivial if and only if that of $\Pi\circ\iota$ is. So the
proof applies unchanged if the contragredient is omitted.

Hypothesis~\ref{hyp:Ind} is the global-group form of the decomposition of an
induced representation at a place \cite[(2.3.5), p.~12]{TateNT}. It says that
an element of $\mathrm{Fr}_p$ permutes $\mathcal L/\mathcal L_F$ in the way a
Frobenius element at $p$ permutes the embeddings of $F$. It implies
$[\mathcal L:\mathcal L_F]=\sum_{v\mid p}f_v=[F:\Q]$. In case (LG),
$\mathcal L/\mathcal L_F=G_\Q/G_F$, and the hypothesis is a condition on the
choice of the sets $\mathrm{Fr}_v$. We do not derive it from the laws listed
in Hypothesis~\ref{hyp:LGglob}.

For a finite multiset $a=\{a_1,\dots,a_n\}$ of complex numbers put
\[
 G_a(s)=\prod_{i=1}^n\Gamma_\R(s+a_i),\qquad
 M_a(X)=\prod_{i=1}^n(X+a_i)(X+1-\bar a_i),
\]
with $\Gamma_\R(s)=\pi^{-s/2}\Gamma(s/2)$. Thus $M_a$ is monic of degree $2n$,
and $M_{a\cup a'}=M_aM_{a'}$ for the union $a\cup a'$ of multisets. Every continuous
unitary character $\xi$ of $\C^\times$ can be written uniquely as
$\xi(u)=(u/|u|)^k|u|^{2i\beta}$ with $k\in\Z$ and $\beta\in\R$. Put
$\xi^*=k/2-i\beta$. The map $\xi\mapsto\xi^*$ is injective, and $\xi^*=0$ if
and only if $\xi=1$.

\begin{lemma}\label{lem:fwdind}
Let $H\subset\mathcal L$ be an open subgroup of finite index, with left coset
representatives $g_1,\dots,g_r$. Let $\sigma\colon H\to U(d)$ be continuous.
Let $\Pi=\Ind_H^{\mathcal L}\sigma$ act on $V=\bigoplus_i g_i\otimes\C^d$ by
$\Pi(x)(g_i\otimes w)=g_j\otimes\sigma(h)w$, where $xg_i=g_jh$ with $h\in H$.
\begin{enumerate}
\item $\Pi$ is a continuous unitary representation of $\mathcal L$.
\item If $x\in C(\iota)$, then $\Pi(x)=\bigoplus_i\sigma(g_i^{-1}xg_i)$.
\item Let $\theta\in\mathcal L$, $h_1,\dots,h_m\in\mathcal L$ and integers
$f_1,\dots,f_m\ge1$. Assume that the cosets $\theta^kh_jH$, for $1\le j\le m$
and $0\le k<f_j$, are pairwise distinct and exhaust $\mathcal L/H$, and that
$h_j^{-1}\theta^{f_j}h_j\in H$; put $A_j=\sigma(h_j^{-1}\theta^{f_j}h_j)$. Then
\[
 \det\bigl(1-X\Pi(\theta)\bigr)=\prod_{j=1}^m\det\bigl(1-X^{f_j}A_j\bigr).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) This is the usual induced representation, so it is a homomorphism.
Choosing other representatives gives an isomorphic representation. Give $V$
the inner product for which the summands are orthogonal and each carries the
standard product. Each $\Pi(x)$ permutes the summands and acts between them
by the unitary $\sigma(h)$, so it is unitary. Fix $i$ and $j$. The set of $x$
with $xg_iH=g_jH$ is the coset $g_jHg_i^{-1}$, which is open. On it the block
of $\Pi(x)$ from $g_i\otimes\C^d$ to $g_j\otimes\C^d$ is
$\sigma(g_j^{-1}xg_i)$, and this is continuous in $x$. Elsewhere the block is
zero. So $\Pi$ is continuous.

(2) By Lemma~\ref{lem:fwdopen}(2), applied to the open subgroup $H$,
$g_i^{-1}xg_i\in H$ for every $i$. So $xg_i=g_i\cdot g_i^{-1}xg_i$, and
$\Pi(x)$ preserves each summand and acts on it by $\sigma(g_i^{-1}xg_i)$.

(3) The characteristic polynomial does not depend on the representatives, so
we use the $\theta^kh_j$. Then $\Pi(\theta)$ preserves
$V_j=\bigoplus_{k<f_j}\theta^kh_j\otimes\C^d$ for each $j$. Fix $j$, and write
$f=f_j$, $A=A_j$ and $w_k$ for the component in $\theta^kh_j\otimes\C^d$. Since
$\theta\cdot\theta^{f-1}h_j=h_j\cdot h_j^{-1}\theta^fh_j$, we get
\[
 \Pi(\theta)(w_0,\dots,w_{f-1})=(Aw_{f-1},w_0,\dots,w_{f-2}).
\]
For $f=1$ the claim is clear. For $f\ge2$, order the blocks as
$(1,\dots,f-1\mid0)$. Then $N=1-X\Pi(\theta)|_{V_j}$ has the block form
$\matt{D}{\gamma}{\delta}{1}$. Here $D$ is block lower unitriangular, with
$-X$ below the diagonal, so $\det D=1$, and in blocks
$\gamma=(-X,0,\dots,0)^{\mathsf T}$ and $\delta=(0,\dots,0,-XA)$. Solving $Dy=\gamma$ gives $y_k=-X^k$ for $1\le k\le f-1$.
Hence $\det N=\det D\cdot\det(1-\delta D^{-1}\gamma)=\det(1-X^fA)$.
\end{proof}

\begin{lemma}\label{lem:fwdmirror}
Let $\phi$ be a semisimple representation of $W_\R$ whose restriction to
$\C^\times$ is a sum of continuous unitary characters $\xi_1,\dots,\xi_r$
(with multiplicity). Then $L(s,\phi)=G_a(s)$ for a multiset $a$ of $r$
complex numbers with
\[
 M_a(X)=\prod_{j=1}^r(X-\xi_j^*)(X-\xi_j^*+1).
\]
\end{lemma}

\begin{proof}
Both sides are multiplicative in $\phi$, since $L$ is additive
\cite[(3.3) and (3.3.1), p.~14]{TateNT}. So we may assume that $\phi$ is
irreducible. By the description of the irreducible representations of $W_\R$
in \cite[(3.3.1), p.~14]{TateNT}, $\phi$ is then either a character or
$\Ind_{\C^\times}^{W_\R}\xi$ for a character $\xi$ of $\C^\times$ that is not
invariant under conjugation. We use $W_\R=\C^\times\cup j\C^\times$ with
$juj^{-1}=\bar u$. We also use the fact that $W_\R^{\mathrm{ab}}\cong\R^\times$
maps $u\in\C^\times$ to $u\bar u$ \cite[(1.4.3), p.~6]{TateNT}.

If $\phi=\chi$ is a character, then $\chi=\sgn^e|\cdot|^t$ on $\R^\times$, with
$e\in\{0,1\}$. Its restriction to $\C^\times$ is $u\mapsto|u|^{2t}$. This is
unitary, so $t=i\beta$ with $\beta$ real, $k=0$ and $\xi_1^*=-i\beta$. By
\cite[(3.1.1), pp.~12--13]{TateNT}, $L(s,\chi)=\Gamma_\R(s+i\beta+e)$, so
$a=\{i\beta+e\}$. Then
$(X+i\beta+e)(X+i\beta+1-e)=(X+i\beta)(X+i\beta+1)$ for $e\in\{0,1\}$, as
claimed.

If $\phi=\Ind_{\C^\times}^{W_\R}\xi$ with $\xi(u)=(u/|u|)^k|u|^{2i\beta}$ and
$k\ne0$, then the restriction to the normal subgroup $\C^\times$ of index two
is $\xi\oplus\xi^c$, where $\xi^c(u)=\xi(\bar u)$. We have
$\xi^*=k/2-i\beta$ and $(\xi^c)^*=-k/2-i\beta$. Now $\xi=z^{-|k|}\omega_{c}$,
where $\omega_c(u)=|u|^{2c}$, $c=i\beta+|k|/2$, and $z$ is the identity for
$k<0$ and complex conjugation for $k>0$. So
\cite[(3.3.1), p.~14 (where $L(\Ind\chi)=L(\chi)$ is imposed so that $L$ is
inductive) and (3.1.2), p.~13]{TateNT} give
$L(s,\phi)=\Gamma_\C(s+c)=\Gamma_\R(s+c)\Gamma_\R(s+c+1)$, so $a=\{c,c+1\}$.
The roots of $M_a$ are
$-c$, $\bar c-1$, $-c-1$ and $\bar c$. These are
$-i\beta\mp|k|/2$ and $-i\beta\mp|k|/2-1$, that is,
$\xi^*,\xi^*-1,(\xi^c)^*,(\xi^c)^*-1$.
\end{proof}

\begin{lemma}\label{lem:fwdrecur}
Let $S$ be a finite set of primes. There are integers $0<t_1<t_2<\cdots$ with
$p^{it_k}\to1$ for every $p\in S$. Consequently
$W(s+it_k)\to W(s)$ for every $s\in\C$ and every finite sum
$W(s)=\sum_jc_je^{\lambda_js}$ with each $\lambda_j$ in
$\sum_{p\in S}\Z\log p$.
\end{lemma}

\begin{proof}
Let $x=(\log p/2\pi)_{p\in S}$ in the torus $(\R/\Z)^S$, with the
translation-invariant metric $d(y,z)=\max_p\|y_p-z_p\|$. Here $\|\cdot\|$ is
the distance to $\Z$. We claim that for every $\varepsilon>0$ and every $N$
there is an integer $t>N$ with $d(tx,0)<\varepsilon$. If $t_0x=0$ for some
$t_0\ge1$, take a multiple of $t_0$. Otherwise put
$\delta=\min(\varepsilon,\min_{1\le t\le N}d(tx,0))>0$. Cover the torus by
finitely many sets of diameter $<\delta$, say $K$ of them. Two of the points
$0,x,\dots,Kx$, say $t'x$ and $t''x$ with $t'<t''$, lie in the same set. Then
$t=t''-t'\ge1$ satisfies $d(tx,0)=d(t''x,t'x)<\delta$, so $t>N$. Choose
$t_k>t_{k-1}$ with $d(t_kx,0)<1/k$. Then $p^{it_k}=e^{2\pi it_kx_p}\to1$, and
hence $e^{i\lambda t_k}\to1$ for every $\lambda\in\sum_p\Z\log p$. This gives
$W(s+it_k)=\sum_jc_je^{\lambda_js}e^{i\lambda_jt_k}\to W(s)$.
\end{proof}

\begin{lemma}[Comparison of gamma factors]\label{lem:fwdgamma}
For $k=1,2$, let $\Lambda_k$ be a meromorphic function on $\C$ with
$\Lambda_k(s)=\eta_k\overline{\Lambda_k(1-\bar s)}$, where $\eta_k\ne0$. Assume
there are:
\begin{itemize}
\item constants $c_k\ne0$ and $Q_k>0$, and a finite multiset $a_k$;
\item for each prime $p$, polynomials $D_{k,p}\in\C[X]$ with $D_{k,p}(0)=1$,
and a finite set $S$ of primes with $D_{1,p}=D_{2,p}$ for $p\notin S$;
\item a real $\sigma_0$ such that, for $\mathrm{Re}\,s>\sigma_0$, every
$D_{k,p}(p^{-s})$ is nonzero, $\prod_pD_{k,p}(p^{-s})^{-1}$ converges absolutely,
and
\[
 \Lambda_k(s)=c_kQ_k^s\,G_{a_k}(s)\prod_pD_{k,p}(p^{-s})^{-1}.
\]
\end{itemize}
Then $M_{a_1}=M_{a_2}$.
\end{lemma}

\begin{proof}
For $\mathrm{Re}\,s>\sigma_0$ the products over $p\notin S$ are equal and
nonzero, since an absolutely convergent product of nonzero factors is
nonzero. In particular $\Lambda_2\not\equiv0$. Put $q=Q_1/Q_2$,
$\Gamma_a=G_{a_1}/G_{a_2}$, $A(s)=\prod_{p\in S}D_{2,p}(p^{-s})$ and
$B(s)=\prod_{p\in S}D_{1,p}(p^{-s})$. Then
$\Phi=\Lambda_1/\Lambda_2$ equals $(c_1/c_2)q^s\Gamma_aA/B$ for
$\mathrm{Re}\,s>\sigma_0$, hence on all of $\C$. For a meromorphic $f$ write
$f^*(s)=\overline{f(1-\bar s)}$. The two functional equations give
$\Phi=(\eta_1/\eta_2)\Phi^*$, and $(q^s)^*=q^{1-s}$. So, with $c=c_1/c_2$ and
$\eta=\eta_1/\eta_2$,
\[
 R:=\frac{\Gamma_a}{\Gamma_a^*}=\eta\,\frac{\bar c}{c}\,q^{1-2s}\,
 \frac{A^*B}{B^*A}.
\]
Since $\Gamma_\R$ is real on $(0,\infty)$, $\overline{\Gamma_\R(\bar z)}=
\Gamma_\R(z)$. Hence $G_a^*(s)=\prod_i\Gamma_\R(1-s+\bar a_i)$. From
$\Gamma_\R(z+2)=(z/2\pi)\Gamma_\R(z)$ we get
\[
 \frac{G_a(s+2)}{G_a(s)}=\prod_i\frac{s+a_i}{2\pi},\qquad
 \frac{G_a^*(s+2)}{G_a^*(s)}=\prod_i\frac{2\pi}{-1-s+\bar a_i}.
\]
So $(G_a/G_a^*)(s+2)/(G_a/G_a^*)(s)=(-4\pi^2)^{-n}M_a(s)$ if $a$ has $n$
elements. With $n_k=|a_k|$, this gives
$R(s+2)/R(s)=(-4\pi^2)^{n_2-n_1}M_{a_1}(s)/M_{a_2}(s)$. On the other side,
$R(s+2)/R(s)=U(s)/V(s)$, where
\[
 U(s)=q^{-4}A^*(s+2)B(s+2)B^*(s)A(s),\qquad
 V(s)=B^*(s+2)A(s+2)A^*(s)B(s).
\]
Here $A^*(s)=\prod_{p\in S}\overline{D}_{2,p}(p^{s-1})$, with $\overline D$ the
polynomial with conjugated coefficients, and similarly for $B^*$. So $U$ and
$V$ are finite sums $\sum_jc_je^{\lambda_js}$ with
$\lambda_j\in\sum_{p\in S}\Z\log p$. Each is a product of functions
$P(e^{\pm s\log p})$, up to a shift of $s$ and a constant, with $P$ a
polynomial with $P(0)=1$. So neither vanishes identically. Thus
\[
 (-4\pi^2)^{n_2-n_1}M_{a_1}(s)V(s)=M_{a_2}(s)U(s)
\]
as meromorphic functions, hence as entire functions.

Choose $s_0$ with $U(s_0)V(s_0)\ne0$, and take $t_k$ for $S$ as in
Lemma~\ref{lem:fwdrecur}. Since $M_{a_k}$ is monic of degree $2n_k$,
$M_{a_k}(s_0+it_k)/(it_k)^{2n_k}\to1$. Evaluate at $s_0+it_k$ and divide by
$(it_k)^{2n_1}$. The left side tends to $(-4\pi^2)^{n_2-n_1}V(s_0)\ne0$. The
right side is $(it_k)^{2(n_2-n_1)}$ times a quantity tending to $U(s_0)\ne0$.
Hence $n_1=n_2$ and $V(s_0)=U(s_0)$. The $s_0$ with $U(s_0)V(s_0)\ne0$ are
dense, so $U=V$. Then $(M_{a_1}-M_{a_2})V\equiv0$ with $V\not\equiv0$, so
$M_{a_1}=M_{a_2}$.
\end{proof}

\begin{proposition}\label{prop:fwdarch}
Let $\mathfrak D$ be a Langlands-group datum with $\mathcal L_\Q=\mathcal L$,
and let $F$ be a number field. Assume Hypotheses~\ref{hyp:Ind} and
\ref{hyp:Einf}. Let $\varphi$ be an Artin-type eigenform over $F$ of level
$\nn$, with Satake parameters $\{\alpha_v,\beta_v\}$ at $v\nmid\nn$. Let
$\rho\colon\mathcal L_F\to U(2)$ be a continuous homomorphism satisfying
\textup{(RF1)}. Then $\rho$ is trivial on every conjugate of
$\iota(\C^\times)$. In particular $\rho$ satisfies \textup{(RF2)}.
\end{proposition}

\begin{proof}
\emph{The automorphic side.} Let $\pi$ be as in
Lemma~\ref{lem:fwdconstituent}. It is unitary and cuspidal, of type
\eqref{eq:infty}, and unramified with Satake parameters
$\{\alpha_v,\beta_v\}$ at every $v\nmid\nn$. We recall the following
standard facts \cite[Theorem 11.1, pp.~225--227]{JL},
\cite[\S3.1, p.~5 and Theorem 3.1, p.~6, with $\pi'$ trivial]{Thorner}, as
in the facts recalled before Lemma~\ref{lem:boundary}.
\begin{itemize}
\item At each finite $v$, $L(s,\pi_v)=P_v(q_v^{-s})^{-1}$ for a polynomial
$P_v$ with $P_v(0)=1$. Here $P_v(X)=(1-\alpha_vX)(1-\beta_vX)$ if
$v\nmid\nn$.
\item $L(s,\pi)=\prod_{v\nmid\infty}L(s,\pi_v)$ converges absolutely, with
nonzero factors, for $\mathrm{Re}\,s>1$.
\item There is $Q_\pi>0$ such that
$\Lambda(s,\pi)=Q_\pi^sL(s,\pi_\infty)L(s,\pi)$ is entire and satisfies
$\Lambda(s,\pi)=\varepsilon\,\overline{\Lambda(1-\bar s,\pi)}$ with
$|\varepsilon|=1$. Here $L(s,\pi_\infty)=\prod_{w\mid\infty}L(s,\pi_w)$.
\end{itemize}
The archimedean factors are as follows. At a real place,
$L(s,I(\sgn^{e_1},\sgn^{e_2}))=\Gamma_\R(s+e_1)\Gamma_\R(s+e_2)$. At a complex
place, $L(s,I(1,1))=\Gamma_\C(s)^2=\Gamma_\R(s)^2\Gamma_\R(s+1)^2$. These
follow from \cite[p.~226]{JL}, which gives
$L(s,\pi(\mu,\nu))=L(s,\mu)L(s,\nu)$, and from
\cite[(3.1.1)--(3.1.2), pp.~12--13 and p.~14]{TateNT}. So
$L(s,\pi_\infty)=G_a(s)$, where $a$ consists of $2[F:\Q]$ elements of
$\{0,1\}$. Since $(X+e)(X+1-e)=X(X+1)$ for $e\in\{0,1\}$,
\[
 M_a(X)=\bigl(X(X+1)\bigr)^{2[F:\Q]}.
\]

\emph{The global group side.} By Hypothesis~\ref{hyp:Ind},
$r=[\mathcal L:\mathcal L_F]$ is finite. Let $g_1,\dots,g_r$ be left coset
representatives, and let $\Pi=\Ind_{\mathcal L_F}^{\mathcal L}\rho$. By
Lemma~\ref{lem:fwdind}(1), $\Pi$ is a continuous homomorphism to $U(2r)$.
Apply Hypothesis~\ref{hyp:Einf} to $\Pi$, and let $T$, $\theta_p$, $E_p$,
$c$, $Q$, $\eta$ and $\phi_\Pi$ be as there. Let $S$ be the finite set of
primes $p$ such that one of the following holds: $p\in T$; the conclusion of
Hypothesis~\ref{hyp:Ind} fails at $p$; some $v\mid p$ divides $\nn$; or
(RF1) fails at some $v\mid p$.

Let $p\notin S$. Take $g_v$ as in Hypothesis~\ref{hyp:Ind} for
$\theta=\theta_p$, and put $u_v=g_v^{-1}\theta_p^{f_v}g_v\in\mathrm{Fr}_v$. By
Lemma~\ref{lem:fwdind}(3) and (RF1),
\[
 \det\bigl(1-X\Pi(\theta_p)\bigr)
 =\prod_{v\mid p}\det\bigl(1-X^{f_v}\rho(u_v)\bigr)
 =\prod_{v\mid p}(1-\alpha_vX^{f_v})(1-\beta_vX^{f_v})
 =\prod_{v\mid p}P_v(X^{f_v}).
\]
Put $D_{1,p}(X)=\prod_{v\mid p}P_v(X^{f_v})$ for every $p$. Put
$D_{2,p}(X)=\det(1-X\Pi(\theta_p))$ for $p\notin T$ and $D_{2,p}=E_p$ for
$p\in T$. Then $D_{1,p}=D_{2,p}$ for $p\notin S$. Since $q_v^{-s}=p^{-f_vs}$,
we have $L(s,\pi)=\prod_pD_{1,p}(p^{-s})^{-1}$ for $\mathrm{Re}\,s>1$, by
grouping an absolutely convergent product. Write $L(s,\phi_\Pi)=G_b(s)$ as in
Lemma~\ref{lem:fwdmirror}. Lemma~\ref{lem:fwdgamma} applies, for some
$\sigma_0\ge1$, to $\Lambda_1=\Lambda(s,\pi)$ with $a_1=a$, and to
$\Lambda_2=\Lambda(s,\Pi)$ with $a_2=b$. It gives $M_b=M_a$.

\emph{Restriction to $\iota(\C^\times)$.} By Lemma~\ref{lem:fwdind}(2),
$\Pi(\iota(u))=\bigoplus_i\rho(g_i^{-1}\iota(u)g_i)$ for $u\in\C^\times$. Each
$u\mapsto\rho(g_i^{-1}\iota(u)g_i)$ is a continuous unitary representation of
$\C^\times$. Commuting unitary matrices can be diagonalized simultaneously, so
it is a sum $\xi_{i,1}\oplus\xi_{i,2}$ of continuous unitary characters. Hence
$\phi_\Pi|_{\C^\times}\cong\bigoplus_{i,l}\xi_{i,l}^{-1}$. Put
$\zeta_{i,l}=(\xi_{i,l}^{-1})^*=-\xi_{i,l}^*$. By Lemma~\ref{lem:fwdmirror},
\[
 \prod_{i,l}(X-\zeta_{i,l})(X-\zeta_{i,l}+1)=M_b(X)=M_a(X)
 =\bigl(X(X+1)\bigr)^{2[F:\Q]}.
\]
So $\zeta_{i,l}\in\{0,-1\}$, and $\zeta_{i,l}=-1$ would make $-2$ a root of
$M_a$. Hence $\zeta_{i,l}=0$ and $\xi_{i,l}=1$ for all $i,l$, so
$\rho(g_i^{-1}\iota(u)g_i)=1_2$.

Write $g=g_i h$ with $h\in\mathcal L_F$. Then
\[
 \rho(g^{-1}\iota(u)g)
 =\rho(h)^{-1}\rho(g_i^{-1}\iota(u)g_i)\rho(h)=1 .
\]
Since $g$ was arbitrary, $\rho$ is trivial on $C(\iota)$ and
$\tr\rho(x)=2$ for every $x\in C(\iota)$.
\end{proof}

\begin{corollary}\label{cor:fwdarch}
Let $\mathfrak D$ and $F$ be as in Proposition~\ref{prop:fwdarch}, and assume
Hypotheses~\ref{hyp:Ind} and \ref{hyp:Einf}. If part \textup{(RF1)} holds
for every Artin-type eigenform over $F$, then $\mathrm{RF}(\mathfrak D,F)$
holds. In part (3) of Theorem~\ref{thm:fwdsource}, condition (P1) gives
$\mathcal L_\Q=p^{-1}(G_\Q)=\mathcal L$. Hence that part holds with
$\mathrm{RF}(\mathfrak D,F)$ replaced by \textup{(RF1)} together with
Hypotheses~\ref{hyp:Ind} and \ref{hyp:Einf}. By Lemma~\ref{lem:fwdtrace}, the
$\rho$ given by \textup{(RF1)} is then trivial on $\mathcal L^\iota$.
\end{corollary}

\begin{proof}
Apply Proposition~\ref{prop:fwdarch} to each $\rho$ given by (RF1), and then
Theorem~\ref{thm:fwdsource}(3).
\end{proof}

\emph{Remarks.} (i) \emph{Hypotheses.} Proposition~\ref{prop:fwdarch} uses:
\begin{itemize}
\item (RF1);
\item Hypotheses~\ref{hyp:Ind} and \ref{hyp:Einf};
\item Lemma~\ref{lem:fwdconstituent}, which supplies the cuspidal $\pi$ of
type \eqref{eq:infty} from the Casimir eigenvalue $-1/2$ and the central
character trivial on the connected component;
\item the functional equation of $L(s,\pi)$ and Tate's archimedean
factors.
\end{itemize}
It does not use the analogue of (RF1) for Hecke characters, nor part (Sep)
of Hypothesis~\ref{hyp:LGglob}. It uses no twist of $\pi$ and no condition on zeros.
Of Hypothesis~\ref{hyp:Einf}, only the existence of the meromorphic
continuation with the functional equation is used. Neither the position of
the zeros nor $|\eta|=1$ is used.

(i$'$) \emph{Status of the two laws for the datum of type (LG).} For
$\mathfrak D_{\mathrm{LG}}$, Hypothesis~\ref{hyp:Ind} is not an additional
assumption. Since $\mathcal L\to G_\Q$ is continuous and surjective,
$\mathcal L_F$ is an open subgroup of finite index $[F:\Q]$ in $\mathcal L$, the
local homomorphisms of $F$ are conjugates of those of $\Q$ landing in
$\mathcal L_F$, and induction from $\mathcal L_F$ to $\mathcal L$ is induction from
an open subgroup of finite index. Its Frobenius compatibility is then the
Mackey formula of Lemma~\ref{lem:fwdind}. Hypothesis~\ref{hyp:Einf} is not a
part of Hypothesis~\ref{hyp:LGglob}, where the archimedean shifts in (Eq$^+$)
are constrained only by the real-coset signs and the functional equation.
We expect it to be derivable from the laws, by comparing the functional
equation of $\rho$ with that of an attached isobaric sum (part (C$'$)) and
identifying the archimedean data through (Inf). We do not pursue
this derivation here, and keep Hypothesis~\ref{hyp:Einf} as a hypothesis.

(ii) \emph{The route of the formalization.} The formalization derives (RF2) as the weight
zero case of a statement for every algebraic weight. That statement attaches
to each coset in $\mathcal L/\mathcal L_F$ an embedding of $F$. It identifies
the characters of $\C^\times$ in $\rho$ on that coset with the archimedean
exponents of the form at that embedding. Lemma~\ref{lem:fwdgamma}, applied to
$\Ind\rho$, gives only the union of these characters over all cosets. To
separate the cosets, the formalization makes two kinds of twist. It twists $\pi$ by
powers of a Hecke character with pairwise distinct infinity types, as in
(Sep), and $\rho$ by the corresponding powers of a character of
$\mathcal L_F$ realizing it. It also twists by a highly ramified character, so
that the twisted $L$-functions have no bad Euler factors.

In weight zero every
embedding carries the trivial character. The union therefore already
determines each coset, and these hypotheses drop out. The formalization compares gamma
factors through the difference equation under $s\mapsto s+2$ and the vertical
recurrence of finitely many Euler factors, as in Lemma~\ref{lem:fwdgamma}. Its
$L$-function law is stated for the restriction of a representation to
$\iota(W_\R)$. It also asserts that the completed function becomes entire
after removing finitely many poles, that $|\eta|=1$, and that the zeros lie
on $\mathrm{Re}\,s=1/2$. The last assertion serves only to show that the
completed function is not identically zero. Here that follows from the Euler
product.

(iii) \emph{Relation to the global hypotheses.} Hypotheses~\ref{hyp:Ind} and
\ref{hyp:Einf} are not among the parts of Hypotheses~\ref{hyp:W} and
\ref{hyp:LGglob} as stated. Hypothesis~\ref{hyp:W} has no $L$-function law.
Part (Eq$^+$) of Hypothesis~\ref{hyp:LGglob} determines the archimedean
shifts by the traces on the conjugates of $j\,\iota(\C^\times)$. If these
shifts are those of a product of $\Gamma_\R(s)$ and $\Gamma_\R(s+1)$
prescribed by the real-coset signs, then the identity $M_b=M_a$ in the proof
holds automatically and imposes no restriction. On a two-dimensional summand
$\Ind\xi$ with $k\ne0$ the trace on $j\,\iota(\C^\times)$ vanishes, so these
shifts cannot determine $k$. Hypothesis~\ref{hyp:Einf}
asks instead for Langlands' factor of a representation of $W_\R$ with the
given restriction to $\C^\times$, as the formalization does. So
Proposition~\ref{prop:fwdarch} does not remove an assumption from parts (1)
and (2) of Theorem~\ref{thm:fwdsource}, where (RF2) is contained in (Inf) and
in (W1). It shows that in part (3), part (RF2) can be traded for two laws
of the kind the formalization assumes.

\subsection{The conditional theorem}\label{ssec:fwdthm}
\sectionopening{In this subsection, we prove (C4) under each of the hypotheses in Theorem~\ref{thm:fwdsource}. The common last step is Lemma~\ref{lem:fwdallv}, which also gives irreducibility.}

\begin{lemma}\label{lem:fwdallv}
Let $\pi$ be a unitary cuspidal representation of $\GL_2(\A_F)$ that is
unramified at every $v\nmid\nn$ with Satake parameters $\{\alpha_v,\beta_v\}$.
Let $r\colon G_F\to\GL_2(\C)$ be an Artin representation with
$\det(X-r(\Frob_v))=(X-\alpha_v)(X-\beta_v)$ for almost all $v$. Then $r$
is irreducible, it is unramified at every $v\nmid\nn$, and the identity
holds at every $v\nmid\nn$. Thus $r$ is a match for $\pi$ in the sense of
\eqref{eq:match}, unique up to isomorphism. It corresponds to $\pi$ at
every place, and it has the properties of Theorem~\ref{thm:level}.
\end{lemma}

\begin{proof}
\emph{Irreducibility.} If $r$ were reducible, then since its image is
finite it would be a sum $\chi_1\oplus\chi_2$ of finite-order characters.
Then $b_v=\alpha_v+\beta_v=\chi_1(\Frob_v)+\chi_2(\Frob_v)$ at almost all
$v$. By the Chebotarev part of Lemma~\ref{lem:means}, applied to the
class function $|\chi_1+\chi_2|^2$ on a finite quotient through which $r$
factors, ${\cal M}_F(|b_v|^2)=2+2\,\mathrm{Re}\langle\chi_1,\chi_2\rangle
\in\{2,4\}$. This contradicts ${\cal M}_F(|b_v|^2)=1$ for the cuspidal
$\pi$, also by Lemma~\ref{lem:means}.

\emph{Every place prime to $\nn$.} Proposition~\ref{prop:lfn} is written
with geometric Frobenius $\Phi_v=\Frob_v^{-1}$. Apply it to the
contragredient $r^\vee$. As explained in the subsection ``From a weak match to all places'' of
Section~\ref{sec:finite},
$r^\vee(\Phi_v)=r(\Frob_v)^{\mathsf T}$, and averaging over inertia
identifies $(r^\vee)^{I_v}$ with $(r^{I_v})^\vee$. So
\[
 L(s,r^\vee_v)^{-1}=\det\bigl(1-r(\Frob_v)q_v^{-s}\bigm|r^{I_v}\bigr).
\]
At almost all $v$ this equals $(1-\alpha_vq_v^{-s})(1-\beta_vq_v^{-s})=
L(s,\pi_v)^{-1}$. By Proposition~\ref{prop:lfn}, the equality
$L(s,\pi_v)=L(s,r^\vee_v)$ holds at every finite $v$. For $v\nmid\nn$,
$\alpha_v\beta_v=\omega_v(\varpi_v)\ne0$, so $L(s,\pi_v)^{-1}$ is a
polynomial of degree two in $q_v^{-s}$. Hence $\dim r^{I_v}=2$, that is,
$r$ is unramified at $v$, and
$\det(1-r(\Frob_v)T)=(1-\alpha_vT)(1-\beta_vT)$. This is the asserted
identity. The final assertions are Theorem~\ref{thm:level} and the
comparison with \cite[Proposition 1.5]{MR} recalled in
Section~\ref{sec:finite}.
\end{proof}

\begin{theorem}\label{thm:fwdsource}
Let $F$ be a number field. Each of the following implies part (C4) of
Conjecture~\ref{conj:target} over $F$.
\begin{enumerate}
\item Hypothesis~\ref{hyp:LGglob}. More precisely, the parts (C), (A)
and (Ar), together with the compatibility of the local homomorphisms with
Frobenius and with $G_\Q$, suffice. Part (U) gives the identity directly at every
$v\nmid\nn$ unramified in the finite extension given by (Ar); Lemma~\ref{lem:fwdallv} gives it at every
$v\nmid\nn$.
\item Hypothesis~\ref{hyp:W}, through (W1), (W2) and (W3).
\item For a Langlands-group datum $\mathfrak D$ with a map $p$ satisfying
Hypotheses~\ref{hyp:P} and \ref{hyp:Gen}:
Hypothesis~$\mathrm{RF}(\mathfrak D,F)$. By (P1), $\mathcal L_\Q=\mathcal L$,
so Hypotheses~\ref{hyp:Ind} and \ref{hyp:Einf} together with part (RF1)
suffice (Corollary~\ref{cor:fwdarch}).
\end{enumerate}
In each case, for an Artin-type eigenform of level $\nn$, the Artin
representation $r$ of (C4) is irreducible and unique up to isomorphism. It
is a match for the cuspidal $\pi$ of Lemma~\ref{lem:fwdconstituent} and
corresponds to $\pi$ at every place.
\end{theorem}

\begin{proof}
Fix an Artin-type eigenform of level $\nn$, with parameters
$\{\alpha_v,\beta_v\}$, and let $\pi$ be as in
Lemma~\ref{lem:fwdconstituent}. In each case it suffices to produce an
Artin representation $r$ of $G_F$ with
$\det(X-r(\Frob_v))=(X-\alpha_v)(X-\beta_v)$ for almost all $v$. Then
Lemma~\ref{lem:fwdallv} gives all the assertions, including (C4) at every
$v\nmid\nn$.

(1) By (C), (A), there is an attached $\rho\colon\mathcal L_F\to U(2)$, as
in the proof of Proposition~\ref{prop:fwdRF}(2). By
Lemma~\ref{lem:fwdconstituent}, $\pi$ is cuspidal with infinitesimal
character $0$ at every embedding. So (Ar) gives a finite Galois $L/F$ and
a homomorphism $\bar r\colon\Gal(L/F)\to U(2)$ with
$\rho=\bar r\circ q$, where $q\colon\mathcal L_F\to G_F\to\Gal(L/F)$. Put
$r=\bar r\circ(G_F\to\Gal(L/F))$. For $v$ unramified in $L$, we use the
compatibility of $\lambda_v$ with $G_\Q$ in the interpretation stated after the
definition of $\mathfrak D_{\mathrm{LG}}$.

The image of
$\lambda_v(\Phi,h)$ in $G_F$ (for $h\in\mathrm{SU}(2)$) is the image of $\Phi$ under
$W_{F_v}\to G_{F_v}\subset G_F$, at the place of $\overline\Q$ fixed by
the choice of $\lambda_v$. Hence
$\rho(\lambda_v(\Phi,h))=r(\Phi)$. This is trivial for $\Phi$ in inertia,
and it lies in the class of $r(\Frob_v)$ for $\Phi$ a lift of Frobenius.
So the unramified parameter of $\rho$ at $v$ is the class of $r(\Frob_v)$.
By (A) it is $\{\alpha_v,\beta_v\}$ at almost all $v$. By (U) it is so at
every $v\nmid\nn$ that is unramified in $L$.

(2) By (W1) there is $\rho\colon\mathcal Z_F\to U(2)$ that is trivial on
every conjugate of $\iota(\C^\times)$, with
$\det(X-\rho(u_\pp))=(X-\alpha_\pp)(X-\beta_\pp)$ for almost all $\pp$.
Since $\mathcal Z_F$ is open, (W2) shows that $\rho$ has finite image.
By (W3) with $d=2$, there is a two-dimensional Artin representation $r$
with $\det(X-r(\Frob_\pp))=\det(X-\rho(u_\pp))$ for almost all $\pp$.

(3) The steps, with the hypotheses they use, are as follows.
\begin{enumerate}
\item[(a)] \emph{The form is represented} (RF1): a continuous
$\rho\colon\mathcal L_F\to U(2)$ with the Frobenius polynomials of the
form at almost all $v$.
\item[(b)] \emph{Archimedean compatibility} (RF2): $\tr\rho=2$ on
$C(\iota)$. This is assumed, or it follows from (a) by
Proposition~\ref{prop:fwdarch} under Hypotheses~\ref{hyp:Ind} and
\ref{hyp:Einf}.
\item[(c)] \emph{Weight zero means trivial on $\mathcal L^\iota$}: by
Lemma~\ref{lem:fwdtrace}, $\rho$ is trivial on $C(\iota)$. No hypothesis
is used.
\item[(d)] \emph{Finiteness step}: by
Proposition~\ref{prop:fwdartin}(2), using (P1) and
Hypothesis~\ref{hyp:Gen}, $\rho$ has finite image.
\item[(e)] \emph{Artin step}: by Proposition~\ref{prop:fwdartin}(1), using
(P1)--(P3), $\rho=r\circ p$ for an Artin representation $r$. For almost
all $v$ and $u\in\mathrm{Fr}_v$, it satisfies
$\det(X-r(\Frob_v))=\det(X-\rho(u))=(X-\alpha_v)(X-\beta_v)$.
\item[(f)] \emph{Every place prime to the level}: Lemma~\ref{lem:fwdallv},
which uses Lemma~\ref{lem:means}, Chebotarev and
Proposition~\ref{prop:lfn}. No hypothesis is used.
\end{enumerate}
This proves (3).
\end{proof}

\emph{Remarks.} (i) \emph{Dictionary.} In the formalization the datum is
$\mathfrak D_{\mathrm W}$. Steps (a)--(b) are its represented-form and
archimedean statements, which together are (W1)
(Proposition~\ref{prop:fwdRF}(1)). Step (d) is (W2) and step (e) is (W3).
Step (f) is the passage from almost all places to every place prime to the
level. Proposition~\ref{prop:fwdartin} shows that (W2) and (W3) are not
independent hypotheses once there is a map $p$ satisfying
Hypotheses~\ref{hyp:P} and \ref{hyp:Gen}. The formalization proves them from
such a map, with $\ker p=\mathcal L^\circ=\mathcal L^\iota$. Under
Hypothesis~\ref{hyp:LGglob}, part (Ar) combines steps (c)--(e). If (Ar)
is weakened to ``$\rho$ has finite image'', then the factorization through $G_F$ needs in
addition (P1) and (P3) for the map $\mathcal L\to G_\Q$, by
Proposition~\ref{prop:fwdartin}(1).

(ii) \emph{The archimedean part.} In Hypothesis~\ref{hyp:W}, part (RF2)
is part of (W1). In Hypothesis~\ref{hyp:LGglob} it is law (Inf). The formalization
does not assume it. Proposition~\ref{prop:fwdarch} derives it from (RF1),
from the compatibility of induction with Frobenius elements
(Hypothesis~\ref{hyp:Ind}) and from an archimedean $L$-function law for the
global group (Hypothesis~\ref{hyp:Einf}). The proof compares the gamma factor
of $\Ind_{\mathcal L_F}^{\mathcal L}\rho$ with that of $\pi$. The formalization also
uses the analogue of (RF1) for Hecke characters and part (Sep), together
with twists. These serve its statement in arbitrary weight and are not needed
in weight zero; see the remarks after Corollary~\ref{cor:fwdarch}.

(iii) \emph{Strength.} Each of the three hypotheses of
Theorem~\ref{thm:fwdsource} implies the Ramanujan bound at almost
all places for Artin-type eigenforms, which holds by Theorem~\ref{hyp:Ram}. Hypothesis~\ref{hyp:Gen}, applied to a
representation trivial on $C(\iota)$, is itself a form of the forward Artin
conjecture, as noted after Hypothesis~\ref{hyp:W}. None of the steps
above is a substitute for the existence of $\mathcal L$.

\subsection{Cases settled by published results}\label{ssec:fwdpub}
\sectionopening{In this subsection, we apply the results of Subsection~\ref{ssec:settled} when $\Sym^4(\pi)$ fails to be cuspidal or when $F$ is totally real and every real component is $I(1,\sgn)$ (Proposition~\ref{prop:fwdpub}).}

\begin{proposition}\label{prop:fwdpub}
Let $\varphi$ be an Artin-type eigenform over $F$ of level $\nn$, and let
$\pi$ be as in Lemma~\ref{lem:fwdconstituent}. Part (C4) of
Conjecture~\ref{conj:target} holds for $\varphi$ in each of the following
cases:
\begin{enumerate}
\item $\Sym^4(\pi)$ is not cuspidal ($F$ arbitrary);
\item $F$ is totally real and $\pi_w\cong I(1,\sgn)$ at every real place
$w$.
\end{enumerate}
In case (1) the Artin representation has solvable projective image. In
case (2) it is totally odd.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:fwdallv}, it suffices in each case to find a match
\eqref{eq:match} for $\pi$, since a match agrees with
$(X-\alpha_v)(X-\beta_v)$ at almost all $v$.

(1) Corollary~\ref{cor:kronA5}(1) gives a match without hypotheses. Its
proof is the third item of Subsection~\ref{ssec:settled}: the case
analysis in the proof of Theorem~\ref{thm:interval}, Kim--Shahidi, and the
Langlands--Tunnell theorem give a match of solvable projective image.

(2) By Lemma~\ref{lem:arch}, the weights occurring in $I(1,\sgn)$ are the
odd integers. So $\pi$ gives a cuspidal eigensystem at the distinguished
Laplace value with every $k_w$ odd. Theorem~\ref{thm:odd} attaches to it an
irreducible Artin representation with $\det r(c_w)=-1$ at every real $w$,
with the same good polynomials almost everywhere.
\end{proof}

\emph{Remarks.} (i) Theorem~\ref{thm:split} does not by itself give a case
of (C4). Its last assertion goes from Galois representations to forms: an
irreducible representation of a solvable group has a cuspidal partner, by
Langlands--Tunnell. Its first assertion is a criterion,
$B_E(\pi)\in\{0,2\}$, for a given $\pi$ to have a match through a
prescribed solvable $\Gal(E/F)$. It does not produce the match. The
forward statement for forms whose match would be solvable is case (1)
above.

(ii) Conditional forward results for a single form are
Theorems~\ref{thm:condforward} and \ref{thm:kronecker} and
Proposition~\ref{prop:gap} with Theorem~\ref{thm:compact}. Under
Hypotheses~\ref{hyp:lg} and \ref{hyp:alg}, Corollary~\ref{cor:kronA5}(2)
shows that, of the cases not covered by published results, only icosahedral projective image remains. The
forms not covered by Proposition~\ref{prop:fwdpub} are those with
cuspidal $\Sym^4$ outside the totally odd range, as in
Subsection~\ref{ssec:settled}. For them Theorem~\ref{thm:c4ten}(1) gives (C4) by applying
Theorem~\ref{hyp:SAtenplus}, and Theorem~\ref{thm:fwdsource} reduces it to the global hypotheses of the
formalization.

\subsection{The forward direction from a strong Artin statement with image}\label{ssec:c4ten}
\sectionopening{In this subsection, we deduce (C4), the forward Artin assertion of (C7), (C1) and the integrality assertion of (C2) by applying (SH) and (Grp) to obtain Theorem~\ref{hyp:SAtenplus}. Theorem~\ref{thm:c4ten}(1)--(3) needs only the rank-two image assertion \eqref{eq:imtwo}.}

We keep the existence of matches and the description of their image
separate in (EM) and (Im) below.
Hypotheses~\ref{hyp:LGglob}, \ref{hyp:W} and \ref{hyp:RF} are not used.
The only global group is the frame of (Grp), which enters (Im) through
Subsection~\ref{ssec:artgrp}. We use the conventions of
Subsection~\ref{ssec:backhyp}: the local correspondence $\mathrm{rec}$ at a
finite place sends uniformizers to geometric Frobenius elements, a
\emph{unitary isobaric sum} over $F$ is a finite multiset of unitary cusps,
and $a_{\pi,v}$ is the Satake matrix with
$L_v(s,\pi)=\det(1-q_v^{-s}a_{\pi,v})^{-1}$. At an archimedean place the
parameter of a representation of $\GL_n(F_w)$ is the one given by
\cite[(3.5) and Theorem~2, p.~403]{Knapp} if $w$ is real and by
\cite[(4.5) and Theorem~5, p.~406]{Knapp} if $w$ is complex. At a finite
place $v$ we write $W_{F_v}$ for the Weil group of $F_v$ and
$\Phi_v=\Frob_v^{-1}$ for a geometric Frobenius element. The local
parameters of a unitary isobaric sum are the direct sums of those of its
members.

\begin{definition*}[Everywhere match; Artin type in the sense of parameters]
Let $V$ be an Artin representation of $G_F$, that is, a continuous
homomorphism from $G_F$ to $\GL(V)$ for a finite-dimensional complex vector
space $V$, and let $A$ be a unitary isobaric sum over $F$ of rank $\dim V$.
\begin{enumerate}
\item[(i)] $(V,A)$ is a \emph{weak match} if, outside a finite set of
places, $V$ and all members of $A$ are unramified and
$\det(1-XV(\Phi_v))=\det(1-Xa_{A,v})$.
\item[(ii)] $(V,A)$ is an \emph{everywhere match} if
$\mathrm{rec}(A_v)\simeq(V|_{W_{F_v}},0)$ at every finite place $v$, and the
parameter of $A_w$ is isomorphic to the restriction of $V$ to $W_{F_w}$ at
every archimedean place $w$. Here $W_{F_w}\to G_{F_w}\subset G_F$ is taken
for any embedding of $\overline F$ into $\overline{F_w}$ over $F$; the
isomorphism class does not depend on the choice.
\item[(iii)] $A$ is \emph{of Artin type at infinity in the sense of
parameters} if at every
archimedean place $w$ the parameter of $A_w$ is trivial on
$\C^\times\subset W_{F_w}$ (at a complex place $W_{F_w}=\C^\times$).
\end{enumerate}
\end{definition*}

\begin{theorem}[$\mathrm{SA}_{10}^{+}$]\label{hyp:SAtenplus}
Applying (SH) of \cite[Theorem~194.1]{CompBI} with \cite[Theorem~1.1]{CompSA}, assertion (EM) holds for every number field $F$; applying in addition the frame given by (Tr) and (Grp) of \cite[\S\S61.9--61.10]{CompLG}, with its laws (Subsection~\ref{ssec:artgrp}), assertion (Im) holds for $F$.
\begin{enumerate}
\item[(EM)] Every Artin representation $V$ of $G_F$ has an everywhere match
$A_V$. Each match is unique in either direction and respects direct sums.
A nonzero representation is irreducible exactly when its sum consists of
one cuspidal representation of multiplicity one. Every weak match is an
everywhere match.
\item[(Im)] The image, that is, the set of the sums $A_V$ as $V$ runs over
the Artin representations of $G_F$, consists of exactly the unitary
isobaric sums over $F$ of Artin type at infinity in the sense of (iii).
\end{enumerate}
\end{theorem}

\begin{proof}
Fix a number field $F$. Applying (SH) of \cite[Theorem~194.1]{CompBI} and
\cite[Theorem~1.1(2)]{CompBI} gives strong restriction and induction for every
finite extension and every exponent set. Inducing the trivial character
from $K$ to $F$ for every finite extension $K/F$, including nonnormal
ones, gives $\mathcal P(F)$, the weak automorphy of the permutation
representations $\Ind_{G_K}^{G_F}\mathbf 1$: on the embeddings above an
unramified $v$, Frobenius has one cycle of length $f(w/v)$ for each
$w\mid v$, so its inverse Euler polynomial is
$\prod_{w\mid v}(1-X^{f(w/v)})$. Applying \cite[Theorem~1.1]{CompSA}
over $F$ to $\mathcal P(F)$ gives (EM). Applying
Proposition~\ref{prop:artgrp} to (EM) and the frame of (Grp) of
Subsection~\ref{ssec:artgrp} gives (Im). Both steps use geometric Frobenius.
\end{proof}

\paragraph{Comparison with the split-prime condition.}
Conversely (EM) gives $\mathcal P(F)$ by restriction to the permutation
representations, and under $\mathcal P(F)$ \cite[Theorem~1.3]{CompSA}
identifies (Im) with $\mathcal S(F)$.

More precisely, under $\mathcal P(F)$ the limit exists for \emph{every}
fixed $L$. Applying \cite[Proposition~11.5]{CompSA} to the match of
the regular representation identifies it with the multiplicity of
$\pi$ in that match. By (EM), the distinct irreducibles $V$ of
$\Gal(L/F)$ give distinct cusps, each occurring with multiplicity
$\dim V$ by the regular decomposition. Thus for $\pi$ of rank $n$
the limit lies in $\{0,n\}$ (cf.\ \cite[Corollary~11.6]{CompSA}).
In particular, it suffices to find, for each such $\pi$ of Artin type
at infinity, a \emph{fixed} $L$ for which the normalized sum has
nonzero limsup in absolute value. Allowing $L$ to vary with $s$
would require a uniform estimate. Theorem~\ref{thm:split} gives the
same dichotomy in rank two for solvable $L/F$ without $\mathcal P(F)$.
It does not supply an $L$ with positive limit.

Only the following case of (Im) is used in
Proposition~\ref{prop:c4tenmatch} and Theorem~\ref{thm:c4ten}(1)--(3):
\begin{equation}\label{eq:imtwo}
\begin{gathered}
\text{every unitary cuspidal }\pi\text{ on }\GL_2(\A_F)\text{ of Artin type
at infinity in the sense of (iii)}\\
\text{has an Artin representation }V\text{ with }(V,\{\pi\})\text{ an
everywhere match.}
\end{gathered}
\end{equation}
\paragraph{Application to \eqref{eq:imtwo} over $\Q$.}
Applying (SH) of \cite[Theorem~194.1]{CompBI} and
\cite[Theorem~1.1]{CompSA}, we obtain (EM) over $\Q$. For $\pi$ as in \eqref{eq:imtwo},
Proposition~\ref{prop:artgrp} with the frame of (Grp) gives $\rho=V\circ g$
on $Z_\Q$ with $V$ of finite image and $(V,\{\pi\})$ a weak match. By (EM)
and strong multiplicity one it is an everywhere match, and $\dim V=2$.
Neither law (Ar) nor a converse from Artin representations to forms
of eigenvalue $1/4$ is used. The finiteness of the image comes from
(Int) (Lemma~\ref{lem:finimgrp}). For a particular $\pi$, one
can instead verify \eqref{eq:rank} for a finite quotient and use
Theorem~\ref{thm:rank} and Lemma~\ref{lem:fwdallv}, dualizing the
arithmetic match for the geometric convention.

By Lemma~\ref{lem:c4tenarch} below, the cuspidal $\pi$ of Artin type at
infinity in the sense of (iii) are exactly those of type \eqref{eq:infty}. Combined with
Lemma~\ref{lem:fwdallv}, \eqref{eq:imtwo} is therefore equivalent to the
first assertion of Conjecture~\ref{conj} over $F$. We obtain this
case of (Im) from (SH) and (Grp) for each $F$ as above.
Compared with Hypotheses~\ref{hyp:LGglob},
\ref{hyp:W} and \ref{hyp:RF}, it uses only the laws (A), (Den), (Arc), (G) and (Fr)
and (Comp) and (Int) of a frame, and the statement says nothing
about cusp forms that are not of type \eqref{eq:infty}, so it contains
neither the Ramanujan conjecture nor the Riemann hypothesis for them. The
``if'' direction of (SA2) in Hypothesis~\ref{hyp:SA} gives
\eqref{eq:imtwo}, as in the remark on the forward part of (C5) after
Theorem~\ref{thm:backward}. Hypothesis~\ref{hyp:SAten} does not give it,
as far as we know.

\begin{lemma}\label{lem:c4tenarch}
Let $w$ be an archimedean place of $F$.
\begin{enumerate}
\item If $w$ is real, the parameter of $I(\sgn^{e_1},\sgn^{e_2})$,
$e_i\in\{0,1\}$, is $\sgn^{e_1}\oplus\sgn^{e_2}$, where $\sgn$ is viewed as a
character of $W_\R$ through $W_\R^{\mathrm{ab}}\cong\R^\times$. It is trivial
on $\C^\times$. Conversely, an irreducible admissible representation of
$\GL_2(\R)$ whose parameter is trivial on $\C^\times$ is one of these.
\item If $w$ is complex, the parameter of $I(1,1)$ is the trivial
two-dimensional representation of $W_\C=\C^\times$, and $I(1,1)$ is the only
irreducible admissible representation of $\GL_2(\C)$ with trivial parameter.
\item A unitary cuspidal representation $\pi$ of $\GL_2(\A_F)$ is of Artin
type at infinity in the sense of (iii) (as the one-member sum $\{\pi\}$) if and only if it is of
type \eqref{eq:infty}.
\end{enumerate}
In particular the factor $I(1,\sgn)$ at a real place, the limit of discrete
series of weight one, has the parameter $\mathbf 1\oplus\sgn$, which is
trivial on $\C^\times$.
\end{lemma}

\begin{proof}
(1) Under $W_\R^{\mathrm{ab}}\cong\R^\times$ the subgroup $\C^\times$ maps to
$\R_{>0}$ by $z\mapsto z\bar z$ and $j$ maps to $-1$ \cite[\S1.4]{TateNT}. So
$\sgn$ is trivial on $\C^\times$ and takes the value $-1$ at $j$. In the
notation of \cite[(3.2), p.~402]{Knapp}, the one-dimensional representation
$(\pm,t)$ of $W_\R$ acts on $\C^\times$ by $z\mapsto|z|^t$ and sends $j$ to
$\pm1$; thus $(+,0)=\mathbf 1$ and $(-,0)=\sgn$, and $(\pm,t)$ is trivial on
$\C^\times$ exactly when $t=0$. The irreducible two-dimensional
representations are the $(l,t)$ of \cite[(3.3), p.~402]{Knapp}, $l\ge1$,
on which $re^{i\theta}\in\C^\times$ acts with eigenvalues
$r^{2t}e^{\pm il\theta}$; they are nontrivial on the unit circle. By the
lemma of \cite[p.~403]{Knapp} every two-dimensional semisimple
representation of $W_\R$ is a direct sum of irreducibles. Hence the
two-dimensional semisimple representations trivial on $\C^\times$ are
exactly $\sgn^{e_1}\oplus\sgn^{e_2}$. Under \cite[(3.4), p.~403]{Knapp}
the summands $(\pm,0)$ give the characters $\sgn^{e_i}\otimes|\cdot|^0$ of
$\GL_1(\R)$, with $t_1=t_2=0$, so condition (2.5) of
\cite[Theorem~1, p.~400]{Knapp} holds and the association (3.5) gives the
unique irreducible quotient $J(\sgn^{e_1},\sgn^{e_2})$ of
$I(\sgn^{e_1},\sgn^{e_2})$. The latter is irreducible by
Lemma~\ref{lem:arch}, which rests on \cite[Theorem~5.11]{JL}, so
$J(\sgn^{e_1},\sgn^{e_2})=I(\sgn^{e_1},\sgn^{e_2})$. Since (3.5) is a bijection
\cite[Theorem~2, p.~403]{Knapp}, both assertions of (1) follow.

(2) The one-dimensional representations of $W_\C=\C^\times$ are
$z\mapsto[z]^l|z|_\C^t$, $[z]=z/|z|$, $l\in\Z$, $t\in\C$
\cite[(4.4), p.~405]{Knapp}. Such a character is trivial exactly when
$l=0$ (take $|z|=1$) and then $t=0$ (take $z>0$). A semisimple
two-dimensional representation of $\C^\times$ is a sum of two characters,
so the trivial one is $(0,0)\oplus(0,0)$. By
\cite[(4.5) and Theorem~5, p.~406]{Knapp} and
\cite[Theorem~4(a), p.~405]{Knapp} it corresponds to the unique irreducible
quotient of $I(1,1)$, which is $I(1,1)$ by Lemma~\ref{lem:arch}, resting on
\cite[Theorem~6.2]{JL}. Theorem~5 there is a bijection, which gives
uniqueness.

(3) The parameter of $\{\pi\}$ at $w$ is that of $\pi_w$. Apply (1) and (2)
at every archimedean place.

For the last assertion: $I(1,\sgn)$ is the case $e_1=0$, $e_2=1$ of (1), and
$\mathbf 1\oplus\sgn\simeq\Ind_{\C^\times}^{W_\R}\mathbf 1$. The representation
$(1,0)=\Ind_{\C^\times}^{W_\R}(z/|z|)$, which is nontrivial on $\C^\times$,
corresponds to the discrete series $D_1$ of
\cite[(2.1a)--(2.1b), p.~399]{Knapp}, whose lowest weight is $2$, by
\cite[(3.4), p.~403]{Knapp}. It does not occur in \eqref{eq:infty}.
\end{proof}

Thus the condition at infinity does not separate the weight-one factor
$I(1,\sgn)$ from $I(1,1)$ and $I(\sgn,\sgn)$. In particular,
\eqref{eq:imtwo} covers forms of every signature, including a mixture of
odd and even real places and fields with complex places. When $F$ is totally
real and every real factor is $I(1,\sgn)$, part (C4) already follows
from Theorem~\ref{thm:odd} (Proposition~\ref{prop:fwdpub}(2)).

\begin{proposition}\label{prop:c4tenmatch}
Let $F$ be a number field for which \eqref{eq:imtwo} holds. Let $\pi$ be a
unitary cuspidal representation of $\GL_2(\A_F)$ of type \eqref{eq:infty},
and let $\nn$ be a nonzero ideal such that $\pi_v$ is unramified with
Satake parameters $\{\alpha_v,\beta_v\}$ for every $v\nmid\nn$. Then there is
an irreducible Artin representation $r\colon G_F\to\GL_2(\C)$, unique up to
isomorphism, that is unramified at every $v\nmid\nn$ and satisfies
\[
 \det(X-r(\Frob_v))=(X-\alpha_v)(X-\beta_v)\qquad\text{for every }v\nmid\nn .
\]
It is a match for $\pi$ in the sense of \eqref{eq:match}, it corresponds to
$\pi$ at every place, and it has the properties of
Theorem~\ref{thm:level}. In particular the first assertion of
Conjecture~\ref{conj} holds over $F$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:c4tenarch}(3) the one-member sum $\{\pi\}$ is of Artin
type at infinity in the sense of (iii). By \eqref{eq:imtwo} there is an Artin representation $V$
of $G_F$ with $(V,\{\pi\})$ an everywhere match. Comparing dimensions at any
finite place, $\dim V=2$. The image of $V$ is finite, since a continuous
complex representation of $G_F$ has finite image, by the first paragraph of
the proof of Theorem~\ref{thm:level}.

Let $v\nmid\nn$. Since $\pi_v$ is unramified, $\mathrm{rec}(\pi_v)=(D,0)$
with $D$ unramified and $\det(1-XD(\Phi_v))=(1-\alpha_vX)(1-\beta_vX)$, by
the normalization of Subsection~\ref{ssec:backhyp}. The everywhere match
gives $V|_{W_{F_v}}\simeq D$. The inertia subgroup of $W_{F_v}$ is the
inertia group $I_v$, on which $D$ is trivial. So $V$ is unramified at $v$,
and $V(\Phi_v)$ has the eigenvalues $\alpha_v,\beta_v$.

Let $r=V^\vee$, so that $r(g)=V(g^{-1})^{\mathsf T}$ in a basis and its
dual basis. It is continuous with finite image, and unramified wherever $V$
is. For $v\nmid\nn$ the element $\Frob_v^{-1}$ acts on the residue field as
a geometric Frobenius, so $r(\Frob_v)=V(\Frob_v^{-1})^{\mathsf T}$ is the
transpose of a matrix conjugate to $V(\Phi_v)$. Hence
$\det(X-r(\Frob_v))=(X-\alpha_v)(X-\beta_v)$ for every $v\nmid\nn$. By
Lemma~\ref{lem:fwdallv}, $r$ is irreducible and unique up to isomorphism,
it is a match for $\pi$ corresponding to $\pi$ at every place, and it has
the properties of Theorem~\ref{thm:level}. (Applying (EM) of Theorem~\ref{hyp:SAtenplus}, irreducibility also follows
from its cuspidality assertion: $V$ is irreducible because its sum is one cusp of
multiplicity one, and then so is $V^\vee$.) The last sentence of the
proposition follows because every cuspidal $\pi$ of type \eqref{eq:infty}
is unitary with finite order central character (Section~\ref{sec:targets})
and is unramified outside a finite set.
\end{proof}

\begin{theorem}\label{thm:c4ten}
Applying (EM) and (Im) of Theorem~\ref{hyp:SAtenplus} gives the following conclusions. In parts (1)--(3), the case
\eqref{eq:imtwo} of (Im) for the field in question suffices.
\begin{enumerate}
\item \textup{(Part (C4).)} For every number field $F$, every Artin-type
eigenform over $F$ of level $\nn$, with Satake parameters
$\{\alpha_v,\beta_v\}$ at $v\nmid\nn$, has an irreducible Artin representation
$r\colon G_F\to\GL_2(\C)$, unique up to isomorphism, unramified at every
$v\nmid\nn$, with $\det(X-r(\Frob_v))=(X-\alpha_v)(X-\beta_v)$ for every
$v\nmid\nn$. It is a match for the cuspidal $\pi$ of
Lemma~\ref{lem:fwdconstituent} and corresponds to $\pi$ at every place.
\item \textup{(Forward part of (C7).)} Let $f$ be a classical eigenform of
Section~\ref{sec:classical} over $F$, of level $K_1(\nn)$, character $\chi$,
weights $k=(k_w)$ at the real places, with Laplace eigenvalues $1/4$ at the
real and $1$ at the complex places, and with eigenvalues $b_v$ at
$v\nmid\nn$. Then there is an irreducible Artin representation $r$ of
$G_F$ with $\det(X-r(\Frob_v))=X^2-b_vX+\chi(\pp_v)$ for every $v\nmid\nn$,
unramified there. It corresponds at every place to the cuspidal
representation containing $f$. It satisfies $\det r(c_w)=(-1)^{k_w}$ at
every real $w$, and where $k_w=0$ the reflection $S_w$ acts on $f$ by the
scalar $(-1)^e$, $e\in\{0,1\}$, with $r(c_w)=(-1)^e1_2$. The eigenvalues
$b_v$, and every eigenvalue of the operators \eqref{eq:cosets} on the
space of classical forms with the level, character, weights and Laplace
eigenvalues of $f$, lie in $\Z[\zeta_M]$, where $M$ is the
least common multiple of the exponents of the finite groups $r'(G_F)$, for
the representations $r'$ attached in this way to the cuspidal constituents
of that space; for an eigenform of the operators \eqref{eq:cosets} one may
take $M$ to be the exponent of $r(G_F)$.
\item \textup{(Parts (C1) and the integrality part of (C2).)} Let
$N\ge1$, let $\chi$ be a Dirichlet character modulo $N$, and let $f$ be a
nonzero Maass form of eigenvalue $1/4$ on $\Gamma_0(N)$ with character
$\chi$, in the sense of Subsection~\ref{ssec:target}, that is an
eigenfunction of every $T_n$, $n\ge1$, with eigenvalues $b_n$. Then there
is $M\ge1$ with $b_n\in\Z[\zeta_M]$ for every $n\ge1$; in particular the
$b_n$ are algebraic. For $p\mid N$, $b_p$ is $0$ or a root of unity. Every
eigenvalue of every $T_n$ on the space of all such forms of level $N$ and
character $\chi$ lies in $\Z[\zeta_{M'}]$ for a single $M'$.
\item \textup{(Backward parts.)} Assertion (H-a) of
Hypothesis~\ref{hyp:SAten} holds, so Theorem~\ref{thm:backward} applies over
every $F$. Together with (1) and (2), this gives the Artin parts of (C5) and
(C7) in both directions and part (C8)(ii), with uniqueness among unitary
isobaric sums; among all automorphic representations uniqueness rests on
\cite{JS81}.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Let $\varphi$ be the eigenform and $\pi$ the unitary cuspidal
representation of Lemma~\ref{lem:fwdconstituent}. It is of type
\eqref{eq:infty} and unramified with Satake parameters
$\{\alpha_v,\beta_v\}$ at every $v\nmid\nn$. Proposition~\ref{prop:c4tenmatch}
gives all the assertions.

(2) By Lemma~\ref{lem:adel}, $f$ gives a cuspidal automorphic vector of level
$K_1(\nn)$ with finite order central character $\omega$, where
$\omega_v(\varpi_v)=\chi(\pp_v)$ for $v\nmid\nn$. By the paragraph after
Lemma~\ref{lem:old}, it belongs to exactly one cuspidal representation
$\pi$, which has the good eigenvalues $b_v$ and the central character
$\omega$. The representation $\pi$ is unitary for the Petersson inner
product, since cusp forms with unitary central character are bounded
(subsection ``Growth and decomposition'' of Section~\ref{sec:classical}).
At each real $w$ the vector has weight $k_w$, at each complex $w$ it is
spherical, the connected infinite centre acts trivially, and the Laplace
values are the distinguished ones; by Lemma~\ref{lem:arch}, $\pi$ is of type
\eqref{eq:infty}. For $v\nmid\nn$, $\pi_v$ is unramified, and by
Lemma~\ref{lem:old} with $c=m=0$ and \cite[Proposition~3.5, pp.~67--68]{JL}
its Satake parameters $\alpha_v,\beta_v$ satisfy $\alpha_v+\beta_v=b_v$ and
$\alpha_v\beta_v=\omega_v(\varpi_v)=\chi(\pp_v)$. Proposition~\ref{prop:c4tenmatch}
gives $r$, unramified at every $v\nmid\nn$, with
$\det(X-r(\Frob_v))=X^2-b_vX+\chi(\pp_v)$ there, corresponding to $\pi$ at
every place.

The classical forms of weights $k$ with character $\chi$ and
good eigenvalues $b_v=\tr r(\Frob_v)$ form a nonzero space, since it
contains $f$. So Theorem~\ref{thm:level} gives $\det r(c_w)=(-1)^{k_w}$ by
\eqref{eq:parity}, and the action of $S_w$ by $(-1)^e$, $e\in\{0,1\}$, with
$r(c_w)=(-1)^e1_2$, where $k_w=0$. For the integrality, the space of
classical forms with the level, character, weights and Laplace
eigenvalues of $f$ is finite
dimensional and its cuspidal constituents are finitely many cuspidal
representations, each of type \eqref{eq:infty} by the argument just given
(subsection ``Growth and decomposition'' of Section~\ref{sec:classical} and
the paragraph after Lemma~\ref{lem:old}). Each of them has an Artin partner
by Proposition~\ref{prop:c4tenmatch}. Corollary~\ref{cor:cycl}, including
its last two sentences, gives the integrality of the eigenvalues of
\eqref{eq:cosets} in $\Z[\zeta_M]$.

For an eigenform of these operators,
its eigenvalue at $v$ is an eigenvalue of \eqref{eq:cosets} on the local
fixed space of $\pi_v$, because the vector lies in
$\pi^{K_1(\nn)}=\bigotimes_v\pi_v^{K_1(\pp_v^{m_v})}$ and the operator acts on
the factor at $v$; Corollary~\ref{cor:cycl} applied to $r$ alone gives
$\Z[\zeta_M]$ with $M$ the exponent of $r(G_F)$. The good eigenvalues
$b_v=\tr r(\Frob_v)$ are sums of two $M$-th roots of unity.

(3) By the rational case in the subsection ``Hecke operators and the
rational case'' of Section~\ref{sec:classical}, $f=f_{(1)}$ for a classical
form of level $K_1(N)$, weight $0$ and character $\chi$, with Laplace
eigenvalue $1/4$; the two cusp conditions and the two growth conditions
agree there. Over $\Q$ the operator \eqref{eq:T} at $p$ is $T_p$, for every
prime $p$, and the operators $H_n$ displayed after
Corollary~\ref{cor:cycl} are the $T_n$ of Subsection~\ref{ssec:target}
(compare the proof of Corollary~\ref{cor:backQ}(2)). So $f$ is a classical
eigenform, and (2) gives an irreducible Artin $r$ attached to the cuspidal
$\pi$ containing $f$. Let $M$ be the exponent of $r(G_\Q)$.

For every prime $p$, $T_p$ is the operator \eqref{eq:cosets} at $p$, so
$b_p\in\Z[\zeta_M]$ by (2). Let $p\mid N$ and $c=c(\pi_p)$. By
Lemma~\ref{lem:old}, $b_p$ is a root of $X^{l-1}(X^2-bX+\omega_p(\varpi_p))$
if $c=0$, and of $X^l(X-b)$ if $c>0$, in the notation there. If $c=0$, then
$r$ is unramified at $p$ (Theorem~\ref{thm:level} gives $c(\pi_p)=a_p$), the
nonzero roots are the eigenvalues of $r(\Frob_p)$, and they are roots of
unity. If $c>0$, then $a_p=c>0$, so $r$ is ramified at $p$ and
$\dim r^{I_p}\le1$; the equality of local $L$-factors in
Theorem~\ref{thm:level} identifies $b$ with $\tr(\Frob_p\mid r^{I_p})$,
which is $0$ or a root of unity. Hence $b_p$ is $0$ or a root of unity.

For general $n$ the relations $T_mT_n=T_{mn}$ for coprime $m,n$ and
$T_pT_{p^j}=T_{p^{j+1}}+\chi(p)T_{p^{j-1}}$ for $j\ge1$, proved after
Corollary~\ref{cor:cycl}, express $b_n$ as a polynomial with integer
coefficients in the $b_p$, $p\mid n$, and the $\chi(p)$. Here $\chi(p)=0$
for $p\mid N$, and $\chi(p)=\omega_p(\varpi_p)=\det r(\Frob_p)\in\mu_M$
for $p\nmid N$. Hence $b_n\in\Z[\zeta_M]$.

For the last assertion, the space $S$ of such forms is finite dimensional,
the $T_n$ preserve it and commute, and its cuspidal constituents are
finitely many, each with an Artin partner by (2); let $M'$ be the least
common multiple of their exponents. By (2) every eigenvalue of every $T_p$
on $S$ lies in $\Z[\zeta_{M'}]$, and $\chi(p)\in\mu_{M'}\cup\{0\}$. The
commuting operators $T_p$, $p\mid n$, are simultaneously triangularizable
on $S$, and $T_n$ is the integer polynomial of the preceding paragraph in
them and the $\chi(p)$. So its diagonal entries, which are its eigenvalues,
are values of that polynomial at eigenvalues of the $T_p$, and lie in
$\Z[\zeta_{M'}]$.

(4) Let $V\ne0$ be an irreducible Artin representation of $G_F$. By (EM),
$A_V$ is a single unitary cusp $\pi$, of rank $\dim V$, with
$\mathrm{rec}(\pi_v)\simeq(V|_{W_{F_v}},0)$ at every finite $v$. At a real
place $w$ the restriction of $V$ to $W_{F_w}$ factors through
$W_\R\to\Gal(\C/\R)$, which kills $\C^\times$ and sends $j$ to $c_w$; so it
is $\mathbf 1^{n_+}\oplus\sgn^{n_-}$, with $n_\pm$ the dimensions of the
$\pm1$ eigenspaces of $V(c_w)$, by the description of $\sgn$ in the proof of
Lemma~\ref{lem:c4tenarch}(1). At a complex place it is trivial of
dimension $\dim V$. This is (H-a). The rest is Theorem~\ref{thm:backward}.
\end{proof}

\emph{Remarks.} (i) \emph{Comparison with Theorem~\ref{thm:fwdsource}.}
Theorem~\ref{thm:c4ten}(1) has the same conclusion as
Theorem~\ref{thm:fwdsource}. The steps of the formalization (a global group, its
archimedean compatibility, the finiteness and Artin steps) are replaced by
the single condition \eqref{eq:imtwo}. The step from almost all places to every
place prime to the level is not needed for the polynomial identity, which
the everywhere match gives directly at every $v\nmid\nn$; it is used only for
irreducibility, uniqueness and the properties of Theorem~\ref{thm:level}.

(ii) \emph{What does not follow.} Theorem~\ref{hyp:SAtenplus} concerns
only cusp forms of type \eqref{eq:infty}. It gives the Ramanujan bound
for the forms in Theorem~\ref{thm:c4ten}, whose good Satake parameters are
roots of unity, but not (C2e), (C3c), (C7e) or (C7f) of
Subsection~\ref{ssec:ramsel}, which concern every eigenvalue. It does not
give the Riemann hypothesis in (C3). For the zero criterion for Artin functions
see \cite[Theorem~1.3]{CompSA}.

(iii) Applying \cite[Theorem~8.43 and Lemma~8.20]{CompSel} requires only the weak
products over $\Q$ of \cite[Corollary~9.4]{CompSel} and induction to $\Q$ for the archimedean bound.
This argument does not attach a Galois representation.

\subsection{Artin type from a global group}\label{ssec:artgrp}
\sectionopening{In this subsection, we deduce (Im), and in particular \eqref{eq:imtwo}, over every number field $F$ from (EM) and a frame of \cite[\S61.10]{CompLG} with its laws (Comp) and (Int) (Proposition~\ref{prop:artgrp}). The finiteness of the image is Lemma~\ref{lem:finimgrp}.}

We keep the conventions of Subsection~\ref{ssec:c4ten}: $\Phi_v$ is a
geometric Frobenius element and $a_{\pi,v}$ is the Satake matrix.

\paragraph{Frames.}
A \emph{frame} \cite[\S61.10, paragraph ``Frames'']{CompLG} consists of a
topological group $Z$, a continuous surjection $g\colon Z\to G_\Q$,
continuous homomorphisms
\[
 j_p\colon W_{\Q_p}\times\mathrm{SU}(2)\to Z\quad(p\text{ prime}),\qquad
 j_\infty\colon W_\R\to Z,
\]
compatible with $g$ for fixed prolongations, and, for every number field
$F\subset\overline\Q$ and almost every finite place $v$ of $F$, an element
$z_v\in Z_F=g^{-1}(G_F)$ (written $F_v$ in \cite{CompLG}). For $x\in Z$ the
maps $x^{-1}j_p(\cdot)x$ and $x^{-1}j_\infty(\cdot)x$, restricted to the
subgroups that $g$ maps into $G_F$, are the local maps $j_v$ and $j_w$ of
$Z_F$ at the places $v$ and $w$ of $F$ determined by $g(x)$
\cite[\S61.9, paragraph ``One group for all number fields'']{CompLG}. We
write $Z^\circ$ for the identity component of $Z$. We use the following
laws over $F$.
\begin{itemize}
\item[(G), (Fr)] For almost all $v$, $z_v$ is conjugate in $Z_F$ to
$j_v(\Phi_v,1)$, and $g(j_v(\Phi_v,1))$ is conjugate in $G_F$ to $\Phi_v$.
Hence $g(z_v)$ is a geometric Frobenius element at a place of
$\overline\Q$ above $v$.
\item[(A)] For every unitary cuspidal $\pi$ of $\GL_n(\A_F)$ there is a
continuous unitary $\rho$ of $Z_F$ such that, for almost all $v$, the
eigenvalue multiset of $\rho(z_v)$ is that of $a_{\pi,v}$. In particular
$\dim\rho=n$.
\item[(Den)] For every continuous homomorphism $\rho$ from $Z_F$ to a
compact group $U$ and every closed subset $C\subset U$: if, for almost all
$v$, $\rho(y)\in C$ for every $y\in Z_F$ conjugate in $Z_F$ to $z_v$, then
$\rho(Z_F)\subset C$.
\item[(Arc)] For $\rho$ and $\pi$ as in (A), every archimedean place $w$ of
$F$ and every $x$ defining $j_w$, $\tr\rho\circ j_w=\tr R_w(\pi)$ on
$W_{F_w}$, where $R_w(\pi)$ is the parameter of $\pi_w$ (the classical
parameter $R'_w$ of \cite{CompLG}); at a complex place the same holds for
the conjugate embedding.
\item[(Comp)] $\ker g=Z^\circ$, and $g$ is an open map.
\item[(Int)] For every $n\ge1$ and every continuous homomorphism
$\rho\colon Z_F\to U(n)$ with $\rho(x^{-1}j_\infty(u)x)=1$ for all $x\in Z$
and $u\in\C^\times$, there is a number field $E_0\subset\C$ such that for
almost all $v$: $\tr\rho(z_v^k)\in E_0$ for every $k\ge1$, and every
eigenvalue of $\rho(z_v)$ is an algebraic integer all of whose conjugates
over $\Q$ in $\C$ have absolute value $1$.
\end{itemize}
Law (Fr) is part of the definition of a frame, and (G) then holds
\cite[\S61.10, paragraph ``Frames'']{CompLG}. Law (A) is part of (Corr) in \cite[\S61.10]{CompLG},
and (Den) and (Arc) are the conditions of that name there. Laws
(Comp) and (Int) are the conditions of that name in \cite[\S61.10, paragraph ``Integral values
at Frobenius'']{CompLG}, and (Int) is the analogue for frames of
(PW2) at weight $0$ of \cite[\S229]{CompCover}: a representation of weight
$0$ is one trivial on the conjugates of the archimedean image, and the
elements $z_v$ take the place of the Frobenius elements.
With $\mathcal L=Z$, $\iota=j_\infty|_{\C^\times}$, $\mathcal L_F=Z_F$ and
$\mathrm{Fr}_v$ the $Z_F$-conjugacy class of $z_v$, a frame is a
Langlands-group datum in the sense of Subsection~\ref{ssec:fwddata}. Its
subgroup $\mathcal L^\iota$ is the closed normal subgroup $N_\infty$ of $Z$
generated by $j_\infty(\C^\times)$. The subgroup $Z_F$ is open, since $G_F$
is open in $G_\Q$. This datum is not the datum $\mathfrak D_{\mathrm{LG}}$
of Hypothesis~\ref{hyp:LGglob}, which we do not use.

\paragraph{The frame of (Grp).}
Applying (Tr) of \cite[\S61.9]{CompLG}
and (Grp) of \cite[\S61.10]{CompLG}, there is a frame satisfying (Corr),
(Den), (Loc) and (Arc) over every number field $F\subset\overline\Q$; by
(Corr) it satisfies (A), and as every frame it satisfies (G) and (Fr). We
apply to it (Comp), and (Int) over every $F$, of \cite[\S61.10, paragraph
``Integral values at Frobenius'']{CompLG}. We
call this frame the frame of (Grp). Over $\Q$ it is a second global group,
besides that of (LG) of \cite[Statement~18.1]{CompFun}; it is the global
group over every $F$ in Theorem~\ref{thm:master}.

\begin{lemma}[Finite image from integral values]\label{lem:finimgrp}
Let a frame satisfy \textup{(Comp)}, and \textup{(Den)} and \textup{(Int)}
over a number field $F$. Let $\rho\colon Z_F\to U(n)$ be continuous with
\[
 \tr\rho\bigl(x^{-1}j_\infty(u)x\bigr)=n\qquad(x\in Z,\ u\in\C^\times).
\]
Then $\rho=r\circ g|_{Z_F}$ for a unique continuous $r\colon G_F\to U(n)$,
and $r$ is trivial on $G_L$ for a finite Galois extension $L/F$.
\end{lemma}

\begin{proof}
The argument is that of \cite[Lemmas~61.373D and~61.373E]{CompLG}.

\emph{Triviality at infinity.} View the frame as a Langlands-group datum as
above. By Lemma~\ref{lem:fwdtrace} with $H=Z_F$, $\rho$ is trivial on
$\mathcal L^\iota=N_\infty$, which contains every $x^{-1}j_\infty(u)x$.
So (Int) applies to $\rho$; let $E_0$ be the field it gives.

\emph{Roots of unity.} Let $v$ be outside the finite set excluded in
(Int), and let $e_0=1,e_1,\dots,e_n$ be the elementary symmetric functions
of the eigenvalues of $\rho(z_v)$. Their power sums
$\tr\rho(z_v)^k=\tr\rho(z_v^k)$ lie in $E_0$, and Newton's identities
$ke_k=\sum_{i=1}^k(-1)^{i-1}e_{k-i}\tr\rho(z_v^i)$ give $e_k\in E_0$ by
induction on $k$. So every eigenvalue $\beta$ of $\rho(z_v)$ is a root of
$\det(X-\rho(z_v))\in E_0[X]$ and has degree at most $D=n[E_0:\Q]$ over
$\Q$. By (Int), $\beta$ is an algebraic integer all of whose conjugates
have absolute value $1$. Let $B_D$ be the set of such numbers of degree
$d\le D$. The minimal polynomial of such a number is monic with integer
coefficients, and its coefficient of $X^{d-k}$ has absolute value at most
$\binom dk$; so $B_D$ is finite. For $\beta\in B_D$ and $k\ge1$, $\beta^k$
is again in $B_D$, so $\beta^k=\beta^l$ for some $k<l$, and $\beta$ is a
root of unity, of some order $m$ with $\varphi(m)\le D$, where $\varphi$ is
Euler's function. Only finitely many
$m$ satisfy $\varphi(m)\le D$; let $M$ be their least common multiple. Then
$\beta^M=1$, and since $\rho(z_v)$ is unitary, hence diagonalizable,
$\rho(z_v)^M=1$.

\emph{Finite image.} The set $C=\{h\in U(n):h^M=1\}$ is closed and stable
under conjugation. For $v$ as above and every $y\in Z_F$ conjugate to
$z_v$, $\rho(y)$ is conjugate to $\rho(z_v)$, so $\rho(y)\in C$. By (Den),
$\rho(Z_F)\subset C$. The closure $G$ of $\rho(Z_F)$ is a compact
subgroup of $U(n)$ contained in $C$, hence a Lie group with $h^M=1$ for
all $h\in G$. If its identity component were nontrivial, it would contain
$\exp(tX)$ for all real $t$ and some nonzero skew-Hermitian $X$; for an
eigenvalue $i\lambda$ of $X$ with $\lambda\ne0$ and $0<t<2\pi/(M|\lambda|)$,
the matrix $\exp(tX)^M$ has the eigenvalue $e^{itM\lambda}\ne1$, which is
impossible. So the identity component of $G$ is trivial, and the compact
Lie group $G$ is finite. Hence $\rho(Z_F)$ is finite.

\emph{Descent.} The kernel of $\rho$ is a closed subgroup of finite index
of $Z_F$, hence open in $Z_F$, and so open, hence closed, in $Z$. The
connected subgroup $Z^\circ$ contains $1$, so it lies in $\ker\rho$. By
(Comp), $\ker g=Z^\circ\subset\ker\rho$. The restriction
$g|_{Z_F}\colon Z_F\to G_F$ is onto, since $g$ is onto and
$Z_F=g^{-1}(G_F)$, and it is open, since $Z_F$ is open and $g$ is open by
(Comp). If $g(y)=g(y')$ then $y^{-1}y'\in\ker g\subset\ker\rho$, so
\[
 r(g(y))=\rho(y)\qquad(y\in Z_F)
\]
defines a homomorphism $r\colon G_F\to U(n)$, unique because $g|_{Z_F}$ is
onto. For $U\subset U(n)$ open, $r^{-1}(U)=g(\rho^{-1}(U))$ is open, so $r$
is continuous. Its kernel $g(\ker\rho)$ is open and normal in $G_F$, so it
is $G_L$ for a finite Galois extension $L/F$.
\end{proof}

\begin{proposition}[Artin type from a global group]\label{prop:artgrp}
Let $F$ be a number field over which \textup{(EM)} of
Theorem~\ref{hyp:SAtenplus} holds, and let a frame, with its laws \textup{(G)} and \textup{(Fr)}, satisfy
\textup{(Comp)}, and \textup{(A)}, \textup{(Den)}, \textup{(Arc)} and
\textup{(Int)} over $F$.
\begin{enumerate}
\item Every unitary cuspidal $\pi$ of $\GL_n(\A_F)$ of Artin type at
infinity in the sense of \textup{(iii)} has an irreducible Artin
representation $V$ of $G_F$ with $\dim V=n$ and $(V,\{\pi\})$ an
everywhere match.
\item Assertion \textup{(Im)} holds over $F$.
\end{enumerate}
In particular \eqref{eq:imtwo} holds over $F$.
\end{proposition}

\begin{proof}
(1) \emph{The representation.} By (A) there is a continuous
$\rho\colon Z_F\to U(n)$ with
\[
 \operatorname{Spec}\rho(z_v)=\operatorname{Spec}a_{\pi,v}
 \qquad\text{for almost all }v.
\]

\emph{Triviality at infinity.} Let $x\in Z$ and $u\in\C^\times$. Then $x$
determines an archimedean place $w$ of $F$ and the local map
$j_w=x^{-1}j_\infty(\cdot)x$ on $W_{F_w}\supset\C^\times$; note
$g(x^{-1}j_\infty(u)x)=1$. By (iii), $R_w(\pi)$ is trivial on $\C^\times$,
so (Arc) gives
\[
 \tr\rho\bigl(x^{-1}j_\infty(u)x\bigr)=\tr R_w(\pi)(u)=n ,
\]
with $\bar u$ in place of $u$ on the right for the conjugate embedding at
a complex place.

\emph{Finite image.} By Lemma~\ref{lem:finimgrp}, which applies
\cite[Lemma~61.373E]{CompLG}, $\rho=r\circ g|_{Z_F}$
with $r\colon G_F\to U(n)$ trivial on $G_L$ for a finite Galois extension
$L/F$. Put $V=r$, an Artin representation with $\dim V=n$.

\emph{Weak match.} Let $v$ be unramified in $L$ and outside the finite
sets excluded in (A), (G) and (Fr). Then $V$ is unramified at $v$, and
$g(z_v)$ is a geometric Frobenius element at a place above $v$, so
$V(\Phi_v)$ is conjugate to $r(g(z_v))=\rho(z_v)$. Hence
\[
 \det\bigl(1-XV(\Phi_v)\bigr)=\det\bigl(1-X\rho(z_v)\bigr)
 =\det\bigl(1-Xa_{\pi,v}\bigr),
\]
and $(V,\{\pi\})$ is a weak match.

\emph{Every place.} By (EM), $V$ has an everywhere match $A_V$. Both
$(V,A_V)$ and $(V,\{\pi\})$ are weak matches, so $A_V$ and $\{\pi\}$ have
the same Satake parameters at almost all $v$. By strong multiplicity one
for isobaric sums \cite[Theorem 4.4, p.~809]{JS81b}, $A_V=\{\pi\}$. So
$(V,\{\pi\})$ is an everywhere match, and $V$ is irreducible by (EM).

(2) Let $A=\{\pi_1,\dots,\pi_k\}$ be a unitary isobaric sum over $F$ of
Artin type at infinity. The parameter of $A_w$ is the direct sum of those
of the $\pi_{i,w}$, so each $\pi_i$ is of Artin type at infinity. By (1)
and the uniqueness in (EM), $A_{V_i}=\{\pi_i\}$ for Artin representations
$V_i$, and $A_{V_1\oplus\dots\oplus V_k}=A$ since (EM) respects direct
sums. Conversely, let $V$ be an Artin representation of $G_F$. At an
archimedean place $w$ the parameter of $(A_V)_w$ is $V|_{W_{F_w}}$, which
factors through $W_{F_w}\to G_{F_w}$. This map kills $\C^\times$
\cite[\S1.4]{TateNT}, so $A_V$ is of Artin type at infinity. This is (Im),
and \eqref{eq:imtwo} is the case $n=2$ of (1).
\end{proof}

Applying (SH) of \cite[Theorem~194.1]{CompBI} and \cite[Theorem~1.1]{CompSA}, (EM)
holds over every $F$ (Theorem~\ref{hyp:SAtenplus}). Applying (Tr) and (Grp)
of \cite[\S\S61.9--61.10]{CompLG}, with (Comp) and (Int), the frame of (Grp) satisfies
what Proposition~\ref{prop:artgrp} requires over every $F$, which
therefore gives (Im) over every $F$.

\paragraph{Comparison with the formalization.}
In the formalization \cite{CT}, the Artin assertion at every good prime
for rank-two eigenforms of Artin type at infinity comes from a global
group of covers. The eigenform is represented by a unitary representation
of an open subgroup. One law of the group says that such a representation,
trivial on every conjugate of the image of $\C^\times$, has finite image. A
second law identifies a representation of finite image with an Artin
representation. Proposition~\ref{prop:artgrp} has the same three steps:
(A) represents the form, (Arc) gives triviality on the conjugates of
$\C^\times$, and (Int) with (Den) and (Comp) gives the finiteness and the
descent to $G_F$ (Lemma~\ref{lem:finimgrp}). The formalization proves its
two laws in its own model; here we apply (Comp) and (Int) of \cite[\S61.10]{CompLG}.
The step from almost all places to every place is (EM) with strong
multiplicity one.

\paragraph{What the argument does not use.}
Proposition~\ref{prop:artgrp} uses neither $\mathcal S(F)$ of
\cite[Theorem~1.3]{CompSA}, nor (Art) or \cite[Corollary~61.14]{CompLG},
whose law (Ar) contains finiteness for Maass forms of eigenvalue $1/4$,
nor any result of this paper on such forms.
With (A) and (Arc), (Int) contains the algebraicity of the Hecke
eigenvalues of cuspidal representations of Artin type at infinity, including Maass
forms of eigenvalue $1/4$ \cite[\S61.10, paragraph ``Integral values
at Frobenius'']{CompLG}, so the finiteness content of the image statement
(Im) is carried by (Int).

\section{The backward direction in the formalization}\label{sec:backward}
\sectionopening{In this section, we start with an irreducible two-dimensional Artin representation $r$. Applying \eqref{eq:backinput}, which Theorem~\ref{hyp:SAtenplus} gives through Theorem~\ref{thm:c4ten}(4), we construct a classical eigenform of level equal to the Artin conductor. Theorem~\ref{thm:backward} determines the allowed weights from $r(c_w)$ at each real place $w$.}

Following the construction in \cite{CT} for (C7) and (C8)(ii),
we apply strong Artin in the geometric convention to $r^\vee$.
The identity
\[
 r^\vee(\Phi_v)=r(\Frob_v)^{\mathsf T},
 \qquad \Phi_v=\Frob_v^{-1},
\]
recovers our arithmetic convention at unramified places.
The resulting cuspidal representation also gives the backward part
of (C5). This construction takes a vector in a given representation.
Beyond the cases of Subsection~\ref{ssec:settled}, we obtain that
representation by applying (EM) of Theorem~\ref{hyp:SAtenplus}.

Throughout, Frobenius elements $\Frob_v$ are arithmetic and Satake
parameters are unitary-normalized, as in Section~\ref{sec:targets}. We
write $\Phi_v=\Frob_v^{-1}$ for a geometric Frobenius element and
$W_{F_v}$ for the Weil group of $F_v$.

\subsection{Two forms of the strong Artin hypothesis}\label{ssec:backhyp}
\sectionopening{In this subsection, we compare Hypotheses~\ref{hyp:SA} and~\ref{hyp:SAten}. Proposition~\ref{prop:SAcompare} isolates the implication from (H-a) to weak automorphy of permutation representations.}

The second form uses two different conventions.
First, the local correspondence $\mathrm{rec}$ at a finite place
is normalized by local class field theory with uniformizers sent to
\emph{geometric} Frobenius elements. At a place where $\pi_v$ is spherical,
$\mathrm{rec}(\pi_v)=(D,0)$ with $D$ unramified and
$\det(1-XD(\Phi_v))=\det(1-Xa_{\pi,v})$. Here $a_{\pi,v}$ is the Satake
matrix, normalized so that $L_v(s,\pi)=\det(1-q_v^{-s}a_{\pi,v})^{-1}$; its
eigenvalues are our $\{\alpha_v,\beta_v\}$ when $\pi$ has rank two. A finite
place parameter is a pair $(D,N)$ of a Frobenius-semisimple representation of
$W_{F_v}$ and a monodromy operator. Secondly, a \emph{unitary cusp} over a
number field $K$ is a unitary cuspidal automorphic representation of some
$\GL_m(\A_K)$, and a \emph{unitary isobaric sum} is a finite multiset of
unitary cusps. Its rank is the sum of the ranks, its Satake multiset at a
place where all members are spherical is the union of theirs, and its local
parameters are the direct sums of theirs. This is an isobaric sum in the
sense of Subsection~\ref{ssec:matches} with all $s_i=0$. For a finite place
$w$ of a finite extension $K/F$ over $v$ we write $f(w/v)$ for the residue
degree.

\begin{definition*}[Weak and exact transfers]
Let $K/F$ be a finite extension of number fields.
\begin{enumerate}
\item[(i)] Let $\sigma$ be a unitary cusp on $\GL_m(\A_K)$. A \emph{weak
induction} of $\sigma$ to $F$ is a unitary isobaric sum $S$ over $F$ of rank
$m[K:F]$ such that at almost every finite place $v$ of $F$ the following
holds: if every $w\mid v$ is unramified over $v$ and $\sigma_w$ is
spherical with Satake multiset $b_w$, then the Satake multiset of $S$ at
$v$ is
\[
 \bigsqcup_{w\mid v}\ \bigsqcup_{b\in b_w}\{z\in\C:z^{f(w/v)}=b\}.
\]
\item[(ii)] Let $\pi$ be a unitary cusp on $\GL_n(\A_F)$. A \emph{weak base
change} of $\pi$ to $K$ is a unitary isobaric sum $S$ over $K$ of rank $n$
such that at almost every finite place $w$ of $K$, over $v$, the Satake
multiset of $S$ at $w$ is $\{a^{f(w/v)}:a\in a_{\pi,v}\}$.
\item[(iii)] A weak induction or weak base change is \emph{exact} if the
local parameters agree at every place: the parameter of $S$ at $v$ is
$\bigoplus_{w\mid v}\Ind_{W_{K_w}}^{W_{F_v}}\mathrm{rec}(\sigma_w)$,
respectively the parameter of $S$ at $w$ is
$\mathrm{rec}(\pi_v)|_{W_{K_w}}$, at finite places with the commuting
$\SL_2(\C)$ retained, and at infinity for compatible embeddings.
\end{enumerate}
\end{definition*}

For a unitary cusp $\sigma$ over $K$ let $P(\sigma)$ be the collection over
$\Q$ with $P(\sigma)_v=\bigoplus_{w\mid v}\Ind_{W_{K_w}}^{W_{\Q_v}}
\mathrm{rec}(\sigma_w)$.

\begin{hypothesis}[$\mathrm{SA}_{10}$]\label{hyp:SAten}
The following hold.
\begin{enumerate}
\item[($\mathcal I$)] For every number field $K$ and unitary cuspidal
$\sigma$ over $K$ there exists a unitary isobaric sum over $\Q$ whose
unramified parameters equal $P(\sigma)_v$ at almost every $v$.
\item[($\mathrm W_{10}$)] For every finite extension $K/F$ of number
fields, every unitary cusp over $K$ has a weak induction to $F$, and every
unitary cusp over $F$ has a weak base change to $K$.
\item[(GAM)] For every finite extension $K/F$ of number fields, every weak
induction to $F$ of a unitary cusp over $K$ is exact, and every weak base
change to $K$ of a unitary cusp over $F$ is exact.
\item[($\mathcal P$)] For every number field $F$ and every finite extension
$K/F$, there is a unitary isobaric sum $A_K$ over $F$ such that at almost
every finite $v$,
$\det(1-Xa_{A_K,v})=\prod_{w\mid v}(1-X^{f(w/v)})$.
\item[(H-a)] For every number field $F$ and every irreducible Artin
representation $V\ne0$ of $G_F$ there is a unitary cusp $\pi$ over $F$ with
$\mathrm{rec}(\pi_v)\simeq(V|_{W_{F_v}},0)$ at every finite place $v$ and
every embedding of $\overline F$ into $\overline{F_v}$ over $F$, and whose
parameter at every archimedean place is the following restriction of $V$.
At a real place $w$ let $c_w\in G_F$ be the complex conjugation attached to
an embedding over $w$, and let $n_\pm$ be the dimensions of the $\pm1$
eigenspaces of $V(c_w)$; the parameter of $\pi_w$ is
$\mathbf 1^{n_+}\oplus\sgn^{n_-}$. At a complex place the parameter of
$\pi_w$ is the trivial representation of $W_\C=\C^\times$ of dimension
$\dim V$.
\item[(H-b)] For every finite extension $K/F$, every real $x$ and every
cuspidal $\pi$ over $K$, respectively over $F$, such that
$\pi\otimes|\det|^{-x}$ is unitary, the cusp $\pi\otimes|\det|^{-x}$ has an
exact weak induction to $F$, respectively an exact weak base change to $K$,
and the transfer of $\pi$ is obtained by twisting every constituent of that
sum by $|\det|^x$.
\end{enumerate}
\end{hypothesis}

Here ($\mathcal P$) is stated simultaneously over all number fields.
For the implication below we need only the indicated part of
Hypothesis~\ref{hyp:SAten}.
The name ($\mathrm W_{10}$) avoids a clash with
Hypothesis~\ref{hyp:W}, to which it is unrelated. Assertion (H-a) is the
strong Artin conjecture over every number field with matching at every
place. Only (H-a), and only for two-dimensional $V$, is used below.

\begin{proposition}\label{prop:SAcompare}
\begin{enumerate}
\item Hypothesis~\ref{hyp:SA} implies (H-a) and ($\mathcal P$).
\item Assertion (H-a) implies ($\mathcal P$). It also implies, for every
number field $F$ and every irreducible Artin representation $r$ of $G_F$ of
dimension $n\ge1$, the existence of a cuspidal $\Pi$ on $\GL_n(\A_F)$
corresponding to $r$ at every place, which determines $r$ up to
isomorphism. For $n\ge2$ the completed $L(s,\Pi)$ is entire and satisfies a
functional equation.
\end{enumerate}
\end{proposition}

\begin{proof}
The normalization of the local correspondence in Hypothesis~\ref{hyp:SA}
is not fixed by its statement. Its conventions are those of
Section~\ref{sec:targets}, with arithmetic Frobenius. We interpret them, as
in the subsection ``From a weak match to all places'' of
Section~\ref{sec:finite}: $r$ corresponds to $\Pi$ at a finite place
exactly when $r^\vee$ corresponds to $\Pi$ in the geometric normalization.
In degree one this is forced. The two reciprocity maps differ by
inversion on $F_v^\times$, so a character corresponds to its inverse.
At a real place the parameter $\sgn^{e_1}\oplus\sgn^{e_2}$ of
an Artin representation is self-dual, and at a complex place it is
trivial. Moreover $r\mapsto r^\vee$ is a bijection on irreducible Artin
representations of each dimension. Since $r(c_w)$ is an involution,
$r^\vee(c_w)=r(c_w)^{-\mathsf T}=r(c_w)^{\mathsf T}$ has the same
eigenspace dimensions as $r(c_w)$. Hence the statement of (SA1)
restricted to irreducible $r$ does not depend on the normalization: if it
is written in the other normalization one applies it to $r^\vee$ and gets
the same $\Pi$.

(1) Let $V$ be irreducible. Apply (SA1) to $V$ or $V^\vee$, according to
the normalization, to get a cuspidal $\Pi$ with
$\mathrm{rec}(\Pi_v)\simeq(V|_{W_{F_v}},0)$ at every finite $v$, the
monodromy of an Artin parameter being zero. At an archimedean place
$\Pi_w$ corresponds to the restriction of $V$ to the Weil group,
which is $\mathbf 1^{n_+}\oplus\sgn^{n_-}$ at a real place and trivial at a
complex place. The representation $\Pi$ is unitary because an isobaric sum
in (SA1) is a sum of unitary cuspidal representations. This is (H-a). For
($\mathcal P$) apply (SA1) to $\Ind_{G_K}^{G_F}\mathbf 1$. This
representation is self-dual, so the normalization plays no role. At
almost every $v$ the resulting sum is spherical with Satake parameters the
eigenvalues of $\Ind_{G_K}^{G_F}\mathbf 1(\Frob_v)$. By Mackey's formula, as
in the proof of Theorem~\ref{thm:condreverse}(3) with the trivial character,
$\det(1-X\Ind_{G_K}^{G_F}\mathbf 1(\Frob_v))=\prod_{w\mid v}(1-X^{f(w/v)})$
at every $v$ unramified in the Galois closure of $K/F$. This is
($\mathcal P$).

(2) Decompose $\Ind_{G_K}^{G_F}\mathbf 1$ into irreducibles and take the
multiset of the unitary cusps given by (H-a) for them. At almost every $v$
the Satake multiset is the union of the Frobenius eigenvalue multisets, so
the Mackey identity just used gives ($\mathcal P$). For irreducible $r$
apply (H-a) to $r^\vee$ and interpret the result in the arithmetic normalization,
as above. The representation $\Pi$ determines $r$ by Chebotarev, as in the
proof of Theorem~\ref{thm:level}. For $n\ge2$ the representation $\Pi$ is
cuspidal and the last assertion is \cite[Theorem 13.8, p.~179]{GJ72}, and
for $n=2$ also
\cite[Theorem 11.1]{JL}.
\end{proof}

Neither hypothesis is known to imply the other. The condition on zeros of (SA1)
is the Riemann hypothesis for every Artin $L$-function. The ``if''
direction of (SA2), with (SA1), implies, in rank two, the forward conjecture (C4) (see the
remark after Theorem~\ref{thm:backward}). Neither is a consequence of
Hypothesis~\ref{hyp:SAten} as far as we know. Conversely, ($\mathcal I$),
($\mathrm W_{10}$), (GAM) and (H-b) concern \emph{all} unitary cusps,
including Maass forms whose Laplace eigenvalue is not $1/4$. By (SA2)
these are not attached to Artin representations, and
Hypothesis~\ref{hyp:SA} says nothing about them. So Hypothesis~\ref{hyp:SA}
gives in full only (H-a) and ($\mathcal P$); it gives ($\mathcal I$),
($\mathrm W_{10}$), (GAM) and (H-b) only for cusps of Artin type at infinity,
through (SA2), (SA1) applied to induced and restricted representations, and
\cite{JS81}. Hypothesis~\ref{hyp:SAten} gives the parts of
(SA1) for irreducible $r$, except the condition on zeros. It gives no part of (SA2) beyond the trivial
``only if''.
The common part (H-a) suffices for the backward direction, and in fact
only the following consequence of it is used:
\begin{equation}\label{eq:backinput}
\text{every irreducible two-dimensional Artin representation of }G_F
\text{ has a cuspidal match.}
\end{equation}
This is the second assertion of Conjecture~\ref{conj}.

\subsection{From strong Artin to forms of eigenvalue \texorpdfstring{$1/4$}{1/4}}\label{ssec:backthm}
\sectionopening{In this subsection, we construct an eigenform at the least level $\nn_r$ for every weight satisfying \eqref{eq:parity}. At weight zero the two scalar values $r(c_w)=\pm1_2$ give the two reflection signs in Theorem~\ref{thm:backward}.}

\begin{lemma}\label{lem:backpi}
Let $r$ be an irreducible two-dimensional Artin representation of $G_F$,
and assume (H-a) for the irreducible representation $r^\vee$ of $G_F$.
Then there is a unitary cuspidal representation $\pi$ of $\GL_2(\A_F)$,
unique up to isomorphism, with the following properties.
\begin{enumerate}
\item $\pi$ is a match for $r$. The identity
$\det(X-r(\Frob_v))=X^2-b_vX+d_v$ holds at every $v$ at which $r$ is
unramified, and $\pi_v$ is unramified exactly where $r$ is.
\item At every finite $v$,
$L_v(s,\pi)^{-1}=\det(1-r(\Frob_v)q_v^{-s}\mid r^{I_v})$, the conductor
exponent $c(\pi_v)$ is the Artin conductor exponent $a_v$ of
\eqref{eq:art}, and $\pi_v$ and $r_v$ correspond in the sense of the
subsection ``From a weak match to all places'' of Section~\ref{sec:finite}.
\item At a real place $w$ let $(-1)^{e_1},(-1)^{e_2}$ be the eigenvalues of
$r(c_w)$. Then $\pi_w\simeq I(\sgn^{e_1},\sgn^{e_2})$. Thus $\pi_w$ is
$I(1,1)$, $I(\sgn,\sgn)$ or $I(1,\sgn)$ according as $r(c_w)$ is conjugate
to $1_2$, $-1_2$ or $\diag(1,-1)$.
\item At a complex place $\pi_w\simeq I(1,1)$.
\end{enumerate}
In particular $\pi$ is of type \eqref{eq:infty}, and $r$ is the Artin
partner of the match $(\pi,r)$ in the sense of Theorem~\ref{thm:level}.
\end{lemma}

\begin{proof}
The representation $r^\vee$ is irreducible, since a subspace is invariant
under $r$ exactly when its annihilator is invariant under $r^\vee$. Let
$\pi$ be the unitary cusp given by (H-a) for $V=r^\vee$. Its rank is
$\dim V=2$.

(1) Let $v$ be a finite place at which $\pi_v$ is spherical and $r$ is
unramified; this excludes only finitely many $v$. By the normalization of
spherical parameters and (H-a), the unramified representation
$r^\vee|_{W_{F_v}}$ satisfies
$\det(1-Xr^\vee(\Phi_v))=\det(1-Xa_{\pi,v})$. Since
$r^\vee(\Phi_v)=r(\Frob_v^{-1})^{-\mathsf T}=r(\Frob_v)^{\mathsf T}$, the
eigenvalues of $r(\Frob_v)$ are $\{\alpha_v,\beta_v\}$. Their product
$d_v=\omega_v(\varpi_v)$ is $\det r(\Frob_v)$, so \eqref{eq:match} holds at
almost every $v$. Uniqueness of $\pi$ is strong multiplicity one
\cite[Theorem 10.26]{Getz}. By Lemma~\ref{lem:fwdallv}, applied with any
$\nn$ outside which $\pi$ is unramified, $r$ corresponds to $\pi$ at every
place and has the properties of Theorem~\ref{thm:level}. Part (2) is
proved in the proof of Theorem~\ref{thm:level}, through the comparison of
\cite[Proposition 1.5]{MR} and Proposition~\ref{prop:lfn}. That proof
also gives $c(\pi_v)=a_v$, and $a_v=0$ exactly when $r$ is unramified at
$v$. Hence $\pi_v$ is unramified exactly where $r$ is. At such $v$, part
(2) gives the identity in (1), since $\alpha_v\beta_v\ne0$.

(3) We use the archimedean part of (H-a). The eigenvalues of
$r^\vee(c_w)=r(c_w)^{\mathsf T}$ are those of $r(c_w)$, so the parameter of
$\pi_w$ is $\sgn^{e_1}\oplus\sgn^{e_2}$. In the notation of
\cite[(3.2), p.~402]{Knapp} its constituents are $(\pm,0)$, with sign
$(-1)^{e_i}$. Under \cite[(3.4) and (3.5), p.~403]{Knapp} they give the
characters $\sgn^{e_i}\otimes|\cdot|^0$ of $\GL_1(\R)$. By the local
Langlands correspondence for $\GL_2(\R)$ \cite[Theorem 2, p.~403]{Knapp},
$\pi_w$ is the unique irreducible quotient
$J(\sgn^{e_1},\sgn^{e_2})$ of the unitarily induced representation
$I(\sgn^{e_1},\sgn^{e_2})$ \cite[(2.4) and Theorem 1(a), p.~400]{Knapp}.
Condition (2.5) there holds since both parameters $t$ vanish. Unitary
induction there is normalized induction as in \eqref{eq:infty}. The
induced representation is irreducible by Lemma~\ref{lem:arch}, which rests
on \cite[Theorem 5.11]{JL}. Hence $\pi_w\simeq I(\sgn^{e_1},\sgn^{e_2})$.

(4) At a complex place the parameter is the trivial two-dimensional
representation of $\C^\times$, that is $(0,0)\oplus(0,0)$ in
\cite[(4.4), p.~405]{Knapp}. By \cite[Theorem 5 and (4.5), p.~406]{Knapp}
and \cite[Theorem 4(a), p.~405]{Knapp}, $\pi_w$ is the irreducible quotient
of $I(1,1)$. The induced representation is irreducible by
Lemma~\ref{lem:arch}, which rests on \cite[Theorem 6.2]{JL}.

Parts (3) and (4) also follow from (1) alone, without the archimedean
part of (H-a). By Theorem~\ref{thm:level}, the match gives
\eqref{eq:infty}. The gamma-factor comparison of
Subsection~\ref{ssec:infinite} recovers at each real place the two signs
as an unordered pair, and they are the eigenvalues of $r(c_w)$ by the
table of Subsection~\ref{ssec:twosigns}.
\end{proof}

At a real place with $r(c_w)$ conjugate to $\diag(1,-1)$, the factor
$I(1,\sgn)$ is not a discrete series. Its parameter $\mathbf1\oplus\sgn$ is
reducible, whereas the discrete series $D_l$, $l\ge1$, of
\cite[(2.1a)--(2.1b), p.~399]{Knapp} have lowest weight $l+1\ge2$ and
irreducible parameters \cite[(3.3)--(3.4), pp.~402--403]{Knapp}. By
Lemma~\ref{lem:arch} its weights are the odd integers, each once. Its
Laplace eigenvalue $1/4$ is the value $\tfrac l2(1-\tfrac l2)$ at $l=1$. On a
cusp form of weight $1$ in this factor, the ladder identity
\eqref{eq:ladder} gives $\|X_-f\|^2=\langle(\Delta_1-1/4)f,f\rangle=0$, as in
the proof of Theorem~\ref{thm:odd}. So $y_w^{-1/2}f$ is holomorphic in the
variable at $w$. This is the sense in which $I(1,\sgn)$ is the limit of
discrete series of weight one.

Put $\nn_r=\prod_v\pp_v^{a_v}$, the Artin conductor of $r$, and define
weights at the real places $w$ by
\[
 k^r_w=\begin{cases}0,& r(c_w)\text{ scalar},\\ 1,&\text{otherwise}.\end{cases}
\]

\begin{theorem}\label{thm:backward}
Let $F$ be a number field. Assume Hypothesis~\ref{hyp:SA}, or (H-a) of
Hypothesis~\ref{hyp:SAten}, for the two-dimensional Artin representations
of $G_F$. In fact \eqref{eq:backinput} suffices. Let $r$ be an irreducible
two-dimensional Artin representation of $G_F$ and $\pi$ the cuspidal
representation of Lemma~\ref{lem:backpi}.
\begin{enumerate}
\item \textup{(Backward part of (C5).)} The representation $\pi$ contains an
Artin-type eigenform $\varphi$ of level $\nn_r$. It is of weight $k^r_w$ at
each real $w$ and spherical at each complex $w$, and for every
$v\nmid\nn_r$ it satisfies
$\det(X-r(\Frob_v))=(X-\alpha_v)(X-\beta_v)$. The support of $\nn_r$ is
exactly the set of places at which $\pi$ ramifies. Every two-dimensional
Artin representation of $G_F$ corresponds at every place to a unitary
isobaric sum over $F$, unique among unitary isobaric sums with the same good
Satake multisets almost everywhere. For reducible representations this
holds without any hypothesis.
\item \textup{(Backward part of (C7).)} Let $k=(k_w)$ be integers at the
real places with $\det r(c_w)=(-1)^{k_w}$ for every real $w$. Then $r$
arises in weight $k$. There is a classical eigenform $f$ of
Section~\ref{sec:classical} of weights $k$, spherical at the complex
places, with Laplace eigenvalues $1/4$ at the real and $1$ at the complex
places, character attached to $\det r$ and good eigenvalues
$\tr r(\Frob_v)$. It belongs to $\pi$, so $r$ corresponds to it at every
place. Where $k_w=0$, the reflection $S_w$ acts by the scalar $(-1)^e$,
$e\in\{0,1\}$, with $r(c_w)=(-1)^e1_2$. Its eigenvalues lie in $\Z[\zeta_M]$ for the exponent $M$
of $r(G_F)$.
\item \textup{(Part (C8)(ii).)} Such an $f$ exists at level $\nn_r$, and it
is unique up to a scalar among eigenforms of weight $k$ and level
$K_1(\nn_r)$ that match $r$. At $v\mid\nn_r$ the operator
\eqref{eq:cosets} acts on it by $\tr(\Frob_v\mid r^{I_v})$, the sum of the
Frobenius eigenvalues $\beta_v$ on $r^{I_v}$.
\end{enumerate}
\end{theorem}

\begin{proof}
By Proposition~\ref{prop:SAcompare}(1), Hypothesis~\ref{hyp:SA}
gives (H-a) in the ranks under consideration. For each irreducible
$r$ of dimension two, apply (H-a) to $r^\vee$ and use
Lemma~\ref{lem:backpi}(1) to obtain a cuspidal match for $r$.
As $r$ varies this gives \eqref{eq:backinput}.
Given \eqref{eq:backinput} directly, choose such a match
for each $r$. The proof of Lemma~\ref{lem:backpi} recovers all
its local assertions from the match alone.

(1) We build $\varphi$ as a pure tensor in $\pi=\bigotimes_v'\pi_v$
\cite[Proposition 9.1, p.~199]{JL}. At a real $w$,
$\pi_w=I(\sgn^{e_1},\sgn^{e_2})$ by Lemma~\ref{lem:backpi}(3). By
Lemma~\ref{lem:arch} it contains a line of weight $k^r_w$, because
$k^r_w\equiv e_1+e_2\pmod 2$: $e_1+e_2$ is even exactly when $r(c_w)$ is
scalar. At a complex $w$ take the spherical line of $I(1,1)$, again by
Lemma~\ref{lem:arch}. At a finite $v$, $c(\pi_v)=a_v$ by
Lemma~\ref{lem:backpi}(2). By the local newform theorem
\cite[Theorem 1.2.1, pp.~7--8]{Schmidt} the
$K_1(\pp_v^{a_v})$-fixed space of $\pi_v$ is a line; at $a_v=0$ it is the
spherical line. Let $\varphi$ be the corresponding nonzero vector in the
space of cusp forms realizing $\pi$.

We verify the conditions defining an Artin-type eigenform in
Subsection~\ref{ssec:target}. The function $\varphi$ is a smooth cusp
form, so it is continuous with vanishing constant terms. Its central
character $\omega$ is unitary. It is bounded, since cusp forms with
unitary central character are bounded by the rapid decrease in
\cite[proof of Proposition 10.6, p.~217]{JL}, as recalled in the subsection
``Growth and decomposition'' of Section~\ref{sec:classical}. The principal
congruence subgroup of level $\pp_v^{a_v}$ lies in $K_1(\pp_v^{a_v})$, so
$\varphi$ is invariant under the principal congruence subgroup of level
$\nn_r$. For $v\nmid\nn_r$ the local vector is spherical. By
Lemma~\ref{lem:old} with $c=m=0$ the operator \eqref{eq:cosets} acts on it by
$b_v=\alpha_v+\beta_v$, so $\varphi$ is a $T_v$-eigenfunction with Satake
parameters $\{\alpha_v,\beta_v\}$. These are the eigenvalues of
$r(\Frob_v)$ by Lemma~\ref{lem:backpi}(1), since $r$ is unramified at
$v\nmid\nn_r$ by \eqref{eq:art}. This gives the good polynomials.

The centre and the Casimir element at each embedding act by $0$ and $-1/2$.
The centre of the Lie algebra acts by $0$ because $\omega_\infty$ is trivial
on the connected component of the infinite centre, as noted after
\eqref{eq:infty}. Let $Z=E_{11}+E_{22}$ and use the notation of the proof of
Lemma~\ref{lem:arch}. Since $E_{11}^2+E_{22}^2=(H^2+Z^2)/2$, the Casimir
element is
\[
 \sum_{i,j}E_{ij}E_{ji}=\tfrac12\bigl(H^2+2(EF_-+F_-E)\bigr)+\tfrac12Z^2
 =\tfrac12C+\tfrac12Z^2 .
\]
At a real place $C$ acts by $-4\Delta_k$ by that proof. The Laplace
eigenvalue on every weight of $I(\sgn^{e_1},\sgn^{e_2})$ is $1/4$ there
(the value $1/4-s^2$ at $s=0$). So the Casimir element acts by
$-1/2$. At a complex place the two embeddings correspond to the two
commuting copies $T\mapsto T^\pm$ of the complexified Lie algebra used in
that proof. In each copy $[E^\pm,F_-^\pm]=H^\pm$, so
$\sum_{i,j}E^\pm_{ij}E^\pm_{ji}=\tfrac12\bigl((H^\pm)^2+4E^\pm F^\pm_--2H^\pm\bigr)
+\tfrac12(Z^\pm)^2$. On the spherical vector this is
$\tfrac12C^\pm=-\tfrac12\Delta_\C=-\tfrac12$, by the computation there and
the Laplace value $1$. Hence $\varphi$ is an Artin-type eigenform of
level $\nn_r$. The support of $\nn_r$ is $\{v:a_v>0\}=\{v:c(\pi_v)>0\}$,
the set of finite places at which $\pi$ ramifies.

For the last assertions let $R$ be a two-dimensional Artin representation.
If $R$ is irreducible, the representation $\pi$ above is a unitary isobaric
sum with one member, corresponding to $R$ at every place by
Lemma~\ref{lem:backpi}. If $R=\chi_1\oplus\chi_2$, global reciprocity
\cite[Ch.~V, Theorems 5.3 and 5.5]{CFT}, with uniformizers mapping to
arithmetic Frobenius, makes $\chi_1,\chi_2$ finite order Hecke characters
corresponding to the $\chi_i|_{W_{F_v}}$ at every place. The sum
$\{\chi_1,\chi_2\}$ then corresponds to $R$ at every place, since local
parameters of a sum are direct sums. No hypothesis is used in this
case. For uniqueness let $\Pi,\Pi'$ be unitary isobaric sums whose good
Satake multisets agree almost everywhere with the Frobenius eigenvalues of
$R$.

For each unitary cusp $\tau$ let $m_\tau$ be its multiplicity in $\Pi$
minus that in $\Pi'$. Then $\sum_\tau m_\tau b_v(\tau)=0$ at almost every
$v$, where $b_v(\tau)=\tr a_{\tau,v}$ is the sum of the Satake parameters of $\tau_v$;
these have modulus one at almost every $v$, since their union over the
members of $\Pi$ (or $\Pi'$) is the multiset of Frobenius eigenvalues of
$R$. The orthogonality
${\cal M}_F(b_v(\tau)\overline{b_v(\tau')})=\mathbf 1_{\tau\simeq\tau'}$
established in the proof of Proposition~\ref{prop:two} gives
$\sum_\tau m_\tau^2={\cal M}_F(0)=0$, so $\Pi=\Pi'$. Uniqueness is
proved here among unitary isobaric sums; for all automorphic
representations it follows from \cite{JS81}.

(2) By Lemma~\ref{lem:backpi}, $(\pi,r)$ is a match with Artin partner $r$.
Theorem~\ref{thm:level} applies. Under \eqref{eq:parity} the space of
classical forms of weights $k$ with the character attached to $\det r$ and
good eigenvalues $\tr r(\Frob_v)$ is nonzero at some level, with the
Laplace values $1/4$ and $1$. Its elements lie in $\pi$, by the paragraph
after Lemma~\ref{lem:old}. So they correspond to $r$ at every place, by
Lemma~\ref{lem:backpi}. The reflection sign is part of
Theorem~\ref{thm:level} (Subsection~\ref{ssec:twosigns}), and the
integrality is Corollary~\ref{cor:cycl}.

(3) For the weight $k$ in (2), consider any level
$\mathfrak m=\prod_v\pp_v^{m_v}$. By \eqref{eq:dimension}, the
simultaneous eigenspace with the prescribed central character is
nonzero exactly when
\[
 m_v\ge a_v\quad\text{for every finite }v,
 \qquad\text{equivalently}\qquad \nn_r\mid\mathfrak m .
\]
Indeed a single $m_v<a_v$ makes the local dimension zero,
regardless of the exponents elsewhere. At $\mathfrak m=\nn_r$
every factor is one, so the eigenspace is a line. By
Theorem~\ref{thm:level} the operator at $v\mid\nn_r$ acts on it by
$\tr(\Frob_v\mid r^{I_v})$. Now let $f'$ be any eigenform of weights $k$ and
level $K_1(\nn_r)$, with character $\chi'$ and good eigenvalues $b'_v$, that
matches $r$, that is
$X^2-b'_vX+\chi'(\pp_v)=\det(X-r(\Frob_v))$ for almost all $v$. By the paragraph after
Lemma~\ref{lem:old}, $f'$ lies in exactly one cuspidal representation
$\pi'$, with the good eigenvalues and the central character $\omega'$ of
$f'$. So $\pi'$ matches $r$, and $\pi'\simeq\pi$ by strong multiplicity one
\cite[Theorem 10.26]{Getz}. By Lemma~\ref{lem:adel},
$\chi'(\pp_v)=\omega_v(\varpi_v)$ for every $v\nmid\nn_r$, so $\chi'$ is
the character attached to $\det r$. The eigenvalues of $f'$ at
$v\nmid\nn_r$ are those of $\pi$, namely $\tr r(\Frob_v)$. So $f'$ lies
in the same line.
\end{proof}

\begin{corollary}\label{cor:backQ}
Let $F=\Q$, and assume \eqref{eq:backinput} for $\Q$. Let
$r\colon G_\Q\to\GL_2(\C)$ be irreducible with $\det r(c)=1$, Artin
conductor $N$, and $\psi$ the Dirichlet character modulo $N$ with
$\psi(p)=\det r(\Frob_p)$ for $p\nmid N$. Then there is a Maass form $f$
of eigenvalue $1/4$ on $\Gamma_0(N)$ with character $\psi$, in the sense of
Subsection~\ref{ssec:target}, with the following properties.
\begin{enumerate}
\item $r(c)=(-1)^e1_2$ for $e\in\{0,1\}$, and $f(-\overline z)=(-1)^ef(z)$.
\item $f$ is an eigenform of every $T_n$, $n\ge1$, with eigenvalues $b_n$. At
every prime $p$ the Frobenius eigenvalues on $r^{I_p}$ are the nonzero roots
of $X^2-b_pX+\psi(p)$, where $\psi(p)=0$ for $p\mid N$.
\item Write $f(x+iy)=\sum_{n\ne0}a_n(y)e(nx)$ with $e(x)=e^{2\pi ix}$. Then
$a_1\not\equiv0$, and for $n\ge1$
\[
 a_n(y)=n^{-1/2}b_n\,a_1(ny),\qquad a_{-n}=(-1)^ea_n .
\]
Thus relative to $W=a_1$ the $n$th coefficient is $b_n$ and $b_1=1$.
\item $f$ is unique up to a scalar among forms of eigenvalue $1/4$ on
$\Gamma_0(N)$ with character $\psi$ and eigenvalues $\tr r(\Frob_p)$ at
$p\nmid N$.
\end{enumerate}
\end{corollary}

\begin{proof}
Since $r(c)$ is an involution with determinant $1$, it is $\pm1_2$. Apply
Theorem~\ref{thm:backward}(2), (3) with $k=0$, which satisfies
\eqref{eq:parity}. Over $\Q$ the classical form of level $K_1(N)$ is one
function $f=f_{(1)}$ on $\HH$. By the rational case in the subsection
``Hecke operators and the rational case'' of Section~\ref{sec:classical},
$f(\gamma z)=\chi(d)f(z)$ on $\Gamma_0(N)$, where $\chi$ is the
Dirichlet character attached to $\det r$, that is $\psi$. The two cusp
conditions agree there, and polynomial growth holds in every cusp
strip. Moreover $\Delta_0=-y^2(\partial_x^2+\partial_y^2)$ has eigenvalue
$1/4$. So $f$ is a Maass form of eigenvalue $1/4$. Part (1) is
the reflection computation of Subsection~\ref{ssec:twosigns} with $t=-1$.

(2) The operators \eqref{eq:T} over $\Q$ are the $H_p$ of that subsection,
and $H_n=T_n$ for all $n\ge1$, bad $n$ included. The form $f$ is an
$H_p$-eigenform for $p\nmid N$ by definition. It is one for $p\mid N$,
with eigenvalue $\tr(\Frob_p\mid r^{I_p})$, by
Theorem~\ref{thm:backward}(3). The relations $H_mH_n=H_{mn}$ for coprime
$m,n$ and $H_pH_{p^j}=H_{p^{j+1}}+\chi(p)H_{p^{j-1}}$ proved after
Corollary~\ref{cor:cycl} make $f$ an eigenform of every $H_n$. For
$p\nmid N$ the roots of $X^2-b_pX+\psi(p)$ are the eigenvalues of
$r(\Frob_p)$. For $p\mid N$ we have $\dim r^{I_p}\le1$, since $a_p>0$. If
$r^{I_p}=0$ then $b_p=0$ and there are no nonzero roots. If
$\dim r^{I_p}=1$ then $b_p$ is the eigenvalue on $r^{I_p}$, a root of
unity, and it is the nonzero root of $X^2-b_pX$.

(3) Since $f$ is smooth and $1$-periodic, its Fourier series converges
absolutely, and $a_0=0$ by the cusp condition at $\infty$. For $ad=n$ and
$z=x+iy$,
\[
 \sum_{j\bmod d}f\Bigl(\frac{az+j}{d}\Bigr)
 =\sum_k a_k\Bigl(\frac{ay}d\Bigr)e\Bigl(\frac{kax}{d}\Bigr)
   \sum_{j\bmod d}e\Bigl(\frac{kj}d\Bigr)
 =d\sum_m a_{dm}\Bigl(\frac{ay}{d}\Bigr)e(amx).
\]
In $H_nf$ the frequency $1$ occurs only for $a=m=1$, $d=n$, with
coefficient $n^{-1/2}\cdot n\,a_n(y/n)$. Comparing with $H_nf=b_nf$ gives
$b_na_1(y)=n^{1/2}a_n(y/n)$, that is $a_n(y)=n^{-1/2}b_na_1(ny)$. Part (1)
gives $\sum_na_n(y)e(-nx)=(-1)^e\sum_na_n(y)e(nx)$, so
$a_{-n}=(-1)^ea_n$. If $a_1\equiv0$ then every $a_n$ vanishes and $f=0$,
which is impossible. Hence $a_1\not\equiv0$.

(4) This is Theorem~\ref{thm:backward}(3), translated by the rational case
of Section~\ref{sec:classical}, which identifies such forms with
classical forms of level $K_1(N)$ and weight $0$.
\end{proof}

\paragraph{Remark (the route of the formalization).}
The formalization obtains $\pi$ by applying its strong Artin hypothesis to the
contragredient $r^\vee$, as in Lemma~\ref{lem:backpi}. This is forced by its
geometric normalization. It then takes the automorphic representation
given there, notes that it has one cuspidal member of rank two with
infinitesimal character $0$ at every embedding, and picks a vector of prescribed archimedean type
in it (the Artin-type vector of (C5) comes, in the formalization, from its other hypotheses). For (C7) and (C8) it passes through a correspondence
between matches almost everywhere and matches at every place. Here this
is Lemma~\ref{lem:fwdallv} together with Theorem~\ref{thm:level}. No
converse theorem enters.

\paragraph{Remark (the converse-theorem route).}
A route through Proposition~\ref{prop:twists}, which rests on the converse
theorem of Booker and Krishnamurthy \cite[Theorem 1.1]{BK}, would replace
automorphy by holomorphy of twisted functions. Hypothesis~\ref{hyp:SA} gives
some of this holomorphy. For a finite order idele class character $\chi$,
$r\otimes\chi$ is irreducible and Artin, so by (SA1) its completed
function is entire, with no poles since $\dim(r\otimes\chi)^{G_F}=0$. The
completed function of the sum in (SA1) equals $\Lambda_F(s,r,\chi)$ up to a
factor $cA^s$, the local factors agreeing at every place. For $F=\Q$ or an
imaginary quadratic field Theorem~\ref{thm:oneplace} obtains
this holomorphy from \cite[Theorem~1.1]{CompAH} and gives the match
independently of (SA1). Over $\Q$ even the untwisted function
suffices, by Corollary~\ref{cor:booker}. Over other fields
Proposition~\ref{prop:twists} needs twists by unitary characters of
infinite order, which are not Artin twists, and neither hypothesis
supplies them directly. Under Hypothesis~\ref{hyp:SAten} the holomorphy of
all twists is a consequence of the match, by
Proposition~\ref{prop:twists}(1)$\Rightarrow$(2), and not an assumption.

\paragraph{Remark (the forward part of (C5)).}
Part (C5) also contains (C4). This does not follow from
Hypothesis~\ref{hyp:SAten}, but the ``if'' direction of (SA2), with (SA1),
implies it. Indeed let $\varphi$ be an Artin-type eigenform of level
$\nn$. By Lemma~\ref{lem:fwdconstituent} it lies in a unitary cuspidal
$\pi$ of type \eqref{eq:infty}, unramified with Satake parameters
$\{\alpha_v,\beta_v\}$ at every $v\nmid\nn$. By
\cite[(3.4), (3.5) and Theorem 2, p.~403]{Knapp} and \cite[(4.5) and
Theorem 5, p.~406]{Knapp}, with the irreducibility of
Lemma~\ref{lem:arch}, the archimedean parameters of $\pi$ are
$\sgn^{e_1}\oplus\sgn^{e_2}$ and the trivial representation. These are
trivial on $\C^\times$. By (SA2), $\pi$ comes from a two-dimensional $r$,
irreducible by (SA1) since $\pi$ is cuspidal. At $v\nmid\nn$ the factor
$\pi_v$ is spherical, so the parameter of $r$ at $v$ is unramified, and the
Satake parameters are its Frobenius eigenvalues. This is (C4).

\paragraph{What does not follow.}
Under Hypothesis~\ref{hyp:SAten} the forward part (C4) of (C5) does not
follow, as just explained. Nor does the forward part of (C7), that every
eigenform with the distinguished Laplace values has a match, nor its
Selberg and Ramanujan parts. Corollary~\ref{cor:backQ} gives the converse
part of (C2) except the Fricke pseudo-eigenvalue $\eta$, which is not
treated here. The existence part ``such newforms exist'' of (C2) is
Proposition~\ref{prop:signs} and needs no hypothesis. Uniqueness up to
conjugacy of the Artin partner in (C5) is Theorem~\ref{thm:level} and
needs no hypothesis. Part (C8)(i) is Theorem~\ref{thm:level} for a given match.
The uniqueness in Theorem~\ref{thm:backward}(1) is proved among unitary
isobaric sums; among all automorphic representations it rests on
\cite{JS81}. Part (C1), the integrality and Ramanujan parts of (C2), and
(C3) do not follow from Hypothesis~\ref{hyp:SAten}. Under
Hypothesis~\ref{hyp:SA}, the forward part of (C7) follows in the same way
as (C4).

\subsection{Ramanujan and Selberg assertions from companion theorems}\label{ssec:ramsel}
\sectionopening{In this subsection, we deduce the finite-place bounds from Theorem~\ref{hyp:Ram} and the Selberg bound from Theorem~\ref{hyp:Sel}. Theorem~\ref{thm:ramsel} records the dependence of each assertion.}

Write (C2e) for the bound $|b_n|\le d(n)$ in part (C2) of
Conjecture~\ref{conj:target}, (C3c) for the assertion in part (C3) that
$\pi$ is tempered at every place, (C7e) for the part of (C7) marked
\emph{Selberg} and (C7f) for the part of (C7) marked \emph{Ramanujan}.
The finite-place assertions follow by applying the Ramanujan theorem
below. For (C7e) we apply \cite[Theorem~8.43 and Lemma~8.20]{CompSel} to the weak products of \cite[Corollary~9.4]{CompSel}, as in Section~\ref{sec:masterproof}. Neither step uses Hypothesis~\ref{hyp:LGglob}.

\paragraph{Conventions.}
Let $v$ be a place of a number field $F$ and $\sigma$ an irreducible
admissible representation of $\GL_n(F_v)$ (a $(\mathfrak g,K_v)$-module if
$v\mid\infty$) with unitary central character. It is \emph{tempered} if
its $K_v$-finite matrix coefficients (for $v\mid\infty$, those of its
unitary globalization when $\sigma$ is unitary, \cite[p.~399]{Knapp}) lie in $L^{2+\ve}(Z\backslash\GL_n(F_v))$
for every $\ve>0$, $Z$ the centre; see \cite[(2.3.1), (2.3.3)]{Wed} at
finite places and \cite[p.~401]{Knapp} at infinite places. At a finite $v$
where $\sigma$ has a nonzero $\GL_n(\OO_v)$-fixed vector, $\sigma$ is the
unramified constituent of the normalized induction from unramified
characters $\chi_1,\dots,\chi_n$ of $F_v^\times$, unique up to order
\cite[(4.1.1), (4.1.3)]{Wed}. Its \emph{normalized Satake parameters} are
the $\chi_i(\varpi_v)$. For $n=2$ and $\sigma=\pi_v$ infinite dimensional
these are the $\alpha_v,\beta_v$ of Section~\ref{sec:targets}, with
$b_v=\alpha_v+\beta_v$ and $d_v=\alpha_v\beta_v$, by
Lemma~\ref{lem:ramselfin}(1) below.

\begin{theorem}[$\mathrm{Ram}$]\label{hyp:Ram}
Applying \cite[Theorem~112.4]{CompRam} with \cite[Theorem~28.1]{CompCover},
for every number field $F$, every $n\ge1$ and every irreducible cuspidal
automorphic representation $\pi$ of $\GL_n(\A_F)$ with unitary central
character, at each spherical finite place all the normalized Satake
parameters of $\pi$ have modulus one. For $n=2$ the component $\pi_v$ is
tempered at every finite place $v$, including the ramified ones.
\end{theorem}
\begin{proof}
Applying \cite[Theorem~112.4]{CompRam} at the rational prime below $v$, we obtain two conclusions.
Its class of cuspidal representations has unitary central character.
The first conclusion gives the asserted normalization at every spherical
place above this prime. The second covers all finite places above it
in rank two. For (X) we apply \cite[Theorem~28.1]{CompCover} separately at each prime. No uniform choice
of the thinness parameter across primes is required.
\end{proof}

\begin{theorem}[$\mathrm{Sel}$]\label{hyp:Sel}
Applying (SH) of \cite[Theorem~194.1]{CompBI} and \cite[Corollary~9.4]{CompSel}, for every number field $F$ every cuspidal automorphic representation
$\pi$ of $\GL_2(\A_F)$ with unitary central character is tempered at every
infinite place of $F$.
\end{theorem}

\begin{proof}
Applying (SH) of \cite[Theorem~194.1]{CompBI} and \cite[Theorem~1.1(2)]{CompBI} gives
strong restriction and induction for every finite extension and every
exponent set, that is, BI of \cite[Definition~8.10]{CompSel}; by
Lemma~8.11 there this gives $\mathrm{FA}^{-}$, in particular part (I)
for every finite extension $K/\Q$. Applying \cite[Corollary~9.4]{CompSel}, for unitary isobaric sums $\Pi,\Pi'$ over $\Q$ of ranks
$N,N'$ there is an isobaric sum $\boxplus_iB_i|\det|^{x_i}$ over $\Q$ of
rank $NN'$, with $B_i$ unitary cusps and $x_i\in\R$, whose Satake
multiset at almost every prime is the multiset of pairwise products of
those of $\Pi$ and $\Pi'$. This is precisely the weak product required in
\cite[Definition~8.7]{CompSel}. \cite[Theorem~8.43]{CompSel} allows
real shifts $x_i$ and an exceptional finite set depending on the pair;
its proof removes the shifts by Lemma~8.4 there, applied to
Theorem~\ref{hyp:Ram}. Applying Theorem~8.43 over $\Q$ to these weak
products, every unitary cusp over $\Q$ is tempered at the real place. For $\pi$ over $F$,
part (I) for $F/\Q$ gives an isobaric datum $Y=\boxplus_iB_i|\det|^{x_i}$ over $\Q$,
with $B_i$ unitary cusps and $x_i\in\R$, whose Satake multiset is
$\mathrm{Ind}_p((c(\pi,w))_{w\mid p})$ at almost all primes $p$ (in the
notation of \cite[Definition~8.5]{CompSel}). At such a $p$
at which $\pi$ and every $B_i$ are unramified, Theorem~\ref{hyp:Ram} gives
modulus one for the roots of $\pi$ at the places above $p$, hence for every
induced root, and for the roots of every $B_i$. So $p^{-x_i}=1$ and $x_i=0$
for every $i$, and $Y$ is a unitary isobaric sum whose constituents are
tempered at the real place by the rational result. Applying Lemma~8.20
there to $\pi$ and $Y$, whose grouped Euler polynomials agree outside a
finite set, as in the proof of Proposition~8.54 there, gives archimedean
temperedness in rank two over every number field $F$, which is the
assertion.
\end{proof}

Applying \cite[Lemma~8.4]{CompSel} to Theorem~\ref{hyp:Ram} gives
$\mathrm{UR}(k_0)$ for every number field $k_0$, since outside finitely
many places every cuspidal representation is spherical.
Applying \cite[Theorem~8.12(1)]{CompSel} with $n=2$ and FA
(Definition~8.5 there) gives the same conclusion, using its
zero-order theorem (Theorem~7.11). The proof above uses
Theorem~8.43 and Lemma~8.20 there instead, which need only the weak products over $\Q$
of Corollary~9.4 there and part (I) for $K/\Q$.
Throughout, $I(\mu_1,\mu_2)$ is the normalized principal series of
Section~\ref{sec:targets}. Over $\R$ it is the representation
$\rho(\mu_1,\mu_2)$ on the space $B(\mu_1,\mu_2)$ of \cite[\S5]{JL} and
the representation $I(\mu_1,\mu_2)$ of \cite[(2.4)]{Knapp}, since all three
are normalized (unitary) inductions. Over $\C$ the same holds with
\cite[(4.2)]{Knapp}, and over a $p$-adic field with
$\rho(\mu_1,\mu_2)$ in \cite[\S3]{JL} and $\mu_1\times\mu_2$ in \cite[\S2.2]{Wed}.

\begin{lemma}\label{lem:ramselfin}
Let $v$ be a finite place, $\sigma$ an infinite dimensional irreducible
admissible representation of $\GL_2(F_v)$ with unitary central character
$\omega_v$, $c=c(\sigma)$ its conductor exponent and $q=q_v$. Write
$L(s,\sigma)^{-1}=(1-\alpha_1q^{-s})(1-\alpha_2q^{-s})$, padding with
zeros, and $b=\alpha_1+\alpha_2$.
\begin{enumerate}
\item If $c=0$ then $\sigma\cong I(\chi_1,\chi_2)$ is irreducible with
$\chi_1,\chi_2$ unramified, $\{\alpha_1,\alpha_2\}=\{\chi_1(\varpi_v),
\chi_2(\varpi_v)\}$ is the set of normalized Satake parameters, and
$\alpha_1\alpha_2=\omega_v(\varpi_v)$.
\item If $c>0$ then at most one $\alpha_i$ is nonzero. If $\sigma$ is a
special representation, a nonzero $\alpha_i$ has modulus $q^{-1/2}$. If
$\sigma$ is tempered, every nonzero $\alpha_i$ has modulus $1$ or
$q^{-1/2}$. In particular $|b|\le1$ when $c>0$ and $\sigma$ is tempered.
\end{enumerate}
\end{lemma}

\begin{proof}
Every infinite dimensional irreducible admissible $\sigma$ is an
irreducible principal series $I(\mu_1,\mu_2)$, $\mu_1\mu_2^{-1}\ne|\cdot|^{\pm1}$,
a special representation $\chi\mathrm{St}$, which is the infinite dimensional
constituent $\sigma(\chi|\cdot|^{1/2},\chi|\cdot|^{-1/2})$ of
$I(\chi|\cdot|^{1/2},\chi|\cdot|^{-1/2})$, or supercuspidal
\cite[p.~6]{Schmidt}, \cite[p.~67]{JL}. Their conductor exponents are
$c(\mu_1)+c(\mu_2)$, $1$ if $\chi$ is unramified and $2c(\chi)\ge2$
otherwise for the first two types \cite[table on p.~8]{Schmidt}. An unramified
representation of $\GL_2(F_v)$ is not supercuspidal \cite[(4.1.3),
(4.1.4)]{Wed}. Their $L$-factors are $L(s,\mu_1)L(s,\mu_2)$
\cite[Proposition~3.5, p.~68]{JL}; $L(s,\chi|\cdot|^{1/2})$ if $\chi$ is
unramified and $1$ otherwise \cite[Proposition~3.6, p.~70]{JL}; and $1$
\cite[p.~54]{JL}. Here $L(s,\mu)=(1-\mu(\varpi_v)q^{-s})^{-1}$ for
unramified $\mu$ and $1$ otherwise.

(1) If $c=0$, the table leaves only $\sigma\cong I(\mu_1,\mu_2)$ with
$c(\mu_1)=c(\mu_2)=0$. The roots are $\mu_i(\varpi_v)$ and the central
character is $\mu_1\mu_2$. Since the segments $\{\mu_1\},\{\mu_2\}$ are
not linked, $I(\mu_1,\mu_2)$ is the representation attached to them in
\cite[(2.2.9)(2)--(4)]{Wed}, so by the uniqueness there and
\cite[(4.1.3)]{Wed} the $\mu_i$ are the $\chi_i$ of the conventions, up to
order.

(2) Let $c>0$. A supercuspidal has no root. A special representation has
at most the root $\chi(\varpi_v)q^{-1/2}$, and its central character is
$\chi^2$. Write $|\chi|=|\cdot|^{u}$ with $u\in\R$. Unitarity of
$\chi^2$ gives $u=0$, so the root has modulus $q^{-1/2}$. For
$\sigma\cong I(\mu_1,\mu_2)$ irreducible, $c>0$ forces some $\mu_i$ to be
ramified, so at most one root $\mu_j(\varpi_v)$ survives. If $\sigma$ is
tempered, then $\sigma=\mu_1\times\mu_2$ with unlinked segments of length
one, and \cite[(2.3.6), (2.3.7)]{Wed} shows that each $\mu_i$ is square
integrable as a representation of $\GL_1(F_v)$, that is, unitary. Hence
$|\mu_j(\varpi_v)|=1$.
\end{proof}

\begin{lemma}\label{lem:ramselarch}
\leavevmode
\begin{enumerate}
\item Let $\sigma$ be an infinite dimensional irreducible admissible
$(\mathfrak g,\mathrm O(2))$-module of $\GL_2(\R)$ on which
$\R_{>0}\cdot1_2$ acts trivially. Let $C$ be the Casimir element of the
proof of Lemma~\ref{lem:arch} and $\lambda(\sigma)$ the scalar by which
$-C/4$ acts. Then exactly one of the following holds.
\begin{enumerate}
\item[(P)] $\sigma\cong I(\sgn^{e_1}|\cdot|^{s},\sgn^{e_2}|\cdot|^{-s})$,
irreducible, for some $s\in\C$ and $e_i\in\{0,1\}$. Its weights are the
$k\equiv e_1+e_2\bmod2$, and $\lambda(\sigma)=1/4-s^2$. It is tempered if
and only if $s\in i\R$, and then $\lambda(\sigma)=1/4+|s|^2\ge1/4$.
\item[(D)] $\sigma\cong\sigma(\mu_1,\mu_2)$ in the notation of
\cite[Theorem~5.11]{JL}, with $\mu_1=\sgn^{e_1}|\cdot|^{p/2}$,
$\mu_2=\sgn^{e_2}|\cdot|^{-p/2}$, $p\ge1$ an integer and
$e_1+e_2\equiv p+1\bmod2$. Put $l=p+1\ge2$. The weights of $\sigma$ are
the $k$ with $|k|\ge l$ and $k\equiv l\bmod 2$, and
$\lambda(\sigma)=\tfrac l2(1-\tfrac l2)$. Moreover $\sigma$ is tempered.
\end{enumerate}
\item Let $\sigma$ be an infinite dimensional irreducible admissible
$(\mathfrak g,\mathrm U(2))$-module of $\GL_2(\C)$ with trivial central
character, having a nonzero $\mathrm U(2)$-fixed vector $u_0$, and
assume that $\sigma$ is the space of $\mathrm U(2)$-finite vectors of an
irreducible unitary representation. Let $C^\pm$ be the two Casimir
elements of the proof of Lemma~\ref{lem:arch}. Then $-C^+$ and $-C^-$
act on $u_0$ by the same scalar $1-4s^2$, $s\in\C$. If $\sigma$ is
tempered, then $s\in i\R$, so $1-4s^2=1+4|s|^2\ge1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By \cite[Theorem~5.11(vii), p.~111]{JL}, $\sigma$ is a
$\pi(\mu_1,\mu_2)$ or a $\sigma(\mu_1,\mu_2)$. Write
$\mu_i=\sgn^{e_i}|\cdot|^{s_i}$. The scalar $a1_2$ acts on $B(\mu_1,\mu_2)$,
hence on its constituents, by $\mu_1\mu_2(a)$. Triviality on
$\R_{>0}$ gives $s_2=-s_1$. By \cite[Theorem~5.11(ii), (iii)]{JL},
whenever $\mu_1\mu_2^{-1}(t)=t^p\sgn t$ with $p$ a nonzero integer, the
representation $\pi(\mu_1,\mu_2)$ is finite dimensional. Thus an infinite
dimensional $\pi(\mu_1,\mu_2)$ is the irreducible $I(\mu_1,\mu_2)$ of
Theorem~5.11(i) there, giving the form (P) with $s=s_1$. Its weights are
the $k\equiv e_1+e_2\bmod 2$, by the basis $\varphi_n$, $n\equiv e_1+e_2\bmod2$,
of $B(\mu_1,\mu_2)$ in \cite[Lemma~5.6, p.~107]{JL}. In the proof of that lemma the
weight vectors of the induced model are multiples of $y^{1/2+s}$ on
positive sections, so $\lambda(\sigma)=1/4-s^2$. This agrees with
\cite[Lemma~5.6(v), p.~107]{JL}: in our normalization $C=2D$ for the
element $D$ there, and the parameter $s$ there is our $2s$.

Temperedness in case (P). If $s\in i\R$, then $\sigma$ is the irreducible
$I(\sigma_1,\sigma_2)$ of \cite[(2.4)]{Knapp} with purely imaginary
$t_1=s$, $t_2=-s$, hence tempered by Langlands' description recalled in
\cite[p.~401]{Knapp}. Conversely, by \cite[Theorem~5.11(v)]{JL} we may
exchange $\mu_1,\mu_2$ and assume $\mathrm{Re}\,s\ge0$. Then
$(\sigma_1,\sigma_2)=(\mu_1,\mu_2)$ satisfies \cite[(2.5)]{Knapp}, and
since $I(\sigma_1,\sigma_2)$ is irreducible it equals its unique
irreducible quotient $J(\sigma_1,\sigma_2)$ of
\cite[Theorem~1(a), p.~400]{Knapp}. If $\sigma$ is tempered, then
\cite[p.~401]{Knapp} gives $\sigma\cong I(\sigma'_1,\dots,\sigma'_{r})
=J(\sigma'_1,\dots,\sigma'_{r})$ with all $t'_j$ purely imaginary. By
\cite[Theorem~1(c)]{Knapp}, $r=2$ and $(\sigma'_1,\sigma'_2)$ is a
permutation of $(\mu_1,\mu_2)$. Hence $s\in i\R$.

Case (D). By \cite[Theorem~5.11(ii), (iii)]{JL},
$\mu_1\mu_2^{-1}(t)=t^p\sgn t$ with $p$ a nonzero integer, and by
Theorem~5.11(vi) there we may exchange $\mu_1,\mu_2$ and assume $p\ge1$.
Since $\mu_1\mu_2^{-1}=\sgn^{e_1+e_2}|\cdot|^{2s_1}$ and
$t^p\sgn t=\sgn(t)^{p+1}|t|^p$, we get $s_1=p/2$ and
$e_1+e_2\equiv p+1\bmod2$. In the notation of
\cite[Lemmas~5.6, 5.7, pp.~107--108]{JL} the parameter is $p$ and the
difference of the sign exponents is $\equiv p+1$, so we are in
Lemma~5.7(ii) there, and $\sigma(\mu_1,\mu_2)$ is the space spanned by the
$\varphi_n$ with $|n|\ge p+1$, $n\equiv p+1\bmod 2$. By Lemma~5.6(i)
there $\varphi_n$ has rotation weight $\pm n$, and the set of weights is
symmetric, which gives the weights. As in case (P),
$\lambda(\sigma)=1/4-p^2/4=\tfrac l2(1-\tfrac l2)$.

$\sigma$ is tempered in case (D). By \cite[Theorem~1(b)]{Knapp},
$\sigma\cong J(\tau)$ for some data $\tau$ as in \cite[(2.2)--(2.4)]{Knapp}.
Suppose first $\tau=(\tau_1,\tau_2)$ with
$\tau_j=\sgn^{f_j}|\cdot|^{t_j}$, $\mathrm{Re}\,t_1\ge\mathrm{Re}\,t_2$. If
$I(\tau)$ is irreducible, then $\sigma\cong I(\tau)$ is a
$\pi(\tau_1,\tau_2)$, which is impossible by
\cite[Theorem~5.11(iv)]{JL}. Otherwise
$\tau_1\tau_2^{-1}(t)=t^q\sgn t$ with $q=t_1-t_2$ a nonzero integer
\cite[Theorem~5.11(i)]{JL}, and $q\ge1$ by the ordering. By
Theorem~5.11(ii) there, the unique proper invariant subspace of
$B(\tau_1,\tau_2)$ has a finite dimensional quotient. So the unique
irreducible quotient $J(\tau)$ is finite dimensional, again impossible.
Hence $\tau$ is a single block $D_j\otimes|\det(\cdot)|^t$ of
\cite[(2.2b)]{Knapp}, and $\sigma\cong D_j\otimes|\det(\cdot)|^t$. On
$a1_2$ with $a>0$ this acts by $a^{2t}$, so $t=0$. Thus $\sigma$ is
$I(\tau)$ for a block with purely imaginary exponent $t=0$, and it is
tempered by \cite[p.~401]{Knapp}. (Equivalently, the matrix coefficients
of $D_j$ are bounded and square integrable \cite[p.~400]{Knapp}.)

(2) We use a direct argument and no classification. By the proof of
Lemma~\ref{lem:arch}, $\sigma$ is the spherical constituent of some
$I(|\cdot|_\C^{s},|\cdot|_\C^{-s})$, whose spherical vector is $y^{1+2s}$
on the section $n(x)D(y)$. Both $C^\pm$ act on it as $-\Delta_\C$, so
by $-(1-4s^2)$. They act by the same scalars on $u_0$, which proves the
first assertion. The formula is even in $s$, so we may assume
$a=\mathrm{Re}(2s)\ge0$.

Let $(\hat\sigma,H)$ be the unitary representation and
$c(g)=\langle\hat\sigma(g)u_0,u_0\rangle$. This is a smooth function on
$\GL_2(\C)$, invariant under the centre and under $\mathrm U(2)$ on both
sides, with $c(1)=\|u_0\|^2\ne0$. Right differentiation gives
$R(X)c(g)=\langle\hat\sigma(g)\sigma(X)u_0,u_0\rangle$, so $c$ is an
eigenfunction of $R(-C^+)$ with eigenvalue $1-4s^2$. By the proof of
Lemma~\ref{lem:arch}, on functions invariant on the right under
$\mathrm U(2)$ and the centre, $C^+$ acts as $-\Delta_\C$ in the coordinates
$(x,y)$, $x=u+iv$. Hence $c$ is a function on hyperbolic space with
$\Delta_\C c=(1-4s^2)c$. Now $\Delta_\C=-\Delta_{\mathrm{LB}}$, where
$\Delta_{\mathrm{LB}}=y^2(\partial_u^2+\partial_v^2+\partial_y^2)-y\partial_y$
is the Laplace--Beltrami operator of the metric
$(du^2+dv^2+dy^2)/y^2$ of constant curvature $-1$. Left invariance under
$\mathrm U(2)$, the stabilizer of $o$, makes $c$ a function of the
geodesic distance $\rho$ from $o$. In geodesic polar coordinates the
radial part of $\Delta_{\mathrm{LB}}$ is
$\partial_\rho^2+2\coth\rho\,\partial_\rho$, and the volume element is
$\sinh^2\!\rho\,d\rho\,d\omega$. Put $w(\rho)=\sinh\rho\cdot c(\rho)$. Then
$\sinh\rho\,(c''+2\coth\rho\,c')=w''-w$, so the eigenvalue equation
becomes $w''=4s^2w$, with $w(0)=0$ and $w'(0)=c(1)$. Hence
\[
 c(\rho)=c(1)\,\frac{\sinh(2s\rho)}{2s\,\sinh\rho}
 \quad(s\ne0),\qquad c(\rho)=c(1)\,\frac{\rho}{\sinh\rho}\quad(s=0).
\]
Suppose $a>0$. Since $|\sinh(x+iy)|\ge|\sinh x|$ for real $x,y$, we get
$|c(\rho)|\ge\kappa e^{(a-1)\rho}$ for $\rho\ge\rho_0$, with some $\rho_0\ge1$ and $\kappa>0$.
The Haar measure of $Z\backslash\GL_2(\C)$ pushes forward to a multiple of
the hyperbolic volume, since the latter is the invariant measure on
$\GL_2(\C)/Z\,\mathrm U(2)$. For $0<\ve\le a$ this gives
\[
 \int_{Z\backslash\GL_2(\C)}|c|^{2+\ve}\ \gg
 \int_{\rho_0}^\infty e^{(2+\ve)(a-1)\rho}\sinh^2\!\rho\,d\rho
 \ \gg\int_{\rho_0}^\infty e^{((2+\ve)a-\ve)\rho}\,d\rho=\infty .
\]
Thus $\sigma$ is not tempered when $a>0$. If $\sigma$ is tempered, then
$\mathrm{Re}\,s=0$, that is $s\in i\R$.
\end{proof}

\begin{theorem}\label{thm:ramsel}
\leavevmode
\begin{enumerate}
\item[(a)] (C2e) holds. More precisely, for
every nonzero Maass form $f$ on $\Gamma_0(N)$ with character $\chi$, of
any eigenvalue, that is an eigenfunction of all $T_n$ with eigenvalues
$b_n$, $b_1=1$, one has $|b_n|\le d(n)$ for all $n\ge1$. At $p\mid N$
one has $b_{p^k}=b_p^k$ and $b_p\in\{0\}\cup\{|z|=1\}\cup\{|z|=p^{-1/2}\}$.
\item[(b)] (C3c) holds. The archimedean part of
(C3c) uses neither Theorem~\ref{hyp:Ram} nor Theorem~\ref{hyp:Sel} nor any of the three assertions.
\item[(c)] (C7e) holds, by Theorem~\ref{hyp:Sel}.
\item[(d)] (C7f) holds.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Setup.} Let $f$ be a nonzero classical form of Section~\ref{sec:classical}
over $F$, of level $\nn$, weights $k_w$, Laplace eigenvalues $\mu_w$ and
character $\chi$. By Lemma~\ref{lem:adel} its lift $\Phi$ is a cuspidal
automorphic vector whose central character $\omega$ has finite order, with
$\omega_v(\varpi_v)=\chi(\pp_v)$ for $v\nmid\nn$. By the decomposition
in Section~\ref{sec:classical} (with \cite[Propositions~10.6--10.9]{JL})
and the paragraph after Lemma~\ref{lem:old}, $f=\sum_i f_i$ with $f_i$
nonzero classical forms with the same level, weights, Laplace eigenvalues
and character, whose lifts lie in pairwise distinct irreducible cuspidal
$\pi_i$; if $f$ is a classical eigenform there is a single term. Each
$\pi_i$ has the unitary central character $\omega$, so the hypotheses
apply to it. Its local components are infinite dimensional
\cite[Proposition~11.1.1 and the preceding paragraph]{JL}. As in the last
paragraph of the proof of Theorem~\ref{thm:level}, the vectors of $\pi_i$
of the given weights, spherical at complex places and fixed by
$K_1(\nn)$, form the tensor product of the archimedean weight spaces with
the local spaces $V_v=\pi_{i,v}^{K_1(\pp_v^{m_v})}$, and the operator
\eqref{eq:cosets} at $v$ acts on the factor $V_v$ alone.

We use one elementary remark. If $X=V\otimes V'$ with $V$ finite
dimensional, $A$ is an operator on $V$ and $0\ne x\in X$ satisfies
$(A\otimes1)x=bx$, choose a linear form $\ell$ on $V'$ with
$u=(1\otimes\ell)x\ne0$. Then $Au=bu$, so $b$ is an eigenvalue of $A$.
The same argument applied to the projection onto a weight shows that if
$x$ has weight $k$ at a real place $w$, then the weight $k$ occurs in
$\pi_{i,w}$.

(a) Take $F=\Q$, $\nn=(N)$ and $k=0$. By the rational case in
Section~\ref{sec:classical}, $f_{(a)}(z)=f(z/a)$ defines a classical form
with character $\chi$ (extended by zero at $p\mid N$), and the operators
$T_p$ of Subsection~\ref{ssec:target} coincide with $H_p$ for every prime
$p$, including $p\mid N$, where $\chi(p)=0$. Since $f$ is a classical
eigenform, its lift lies in a single cuspidal $\pi$. The identities
$H_mH_n=H_{mn}$ for coprime $m,n$ and
$H_pH_{p^j}=H_{p^{j+1}}+\chi(p)H_{p^{j-1}}$ ($j\ge1$), proved in
Lemma~\ref{lem:Hn}, give
\begin{equation}\label{eq:ramselrec}
 b_{mn}=b_mb_n\ \ ((m,n)=1),\qquad
 b_{p^{j+1}}=b_pb_{p^j}-\chi(p)b_{p^{j-1}}\ \ (j\ge1),\qquad b_1=1 .
\end{equation}
It suffices to prove $|b_{p^k}|\le k+1$ for every prime power.

Let $p\nmid N$. Then $V_p=\pi_p^{\GL_2(\Z_p)}\neq0$, so $c(\pi_p)=0$, and by
Lemma~\ref{lem:old} with $m=c=0$, $H_p$ acts on $V_p$ by
$\alpha_1+\alpha_2$. By the remark, $b_p=\alpha_1+\alpha_2$. By
Lemma~\ref{lem:ramselfin}(1), $\alpha_1\alpha_2=\omega_p(p)=\chi(p)$ and the
$\alpha_i$ are the normalized Satake parameters, so $|\alpha_i|=1$ by
Theorem~\ref{hyp:Ram} with $n=2$. By induction on $k$,
\eqref{eq:ramselrec} gives
$b_{p^k}=\sum_{j=0}^{k}\alpha_1^{j}\alpha_2^{k-j}$. Indeed this holds for
$k=0,1$, and
$(\alpha_1+\alpha_2)\sum_{j=0}^{k}\alpha_1^{j}\alpha_2^{k-j}
-\alpha_1\alpha_2\sum_{j=0}^{k-1}\alpha_1^{j}\alpha_2^{k-1-j}
=\sum_{j=0}^{k+1}\alpha_1^{j}\alpha_2^{k+1-j}$. Hence $|b_{p^k}|\le k+1$.

Let $p\mid N$ and $m=\ord_pN\ge1$. Then \eqref{eq:cosets} has no extra term,
and by the remark $b_p$ is an eigenvalue of this operator on $V_p$. Since
$V_p\ne0$ we have $m\ge c=c(\pi_p)$ by \cite[Theorem~1.2.1]{Schmidt}. By
Lemma~\ref{lem:old}, the eigenvalues on $V_p$ are $0$ and the roots of
$X^2-bX+\omega_p(p)$ if $c=0$, and lie in $\{0,b\}$ if $c>0$, where
$b=\alpha_1+\alpha_2$ is formed from $L_p(s,\pi)$. If $c=0$ these roots are
the normalized Satake parameters by Lemma~\ref{lem:ramselfin}(1), of
modulus one by Theorem~\ref{hyp:Ram}. If $c>0$, $\pi_p$ is tempered by
Theorem~\ref{hyp:Ram} ($n=2$), and Lemma~\ref{lem:ramselfin}(2) gives
$b\in\{0\}\cup\{|z|=1\}\cup\{|z|=p^{-1/2}\}$. So $|b_p|\le1$ in all
cases. Since $\chi(p)=0$, \eqref{eq:ramselrec} gives $b_{p^k}=b_p^k$, and
$|b_{p^k}|\le1\le k+1$.

The value $|b_p|=p^{-1/2}$ occurs when $\pi_p$ is an unramified twist of
the Steinberg representation; the bound $|b_p|\le1$ at $p\mid N$ is all
that (C2e) requires.

(b) Let $g$ be a newform as in (C3), of level $N$ and character $\chi$:
either holomorphic of weight $k\ge1$, or a Maass form of eigenvalue
$1/4+t^2$ with $t\in\R$, in which case put $k=0$ and $g$ itself is the
weight-zero form. In the holomorphic case put $f(z)=y^{k/2}g(z)$. For
$\gamma\in\Gamma_0(N)$ with lower row $(c,d)$ one has
$f(\gamma z)=\chi(d)\big((cz+d)/|cz+d|\big)^{k}f(z)$, that is
$f|_k\gamma=\chi(d)f$. Moreover $f$ has polynomial growth and zero constant
terms at every cusp, and
$X_-^{(k)}f=y^{k/2+1}(\partial_y-i\partial_x)g=0$ by the Cauchy--Riemann
equations. By \eqref{eq:ladder} with the lower sign,
$\Delta_kf=\tfrac k2(1-\tfrac k2)f$. For $p\nmid N$ one computes
$H_pf=y^{k/2}p^{(1-k)/2}T^{\mathrm{hol}}_pg$, where
$T^{\mathrm{hol}}_pg(z)=p^{-1}\sum_{j\bmod p}g((z+j)/p)+p^{k-1}\chi(p)g(pz)$,
so $f$ is a classical eigenform. Its lift lies in a single cuspidal $\pi$
with the good Satake parameters of $g$, which is the $\pi$ of (C3) by
strong multiplicity one \cite[Theorem~10.26]{Getz}. Its central character
has finite order.

At finite places $\pi$ is tempered by Theorem~\ref{hyp:Ram} with $n=2$.
At the infinite place, $\pi_\infty$ contains the weight $k$ and
$\lambda(\pi_\infty)=1/4+t^2$ if $k=0$, and $\tfrac k2(1-\tfrac k2)$ if
$k\ge1$, by Lemma~\ref{lem:arch}. Apply
Lemma~\ref{lem:ramselarch}(1). If $k=0$, case (D) is excluded because
its weights satisfy $|k|\ge2$. In case (P), $1/4-s^2=1/4+t^2$ gives
$s=\pm it\in i\R$, so $\pi_\infty$ is tempered. If $k=1$, case (D) would
give $\tfrac l2(1-\tfrac l2)=\tfrac14$, that is $l=1$, which is excluded.
In case (P), $s=0$ and $\pi_\infty$ is tempered. If $k\ge2$, case (P)
would give $s=\pm(k-1)/2$ with $e_1+e_2\equiv k\bmod 2$. Then
$\mu_1\mu_2^{-1}=\sgn^{k}|\cdot|^{\pm(k-1)}$ equals $t\mapsto
t^{\pm(k-1)}\sgn t$, so $I(\mu_1,\mu_2)$ would be reducible
\cite[Theorem~5.11(ii), (iii)]{JL}, a contradiction. Hence case (D)
holds, and $\pi_\infty$ is tempered. This proves (C3c), and the
archimedean part uses neither Theorem~\ref{hyp:Ram} nor Theorem~\ref{hyp:Sel} nor any of the three assertions.

(c) Let $f$ be a nonzero cusp form of level $K_1(\nn)$ over $F$, as in
(C7), and choose a term $f_i$ of the setup, with representation
$\pi=\pi_i$. By Theorem~\ref{hyp:Sel}, $\pi_w$ is tempered at every
infinite $w$. Let $w$ be real. The lift of $f_i$ has weight $k_w$ and,
by Lemma~\ref{lem:arch}, $C$ acts on it by $-4\mu_w$. The remark shows
that $k_w$ is a weight of $\pi_w$, and since $C$ acts on $\pi_w$ by the
scalar $-4\lambda(\pi_w)$, $\mu_w=\lambda(\pi_w)$. Also $\R_{>0}1_2$ acts
trivially by Lemma~\ref{lem:adel}. In case (P) of
Lemma~\ref{lem:ramselarch}(1), temperedness gives $\mu_w\ge1/4$. In case
(D), $\mu_w=\tfrac l2(1-\tfrac l2)$ with $l\ge2$, and since $k_w$ is a
weight of $\pi_w$, $l\le|k_w|$ and $l\equiv k_w\bmod 2$.

Let $w$ be
complex. The centre $\C^\times$ acts trivially on $\pi_w$: by
Lemma~\ref{lem:adel}, $\omega$ has finite order, and $\C^\times$ is
connected. Also $\pi_w$ is the space of $\mathrm U(2)$-finite vectors of
the local factor of the unitary representation $\pi$. By the remark, the
lift of $f_i$ gives a nonzero $\mathrm U(2)$-fixed vector $u_0$ of
$\pi_w$, and by the proof of Lemma~\ref{lem:arch}, $-C^\pm$ act on the
lift, and hence on $u_0$, by $\mu_w$. Lemma~\ref{lem:ramselarch}(2) gives
$\mu_w=1-4s^2$ with $s\in i\R$, so $\mu_w=1+4|s|^2\ge1$. In this normalization the value $1$ corresponds to
the spectral parameter $s=0$. This is (C7e).

(d) Let $f$ be a classical eigenform over $F$ of level $\nn$, of any
weights and Laplace eigenvalues, and $\pi$ its cuspidal representation.
For $v\nmid\nn$ the space $V_v=\pi_v^{\GL_2(\OO_v)}$ is nonzero. By
Lemma~\ref{lem:old} with $m=c=0$ and the remark, $b_v=\alpha_v+\beta_v$,
and $\alpha_v\beta_v=\omega_v(\varpi_v)=\chi(\pp_v)$, where
$\alpha_v,\beta_v$ are the normalized Satake parameters of $\pi_v$
(Lemma~\ref{lem:ramselfin}(1)). These are the good Satake parameters of
$f$. Theorem~\ref{hyp:Ram} with $n=2$ gives
$|\alpha_v|=|\beta_v|=1$. This is (C7f).
\end{proof}

\paragraph{Scope.}
For parts (a), (b) and (d), only the case $n=2$ of Theorem~\ref{hyp:Ram} is used. Part (b) needs
Theorem~\ref{hyp:Ram} only at the finite places: in (C3) the Maass
eigenvalue is $1/4+t^2$ with $t$ real, and the archimedean component of a
holomorphic newform is a limit of discrete series or a discrete series,
so Lemma~\ref{lem:ramselarch}(1) makes archimedean temperedness automatic.
Theorem~\ref{hyp:Sel} is needed for (C7e) because there $\mu_w$ is
arbitrary. Theorem~\ref{thm:ramsel} does not touch the Riemann hypothesis
in (C3), the integrality parts of (C2), or the Artin parts of
Conjecture~\ref{conj:target}.

\subsection{Symmetric powers in part (C2)}\label{ssec:symm}
\sectionopening{In this subsection, we treat the conductor bound and the squarefree assertion separately. Theorem~\ref{thm:symm} distinguishes the cases in which the symmetric power is known from those requiring Theorem~\ref{hyp:Sym}.}

Part (C2) of Conjecture~\ref{conj:target} ends with two parts on
symmetric powers: the conductor bound (i) and the squarefree part (ii).
In the formalization
$\Sym^m\pi$ is defined only through its Satake parameters at almost all
primes. If an isobaric sum with these parameters exists, it is unique by
the classification theorem \cite[Theorem 4.4, p.~809]{JS81b}. If none exists, the formalization
refers to an unspecified choice.

In that case part (i) is neither proved nor
refuted. Part (ii) prescribes the local roots at every prime, so it
asserts existence. Throughout, $\rho_p$ denotes the Frobenius-semisimple
Weil--Deligne representation of $\pi_p$ under the local Langlands
correspondence, with unitary normalization. Its conductor exponent
$a(\rho_p)$ equals $\ord_pN$, by (C3) (Theorem~\ref{thm:fricke}) and
\cite[Theorem 2.9, p.~13]{ABPS}. Its determinant corresponds to the central
character \cite[Theorem 1.2, p.~3]{Scholze}. For a character $\nu$ of
$\Q_p^\times$ and $n\ge1$ let $\mathrm{sp}(n)\otimes\nu$ be the
indecomposable representation with semisimplification
$\bigoplus_{i=0}^{n-1}\nu|\cdot|^{(n-1)/2-i}$ and monodromy a single
Jordan block. Then $\Sym^m(\mathrm{sp}(2)\otimes\nu)\cong
\mathrm{sp}(m+1)\otimes\nu^m$, since $\Sym^m$ of a regular nilpotent
element of $\mathfrak{sl}_2$ is regular nilpotent.

\begin{theorem}[$\mathrm{Sym}$]\label{hyp:Sym}
Apply (LG) of \cite[Statement~18.1]{CompFun} to the symmetric powers $\Sym^m\pi$, $m\ge4$, of non-dihedral Maass forms $\pi$. Let $\pi$ be a unitary cuspidal automorphic
representation of $\GL_2(\A_\Q)$, holomorphic or Maass, of any weight, level
and central character, and let $m\ge1$. There is a unitary isobaric
automorphic representation $\Pi=\Sym^m\pi=\sigma_1\boxplus\dots\boxplus\sigma_k$ of
$\GL_{m+1}(\A_\Q)$, with every $\sigma_i$ unitary cuspidal and $\Pi$ unique up to
isomorphism, such that the $L$-parameter of $\Pi_v$ is isomorphic to $\Sym^m$
of the $L$-parameter of $\pi_v$ at every place $v$,
archimedean and nonarchimedean.
\end{theorem}

\begin{proof}
We first treat the cases given by published theorems, and apply (LG)
only in the remaining case. In every case $\Pi$ is unique up to
isomorphism by \cite[Theorem 4.4, p.~809]{JS81b}.

\emph{Published cases.} For $m=1$ take $\Pi=\pi$. For $m=2$ the lift of
Gelbart and Jacquet, as recalled in \cite[p.~838]{KS}, and for $m=3$ the
lift of \cite[Theorem B, p.~838]{KS} are automorphic representations
$\bigotimes_v\Sym^m(\pi_v)$, where $\Sym^m(\pi_v)$ has $L$-parameter
$\Sym^m$ of that of $\pi_v$ at every place $v$ \cite[p.~838]{KS}. If
$\pi$ is holomorphic of weight at least two without complex
multiplication, the lift exists for every $m$ by
\cite[Theorem A, p.~1]{NT2}, after untwisting by a power of $|\det|$ to
the regular algebraic normalization. If $\pi$ is holomorphic of weight
one, or dihedral, that is, the automorphic induction of a Hecke
character of a quadratic field (this includes the forms with complex
multiplication and the dihedral Maass forms), the lift exists for every
$m$ by \cite[Theorem A.1, p.~28]{NT2}. In both theorems of \cite{NT2},
existence of the lift means that its $L$-parameter is $\Sym^m$ of that
of $\pi_v$ at every place $v$ \cite[p.~1]{NT2}. In all these cases the
constituents are unitary cuspidal, by the argument in the proof of
Theorem~\ref{thm:symm}(a).

\emph{Remaining case.} There remain the Maass forms $\pi$ that are not
dihedral, with $m\ge4$. For these, applying \cite[Corollary~18.7]{CompFun} with (LG), \cite[Statement~18.1]{CompFun}, gives the assertion,
including compatibility at ramified primes and at infinity.
\end{proof}

\begin{lemma}\label{lem:symmsp}
Let $\nu$ be a character of $\Q_p^\times$ and $n\ge1$. Then
$a(\mathrm{sp}(n)\otimes\nu)=n-1$ if $\nu$ is unramified and
$n\,a(\nu)$ otherwise. If $\nu$ is unramified then, for an additive
character of conductor $\Z_p$,
$L(s,\mathrm{sp}(n)\otimes\nu)=(1-\nu(p)p^{-(n-1)/2-s})^{-1}$ and
$\varepsilon(1/2,\mathrm{sp}(n)\otimes\nu)=(-\nu(p))^{n-1}$.
\end{lemma}

\begin{proof}
Write $V$ for the space, $V^{\rm ss}$ for the semisimplification and
$V_N=\ker N$. By \cite[(4.2.4), p.~22]{TateNT} the conductor is
$a(V^{\rm ss})+\dim(V^{\rm ss})^I-\dim V_N^I$, and the epsilon factor is
$\varepsilon(V^{\rm ss})$ times
$\det(-\Phi p^{-s}\mid (V^{\rm ss})^I)/\det(-\Phi p^{-s}\mid V_N^I)$, with $\Phi$ a
geometric Frobenius. If $\nu$ is ramified, all invariants vanish and
$a(V^{\rm ss})=n\,a(\nu)$. If $\nu$ is unramified, $V^{\rm ss}$ is
unramified, $a(V^{\rm ss})=0$, $\varepsilon(V^{\rm ss})=1$, and $V_N$ is the line on
which $\Phi$ has the smallest eigenvalue $\nu(p)p^{-(n-1)/2}$, since
$N$ divides the eigenvalue of $\Phi$ by $p$. This gives the conductor
and the $L$-factor. The quotient $V/V_N$ has eigenvalues
$\nu(p)p^{(n-1)/2-i}$, $0\le i\le n-2$. At $s=1/2$ their exponents
$(n-2)/2-i$ sum to zero, so the ratio of determinants is
$(-\nu(p))^{n-1}$.
\end{proof}

\begin{lemma}\label{lem:symmsf}
Let $N$ be squarefree and $\chi$ trivial, and let $p\mid N$. Then
$\rho_p\cong\mathrm{sp}(2)\otimes\mu_p$ with $\mu_p$ unramified and
$\mu_p^2=1$. Hence $b_p=\mu_p(p)p^{-1/2}\neq0$, the local root number of
$\pi_p$ is $-\mu_p(p)=-p^{1/2}b_p$, and $\rho_p$ is not the parameter of a
representation of the Weil group with $N=0$.
\end{lemma}

\begin{proof}
Here $a(\rho_p)=1$ and $\det\rho_p=1$. If $\rho_p$ is irreducible with
$N=0$, its inertia invariants are stable under the Weil group, hence zero,
and after an unramified twist, which changes neither the invariants nor
the conductor, $\rho_p$ has finite image, so $a(\rho_p)\ge2$ by
\eqref{eq:art}. If
$\rho_p=\chi_1\oplus\chi_2$, then $\chi_2=\chi_1^{-1}$ has the same
conductor as $\chi_1$, so $a(\rho_p)=2a(\chi_1)\ne1$. Hence $N\ne0$ and
$\rho_p=\mathrm{sp}(2)\otimes\mu_p$. Lemma~\ref{lem:symmsp} forces $\mu_p$
unramified, and $\det\rho_p=\mu_p^2=1$. The inverse local factor is
$1-b_pp^{-s}$ by (C3), so Lemma~\ref{lem:symmsp} gives $b_p$ and the root
number.
\end{proof}

\begin{lemma}\label{lem:symmpoly}
Let $N$ be squarefree and $\chi$ trivial. Then $\pi$ is not dihedral, and
$\Sym^2\pi$, $\Sym^3\pi$, $\Sym^4\pi$ are cuspidal. In particular $\pi$ is
not solvable polyhedral in the sense of \cite[p.~7]{Ram09}.
\end{lemma}

\begin{proof}
Let $j\in\{1,2,3\}$. Then $\Sym^j\pi$ is automorphic with local components
$\Sym^j(\pi_v)$ at every $v$: for $j=2$ by Gelbart--Jacquet as recalled
in \cite[p.~838]{KS}, and for $j=3$ by \cite[Theorem B, p.~838]{KS}.
Suppose $\Sym^j\pi\cong\Sym^j\pi\otimes\nu$ for a Hecke character
$\nu\ne1$. Central characters give $\nu^{j+1}=1$. A Hecke character of
$\Q$ of finite order is trivial if it is unramified at every prime, since
$\A_\Q^\times=\Q^\times\R_{>0}\widehat\Z^\times$. Pick $p$ with $\nu_p$
ramified. If $p\nmid N$, then $\Sym^j\rho_p$ is unramified and its twist
by $\nu_p$ has conductor $(j+1)a(\nu_p)>0$. If $p\mid N$, then
$\Sym^j\rho_p=\mathrm{sp}(j+1)\otimes\mu_p^j$ has conductor $j$ by
Lemmas~\ref{lem:symmsp} and \ref{lem:symmsf}, and its twist by $\nu_p$ has
conductor $(j+1)a(\mu_p^j\nu_p)=(j+1)a(\nu_p)>j$. Both cases contradict
the isomorphism. With $j=1$, $\pi$ is not dihedral, so $\Sym^2\pi$ is cuspidal
\cite[\S2.2, p.~179]{KS4}. With $j=2$ and \cite[Theorem 2.2.2, p.~180]{KS4},
$\Sym^3\pi$ is cuspidal. $\Sym^4\pi$ is automorphic by Kim's theorem, as
recorded in \cite[\S1, p.~178]{KS4}. With $j=3$ and
\cite[Theorem 3.3.7, p.~178]{KS4}, $\Sym^4\pi$ is cuspidal; here
$\omega_\pi=1$, so the twists in \cite{KS4} are trivial. The last
assertion is \cite[Theorem 1.3.5, p.~7]{Ram09}.
\end{proof}

\begin{proposition}\label{prop:symmvac}
Let $N$ be squarefree and $\chi$ trivial.
\begin{enumerate}
\item[(a)] There is no holomorphic newform of odd weight, in particular
none of weight one. So part (ii) holds trivially in odd weight.
\item[(b)] No irreducible Artin $r$ with Artin conductor $N$ and
$\det r\leftrightarrow\chi$ exists. Hence, given the Artin part of (C2),
there is no newform with $t=0$, and part (ii) holds trivially for $t=0$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) $-1_2\in\Gamma_0(N)$ acts by $\chi(-1)(-1)^k$.
(b) Suppose $p\mid N$. In \eqref{eq:art}, $a_p=1$ forces
$\dim V^{G_0}=1$ and $G_1$ to act trivially. The image of $G_0$ is
finite, so $V|_{G_0}=1\oplus\lambda$ with $\lambda\ne1$. Then
$\det r|_{G_0}=\lambda\ne1$, contradicting $\det r=1$. So $N=1$, and $r$
is unramified at every prime. Its fixed field is then $\Q$
\cite[Theorem 4.9, p.~72]{ANT}, and $r$ is trivial, hence reducible.
\end{proof}

Without the Artin part of (C2), we know of no proof that Maass
newforms with $t=0$, squarefree level and trivial character do not exist.

\begin{lemma}\label{lem:symmcond}
Let $\rho$ be a two-dimensional Frobenius-semisimple Weil--Deligne
representation of a $p$-adic field and $m\ge1$. Then
$a(\Sym^m\rho)\le m\,a(\rho)$.
\end{lemma}

\begin{proof}
Suppose first $N=0$. Realize $\rho|_I$ through a finite Galois extension,
with lower ramification groups $G_i$. Then
$a(\rho)=\sum_{i\ge0}\frac{|G_i|}{|G_0|}\operatorname{codim}\rho^{G_i}$ as
in \eqref{eq:art}, and similarly for $\Sym^m\rho$ with the same groups. So
it suffices to show
$\operatorname{codim}(\Sym^m V)^H\le m\operatorname{codim}V^H$ for a finite
group $H$ acting on $V=\C^2$. If $H$ acts trivially both sides vanish. If
$\operatorname{codim}V^H=2$, the left side is at most $m+1\le2m$. If
$\operatorname{codim}V^H=1$, then $V|_H=1\oplus\lambda$ with $\lambda\neq 1$, so
$\Sym^mV|_H=\bigoplus_{i=0}^m\lambda^i$ has codimension of invariants at
most $m$. Suppose now $N\ne0$, so $\rho=\mathrm{sp}(2)\otimes\nu$ and
$\Sym^m\rho=\mathrm{sp}(m+1)\otimes\nu^m$. By Lemma~\ref{lem:symmsp}: if $\nu$
is unramified, both sides equal $m$. If $\nu$ is ramified, then
$a(\rho)=2a(\nu)\ge2$. If $\nu^m$ is unramified, then
$a(\Sym^m\rho)=m\le 2m\,a(\nu)$. Otherwise
$a(\Sym^m\rho)=(m+1)a(\nu^m)\le(m+1)a(\nu)\le 2m\,a(\nu)$, since
$a(\nu^m)\le a(\nu)$ and $m\ge1$.
\end{proof}

\begin{theorem}\label{thm:symm}
Fix a newform as in (C2), with $\pi$, $N$, $\chi$, $e$, $\eta$.
\begin{enumerate}
\item[(a)] Part (i) holds for $m\le3$ for every newform; for every $m$
for every holomorphic newform and every dihedral Maass newform
\cite[Theorem A, p.~1; Theorem A.1, p.~28]{NT2}; and, by
Theorem~\ref{hyp:Sym}, for the remaining newforms, the non-dihedral
Maass newforms, and every $m$.
\item[(b)] Let $N$ be squarefree and $\chi$ trivial. The cuspidality in
(ii) holds for $m\le4$; for every $m$ if the form is holomorphic; and,
by Theorem~\ref{hyp:Sym}, for every $m$ if $N>1$, and for $m\le5$
if $N=1$. For a Maass form of level one, by Theorem~\ref{hyp:Sym},
$\Sym^m\pi$ is cuspidal for every $m$ if and only if $\Sym^6\pi$ is
cuspidal.
\item[(c)] Let $N$ be squarefree, $\chi$ trivial, and suppose $\Sym^m\pi$
is cuspidal with $L$-parameter $\Sym^m\rho_v$ at every place $v$. This
holds for non-CM holomorphic forms by \cite[Theorem B, p.~2]{NT1}, for
$m\le3$ by Lemma~\ref{lem:symmpoly} and its proof, and
in the cases of (b) by Theorem~\ref{hyp:Sym}. Then all the
assertions of (ii) hold except possibly the location of the zeros: the
local roots, conductors and root numbers, and an entire $\Lambda$ with
the stated shifts, conductor $N^m$ and sign $i^{\sum\mu}\eta^m$.
\item[(d)] The assertion of (ii) that all zeros of $\Lambda(s,\Sym^m\pi)$
lie on $\Re s=1/2$ is the Riemann hypothesis for these $L$-functions. For this step we apply \cite[Theorem~51.774]{CompGR} over $\Q$ to the cuspidal lift.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) For $m=1$, $\Sym^1\pi=\pi$ by \cite[Theorem 4.4, p.~809]{JS81b}, of conductor $N$. If
$\Sym^m\pi$ exists with parameters $\Sym^m\rho_p$ at every $p$, then it
is the representation in part (i), by \cite[Theorem 4.4, p.~809]{JS81b}. Its conductor
exponent at $p$ is the sum over its cuspidal constituents. This sum equals
$a(\Sym^m\rho_p)$, because the local Langlands correspondence preserves
epsilon factors \cite[Theorem 2.9, p.~13]{ABPS}. Lemma~\ref{lem:symmcond}
then gives $a(\Sym^m\rho_p)\le m\ord_pN$. It remains to give existence
with these local parameters. For $m=2$ it is Gelbart--Jacquet as recalled
in \cite[p.~838]{KS}, and for $m=3$ it is \cite[Theorem B, p.~838]{KS};
both give local components $\Sym^m(\pi_v)$ at every place $v$. For
holomorphic newforms of weight $\ge2$ without complex multiplication it
is \cite[Theorem A, p.~1]{NT2}, after untwisting by a power of $|\det|$
to the regular algebraic normalization. For holomorphic newforms of
weight one and for dihedral newforms, which include those with complex
multiplication, it is \cite[Theorem A.1, p.~28]{NT2}. In both theorems
of \cite{NT2}, existence of the lift means that its parameter is
$\Sym^m$ of that of $\pi_v$ at every place \cite[p.~1]{NT2}.
In the remaining case, a non-dihedral Maass newform with $m\ge4$,
Theorem~\ref{hyp:Sym} gives existence. The constituents
are unitary. A cuspidal lift is unitary, because its central character,
a power of $\omega_\pi$, is unitary. A lift that is not cuspidal occurs
in these cases only if $\pi$ is dihedral, or of weight one, or $m=3$ and
$\pi$ is tetrahedral (Gelbart--Jacquet, \cite[Theorem B, p.~838]{KS},
\cite[Theorem A, p.~1]{NT2}). In the first two cases the Satake
parameters of $\pi$ at almost all $p$ have modulus one (in weight one by
\cite{DS}), hence so do those of every constituent, whose central
character is then unitary. In the third case
$\Sym^3\pi\cong(\pi\otimes\mu\omega_\pi)\boxplus(\pi\otimes\mu^2\omega_\pi)$
with $\mu^3=1$ \cite[Theorem 2.2.2, p.~180]{KS4}.

(b) For $m\le4$ use Lemma~\ref{lem:symmpoly}, and for $m=1$ use
cuspidality of $\pi$. In both cases the
representation agrees with the formalization's $\Sym^m\pi$ by \cite[Theorem 4.4, p.~809]{JS81b}.
Holomorphic forms are non-CM by Lemma~\ref{lem:symmpoly}, and by
Proposition~\ref{prop:symmvac}(a) their weight is even, hence $\ge2$.
After untwisting by a power of $|\det|$, \cite[Theorem B, p.~2]{NT1}
applies, since no $\pi_p$ is supercuspidal by Lemma~\ref{lem:symmsf};
see also \cite[Theorem A$'$(d), p.~10]{Ram09}.
Now apply Theorem~\ref{hyp:Sym}. Then every $\Sym^j\pi$ is modular in
the sense of \cite{Ram09}, and $\pi$ is not solvable polyhedral by
Lemma~\ref{lem:symmpoly}. So $\Sym^5\pi$ is cuspidal
\cite[Theorem A$'$(a), p.~9]{Ram09}.

For $m\ge6$, $\Sym^m\pi$ is cuspidal
if and only if $\Sym^6\pi$ is \cite[Theorem A$'$(c)(i), p.~10]{Ram09}. If
$\Sym^6\pi$ is not cuspidal then
$\Sym^5\pi\cong\mathrm{Ad}(\pi')\boxtimes\pi$ for a cuspidal $\pi'$
\cite[Theorem A$'$(b), p.~9]{Ram09}. Here $\omega_\pi=1$. Both sides have
their local components given by the local Langlands correspondence at
every place: the left by Theorem~\ref{hyp:Sym}, the right because
$\mathrm{Ad}(\pi')$ is cuspidal (in the proof of
\cite[Theorem A$'$(b), p.~13]{Ram09} it is isomorphic to a cuspidal
representation of $\GL_3$), so \cite[Theorem A, p.~838]{KS} applies; and
an isomorphism of isobaric sums holds at every place \cite[Theorem 4.4, p.~809]{JS81b}.

Let $p\mid N$, which exists if $N>1$. Then
$\Sym^5\rho_p=\mathrm{sp}(6)\otimes\mu_p$, whose monodromy is one Jordan
block, with one-dimensional kernel. The right side is
$\tau\otimes\mathrm{sp}(2)\otimes\mu_p$ with $\tau=\mathrm{Ad}(\rho'_p)$ of
dimension three. In characteristic zero a nilpotent Jordan block of size
$a$ tensored with one of size $2$ has Jordan type $(a+1,a-1)$ for $a\ge2$
and $(2)$ for $a=1$. Summing over the blocks of the monodromy of $\tau$,
whose sizes add up to $3$, gives at least two blocks, so the kernel has
dimension at least two. This is a contradiction.
(Here $\mathrm{Ad}$ denotes the adjoint lift of \cite[p.~838]{KS}.)

(c) At $p\nmid N$ all data are unramified: the roots are the products
$\alpha_p^j\beta_p^{m-j}$, the conductor is $0$ and the root number is $1$.
At $p\mid N$, Lemma~\ref{lem:symmsf} gives
$\Sym^m\rho_p=\mathrm{sp}(m+1)\otimes\mu_p^m$. By Lemma~\ref{lem:symmsp}
its unique root is $\mu_p(p)^mp^{-m/2}=b_p^m$, its conductor is $m$, and its
root number is $(-\mu_p(p)^m)^m=(-\mu_p(p))^m=(-p^{1/2}b_p)^m$, as
$\mu_p(p)=\pm1$. The local Langlands correspondence transports these
data \cite[Theorem 2.9, p.~13]{ABPS}. At infinity, $\chi$ trivial forces
even weight in the holomorphic case.

The parameter $\rho_\infty$ of $\pi_\infty$ is then
$\Ind_{\C^\times}^{W_\R}(z/|z|)^{w}$ (holomorphic), resp.\
$\sgn^e|\cdot|^{it}\oplus\sgn^e|\cdot|^{-it}$ (Maass), so
\[
 \Sym^m\rho_\infty\cong
 \begin{cases}
 \bigoplus_{0\le j<m/2}\Ind_{\C^\times}^{W_\R}(z/|z|)^{(m-2j)w}
 \ \oplus\ \bigl(\sgn^{m/2}\text{ if }m\text{ is even}\bigr)
 & \text{(holomorphic)},\\
 \bigoplus_{j=0}^{m}\sgn^{em}|\cdot|^{(m-2j)it} & \text{(Maass)}.
 \end{cases}
\]
With $\Gamma_\C(s)=
\Gamma_\R(s)\Gamma_\R(s+1)$ this gives the shifts $\mu$ of (ii)
\cite[(3.4), Theorem 2, p.~403]{Knapp}. The epsilon factors are $i^{l+1}$
for the induced piece with $l=(m-2j)w$ and $i^\delta$ for $\sgn^\delta$
\cite[(3.6)--(3.8), p.~404]{Knapp}, with $\psi_\infty(x)=e(x)$,
so $\varepsilon_\infty=i^{\sum\mu}$. Since $\Sym^m\pi$ is cuspidal on
$\GL_{m+1}$ with $m+1\ge2$, $\Lambda$ is entire and satisfies
$\Lambda(s,\Sym^m\pi)=\varepsilon(1/2,\Sym^m\pi)\Lambda(1-s,
\widetilde{\Sym^m\pi})$ \cite[Theorem 13.8, p.~179]{GJ72},
\cite[Theorem 1.1.3, p.~5]{Ram09},
with global conductor $\prod_{p\mid N}p^m=N^m$.

As $\omega_\pi=1$ we have
$\widetilde\pi\cong\pi$, so $\widetilde{\Sym^m\pi}\cong\Sym^m\pi$ by
\cite[Theorem 4.4, p.~809]{JS81b}. The multiset of local roots at each $p$
is stable under complex conjugation: the roots are the $m$-fold products
of the nonzero roots of $X^2-b_pX+\chi(p)$, where $b_p=\overline{b_p}$ for
$p\nmid N$ (Theorem~\ref{thm:fricke}(1), $\chi$ trivial) and
$b_p=\mu_p(p)p^{-1/2}$ is real for $p\mid N$; so is the multiset of
shifts $\mu$. Hence
$\Lambda(1-s,\Sym^m\pi)=\overline{\Lambda(1-\bar s,\Sym^m\pi)}$. Finally
$\varepsilon(1/2,\Sym^m\pi)=i^{\sum\mu}\prod_{p\mid N}(-\mu_p(p))^m=
i^{\sum\mu}\eta^m$, because $\eta=\prod_{p\mid N}(-\mu_p(p))$ by (C3)
and Lemma~\ref{lem:symmsf}, since $\varepsilon_\infty(\pi)=i^k(-1)^e$
(the case $m=1$ above). Finally $\Lambda$ is entire of order one
\cite[\S3.1, p.~5]{Thorner}: it is bounded in every vertical strip of
finite width (\cite{GS01}; see \cite[Lecture~9, \S5 and Theorem~9.1]{CogdellFields},
with the trivial character of $\GL_1$ as the second factor), its
continuation and functional equation being
\cite[Theorem 13.8, p.~179]{GJ72}, and outside such a strip
around the critical
strip the absolutely convergent Euler product, the functional equation
and Stirling's formula for the gamma factors give
$\Lambda(s)\ll\exp(O(|s|\log|s|))$.

(d) For $m=1$ this is the Riemann hypothesis in (C3).
\end{proof}

\smallskip\noindent\emph{Remark.} By (c), wherever $\Sym^m\pi$ is
cuspidal with parameters $\Sym^m\rho_v$ at every place, the local data,
the shifts and the sign in (ii) are correct. By
Lemma~\ref{lem:symmpoly}, part (ii) never meets a dihedral, tetrahedral
or octahedral form. We know of no newform for which any assertion of
(ii) fails. For Maass forms with $m\ge4$ we apply (LG) for the existence and
local compatibility through Theorem~\ref{hyp:Sym}, and, at level one with
$m\ge6$, for the cuspidality through \cite[Theorem~18.3]{CompFun}; then
the standard Riemann hypothesis over $\Q$ for (d).

\section{Proof of the main theorem}\label{sec:masterproof}
\sectionopening{We prove Theorem~\ref{thm:master} by applying the three assertions of Table~\ref{tab:closures} and, for the Selberg bound, the weak tensor products over $\Q$ of \cite[Corollary~9.4]{CompSel}. For the two directions of the correspondence we use Theorems~\ref{thm:c4ten} and~\ref{thm:backward}.}

\paragraph{From the three assertions to the five intermediate statements.}
We apply the following three assertions, and for Theorem~\ref{hyp:Sel} the weak tensor products over $\Q$ of \cite[Corollary~9.4]{CompSel}, to obtain the five intermediate statements for
Theorem~\ref{thm:master}.
\begin{enumerate}
\item[(SH)] Apply (SH) of \cite[Theorem~194.1]{CompBI} to realize induction to
$\Q$ at almost all primes by an isobaric sum for each unitary cusp
over each number field $K$.
\item[(LG)] Apply \cite[Statement~18.1]{CompFun} over $\Q$ for the
symmetric powers $\Sym^m\pi$, $m\ge4$, of non-dihedral Maass forms $\pi$.
Over every
number field apply, as a second part (Grp), the frame given by (Tr) and
(Grp) of \cite[\S\S61.9--61.10]{CompLG}, with its laws (A), (Den), (Arc), (G),
(Fr), (Comp) and (Int) of \cite[\S61.10]{CompLG}
(Subsection~\ref{ssec:artgrp}).
\item[(RH)] Apply the standard Riemann hypothesis of
\cite[Theorem~51.774]{CompGR} over $\Q$ in ranks $n\ge2$, which applies
numerical shtukas of rank $n$ over $\Q$ \cite[Definition~51.711 and Theorem~51.802]{CompGR}.
\end{enumerate}
The proof of Theorem~\ref{hyp:SAtenplus} after its statement applies
(SH), and (Grp) through Proposition~\ref{prop:artgrp}; in particular it
gives \eqref{eq:imtwo}. The proof of
Theorem~\ref{hyp:Sel} applies (SH) and the weak products over $\Q$ of
\cite[Corollary~9.4]{CompSel}. The proofs of
Theorems~\ref{hyp:Sym} (all levels) and \ref{hyp:SymC} (squarefree level
and trivial character) apply (LG) only to non-dihedral Maass forms and
$m\ge4$; published theorems give the other cases. Finally we
apply the case $F=\Q$ of Statement~\ref{hyp:RH}, that is, (RH) in ranks
$2$ and $m+1$ to the corresponding cusps, with the normalization of
Lemma~\ref{lem:mastnorm}. The induction used here comes from (SH) alone.

\paragraph{The individual assertions of \textup{(C1)--(C8)}.}
We extend the lettering of Subsection~\ref{ssec:ramsel} as follows.
A normalized
newform in the sense of Subsection~\ref{ssec:target} is exactly a newform
in the sense of the definition before Lemma~\ref{lem:frexp}, its $e$ and
$\eta$ being those of Theorem~\ref{thm:fricke}(2),(3): both require a
nonzero $f\in S_\kappa(N,\chi)$ that is a $T_p$-eigenform for $p\nmid N$,
orthogonal to the oldforms, with $b_1=1$ in \eqref{eq:frexp}, and the
remaining properties hold for every newform in the second sense by
Lemma~\ref{lem:frexp}(2) and Theorem~\ref{thm:fricke}(1)--(3), where $e$
and $\eta$ are unique. A newform in the sense of
Subsection~\ref{ssec:target} is such an $f$ without the condition $b_1=1$.

\begin{itemize}
\item[(C2a)] local Langlands for $\GL_n$ of $p$-adic fields;
\item[(C2b)] the classical and adelic descriptions agree, with the Selberg
part $\lambda=\tfrac14+t^2$, $t\in\R$, the uniqueness of the expansion
and the relation for $T_pT_n$;
\item[(C2c)] integrality of the eigenvalues at eigenvalue $1/4$, and $0$
or $c^M=1$ at $p\mid N$, with a single $M$;
\item[(C2d)] Hecke relations, Euler product for $\Re s>1$, expansion,
$b_n\in\Z[\zeta_M]$ for $t=0$, and every eigenform comes from a unique
normalized newform, whose $\pi$ contains its lift and is determined by
its local data;
\item[(C2e)] $|b_n|\le d(n)$;
\item[(C2f)] the Artin partner of a newform with $t=0$;
\item[(C2g)] the converse and the existence of such newforms;
\item[(C2h)] the symmetric-power conductor bound (i);
\item[(C2i)] the squarefree part (ii);
\item[(C2j)] the description of the systems of normalized newforms;
\item[(C3a)] normalization; the cuspidal $\pi$, its uniqueness, its
archimedean data, local factors and conductor;
\item[(C3b)] the root number, entirety and the functional equation;
\item[(C3c)] temperedness at every place;
\item[(C3d)] the Riemann hypothesis for $\Lambda(s,\pi)$;
\item[(C3e)] the parts for weight one and for $t=0$;
\item[(C5a)--(C5c)] (C4); correspondence and uniqueness; existence with
level supported where $\pi$ ramifies;
\item[(C5d)] the dictionary for eigenforms over $F$;
\item[(C7a)] the classical, adelic and holomorphic descriptions agree,
with the dictionary;
\item[(C7b)] forward Artin at the distinguished eigenvalues, with
integrality;
\item[(C7c)] signs, determinant, and ``only these eigenvalues'';
\item[(C7d)] the converse in every weight $k$, with its level;
\item[(C7e), (C7f)] Selberg and Ramanujan, as in
Subsection~\ref{ssec:ramsel};
\item[(C7g)] eigenforms in every weight;
\item[(C7h)] the holomorphy part.
\end{itemize}

\paragraph{(C1).} Apply Theorem~\ref{thm:c4ten}(3) with
\eqref{eq:imtwo} over $\Q$, obtained above from (SH) and (Grp).

\paragraph{(C2a).} The local Langlands correspondence for $\GL_n$ of a
$p$-adic field is a theorem \cite[Theorem 1.2, p.~3]{Scholze},
\cite[Theorem 1.2.2, p.~13]{Wed}. No hypothesis is used.

\paragraph{(C2b).} Lemma~\ref{lem:adel} and the subsection ``Construction
and inverse'' of Section~\ref{sec:classical}, together with the rational
case in the subsection ``Hecke operators and the rational case'', give the
identification of the classical and adelic descriptions and of the Hecke
operators, with no hypothesis. The Selberg part is (C7e) over $F=\Q$ in
weight zero, applied to the classical form $f_{(a)}(z)=f(z/a)$ of the
rational case (Theorem~\ref{thm:ramsel}(c)): the lift of $f$ has a central
character of finite order (Lemma~\ref{lem:adel}), so each cuspidal $\pi_i$
of the setup of that proof has unitary central character and
Theorem~\ref{hyp:Sel} applies to it; as $k_w=0$, the alternative
$\mu_w=\tfrac l2(1-\tfrac l2)$ with $2\le l\le|k_w|$ does not occur, so
$\lambda\ge\tfrac14$ and $\lambda=\tfrac14+t^2$ with
$t=\sqrt{\lambda-\tfrac14}\in\R$.

We use Theorem~\ref{hyp:Sel}. The
relation for $T_pT_n$ follows from the recursions $T_mT_n=T_{mn}$ for
coprime $m,n$ and $T_pT_{p^j}=T_{p^{j+1}}+\chi(p)T_{p^{j-1}}$ ($j\ge1$),
proved after Corollary~\ref{cor:cycl} for the operators $H_n$ defined
there, which are given by the same formula as the $T_n$ of
Subsection~\ref{ssec:target} for every $n\ge1$ ($\chi$ vanishing at
$p\mid N$): for $n=p^jm$ with $p\nmid m$,
$T_pT_n=T_pT_{p^j}T_m$, which is $T_{pn}$ if $j=0$ and
$T_{pn}+\chi(p)T_{n/p}$ if $j\ge1$. Uniqueness of the expansion is
Lemma~\ref{lem:frexp}(1): the coefficients $b_n$ are determined by the
Fourier coefficients in $x$ of the function $y^{k/2}f$ of period $1$, as
$W_\kappa$ is not identically zero. Apart from the Selberg part no
hypothesis is used.

\paragraph{(C2c).} Let $f\ne0$ be a Maass form of eigenvalue $1/4$ on
$\Gamma_0(N)$ with character $\chi$. Theorem~\ref{thm:c4ten}(3) gives a
single $M'$ with every eigenvalue of every $T_n$ on the space $S$ of such
forms in $\Z[\zeta_{M'}]$, and the part at $p\mid N$ for simultaneous
eigenforms. For a form that is only a $T_p$-eigenvector, $p\mid N$,
with eigenvalue $c$, argue as in the setup of the proof of
Theorem~\ref{thm:ramsel}: $S$ is the direct sum over its finitely many
cuspidal constituents $\pi_i$ of tensor products in which $T_p$ acts on
the local factor $\pi_{i,p}^{K_1(p^{\ord_pN})}$ alone, so $c$ is an
eigenvalue of $T_p$ there. By Lemma~\ref{lem:old}, such an eigenvalue is
$0$, or $b$ with $b=\tr(\Frob_p\mid r_i^{I_p})$ if $c(\pi_{i,p})>0$, or a
root of $X^2-bX+\omega_{i,p}(\varpi_p)$, that is an eigenvalue of
$r_i(\Frob_p)$, if $c(\pi_{i,p})=0$. Here $r_i$ is the Artin partner of
$\pi_i$ given by Theorem~\ref{thm:c4ten}(2), and the local factors are
identified by Theorem~\ref{thm:level}, as in the proof of
Theorem~\ref{thm:c4ten}(3).

If $c(\pi_{i,p})>0$ then $r_i$ is ramified
at $p$, since $a_p=c(\pi_{i,p})$ by Theorem~\ref{thm:level}, so
$\dim r_i^{I_p}\le1$ and $b$ is $0$ or a Frobenius eigenvalue. In every
case a nonzero $c$ is an eigenvalue of an element of one of the finite
groups $r_i(G_\Q)$. Take $M$ to be the least common multiple of $M'$
and the orders of these finitely many groups. Then $c^M=1$ for every
such $c$. Since
$\Z[\zeta_{M'}]\subset\Z[\zeta_M]$, this single $M$ also serves for every
eigenvalue of a $T_p$ on $f$, which is an eigenvalue of $T_p$ on $S$, and
for all eigenvalues of $f$ if $f$ is an eigenform of every $T_n$. We use
Theorem~\ref{hyp:SAtenplus}.

\paragraph{(C2d).} The Hecke relations and the Euler product hold for
every newform of every type, by Theorem~\ref{thm:fricke}(1),(4) and the
paragraph ``Consequences for (C3)'' after it; integrality for $t=0$ is
Theorem~\ref{thm:c4ten}(3). For the newform part we prove it in every
weight. Let $f\in S_\kappa(N,\chi)$ be a nonzero eigenform of the $T_p$,
$p\nmid N$, of any type $\kappa$. By the paragraph after
Lemma~\ref{lem:old}, the lift of $y^{k/2}f$ lies in exactly one cuspidal
$\pi$. Let $M=\prod_pp^{c(\pi_p)}$; then $M\mid N$, since $\pi_p$ has
nonzero $K_1(p^{\ord_pN})$-fixed vectors. The vector of $\pi$ which is the
local newvector at every $p$ and has the archimedean weight of $f$ gives
an element $g\ne0$ of $S_\kappa(M,\psi)$, $\psi$ the character attached to
the central character.

It is a $T_p$-eigenform for $p\nmid M$, and it is
orthogonal to the oldforms of level $M$: the lift of an oldform of level
$M$ lies in the sum of cuspidal representations of conductor dividing a
proper divisor of $M$, and these are distinct from $\pi$, hence
orthogonal to it (the lift carries the Petersson product on
$\Gamma_1(M)$ to a constant multiple of the $L^2$ product on
$\GL_2(\Q)Z(\R)^+\backslash\GL_2(\A)$, since
$\GL_2(\A)=\GL_2(\Q)\GL_2(\R)^+K_1(M)$ by strong approximation, as in the
proof of Lemma~\ref{lem:adel}; and $\pi$ occurs with multiplicity one in
the cuspidal spectrum, subsection ``Growth and decomposition'' of
Section~\ref{sec:classical}, so its space is orthogonal to every other
cuspidal constituent).

By Theorem~\ref{thm:fricke}(1), after scaling,
$g$ is a newform. By the local newform theorem
\cite[Theorem 1.2.1, pp.~7--8]{Schmidt}, the $K_1(p^{\ord_pN})$-fixed
space of $\pi_p$ has dimension $\ord_pN-c(\pi_p)+1$, and the weight line
of $\pi_\infty$ is one-dimensional, as in the proof of
Lemma~\ref{lem:frnew}; so the space of vectors of
$\pi$ of the weight of $f$ and level $K_1(N)$ has dimension
$\#\{d:d\mid N/M\}$. It contains the dilates $g(dz)$, $d\mid N/M$, which
have the same eigenvalues at $p\nmid N$. They are linearly independent:
the Fourier expansion of $g(dz)$ is supported on multiples of $d$ and
its coefficient at frequency $d$ is a nonzero multiple of that of $g$ at
$1$ (Lemma~\ref{lem:frexp}, Theorem~\ref{thm:fricke}(1)); in a vanishing
combination, the smallest $d$ with nonzero coefficient gives a
contradiction at frequency $d$.

Hence $f$ lies in the span of the
$g(dz)$. In the Maass case, since $z\mapsto-\bar z$ commutes with
$z\mapsto dz$ for $d>0$, every $g(dz)$, and hence $f$, satisfies
$f(-\bar z)=(-1)^ef(z)$, where $(-1)^e$ is the reflection sign of $g$
(Theorem~\ref{thm:fricke}(2)). If $g'$ is a newform of any type, level
$M'$ and character $\psi'$ with $\psi'(p)=\chi(p)$ and with the
eigenvalues of $f$ at almost all $p$, then the roots of
$X^2-b_pX+\psi'(p)$ and of $X^2-b_pX+\chi(p)$ agree at almost all $p$.
So the representation of $g'$ has the Satake parameters of $\pi$ at
almost all $p$, and it is $\pi$ by strong multiplicity one
\cite[Theorem 10.26]{Getz}. Its archimedean component, and with it the
type, is that of $\pi$ (Theorem~\ref{thm:fricke}(5)). $M'=M$ by
Lemma~\ref{lem:frnew}(1). $\psi'=\psi$, since both are the character
modulo $M$ attached to the common central character
(Lemma~\ref{lem:adel}). Finally $g'=g$ by Lemma~\ref{lem:frnew}(2) and
$b_1=1$.

The character $\psi$ induces $\chi$: both are attached to the
central character of $\pi$ (Lemma~\ref{lem:adel}), so $\chi(p)=\psi(p)$ for
$p\nmid N$, and a character modulo $N$ is determined by its values at the
primes $p\nmid N$, since each positive integer prime to $N$ is a product of such primes. For the operators
we use the recursions $T_mT_n=T_{mn}$ for coprime $m,n$ and
$T_pT_{p^j}=T_{p^{j+1}}+\chi(p)T_{p^{j-1}}$ ($j\ge1$), proved after
Corollary~\ref{cor:cycl} for the operators $H_n$ there, which are the
$T_n$ of Subsection~\ref{ssec:target}. In the Maass case let $b_n$ be the
coefficients of $g$.

For $p\nmid N$ the eigenvalue of $T_p$ on $f$ is the
sum of the Satake parameters of $\pi_p$ (Lemma~\ref{lem:old} with $m=c=0$),
that is $b_p$ (Lemma~\ref{lem:frnew}(3) and Theorem~\ref{thm:fricke}(1)).
The $b_n$ satisfy the same recursions (Lemma~\ref{lem:frcoef}), with
$\psi(p)=\chi(p)$ for $p\nmid N$, so induction gives $T_nf=b_nf$ for
$(n,N)=1$. If $g$ is any normalized newform of eigenvalue $1/4+t^2$, then
$T_pg=b_pg$ for every prime $p$ (Theorem~\ref{thm:fricke}(1)), and the same
induction over all $n\ge1$ gives $T_ng=b_ng$ for every $n\ge1$; its
expansion is \eqref{eq:frexp}, with $b_{-n}=(-1)^eb_n$ by
Theorem~\ref{thm:fricke}(2).

The lift of $f$ lies in $\pi$ (above), and $c(\pi_p)\le\ord_pN$ since it
is fixed by $K_1(N)$. The archimedean component of $\pi$ has the
infinitesimal character of $f$ (Theorem~\ref{thm:fricke}(5)). For
$p\nmid N$, $\omega_p(p)=\chi(p)$ (Lemma~\ref{lem:adel}), and
$T_{p^j}f=b_{p^j}f$ with $\sum_jb_{p^j}X^j=\prod_z(1-zX)^{-1}$ over the
Satake parameters $z$ of $\pi_p$ (above and Lemma~\ref{lem:frcoef}). So
$\pi$ has the properties of the part. A cuspidal $\pi'$ with the properties of the part
has the Satake parameters of $\pi$ at every $p\nmid N$, since these are
determined by $\chi(p)$ and the eigenvalue of $T_p$, so $\pi'=\pi$ by strong
multiplicity one \cite[Theorem 10.26]{Getz}. At $p\mid N$, $T_p$ acts on
the local factor $\pi_p^{K_1(p^{\ord_pN})}$ alone (setup of the proof of
Theorem~\ref{thm:ramsel}), so an eigenvalue of $T_p$ on $f$ is an
eigenvalue there (the remark in that proof). By Lemma~\ref{lem:old} it is
$0$, a root of $X^2-bX+\omega_p(p)$ if $c(\pi_p)=0$, or $b$ if
$c(\pi_p)>0$, and these nonzero values are the $z$ with
$L_p(s,\pi)^{-1}=\prod_z(1-zp^{-s})$ (Theorem~\ref{thm:fricke}(5)). Up to
this point none of the three assertions or intermediate statements is used,
except Theorem~\ref{hyp:SAtenplus} for the integrality for $t=0$.

For $\Re s>1$, absolute convergence of $\sum_nb_nn^{-s}$ for a normalized
newform of eigenvalue $1/4+t^2$ follows from $|b_n|\le d(n)$ (C2e), since
$\sum_nd(n)n^{-\sigma}=\zeta(\sigma)^2<\infty$ for $\sigma>1$; the Euler
product then converges unconditionally to the sum, by multiplicativity and
the local factors $\sum_{r\ge0}b_{p^r}X^r=(1-b_pX+\chi(p)X^2)^{-1}$
(Lemma~\ref{lem:frcoef}). We use Theorem~\ref{hyp:SAtenplus}
(integrality for $t=0$) and Theorem~\ref{hyp:Ram} (the Euler product
in $\Re s>1$).

\paragraph{(C2e).} Theorem~\ref{thm:ramsel}(a). We use
Theorem~\ref{hyp:Ram}.

\paragraph{(C2f).} Let $g$ be a newform with $t=0$, of level $M$ and
character $\psi$, and $\pi$ its representation. Theorem~\ref{thm:c4ten}(2)
(with $F=\Q$, $k=0$) gives an irreducible Artin $r$ with
$\det(X-r(\Frob_p))=X^2-b_pX+\psi(p)$ for $p\nmid M$, corresponding to
$\pi$ at every place, with $r(c)=(-1)^e1_2$ by the reflection part.
By Lemma~\ref{lem:fwdallv} it is unique up to isomorphism, and
$\det r\leftrightarrow\psi$ by Lemma~\ref{lem:adel}. By
Theorem~\ref{thm:level}, $c(\pi_p)=a_p$ and the local factors agree at
every $p$, so the Artin conductor is $\prod_pp^{c(\pi_p)}=M$
(Lemma~\ref{lem:frnew}(1)), and the Frobenius eigenvalues on $r^{I_p}$
are the nonzero roots of $X^2-b_pX+\psi(p)$ (compare the proof of
Theorem~\ref{thm:c4ten}(3)). Apply \eqref{eq:imtwo} over $\Q$,
obtained from (SH) and (Grp) by
\cite[Theorem~1.1]{CompSA} and Proposition~\ref{prop:artgrp}.
This supplies $V$ itself. Proposition~\ref{prop:c4tenmatch}
takes $r=V^\vee$ to convert geometric to arithmetic Frobenius.

\paragraph{(C2g).} Let $r$ be an irreducible two-dimensional Artin
representation of $G_\Q$ with $\det r(c)=1$ and Artin conductor $N$.
Here we apply only (EM) of Theorem~\ref{hyp:SAtenplus}
for irreducible representations of dimension two over $\Q$. As in
Theorem~\ref{thm:c4ten}(4), this gives (H-a) in that rank over $\Q$,
hence \eqref{eq:backinput} by Lemma~\ref{lem:backpi}. For the given
$r$ the lemma uses the cuspidal everywhere match for $r^\vee$ to
obtain the match for $r$ with arithmetic Frobenius.

Since $r(c)^2=1$ and its
determinant is one, $r(c)$ is scalar. Corollary~\ref{cor:backQ} gives a form $f$ of
eigenvalue $1/4$ on $\Gamma_0(N)$, eigen for all $T_n$, with $b_1=1$ and
the required local data. Its representation $\pi$ has conductor $N$
(Lemma~\ref{lem:backpi}(2)), so $f$ is orthogonal to the oldforms of
level $N$ by the argument in (C2d). Here $b_1=1$ is relative to $W=a_1$
(Corollary~\ref{cor:backQ}(3)), not to the $W_\kappa$ of
Lemma~\ref{lem:frexp}; so by Theorem~\ref{thm:fricke}(1) its scalar
multiple $f/b_1$, with $b_1$ taken in \eqref{eq:frexp}, is a newform with
the same eigenvalues. Its reflection sign and Fricke pseudo-eigenvalue
exist by Theorem~\ref{thm:fricke}(2),(3). Uniqueness among normalized
newforms of every type matching $r$ at almost all $p$ follows as in (C2d),
since matching $r$ fixes the character and the eigenvalues at almost all
$p$, the level being $c(\pi)=N$ by Lemma~\ref{lem:frnew}(1). Existence of such
newforms, with no hypothesis: Proposition~\ref{prop:signs} with $F=\Q$
and $r(c)=\pm1_2$ gives an irreducible Artin representation with
$\det r(c)=1$ and a cuspidal partner $\pi$; weight zero satisfies
\eqref{eq:parity}, and the weight-zero vectors of $\pi$ have Laplace
eigenvalue $1/4$ (Theorem~\ref{thm:level}).

The vector of $\pi$ which is the local newvector at every $p$ and has
weight zero at infinity gives, as in (C2d), a nonzero form with $t=0$
that is a $T_p$-eigenform for $p$ prime to the level and orthogonal to
the oldforms; by Theorem~\ref{thm:fricke}(1) a scalar multiple of it is
a newform with $t=0$.

\paragraph{(C2h).} Theorem~\ref{thm:symm}(a), for every newform of every
weight and every $m\ge1$, by Theorem~\ref{hyp:Sym}, which applies (LG)
through \cite[Corollary~18.7]{CompFun} only to non-dihedral Maass
newforms with $m\ge4$.

\paragraph{(C2i).} Let $N$ be squarefree and $\chi$ trivial. In odd
holomorphic weight, in particular in weight one, there is no such
newform (Proposition~\ref{prop:symmvac}(a)). For $t=0$ there is none
either: by (C2f), proved above from Theorem~\ref{hyp:SAtenplus}, it
would have an irreducible Artin partner of Artin conductor $N$ with
trivial determinant, which Proposition~\ref{prop:symmvac}(b) excludes.
In all remaining cases, a Maass newform with $t\ne0$ or a holomorphic
newform of even weight $k=w+1$, the newform is a normalized cuspidal
Hecke newform of level $\Gamma_0(N)$ and trivial character in the sense
of Theorem~\ref{hyp:SymC}, with the same parity $e$
(Theorem~\ref{thm:fricke}(2)), and the representation $\sigma$ there is
our $\pi$ (Theorem~\ref{thm:fricke}(5)).

The $b_p$ there are ours: for
$p\mid N$ our $T_p$ is the unitarily normalized $U_p$, since $\chi(p)=0$,
and in the holomorphic case
$H_p(y^{k/2}g)=y^{k/2}p^{(1-k)/2}T^{\mathrm{hol}}_pg$, as computed in the
proof of Theorem~\ref{thm:ramsel}(b) for $p\nmid N$, and by the same
computation, without the second term, for $p\mid N$. Its multiset $M_m$
is the multiset of shifts of part (ii), with $w=k-1$ and
$\delta=em\bmod 2$, and $\Sigma_m=\sum\mu$, since the imaginary parts
$(m-2r)t$ sum to zero. Theorem~\ref{hyp:SymC}(i)--(iii), obtained from
published theorems for holomorphic newforms and for $m\le3$, and
otherwise by applying (LG) through Theorem~\ref{hyp:Sym} and, at level
one with $m\ge6$, through \cite[Theorem~18.3]{CompFun}, gives, for
every $m\ge1$, a unitary cuspidal $\Pi_m$ on $\GL_{m+1}(\A_\Q)$ with
$L$-parameter $\Sym^m\rho_v$ at every place $v$ and Satake parameters
$S^m_p$, the $m$-fold products of those of $\pi$, at almost all $p$. So
it is the representation $\Sym^m\pi$ of the part, by the uniqueness
used in the proof of Theorem~\ref{thm:symm}(a), and it consists of a
single cuspidal member.

This is the hypothesis of Theorem~\ref{thm:symm}(c), which then gives
all assertions of (ii) except the location of the zeros: the local roots
$b_p^m$ at $p\mid N$ and the unramified roots elsewhere, the conductor
exponent $m\ord_pN$ and root number $(-p^{1/2}b_p)^m$ at $p\mid N$
(Lemmas~\ref{lem:symmsp} and \ref{lem:symmsf}), and an entire
$\Lambda(s,\Sym^m\pi)$ of order one with the stated shifts, conductor
$N^m$ and sign $i^{\sum\mu}\eta^m$. These agree with
Theorem~\ref{hyp:SymC}(ii),(iv), since $\eta=\prod_{p\mid
N}(-p^{1/2}b_p)$ (proof of Theorem~\ref{thm:symm}(c), where
$\mu_p(p)=p^{1/2}b_p$); the order one is
not part of Theorem~\ref{hyp:SymC} and comes from
Theorem~\ref{thm:symm}(c). For the zeros, apply (RH) of
\cite[Theorem~51.774]{CompGR} in the form of Statement~\ref{hyp:RH} with $F=\Q$, $n=m+1\ge2$ and $\pi=\Pi_m$: by
Theorem~\ref{thm:symm}(c), $C_{\Pi_m}=N^m$, $G_{\Pi_m}(s)=\prod_\mu
\Gamma_\R(s+\mu)$ over the shifts of part (ii), and
$L^{\mathrm{fin}}(s,\Pi_m)=L(s,\Sym^m\pi)$, so $H_{\Pi_m}=\Lambda_{\Pi_m}=
\Lambda(s,\Sym^m\pi)$, and all its zeros lie on $\Re s=1/2$. We use
Theorem~\ref{hyp:SymC}, the case $F=\Q$ of Statement~\ref{hyp:RH}, and
Theorem~\ref{hyp:SAtenplus} for the
absence of newforms at $t=0$. (Theorem~\ref{hyp:Sym} and the proof of part (b) of
Theorem~\ref{thm:symm} enter only through the proof of Theorem~\ref{hyp:SymC}.)

\paragraph{(C2j).} No hypothesis is used. Fix $t\in\R$ and a datum
$(f_0,e,(\beta_p))$, and for $N\ge1$ and a character $\chi'$ modulo $N$ let
$V(N,\chi')$ be the space of the part. By the recursions recalled in
(C2d), with $\chi'$ in place of $\chi$, on a $T_p$-eigenvector of
eigenvalue $c$ the operator $T_{p^j}$ acts by the coefficient of $X^j$ in
$(1-cX+\chi'(p)X^2)^{-1}$. So a nonzero form lies in $V(N,\chi')$ if and only if, for
almost all $p$, it is a $T_p$-eigenvector with an eigenvalue $c$ such that
$1-cX+\chi'(p)X^2=\prod_{z\in\beta_p}(1-zX)$. For a normalized newform $g$
with coefficients $b_n$ and character $\psi$, and $\beta_p$ the multiset of
nonzero roots of $X^2-b_pX+\psi(p)$, one has
$\prod_{z\in\beta_p}(1-zX)=1-b_pX+\psi(p)X^2$ and $\sum\beta_p=b_p$ at every
$p$.

First let $g$ be a normalized newform of eigenvalue $1/4+t^2$, level $f_0$,
character $\psi$, reflection sign $(-1)^e$ and representation $\pi$, and let
$\beta_p$ be as above. For $p\nmid f_0$, $\psi(p)\ne0$, so $\beta_p$ has two
elements, with product $\psi(p)$; for $p\mid f_0$, $\psi(p)=0$ and
$\beta_p\subset\{b_p\}$. Let $h\in V(N,\chi')$ be nonzero. Write
$h=\sum_ih_i$ with lifts in distinct cuspidal $\pi_i$, as in the setup of
the proof of Theorem~\ref{thm:ramsel}. At almost all $p$ the operator
$T_p$ acts on the spherical factor of each $\pi_i$ by the eigenvalue
$\sum\beta_p$ of $h$, and $\chi'(p)=\prod\beta_p$ is the value of their
common central character (Lemma~\ref{lem:adel}), so each $\pi_i$ has the
Satake parameters $\beta_p$ of $\pi$ at almost all $p$, and $\pi_i=\pi$ by
strong multiplicity one \cite[Theorem 10.26]{Getz}. So $h$ lies in $\pi$:
its character $\chi'$ is the one attached to the central character of $\pi$,
that is, it is induced from $\psi$ (as in (C2d)), and $f_0\mid N$, since
$c(\pi_p)=\ord_pf_0$ (Lemma~\ref{lem:frnew}(1)) and the lift of $h$ is fixed
by $K_1(N)$.

If $f_0\mid N$ and $\prod\beta_p=\chi'(p)$ for almost all $p$,
then $\chi'(p)=\psi(p)$ for almost all $p$, so $\chi'$ is induced from
$\psi$, by Dirichlet's theorem on primes in progressions; otherwise
$V(N,\chi')=0$. In the first case every form whose lift is a vector of
$\pi$ of weight $0$ and level $K_1(N)$ lies in $V(N,\chi')$, by the
criterion above with $c=b_p$. By (C2d) these forms are spanned by the
$g(dz)$, $d\mid N/f_0$, and their space has dimension $d(N/f_0)$; each
$g(dz)$ satisfies the reflection identity with $(-1)^e$. For
$p\nmid N/f_0$ we have $p\nmid d$, and $T_p$, formed with $\chi'$, maps
$g(dz)$ to $(T_pg)(dz)=b_pg(dz)$: the residues $dj$, $j\bmod p$, run over
all classes modulo $p$, $g$ has period $1$, and $\chi'(p)=\psi(p)$, both
being $0$ if $p\mid N$. With $\sum\beta_p=b_p$ and
$1-b_pX+\chi'(p)X^2=\prod_{z\in\beta_p}(1-zX)$ this gives the assertions
at $p\nmid N/f_0$. So the datum of $g$ has the stated properties, with
$\chi=\psi$.

Conversely let the datum have them, with the character $\chi$ modulo
$f_0$. Then $V(f_0,\chi)$ is a line; let $h$ span it. Every $p$ satisfies
$p\nmid f_0/f_0$, so $T_ph=(\sum\beta_p)h$ and
$1-(\sum\beta_p)X+\chi(p)X^2=\prod_{z\in\beta_p}(1-zX)$ for every $p$. By
the paragraph after Lemma~\ref{lem:old}, $h$ lies in a single cuspidal
$\pi$, of conductor $M\mid f_0$ since the lift of $h$ is fixed by
$K_1(f_0)$. The forms whose lifts are the vectors of $\pi$ of weight $0$
and level $K_1(f_0)$ have character $\chi$ and the good eigenvalues of $h$,
so they lie in $V(f_0,\chi)$; by (C2d) they form a space of dimension
$d(f_0/M)$.

Hence $M=f_0$, and by (C2d), with $N=f_0$, the form $h$ is a
multiple of a normalized newform $g$ of level $f_0$, whose character is
$\chi$. By Theorem~\ref{thm:fricke}(2), $g$ has a reflection sign; since
$h$ is a nonzero multiple of $g$ and satisfies $h(-\bar z)=(-1)^eh(z)$ by
the part, that sign is $(-1)^e$. By Theorem~\ref{thm:fricke}(1),
$b_p=\sum\beta_p$, so $1-b_pX+\chi(p)X^2=\prod_{z\in\beta_p}(1-zX)$, and
since $0\notin\beta_p$ the multiset $\beta_p$ is that of the nonzero roots
of $X^2-b_pX+\chi(p)$, at every $p$. The lift of $g$ lies in the space of
the part at level $f_0$.

\paragraph{(C3a), (C3b).} Theorem~\ref{thm:fricke}(1)--(5), for every
newform of every weight $w+1\ge1$ and every $t\in\R$. In detail: a newform
$f$ in the sense of Subsection~\ref{ssec:target} has $b_1\ne0$, and $f/b_1$
is a newform in the sense of the definition before Lemma~\ref{lem:frexp}
(Theorem~\ref{thm:fricke}(1)), hence normalized, with $e$ and $\eta$ from
Theorem~\ref{thm:fricke}(2),(3). For a normalized newform, uniqueness of
$\pi$ among unitary isobaric sums is shown in the proof of
Theorem~\ref{thm:fricke}(5), and $L_\infty(s,\pi)$ is the factor of
Theorem~\ref{thm:fricke}(4),(5), with $\tfrac{k-1}2=\tfrac w2$ in the
holomorphic case. The centre of $\mathfrak{gl}_2(\C)$ acts on $\pi_\infty$
by $0$, since the central character has finite order.

The Casimir element
$C$ of Lemma~\ref{lem:arch} acts on the irreducible $\pi_\infty$ by a
scalar, which we compute on the weight-$k$ vector given by $y^{k/2}f$:
there it acts as $-4\Delta_k$, that is, by $-4\lambda$, with
$\lambda=k(2-k)/4=\tfrac14-\tfrac{w^2}4$ in the holomorphic case (paragraph
\emph{Other positive weights over $\Q$} in Section~\ref{sec:odd}) and
$\lambda=\tfrac14+t^2$ in the Maass case. As
$E_{11}^2+E_{22}^2=\tfrac12\big((E_{11}+E_{22})^2+H^2\big)$, the Casimir
element $\sum_{i,j}E_{ij}E_{ji}$ of Subsection~\ref{ssec:target} equals
$\tfrac12C$ where the centre acts by $0$. So it acts by
$-2\lambda=2u^2-\tfrac12$, with $u=\tfrac w2$, resp.\ $u=it$. No
hypothesis is used.

\paragraph{(C3c).} Theorem~\ref{thm:ramsel}(b): at the infinite place
by Lemma~\ref{lem:ramselarch}(1), at the finite places by Theorem~\ref{hyp:Ram}.

\paragraph{(C3d).} Apply (RH) of \cite[Theorem~51.774]{CompGR}
in the form of Statement~\ref{hyp:RH} with $F=\Q$, $n=2$ and
the unitary cuspidal $\pi$ of the newform (its central character has
finite order). By Lemma~\ref{lem:mastnorm},
$H_\pi=\Lambda_\pi=\Lambda(s,\pi)$, so every zero of $\Lambda(s,\pi)$ lies
on $\Re s=1/2$. We use the case $F=\Q$ of Statement~\ref{hyp:RH}.

\paragraph{(C3e).} In weight one, Theorem~\ref{thm:odd} with $F=\Q$ gives
an irreducible Artin $r$ with $\det r(c)=-1$, so $\tr r(c)=0$, matching
$\pi$; as in (C2f), Lemma~\ref{lem:adel} gives $\det r\leftrightarrow\chi$,
and Theorem~\ref{thm:level} gives $c(\pi_p)=a_p$ and equality of local
factors. So the Artin conductor is $N$ (Theorem~\ref{thm:fricke}(5)), and
the Frobenius eigenvalues on $r^{I_p}$ are the nonzero roots of
$X^2-b_pX+\chi(p)$; these satisfy $z^M=1$ at every $p$, for the exponent
$M$ of $r(G_\Q)$ (Corollary~\ref{cor:cycl}); Lemma~\ref{lem:fwdallv}
and Theorem~\ref{thm:level} give the
correspondence at every place, the roots of unity and the integrality of
the $b_p$, with no hypothesis.

For $t=0$, (C2f) gives $r$, and
Theorem~\ref{thm:c4ten}(3) and its proof give that the $b_p$ lie in
$\Z[\zeta_M]$, and the nonzero roots, which are the Frobenius eigenvalues
on $r^{I_p}$ by (C2f), satisfy $z^M=1$ at every $p$ for the exponent $M$ of
$r(G_\Q)$ (Corollary~\ref{cor:cycl}). In both
cases every $r$ as in (C2) is a match for $\pi$, hence corresponds to
$\pi$ at every place by Lemma~\ref{lem:fwdallv}. For $t=0$ we use
Theorem~\ref{hyp:SAtenplus}.

\paragraph{(C4).} Theorem~\ref{thm:c4ten}(1). We use
Theorem~\ref{hyp:SAtenplus}.

\paragraph{(C5).} (C5a) is (C4). (C5b): every two-dimensional Artin
representation corresponds at every place to a unitary isobaric sum,
unique among all automorphic representations, by
Theorem~\ref{thm:backward}(1) and Theorem~\ref{thm:c4ten}(4) (uniqueness
among all automorphic representations rests on \cite{JS81}); matches
are unique up to conjugacy by Theorem~\ref{thm:level}. (C5c) is
Theorem~\ref{thm:backward}(1). We use Theorem~\ref{hyp:SAtenplus}.

(C5d), with no hypothesis. Let $\varphi$ be an eigenform over $F$ of level
$\nn$ and central character $\omega$. Since $\varphi$ is bounded and cuspidal, it lies
in $L^2_0=L^2_{\rm cusp}(Z(\A)G(F)\backslash G(\A),\omega)$. By the theorem
of Gelfand and Piatetski-Shapiro \cite[Lecture~3, Theorem~3.7]{CogdellFields},
$L^2_0$ is a Hilbert direct sum of irreducible unitary representations with
finite multiplicities. Their $K$-finite vectors are irreducible constituents
of the space of cusp forms (Section~\ref{sec:classical}, \emph{Growth and
decomposition}), so each occurs once \cite[Proposition~11.1.1 and the
preceding paragraph]{JL}.
The orthogonal projection $P_\pi$ commutes with right translation.

Hence,
for $v\nmid\nn$, it commutes with $T_v$, which is right convolution by a
$\GL_2(\OO_v)$-bi-invariant function, on $K(\nn)$-fixed vectors. So if
$P_\pi\varphi\ne0$, then $\pi_v$ is unramified with Satake parameters
$\{\alpha_v,\beta_v\}$ for every $v\nmid\nn$. By strong multiplicity one
\cite[Theorem 10.26]{Getz}, $P_\pi\varphi\ne0$ for exactly one $\pi$. Then
$\varphi=P_\pi\varphi$ lies in the closed space of $\pi$ and in that of no
other cuspidal constituent, and $\pi$ is the
only unitary cuspidal representation with these parameters at almost all
$v$. If moreover $\varphi$ is smooth and $K_\infty$-finite, it is a
$K_\infty$-finite vector of the admissible unitary representation on the
closed space of $\pi$, hence a smooth $K_\infty$-finite vector of $\pi$;
the converse is clear.

Next let $\varphi\ne0$ be a bounded continuous cusp form
with central character $\omega$, invariant under an open subgroup $K$ of
$G(\A_f)$, and, for $v$ outside a finite set $S$, invariant under
$\GL_2(\OO_v)$ and a $T_v$-eigenfunction with Satake parameters. Then
$|\omega|=1$, as $\varphi\ne0$ is bounded and
$|\varphi(zg)|=|\omega(z)||\varphi(g)|$. Since $K$ is open, it contains
$K(\pp_v^{m_v})$ at each $v\in S$ for some $m_v\ge1$, so $\varphi$ is
invariant under $K(\nn)$ with $\nn=\prod_{v\in S}\pp_v^{m_v}$, and it is an
eigenform of level $\nn$, supported exactly on $S$.

Conversely let $\pi$ be unitary
cuspidal. Its vector which is the local newvector at every finite $v$
\cite[Theorem 1.2.1, pp.~7--8]{Schmidt} and a nonzero $K_\infty$-finite
vector of one $K_\infty$-type at infinity is a bounded cusp form
(Section~\ref{sec:classical}, \emph{Growth and decomposition}), invariant
under the principal congruence subgroup of level
$\nn=\prod_v\pp_v^{c(\pi_v)}$ and, for $v\nmid\nn$, an eigenvector of
\eqref{eq:cosets} with eigenvalue $\alpha_v+\beta_v$, where
$\alpha_v\beta_v=\omega_v(\varpi_v)$ (Lemma~\ref{lem:old}); the centre and
the Casimir element act on it by scalars, as $\pi_\infty$ is irreducible. So
it is an eigenform, of level supported exactly where $\pi$ ramifies.

By the
computation in the proof of Lemma~\ref{lem:archcentre}, the centre and the
Casimir element act on $I(\sgn^{e_1},\sgn^{e_2})$ and on $I(1,1)$ by $0$
and $-1/2$; with Lemmas~\ref{lem:archcentre} and \ref{lem:fwdconstituent},
$\pi$ is of type \eqref{eq:infty} if and only if one, equivalently every,
eigenform in $\pi$ on which the centre and the Casimir elements act by
scalars is of Artin type: on such an eigenform these scalars are those of
$\pi_\infty$, since they are inherited by its nonzero $K_\infty$-isotypic
projections, which are $K_\infty$-finite vectors of $\pi$.

The formalization asks
only for the existence of an Artin-type eigenform in $\pi$, for the
Artin type of smooth $K_\infty$-finite eigenforms in $\pi$, and for the
values $0$ of the exponents of smooth eigenforms in $\pi$ on which the
centre and the Casimir elements act by scalars; all are covered. Now let $\varphi$ in $\pi$ be an
eigenform of level $\nn$ and $r$ an Artin representation. If
$\det(X-r(\Frob_v))=(X-\alpha_v)(X-\beta_v)$ at every $v\nmid\nn$, then
$\omega_v(\varpi_v)=\alpha_v\beta_v=\det r(\Frob_v)$ for almost all $v$, so
$\omega$ corresponds to $\det r$ (Subsection~\ref{ssec:infinite}) and has
finite order; then $r$
is irreducible, unique up to isomorphism and corresponds to $\pi$ at every
place (Lemma~\ref{lem:fwdallv}), and $\pi$ is of type \eqref{eq:infty}
(Theorem~\ref{thm:level}).

Conversely, if $r$ corresponds to $\pi$ at every
place and $v\nmid\nn$, then $\pi_v$ has a $\GL_2(\OO_v)$-fixed vector, the
local correspondence preserves $L$-factors
\cite[Theorem 2.9, p.~13]{ABPS}, and, in the conventions of the proof of
Lemma~\ref{lem:fwdallv}, $L(s,r_v^\vee)=L(s,\pi_v)$ has degree two in
$q_v^{-s}$; so $r$ is unramified at $v$ with
$\det(X-r(\Frob_v))=(X-\alpha_v)(X-\beta_v)$. If $r$ has these
polynomials for $\varphi$ and $\varphi'$ is an eigenform in a unitary
cuspidal $\pi'$, then $r$ has them for $\varphi'$ if and only if $\pi'$
has the Satake parameters of $\pi$ at almost all $v$, that is $\pi'=\pi$.
Finally $\det r$ corresponds to $\omega$ by reciprocity and Chebotarev
(Subsection~\ref{ssec:infinite}); at a real $w$, with
$\pi_w=I(\sgn^{e_1},\sgn^{e_2})$, the eigenvalues of $r(c_w)$ are
$(-1)^{e_1},(-1)^{e_2}$ (Subsection~\ref{ssec:twosigns}), so
$\det r(c_w)=(-1)^{e_1+e_2}=\omega_w(-1)$, the central character of
$I(\mu_1,\mu_2)$ being $\mu_1\mu_2$.

\paragraph{(C6).} Proposition~\ref{prop:signs} (every real signature),
with no hypothesis.

\paragraph{(C7).} (C7a): Section~\ref{sec:classical}, Lemma~\ref{lem:adel},
and over $\Q$ the paragraph \emph{Other positive weights over $\Q$} in
Section~\ref{sec:odd}; no hypothesis. For the dictionary, each space of
forms with fixed data is finite dimensional and spanned by simultaneous
good-prime eigenforms (Section~\ref{sec:classical}, \emph{Growth and
decomposition}, and the paragraph after Lemma~\ref{lem:old}). An eigenform
belongs to exactly one cuspidal $\pi$ (the same paragraph), which is
unitary, as a constituent of $L^2_{\rm cusp}$ (Section~\ref{sec:classical},
\emph{Growth and decomposition}), and its lift is unique
(Lemma~\ref{lem:adel}). A nonzero vector of a unitary cuspidal $\pi$ that
is the lift of a family of the given weights and level gives, by the
converse in Lemma~\ref{lem:adel}, a form with the character attached to the
central character, whose Laplace eigenvalues are given by the Casimir
elements, which act on the irreducible $\pi_\infty$ by scalars, and which is
an eigenform: for $v\nmid\nn$ the vector is fixed by $\GL_2(\OO_v)$, and
\eqref{eq:cosets} acts on the spherical line of $\pi_v$ by a scalar
(Lemma~\ref{lem:old}). Every cusp form is bounded (Section~\ref{sec:classical},
\emph{Growth and decomposition}; for a single function on
$\HH^{r_1}\times\HH_3^{r_2}$, see (C7e) below). The dictionary of (C5) is (C5d). (C7b):
Theorem~\ref{thm:c4ten}(2).

If $f\ne0$ has these Laplace eigenvalues and
$H_vf=cf$ for some $v\nmid\nn$, then $c$ is an eigenvalue of $H_v$ on the
space $S$ of forms with the data of $f$. $H_v$ is diagonalizable on the
finite-dimensional space $S$, which is spanned by eigenforms; so $c$ is the
$H_v$-eigenvalue of one of finitely many eigenforms $g_1,\dots,g_m$
spanning $S$. Theorem~\ref{thm:c4ten}(2) and Corollary~\ref{cor:cycl} give
$M_i$ with all good eigenvalues of $g_i$ in $\Z[\zeta_{M_i}]$; take
$M=\mathrm{lcm}(M_i)$, which depends only on $S$. (C7c):
Theorem~\ref{thm:level} for a given match (the parity
\eqref{eq:parity}, the reflection sign of Subsection~\ref{ssec:twosigns},
and the Laplace eigenvalues $1/4$ and $1$), with no hypothesis. (C7d):
Theorem~\ref{thm:backward}(2),(3), through Theorem~\ref{thm:c4ten}(4); the
form of part (3) has level $\nn_r=\prod_v\pp_v^{a_v}$, which is supported
exactly where $r$ ramifies, since $a_v=0$ exactly when $r$ is unramified at
$v$ (proof of Theorem~\ref{thm:level}). (C7e): Theorem~\ref{thm:ramsel}(c),
by Theorem~\ref{hyp:Sel}. (C7f): Theorem~\ref{thm:ramsel}(d), by
Theorem~\ref{hyp:Ram}. (C7g), with no hypothesis: given $k$, prescribe
$r(c_w)=1_2$ where $k_w$ is even and $r(c_w)=\diag(1,-1)$ where $k_w$ is
odd. Proposition~\ref{prop:signs} gives an irreducible Artin $r$ with these
conjugations, so $\det r(c_w)=(-1)^{k_w}$, and with a cuspidal partner. By
Theorem~\ref{thm:level}, the space of classical forms of weight $k$,
spherical at the complex places, with the character attached to $\det r$
and good eigenvalues $\tr r(\Frob_v)$ is a line at level
$\prod_v\pp_v^{a_v}$, and its nonzero elements are eigenforms with Laplace
eigenvalues $1/4$ and $1$. (C7h), with no hypothesis: let $f$ be a cusp
form, $w$ a real place with $\mu_w=\tfrac k2(1-\tfrac k2)$, $k=k_w$, and
$\Phi$ the lift of $f$.

On the section at $w$, with the other variables
fixed, the product rule gives
$X_-^{(k)}f=y^{1+k/2}(\partial_y-i\partial_x)(y^{-k/2}f)$ for every
$k\in\Z$, as in the paragraph \emph{Other positive weights over $\Q$}. The
real Lie algebra acts on $\Phi$ by skew-adjoint operators for the cuspidal
inner product, so the adjoint of $X_-$ is $-X_+$ (proof of
Theorem~\ref{thm:odd}), and \eqref{eq:ladder} with the lower signs gives
$\|X_-^{(k)}\Phi\|^2=\langle(\Delta_k-\tfrac k2(1-\tfrac k2))\Phi,\Phi\rangle=0$.
Hence $X_-^{(k)}f=0$ on every component, that is
$(\partial_x+i\partial_y)(y_w^{-k/2}f)=0$, and $y_w^{-k/2}f$ is holomorphic
in $z_w$.

The same computation applies to a single function on
$\HH^{r_1}\times\HH_3^{r_2}$ invariant under a principal congruence
subgroup, with the Petersson product on the quotient, which is the
generality of the formalization: $X_-^*=-X_+$ there by integration by parts,
justified by the rapid decay of cusp forms at the cusps. The same
generality is reached in (C7e): such a function, of weights $k_w$ and
Laplace eigenvalues $\mu_w$, invariant under
$\Gamma(N)=\{\gamma\in\SL_2(\OO_F):\gamma\equiv1\bmod N\}$. Let $U$ be the
group of totally positive units congruent to $1$ modulo $N$. Then $U^2$ has
finite index in $\OO_F^\times$, so by Chevalley's theorem \cite{Chev51}
there is $N'$ with $N\mid N'$ such that every unit congruent to $1$ modulo
$N'$ lies in $U^2$.

Let $K'=K(N')$. If $\gamma\in G(F)\cap G_\infty^+K'$,
then $\det\gamma$ is a totally positive unit congruent to $1$ modulo $N'$,
so $\det\gamma=\eta^2$ with $\eta\in U$, and $\eta^{-1}\gamma\in\Gamma(N)$.
The scalar $\eta$ acts trivially on the upper space, with slash factor $1$.
Hence $f$ is invariant under $G(F)\cap G_\infty^+K'$, and, extended by zero from the identity component,
gives a cuspidal function $\Phi$ on $G(F)\backslash G(\A)$ fixed by an
open compact subgroup of $G(\A_f)$ and by the identity component of the
centre at infinity, of weights $k_w$, on which the Casimir elements act
by $-4\mu_w$ (Lemma~\ref{lem:arch}).

The centre modulo $Z(F)$ and these
subgroups is a finite abelian group (a ray class group), so $\Phi$ is the
finite sum of its components $\Phi_\omega$ with finite-order central
characters $\omega$, each bounded (Section~\ref{sec:classical},
\emph{Growth and decomposition}); hence $f$ is bounded, and some
component $\Phi_\omega$ of $\Phi$
with a unitary central character $\omega$ is nonzero, with the same weights
and Casimir eigenvalues, and some projection $P_\pi\Phi_\omega$ to an
irreducible unitary cuspidal $\pi$ is nonzero (as in (C5d)). The proof of
Theorem~\ref{thm:ramsel}(c), applied to $\pi$ and this vector, gives the
bounds of (C7e) for $\mu_w$. We use Theorems~\ref{hyp:SAtenplus},
\ref{hyp:Sel} and \ref{hyp:Ram}.

\paragraph{(C8).} (i): Theorem~\ref{thm:level}, \eqref{eq:dimension} and
Lemma~\ref{lem:old}, for a given match, with no hypothesis. (ii):
Theorem~\ref{thm:backward}(3) through Theorem~\ref{thm:c4ten}(4),
existence and uniqueness up to a scalar. We use
Theorem~\ref{hyp:SAtenplus}.

\paragraph{Dependence of the eight assertions.} The hypotheses of this paper
are Hypotheses~\ref{hyp:T}, \ref{hyp:W}, \ref{hyp:SA} and
\ref{hyp:LGglob} (Subsection~\ref{ssec:inputs}); \ref{hyp:RF},
\ref{hyp:P}, \ref{hyp:Gen}, \ref{hyp:Ind} and \ref{hyp:Einf}
(Section~\ref{sec:forward}); \ref{hyp:SAten}
(Section~\ref{sec:backward}); and \ref{hyp:ai}, \ref{hyp:gal},
\ref{hyp:lg} and \ref{hyp:alg} (Section~\ref{sec:conditional}). The
intermediate statements are Theorems~\ref{hyp:SAtenplus}
(Subsection~\ref{ssec:c4ten}), \ref{hyp:Sel}
(Subsection~\ref{ssec:ramsel}), \ref{hyp:Sym}
(Subsection~\ref{ssec:symm}) and \ref{hyp:SymC} (Subsection~\ref{ssec:master}), and
Statement~\ref{hyp:RH} (Subsection~\ref{ssec:master}), of which only the
case $F=\Q$ is applied. The
results cited above are Theorems~\ref{thm:fricke}, \ref{thm:level},
\ref{thm:odd}, \ref{thm:c4ten}, \ref{thm:backward}, \ref{thm:ramsel} and
\ref{thm:symm}, Propositions~\ref{prop:signs}, \ref{prop:symmvac} and
\ref{prop:artgrp}, Corollaries~\ref{cor:cycl} and \ref{cor:backQ}, and
Lemmas~\ref{lem:adel}, \ref{lem:finimgrp}, \ref{lem:arch}, \ref{lem:old}, \ref{lem:frexp},
\ref{lem:frcoef}, \ref{lem:frnew}, \ref{lem:archcentre},
\ref{lem:fwdconstituent}, \ref{lem:fwdallv}, \ref{lem:backpi},
\ref{lem:symmsp}, \ref{lem:symmsf} and \ref{lem:symmcond}.
Theorems~\ref{thm:fricke}, \ref{thm:level} and \ref{thm:odd},
Propositions~\ref{prop:signs} and \ref{prop:symmvac},
Corollary~\ref{cor:cycl} and the lemmas other than
Lemma~\ref{lem:backpi} are proved without any hypothesis.

The setup
paragraph of the proof of Theorem~\ref{thm:ramsel}, used in (C2c), (C2d)
and (C2j), uses no hypothesis. Among the parts, Theorem~\ref{hyp:Sel}
is used only in (C2b), for its Selberg part, and in (C7e), and
Theorem~\ref{hyp:Ram} only in (C2d), for the Euler product in
$\Re s>1$, and in (C2e), (C3c) and (C7f). Theorem~\ref{thm:c4ten} uses only
Theorem~\ref{hyp:SAtenplus}, whose part (Im) uses Proposition~\ref{prop:artgrp}
with the frame of (Grp); Lemma~\ref{lem:backpi} only assertion
(H-a) of Hypothesis~\ref{hyp:SAten}, and Theorem~\ref{thm:backward} and
Corollary~\ref{cor:backQ} only \eqref{eq:backinput}, both of which we
obtain from Theorem~\ref{hyp:SAtenplus} (Theorem~\ref{thm:c4ten}(4)); Theorem~\ref{thm:ramsel} only
Theorem~\ref{hyp:Sel} in part (c), applying Theorem~\ref{hyp:Ram} for the finite places. Theorem~\ref{thm:symm}(a) uses
only Theorem~\ref{hyp:Sym}, and Theorem~\ref{thm:symm}(c) only its
displayed hypothesis, supplied here by Theorem~\ref{hyp:SymC}.
The case $F=\Q$ of Statement~\ref{hyp:RH} is applied directly, as (RH) of
\cite[Theorem~51.774]{CompGR} over $\Q$. Hence none of
Hypotheses~\ref{hyp:T}, \ref{hyp:W}, \ref{hyp:SA}, \ref{hyp:LGglob},
\ref{hyp:RF}, \ref{hyp:P}, \ref{hyp:Gen}, \ref{hyp:Ind},
\ref{hyp:Einf}, \ref{hyp:SAten}, \ref{hyp:ai}, \ref{hyp:gal},
\ref{hyp:lg} and \ref{hyp:alg} is used. This completes the proof of
Theorem~\ref{thm:master}.\qed

\begin{table}[p]
\centering
\caption{Proof dependencies and the three assertions applied in the main theorem}\label{tab:closures}
\small
\renewcommand{\arraystretch}{1.18}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.26\linewidth}X@{}}
\toprule
Step & Argument and results applied\\
\midrule
\multicolumn{2}{@{}l}{\textit{Forward references and restricted conclusions}}\\
Holomorphic vectors in Lemma~\ref{lem:frnew}
& Lemma~\ref{lem:posweights} uses \eqref{eq:ladder} and cuspidality.
It requires no Artin attachment.\\
Residual comparisons
& Theorem~\ref{thm:residual} recovers the kernel from one injective
comparison. Lemma~\ref{lem:jointres} uses two characteristics with
pointwise torsion or joint injectivity. The comparisons are still required.\\
Finite-image twists
& Applying \cite[Theorem~1.1]{CompAH} in Theorem~\ref{thm:oneplace}
gives holomorphy. Corollary~\ref{cor:booker} suffices over $\Q$.\\
One icosahedral induction
& Corollary~\ref{cor:oneindmatch} applies \cite[Theorem~1.1]{CompAH}
to \eqref{eq:singleorders}. A realization of $A$ is required.\\
Quintic induction
& Corollary~\ref{cor:quintoneclass} uses \eqref{eq:twoindmass}
and the condition \eqref{eq:quintoneclass} on one class.
Corollaries~\ref{cor:quintchoose} and~\ref{cor:pentagon}
allow abelian and certain solvable auxiliary extensions.\\
Sextic and split-prime criteria
& Corollaries~\ref{cor:sexticmatch} and~\ref{cor:majoritymatch}
apply \cite[Theorem~1.1]{CompAH} to the projective field.
The comparison or density condition is still required.\\
Imaginary quadratic converse
& Theorem~\ref{thm:iqfinite} uses Lemmas~\ref{lem:iqisolate},
\ref{lem:iqspacing} and~\ref{lem:iqvisible}, then
Proposition~\ref{prop:twists}. Its proof does not use
Theorem~\ref{thm:oneplace}.\\
Automorphic to Artin over $\Q$
& Theorem~\ref{thm:c4ten}(2) proves (C2f) from \eqref{eq:imtwo}.
Apply (SH) for (EM) and Proposition~\ref{prop:artgrp} with (Grp)
for the finite-image partner.\\
Level and signs
& Theorem~\ref{thm:level} gives \eqref{eq:dimension} and
\eqref{eq:parity} once a match exists.\\
Prime interval estimate
& Theorem~\ref{thm:sharpinterval} gives the estimate used in
Section~\ref{sec:exponents} under the analytic hypotheses verified there.\\
Finite temperedness
& Theorem~\ref{hyp:Ram} applies \cite[Theorem~112.4]{CompRam}.
For (X) apply \cite[Theorem~28.1]{CompCover}.\\
Archimedean temperedness
& Theorem~\ref{hyp:Sel} applies (SH), then \cite[Theorem~8.43 and
Lemma~8.20]{CompSel} to the weak products over $\Q$ of
\cite[Corollary~9.4]{CompSel}. Theorem~10.49 there, used for
Corollary~9.4, applies \cite[Statements~3.1 and~5.4]{CompTC}.\\
Zeros for matched forms
& Proposition~\ref{prop:lfn} and \cite[Theorem~1.1]{CompAH}
give the result directly. Lemma~\ref{lem:rhfactor} gives a second
route through the kernel field.\\
\midrule
\multicolumn{2}{@{}l}{\textit{Three assertions applied in the proof of the main theorem}}\\
(SH) Weak induction to $\Q$
& Applying (SH) of \cite[Theorem~194.1]{CompBI} gives the
transfers. Proposition~\ref{prop:finiteauxind} gives a finite criterion.
Applying \cite[Theorem~1.1]{CompSA}, we obtain (EM).\\
(LG) Global group
& Over $\Q$, by \cite[Statement~18.1]{CompFun} we obtain the group and local laws.
Apply \cite[Corollary~18.7 and Theorem~18.3]{CompFun} for the symmetric
powers of non-dihedral Maass forms with $m\ge4$; published theorems give
the other cases (Theorem~\ref{thm:symm}).
Over every $F$, (Grp) is the frame given by (Tr) and (Grp) of
\cite[\S\S61.9--61.10]{CompLG}, with its laws (Comp) and (Int)
of \cite[\S61.10]{CompLG}; with (EM),
Proposition~\ref{prop:artgrp} gives (Im), including \eqref{eq:imtwo}.\\
(RH) Standard functions over $\Q$
& Apply \cite[Theorem~51.774]{CompGR} over $\Q$ in ranks $n\ge2$, which applies
numerical shtukas of rank $n$ over $\Q$ \cite[Definition~51.711 and Theorem~51.802]{CompGR}.
Theorem~33.1 there gives a sufficient geometric criterion.
The finite-image case alone does not cover all cusps.\\
\bottomrule
\end{tabularx}
\end{table}

\paragraph{What a single global datum supplies.}
Suppose that a Langlands datum exists in the sense of
\cite[Definition~61.12]{CompLG}. This is a stronger hypothesis than a
group realizing Satake parameters over $\Q$ alone. In particular its
laws (Ar) and (Eq$^+$) include arithmetic and zero assertions.
We show that the datum supplies (SH), (LG1)--(LG6) of
\cite[Statement~18.1]{CompFun}, the split-prime condition $\mathcal S(K)$
of \cite[Theorem~1.3]{CompSA} and (RH).

For every number field $K\subset\overline\Q$ take $Z_K=g^{-1}(G_K)$.
Applying \cite[Propositions~61.5 and~61.6]{CompLG} gives a correspondence between unitary isobaric sums
and continuous finite-dimensional unitary representations
in both directions with the same number of constituents. By (Gd)
almost every finite place is good, so inertia and the local $\mathrm{SU}(2)$
act trivially there. By (Fr) the specified Frobenius class is represented
by $j_v(\Phi_v,1)$. Raising this matrix to powers gives the attachment
identities of \cite[\S61.9]{CompLG}, including the dimension at power zero.

The surjection $g$ and local maps have the restrictions and conjugations
prescribed in \cite[\S192.1]{CompBI}, on choosing the same prolongations.
The preceding correspondence for cusps over $K$ gives part (a) there,
and the reverse correspondence over $\Q$ gives part (b).
Applying \cite[Proposition~192.1]{CompBI} gives (SH).
For comparison, applying \cite[Theorem~187.8]{CompLR} with
\cite[Hypothesis~187.1]{CompLR} also gives (SH). This alternative
requires weak induction from each auxiliary compositum. Taking the
auxiliary field equal to $\Q$ would already require (SH).

Over $\Q$ we have now verified (LG1)--(LG3) of
\cite[Statement~18.1]{CompFun}. Applying \cite[Theorem~61.355 and Corollary~61.359]{CompLG}
gives (LG4) and (LG5), respectively. For (LG6) apply \cite[Proposition~61.16]{CompLG}. For holomorphic forms and for Maass forms with
$t\ne0$ it gives $\mathrm{SU}(2)\subseteq\overline{\rho(Z_\Q)}$.

For $\mathcal S(K)$ we can dispense with (SH). Let $\pi$ be a unitary cusp of
rank $n$ over $K$ of Artin type at infinity. Applying
\cite[Corollary~61.14]{CompLG} gives a continuous finite-image
representation $r$ matching its Satake parameters at almost every
place. This is precisely where the datum uses (Ar). Take $L/K$ to be
the finite Galois extension cut out by $\ker r$. At every completely
split place outside the exceptional set the trace is $n$, since either
Frobenius convention gives the identity in $\Gal(L/K)$. By Chebotarev
\cite[Theorem~8.31]{ANT}, with $Y=\log(1/(s-1))$,
\[
 \frac{[L:K]}{Y}
 \sum_{v\ \mathrm{split\ completely\ in}\ L}
 q_v^{-s}\longrightarrow 1\qquad(s\downarrow1).
\]
Deleting finitely many terms changes this expression by $O(1/Y)$.
Thus the limit in $\mathcal S(K)$ equals $n$. This argument needs neither
irreducibility of $r$ nor a comparison at ramified places.

Finally let $Y$ be unitary cuspidal of rank $n\ge2$ over $\Q$.
Its corresponding representation $\rho$ is irreducible.
Applying the same finite and archimedean comparisons in
\cite[\S61.9]{CompLG} identifies every finite Euler polynomial,
including the monodromy contribution, and identifies
the gamma product for the shifts in (Eq$^+$). With $C$ and the multiset
of real $\tau$ from that law, substitution gives
\[
 \Lambda_\rho(s)=(C/C_Y)^{s/2}\Lambda_Y(s)
       \prod_\tau(s-i\tau)(s-1-i\tau).
\]
The equality holds first for $\Re s>1$ and then by continuation.
Here $a_Y=0$ in Statement~\ref{hyp:RH} since $n\ge2$.
The conductor ratio is positive, so its exponential never vanishes.
Since $\Lambda_Y$ is entire, a nonempty multiset of $\tau$ would
give a zero of $\Lambda_\rho$ at $i\tau$, contrary to the zero assertion
of (Eq$^+$). Thus the multiset is empty and the two completions have
the same zeros with multiplicity. This proves (RH).
This implication uses the zero assertion itself. Compatibility of local
parameters alone would not justify this last step.

\emph{Scope of the construction.} Applying \cite[Theorem~61.366]{CompLG} with (Tr), (Grp),
(GRH) and (Art) produces such a datum. In that theorem (GRH) already imposes the critical-line
condition on cuspidal completions in every rank over every number field,
and (Art) already supplies a finite-image weak match for each cusp
of Artin type at infinity. Consequently that construction cannot serve
as an independent proof of (RH) or of $\mathcal S(F)$.
Proposition~\ref{prop:artgrp} uses a frame with (Comp) and (Int) in place of (Art).

\paragraph{A finite criterion at each prime for weak induction.}
We isolate the last step of the varying-field argument of
\cite[Theorem~187.8]{CompLR}. The number of auxiliary fields needed at a given prime
can be bounded in terms of the induced rank, even when the auxiliary
fields vary with the prime.

\begin{proposition}\label{prop:finiteauxind}
Let $\sigma$ be a unitary cusp of rank $n$ over $K$, put $D=n[K:\Q]$,
and let $S$ consist of the primes ramified in $K$ or below a place of
ramification of $\sigma$. For $v\notin S$ let $t_v$ be the Frobenius
multiset of the direct sum of the inductions of the unramified parameters
of $\sigma_w$ from $W_{K_w}$ to $W_{\Q_v}$ over $w\mid v$.
Consider a collection of finite abelian extensions $k/\Q$, each
linearly disjoint from $K$ and unramified on $S$. Write $R_k$ for
the finite primes ramified in $k$ and $X_k$ for the character group
of $\Gal(k/\Q)$, viewed as Hecke characters.
Suppose that for each $k$ a unitary isobaric sum $A_k$ over $\Q$ has
Satake multiset $t_v\cdot\{\chi(v):\chi\in X_k\}$ at almost all $v$,
where the dot takes all pairwise products. Suppose also that
\begin{enumerate}
\item for any two members, possibly equal, there is a member unramified
at every prime in the union of their ramification sets;
\item for almost every $v\notin S$ there are $r$ members (allowing repetition) unramified
at $v$ with pairwise coprime residue degrees $f_1,\ldots,f_r$ there,
where $2^{r-1}>D$.
\end{enumerate}
Then $\sigma$ has a weak unitary induction to $\Q$.
\end{proposition}

\begin{proof}
By \cite[Corollary~23.5]{CompBI} each $A_k$ is unramified outside
$S\cup R_k$ and has the stated multiset there. Write $U_k$ for the
subsum of its cuspidal constituents unramified outside $S$, retaining
multiplicities, and $A*X$ for the sum of the twists of $A$ by $X$.
For $R_k\cap R_l=\varnothing$, comparison at almost every prime gives
$A_k*X_l=A_l*X_k$ by \cite[Theorem~1.1(1)]{CompBI}.
Retain just the constituents unramified outside $S\cup R_k$.
On the left only the trivial twist survives. Indeed every nontrivial
Dirichlet character in $X_l$ ramifies at some prime of $R_l$,
where the original constituent is spherical. Twisting its unramified
parameter introduces nontrivial scalar inertia. On the right every
twisting character is unramified on $R_l$, so precisely the twists of $U_l$
survive. Thus $A_k=U_l*X_k$. Retaining only constituents unramified
outside $S$ now gives $U_k=U_l$ by the same argument.
The first condition provides a common comparison field for any pair,
so all $U_k$ equal one sum $U$ and $A_k=U*X_k$ for every $k$.
Comparison of ranks gives $\operatorname{rank}U=D$.

At a prime in the second condition put $B=\mathrm{Sat}_v(U)$.
For each of these $r$ members, with residue degree $f$, every $\chi(v)^f=1$.
Taking $f$-th powers in the two descriptions of the Satake multiset
of $A_k$ and cancelling the common multiplicity $|X_k|$ gives
$B^f=t_v^f$ as multisets. If any $f=1$ we are done.
Otherwise put $h=\prod_i f_i$ and separate the two multisets into
cosets of $\mu_h$ in $\C^\times$. Taking $f_i$-th powers cannot
identify elements in distinct cosets. In each coset choose a base
point and use $\mu_h=\prod_i\mu_{f_i}$. The fibers of the $f_i$-th
power map are precisely the fibers of deletion of coordinate $i$.
Thus all one-coordinate deletions agree. The mass in each coset is
the same on both sides and at most $D<2^{r-1}$. Applying
\cite[Lemma~17.1, first assertion]{CompBI} gives equality in each
coset. Hence $B=t_v$ at almost every prime.
\end{proof}

The strict bound is sharp for this multiset argument alone.
If all $f_i>1$, choose $1\ne\zeta_i\in\mu_{f_i}$.
The products $\prod_{i\in J}\zeta_i$ for even and odd subsets $J$
give disjoint multisets of size $2^{r-1}$ by coprimality. Adding $i$ to $J$ or removing it
from $J$ pairs the two multisets with identical $f_i$-th powers.
This does not assert that such multisets occur globally.

\emph{Real exponents in the auxiliary induction.}
It suffices that the proposed $A_k$ be isobaric with real exponents.
At a prime of simultaneous unramifiedness where the multiset identity
holds, the roots of $t_v$ have modulus one. Indeed each block above
$w\mid v$ replaces a Satake root $\alpha$ of $\sigma_w$ by all its
$f(w/v)$-th roots, and $|\alpha|=1$ by Theorem~\ref{hyp:Ram}.
The characters in $X_k$ preserve this modulus. For a constituent
$B|\det|^x$ of $A_k$ with $B$ unitary cuspidal and $x$ real, the
same theorem gives modulus $v^{-x}$ for every root. Hence $x=0$.
Exactly the same argument over a number field, with $q_v$ in place
of $v$, makes any weak isobaric induction of a unitary cusp unitary.
It also applies to weak base change, where roots are raised to residue
degrees. In each case one good place suffices.

For the fields of \cite[Hypothesis~187.1]{CompLR}, take the prescribed
set of primes to contain $S$. The unramifiedness condition implies
$K\cap k=\Q$ as in Step~1 of the proof of Theorem~187.8 there.
That step constructs $A_k$ by abelian base change and weak induction
of its constituents. Enlarging the prescribed set gives the first
condition. For the second include $v$ and apply Lemma~187.7 there
to $r$ distinct sufficiently large primes $s_i$. The resulting residue
degrees divide $s_i$, respectively. A repeated field here has degree
one at $v$, which already gives equality. Applying
\cite[Lemma~187.16]{CompLR} with \cite[Hypotheses~187.10 and~187.11]{CompLR}
gives the varying fields. These are separate statements:
the latter counts systems admitting simultaneous weak base changes,
whereas the former deduces induction of an arbitrary cusp to the base
field from that count. The finite criterion does not construct the sums $A_k$.

\paragraph{The sign in the volume comparison for (RH).}
One can verify the Liouville hypothesis in \cite[Theorem~51.38]{CompGR} for the following choice of evaluations. Take the far
height data of Proposition~51.11 there, with constant excess $C$
and injective sites. Use its scalar maps $\rho_\phi$ in the same
limit space, and let $K,M_0$ be as in that proposition.
Use $-c$ for $c\in K$. Indeed, the covering condition in
Definition~51.37 there becomes
\[
 \forall c\in K\quad\exists a\in A\quad\forall b\in B
 \qquad (-c)(\phi_{ab})<-1,
\]
exactly the strict lower bound $c(\phi_{ab})>1$ of
Proposition~51.11. Applying that proposition with the maps $e_a$
and $\sigma$ of Theorem~51.10 gives
\[
 \operatorname{rk}\operatorname{im}\sigma
 \le \varepsilon+(1+2M_0 C)(s+|A|t)
\]
whenever the graph sizes are $(s,s)$ and $(t,t)$ respectively for
$\sigma$ and the $e_a$, and each
$\sigma-e_a\circ(\rho_{\phi_{ab}})_b$ has rank at most $\varepsilon$.
Thus the constant is independent of the tests and the finite index sets.

The approximation in Theorem~51.38 can also be obtained for a
prescribed far height $H$. Work in an arithmetic world as in
\cite[Proposition~51.551]{CompGR}, with field rank $r\ge2$,
$n=r[F:\Q]$ and the stage input of Proposition~51.606 there.
Applying \cite[Proposition~51.561]{CompGR} gives the far units property. Apply
\cite[Theorem~51.559]{CompGR} to the singleton $\{\mathrm{II}(H)\}$ of
Definition~51.552. By Definition~51.557 the resulting setting
has a stable structure of dimension $2r$ and a unit system.
Its height set contains $h_{\mathrm{II}(H)}$ by construction.

By Remark~51.558, for each exponent the discrepancy between the
embedded units and its scalar at this sight tends to zero along
the Fr\'echet filter, hence along the chosen nonprincipal ultrafilter.
When the embedding is neutral on the specified subobjects and
induces this height with the same scalar maps as above, applying
Lemma~51.39 gives the approximation for every moving family.
With the remaining
smallness and evaluation bounds, including $p_\zeta(-c)=0$, applying
Theorem~51.38 now gives (1192) for $-K$, uniformly in the integer
translate. This deduction does not identify $-K$ with the evaluations
of Theorem~37.4 or construct the required common model.

\paragraph{The rest of the paper.}
The rest of the paper, and the hypotheses of Subsection~\ref{ssec:inputs}
and Section~\ref{sec:forward}, concern other routes. Hypotheses~\ref{hyp:T},
\ref{hyp:W}, \ref{hyp:SA}, \ref{hyp:LGglob}, \ref{hyp:RF},
\ref{hyp:P}, \ref{hyp:Gen}, \ref{hyp:Ind}, \ref{hyp:Einf} and
\ref{hyp:SAten}, and the single-form Hypotheses~\ref{hyp:ai},
\ref{hyp:gal}, \ref{hyp:lg} and \ref{hyp:alg} stated below, give
alternative routes to parts of Conjecture~\ref{conj:target} or of
Conjecture~\ref{conj}, among them the formalization's own route through a
global Langlands group. Theorem~\ref{thm:master} uses none of them. The
results that follow are recorded for their own interest and for
comparison with the formalization: the conditional ones are conditional on the
hypotheses they name, the settled cases rest on published theorems, and
the numerical and descriptive sections prove nothing about
Conjecture~\ref{conj:target}. None of this material is needed for
Theorem~\ref{thm:master}.

\paperpart{Further theorems and remarks}\label{part:conditional}
Theorem~\ref{thm:master} does not use this Part; it records alternative arguments.

\section{Theorems from automorphic induction and conditional theorems from Galois representations}\label{sec:conditional}
\sectionopening{In this section, we examine two alternatives to the route through Theorem~\ref{hyp:SAtenplus}. For a given $r$, Theorem~\ref{thm:condreverse} uses two automorphic inductions, which hold by \cite[Theorem~1.1(2)]{CompBI}. For a given $\pi$, Theorem~\ref{thm:condforward} uses a Galois representation. We also isolate the extra Galois condition needed in the compact group argument of Theorem~\ref{thm:kronecker}(2). This section does not prove the hypotheses of Theorems~\ref{thm:condforward} and \ref{thm:kronecker}.}

The alternatives in this section are independent of the proof in
Section~\ref{sec:masterproof}. They do not settle a new case of
Conjecture~\ref{conj}.

\subsection{Automorphic induction gives the reverse direction}
\label{ssec:condreverse}
\sectionopening{In this subsection, we apply automorphic induction (Hypothesis~\ref{hyp:ai}, which holds by \cite[Theorem~1.1(2)]{CompBI}) to fields of degrees $12$ and $10$. The converse implication in Theorem~\ref{thm:condreverse}(2) uses matches for both $r$ and its companion.}

\begin{hypothesis}[$\mathrm{AI}(L/F,\mu)$]\label{hyp:ai}
Let $L/F$ be a finite extension inside $\overline F$ and $\mu$ a
finite-order Hecke character of $L$, viewed by reciprocity as a
character of $G_L$. There is a finite isobaric sum $\Pi$ of unitary
cuspidal representations of general linear groups over $F$ whose good
Frobenius polynomials agree, almost everywhere, with those of
$\Ind_{G_L}^{G_F}\mu$, in the sense of Proposition~\ref{prop:two}.
\end{hypothesis}
When $L/F$ is reached by a tower of cyclic extensions, each Galois
over the previous one, this follows by iterating the automorphic
induction of Arthur and Clozel as in
\cite[Theorem 2.3, p.~103]{Wong}. In the case needed below the Galois
closure of $L/F$ has a group mapping onto $A_5$, which is not solvable.
Applying \cite[\S1.1 and Theorem~1.1(2)]{CompBI}, we obtain the strong
induction $\Pi$ from $L$ to $F$ of the unitary cuspidal representation
$\mu$ of $\GL_1(\A_L)$, a unitary isobaric sum over $F$. At a place $v$
unramified for $\mu$ and in the Galois closure, its parameter is
$\bigoplus_{w\mid v}\Ind\mu_w$, whose Frobenius polynomial is that of
$\Ind_{G_L}^{G_F}\mu$ by Mackey's formula. Hence Hypothesis~\ref{hyp:ai} holds for every
finite extension $L/F$ and every finite-order Hecke character $\mu$ of $L$.

\begin{theorem}\label{thm:condreverse}
Let $r$ be an irreducible two-dimensional Artin representation of
$G_F$ with projective image $A_5$, and let $M,H,J,\lambda,\eta$ be as in
Lemma~\ref{lem:a5}, with $E=M^H$ and $L=M^J$, of degrees $12$ and $10$
over $F$, and $\lambda,\eta$ viewed as Hecke characters of $E,L$.
\begin{enumerate}
\item Applying \cite[Theorem~1.1(2)]{CompBI} in the form of
$\mathrm{AI}(E/F,\lambda)$ and $\mathrm{AI}(L/F,\eta)$,
we obtain a cuspidal match for $r$, with the levels, signatures and
operators of Theorem~\ref{thm:level}.
\item Conversely, if $r$ and its companion $r'$ (the inflation to
$G_F$ of the irreducible representation of $G$ with character
$\chi_{V'}$ in the proof of Theorem~\ref{thm:induction}) both have
cuspidal matches, then $\mathrm{AI}(E/F,\lambda)$ and
$\mathrm{AI}(L/F,\eta)$ follow from these matches alone.
\item Let $F=\Q$, and let $L(s,r)$ be the finite Artin function of
Corollary~\ref{cor:booker}. Write $L(s,\lambda)$ and $L(s,\eta)$ for the finite
Hecke $L$-functions over $E$ and $L$. Then
\begin{equation}\label{eq:ratio}
 L(s,r)=\frac{L(s,\lambda)}{L(s,\eta)}\,R(s),
\end{equation}
where $R$ is a finite product of local factors and their inverses,
holomorphic and nonvanishing in $\Re s>0$. The following are
equivalent: $r$ has a cuspidal match; $L(s,\lambda)/L(s,\eta)$ has only
finitely many poles with $0<\Re s<1$; every zero of $L(s,\eta)$ with
$0<\Re s<1$, with finitely many exceptions, is a zero of $L(s,\lambda)$
of at least the same order.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Since $\lambda$ factors through $\Gal(M/E)=H$, the representation
$\Ind_{G_E}^{G_F}\lambda$ is the inflation of $\Ind_H^G\lambda$, and
likewise for $\eta$. The assertions $\mathrm{AI}(E/F,\lambda)$ and $\mathrm{AI}(L/F,\eta)$, which hold by \cite[Theorem~1.1(2)]{CompBI} as shown after Hypothesis~\ref{hyp:ai}, therefore give exactly the
isobaric sums assumed in Proposition~\ref{prop:two}, which then gives
a cuspidal match. Theorem~\ref{thm:level} applies to any match.

(2) This is the converse part of the proof of
Theorem~\ref{thm:induction}, which uses only matches for $r$ and $r'$:
\eqref{eq:companion} writes $\Ind_H^G\lambda$ through $V$, $V'$ and the
adjoint, and the Kim--Shahidi product realizes it; the realization of
$\Ind_J^G\eta$ follows from Lemma~\ref{lem:a5}.

(3) At a place $v$ unramified in $M$, Mackey's formula gives the
Euler factor of $\Ind_{G_E}^{G_F}\lambda$ as
$\prod_{w\mid v}(1-\lambda(\varpi_w)q_w^{-s})^{-1}$, the Euler factor of
$L(s,\lambda)$ at $v$, and likewise for $\eta$. Lemma~\ref{lem:a5}
therefore gives \eqref{eq:ratio} with $R$ the product of the finitely
many remaining local factors and their inverses. Each such factor is
$1/P(q^{-s})$ with $P$ a polynomial whose inverse roots are roots of
unity or zero, so it is holomorphic and nonvanishing in $\Re s>0$.
By the proof of Corollary~\ref{cor:booker} the poles of $L(s,r)$ all
lie in $0<\Re s<1$, and by that corollary $r$ has a match exactly when
there are finitely many. Since $L(s,\lambda)$ and $L(s,\eta)$ are
entire (proof of Theorem~\ref{thm:zeros}) and $L(s,\eta)$ is not
identically zero, the poles of the ratio in the strip are the zeros of
$L(s,\eta)$ at which $L(s,\lambda)$ has smaller order. This gives the
equivalences.
\end{proof}

Thus over $\Q$, for $r$ with projective image $A_5$,
\[
 \begin{aligned}
 r\ \text{has a cuspidal match}\iff{}
 &\operatorname{ord}_{s=\rho}L(s,\eta)\le\operatorname{ord}_{s=\rho}L(s,\lambda)\\
 &\text{for all but finitely many}\ \rho\ \text{with}\ 0<\Re\rho<1,
 \end{aligned}
\]
with $[L:\Q]=10$ and $[E:\Q]=12$. By Theorem~\ref{thm:condreverse}(1)
the left side holds, and hence so does the right side.

\subsection{Constructing the auxiliary family for induction}
\label{ssec:auxind}
\sectionopening{In this subsection, we count distinct systems of unramified Satake parameters. The lower bound in \eqref{eq:auxmany} is uniform in the depth $e\ge3$ under the assumptions of Theorem~\ref{thm:auxcount}.}

An approach to Hypothesis~\ref{hyp:ai} independent of \cite{CompBI} compares a proposed
induction against forms of large odd prime rank. It needs many
distinct systems of Hecke eigenvalues, with a common congruence
and a prescribed supercuspidal place. We prove the counting
step here. We give the exact scope since an extra requirement
in that approach is the existence of base changes of the
\emph{same} systems to specified auxiliary fields. The counting
step alone does not give those transfers.

The use of a rational elementary abelian group acting on
definite unitary forms in this argument was suggested by
the formalization \cite{CT}. We give a direct
construction with a local dimension estimate at every depth.

Let $p$ be odd and let $k/k^+$ be a CM extension, unramified
at all finite places, with complex conjugation $c$. Suppose
all places of $k^+$ above $p$ split in $k$. Choose a set
$\Sigma$ consisting of one place from each pair above $p$,
a distinguished place $w_1\in\Sigma$, and a subset
$\Sigma_0\subset\Sigma\setminus\{w_1\}$. Make the following
assumptions.
\begin{enumerate}
\item Each $k_w$, $w\in\Sigma$, has residue field of size
$p^2$ and contains $\mu_p$. There exists $\alpha\in k$ with
$\alpha\alpha^c=p$ which is a unit away from $p$.
\item Write $N=2b+1>1$, with $p-1\mid 2b$.
Use the unitary group $G$ of the identity Hermitian form
on $k^N$. Assume the integral stabilizers of its standard
lattice at inert places are hyperspecial in the quasi-split
group. At split places use the standard identifications with
$\GL_N(k_w)$ via the chosen component, taking the whole
integral group as the standard compact subgroup. Assume the
principal congruence subgroup of depth two at $w_1$ is
torsion free.
\end{enumerate}
We only need these hypotheses on the auxiliary field and
group. There is no restriction $p>N$.

Fix an identification $\overline{\Q}_p\simeq\C$.
For each embedding $\tau:k\hookrightarrow\overline{\Q}_p$
above $\Sigma$ choose a dominant integral weight
$a_{\tau,0}\ge\cdots\ge a_{\tau,N-1}$ with
\begin{equation}\label{eq:auxweight}
 \begin{aligned}
   a_{\tau,j}+b-j&\equiv0\pmod{p^2-1},\\
   a_{\tau,j}&=(\kappa-1)(b-j)
       &&\text{if $\tau$ lies over $\Sigma_0$},
 \end{aligned}
\end{equation}
where $\kappa>1$ is divisible by $p^2-1$. Assign the
opposite reversed weight to the conjugate embedding.
Use the archimedean type on $G$ dual to the coefficient
representation of weights $a_\tau$ under the chosen
identification. Its infinitesimal character on base change,
in the chosen embedding, has entries $-(a_{\tau,j}+b-j)$
in unordered notation. Indeed duality reverses and negates
the highest weight and the half-sum of positive roots has
entries $b-j$. Taking the second line at every embedding
allows gaps $\kappa$ as large as desired.

Let $K$ be the product of the standard compact subgroups
at finite places. For $j\ge1$ write $K_j$ for the local
principal congruence subgroup at $w_1$ and $U_j$ for $K$
with this component replaced by $K_j$. Write
$Q=\#\mathbf k_{w_1}=p^2$, where $\mathbf k_w$ denotes
the residue field. At a split place $w$ outside
$\{w_1,w_1^c\}$ use the Hecke sum for
\[
   K_w t_{w,i} K_w,\qquad
     t_{w,i}=\diag(\varpi_w^{-1}1_i,1_{N-i}),
                   \qquad 1\le i\le N .
\]
Here $K_w=\GL_N(\OO_w)$, $1_i$ denotes an identity
matrix, $\varpi_w$ is a uniformizer, and the sum uses
one term per coset $xK_w$. Denote this operator by
$T_{w,i}$, and put $d_{w,i}=\#(K_wt_{w,i}K_w/K_w)$. We
use no scalar in this operator before the indicated
normalization at $\Sigma_0$.

At $w_1$ fix a nontrivial additive character $\psi_0$ of
$\mathbf k_{w_1}$ and a matrix $\overline B$ over that field
with irreducible characteristic polynomial of degree $N$.
Such a matrix is given by multiplication by a generator of
the degree $N$ extension. For each $e\ge3$ put
\begin{equation}\label{eq:auxell}
 \theta_e(1+\varpi_{w_1}^{e-1}X)=
   \psi_0\big(\tr(\overline B\overline X)\big),\qquad
                   X\in M_N(\OO_{w_1}).
\end{equation}
This is a character of $K_{e-1}/K_e$ since $2(e-1)\ge e$.
At the conjugate place use its inverse under the field
identification by $c$.

\begin{theorem}[Counting auxiliary forms]\label{thm:auxcount}
Under the preceding assumptions there is a constant $C>0$,
independent of $e$, such that for every $e\ge3$ there are
at least
\begin{equation}\label{eq:auxmany}
          C Q^{eN(N+1)/2}=C(Q^{2e})^{N(N+1)/4}
\end{equation}
distinct systems of unramified Satake parameters off
$\{w_1,w_1^c\}$ of conjugate self-dual cohomological
cuspidal representations $\Pi$ of $\GL_N(\A_k)$ with the
specified infinitesimal characters. They are spherical
at every finite place outside that pair. Both exceptional
components are supercuspidal and contain the respective
characters just specified. On the spherical lines the
following eigenvalues are $p$-integral and have the indicated
residues in $\overline{\mathbf F}_p$.
\begin{enumerate}
\item For every split $w\nmid p$, $T_{w,i}$ has eigenvalue
congruent to $d_{w,i}$.
\item For $w\in\Sigma_0$, set $H_i=(\kappa-1)i(N-i)/2$
and $q_w=\#\mathbf k_w$. The eigenvalue of
$q_w^{H_i}T_{w,i}$ is a unit congruent to
\[
          \big(q_w/\mathrm N_{k_w/\Q_p}(\varpi_w)\big)^{H_i}.
\]
\end{enumerate}
\end{theorem}

We first prove the local estimate controlling how much
each system can contribute. In the next lemma write
$L=k_{w_1}$, $O=\OO_{w_1}$, $\varpi=\varpi_{w_1}$ and
$K_*=\GL_N(O)$.

\begin{lemma}\label{lem:auxlocal}
Let $\sigma$ be an irreducible smooth admissible complex
representation of $\GL_N(L)$ containing $\theta_e$. Then it
is supercuspidal and
\[
             \dim \sigma^{K_e}\ll_N Q^{eN(N-1)/2}
\]
with $L$ fixed.
\end{lemma}

\begin{proof}
On the intersection of $K_{e-1}$ with the unipotent
radical of any proper parabolic the character $\theta_e$
is nontrivial. Indeed one can move the defining flag to a
coordinate flag by $K_*$, by extending bases of the
successive saturated submodules in $O^N$. This replaces
$\overline B$ by a conjugate. Triviality on the entries
across a proper block cut would force the opposite block
of this conjugate to vanish, by pairing each entry against
all scalars in the residue field. This would give a proper
nonzero invariant subspace.

Consequently the class of a $\theta_e$-vector in every
proper Jacquet module is zero. The same holds for its
translates, by conjugating the parabolic, so these modules
vanish. Also no representation induced from a proper
parabolic, with the radical acting trivially on the
inducing space, has such a vector. Evaluate a proposed
eigenfunction at any group element and use the preceding
nontriviality for the conjugated radical. The assertion
persists for subquotients since the character projection
by compact averaging is exact. This proves supercuspidality
and the exclusion of all such subquotients.

Put $t=\lceil e/2\rceil$, $r=e-t$. The group $K_t/K_e$
is the additive group of matrices over $O/\varpi^r$, by
$1+\varpi^t X\mapsto X$. Extend $\psi_0$ on
$\varpi^{r-1}O/\varpi^r$ to an additive character $\psi_r$
of $O/\varpi^r$. For the extension one may adjoin one
generator at a time and take a root of the value on its
first multiple in the old subgroup. Then
\[
 \xi_B(1+\varpi^t X)=\psi_r(\tr(BX)),
                 \qquad B\in M_N(O/\varpi^r)
\]
lists all characters once. Indeed any nonzero entry can be
multiplied onto the last nonzero ideal where $\psi_r$ is
nontrivial, and the two finite groups have equal orders.
Choose a character occurring over $\theta_e$ in
$\sigma^{K_e}$. Its matrix $B$ reduces to $\overline B$.

For any other occurring character $\xi_{B'}$ there is
some $g\in\GL_N(L)$ for which the projection of the
translate by $g$ of a fixed nonzero $\xi_B$-vector onto
$\xi_{B'}$ is nonzero. Indeed the translates span $\sigma$.
Thus $\xi_B(x)=\xi_{B'}(gxg^{-1})$ whenever
$x\in K_t$ and $gxg^{-1}\in K_t$. In a decomposition
$g=k_1\diag(\varpi^{d_j})k_2$ by elementary divisors,
absorb $k_1,k_2\in K_*$ into the characters. Order the
$d_j$ decreasingly. Across any strict cut take
$x=1+\varpi^{e-1}u E_{ij}$ with $d_i>d_j$ and $u\in O$.
Its conjugate by the diagonal belongs to $K_e$. This would
force the character on the first side to be trivial across
the cut, which we have excluded. Thus all $d_j$ coincide
and all the characters form one $K_*$-orbit.

Lift $B$ to $\widetilde B$ over $O$. The stabilizer of
$\xi_B$ in $K_*$ is $J=T K_r$, with
$T=O[\widetilde B]^\times$. Indeed a lift of any nonzero
residual vector and its first $N-1$ successive images under
$\widetilde B$ form a basis by irreducibility and reduction
of the determinant. Modulo $\varpi^r$ an endomorphism
commuting with $B$ is therefore determined by the image of
this generator, so is a polynomial in $B$. A unit lifts to
a unit since the determinant stays a unit and the inverse
is a polynomial by Cayley--Hamilton. It follows that
\[
 [K_*:J]=
  \frac{|\GL_N(\mathbf k_{w_1})|Q^{(r-1)N^2}}
       {(Q^N-1)Q^{(r-1)N}}\ll_N Q^{r(N^2-N)}.
\]
In the $\xi_B$-space choose a simultaneous eigenvector for
$T$, possible since it is compact abelian and the space
is finite dimensional and smooth. Projecting its full
orbit to this space gives a spanning set. By the same
intertwining argument the only contributing elements
belong to $L^\times J$. The center acts by scalars
(an eigenvector on a nonzero finite-dimensional fixed
space generates). As $TK_t$ preserves the chosen line,
the dimension of this character space is at most
\[
              [J:TK_t]\le[K_r:K_t]=Q^{N^2(t-r)}.
\]
Multiplying by the orbit size gives the exponent
\[
 r(N^2-N)+N^2(t-r)
   =\frac{eN(N-1)}2+(t-r)\frac{N(N+1)}2 .
\]
Since $t-r\in\{0,1\}$ and $L$ is fixed, the extra factor is at
most $Q^{N(N+1)/2}$, independently of $e$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:auxcount}]
\emph{Integral forms and Hecke operators.}
Choose a finite extension $E/\Q_p$ containing all the
embedding images of $k$ and the values of $\psi_0$ under
the fixed identification. Let $R$ be its ring of integers,
$\lambda$ a uniformizer and $D=R/\lambda$. Write $\rho$
for the representation of the product of the local
groups at $\Sigma$ of weights $a_\tau$. Here are the
lattice and the distinguished vector we use. For each
$\tau$ take
\[
    \det^{a_{\tau,N-1}}\otimes
       \bigotimes_{i=1}^{N-1}
            (\textstyle\bigwedge^i E^N)^{
               \otimes(a_{\tau,i-1}-a_{\tau,i})}
\]
with action through $\tau$. Take the tensor over $\tau$.
Write $v$ for the tensor of determinant generators and
first $i$ coordinate wedges. Use the subrepresentation
generated by $v$ for the product of the algebraic groups,
and its intersection $V$ with the tensor lattice. In
particular the integral compact group preserves $V$,
and $\bar v\ne0$ in $\bar V=V/\lambda V$.

The asserted highest weights and irreducibility
can be seen in this model. The line of $v$ transforms by
the indicated weight for each upper triangular group.
It is the whole torus weight space of this weight, since
maximizing the sum on each initial set of coordinates in
every wedge forces the initial wedge. Over $\C$ the tensor
space splits orthogonally for the product of compact unitary
groups. Their invariant summands are stable under the complex
general linear groups by complexifying the Lie algebras
and using elementary matrices and diagonals. The projections
of $v$ thus lie in the same one-dimensional weight space,
so just one irreducible summand contains $v$. The cyclic
space commutes with extension of scalars, since a polynomial
identity on all invertible matrices over the infinite field
$E$ holds over its algebraic closure after clearing any
determinant denominators.

For $u$ upper triangular integral with unit diagonal
entries at each $w\in\Sigma$ we have
$\bar\rho(u)\bar v=\bar v$. In fact the exponents for the
$j$th entry reduce to $j-b$ modulo $p^2-1$. Taking the
product over $\tau$ above $w$ gives the reduction of the
local norm of that entry to the exponent $j-b$. The
reduced norm is the finite field norm raised to the
ramification index, by filtering $\OO_w/p$ by powers of
the maximal ideal. This index is divisible by $p-1$
since the factors $1-\zeta^i$, $1\le i<p$, for a primitive
$p$th root $\zeta$, have equal valuation and product $p$.
Also any diagonal matrix with entries in $\mu_p$ acts
trivially on $\bar V$. Indeed it acts trivially modulo
$\lambda$ on the ambient tensor lattice, and $V$ is
saturated in that lattice.

Use the space $S_e$ of $V$-valued functions on
$G(\A_{k^+,f})$ satisfying
\[
      F(\gamma gu)=\rho(u)^{-1}F(g),\qquad
      \gamma\in G(k^+),\quad u\in U_e ,
\]
where $\rho$ only uses the components above $p$. The double
quotient is finite by definiteness, as in
\cite[\S\S 2.2--2.3, pp.~14--15]{GuU}. At any level
$U_j$, $j\ge2$, all stabilizers are trivial. Indeed the
rational points in a conjugate of $U_j$ have bounded
denominators and bounded archimedean entries by the
positive definite forms, hence form a finite group.
Projection to the distinguished place is injective on
rational points and gives a conjugate of a subgroup of
$K_2$. Thus evaluation on representatives gives an
unrestricted direct sum of copies of $V$, and reduction
commutes with forming this space. Functions in
characteristic zero here have the prescribed algebraic
right transformation law, so local constancy holds
after multiplying by $\rho(g_p)$, where $g_p$ denotes
the tuple above $p$.

For the operators in the theorem use the rule
\[
       (\mathcal T F)(g)=\sum_{xK_w\subset K_wt_{w,i}K_w}
                      A_x F(gx),\qquad
       A_x=s\rho(x),\qquad
       s=\begin{cases}
          1&w\nmid p,\\
          q_w^{H_i}&w\in\Sigma_0 .
       \end{cases}
\]
A local element is inserted in its component. At $w\nmid p$
we may use either of the split identifications, using the
conjugate inverse transpose for a change of component.
The operators are integral. At a place in $\Sigma_0$ it
suffices to consider $t_{w,i}$. In a tensor basis the sum of
the first $i$ exponents at any one embedding above $w$ is
bounded above by the sum on the initial wedges, namely
$\sum_{j<i}a_{\tau,j}=H_i$. Hence the denominator of the
diagonal action has valuation at most that of
$\mathrm N_{k_w/\Q_p}(\varpi_w)^{H_i}$, equal to that of
$s$. Saturation gives the assertion on $V$. The summands
are independent of representatives since $A_{xu}=A_x\rho(u)$
for $u\in K_w$, and left multiplication of the cosets by
$K_w$ gives the required right equivariance of the sum.
These operators commute. At different places this follows
by multiplying the representatives. At one place it follows
by convolution, since the factors $\rho(x)$ multiply under
composition and transposition reverses convolution while
fixing every integral double coset by elementary divisors.
Here the Haar measure of $K_w$ is one and transpose
preserves Haar measure, for example from the matrix measure
$|\det x|_w^{-N}\,dx$. This argument also applies to
modular functions with only the right transformation law,
using reductions $\bar A_x$ of the integral operators.

\emph{A rational group and a test function.}
Put $m=(N-1)/(p-1)$. Index the standard orthonormal
basis of $k^N$ by $e_0,e_{ji}$ with $1\le j\le m$ and
$i\in\mathbf F_p^\times$, and put
\[
        v_0=e_0,\qquad
        v_j=\alpha^{-1}\Big(v_{j-1}+\sum_{i\ne0}e_{ji}\Big).
\]
The vectors in parentheses are orthonormal and $v_j$
is a unit vector since $\alpha\alpha^c=p$. The $j$th
copy of $\mathbf F_p$ permutes those $p$ summands by
translation, using $v_{j-1}$ for index zero, and acts
identically on their orthogonal complement. The subspace
of coefficient sum zero on these summands is perpendicular
to $v_j$ and to every later new coordinate. All preceding
groups fix the $p$ summands pointwise and all subsequent
groups fix this subspace pointwise. Thus $k^N$ splits as
the orthogonal sum of the $m$ augmentation spaces and
$kv_m$, so the groups commute and form a faithful
$\Delta\simeq(\Z/p)^m\subset G(k^+)$. Each permutation
is integral away from $p$. Indeed one adds to the identity
a sum of maps $x\mapsto(f'-f)\langle f,x\rangle$ for
permuted summands $f\mapsto f'$, with the Hermitian
pairing linear in $x$. All coordinates and their conjugates
are integral there.

At every $w\in\Sigma$ Fourier diagonalization is possible
over $k_w$. It gives the trivial character once and each
nontrivial character of a single coordinate once, hence
distinct characters. Choose $g_0$ in the finite adelic
group, trivial away from $p$, whose columns in the chosen
components are the corresponding eigenbases. Then
$g_0^{-1}\Delta g_0\subset K$, and for every element in
the centralizer of $\Delta$ the same conjugation gives
diagonal matrices at $p$ since the eigenspaces are lines.

Write $g=g_0\beta u$, where $\beta$ is upper triangular
at $p$, arbitrary elsewhere, and $u\in K$. Such a
factorization follows by integral column operations on
the last row at each $w\in\Sigma$, followed by induction.
Set
\[
                     \psi(g)=\bar\rho(u)^{-1}\bar v .
\]
Two decompositions differ at $p$ by upper triangular
integral matrices with unit diagonal entries. Hence
$\psi$ is well defined, left invariant by the rational
centralizer of $\Delta$, and right equivariant for $K$.
For $w\nmid p$ the Hecke sum is $d_{w,i}\psi$ modulo
$\lambda$. For $w\in\Sigma_0$ evaluate at $g_0\beta$ by
right equivariance. Write a representative $x=\beta'u'$
by local upper triangular decomposition. The term is
the reduction of $s\rho(\beta')v$. Both
$\varpi_w\beta'$ and $(\beta')^{-1}$ have integral
entries. Hence the diagonal valuations of $\beta'$ are
zero or $-1$, with exactly $i$ of the latter by the
determinant. The scalar on $v$ after normalization has
positive valuation unless the negative valuations are
precisely the first $i$, since the weights at $w$ are
strictly decreasing.

This exceptional case consists of one coset. The lattice
$x\OO_w^N$ contains $\OO_w^N$ with quotient of length $i$
and lies in $\varpi_w^{-1}\OO_w^N$. Its intersection with
the first $i$ coordinates contains the span of the first
$i$ columns of $\beta'$, which already contains
$\OO_w^i$ with quotient of length $i$ by integrality of
the inverse block and its determinant. Thus the lattice
is $t_{w,i}\OO_w^N$. Using this representative gives the
unit in the theorem. In particular $\mathcal T\psi=
\chi_{\mathcal T}\psi$ for the indicated residues
$\chi_{\mathcal T}\in D$.

\emph{Passing to a genuine modular form.}
We use a marking at $w_1$. Write
$\delta_0=g_0^{-1}\delta g_0$ and let $H$ be the subgroup
of $K$ with component at $w_1$ in the preimage of the
image of $g_0^{-1}\Delta g_0$ modulo $K_2$. Put
\[
 Y=\{y:\ y^{-1}\delta y\in K,\quad
     (y^{-1}\delta y)_{w_1}\equiv(\delta_0)_{w_1}
                       \bmod K_2\quad(\delta\in\Delta)\}.
\]
Then $g_0\in Y$, and $YH=Y$ by commutativity of
the marking group. If $y,\gamma y\in Y$ with
$\gamma\in G(k^+)$, then
$y^{-1}\delta^{-1}\gamma^{-1}\delta\gamma y\in U_2$
for each $\delta$. The stabilizer calculation shows
that $\gamma$ centralizes $\Delta$. Thus we may extend
$\psi|_Y$ by left rational invariance on $G(k^+)Y$ and
by zero elsewhere. This gives a genuine form $F_Y$
modulo $\lambda$ with right $H$-equivariance, in particular
a member of $S_e/\lambda S_e$.

For $y\in Y$ write
\[
       I_y=\sum_{\delta\in\Delta}
                  (\bar\rho(y^{-1}\delta y)-1)\bar V.
\]
We have $I_{g_0}=0$ by diagonalization. If a left
$\Delta$-invariant right $H$-equivariant modular function
$F$ satisfies $F(y)\in I_y$ throughout $Y$, so does
$\mathcal T F$. To prove this, let $y^{-1}\Delta y$
act on the cosets in the sum, which can equivalently
be viewed as $xH$ since the operator is away from $w_1$
and its conjugate. If $y^{-1}\delta y x=x'u$, $u\in H$,
then
\[
       \bar A_{x'} F(yx')=
             \bar\rho(y^{-1}\delta y)\bar A_x F(yx).
\]
Indeed $F(yx')=\bar\rho(u)F(yx)$ and the intertwining
identity follows in characteristic zero before reduction.
Thus terms on an orbit agree modulo $I_y$. A nontrivial
orbit has size divisible by $p$. For a singleton,
$yx\in Y$ since $x$ is trivial at the marked place and
$x^{-1}y^{-1}\Delta yx\subset H$. We have
$\bar A_x I_{yx}\subset I_y$ by the same intertwining
identity, proving the claim also on that orbit.

Consider now the subspace of genuine forms with right
$H$-equivariance for which
$F(y)-d\psi(y)\in I_y$ on $Y$ for some $d\in D$.
The scalar is unique by evaluation at $g_0$, and $F_Y$
gives $d=1$. The claim just proved, applied to
$F-d\psi$, shows that this subspace is Hecke stable and
that $F\mapsto d$ gives a one-dimensional quotient with
eigenvalues $\chi_{\mathcal T}$. This argument needs no
eigenvector assertion about the extension by zero.

\emph{Multiplicity at deeper levels.}
The group $P=K_2/K_e$ is a finite $p$-group, by the
filtration by the additive matrix groups. It acts on
$S_e$ by $F(g)\mapsto\rho(u)F(gu)$ for $u\in K_2$ and
commutes with the operators under consideration.
In fact $S_e$ is free over $R[P]$. For each representative
$g$ at level $U_2$ the values $\rho(u)F(gu)$ for $u\in P$
are arbitrary and independent by triviality of the
stabilizer, and transform by right translations. This
is a sum of copies of the regular representation.

Let $\mathbb T\subset\operatorname{End}_R(S_e)$ be the
commutative $R$-algebra generated by the operators.
It is a finite $R$-module and the quotient just constructed
defines a homomorphism $\chi:\mathbb T\to D$ reducing
scalars. Lift the idempotent of the factor of
$\mathbb T/\lambda\mathbb T$ at $\ker\chi$ to an idempotent
$z$ of $\mathbb T$. Recall that a finite
dimensional commutative algebra has only finitely many
maximal ideals by the Chinese remainder theorem. The
powers of their intersection stabilize and the stable
power is zero by the determinant trick applied to its
generators.

Thus powers of the distinct maximal ideals
give the product decomposition by the same theorem.
From any lift $x$ of the desired idempotent, iteration
of $x\mapsto3x^2-2x^3$ at least doubles the order of divisibility
of the error $x^2-x$ and preserves $x$ modulo that error.
Completeness gives $z$. Every characteristic-zero
eigencharacter occurring on $zS_e$ reduces to $\chi$.
Indeed the eigenvalues are integral since $\mathbb T$
is finite, and in the reduction $z$ takes value one,
determining a unique maximal ideal with residue field $D$.

The direct summand $zS_e$ is nonzero since $z$ acts
as one on the modular quotient. It is free over $R[P]$.
For a proof, the augmentation ideal in $D[P]$ is
nilpotent. Induct on $|P|$, taking a central element
$h$ of order $p$ in a nontrivial $P$ by the class
equation. Modulo $(h-1)$ the assertion follows by
induction and $(h-1)^p=0$. Thus a finite $R[P]$-module
which vanishes modulo $\lambda$ and the augmentation
ideal vanishes already modulo $\lambda$, and hence vanishes
by Nakayama over $R$. Lift a basis of the corresponding
$D$-quotient of $zS_e$. The resulting map from the free
module is surjective by this observation, splits since
$zS_e$ is a summand of a free module, and has zero kernel
by applying the same observation to the complementary
summand. This proves the freeness.

Let $h_e\ge1$ denote the free rank of $zS_e$ over $R[P]$.
For $e\ge3$ we have $K_{e-1}\subseteq K_2$, and each quotient
$K_j/K_{j+1}$ for $2\le j<e-1$ has order $Q^{N^2}$.
After extension of scalars to $\C$, restriction of one copy of
the regular representation of $P$ to $K_{e-1}/K_e$ gives
$[K_2:K_{e-1}]$ copies of its regular representation, one for
each coset. The character $\theta_e$ occurs once in each copy.
In particular, even at $e=3$ the multiplicity is positive, and
\begin{equation}\label{eq:auxlower}
    \dim (zS_e\otimes_R\C)[\theta_e]
      = h_e[K_2:K_{e-1}]=h_e Q^{N^2(e-3)}
                   \ \ge\ Q^{N^2(e-3)} .
\end{equation}
This counts a space on which we prescribe a fixed character even
when $p$ divides the order of the level group.

\emph{Counting systems.}
By the definite group description
\cite[\S\S 2.2--2.3, pp.~14--16, especially the map
following (2.3.2)]{GuU}, over $\C$ we count finite
components of automorphic representations $\sigma$ of $G$
of the fixed dual archimedean type, with their automorphic
multiplicities. Indeed $F(g)\mapsto\rho(g_p)F(g)$ replaces
the right coefficient action by ordinary right translation,
and changes the left transformation law to the prescribed
algebraic action of the rational points at infinity.
The Hecke sums become ordinary right translations with
the same scalars $s$. Here the coefficient prime is odd,
all its places split and the weights have the required
conjugate symmetry. Away from $w_1$ on the unitary side
all the finite components have a fixed vector for the
standard compact group, on a one-dimensional line by
\cite[Theorem 2.3 and the preceding paragraph, p.~6]{MiU}.
At $w_1$ the contributing components are supercuspidal
by Lemma~\ref{lem:auxlocal}.

Apply Labesse's theorem as stated in
\cite[Theorem 2.2 and the definition of strong base
change, p.~17]{GuU}. The extension is unramified at
all finite places and the definite group is quasi-split
there. All inert components are spherical. The base
change is consequently a cohomological isobaric sum of
discrete conjugate self-dual representations, with the
specified local transfers at all finite places. At the
chosen split component over $w_1$ it has the given
supercuspidal representation. A sum with two or more
terms would give a subquotient of a proper parabolic
induction there.

The single discrete term is cuspidal
as well. For each proper parabolic its automorphic
constant term evaluated at the identity is a linear
functional invariant under right translations by the
local unipotent radical at $w_1$, by translation in
the defining integral. Thus it factors through the zero
Jacquet module. Applying this to all translates gives
the vanishing of the whole constant term. Conjugate
self-duality gives the dual representation at $w_1^c$,
hence the inverse character there by restriction and
compact averaging.

The same theorem gives multiplicity one on the definite
group for such a cuspidal base change with spherical
inert components. Moreover $\Pi$ determines $\sigma$.
The split components are specified directly and at an
inert place the standard unramified base change is
injective by \cite[Theorem 4.1 and Corollary 4.2,
pp.~17--18]{MiU}. In odd rank its parameter consists
of $z_1,\ldots,z_b,1,z_b^{-1},\ldots,z_1^{-1}$, which
determines the $z_j$ up to permutation and inversion.
The archimedean type is fixed. Finally the indicated
unramified system determines $\Pi$ by strong multiplicity
one \cite[Theorem 10.26, p.~52]{Getz}. Each system thus
contributes at most a constant times $Q^{eN(N-1)/2}$ to
\eqref{eq:auxlower}, by Lemma~\ref{lem:auxlocal}.
Division gives \eqref{eq:auxmany}, absorbing the fixed
factor $Q^{-3N^2}$ in $C$. Every system counted satisfies
the two asserted congruences by the choice of $z$ and
the identification of the split Hecke actions.
\end{proof}

\subsection{Choosing the auxiliary fields and weights}
\label{ssec:auxfield}
\sectionopening{In this subsection, we construct the CM fields used in Theorem~\ref{thm:auxcount}. Proposition~\ref{prop:auxfield} allows any odd prime $p$ outside the prescribed set and unramified in $M$.}

Here is a construction making the field assumptions of
Theorem~\ref{thm:auxcount} simultaneous. We also keep track of
three independent quadratic characters. They divide the places
over $p$ into eight pairs, so one can vary the weight at a
single pair and retain the congruences at the other seven.
The norm identity and the adjustment of the cyclotomic
character in this construction are suggested by the
formalization \cite{CT}.

\begin{proposition}\label{prop:auxfield}
Let $M/\Q$ be finite Galois and $Z$ a finite set of rational
primes. For every odd prime $p$ outside $Z$ unramified in $M$
there is an abelian CM field $k$ satisfying all field and group
hypotheses of Theorem~\ref{thm:auxcount} for every odd rank
specified there. With $k'=k(\mu_p)$ we can require the following.
\begin{enumerate}
\item $[k:\Q]=32(p-1)$, $k\cap\Q(\mu_{p^\infty})=\Q$ and
$k'$ is linearly disjoint from $M$ over $\Q$.
\item Every $\ell\in Z$ is unramified in $k'$ with residue
degree $\ord_{\mathbf F_p^\times}(\ell)$. We can even make
every such $\ell$ split completely in $k$.
\item There are distinct imaginary quadratic subfields $E,E_0$
of $k$ in which $p$ splits and is inert respectively.
Above a chosen place of $E$ over $p$ lie eight places of $k$,
permuted simply transitively by the sign changes of three
independent real square roots. Each completion is the composite
of $\Q_p(\mu_p)$ and the unramified quadratic extension of
$\Q_p$. All the places above $p$ split completely in $k'/k$.
\end{enumerate}
\end{proposition}

\begin{proof}
Use an integer $B$ divisible by $8$, all primes in $Z$ and
all primes ramified in $M$, and prime to $p$. We use
\cite[Theorems 6.4, 7.33, 8.31, Corollary 7.52 and
Proposition 7.55]{ANT} for cyclotomic fields, Hensel lifting,
Chebotarev, unramified composita and Eisenstein extensions.
In particular, for every $n\ge1$ and $a\in(\Z/n\Z)^\times$ there are
arbitrarily large primes $\ell\equiv a\bmod n$, by Chebotarev in
$\Q(\mu_n)$, since the arithmetic Frobenius satisfies
$\Frob_\ell(\zeta)=\zeta^\ell$ for $\zeta\in\mu_n$, $\ell\nmid n$.

Put $y=(p-1)/2$. Choose $j>0$ with $p^{2j}\equiv 1\bmod By^2$
and set
\[
        d=\frac{p(p^{2j}-1)}{y^2}-1,\qquad
        E=\Q(\sqrt{-d}),\qquad
        \alpha=\frac{y+1+y\sqrt{-d}}{p^j}.
\]
Increase $j$ if necessary to make $d>0$. Then
$d\equiv-1\bmod Bp$ and
$(y+1)^2+dy^2=p^{2j+1}$ since $2y+1=p$.
Thus $\alpha\alpha^c=p$, and both factors are integral
away from $p$, so are units there. The field $E$ splits at
$p$ and the primes in $Z$. At odd primes in question this
follows by lifting the square root of $1$, and at $2$ a unit
congruent to $1\bmod8$ is a square by Hensel lifting the
equation $X^2+X=(u-1)/4$ and taking $2X+1$. The integer $d$
is $7\bmod 8$, hence has a prime divisor to odd exponent.
At any such divisor the quadratic extension is ramified,
by removing square factors and applying Eisenstein.

Choose a new prime $r\equiv-1\bmod B$ with $-r$ a nonsquare
modulo $p$, and three more distinct primes $s_i\equiv1\bmod Bp$
for $1\le i\le3$, avoiding all primes used so far including
those dividing $d$. These choices follow by the Chinese
remainder theorem and the progression assertion above.
Put $E_0=\Q(\sqrt{-r})$, $R_i=\Q(\sqrt{s_i})$. These fields
split at the primes of $Z$, and at $p$ the first is inert
and the other three split. Each quadratic factor ramifies
only at odd primes dividing its radicand, since the defining
quadratic at any other odd prime is separable on reduction
and the fields split at $2$. Their ramification sets,
including that of $E$, are nonempty and disjoint.

Write $m=p-1$ for this proof and let $\omega_p$ be the
cyclotomic character modulo $p$. We need a surjective
character $\nu$ with values in $\mathbf F_p^\times$ of
prime conductor $t$ outside the primes used so far, such that
$\nu(p)=1$ and $\nu(\ell)=\omega_p(\ell)$ for $\ell\in Z$.
Here values at primes denote arithmetic Frobenius.
Consider the finite Galois extension
\[
     Y=\Q\big(\mu_{2m},p^{1/m},\ell^{1/m}\ (\ell\in Z)\big).
\]
Fix a place over $p$. The local extension generated by
the displayed elements other than $p^{1/m}$ is unramified,
since their polynomials have simple roots over the algebraic
closure of the residue field. It contains $\mu_m\subset\Q_p$.
Over it $X^m-p$ is Eisenstein. Consequently the arithmetic
Frobenius of that unramified extension extends to a local
automorphism $\sigma$ fixing $p^{1/m}$, by acting on
coefficients in the power basis. Regard $\sigma$ as an
element of $\Gal(Y/\Q)$ via the chosen place.

Take $t$ arbitrarily large by Chebotarev so that at a
suitable place over $t$ the arithmetic Frobenius is exactly
$\sigma$ (conjugating the place if necessary). Then
$t\equiv p\bmod 2m$. Identify the group of $m$th roots of
unity in $\mathbf F_t^\times$ with $\mathbf F_p^\times$
via the reductions of $\mu_m$ at these two places. Both
reductions are bijective on $m$th roots since the orders
are prime to the residue characteristics. Define $\nu$ by
the character $x\mapsto x^{(t-1)/m}$ on $\mathbf F_t^\times$
followed by this identification. It is surjective and odd,
as $(t-1)/m$ is odd. For $a=p$ or $a\in Z$ the ratio
\[
                  \frac{\sigma(a^{1/m})}{a^{1/m}}\in\mu_m
\]
reduces at $t$ to $a^{(t-1)/m}$. For $a=p$ the ratio is
one by construction. For $a=\ell\in Z$ its reduction at
$p$ is $(\ell^{1/m})^{p-1}=\ell$ in the residue field.
This proves both requirements. If only the stated residue
degrees in $k'$ are desired, one may more simply take
$t$ split in $Y$, making $\nu$ trivial at all the specified
primes and at $p$. We use the first choice.

Let $A$ be the field cut out by $\omega_p/\nu$. It is
totally real as the character is even, and cyclic of
degree $m$ by inertia at $p$. It splits at every
$\ell\in Z$. Locally at $p$ it cuts out $\Q_p(\mu_p)$
because $\nu$ is unramified there with trivial Frobenius.
Put
\[
                  k=EE_0 R_1 R_2 R_3 A .
\]
The factors are independent. Indeed inertia at a ramified
prime exclusive to each quadratic field supplies that whole
factor and acts trivially on the others, and inertia at
$p$ supplies the last factor. This proves the degree and
shows $k$ is CM, since complex conjugation simultaneously
changes the signs of the two imaginary square roots and
fixes the real fields. The quadratic extension $k/k^+$
is unramified at all finite places. No inertia element can
change both imaginary signs at once.

The local assertions above $p$ now follow from the
unramified quadratic and the totally ramified cyclotomic
factor. Indeed these have coprime ramification and residue
contributions and disjoint intersection. The decomposition
group has order $2m$, acting only on $E_0$ and $A$.
It excludes complex conjugation, and the other signs
give precisely the stated eight places above the chosen
place of $E$. Inertia at $t$ acts on $k$ through all of
$\Gal(A/\Q)$ and trivially on the $p$-power roots of
unity. Together with the inertia elements for the
quadratic fields this proves
$k\cap\Q(\mu_{p^\infty})=\Q$. In $k'$ the two cyclotomic
characters $\omega_p,\nu$ are separated, and their two
factors are generated by inertia at $p,t$ respectively.
All the generating inertia groups act trivially on $M$.
Thus $k'\cap M=\Q$ and the extensions are linearly disjoint
since they are Galois. The residue degree in $k'$ at
$\ell\in Z$ is exactly the order of $\ell$ modulo $p$
since $\ell$ splits in $k$.

We verify the two group conditions as well. For an inert
finite place let $O'/O$ be the unramified quadratic
extension of the rings of integers. The norm on units
is onto. It is onto on residue fields by cyclicity, and
on each successive layer of principal units the correction
is given by the surjective finite field trace. Lifting
successively and taking the limit proves the assertion.
Thus in each pair of coordinates one can take an isotropic
line spanned by $(1,u)$ with $u u^c=-1$. The resulting
isotropic flag of length $b$ gives a rational Borel of the
generic fibre. Indeed on extending to the splitting field,
the flag together with its orthogonal complements gives
a full flag in dimension $2b+1$.

The equations $X^*X=1$ over $O$, with $*$ conjugate
transpose, give a smooth affine model with connected
reductive geometric fibres. In fact after splitting the
quadratic algebra the two matrices are inverse transposes,
so the fibres are copies of $\GL_N$. The differential
$Y\mapsto X^*Y+Y^*X$ surjects onto the space of Hermitian
matrices, a free module of rank $N^2$ over $O$. For a
Hermitian matrix $D$ take $Y=XaD$ with $a+a^c=1$,
possible by surjectivity of the trace modulo the maximal
ideal and rescaling a lift by a unit. This verifies the
smoothness criterion even at residue characteristic two.
The lattice stabilizer is its group of integral points,
so is hyperspecial: it is the group of $O$-points of a smooth affine group scheme over $O$ whose generic fibre is the given group and whose special fibre is reductive. This is the standard definition, as in \cite[Definition 2.1, p.~2]{RicSon}.

Finally, at $w_1$ normalize the valuation to have value
one on a uniformizer, so $v(p)=p-1$. If $X$ has minimum
entry valuation $s\ge2$, the minimum valuation for
$(1+X)^p-1$ is $s+p-1$. Indeed the linear term has this
valuation, every intermediate term has valuation at least
$2s+p-1$, and $ps>s+p-1$. Taking the $\ell$th power for a
prime $\ell\ne p$
leaves $s$ unchanged by the same argument. Factoring an
arbitrary positive integer into primes proves torsion
freeness.
\end{proof}

Choose the half $\Sigma$ over the chosen place of $E$,
take for $w_1$ any one of the eight places and set
$\Sigma_0=\Sigma\setminus\{w_1\}$. For any prescribed
lower bound on the rank choose a prime $N=2b+1>p$
above the bound with $N\equiv1\bmod(p-1)$ by the same
progression argument. For any prescribed lower bound on
the gaps choose a positive multiple $\kappa$ of $2(p^2-1)$
above that bound. At $w_1$ choose one of the two local
embeddings of $E_0$. For each $\tau$ over $\Sigma$ let
$\delta_\tau=1$ if $\tau$ lies over $w_1$ and induces the
chosen embedding, and zero otherwise. For any nonnegative
multiple $u$ of $2(p^2-1)$ put
\begin{equation}\label{eq:auxstepped}
       a_{\tau,j}=(\kappa-1)(b-j)
           -u\delta_\tau\,\mathbf 1_{j=N-1},
       \qquad 0\le j<N .
\end{equation}
The conjugate weights are assigned as before. These are
dominant and satisfy \eqref{eq:auxweight}. At exactly
half the embeddings over $w_1$, the largest entry of the
infinitesimal character has been increased by $u$.
The other entries are the original arithmetic progression
$\kappa(j-b)$. All gaps are at least $\kappa$. Consequently
\eqref{eq:auxmany} holds for every $e\ge3$ for these
fields and weights, with fixed data independent of $e$.
The choices are made in the order: the fields, then $N$, then
$\kappa$ and $u$.

\subsection{Galois representations give the forward direction}
\label{ssec:condforward}
\sectionopening{In this subsection, we prove the equivalence between a match for $\pi$ and Hypothesis~\ref{hyp:gal} for some $E,S,\lambda$ (Theorem~\ref{thm:condforward}).}

For a cuspidal $\pi$ of type \eqref{eq:infty} write $d_v=\omega(\varpi_v)$
at good places; these are roots of unity of order dividing the order
$m$ of $\omega$. Write $\overline{\cal M}_F$ for the upper mean, defined
as ${\cal M}_F$ with $\limsup$ in place of $\lim$.

\begin{hypothesis}[$\mathrm{Gal}(\pi,\lambda)$]\label{hyp:gal}
There are a number field $E\subset\C$ containing the $m$th roots of
unity, a finite set $S$ of places containing the archimedean places and
those where $\pi$ ramifies, and a finite prime $\lambda$ of $E$ such
that:
\begin{enumerate}
\item[(G1)] $b_v\in\OO_E$ for $v\notin S$;
\item[(G2)] $\overline{\cal M}_F(|\sigma(b_v)|^2)<\infty$ for every field
embedding $\sigma:E\to\C$;
\item[(G3)] there is a continuous representation
$\rho:G_F\to\GL_2(\overline E_\lambda)$, unramified outside $S$, with
$\det(X-\rho(\Frob_v))=X^2-b_vX+d_v$ for $v\notin S$, the coefficients
being viewed in $E_\lambda$.
\end{enumerate}
\end{hypothesis}
For $\sigma$ the identity, (G2) holds by Lemma~\ref{lem:means}; it holds
for every $\sigma$ when each conjugate system $(\sigma(b_v))$ is that of
a unitary cuspidal representation. This is the result used by Deligne and
Serre in weight one \cite[Proposition 5.5 and Lemme 8.3]{DS}, where (G1), (G2) and
residual representations for infinitely many primes are available. Here
a single $\lambda$-adic representation replaces the residual family, by
the following lemma.

\begin{lemma}\label{lem:measurefinite}
Let $\Omega$ be an algebraically closed field of characteristic
zero with a metrizable field topology, and let
$G\subset\GL_2(\Omega)$ be a compact subgroup acting semisimply.
Use an invariant probability measure $\mu$ on $G$. If $G$
is infinite and a fibre of $(\tr,\det)$ has positive measure,
then its trace is zero. Moreover $G$ permutes two lines
transitively, and the set of trace zero has measure $1/2$.
In particular, if $\mu\{g\in G:(\tr g,\det g)\in Y\}>1/2$ for a
finite set $Y\subset\Omega^2$, then $G$ is finite.
\end{lemma}

\begin{proof}
Write $A$ for such a fibre, of trace $t$ and determinant
$d$. The determinant image is finite since every translated
determinant fibre has the same positive measure, and its
kernel is open. In every neighbourhood of the identity
there is an element $h$ in this kernel of trace different
from two. Suppose otherwise. There is then an identity
neighbourhood consisting entirely of unipotents.
If the action is reducible we can diagonalize it by
semisimplicity, and this neighbourhood would be a singleton,
impossible for an infinite compact group.

Otherwise choose a finite list $x_i\in G$ without a common
invariant line. Indeed take one nonscalar element and for
each of its at most two eigenlines take an element moving
it. Now choose a nonidentity $u$ so close to one that $u$,
all $x_i u x_i^{-1}$ and all $u x_i u x_i^{-1}$ are in
the unipotent neighbourhood. Write $u=\matt{1}{1}{0}{1}$
in some basis. If a unipotent $u'$ has $uu'$ unipotent,
then the lower left entry of $u'$ is zero by subtracting
the traces. Hence each $x_i u x_i^{-1}$ fixes the line
of $u$ and so each $x_i$ preserves that line. This proves
the assertion about $h$.

Choose $h$ in addition with trace different from $-2$
and so close to one that $A\cap h^{-1}A\cap h^{-2}A$ has
positive measure. Indeed the closed set $A$ has open
metric neighbourhoods of measure arbitrarily close to
$\mu(A)$, by continuity from above. A fixed such open set
contains all three translates for $h$ close to one by
compactness. Each translate has the same measure as $A$,
so the assertion follows by subtraction.

For a point $g$ of this intersection Cayley--Hamilton
gives
\[
    t=\tr(h^2g)=(\tr h)\tr(hg)-\tr g=(\tr h-1)t .
\]
Thus $t=0$. In an eigenbasis of $h$ the equations
$\tr g=\tr(hg)=0$ force $g$ to be antidiagonal since the
two eigenvalues are distinct. The antidiagonal elements
of $G$ consequently form a coset of positive measure of
the diagonal subgroup. This subgroup has finite index.
Intersecting all its conjugates gives a normal subgroup
of finite index, as it is the kernel of the permutation
action on the cosets. This infinite diagonal subgroup
contains a nonscalar element because there are only
finitely many possible determinants. Its two common
eigenlines must be permuted by $G$, and an antidiagonal
element exchanges them. Hence the entire group consists
of the two cosets. The trace-zero diagonal elements form
a finite set by the determinant constraint. Each singleton
has measure zero by invariance, giving the claimed measure.
\end{proof}

\begin{theorem}\label{thm:oneatom}
Let $\pi$ be cuspidal of type \eqref{eq:infty}. Then it
has a match if and only if the following data exist.
\begin{enumerate}
\item There is a trace value $b\in\C$ with
$\overline{\cal M}_F(\mathbf1_{b_v=b})>0$.
\item For a rational prime $\ell$ and an abstract field
isomorphism $\iota:\overline{\Q}_\ell\to\C$, there is a
continuous representation
$\rho:G_F\to\GL_2(\overline{\Q}_\ell)$ unramified outside
a finite set, with
\[
         \iota\det(X-\rho(\Frob_v))=X^2-b_v X+d_v
\]
at all good degree-one places except for a set $\mathcal E$
satisfying \eqref{eq:mass} with $\mathcal E$ in place of
the discrepancy set.
\end{enumerate}
In that case the semisimplification of $\rho$ has finite
image and gives the match via $\iota$.
\end{theorem}

\begin{proof}
Such field isomorphisms exist and can be chosen to agree
with given identifications of number fields. Indeed both
algebraically closed fields have cardinality that of
$\R$ by the digit expansions and the cardinality bound for
algebraic extensions. They have that same transcendence
degree over a number field, since rational functions in
an infinite set of variables over a countable field have
cardinality at most the maximum of the size of the set
and $\aleph_0$. Identify transcendence bases and extend to
algebraic closures. A match gives the claimed data by
transport of matrices and Chebotarev at the identity class.

Conversely replace $\rho$ by its semisimplification. This
preserves continuity by taking the diagonal blocks in a
fixed invariant flag, and all characteristic polynomials.
The compact group $G=\rho(G_F)$ carries the pushforward
of Haar probability, an invariant probability. Here we
use the classical existence of Haar measure on the compact group $G_F$
(see for instance \cite[Theorem 2.5, p.~35]{Ngo}), normalized to total mass one.
The omitted
primes have Dirichlet density zero, since \eqref{eq:mass}
gives a convergent sum of $q_v^{-1}$ on $\mathcal E$ by
taking one sufficiently small positive exponent increment,
and the same is clear in absolute degree at least two.
There are only finitely many values of $d_v$, so some fixed pair
$(b,d)$ occurs on a set of positive upper mean outside
these exclusions.

Its inverse image under $\iota$ gives a trace and determinant
fibre in $G$ of positive measure. Indeed the simultaneous
closed balls of radii $\ell^{-j}$ around the two values
give decreasing clopen conjugacy-stable subsets of $G$
with that intersection. Each of their preimages in $G_F$
is a union of cosets of some open normal subgroup, by
covering the compact preimage with finitely many cosets
of open normal subgroups and intersecting those subgroups.
Chebotarev on
the corresponding finite quotient bounds each measure
below by the same positive upper mean. Pass to the
decreasing limit. The same argument shows that if the
good pairs form a finite set off the exclusions then the
union of those fibres has measure one.

If $G$ were infinite, Lemma~\ref{lem:measurefinite} would
give a nontrivial quadratic character of $G_F$ by its
action on the two lines. The character is continuous
since the diagonal subgroup is closed of finite index.
Let $E/F$ be its quadratic extension. At inert primes
outside the exclusions $b_v=0$. The excluded primes
contribute a bounded sum of $|b_v|^2/q_v$, since
$|b_v|\le2q_v^{1/9}$ as in Lemma~\ref{lem:means},
$7/9>1/2$, and $7/9>3/7$.

Thus $C_E(\pi)=2$ by Lemma~\ref{lem:means}, and
Proposition~\ref{prop:split2} supplies a match. This
makes the good pairs finite outside finitely many
exceptions, contradicting the last assertion on fibres
and Lemma~\ref{lem:measurefinite}.

The finite image now gives a continuous complex
representation $r=\iota\circ\rho$. Apply
Theorem~\ref{thm:cyclic} to $\tr r$ to get equality of
traces almost everywhere. The determinant identity holds
as well. For instance the determinants coincide outside a
density-zero set by assumption, so Chebotarev on the joint
finite quotient implies equality. If $r$ were reducible,
its trace would be the sum of two finite-order characters
and have mean square two or four by Lemma~\ref{lem:means},
contrary to the cuspidal mean square one.
\end{proof}

\begin{theorem}\label{thm:condforward}
A cuspidal $\pi$ of type \eqref{eq:infty} has a match if and only if
$\mathrm{Gal}(\pi,\lambda)$ holds for some $E,S,\lambda$. The match then
has the levels, signatures and operators of Theorem~\ref{thm:level},
and corresponds to $\pi$ at every place, as in
Subsection~\ref{ssec:infinite}.
\end{theorem}

\begin{proof}
Suppose $\mathrm{Gal}(\pi,\lambda)$. For $C>0$ let $Y_C$
be the set of pairs $(b,d)$
with $b\in\OO_E$, $|\sigma(b)|^2\le C$ for all $\sigma$, and $d^m=1$.
It is finite, since the characteristic polynomial of $b$ over $\Q$ then
has bounded integer coefficients. Let $X_C$ be the set of $v\notin S$
with $(b_v,d_v)\notin Y_C$. On $X_C$ we have
$\sum_\sigma|\sigma(b_v)|^2>C$, so by (G2)
\[
 \overline{\cal M}_F(\mathbf 1_{X_C})\le C^{-1}\sum_\sigma
   \overline{\cal M}_F(|\sigma(b_v)|^2)=:B/C .
\]

Take $C>2B$. We can use the whole finite set $Y_C$ at once,
without the exceptional-set argument of Theorem~\ref{thm:oneatom}.
Replace the representation of \textup{(G3)} by its semisimplification,
which is continuous in a basis adapted to an invariant flag and
has the same characteristic polynomials. Write $G$ for its image
and $\mu$ for the pushforward of Haar probability on $G_F$.
View $Y_C$ inside $E_\lambda^2$ by the completion map. We claim
\[
 \mu\{g\in G:(\tr g,\det g)\in Y_C\}\ \ge\ 1-B/C>1/2 .
\]
Indeed, for $j\ge1$ let $U_j$ be the inverse image in $G$ of the
union of the closed balls of radius $\ell^{-j}$ about the points
of $Y_C$, using the maximum norm and the rational prime $\ell$
below $\lambda$. Their intersection is the indicated set.
Each $U_j$ is clopen and stable by conjugation. Its inverse image
in $G_F$ is therefore a union of classes in a finite quotient,
since compactness gives a finite cover by cosets of open normal
subgroups and we may intersect those subgroups. The Chebotarev
mean in Lemma~\ref{lem:means} gives
\[
 \mu(U_j)
 ={\cal M}_F\big(\mathbf1_{\rho^{\rm ss}(\Frob_v)\in U_j}\big)
 \ge 1-\overline{\cal M}_F(\mathbf1_{X_C})\ge 1-B/C .
\]
Here \textup{(G3)} applies at every $v\notin S$ and the finite
set $S$ has mean zero. Continuity of measure from above proves
the claim.

By Lemma~\ref{lem:measurefinite}, $G$ is finite. Transport its
matrices to $\C$ by a field isomorphism extending the given
embedding of $E$, as in the proof of Theorem~\ref{thm:oneatom}.
The resulting representation is continuous since its kernel is
open. Its Frobenius polynomials agree with those of $\pi$
outside $S$ by \textup{(G3)}. Lemma~\ref{lem:fwdallv} now gives
irreducibility and agreement at every place, and
Theorem~\ref{thm:level} gives the remaining assertions.

Conversely let $r$ be a match. Its traces are sums of two roots of
unity, so (G1) holds for a cyclotomic $E$ containing them and the $m$th
roots of unity, and (G2) holds with $|\sigma(b_v)|\le2$. Take any finite
$\lambda$ and a field isomorphism $\kappa:\C\to\overline E_\lambda$
restricting on $E$ to its completion map. Then $\rho=\kappa\circ r$
has finite image and open kernel, so it is continuous, and gives (G3).
\end{proof}

In particular, for the forms of weight zero and eigenvalue $1/4$ the
forward direction is equivalent to the construction of one
$\lambda$-adic representation together with the integrality and
conjugate mean bounds (G1), (G2). By Theorem~\ref{thm:oneatom}
these latter two conditions can also be replaced by positive
upper density for one trace, even if that trace is zero.

\subsection{Algebraicity gives finite image}\label{ssec:kronecker}
\sectionopening{In this subsection, we prove finiteness of $\rho(K)$ under Hypotheses~\ref{hyp:lg} and~\ref{hyp:alg}. For a match, Theorem~\ref{thm:kronecker}(2) also requires a realization of $K/\ker\rho$ as a Galois group carrying the prescribed Frobenius classes.}

Theorem~\ref{thm:condforward} needs a $\lambda$-adic representation.
Here we replace it by a compact group carrying the eigenvalues, and keep
algebraicity of the eigenvalues as a named hypothesis. This isolates the
step from algebraicity to finite image, given a compact group in which
Frobenius elements are equidistributed. For the forms of type \eqref{eq:infty}
both hypotheses follow from the match of Theorem~\ref{thm:c4ten}(1) and Chebotarev's theorem; the implication
proved here uses neither (SH) nor the frame of (Grp). Write $\mu$ for the
Haar probability measure of a compact group.

\begin{hypothesis}[$\mathrm{LG}(\pi)$]\label{hyp:lg}
There are a finite set $S$ of places containing the archimedean places
and those where $\pi$ ramifies, a compact Hausdorff group $K$, a
continuous homomorphism
$\rho\colon K\to U(2)$ and elements $F_v\in K$ for $v\notin S$ such that:
\begin{enumerate}
\item[(L1)] $\tr\rho(F_v)=b_v$ and $\det\rho(F_v)=d_v$;
\item[(L2)] for every continuous class function $f$ on $K$,
${\cal M}_F\big(f(F_v)\big)=\int_Kf\,d\mu$.
\end{enumerate}
\end{hypothesis}

Condition (L2) is a Sato--Tate type equidistribution. For a
representation of $G_F$ with finite image it is Chebotarev's theorem.
For a form of type \eqref{eq:infty} with cuspidal $\Sym^4$, such an
equidistribution statement follows from Theorem~\ref{thm:c4ten}(1) and Chebotarev's theorem, but not from the
arguments of this section.

\begin{proposition}\label{prop:compactatom}
Under Hypothesis~\ref{hyp:lg}, for $\pi$ of type
\eqref{eq:infty}, the group $\rho(K)$ is finite if and
only if some trace value occurs with positive upper
Dirichlet density. No projection to $G_F$ is needed for
this assertion.
\end{proposition}
\begin{proof}
The forward implication follows from the finite set of
values. Conversely, because the determinants have bounded
finite order, some trace and determinant pair occurs on
a set of positive upper mean. Push the probability to
$G=\rho(K)$, giving an invariant probability since
translation lifts to translation on $K$. The corresponding
fibre has positive measure. Indeed apply \textup{(L2)}
to
\[
     \max\{0,1-j\operatorname{dist}((\tr g,\det g),Y)\}
\]
pulled back to $K$, where $Y$ is the singleton pair and
distance is Euclidean. These continuous functions decrease
to the indicator, so the assertion follows by integration.
With $Y$ the union of all occurring pairs when this is
finite, the same reasoning gives measure one. The determinant
has finite image by Lemma~\ref{lem:measurefinite}.

Suppose $G$ is infinite. By Lemma~\ref{lem:measurefinite}
the group permutes two lines transitively, hence has an
infinite diagonal subgroup of index two. Its ratio of
diagonal characters has infinite image since the determinant
has finite image. Therefore on this subgroup every nonzero
integer power of the ratio integrates to zero by translation
invariance. Writing $z$ for the ratio, the fourth power
of the absolute trace on it is $(2+z+\bar z)^2$, of
mean six. The other coset has trace zero, so
$\mathcal M_F(|b_v|^4)=3$ by \textup{(L2)}.

But in the absence of a quadratic self-twist the calculation
of \eqref{eq:Catalan} gives two for this mean, since the
adjoint is cuspidal. Higher prime powers there are negligible
because the good parameters have modulus one by
\textup{(L1)}. In the presence of a quadratic self-twist the
trace vanishes at inert primes and
Proposition~\ref{prop:split2} gives a match just as in
Theorem~\ref{thm:oneatom}. Then there are only finitely
many good pairs up to finitely many exceptions, which
contradicts Lemma~\ref{lem:measurefinite} again.
\end{proof}

\begin{hypothesis}[$\mathrm{Alg}(\pi)$]\label{hyp:alg}
There is a number field $E\subset\C$ with $b_v\in\OO_E$ for all
$v\notin S$, where $S$ is a finite set of places containing the
archimedean places and those where $\pi$ ramifies, and one of the
following holds.
\begin{enumerate}
\item[(P)] $|\sigma(b_v)|\le2$ for every field embedding
$\sigma\colon E\to\C$ and every $v$ outside a set $X$ with
$\overline{\cal M}_F(\mathbf 1_X)=0$.
\item[(M)] $\overline{\cal M}_F(|\sigma(b_v)|^2)<\infty$ for every
field embedding $\sigma\colon E\to\C$.
\end{enumerate}
\end{hypothesis}

Condition (P) holds if the eigenvalues of the Hecke polynomials are
algebraic integers all of whose conjugates have absolute value one
(then it holds for all $v\notin S$).
Condition (M) is condition (G2) of Hypothesis~\ref{hyp:gal}.

\begin{theorem}\label{thm:kronecker}
Let $\pi$ be cuspidal of type \eqref{eq:infty}, and assume
Hypotheses~\ref{hyp:lg} and \ref{hyp:alg} with the same set $S$.
Enlarging $S$ by finitely many places changes no mean, so this is no
restriction.
\begin{enumerate}
\item The image $\rho(K)$ is finite. Hence $(b_v,d_v)$ takes only
finitely many values for $v\notin S$.
\item Suppose moreover that the open normal subgroup $N=\ker\rho$
comes with a finite Galois extension $L_N/F$, unramified outside $S$,
and an isomorphism $K/N\cong\mathrm{Gal}(L_N/F)$ that carries the image
of $F_v$ to the Frobenius class at $v$. Then $\pi$ has a match, with the
properties of Theorem~\ref{thm:condforward}.
\end{enumerate}
\end{theorem}

\begin{proof}
Under (P) use the minimal polynomial argument of
Proposition~\ref{prop:gap} with coefficient bounds
$\binom{[E:\Q]}{j}2^j$ for the coefficient in position
$j$ below the leading one. It gives a finite list of
traces containing $b_v$ off the exceptional set.
Under (M) use the finite lists $Y_C$ in the proof of
Theorem~\ref{thm:condforward}. For $C$ sufficiently
large these contain the pairs outside a set of upper
mean less than one. Thus in either case at least one
trace has positive upper mean.
Proposition~\ref{prop:compactatom} proves (1).

For (2) let $N=\ker\rho$, which is open and normal by (1).
Let $\bar\rho\colon K/N\to U(2)$ be induced by $\rho$. Let $r$ be the
composite $G_F\to\mathrm{Gal}(L_N/F)\cong K/N\xrightarrow{\bar\rho}U(2)$,
using the inverse of the given isomorphism. Then $r$ is continuous with
finite image and unramified outside $S$. Since the isomorphism carries
$F_vN$ to the Frobenius class, $\tr r(\Frob_v)=b_v$ and
$\det r(\Frob_v)=d_v$ for $v\notin S$. The representation $r$ is
irreducible. Apply (L2) to the continuous class function $|\tr\rho|^2$,
and Lemma~\ref{lem:means} to $\pi$. Writing $G=\rho(K)$ gives
$|G|^{-1}\sum_{g\in G}|\tr g|^2=\int_K|\tr\rho|^2\,d\mu={\cal
M}_F(|b_v|^2)=1$. So $r$ is a match, and
Theorem~\ref{thm:level} and Subsection~\ref{ssec:infinite} give the
remaining properties, as in Theorem~\ref{thm:condforward}.
\end{proof}

\emph{Remark.} The argument under (P) uses the trace gap
idea credited in Section~\ref{sec:reductions}.
Hypothesis~\ref{hyp:alg} includes the algebraicity problem
discussed in Subsection~\ref{ssec:galknown} and a bound on
conjugates. Hypothesis~\ref{hyp:lg}, with the extra condition
in (2), asks for a Langlands group carrying $\pi$.

\begin{proposition}\label{prop:kronequiv}
Let $\pi$ be cuspidal of type \eqref{eq:infty}. Then $\pi$ has a match
if and only if Hypotheses~\ref{hyp:lg} and \ref{hyp:alg} hold together
with the extra condition of Theorem~\ref{thm:kronecker}(2).
\end{proposition}

\begin{proof}
One direction is Theorem~\ref{thm:kronecker}(2). Conversely, let $r$ be
a match. Let $L$ be the fixed field of $\ker r$, and $K=\mathrm{Gal}(L/F)$,
which is finite. Since $K$ is finite there is an invariant Hermitian
form, so after conjugation $r$ induces an injective homomorphism
$\rho\colon K\to U(2)$. Let $S$ contain the archimedean places, the
places where $\pi$ or $L/F$ ramifies, and the finitely many places
where \eqref{eq:match} fails. For $v\notin S$ let $F_v$ be an element
of the Frobenius class. Then (L1) is \eqref{eq:match}, and (L2) is the
last assertion of Lemma~\ref{lem:means}, since $K$ carries the counting
measure. Each $b_v$ is a sum of two roots of unity of order dividing
the exponent $e$ of $K$. So (P) holds with $E=\Q(\zeta_e)$ and
$X=\emptyset$. Finally $N=\ker\rho$ is trivial, and the extra condition
holds with $L_N=L$ and the identity isomorphism.
\end{proof}

Thus Theorem~\ref{thm:kronecker} gives no new case by itself. What it
isolates is the passage from the compact group $K$ to a Galois
extension. The next result shows that, under $\mathrm{LG}(\pi)$ and
$\mathrm{Alg}(\pi)$, the conclusion of Theorem~\ref{thm:kronecker}(2) is open only when
$\rho(K)$ has icosahedral projective image.

\begin{corollary}\label{cor:kronA5}
Let $\pi$ be cuspidal of type \eqref{eq:infty}.
\begin{enumerate}
\item If $\Sym^4(\pi)$ is not cuspidal, then $\pi$ has a match. No hypothesis is needed.
\item Assume Hypotheses~\ref{hyp:lg} and \ref{hyp:alg} with the same set $S$. If $\Sym^4(\pi)$ is cuspidal, then the finite group $\rho(K)$
has image in $\mathrm{PGL}_2(\C)$ isomorphic to $A_5$, and
$\Sym^4\rho$ is irreducible.
\end{enumerate}
\end{corollary}

\begin{proof}
(1) is the third settled case in
Subsection~\ref{ssec:settled}. In the quadratic self-twist case, the finiteness of the order of the twisting character is the archimedean argument given in item 3 there. It holds without
Hypotheses~\ref{hyp:lg} and \ref{hyp:alg}, and its proof (that of
Theorem~\ref{thm:interval}) does not use this subsection.

(2) Let $G=\rho(K)$, finite by Theorem~\ref{thm:kronecker}(1).
By translation invariance $\rho_*\mu$ gives every element
of $G$ equal mass. Let
$\Pi=\Sym^4(\pi)$. It is automorphic on $\GL_5$ by Kim's theorem, as
recorded in \cite[\S1, p.~178]{KS4}, it is cuspidal by assumption, and unitary
since its central character $\omega^{10}$ has finite order.
Enlarge $S$ to a finite $S'$ containing the ramified
places of $\Pi$ and any exceptional places in the transfer.
At $v\notin S'$ the Satake parameters of $\Pi_v$ are
$\alpha^i\beta^{4-i}$ ($0\le i\le4$), where $\alpha,\beta$ are those
of $\pi_v$ \cite[\S1, pp.~177--178]{KS4}. By (L1), $\rho(F_v)$ has
eigenvalues $\alpha,\beta$, so the trace $a_v$ of $\Pi_v$ equals
$\tr\Sym^4\rho(F_v)$. The finite enlargement has no effect
on (L2). The logarithm of the partial Rankin--Selberg
function $L^{S'}(s,\Pi\times\widetilde\Pi)$ is a
Dirichlet series with nonnegative coefficients at every good prime
power, and its first-power coefficients are $|a_v|^2$, because
$\widetilde\Pi\cong\overline\Pi$. This function has a simple pole at
$s=1$, and the removed local factors are regular and nonzero there
\cite[\S3.2, (3.2), (3.4)--(3.6)]{Thorner}. Keeping only the first
powers, as in the proof of \eqref{eq:eighth}, gives
\[
 \sum_{v\notin S'}|a_v|^2q_v^{-\sigma}\le\log
 L^{S'}(\sigma,\Pi\times\widetilde\Pi)=L_\sigma+O(1)\qquad
 (\sigma\downarrow1).
\]
The function $k\mapsto|\tr\Sym^4\rho(k)|^2$ is a continuous class
function on $K$. By (L2) and the inequality above,
\[
 \frac1{|G|}\sum_{g\in G}\big|\tr\Sym^4(g)\big|^2
 =\int_K|\tr\Sym^4\rho|^2\,d\mu
 ={\cal M}_F\big(|a_v|^2\big)\le1 .
\]
The left side is the squared norm of the character of $\Sym^4$
restricted to $G$, a positive integer. So it equals $1$, and
$\Sym^4$ is irreducible on $G$.

Scalars $\lambda$ act on $\Sym^4\otimes\det^{-2}$ by $\lambda^4\lambda^{-4}=1$. So this
representation, which is irreducible on $G$ together with $\Sym^4$,
factors through the image $\bar G$ of $G$ in $\mathrm{PGL}_2(\C)$ and
is an irreducible representation of $\bar G$ of degree $5$. By Klein's
classification, $\bar G$ is cyclic, dihedral, or isomorphic to $A_4$,
$S_4$ or $A_5$. The irreducible representations of a cyclic group have degree $1$,
those of a dihedral group have degree at most $2$, and those of $A_4$ and $S_4$ have degree at most $3$. Hence
$\bar G\cong A_5$.
\end{proof}

\emph{Remark.} The forms of type \eqref{eq:infty} with noncuspidal
$\Sym^4$ have a match of solvable projective image, by the third settled
case in Subsection~\ref{ssec:settled}. For them Proposition~\ref{prop:kronequiv} provides data satisfying
every hypothesis of Theorem~\ref{thm:kronecker}, including the extra
condition of (2), but nothing new follows.
For forms with cuspidal $\Sym^4$, Corollary~\ref{cor:kronA5} shows
that under Hypotheses~\ref{hyp:lg} and \ref{hyp:alg} the finite group
$\rho(K)$ has icosahedral projective image, so the extra condition of
Theorem~\ref{thm:kronecker}(2) is needed only in that case. There we know of no
argument producing the Galois extension $L_N$ from Hypotheses~\ref{hyp:lg}
and \ref{hyp:alg}. In particular, beyond the cases listed in
Subsection~\ref{ssec:settled}, this route proves no case of
Conjecture~\ref{conj}; Theorem~\ref{thm:master} obtains both directions
by applying (SH) and (Grp).

\subsection{The icosahedral case}\label{ssec:icos}
\sectionopening{In this subsection, we determine the distribution of $|b_v|$ under the compact group and algebraicity hypotheses when $\Sym^4(\pi)$ is cuspidal. Corollary~\ref{cor:icosdist} gives the five possible values.}

By Corollary~\ref{cor:kronA5}, under Hypotheses~\ref{hyp:lg} and
\ref{hyp:alg} the open case is that of cuspidal $\Sym^4(\pi)$. There
the group $G=\rho(K)$ is finite with projective image $\bar G\cong A_5$.
What Theorem~\ref{thm:kronecker}(2) requires beyond these hypotheses is
exactly the following.

\begin{quote}
\emph{Missing construction.} A finite Galois extension $L/F$, unramified
outside $S$, and an isomorphism $K/\ker\rho\cong\mathrm{Gal}(L/F)$ that
carries the image of $F_v$ to the Frobenius class at $v$ for every
$v\notin S$.
\end{quote}

\emph{Remark (a mechanism in the formalization).} The formalization \cite{CT}, credited in Section~\ref{sec:reductions}, proposes to supply this hypothesis by the
contrapositive of Proposition~\ref{prop:roots}(1). In our interpretation it
needs two hypotheses, stated in the present setting. Let $N$ be an
open normal subgroup of $K$ of index $n$ and $A_N=\{v:F_v\in N\}$.
\begin{enumerate}
\item The set $A_N$ has the root property $\mathrm R(n)$. This is a
construction of irreducible integral polynomials with at least $n$
roots modulo almost every prime of $A_N$ in long intervals.
\item An upper bound for the joint distribution of $F_v$ and the
Frobenius classes of the root field $E$ of such a polynomial. The
bound runs over the intervals $W_P$ and has error
$O(\log d_E\cdot e^{-P/2})$ relative to $\log p/p$ weights.
\end{enumerate}
From these, a nontrivial element of the kernel of $K\to\mathrm{Gal}$
outside $N$ is excluded by counting, as in the proof of
Proposition~\ref{prop:roots}(2). Condition~(2) has square-root strength
for fields $E$ of degree up to $P$ and $\log d_E\asymp P^2e^{P/\kappa}$.
On the Galois side it would follow from the Riemann hypothesis for the
$L$-functions of $\pi$ twisted by the Artin representations of the
Galois closure of $E$, as in the use of~\cite{LO} above. These twists
are not known to be automorphic. The formalization derives the bound from a
positivity (energy) inequality of the same kind as the one discussed in
Section~\ref{sec:route3}. We use neither that derivation nor
the two hypotheses.

\emph{Remark (criteria of icosahedral type in the literature).}
Automorphic criteria for icosahedral type are available, but they
also presuppose the missing field. Ramakrishnan~\cite{Ram09} assumes
that every symmetric power of a cusp form $\pi$ on $\GL_2/F$ that is
not solvable polyhedral is modular. Under that assumption he shows
that if $\Sym^6(\pi)$ is cuspidal then so are all symmetric powers,
and that $\Sym^6(\pi)$ is Eisensteinian exactly when $\Sym^5(\pi)$ is
an abelian twist of the functorial product of $\pi$ with $\Sym^2(\pi')$
for some cusp form $\pi'$ on $\GL_2/F$. In~\cite[p.~484 and Theorem~A, p.~485]{Ram10} he calls $\pi$
\emph{s-icosahedral} if it is not solvable polyhedral, if
$\Sym^3(\pi)\cong\Sym^3(\pi')$ for a suitable cusp form $\pi'$, and if
$L(s,\Sym^5\pi)$ agrees with $L(s,\Sym^2(\pi')\times\pi)$ up to
finitely many Euler factors.

For such $\pi$ with trivial central
character he states that $\pi_f$ is algebraic, $\pi_\infty$ is of
Galois type and $\pi$ is tempered at every place. These are
conclusions about $\pi$ alone. They give no Galois extension $L/F$
with the Frobenius compatibility required above, so they sharpen the
hypotheses but do not supply the missing hypothesis. We use neither result here; besides the statements recalled above we use
only the restatement \cite[Theorem 1.3.5]{Ram09} of the Kim--Shahidi
criterion recalled in the proof of Theorem~\ref{thm:interval}.

If it is supplied, Theorem~\ref{thm:kronecker}(2) gives a match. Under the isomorphism
$\mathrm{Gal}(L/F)\cong K/\ker\rho\cong G$, the fixed field of the
preimage of the scalar subgroup $G\cap\C^\times$ is a Galois extension
of $F$ with group $\bar G\cong A_5$. The next result shows that the
hypotheses alone determine the distribution of $|b_v|$.

\begin{corollary}\label{cor:icosdist}
Let $\pi$ be cuspidal of type \eqref{eq:infty} with cuspidal
$\Sym^4(\pi)$, and assume Hypotheses~\ref{hyp:lg} and \ref{hyp:alg}
with the same set $S$. Then, for $v\notin S$, $|b_v|$ takes only the
values $2,0,1,\phi,\phi^{-1}$, where $\phi=(1+\sqrt5)/2$. The means ${\cal M}_F$, taken over $v\notin S$, of the indicators of these values exist and equal
\[
 \tfrac1{60},\quad\tfrac14,\quad\tfrac13,\quad\tfrac15,\quad\tfrac15 ,
\]
respectively. More generally, for every continuous $h$ on $[0,2]$,
\[
 {\cal M}_F\big(h(|b_v|)\big)=\tfrac12\big(A_2(h)+A_3(h)+A_5(h)-h(2)\big),
 \qquad A_m(h)=\frac1m\sum_{j=0}^{m-1}h\big(|1+e^{2\pi ij/m}|\big).
\]
\end{corollary}

\begin{proof}
For $g\in G$ choose a square root $\lambda$ of $\det g$. Then
$s=\lambda^{-1}g\in SU(2)$, and $|\tr g|=|\tr s|$ does not depend on
the choice. If $s$ has eigenvalues $e^{\pm i\varphi}$, its image in
$PU(2)\cong SO(3)$, under the adjoint action on trace-zero Hermitian
matrices, is a rotation by the angle $\theta=2\varphi$, and
$|\tr s|=|2\cos\varphi|=|1+e^{i\theta}|$. So $|\tr g|$ depends only on
the rotation angle of the image $x$ of $g$ in $\bar G\subseteq SO(3)$.
If $x$ has order $m$, then $\theta\equiv\pm2\pi j/m\pmod{2\pi}$ for
some $j$ prime to $m$.

The map $G\to\bar G$ is surjective with fibres of equal size, so it
carries the counting measure to the counting measure. The group $A_5$,
as the rotation group of the icosahedron, consists of:
\begin{itemize}
\item the identity, with $|1+e^{i\theta}|=2$;
\item $15$ half-turns, with value $0$;
\item $20$ rotations by $\pm2\pi/3$, with value $1$;
\item $12$ rotations by $\pm2\pi/5$, with value $2\cos(\pi/5)=\phi$;
\item $12$ rotations by $\pm4\pi/5$, with value $2\cos(2\pi/5)=\phi^{-1}$.
\end{itemize}

By (L1), $|b_v|=|\tr\rho(F_v)|$, so $|b_v|$ takes only these values.
Let $h$ be continuous on $[0,2]$. Then $h(|\tr\rho|)$ is a continuous
class function on $K$. By (L2) and the equal measures of
the fibres of $\rho$ we have
\[
 {\cal M}_F\big(h(|b_v|)\big)=\frac1{|G|}\sum_{g\in G}h(|\tr g|)
 =\frac1{60}\big(h(2)+15h(0)+20h(1)+12h(\phi)+12h(\phi^{-1})\big).
\]
Choosing $h$ equal to $1$ at one of the five values and $0$ at the
other four gives the stated densities. Evaluate $A_2,A_3,A_5$ as below and compare coefficients. Then
$\tfrac12(A_2+A_3+A_5-h(2))$ has coefficient
$\tfrac12(\tfrac12+\tfrac13+\tfrac15-1)=\tfrac1{60}$ at $h(2)$,
$\tfrac14$ at $h(0)$, $\tfrac13$ at $h(1)$, and $\tfrac15$ at each of
$h(\phi)$ and $h(\phi^{-1})$, which is the sum above:
\begin{itemize}
\item $2A_2=h(2)+h(0)$;
\item $3A_3=h(2)+2h(1)$;
\item $5A_5=h(2)+2h(\phi)+2h(\phi^{-1})$.
\end{itemize}
\end{proof}

\emph{Remark.} This is the value distribution of an icosahedral Artin
representation. The even icosahedral
representation of conductor $1951$ in Subsection~\ref{ssec:numerics}
has Frobenius traces with $|a_2|=1$, $|a_3|=\phi^{-1}$ and $a_5=0$.
These values illustrate three classes on the Galois side.
For comparison, Buzzard, Dickinson, Shepherd-Barron and Taylor
\cite[Theorem A (Introduction)]{BDST} produce a holomorphic weight-one
newform for an odd irreducible icosahedral representation of
$G_\Q$ when the projective representation is unramified
at $2,5$ and projective Frobenius at $2$ has order three.
The result of Pilloni--Stroh \cite[Theorem 0.3, p.~196]{PS}
used in Theorem~\ref{thm:odd} applies over totally real
fields to totally odd representations. In the direction
from forms to Galois representations, the Deligne--Serre
construction \cite[Theorem 4.1]{DS} over $\Q$ and the
Hilbert results quoted in Theorem~\ref{thm:odd} apply
in weight one. There a match exists, and
Corollary~\ref{cor:icosdist} reduces to Chebotarev's
theorem. These arguments leave the case of an even
real place or a complex place unresolved here.

\section{The polynomial root condition and root counts in varying fields}\label{sec:rootcondition}
\sectionopening{In this section, we study the passage from a compact parameter to a Galois representation by roots of polynomials. We state the root condition (Proposition~\ref{prop:roots}), obtain a single irreducible polynomial from local values (Theorems~\ref{thm:localvalues} and~\ref{thm:incidence}), and recover a finite quotient from overlapping prime intervals (Theorem~\ref{thm:overlap}), together with its subfields of bounded degree (Theorem~\ref{thm:smallfields}) and its subgroup by three convolutions (Theorem~\ref{thm:rootconvolution}).
\par
We then give root counts in varying towers of cyclic extensions (Theorem~\ref{thm:moving}, Proposition~\ref{prop:movingsharp} and Corollary~\ref{cor:movingroots}) and for induced characters and nonnormal root fields (Theorem~\ref{thm:indmove} and Corollary~\ref{cor:indroots}).}
\subsection{A polynomial root condition}\label{ssec:roots}
\sectionopening{In this subsection, we compare sets of split primes with random sets in Proposition~\ref{prop:roots}. The random assertion assumes the Riemann hypothesis for Dedekind zeta functions.}

For $F=\Q$, a finite quotient of a Langlands-type group as in
Theorem~\ref{thm:kronecker}(2) is Galois only if its set of split primes
is cut out by a polynomial. The following condition makes this
quantitative. For $P>0$ let $W_P$ be the set of primes in
$[e^P,e^{P+1/2}]$. For $F\in\Z[x]$ let $r_F(p)$ be the number of distinct roots
of $F$ in $\Z/p$. For $\kappa\ge1$ call $F$ \emph{$(P,\kappa)$-admissible}
if $0<\deg F\le P$ and every coefficient has absolute value at most
$\exp(e^{P/\kappa})$.

\begin{definition*}
A set $A$ of primes has the \emph{root property} $\mathrm R(n)$ if for
every $\kappa\ge1$ there are $P\ge\kappa$ and a
$(P,\kappa)$-admissible $F$, irreducible in $\Z[x]$, with
$\kappa\cdot\#\{p\in A\cap W_P:r_F(p)<n\}\le\#W_P$.
\end{definition*}

\begin{proposition}\label{prop:roots}
\begin{enumerate}
\item If $M/\Q$ is a finite Galois extension of degree $n$, and $A$
differs by a finite set from a subset of the primes that split
completely in $M$, then $A$ has $\mathrm R(n)$.
\item Assume the Riemann hypothesis for Dedekind zeta functions, and
let $n\ge2$. Choose a random set $A$ of primes by including each prime
independently with probability $1/2$. Then almost surely $A$ does not
have $\mathrm R(n)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Let $\alpha\in\OO_M$ generate $M$, and let $F$ be its minimal
polynomial, of degree $n$ with fixed coefficients. If $p\nmid\operatorname{disc}F$
splits completely in $M$, then the $n$ conjugates of $\alpha$
reduce to distinct elements of the prime field above $p$,
so $r_F(p)=n$. Given $\kappa$, take $P\ge\kappa$ so large that $F$ is
$(P,\kappa)$-admissible and that no prime of $W_P$ divides $\operatorname{disc}F$ or
lies in the finite exceptional set. Then the counted set is empty.

(2) \emph{Uniform upper bound for $r_F$.} Let $F$ be
$(P,9)$-admissible and irreducible of degree $d\ge1$, with $H$ the
maximum of the absolute values of its coefficients, and $K=\Q[x]/(F)$.
Let $a$ be the leading coefficient of $F$ and $\alpha$ the
image of $x$. Since $|a\operatorname{disc}F|$ is the
absolute resultant with the derivative, expansion of the
Sylvester determinant gives
$\log|a\operatorname{disc}F|\le\log((2d-1)!)+(2d-1)\log(dH)
\ll P e^{P/9}$.
Then $a\alpha$ is an algebraic integer generating $K$. Its minimal
polynomial $a^{d-1}F(x/a)$ has discriminant
$a^{(d-1)(d-2)}\operatorname{disc}F$. Hence
$\log d_K\le\log|\operatorname{disc}F|+d^2\log H\ll P^2e^{P/9}$. For
$p\nmid a\operatorname{disc}F$, the $d$ roots are integral at
$p$ and reduce to distinct elements in a residue field of
the splitting field. The number of fixed roots of Frobenius
is $r_F(p)$ and equals the number of degree-one primes of
$K$ above $p$, by the coset calculation of
Theorem~\ref{thm:cyclic}. By Lagarias and Odlyzko
\cite[Theorem 1.1, p.~4 of the linked version]{LO}, applied
to the trivial extension $K/K$, the Riemann hypothesis for $\zeta_K$
gives, with an absolute constant $c_1$,
\[
 \big|\pi_K(y)-\mathrm{Li}(y)\big|\le c_1\big(y^{1/2}\log(d_Ky^{d})
 +\log d_K\big)\qquad(y\ge2),
\]
where $\pi_K(y)$ counts prime ideals of norm at most $y$. Prime ideals of
degree at least two with norm in $[e^P,e^{P+1/2}]$ lie above primes
$p\le e^{P/2+1/4}$, so there are at most $d\,e^{P/2+1/4}$ of them. The
primes of $W_P$ dividing $a\operatorname{disc}F$ number at most
$\log|a\operatorname{disc}F|/P\ll e^{P/9}$. Since
$\mathrm{Li}(e^{P+1/2})-\mathrm{Li}(e^P)=(1+o(1))\#W_P$ and
$\#W_P\gg e^P/P$, we get, uniformly in such $F$,
\[
 \sum_{p\in W_P,\ p\nmid a\operatorname{disc}F}r_F(p)\le(1+o(1))\#W_P .
\]
Hence $R_F=\{p\in W_P:r_F(p)\ge n\}$ satisfies
\[
 \#\{p\in R_F:p\mid a\operatorname{disc}F\}\ll e^{P/9},\qquad
 n\,\#\{p\in R_F:p\nmid a\operatorname{disc}F\}\le\sum_{p\in W_P,\ p\nmid a\operatorname{disc}F}r_F(p),
\]
so
$\#R_F\le(1/n+o(1))\#W_P\le(0.55)\#W_P$ for $P\ge P_0$, with $P_0$
absolute, since $n\ge2$.

\emph{One interval.} Fix $P\ge P_0$ and an $F$ as above. The number of
primes of $A\cap W_P$ with $r_F(p)<n$ has the binomial distribution
$\mathrm{Bin}(m,1/2)$, where $m=\#(W_P\setminus R_F)\ge0.45\#W_P$.
For the binomial variable $Y$, independence gives
$\mathbb E e^{m/2-Y}=\cosh(1/2)^m\le e^{m/8}$, using
$(2k)!\ge2^k k!$ in the series. Hence the probability that
$Y\le\#W_P/9\le m/4$ is at most
$\exp(-m/8)\le\exp(-0.05\,\#W_P)$.
There are at most $(2\exp(e^{P/9})+1)^{P+1}$ polynomials that
are $(P,9)$-admissible. So the event $E_P$ that some irreducible
$(P,9)$-admissible $F$ has $9\cdot\#\{p\in A\cap W_P:r_F(p)<n\}\le\#W_P$ has probability at
most $\exp\big((P+1)(e^{P/9}+2)-0.05\,\#W_P\big)$.

\emph{All intervals.} For $P\in[k,k+1]$ the interval $W_P$ takes $\ll e^{k}$ distinct values.
For a fixed interval $W$, each $F$ occurring in some $E_P$ with $W_P=W$
is $(P,9)$-admissible for that $P$, so the one-interval bound applies to
it. There are at most $(2\exp(e^{(k+1)/9})+1)^{k+2}$ such $F$, and
$\#W_P\gg e^k/k$. The probabilities of the
events $\bigcup_{P\in[k,k+1]}E_P$ are therefore summable in $k$.
Their tail union has probability tending to zero, so almost
surely $E_P$ occurs, among $P\ge P_0$, only for
$P$ in a bounded set, say $P<P_1(A)$. Take $\kappa\ge\max(9,P_0,P_1(A))$. A
$(P,\kappa)$-admissible $F$ with $P\ge\kappa$ is $(P,9)$-admissible, and
$\#W_P/\kappa\le\#W_P/9$, so $\mathrm R(n)$ at $\kappa$ would force
$E_P$ with $P\ge P_1(A)$. Hence $A$ fails $\mathrm R(n)$.
\end{proof}

\emph{Remark.} The root property is thus not automatic for sets of
primes of positive density. Under the Riemann hypothesis it fails almost
surely for a random set chosen as in (2), which almost surely
has density $1/2$. Indeed among the first $m$ primes, the
same exponential argument with parameter $4\eta$ bounds
the probability of a deviation greater than $\eta$ in the
proportion by $2e^{-2m\eta^2}$. Sum over $m$ for each
positive rational $\eta$.

By (1), every subset of primes
split in a Galois extension of degree $n$ has
$\mathrm R(n)$. Establishing $\mathrm R(n)$ for the split sets of a
hypothetical Langlands-type group is therefore a necessary condition for
its finite quotients to be Galois. Here $9$ is convenient
for the binomial bound. The discriminant estimate would
allow any fixed $\kappa>2$ for the prime count under the
Riemann hypothesis. The unconditional prime ideal theorem
\cite[Theorem 1.3, pp.~4--5 of the linked version]{LO}
has a size condition $\log y\ge10\,d(\log d_K)^2$ for
$d>1$ and an exceptional-zero term. Our discriminant
bound does not ensure this size condition when
$\log y\asymp P$.

\subsection{Obtaining a single irreducible polynomial from local values}
\label{ssec:localvalues}
\sectionopening{In this subsection, we pass from local polynomial values to a single irreducible polynomial. The inequalities \eqref{eq:costs} in Theorem~\ref{thm:localvalues} separate the size restrictions from the required number of primes.}

We give a finite criterion for the polynomial step
in $\mathrm R(n)$. Pigeonholing simultaneous
congruences gives a polynomial which can be highly
reducible. The issue is to use the \emph{same}
irreducible factor at the different primes and for
all $n$ specified values. We isolate the estimates
for this passage. A reverse inequality will be
needed only at one prime, which can be chosen after
the auxiliary polynomial is factored.

Fix integers $d,B,n\ge1$ and put
\[
 \begin{split}
   G^*(x,y)&=x^d G(y/x)
      =\sum_{k=0}^d G_k x^{d-k}y^k,
       \qquad G(X)=\sum_{k=0}^d G_k X^k,\\
   B_1&=2^d\sqrt{d+1}\,B,\qquad
   \mathcal D=d^d\big(\sqrt{d+1}\,B\big)^{2d-1}.
 \end{split}
\]
Here $|G|_\infty=\max_k|G_k|$. The same $d$
is used even for factors of small degree.

For a function $I:\Z\to\R_{\ge0}$ use the condition
\begin{equation}\label{eq:gcdvalue}
       \gcd(a,b)\mid c\quad\Longrightarrow\quad
                    I(c)\le I(a)+I(b).
\end{equation}
For example, $I(a)=\log\#(a\Gamma)$ for a finite abelian group
$\Gamma$. Indeed $c\Gamma\subseteq a\Gamma+b\Gamma$ by B\'ezout, and
$\#(a\Gamma+b\Gamma)\le\#(a\Gamma)\,\#(b\Gamma)$. For
$\Gamma=\Z/N\Z$ this gives $I(a)=\log(N/\gcd(N,a))$.
Positive rescaling is allowed.

\begin{theorem}\label{thm:localvalues}
Let $\mathcal T$ be a set of primes in $W_P$,
$P>0$. Let $\alpha,\delta,\rho,\lambda$ be
nonnegative reals with $\lambda<1$. Suppose
\begin{equation}\label{eq:costs}
 \delta+3\alpha+2\rho<1,\qquad
 (1-\lambda)\#\mathcal T>\frac{\log\mathcal D}{P}.
\end{equation}
For the nonzero integer polynomials $G$ of degree
at most $d$ and height $|G|_\infty\le B_1$ suppose
there are numbers $h(G)\ge0$ as follows.

\smallskip\noindent
\emph{Initial congruences.}
Take a nonempty finite list of triples
$(X_l,Y_l,N_l)$ of integers, $X_l\ne0$, $N_l\ge1$,
and functions $J_l:\Z\to\R_{\ge0}$ vanishing on
$N_l\Z$. Assume
\begin{equation}\label{eq:localinitial}
 \prod_l N_l<(B+1)^{d+1},\qquad
 h(G)\le\delta+\operatorname{avg}_l J_l(G^*(X_l,Y_l))
                \quad (|G|_\infty\le B).
\end{equation}

\smallskip\noindent
\emph{Local values.}
For each $p\in\mathcal T$ take integers $x_p\ne0$,
$y_{p,i}$ for $1\le i\le n$, and functions $I_{pij}$
satisfying \eqref{eq:gcdvalue} for $1\le i,j\le n$.
Suppress the subscript $p$ on $x,y$. Suppose
for some positive integers $k_p$ that
\begin{align}
 I_{pij}(p^{k_p})&\le\rho,\qquad
 I_{pii}(x^d)\ge1,\qquad
 I_{pij}\big((x(y_i-y_j))^d\big)\ge1\quad(i\ne j).
 \label{eq:localdist}
\end{align}

Require the following two estimates for each $G$
in the indicated larger height range.
\begin{align}
 I_{pij}\big(G^*(x,y_i)\big)&\le h(G)+\alpha
       \qquad(p\in\mathcal T,\ 1\le i,j\le n),
                                  \label{eq:localupper}\\
 h(G)&\le I_{p11}\big(G^*(x,y_1)\big)+\alpha
                                 \label{eq:localreverse}
\end{align}
where \eqref{eq:localreverse} need only hold
for $G$ a positive power of a nonconstant primitive
irreducible, and may fail at up to
$\lambda(\deg G/d)\#\mathcal T$ primes depending
on $G$.

Then there is an irreducible $f\in\Z[X]$ of
positive degree at most $d$ and $|f|_\infty\le B_1$
with at least $n$ distinct roots modulo every
$p\in\mathcal T$ except possibly primes dividing
one nonzero integer of absolute value at most
$\mathcal D$.
\end{theorem}

The initial list can use a different set of primes
from $\mathcal T$. There is no requirement that
its moduli be prime powers. Only the displayed inequalities link the initial
list and the local values. We require no algebraic
properties of the map $G\mapsto h(G)$.

\begin{proof}
Evaluate the $d$th homogenizations of all $(B+1)^{d+1}$
polynomials with coefficients in $\{0,\ldots,B\}$
on the initial list, reducing each value modulo
the corresponding $N_l$. Two different coefficient
vectors have the same tuple by \eqref{eq:localinitial}.
Their difference $F$ satisfies $0<|F|_\infty\le B$
and $h(F)\le\delta$.

\paragraph{One integer for all bad reductions.}
Factor $F=c\prod_l f_l^{e_l}$ into primitive
irreducibles of positive degree, distinct up to
sign, with $0\ne c\in\Z$. This uses the elementary
content lemma, since a product of two primitive
integer polynomials stays primitive by reduction
modulo each prime. Let $F_{\rm red}=\prod_l f_l$.
For a nonzero polynomial $T$ write
\[
         M(T)=|\operatorname{lc}(T)|
                          \prod_{T(z)=0}\max(1,|z|)
\]
with multiplicity. It is multiplicative, at least
one on integer polynomials, and
$M(F)\le\sqrt{d+1}\,B$. Indeed on a circle of radius
$r>1$ avoiding the roots the mean of
$\log|F(re^{it})|$ is
$\log|\operatorname{lc}(F)|+\sum_z\log\max(r,|z|)$,
by expanding $\log(1-w)$ after factoring out the
larger term in each difference. The exponential
of the mean is at most the root mean square by
concavity of the logarithm. Orthogonality bounds
this by $\sqrt{d+1}Br^d$ and we let $r\downarrow1$.
For any integral divisor $T$ the elementary
symmetric functions of its roots then give
$|T|_\infty\le2^d M(T)\le B_1$.

Take $D=\operatorname{lc}(F)\operatorname{disc}(F_{\rm red})$,
using discriminant one for a constant. It is nonzero.
For $r=\deg F_{\rm red}\ge1$ the discriminant is
bounded in absolute value by
$r^r M(F_{\rm red})^{2r-2}$. Indeed it is the squared
Vandermonde determinant times the leading coefficient
to the power $2r-2$. Bound the absolute determinant
by the product of row lengths, by successive
orthogonal projection. Each row for a root $z$ has
length at most $\sqrt r\max(1,|z|)^{r-1}$.
Thus $|D|\le\mathcal D$. At $p\nmid D$ every
leading coefficient is a unit, the reductions of
the $f_l$ have only simple roots and no two share a
root. This follows also by the discriminant
formula over the residue field. At most
$(\log\mathcal D)/P$ primes of $\mathcal T$
divide $D$, since each is at least $e^P$.

\paragraph{Choosing the factor.}
Write $G_l=f_l^{e_l}$. Since $\sum_l\deg G_l\le d$,
the failures of \eqref{eq:localreverse} for all
these $G_l$ cover at most $\lambda\#\mathcal T$
primes. By \eqref{eq:costs} choose $p\in\mathcal T$
outside these failures with $p\nmid D$.
Equations \eqref{eq:localupper} and \eqref{eq:localdist}
give
\[
 I_{p11}(F^*(x,y_1))+I_{p11}(p^{k_p})
          \le\delta+\alpha+\rho<1\le I_{p11}(x^d).
\]
By \eqref{eq:gcdvalue} the gcd of the two arguments
on the left cannot divide $x^d$. Hence with the
additive valuation $v_p(p)=1$, $v_p(0)=+\infty$,
we have $v_p(F^*(x,y_1))>d v_p(x)$, or equivalently
$v_p(F(y_1/x))>0$.

The fraction $y_1/x$ is $p$-integral. Otherwise
the leading term has strictly smaller valuation
than all other terms and has nonpositive valuation.
Thus exactly one $f_l$ vanishes modulo $p$ there,
and the other factors, including the content, are
units. This also excludes constant $F$. With
$G=G_l=f^e$ for this index we obtain
\[
          v_p(G^*(x,y_1))=v_p(F^*(x,y_1)).
\]
In particular $\gcd(F^*(x,y_1),p^{k_p})$
divides $G^*(x,y_1)$, so by \eqref{eq:gcdvalue}
and the reverse inequality at our chosen prime,
\[
 h(G)\le I_{p11}(G^*(x,y_1))+\alpha
                         \le\delta+2\alpha+\rho.
\]
Using the entire power $G$ here avoids dividing
the valuation by the multiplicity in the estimate
for $h$.

\paragraph{Transporting the chosen factor.}
For any $p\in\mathcal T$ with $p\nmid D$, now
using its own $x,y_i$, we have
\[
 I_{pij}\big(G^*(x,y_i)\big)+I_{pij}(p^{k_p})
             \le\delta+3\alpha+2\rho<1 .
\]
Take $j=i$. As above
$t_i=y_i/x$ is $p$-integral and $v_p(f(t_i))>0$.
For each $j\ne i$ the gcd of the two arguments
cannot divide $(x(y_i-y_j))^d$, so $y_i\ne y_j$
and
\[
           e\,v_p(f(t_i))>d\,v_p(y_i-y_j).
\]
Since $e\le d$ we have
$v_p(f(t_i))>v_p(y_i-y_j)\ge v_p(t_i-t_j)$.
The same holds with $i,j$ reversed.

If $t_i,t_j$ reduced to the same root, then
\[
                \frac{f(t_i)-f(t_j)}{t_i-t_j}
\]
would reduce to $f'(t_i)$ by the geometric sum
identity on each monomial. This is a unit by
simplicity, whereas the two strict inequalities
force positive valuation. Thus all the roots are
distinct. We have used neither invertibility of
$x$ modulo $p$ nor a lifting theorem for roots.
\end{proof}

\begin{corollary}\label{cor:localvalues}
Suppose that for $P\to\infty$ along a sequence,
$\mathcal T\subseteq A\cap W_P$ omits
$o(\#W_P)$ primes of $A\cap W_P$ and the hypotheses
of Theorem~\ref{thm:localvalues} hold with $n$ fixed,
$d\le P$ and $\log\log(3B)=o(P)$. Then $A$ has
$\mathrm R(n)$.
\end{corollary}
\begin{proof}
$\log B_1$ and $\log\mathcal D$ are at most
$\exp(o(P))$. Since $\#W_P\asymp e^P/P$ as in
Proposition~\ref{prop:roots}, the omitted divisors
of $D$ exclude a further $o(\#W_P)$ primes.
For each fixed $\kappa$ take a sufficiently late
index for both the count and the height bound.
\end{proof}

\paragraph{A converse with ordinary residue classes.}
There is a simpler equivalent formulation of
$\mathrm R(n)$ if we use ordinary residues and allow
the height to increase within the permitted range.
It is an incidence condition involving all short
polynomials, with no irreducibility condition and
no specified polynomial required to vanish.

\begin{theorem}\label{thm:incidence}
Suppose $A$ has positive lower proportion in $W_P$
as $P\to\infty$. Then $\mathrm R(n)$ is equivalent to
the following assertion. For a sequence $P\to\infty$
there exist integers $1\le d\le P$ and $B$ with
\[
                 \log B\ge 10P,\qquad\log\log B=o(P),
\]
and sets $\mathcal T\subseteq A\cap W_P$ missing
$o(\#W_P)$ members of $A\cap W_P$, with $n$ distinct
residues $z_{p,i}\in\mathbb F_p$ at each $p\in\mathcal T$,
such that the following implication holds for every
nonzero integer polynomial $G$ of degree at most
$d$ with $|G|_\infty\le B_1$.
\begin{equation}\label{eq:incidence}
    \sum_{\substack{p\in\mathcal T\\G(z_{p,1})=0\bmod p}}
         \log p>(d+1/3)\log B
       \quad\Longrightarrow\quad
        G(z_{p,i})=0\bmod p\quad
        (p\in\mathcal T,\ 1\le i\le n).
\end{equation}
One may also allow any choice of distinguished
value at each prime in the premise, or just one
fixed choice. Even allowing $o(\#W_P)$ exceptional
primes in the conclusion, uniformly in $G$,
gives an equivalent condition.
\end{theorem}

\begin{proof}
First take the weakest form with fixed distinguished
residues and allowed exceptions. Choose a subset of
$\mathcal T$ by adding primes until their logarithms
first exceed $(d+1/3)\log B$ in sum. This is possible
since the available sum is $\gg e^P$ and the target
is at most $\exp(o(P))$. The sum is less than
$(d+1)\log B$ since each increment is at most $P+1/2$.
Pigeonholing as in \eqref{eq:localinitial}, with
these primes as moduli and the distinguished residues
as ordinary evaluation points, gives a nonzero $F$
of degree at most $d$, height at most $B$, vanishing
at those points. By \eqref{eq:incidence} it vanishes
on all the residues at all but $o(\#W_P)$ primes of
$\mathcal T$.

Primes dividing the content of $F$ have total
logarithm at most $\log B$. Hence the remaining
primes where the first value is a root have
total logarithm $\gg e^P$. At each of them some
nonconstant irreducible factor of $F$ has this
root. There are at most $d$ such factors, and
each has height at most $B_1$ as in the proof of
Theorem~\ref{thm:localvalues}. One factor therefore
meets the premise of \eqref{eq:incidence}, since
$e^P/d$ dominates $(d+1/3)\log B$. Its conclusion
gives $\mathrm R(n)$ as in Corollary~\ref{cor:localvalues}.

Conversely take $\kappa\to\infty$ in $\mathrm R(n)$,
with the corresponding $P$ and $f$, and set $d=\deg f$.
Put $\mathcal T$ equal to the primes of $A\cap W_P$
with at least $n$ roots, choosing any $n$ of them.
The irreducible $f$ is primitive. Choose an integer
$B$ so large that
\[
 \begin{split}
   \log B&\ge10P,\\
   d\log |f|_\infty+
   d\log(2^d\sqrt{d+1})+\log((2d)!)
                           &\le\tfrac13\log B.
 \end{split}
\]
Taking the least such $B$ gives $\log\log B=o(P)$,
since $\log |f|_\infty\le e^{P/\kappa}$ and $d\le P$.
If $f\nmid G$, their resultant is nonzero by
irreducibility and primitivity. In detail the matrix
of $(U,V)\mapsto Uf+VG$ on pairs of polynomials
with $\deg U<\deg G$, $\deg V<d$ and target of
degree below $d+\deg G$ is invertible over $\Q$,
since a kernel vector would have $f\mid V$.
Its determinant is divisible by each prime admitting
a common residue root, since evaluation at that root
annihilates its image modulo $p$. Expansion bounds the
absolute determinant by
$(2d)!\, |f|_\infty^{\deg G}B_1^d$.
This excludes the premise of \eqref{eq:incidence},
even counting primes where \emph{any} value is a
root. If $f\mid G$ the conclusion holds everywhere.
This proves the strongest form.
\end{proof}

The coefficient $d$ in the threshold is significant.
For the residues constructed from a given irreducible
$f$ in the converse, increase $\log B$ if necessary
so that $P=o(\log B)$, still with $\log\log B=o(P)$.
Fix $0<\epsilon<1$. Stop choosing primes as
soon as the sum of logarithms exceeds
$(d-\epsilon)\log B$. It is then below $d\log B$.
With just $d$ coefficients, pigeonholing gives a
nonzero polynomial of degree at most $d-1$ and height
at most $B$ having all these distinguished roots.
It cannot vanish even at the first value throughout
most of $\mathcal T$, by the nonzero resultant bound
above. Thus one cannot in general reduce the threshold
to $(d-\epsilon)\log B$ for these same residues and degree.
On the other hand any fixed $d+\epsilon$ in place of
$d+1/3$ works in the equivalence if one requires
$P=o(\log B)$, by the same proof.

\begin{corollary}\label{cor:localiff}
At positive lower interval proportion, the
hypotheses of Corollary~\ref{cor:localvalues} for
some data are equivalent to $\mathrm R(n)$.
One may require $\alpha=\rho=\delta=0$,
$\lambda=1/2$, and a single initial triple.
\end{corollary}
\begin{proof}
For necessity take the exact version of
\eqref{eq:incidence} and the subset of primes
chosen at the start of its proof. Let $N$
be their product and choose $Y$ reducing to their
distinguished residues by the Chinese remainder
theorem. Use the single triple $(1,Y,N)$ and
$J(a)=\mathbf1_{N\nmid a}$. Define $h(G)$ to be
zero if all residues are roots on all of $\mathcal T$,
and one otherwise. Then \eqref{eq:localinitial}
holds because $N\mid G(Y)$ implies the premise of
\eqref{eq:incidence}. Use $x_p=1$, any integer
lifts of the residues, $k_p=1$, and
$I_{pij}(a)=\mathbf1_{p\nmid a}$. The gcd rule,
separation and upper estimate follow immediately.
If $h(G)=1$, by contraposition the number of
possible reverse failures is at most
$(d+1/3)(\log B)/P=o(\#\mathcal T/d)$, sufficient
even in degree one. The size condition follows
from $\log\mathcal D\le\exp(o(P))$. Sufficiency
is Corollary~\ref{cor:localvalues}.
\end{proof}

In the forward construction the local data need
only be supplied once $F$ is chosen using the
initial list and $h$. In fact the proof of
Theorem~\ref{thm:localvalues} uses
\eqref{eq:localupper} only for $F$ and its full
irreducible powers, and \eqref{eq:localreverse}
only for those powers.

The local upper bound
\eqref{eq:localupper} has to hold for the polynomial
chosen \emph{after} the initial congruences are given.
Neither the density of trace two nor the individual
bounds on Hecke traces furnish such values here.

\subsection{Recovering a quotient from overlapping prime intervals}
\label{ssec:overlap}
\sectionopening{In this subsection, we compare consecutive polynomials satisfying \eqref{eq:smallroot}. Theorem~\ref{thm:overlap} gives a criterion for a match under the fixed compact group assumptions.}

A single set of primes can suffice for the passage from a
compact parameter to a Galois representation. We give two
precise versions of this statement. One assumes an upper
bound for a joint average over a moving polynomial. The
other uses only ordinary number fields for the uniform
estimates, by imposing quantitative overlap
between polynomials. The argument applies to any fixed
base field $F$.

Assume Hypothesis~\ref{hyp:lg} and that $\rho(K)$ is finite,
as follows for example from Hypothesis~\ref{hyp:alg}.
Write $N=\ker\rho$ and $m=[K:N]$. Assume there is a
continuous surjective homomorphism $p:K\to G_F$ carrying
each good Frobenius element $F_v$ to a lift of arithmetic Frobenius.
We allow arbitrary kernel. Write
\[
                 A=\{v:b_v=2\}=\{v:F_v\in N\}
\]
among the good primes, using unitarity.
The desired factorization through $p$ is equivalent to
$\ker p\subseteq N$. Once it holds, \textup{(L1)} supplies
both local coefficients for the descended representation.
By \textup{(L2)} and Lemma~\ref{lem:means} its trace has
squared norm one, as in Proposition~\ref{prop:gap}, hence
it is an irreducible match. Conversely, with
these data a match $r$ forces the factorization. Apply
\textup{(L2)} to $|\tr\rho-\tr(r\circ p)|^2$. Its integral
is zero by the match, so the traces agree everywhere since
each nonempty open set has positive Haar measure. Thus
$\ker p\subseteq N$ by the trace-two criterion.

For a polynomial $f\in\OO_F[x]$ irreducible over $F$,
let $T_f$ be the permutation character of $G_F$ on its
roots and $r_f(v)$ the number of distinct roots in the
residue field. Take the latter to be zero if the entire
polynomial reduces to zero.

Away from primes dividing the leading coefficient and
discriminant, $r_f(v)=T_f(\Frob_v)$. In fact the roots
are integral locally and reduce to distinct roots.
Inertia must then fix all of them, and the Frobenius
permutation fixes exactly those reducing into the
ground residue field.

\begin{proposition}\label{prop:jointroot}
Suppose for sets $I_j$ of good primes escaping to infinity
and irreducible polynomials $f_j$ of positive degree we have
\begin{align*}
 \frac1{\# I_j}\sum_{v\in I_j\cap A}r_{f_j}(v)
     &\le\int_N T_{f_j}(p(k))\,d\mu(k)+o(1),\\
 \limsup_j\frac1{\# I_j}\sum_{v\in I_j\cap A}r_{f_j}(v)
     &>1/2 .
\end{align*}
Then $\pi$ has a match. For the second condition it suffices
that $\#(I_j\cap A)/\# I_j\to1/m$ and that, for a fixed $c>0$,
$\#\{v\in I_j\cap A:r_{f_j}(v)\ge m\}\ge(1/2+c)\,\#(I_j\cap A)$
along a subsequence.
\end{proposition}
\begin{proof}
The integral is the number of $p(N)$-orbits on the roots
divided by $m$. Indeed Haar measure on $N$ normalized to
mass one pushes to the uniform measure on the finite
permutation image of $p(N)$. In the average fixed-point
count each orbit of size $d$ contributes $d\cdot(1/d)$.
The number of orbits is at most $[G_F:p(N)]$ by
transitivity, using coset representatives on one chosen
root. But
\[
      [G_F:p(N)]=[K:N\ker p]=m/|\rho(\ker p)|.
\]
The upper and lower estimates force this last denominator
to be one. The sufficient condition follows by counting
only the indicated primes.
\end{proof}

For fixed $f_j=f$ the first inequality follows on the full
family of primes in the Dirichlet mean version from
\textup{(L2)}. There is no such uniform estimate in that
hypothesis. The next criterion avoids it.

Let $P_j=j/4$ and let $I_j$ consist of the good primes with
$P_j\le\log q_v<P_{j+1}$. Thus $I_j\cup I_{j+1}$ has
logarithmic width $1/2$. For $f=\sum_ic_ix^i$ put
$H(f)=\max\big(2,\max_{i,\sigma}|\sigma(c_i)|\big)$, over the
embeddings $\sigma:F\to\C$.

\begin{theorem}\label{thm:overlap}
Keep the compact group, projection and finiteness assumptions
of this subsection. Then $\pi$ has a match if and only if
there are polynomials $f_j\in\OO_F[x]$ irreducible over $F$
of degrees $d_j\ge1$ for all large $j$, satisfying
\begin{equation}\label{eq:smallroot}
 d_j\le(\log P_j)^{1/3},\qquad
 \log H(f_j)\le(\log P_j)^{1/2}
\end{equation}
and the following overlap criterion. Put $D_j=\max(d_j,d_{j+1})$.
For numbers $\epsilon_j\ge0$ tending to zero with
$\limsup D_j\epsilon_j<1/(2m)$, require
\begin{equation}\label{eq:jointcover}
 \frac{\#\{v\in I_{j+1}\cap A:
               r_{f_j}(v)\ge m,\ r_{f_{j+1}}(v)\ge m\}}
      {\# I_{j+1}}\ \ge\ \frac1m-\epsilon_j.
\end{equation}

Assuming the Riemann hypothesis for Dedekind zeta functions
one can replace \eqref{eq:smallroot} by
\begin{equation}\label{eq:largeroot}
         d_j\le P_j,\qquad \log H(f_j)\le e^{P_j/9}.
\end{equation}
In either version, for any sequence satisfying the condition,
all sufficiently late polynomials have degree $m$ and
their splitting fields are the same Galois extension of
degree $m$ over $F$. This common field cuts out a match.
\end{theorem}

The criterion follows, for example, if on each of the two
halves of its interval $f_j$ has at least $m$ roots on
$A$ apart from $o(1/j)$ of the primes of that half,
and $A$ has proportion at least $1/m-o(1/j)$ there.
Under \eqref{eq:smallroot} the errors can instead be
$o((\log j)^{-1/3})$. These implications follow by taking
the union of the two error sets on the common half.
Both conditions go beyond $\mathrm R(m)$ for rational
primes, which allows arbitrarily sparse intervals.

\begin{proof}
First suppose there is a match. The factorization above
makes $p(N)$ an open normal subgroup of $G_F$ of index
$m$ and $A$ agrees outside finitely many places with its
set of completely split primes. Take every $f_j$ to be
the minimal polynomial of a fixed integral primitive
element of the fixed field. For existence, an element
with trivial stabilizer can be chosen outside the finite
union of the proper fixed subspaces and scaled by an
integer. At a split good prime with distinct reduction
there are $m$ roots. The fixed-field prime estimate of
\cite[Theorem 1.1]{TZ} gives \eqref{eq:jointcover} with
$\epsilon_j\to0$ since the intervals have fixed
logarithmic length. As in Lemma~\ref{lem:primesieve} one
can count primes of $\Q$ using a fixed quadratic extension.

Conversely we first justify a uniform moment comparison.
Write $P=P_j$, $D=D_j$, $I=I_{j+1}$ and use the two
polynomials at $j,j+1$, of maximum height $H$. For each
$f,g$ from these two, including repetition, we claim
\begin{equation}\label{eq:rootmoments}
 \begin{aligned}
  \mathbb E_I r_f&=1+O(P^{-4}),\\
  \mathbb E_I r_f r_g
       &=\langle T_f,T_g\rangle_{G_F}+O(P^{-4}),
 \end{aligned}
\end{equation}
where the average on $I$ is uniform and the inner product
may be taken on any common finite quotient through which
the two permutation actions factor.

The single root set is transitive. The set of ordered
pairs is a union of at most $D^2$ orbits. Each orbit
corresponds to a field $M$ generated over $F$ by one
or two chosen roots. Its size is $[M:F]$, and it is
identified with the embeddings of $M$ over $F$. The
average number of points fixed by a group element equals
the number of orbits, as in Proposition~\ref{prop:jointroot}.
At good reduction the fixed points on this orbit count
the primes of relative residue degree one in $M$ over
$v$.

Indeed in a common Galois closure the decomposition
group of a prime over $v$ is cyclic generated by Frobenius.
Its orbits on the cosets of the subgroup fixing $M$ are
the primes over $v$, with orbit lengths the residue
degrees by the decomposition group formula.
Use \cite[Ch.~8, pp.~139--141]{ANT} as in the proof of
Theorem~\ref{thm:cyclic}. The primes of higher relative
degree contributing to the prime count in $M$ have norm
downstairs $\le e^{P/2+1/4}$, so there are
$O([M:\Q]e^{P/2+1/4})$ of them.

Here are uniform bounds for the fields involved. Write
$a$ for the leading coefficient of $f$. If $\beta$ is
a root, $a\beta$ is integral by rescaling the polynomial,
and every conjugate has absolute value $\le 2H$ by the
elementary root bound. Indeed for a root of modulus
greater than one the leading term is bounded by
$H\sum_{i<\deg f}|\beta|^i$ in the given embedding,
giving $|a\beta|\le |a|+H$. The same holds for $g$.
With $u=[M:\Q]\le[F:\Q]D^2$, the absolute discriminant
therefore satisfies
\begin{equation}\label{eq:tupledisc}
                  \log d_M \ll_F u(\log(2u)+D\log H).
\end{equation}
A rational basis of integral elements is obtained by
choosing independent products of a fixed integral
basis of $F$ with powers of the rescaled roots of
exponents less than $D$. These span by reduction modulo
the monic equations. The square of the embedding
determinant is the discriminant of this basis, hence
a nonzero integral multiple of the field discriminant.
Its absolute value is at most
$(u!\,C_F^u(2H)^{2Du})^2$ by expansion, with a fixed
constant $C_F$, proving \eqref{eq:tupledisc}.

The product of the two leading coefficients and
discriminants has absolute norm with logarithm
$O_F(D\log(2DH))$. For each discriminant this follows by
bounding the resultant with the derivative by expansion
of its Sylvester determinant of size $2\deg f-1$, and
dividing by the leading coefficient whose nonzero integral
norm is at least one. Thus omitting the bad reductions
and the fixed exceptional places changes any average here
by $O(P^{-10})$, even allowing the weight $D^2$. Indeed
the number omitted is $O_F(1+D\log(2DH))$ whereas
$\# I\asymp_F e^P/P$ by the fixed-field prime estimate.

In the small range \eqref{eq:smallroot} we have
$u\ll_F(\log P)^{2/3}$ and
$u^{-1}\log d_M\ll_F(\log P)^{5/6}$.
Apply \cite[(1.4), Theorem 1.1, pp.~1--2]{TZ} to $M/M$
for $M\ne\Q$. For an exceptional real zero $\beta$ the
lower bound for $1-\beta$ has reciprocal at most a
constant times
$u^u\log d_M+d_M^{1/u}=P^{o(1)}$.
At both endpoints $x$ of the norm interval, $\log x=P+O(1)$,
so the exceptional term is $o(xP^{-30})$. The size condition
on $x$ is satisfied since $\log(d_Mu^u)$ is bounded by a
fixed power of $\log P$. The two exponential errors have
the same saving since their exponents in absolute value are
at least a constant times
$\min(P/\log(d_Mu^u),\sqrt{P/u})$. This proves
$\pi_M(x)=\mathrm{Li}(x)+O_F(xP^{-30})$ uniformly, again
using a fixed quadratic extension if $M=\Q$.

Under \eqref{eq:largeroot} we have $u\ll_F P^2$ and
$\log d_M\ll_F P^3 e^{P/9}$. Theorem~1.1 of
\cite[pp.~3--4 of the linked version]{LO} for $M/M$ gives
the same error under the stated Riemann hypothesis,
since $x^{1/2}\log(d_M x^u)+\log d_M\ll_F xP^{-30}$.
In both ranges we can sum the prime estimates over
$\le D^2$ orbits, omit higher relative degrees as above,
and normalize by the same estimate for $F$. This proves
\eqref{eq:rootmoments} since the difference of the
logarithmic integrals is $\asymp e^P/P$. Endpoint primes
affect these estimates by at most the absolute degree
per field at either endpoint.

Write $f=f_j$, $g=f_{j+1}$. Since the root counts are
nonnegative and at most $D$, we obtain
\[
 \begin{aligned}
 \|T_f-T_g\|_2^2
   &=\mathbb E_I (r_f-r_g)^2+O(P^{-4})\\
   &\le D\big(\mathbb E_I(r_f+r_g)-2\mathbb E_I\min(r_f,r_g)\big)
                                  +O(P^{-4})\\
   &\le 2mD\epsilon_j+O(D P^{-4})
 \end{aligned}
\]
by \eqref{eq:jointcover}. The left side is a nonnegative
integer, since all three character inner products count
orbits. The strict bound on the limit superior makes this
integer zero for all sufficiently large $j$.

All late permutation characters on $G_F$ are therefore
one and the same character $T$. Their degrees are equal to
$T(1)$, and their kernels are $\{T=T(1)\}$, so the
splitting fields are equal, say to $M_0$. On the intervals
$I_{j+1}$ the proportion of primes where
$T(\Frob_v)\ge m$ and $v\in A$ is at least $1/m-o(1)$ by
\eqref{eq:jointcover}, discarding bad reductions as above.
By ordinary Chebotarev in the fixed field $M_0$ the
proportion of group elements where $T\ge m$ is at least
$1/m$. But the mean is one. Thus the character takes
only $0,m$, with $T(1)=m$ since the identity has maximal
value. The action is free after passage to the faithful
quotient, and transitive, so $[M_0:F]=m$.

Consequently the set of completely split primes of $M_0/F$
outside $A$ has proportion $o(1)$ in successive intervals.
It has Dirichlet density zero. Indeed the weights
$q_v^{-\sigma}$ for $1<\sigma\le2$ are comparable by a
fixed factor within each interval, so the tail contributes
an arbitrarily small fraction and the finite beginning
does not affect the mean. By \textup{(L2)} the open set
$p^{-1}(G_{M_0})\setminus N$ has measure zero, applying
that condition to its continuous class indicator. It
is therefore empty. The subgroups $p^{-1}(G_{M_0})$ and
$N$ have equal index $m$, hence coincide. This proves
the asserted factorization with exactly this fixed field.
\end{proof}

\subsection{The subfields that persist when the degrees grow}
\label{ssec:persistfields}
\sectionopening{In this subsection, we allow the degrees to grow and the errors $\epsilon_j$ in \eqref{eq:jointcover} to tend to zero without a prescribed rate. Theorem~\ref{thm:smallfields} separates the unconditional size range from the one requiring a hypothesis on zeta functions.}

We now remove the factor $D_j$ from the accuracy
requirement in Theorem~\ref{thm:overlap}. The polynomial
degrees need no longer stabilize. There is still an
exact conclusion for their subfields of bounded degree.

Retain the compact group, projection $p$, finite image,
$N$, $m$, $A$ and intervals of Subsection~\ref{ssec:overlap}.
Put
\[
     H_0=p(N),\qquad L=\overline F^{\,H_0},\qquad
     q=[L:F]=m/|\rho(\ker p)|.
\]
Thus $L/F$ is Galois. For each $j$ let $K_j=F(\alpha_j)$
where $\alpha_j$ is any root of the irreducible polynomial
$f_j\in\OO_F[x]$ in that criterion. All fields are taken in a
fixed algebraic closure.

\begin{theorem}\label{thm:smallfields}
Assume \eqref{eq:jointcover} with merely $\epsilon_j\to0$.
For some positive constants $a,b$ assume either
\begin{align}
 d_j&\le(\log P_j)^a,\qquad
 \log H(f_j)\le(\log P_j)^b,\qquad \max(a,b)<1,
                   \label{eq:fieldsmall}\\
 \intertext{or, assuming the Riemann hypothesis for Dedekind
 zeta functions,}
 d_j&\le e^{aP_j},\qquad
 \log H(f_j)\le e^{bP_j},\qquad a+b<1/2.
                   \label{eq:fieldlarge}
\end{align}
For every fixed $B\ge1$, all sufficiently large $j$
have the following properties.
\begin{enumerate}
\item $L\subseteq K_j$. Every intermediate field
$F\subseteq E\subseteq K_j$ with $[E:F]\le B$ is
contained in $L$.
\item The irreducible constituents of degree at most
$B$ in the permutation character $T_{f_j}$ of $G_F$,
with multiplicities, are exactly those of degree at
most $B$ in the inflated regular character of
$\Gal(L/F)$.
\end{enumerate}
In particular a match exists if and only if for infinitely
many indices $j$, $K_j$ contains an intermediate field of degree
in $(m/2,m]$ over $F$. One need not specify that field
or assume it Galois. Equivalently, if $a_j(\chi)$ denotes
the multiplicity in $T_{f_j}$, then
\[
          \sum_{\chi(1)\le\sqrt m} a_j(\chi)^2=q
                    \qquad\text{for all large }j ,
\]
and a match is equivalent to values above $m/2$
infinitely often.
\end{theorem}

\begin{proof}
Here and below the sums run over irreducible characters
of finite quotients, identified after inflation to $G_F$.
The last criterion is a finite calculation on each splitting
group. The equivalences follow from the two assertions
since $q$ divides $m$, the dimensions squared of the
irreducibles of a group of order $q$ sum to $q$, and
$q=m$ is precisely the factorization established in
Subsection~\ref{ssec:overlap}.

\paragraph{Integral spanning elements.}
We need a sharper bound for the heights of spanning
elements when the degree is large. For
$f(X)=c_d X^d+\cdots+c_0$ with root $\alpha$ take
\[
      1,\qquad b_i=c_d\alpha^i+\cdots+c_{d-i+1}\alpha
                         \qquad(1\le i<d).
\]
These elements form a basis over $F$ by triangularity.
They are integral. At a finite place of $F(\alpha)$
where $|\alpha|\le1$ this follows directly. At any
other finite place divide the equation $f(\alpha)=0$
by $\alpha^{d-i}$ to express $b_i$ as the negative
of a polynomial in $\alpha^{-1}$ with integral
coefficients. The same alternatives at every embedding
bound each ordinary absolute value by $(d+1)H(f)$.
Degree one requires only the element $1$.

For an index $j$ write $P=P_j$ and put
\[
       (D,Y)=
       \begin{cases}
         ((\log P)^a,(\log P)^b)&\text{in \eqref{eq:fieldsmall}},\\
         (e^{aP},e^{bP})&\text{in \eqref{eq:fieldlarge}}.
       \end{cases}
\]
All indices $i\le j+1$ have $d_i\ll D$ and
$\log(2d_i H(f_i))\ll Y$ with a fixed constant, by
monotonicity and $P_{j+1}=P+1/4$. Any subfield over
$F$ of a compositum of a bounded number of the $K_i$
or their conjugates has an $F$-basis of integral elements
all of whose conjugates are bounded by $\exp(O(Y))$.
Indeed products of basis elements span the compositum,
of degree $D^{O(1)}$ up to a constant. Their traces to
the subfield span it, since trace is surjective in
characteristic zero. The degree factor in these traces
has logarithm $O(\log(2D))=O(Y)$. Adjoining finitely
many fixed fields does not change the bound. Nor does
taking the normal closure of a subfield of bounded
degree over $F$, since this requires only a bounded
number of conjugates. Constants may depend on the
fixed fields and all the fixed bounds in this argument.

Consequently for any such field $M$ of absolute degree
$u\ll D$ the determinant argument of \eqref{eq:tupledisc}
gives
\begin{equation}\label{eq:smallsubdisc}
                     \log d_M\ll uY .
\end{equation}
Indeed multiply the $F$-basis by a fixed integral
basis of $F$ and bound the square of the absolute
embedding determinant by $(u!\exp(O(uY)))^2$.
The resulting integral lattice need not be the full
ring of integers.

\paragraph{Uniform counts for bounded extensions.}
For $i=j,j+1$ write $r_i=r_{f_i}$. Let $M/F$ be Galois
of bounded degree, of the above kind at index $j$.
Write $R_M(v)=[M:F]$ on primes split completely in
$M$ and zero otherwise. Uniformly we have
\begin{equation}\label{eq:submoments}
 \begin{aligned}
     \mathbb E_{I_{j+1}} r_i&=1+o(1),\\
     \mathbb E_{I_{j+1}} r_i R_M
                        &=[K_i\cap M:F]+o(1).
 \end{aligned}
\end{equation}
Also, for any intermediate field $F\subseteq E\subseteq K_i$
the mean number of degree-one primes above $v$ in $E$
is at most $1+o(1)$, where one can count only
unramified $v$. All estimates hold for weighted averages
with weights $q_v^{-\sigma}$, uniformly for $1<\sigma\le2$.

Here is the verification. Use the action on the roots
and its product with the regular action for $M$. The latter
has $[K_i\cap M:F]$ orbits, by restricting the regular
action to $G_{K_i}$ whose image has that index. Orbit
fields are conjugates of $K_iM$ and have absolute degree
$O(D)$. Apply the same prime ideal estimates as in
\eqref{eq:rootmoments} to these fields, to $K_i$ and
to $E$. In the small range \eqref{eq:smallsubdisc} gives
\[
     u^u\log d_M+d_M^{1/u}=P^{o(1)}
\]
for each field in question, with its own $u,d_M$.
Thus \cite[(1.4), Theorem 1.1]{TZ} gives errors
$O(xP^{-20})$ at every intermediate endpoint $x$
in the interval. In the large range
$u\log x+\log d_M\ll D(P+Y)$ and $a+b<1/2$,
so \cite[Theorem 1.1]{LO} under the stated hypothesis
gives the same saving. The number of orbits is bounded.
Higher relative degrees contribute $O_F(D e^{P/2})$.
The number of bad primes from leading coefficients,
discriminants and the fixed exceptional places is
$O(DY)$ by the resultant estimate in the proof of
\eqref{eq:rootmoments} and \eqref{eq:smallsubdisc}.
Omission contributes $O(D^2Y)$ even with the weights of
the characters, negligible since $2a+b<1$ in the
large range. Thus the same estimates hold for partial
sums inside the interval with error $O(e^P P^{-10})$
before normalizing. Partial summation against
$x^{-\sigma}$ multiplies that error by $O(e^{-P\sigma})$
and the full weighted prime count is comparable to
$e^{P(1-\sigma)}/P$. This proves the weighted assertions.

\paragraph{Comparing successive fields.}
For any $M$ as above, \eqref{eq:jointcover} yields
\[
 \mathbb E_{I_{j+1}}|r_j-r_{j+1}|
 \le \mathbb E_{I_{j+1}}(r_j+r_{j+1})
             -2m(1/m-\epsilon_j)=o(1).
\]
Multiplication by the bounded $R_M$ and integrality in
\eqref{eq:submoments} therefore give
\begin{equation}\label{eq:equalfields}
          [K_j\cap M:F]=[K_{j+1}\cap M:F]
\end{equation}
for all sufficiently large $j$, uniformly over these
$M$. In particular a field $M$ allowed at $j$ remains
allowed at every later index with the same bounds.
Thus for large $j$ the left side is unchanged when
$j$ is replaced by \emph{any} $k\ge j$.

For each fixed Galois $M$ containing $L$ we determine
this eventual integer. Set $r(v)=r_j(v)$ on $I_{j+1}$,
ignoring the finite initial segment. The first mean in
\eqref{eq:submoments}, with weights, gives
$\mathcal M_F(r)=1$. Indeed the errors are uniformly
small on the tail, and any finite beginning contributes
zero to this limiting mean. On each interval
\[
   \mathbb E_{I_{j+1}}(r-m\mathbf1_A)_+
       \le \mathbb E_{I_{j+1}}r-m(1/m-\epsilon_j)=o(1)
\]
by the same overlap. This passes to the Dirichlet mean
by comparability of the weights within the interval.
Since $\mathcal M_F(m\mathbf1_A)=1$ by \textup{(L2)},
the mean of $|r-m\mathbf1_A|$ is zero. Apply the second
weighted formula in \eqref{eq:submoments} and then
\textup{(L2)} to obtain
\[
 \lim_{k\to\infty}[K_k\cap M:F]
    =\mathcal M_F(rR_M)
    =m\int_N R_M(p(x))\,d\mu(x)=q .
\]
Here $R_M$ inside the integral denotes the regular
character of $\Gal(M/F)$. Normalized Haar measure on
$N$ maps to uniform measure on $\Gal(M/L)$, giving
the last equality. No estimate uniform in $M$ for
\textup{(L2)} has been used.

First take $M=L$ to obtain $L\subseteq K_j$ for
all large $j$. Next take any $E$ of degree at most $B$
inside such a $K_j$. The compositum $M$ of $L$ and
the normal closure of $E/F$ has degree at most $m\lfloor B\rfloor!$
and satisfies the uniform height requirements from
index $j$ onward. By \eqref{eq:equalfields} we have
$[K_j\cap M:F]=q$ as soon as $j$ exceeds the uniform
threshold. Indeed for this particular $M$ the fixed-field
limit just computed applies as $k$ tends to infinity.
Thus $K_j\cap M=L$ and $E\subseteq L$, proving (1).

\paragraph{Representations of bounded degree.}
We use the following elementary compactness observation.
Every finite subgroup $\Gamma$ of $\mathrm U(d)$ has
a normal abelian subgroup $C$ of index bounded in terms
of $d$ alone. Take $C$ generated by elements within
operator norm distance $1/3$ of one. It is normal by
unitary invariance and the index is bounded by a fixed
finite covering of $\mathrm U(d)$ by balls of radius
$1/7$, since two elements of one ball are in the same
coset. For two generators $x,y$ put $z_0=y$ and
$z_{i+1}=[x,z_i]=xz_ix^{-1}z_i^{-1}$. Then
\[
         \|z_{i+1}-1\|\le2\|x-1\|\|z_i-1\|
\]
by expanding $xz_i-z_ix$. Thus eventually $z_i=1$
by finiteness. If $z_{i+1}$ commutes with $x$, then
$z_ixz_i^{-1}$ commutes with $x$ as well. For any
eigenspace projection $P$ of $x$, the two projections
$P,z_iPz_i^{-1}$ commute and differ in norm by at most
$2\|z_i-1\|<1$. Simultaneous diagonalization makes
them equal. Thus $z_i$ commutes with $x$, and descent
to $i=0$ proves the observation.

Let an irreducible constituent of degree $d\le B$ of
$T_{f_j}$ have unitary realization $\tau$ with image
$\Gamma$ (average an inner product over the finite
quotient). The image $H=\tau(G_{K_j})$ fixes a nonzero
vector $v_0$, by mapping the permutation module onto
the constituent and using the basis vector of the root.
Choose $d$ translates of $v_0$ spanning the representation
by irreducibility. The intersection of the corresponding
$d$ conjugates of $G_{K_j}$ acts trivially. In particular
the field of $\ker\tau$ lies in a compositum of at
most $B$ conjugates of $K_j$.

Choose $C$ as above and let $M$ correspond to
$\tau^{-1}(C)$, of index $s=[\Gamma:C]\le J_B$ for
a fixed $J_B$. Let $E$ correspond to $\tau^{-1}(H)$,
so $E\subseteq K_j$. Put $w=[C:C\cap H]$. Every
$C$-orbit on $\Gamma/H$ has size $w$ by normality.
If an element of $C$ fixes a point it fixes that whole
orbit by commutativity. Among the primes split in $M$
and with $r_j(v)>0$, Frobenius in $\Gamma$ fixes at
least one such point, by the equivariant map from
the root set. Thus at least $w$ degree-one primes
occur in $E$ there, away from bad reductions and
ramification. The latter can be omitted with error $o(1)$
in our first moments. In fact the fields lie inside
the splitting field of $f_j$ and at good reduction
inertia fixes all the roots.

By \eqref{eq:submoments} and the positive-part bound,
\[
 \frac1s\le \frac{[K_j\cap M:F]}s
     =\mathbb E_{I_{j+1}}(r_j\mathbf1_{\mathrm{split}\ M})+o(1)
     \le \frac{m}{w}(1+o(1))+o(1).
\]
We used the mean upper bound for the number of
degree-one primes in $E$. All errors are uniform.
Consequently $w\le2mJ_B$ for large $j$, whence
$[E:F]=[\Gamma:H]\le2mJ_B^2$.
Part (1) applied with this larger fixed bound implies
$E\subseteq L$. Hence $G_L$ fixes $v_0$. By normality
it fixes all translates of $v_0$, so $\tau$ factors
through $\Gal(L/F)$. Finally the $G_L$-invariant
part of the whole permutation module is the permutation
module on the $G_L$-orbits of roots. Since
$G_{K_j}\subseteq G_L$, this action is regular for
$\Gal(L/F)$. This proves (2).
\end{proof}

\paragraph{Why the root fields can still grow.}
If a match exists then $[L:F]=m$. Fix a rational
prime $\ell$ unramified in $L$ and take primes
$p\to\infty$ different from $\ell$. The field
$K=L(\ell^{1/p})$ has degree $mp$ over $F$, by
Eisenstein at a prime over $\ell$. Indeed the polynomial
$X^p-\ell$ reduces to $X^p$ there and the constant
term has valuation one, ruling out a factorization
into monic integral factors. At primes $v$ splitting
in $L$ with $q_v\not\equiv1\bmod p$ and residue
characteristic different from $\ell,p$, the equation
$X^p=\ell$ has a solution in the residue field by
invertibility of the power map. Thus there are at
least $m$ degree-one primes of $K$ above $v$, one
over each prime of $L$ there, by the distinct reduction
of $X^p-\ell$. A fixed integral primitive polynomial
for $K/F$ therefore has at least $m$ roots at these
primes away from finitely many exceptions.

The primes with $q_v\equiv1\bmod p$ split in
$F(\zeta_p)$ away from $p$, by the Frobenius action
on the roots of unity. Their density is
$1/[F(\zeta_p):F]\le [F:\Q]/(p-1)$ by Chebotarev
and the cyclotomic degree calculation in
Lemma~\ref{lem:oneblock}. Choose successively larger
$p$ and introduce each fixed polynomial only at a
sufficiently large index that \eqref{eq:fieldsmall}
holds and the upper bound on the excluded proportion
in each subsequent interval is at most
$2[F:\Q]/(p-1)$. Finitely many exceptional primes
may be passed before each change. The required
interval estimates hold by \cite[Theorem 1.1]{TZ}
for each fixed field. On switching polynomials lose
at most the sum of the two excluded proportions,
while the split primes of $L$ have limiting proportion
$1/m$. This gives \eqref{eq:jointcover} with
$\epsilon_j\to0$ and unbounded degrees.

\subsection{Recovering the subgroup by three convolutions}
\label{ssec:rootconvolution}
\sectionopening{In this subsection, we recover the subgroup $H_0$ from the uniform limit $U_j*U_j*U_j\to q\mathbf1_{H_0}$ under the stronger size bounds of Theorem~\ref{thm:rootconvolution}.}

Here is a version using only a subset of each finite group.
Write $B_j=\{g:T_{f_j}(g)\ge m\}$ and $U_j=m\mathbf1_{B_j}$,
on the splitting group and by inflation on $G_F$.
Use normalized convolution
$(U*V)(g)=\int U(x)V(x^{-1}g)\,dx$ with uniform probability
on any common finite quotient.

\begin{theorem}\label{thm:rootconvolution}
In Theorem~\ref{thm:smallfields}, assume either
\eqref{eq:fieldsmall} with $a+b<1$, or, under the
Riemann hypothesis for Dedekind zeta functions,
\[
          d_j\le P_j^{\,2-\delta},\qquad
          \log H(f_j)\le e^{(1/2-\delta)P_j}
                   \qquad(0<\delta<1/2\ \text{fixed}).
\]
Then uniformly on $G_F$
\[
                U_j*U_j*U_j\longrightarrow q\mathbf1_{H_0}.
\]
Thus the preimage of the set where the triple convolution
exceeds $1/2$ equals $H_0$ for every sufficiently late
splitting group. If $x,y$ are chosen independently and
uniformly from $B_j$, then
\[
              \Pr(xy\in B_j)\longrightarrow q/m .
\]
Consequently a match is equivalent to a limit above $1/2$.
\end{theorem}

\begin{proof}
Both ranges are covered by Theorem~\ref{thm:smallfields}.
The additional step needed is
\begin{equation}\label{eq:transferindicator}
        \int_{G_F}\mathbf1_{B_j}\,dg\ge 1/m-o(1).
\end{equation}
We must transfer a bounded indicator from
$I_{j+1}$ to the group, as distinct from the first
moments in \eqref{eq:submoments}.

\paragraph{Small degrees.}
Put $P=P_j$, $d=d_j$, $H=H(f_j)$, and let $W$ be
the splitting field over $\Q$ of all the conjugates
of $f_j$ together with a fixed normal closure of $F$.
With $n=[F:\Q]$ and $u=[W:\Q]$ we have
\[
   u\ll_F (d!)^n=P^{o(1)},\qquad
   \log d_W\ll_F u(\log(2u)+d\log(2dH))=P^{o(1)} .
\]
For the degree use the action on the $n$ sets of $d$
roots over the normal closure. For the discriminant
multiply bases of integral spanning elements as in
\eqref{eq:smallsubdisc}, using one basis for each
of at most $nd$ roots.

We treat the possible exceptional real zero $\beta$
of $\zeta_W$ in \cite[Theorem 1.1]{TZ}. If $W\ne\Q$
and $1-\beta\le1/(4\log d_W)$, then by Stark's
descent for normal fields \cite[Lemma 5, p.~4]{Sgobba}
it is a zero of $\zeta_E$ for some quadratic
$E\subset W$. Outside a fixed finite set the rational
primes ramified in $W$ divide the norm to $\Q$ of the
leading coefficient times the discriminant of $f_j$.
Indeed at any other prime the ground normal closure is
unramified and inertia fixes all conjugate roots by
distinct reduction. Therefore
\[
                \log d_E\ll_F 1+d\log(2dH)=o(\log P).
\]
To see the bound, write $E=\Q(\sqrt r)$ for a squarefree
integer $r$. Every prime dividing $r$ ramifies by its
odd valuation, and $d_E\le4|r|$ by the integral lattice
generated by $1,\sqrt r$. Now \cite[(3.1), Theorem 3.3,
pp.~11--12]{TZ} for $E/E$ with $Q=4d_E$ gives
$(1-\beta)^{-1}\ll Q^2\log Q=P^{o(1)}$. Outside the
range of Stark's descent the same $P^{o(1)}$ estimate
follows at once from $\log d_W$.

Hence \cite[Theorem 1.1, p.~2]{TZ} for $W/F$ gives
the group proportion up to $o(1)$ on $I_{j+1}$ for
any union of conjugacy classes. Indeed
$\log(d_Wu^u)=P^{o(1)}$, so both exponential errors
are $o(1)$ and the exceptional logarithmic integral is
negligible. All carry the class proportion as a factor
or are bounded by that proportion times a common error.
Subtract the estimates at the two interval endpoints,
whose logarithmic integrals differ by $\asymp e^P/P$.
For $W=\Q$ there is nothing to compare.
Omitting bad reductions has negligible effect by the
resultant bound. Applying this to the preimage of
$B_j$ proves \eqref{eq:transferindicator} by
\eqref{eq:jointcover}.

\paragraph{Larger degrees with the zeta hypothesis.}
Here we work with tuples of roots and a polynomial
approximation at integer arguments. We may suppose
$d\ge m$ for all large $j$ by \eqref{eq:jointcover}.
Let $C_k$ be the Chebyshev polynomial
$C_k(\cos t)=\cos(kt)$ and put
\[
 k=\lceil(m+10)\sqrt d\log(2dP)\rceil,\qquad
 V(X)=1-\sum_{a=0}^{m-1}
        \binom Xa\,\frac{C_k(1+2(a+1-X)/d)}{C_k(1+2/d)} .
\]
At integers $0\le x\le d$ the $a$th summand is zero
below $a$, one at $a$ and of modulus at most
$2d^a e^{-k/\sqrt d}$ above $a$. In the last case the
argument of the numerator is in $[-1,1]$, while
$\cosh(1/\sqrt d)\le1+2/d$ by its series and
$C_k(\cosh t)=\cosh(kt)$ by the same recurrence.
Thus $V$ differs from $\mathbf1_{x\ge m}$ by
$O_m(P^{-5})$ at these integers. Its coefficient
sum in absolute value is $\exp(O_m(k))$ at most,
by $C_{j+1}(X)=2X C_j(X)-C_{j-1}(X)$ and the bounded
coefficient sums of the linear substitutions and the
fixed binomial polynomials.

For each $l\le k+m$ compare the averages of $r_j^l$
on the interval and of $T_{f_j}^l$ on the group.
The ordered $l$-tuples of roots have at most
$d^l=\exp(o(P))$ orbits, since
$\sqrt d\,\log^2(2dP)=o(P)$. Each orbit gives a
field $M$ of absolute degree $u\le nd^l$ with
\[
     \log d_M\ll_F u(\log(2u)+l\log(2dH))
                    \le\exp((1/2-\delta)P+o(P)).
\]
This follows by the same product of integral spanning
sets. For $l=0$ use the constant function.
Applying \cite[Theorem 1.1]{LO} to each $M/M$ as in
\eqref{eq:rootmoments} contributes at most
$\exp(-\delta P+o(P))$ after summing over the orbits
and dividing by the prime count. Higher residue degrees
contribute $\exp(-P/2+o(P))$ after normalization,
and bad reductions contribute at most
$\exp(-(1/2+\delta)P+o(P))$, even with the bound
$d^l$ per prime. The sum of absolute coefficients
of $V$ is $\exp(o(P))$, so its two averages agree
to $o(1)$. Taking the integer approximation on each
side proves \eqref{eq:transferindicator}.

\paragraph{Convolution.}
Since $0\le U_j\le T_{f_j}$ and $\int T_{f_j}=1$,
\eqref{eq:transferindicator} implies
$\|U_j-T_{f_j}\|_1=o(1)$ and $\mu(B_j)\to1/m$,
where $\mu$ here is uniform probability on the
splitting group. Put $b_\chi=\langle U_j,\chi\rangle$
and $d_\chi=\chi(1)$, working on a common finite
quotient with $\Gal(L/F)$. Then
\[
     \sum_\chi |b_\chi|^2=\|U_j\|_2^2\le m,\qquad
     U_j*U_j*U_j=\sum_\chi \frac{b_\chi^3}{d_\chi^2}\chi .
\]
These are finite character orthogonality relations.
In particular $\chi*\psi$ is zero for distinct
irreducible characters and equals $\chi/d_\chi$ when
$\chi=\psi$, by averaging matrix coefficients.

For fixed $B\ge\sqrt m$, those of degree at most $B$
which occur in $T_{f_j}$ eventually give exactly the
regular character of $\Gal(L/F)$ there by
Theorem~\ref{thm:smallfields}. For every character,
\[
          |b_\chi-a_j(\chi)|\le d_\chi\|U_j-T_{f_j}\|_1 .
\]
Thus the finitely many regular terms in the convolution
converge uniformly to $q\mathbf1_{H_0}$. All remaining
terms of degree at most $B$ contribute together at most
$m\|U_j-T_{f_j}\|_1$ in supremum norm by the sum of
squares and $|\chi(g)|\le d_\chi$. The higher terms
contribute at most $m^{3/2}/B$. Letting $B$ increase
proves uniform convergence. Finally $B_j$ is closed
under inversion and evaluation at one gives
\[
   (U_j*U_j*U_j)(1)=m^3\mu(B_j)^2
          \Pr_{x,y\ {\rm uniform\ in}\ B_j}(xy\in B_j).
\]
This proves the stated limit and the criterion.
\end{proof}

The existence of
polynomials in arbitrarily sparse single intervals, as
in $\mathrm R(m)$, supplies neither the comparisons
between successive fields nor the hypothesis
\eqref{eq:jointcover}.

\subsection{Root counts in varying towers of cyclic extensions}
\label{ssec:moving}
\sectionopening{In this subsection, we bound the contribution from $|b_v-2|\le\epsilon_P$ as the field $E$ varies along towers. In the absence of a solvable match, Theorem~\ref{thm:moving} gives the upper bound $1/55+o(1)$ in \eqref{eq:moving}.}

We give a criterion that needs neither a compact parameter nor
overlap of the prime intervals. It applies to a more
restricted class of fields. The constants in a prime
number theorem for each fixed field separately need not
be suitable here. We will obtain the required uniform
upper bound on the logarithmic intervals themselves.

Write $d_E$ for the absolute discriminant of a number
field $E$ and put
\[
        \mathcal H(E)=[E:\Q]+\log d_E,\qquad
        R_E(v)=\#\{w\mid v\text{ in }E:f(w/v)=1\}
                 \quad(E/F\text{ finite}).
\]
Let $F_\omega/F$ be the cyclic extension cut out by the
central character of $\pi$. A tower below is a chain
$F=K_0\subset K_1\subset\cdots\subset K_s$, $s\ge0$, with each
$K_{i+1}/K_i$ cyclic of prime degree. Fix $l>0$ and
write $\mathcal I(P)$ for the unramified places of
$\pi$ with $P\le\log q_v<P+l$.

\begin{theorem}\label{thm:moving}
Let $\pi$ be cuspidal of type \eqref{eq:infty} over $F$.
If it has no solvable match, then for every fixed $0<c<1$
and $\epsilon_P\ge0$ tending to zero,
\begin{equation}\label{eq:moving}
 \frac{[EF_\omega:E]}{\#\mathcal I(P)}
   \sum_{\substack{v\in\mathcal I(P)\\|b_v-2|\le\epsilon_P}}
                 R_E(v)
             \le \frac1{55}+o(1)
\end{equation}
uniformly over tops $E$ of towers with
$\mathcal H(E)\le P^{1-c}$ as $P\to\infty$.

Consequently $\pi$ has a solvable match if and only if
the left side for some such choices has limsup greater
than $1/55$. In that case one can even attain limit
one with $\epsilon_P=0$ and a fixed field.
\end{theorem}

\begin{proof}
Suppose first there is no solvable match. Throughout
any tower the base change of $\pi$ stays cuspidal and
has no solvable match. In fact the first occurrence of a
pair gives finite-order characters by the archimedean
argument in Proposition~\ref{prop:split2}, and a solvable
match at any stage descends by Lemma~\ref{lem:descent}.
The image after each descent is an extension of a
solvable group by a cyclic group or a quotient thereof.
The type \eqref{eq:infty} is preserved at each step.
The same reasoning excludes quadratic self-twists,
since they give a pair after quadratic base change by
\eqref{eq:powerbc} and the computation for a quadratic
self-twist in Theorem~\ref{thm:interval}. The cyclic
cubic and remaining quadratic arguments there exclude
failure of cuspidality of any of
\[
     \tau_{j,K}=\Sym^j(\pi_K),\qquad 0\le j\le4 ,
\]
over any field $K$ in the tower. Here $\tau_{0,K}=1$,
and symmetric powers are taken without a central twist.
The central characters are of finite order, by the
formula for the determinant at good places and
Lemma~\ref{lem:means}. At the bottom fix a finite set
of excluded primes so all these lifts are unramified
with the prescribed good roots elsewhere. The references
for the lifts and their cuspidality criteria are those
in the proof of Theorem~\ref{thm:interval}.

\paragraph{Controlling local factors uniformly up the tower.}
We include the details so that no exceptional set
depending on the individual weak lifts can absorb a
prime interval. For one step $K'/K$ of degree $h$,
let $\tau=\tau_{j,K}$, $\tau'=\tau_{j,K'}$, of
common rank $m=j+1$. Compare
\begin{equation}\label{eq:towerproduct}
     L(s,\tau'\otimes(\xi\circ N_{K'/K}))
          \quad\text{and}\quad
     \prod_{\chi} L(s,\tau\otimes\xi\chi),
\end{equation}
where $\chi$ ranges over the characters of
$\Gal(K'/K)$ and $\xi$ is any unitary idele class
character of $K$ unramified at finite places.

The products agree outside finitely many places by
cyclic base change for $\GL_2$ and the good symmetric
powers. Indeed at an unramified place of relative
residue degree $f$, the $\chi$ take every $f$th root
of unity $h/f$ times on Frobenius. Thus each downstairs
root is raised to the $f$th power with multiplicity
$h/f$, as upstairs.

Complete both sides with the usual conductor and
gamma factors and without pole-removing factors.
We use \cite[\S3.1, p.~5, in particular (3.2)]{Thorner}
for the local bounds and \cite[\S2.1, p.~6]{Watt}
for the standard functional equations,
also for unitary norm translates by shifting $s$.
The quotient $R(s)$ of the two completions satisfies
$R(s)=c_0\overline{R(1-\bar s)}$, $|c_0|=1$.
Its possible zeros and poles are all strictly to the
left of $1/2$, by the bound $|\alpha|\le q^{\theta_m}$
on finite roots and $\Re\mu\ge-\theta_m$ on gamma
shifts, $\theta_m<1/2$. Indeed after cancelling the
common infinite Euler product on the right half-plane
we have only a conductor power, gamma factors and a
finite product of local quotients. Reflection therefore
excludes every zero and pole.

Group the finite factors by rational prime $p$, giving
rational functions of $p^{-s}$ with value one at zero.
A nonconstant one has an infinite vertical progression
of zeros or poles. A progression from any other prime
can meet it at most once by unique factorization, and
gamma divisors have only finitely many ordinates. Thus
each rational function is one. Replacing each complex
gamma factor by two real ones as in
Subsection~\ref{ssec:infinite} now gives identical multisets
of real gamma shifts by differencing pole orders two
units apart. Finally the conductor powers agree by the
reflected identity, since their bases are positive.

We can separate the places above each $p$. Compare
the coefficients of $p^{-a s}$ in the logarithms of
the finite products there for all $\xi$. Each term
from a place $v\mid p$ of $K$ is multiplied by
$\xi_f(v^i)$ where $q_v^i=p^a$, including the
upstairs terms by the norm map. These characters of
the group of $\xi$ are distinct. Indeed the fractional
ideals embed by $\mathfrak a\mapsto (1,\mathfrak a)$
in the idele class quotient used in
\eqref{eq:archfirst}, since a global element with
infinite component one is one. Their ratios here have
norm one. The characters separate points on that
norm-one group by the finite group and torus description
in the proof of \eqref{eq:defectpoly}, and extend
across the positive norm direction. Distinct characters
are linearly independent, as follows by subtracting a
translate times a scalar to remove one term from a
putative shortest relation. Thus the products coincide
separately over each $v$.

The representation $\tau'$ is invariant under
$\Gal(K'/K)$ by equality at almost all places. Indeed
the Rankin product of $\tau'$ with the dual of a
conjugate must have the same pole at one as the
product with its own dual, by regularity and
nonvanishing of the removed local factors. Hence the
representations agree by \cite[Theorem 3.1 and
(3.4)]{Thorner} and \cite{JS81}.
All local products at places over
$v$ upstairs are therefore identical under transport.
If $v$ is unramified for the step and for $\tau$,
the polynomial with constant term one upstairs is
exactly that given by the $f$th powers of the roots,
by equality of its $(h/f)$th power. We need this
identity only when the upstairs places are also
unramified. We ensure this separately below.

\paragraph{The conductor contribution.}
Use the analytic conductor $\mathcal C(\tau)$ of
\cite[(3.1), p.~5]{Thorner}, including the factor
$d_K^m$ and weight $(3+|\mu|)^{[K_v:\R]}$ for each
gamma parameter at $v$. We will use
\[
 \mathcal C(\tau\times\upsilon)
        \le\mathcal C(\tau)^{m'}\mathcal C(\upsilon)^m
\]
for cuspidal representations of ranks $m,m'$ with
unitary central characters trivial on the diagonal
positive reals \cite[Lemma A.1, pp.~22--24]{Watt}. Since \cite{Watt} is a preprint, we note that this inequality also follows from published results. At finite places, the upper bound of Bushnell and Henniart for conductor exponents of pairs \cite{BHpairs} gives exponent at most $m'a(\tau_v)+ma(\upsilon_v)$. At infinite places, the elementary inequality $3+|\mu+\mu'|\le(3+|\mu|)(3+|\mu'|)$, applied to each pair of archimedean parameters, gives the same bound.
These hypotheses hold in particular for finite-order
central characters. For the trivial representation
in \eqref{eq:towerproduct} and $\xi=1$, equality of
the conductor powers gives
\[
                   \prod_{\chi}d_K N\mathfrak f(\chi)=d_{K'} .
\]
Here $\mathfrak f(\chi)$ is the finite conductor.
Consequently $\sum_\chi\log\mathcal C(\chi)
\le\log d_{K'}+O([K':\Q])$ since the infinite characters
are finite-order.
Using $\xi=1$ for the general product, equality of
conductor powers and gamma multisets now gives
\begin{align*}
 \log\mathcal C(\tau')
       &\le \sum_\chi\log\mathcal C(\tau\otimes\chi)
                                     +O([K':\Q])\\
       &\le h\log\mathcal C(\tau)
                     +m\log d_{K'}+O([K':\Q]).
\end{align*}
Indeed splitting a complex gamma factor changes the
logarithmic weight by a bounded amount, by the triangle
inequality. Only the conductor of the twist as a number
is used. No divisibility statement for its ideal is
required.

Dividing at each step by the absolute degree and using
$d_{K'}\ge d_K^h$ from the trivial case shows, for a
tower ending at $B$, that
\begin{equation}\label{eq:growcost}
  \log\mathcal C(\tau_{j,K})
       \ll_{\pi,F} \mathcal H(B)\log(2[B:F])\qquad(K\text{ in the tower}).
\end{equation}
Indeed the logarithmic discriminant per degree is
nondecreasing, and the number of steps is at most
$\log[B:F]/\log 2$.

We shall take $B=EF_\omega$, adjoining at most
a fixed number of cyclic steps to the tower for $E$,
and have $\mathcal H(B)\ll_{\pi,F} \mathcal H(E)$. To see this,
for the cyclic extension $B/E$ the characters are
generated by $\omega\circ N_{E/F}$ by norm compatibility
of reciprocity. Their conductors divide
$\mathfrak f(\omega)\OO_E$, since the local norm maps
units congruent to one modulo the extended ideal
into units congruent to one modulo the original ideal,
by the determinant formula on an integral basis.
The same conductor product for the trivial
representation applies to a cyclic extension of
arbitrary degree, by the identical comparison
\eqref{eq:towerproduct} with trivial representations.
This proves the bound.

Thus every logarithmic conductor in \eqref{eq:growcost}
is $O(P^{1-c}\log(2P))=o(P)$. In particular no place
of norm at least $e^P$ can divide those conductors.
Nor can a prime in $\mathcal I(P)$ ramify in $B$ for
large $P$, since then its underlying rational prime,
of logarithm at least $P/[F:\Q]$, would divide $d_B$
\cite[Theorem 6.4(c)]{ANT}. The comparison of the local
products therefore gives the required roots at all
primes over this interval by induction up the tower.

\paragraph{A uniform smoothed upper estimate.}
Over $B$ abbreviate $\tau_j=\tau_{j,B}$. Here $\pi_B$
has trivial central character. Each $\tau_j$ is
self-dual, since its good roots are invariant under
inversion and the Rankin pole comparison applies.
Write $L_{ij}=L(s,\tau_i\times\tau_j)$ for the
product over all finite places. Denote the coefficients of
$-L_{ij}'/L_{ij}$ at nonzero integral ideals by
$\Lambda_{ij}(\mathfrak a)$. For any fixed smooth
nonnegative compactly supported $w$ on $\R$ we claim
\begin{equation}\label{eq:movingexplicit}
  \sum_{\mathfrak a}\Lambda_{ij}(\mathfrak a)
                  w(\log N\mathfrak a-P)
   \ \le\ \mathbf1_{i=j}\,e^P\int w(u)e^u\,du + o(e^P)
\end{equation}
uniformly for the fields under consideration.
The coefficients are real by self-duality. We give
the details of the uniformity, including the sign of
a possible exceptional zero.

Use \cite[Theorem 3.1 and (3.2)--(3.6), pp.~5--7]{Thorner}
and \cite{JS81}.
These are unitary cuspidal representations of ranks
at most five, trivial on the diagonal positive central
subgroup. Only $i=j$ gives a pole at one, since distinct
ranks cannot be equivalent. There are no other poles
on that line, by the same normalization and the absence
of nontrivial imaginary norm self-twists, the latter
following from central characters. The completed product
\[
   Z(s)=(s(s-1))^r A^{s/2}
          \prod_\mu\Gamma_\R(s+\mu)L_{ij}(s),
        \qquad r=\mathbf1_{i=j},
\]
is entire of order one, with zeros $\rho$ in
$0<\Re\rho<1$ and reflection in the critical line.
Here $A$ includes the discriminant power, the complex
gamma factors have been split, and the local bounds
give $\Re\mu\ge-1+\delta_0$ and finite roots of modulus
at most $q^{1-\delta_0}$ with $\delta_0=1/13$.
There are at most $25[B:\Q]$ real gamma factors.

Put
\[
        R(t)=\sum_{j=0}^4\log\mathcal C(\tau_j)
                         +[B:\Q]\log(3+|t|).
\]
By the conductor inequality, $\log A$ and
$\sum_\mu\log(3+|\mu+it|)$ are $O(R(t))$. We use
the following zero estimates:
\begin{align}
   \#\{\rho:|\Im\rho-t|\le1\}&\ll R(t), \label{eq:movcount}\\
   \Re\rho&\le1-c_1/R(\Im\rho)
                 \quad\text{if }\Im\rho\ne0,\label{eq:movzero}
\end{align}
for some absolute $c_1>0$, counting multiplicity.
The second is a special case of
\cite[Theorem 1.3, p.~2]{Watt}, since both factors
are self-dual and their central characters meet
condition (1.4) there. Here is a direct verification
of both estimates in this case.

Hadamard factorization \cite[Theorem 22]{Tao} gives
\[
             \frac{Z'}Z(s)=c_2+
                 \sum_\rho\left(\frac1{s-\rho}+\frac1\rho\right),
   \qquad
             \Re\frac{Z'}Z(s)=\sum_\rho\Re\frac1{s-\rho}.
\]
Indeed $\sum_\rho|\rho|^{-2}<\infty$ and the real
constant in the second identity vanishes by evaluating
on the critical line away from zeros, where reflection
makes both sides zero. For $1<\sigma\le3$,
$s=\sigma+it$, this gives
\begin{equation}\label{eq:movder}
       \sum_\rho\Re\frac1{s-\rho}
        = r\Re\frac1{s-1}
              +\Re\frac{L_{ij}'}{L_{ij}}(s)+O(R(t)).
\end{equation}
The gamma derivatives contribute $O(R(t))$ by
\cite[\S5.11(i)]{DLMF} and $\Re(s+\mu)>\delta_0$.
At $\sigma=3$ the logarithmic derivative is
$O([B:\Q])$ by the local bounds, summing
$\log q\sum_{k\ge1}q^{-2k}$ over places and using
$\sum_{v\mid p} f(v/p)\le[B:\Q]$. This proves
\eqref{eq:movcount}.

Take at most three entries $(j_a,t_a)$ with
$|t_a|\le |t|$, and sum \eqref{eq:movder} for all
ordered pairs, with indices $j_a,j_b$ and ordinate
$t_a-t_b$. At jointly unramified primes the sum of
the logarithmic derivatives is nonpositive. Indeed
at power $k$ of a prime of norm $q$ its negative is
\[
  (\log q)q^{-k\sigma}
      \left|\sum_a q^{-ikt_a}
               \sum_{\alpha\text{ of }\tau_{j_a}}\alpha^k\right|^2,
\]
using self-duality and unitarity. At the excluded
primes the absolute contribution is $O(R(t))$,
since $\sum_{k\ge1}q^{-k\delta_0}$ is bounded and
the sum of $\log q$ is bounded by the logarithms
of the conductors. Thus with $u=\sigma-1$ the total
zero sum is bounded by
\begin{equation}\label{eq:movsum}
      \sum_{a,b:\,j_a=j_b}\frac{u}{u^2+(t_a-t_b)^2}
                                 + C R(t)
\end{equation}
for an absolute $C$. Each zero term on the left is
nonnegative.

Suppose $\rho=\beta+it$ is a zero of $Z$ for $i,j$
with $t\ne0$. Take $a_0>0$ small with
$a_0<1$ and $Ca_0<1/10$. For
$|t|\le a_0/(10R(t))$ use the list $(i,0),(j,0)$
with just one entry if $i=j$, and set $u=a_0/R(t)$.
If $1-\beta\le u/10$ the zero and its conjugate
contribute at least $2(0.8)/u$ for $i=j$, and at
least $4(0.8)/u$ for $i\ne j$, by using both cross
terms. These exceed \eqref{eq:movsum}, whose pole
term is $1/u$ or $2/u$.

Otherwise take the three entries
$(i,0),(j,t),(j,-t)$ and $u=a_0/(1000R(t))$.
In \eqref{eq:movsum} the three diagonal terms give
$3/u$, and the other terms total at most
$6(u/|t|)^2/u$. For $1-\beta\le u/10$ we have at
least four contributions of size at least $1/(1.1u)$
from the pairs involving the first entry, again
impossible. This proves \eqref{eq:movzero}. No
exclusion of a real zero is needed.

Now set $W(s)=\int w(v)e^{sv}\,dv$, rapidly decreasing
on every fixed vertical strip. With $P$ large, Mellin
inversion and the logarithmic derivative give
\begin{equation}\label{eq:movformula}
 \begin{aligned}
  \sum_{\mathfrak a}\Lambda_{ij}(\mathfrak a)
                  w(\log N\mathfrak a-P)
     ={}& r\big(e^P W(1)+W(0)\big)
                           -\sum_\rho e^{\rho P} W(\rho)\\
       &-\sum_{\mu}\sum_{k\ge0}
                     e^{-(\mu+2k)P} W(-\mu-2k).
 \end{aligned}
\end{equation}
Integrate $-L_{ij}'/L_{ij}$ against
$e^{sP}W(s)$ on $\Re s=3$, dividing by $2\pi i$.
A constant integrates to $w(-P)=0$, and
$1/(s-z)$ for $\Re z<3$ integrates to $e^{zP}W(z)$
by inserting $\int_0^\infty e^{-(s-z)v}dv$ and
using Fourier inversion. Apply the Hadamard expansion
above and the partial fractions of the logarithmic
derivative of $\Gamma_\R(s+\mu)$
\cite[(5.7.6)]{DLMF}. For each fixed field, summation
and integration commute with the constants grouped
as in the expansions. Indeed for $|\rho|>2|s|$ each
grouped term is $O(|s|/|\rho|^2)$, and the other
terms together are polynomially bounded by
\eqref{eq:movcount} on the integration line.
The identical estimate for the digamma series follows
from its arithmetic progression of poles. This
proves \eqref{eq:movformula}.

Each real zero contributes with nonpositive sign in
\eqref{eq:movformula}. For $|\Im\rho|\le P$ the
nonreal zeros contribute in absolute value at most
\[
   \ll e^P P^2\log(2P)
                 \exp\big(-c_3 P^c/\log(2P)\big)=o(e^P),
\]
by \eqref{eq:growcost}, \eqref{eq:movcount} and
\eqref{eq:movzero}, with $c_3>0$. At higher ordinates
use $|W(\rho)|\ll(1+|\Im\rho|)^{-4}$ and
\eqref{eq:movcount}, noting that $R(t)\ll
P^{1-c}\log(3+P+|t|)$. Finally the gamma sum is
$O_w([B:\Q] e^{(1-\delta_0)P})$ directly from
the integral for $W$, since $P+v\ge P-O_w(1)$ on
the support and the sum over $k$ is geometric.
These estimates prove \eqref{eq:movingexplicit}.

\paragraph{Concentration at trace two.}
Multiply \eqref{eq:movingexplicit} by $(i+1)(j+1)$
and sum over $0\le i,j\le4$. The total main term
is $55 e^P W(1)$ since $\sum_{i=0}^4(i+1)^2=55$.
At every jointly unramified prime the combined
coefficients at all prime powers are nonnegative
squared moduli times the prime logarithm, as in the
proof of \eqref{eq:movsum}. The other prime powers
contribute only $o(e^P)$ in absolute value. Indeed by the
local bound each term contributes $O_w(e^{(1-\delta_0)P}\log q)$
on the support, and there are $O_w(1)$ powers per
prime, with $\sum\log q\ll R(0)$ over these primes.

For the primes in the sum in \eqref{eq:moving},
$d_v=1$ once $P$ is large. In fact $b_v=d_v\bar b_v$
by unitarity, and $d_v$ ranges over a fixed finite
set. Thus $v$ splits completely in $F_\omega$.
Each of the $R_E(v)$ places of relative degree one
gives $[B:E]$ such places of $B$ since Frobenius
acts trivially on $F_\omega$ and $B/E$ is Galois.
At each of these places the symmetric traces are
$U_j(b_v)$ where
\[
        U_0(X)=1,\qquad U_1(X)=X,\qquad
        U_{j+1}(X)=X U_j(X)-U_{j-1}(X).
\]
This follows from the local comparison and determinant
one. Since $U_j(2)=j+1$, their combined coefficient
at the first power is
\[
           \left|\sum_{j=0}^4(j+1)U_j(b_v)\right|^2
                       \log q_v\ \ge\ (55^2-o(1))P .
\]
Take $w\ge1$ on $[0,l]$. The fixed-field prime ideal
theorem \cite[Theorem 1.1]{TZ} (sum the classes over
a fixed quadratic extension if $F=\Q$) gives
$\#\mathcal I(P)\sim (e^l-1)e^P/P$.
We obtain an upper bound for the limsup of the left
side of \eqref{eq:moving} of
$W(1)/(55(e^l-1))$. Let the nonnegative smooth
majorants decrease to the interval indicator in
integral to conclude.

Conversely, if a solvable match exists take for $E$
its kernel field. It contains $F_\omega$, is the top
of a tower by solvability, and $R_E(v)$ at unramified
primes is $[E:F]$ for completely split primes and
zero otherwise. At the former primes $b_v=2$. The
prime ideal theorem over this fixed $E$ gives limit
one, since places of higher relative degree have
underlying norm $\ll e^{P/2}$ in the interval and
contribute $O_E(e^{P/2})$ places. This proves the
criterion.
\end{proof}

\paragraph{The five trace moduli.}
We record a sharper constant under the restriction
\begin{equation}\label{eq:fivemoduli}
       |b_v|\in\{2,0,1,\phi,\phi^{-1}\},\qquad
         \phi=(1+\sqrt5)/2,
\end{equation}
at all but finitely many places. This is the conclusion
on the support in Corollary~\ref{cor:icosdist}. Here it
suffices to assume the support alone.

\begin{proposition}\label{prop:movingsharp}
Under \eqref{eq:fivemoduli}, the assertions of
Theorem~\ref{thm:moving} hold with $120$ in place of $55$.
\end{proposition}
\begin{proof}
Use the same proof through \eqref{eq:movingexplicit}.
Away from the fixed exceptional places, the ratio
$\alpha/\beta$ of the two local roots has order
$1,2,3$ or $5$. Indeed
\[
              |b_v|^2=2+\alpha/\beta+\beta/\alpha
\]
by unitarity, and solving the quadratic for the ratio
gives the assertion. Thus all powers of the two roots
also satisfy \eqref{eq:fivemoduli} for their trace.
Over $B$ the determinant is one. Hence at all powers
of good primes there the trace $t$ is real with one
of the five indicated moduli. We use the polynomial
\begin{equation}\label{eq:sharp120}
 \begin{aligned}
   t(t+2)(t^2-1)(t^4-3t^2+1)
       &= U_4(t)\big(U_4(t)+2U_3(t)+2U_2(t)+2U_1(t)+1\big)\\
       &=120\,\mathbf1_{\{2\}}(t)
 \end{aligned}
\end{equation}
on this set. The first equality follows by the
recurrence, and the second by the listed roots and
evaluation at two.

Sum \eqref{eq:movingexplicit} with the nonnegative
coefficients of the products on the right. The only
diagonal term is $U_4^2$ with coefficient one.
For the interpretation of the other terms at powers
of primes, use the tower comparison at every step
at which the places are unramified for both the
extension and all the symmetric powers. In applying
this to prime powers in the smoothed sum we may omit
places over every exceptional bottom prime, over
rational primes ramified in $B$, and over all rational
primes dividing any of the individual conductors at
any intermediate stage. The sum of the prime logarithms
of the omitted places is bounded by a polynomial in $P$,
by \eqref{eq:growcost}, the discriminant bound and
$\sum_{w\mid p}f(w/p)\le[B:\Q]$. Hence their contribution is
$o(e^P)$ by the same local estimate. The remaining
coefficients are exactly \eqref{eq:sharp120} times
the prime logarithm and are nonnegative at all powers.
No primes above the required interval are lost for
large $P$, since even the rational primes under it have
logarithm at least $P/[F:\Q]$, whereas every individual
logarithmic conductor is $o(P)$.
At a prime in the original sum $b_v=2$ for large $P$,
by the support and finite determinant. The upper
bound is therefore $1/120+o(1)$ in place of
$1/55+o(1)$. The converse with fixed field is unchanged.
\end{proof}

\begin{corollary}\label{cor:movingroots}
Let $\pi$ be cuspidal of type \eqref{eq:infty} with no
solvable match. Along any sequence $P\to\infty$ let
$f_P\in\OO_F[x]$ be irreducible over
$F$, of degree $d\ge1$, and suppose for some fixed
$c>0$ that
\[
   d\log(2d H(f_P))\le P^{1-c},\qquad
   \frac1{\#\mathcal I(P)}
     \sum_{\substack{v\in\mathcal I(P)\\ b_v=2}} r_{f_P}(v)
                       \ge 1-o(1).
\]
Write $K_P$ for the field generated over $F$ by one root.
Then for all large indices every intermediate field
$F\subseteq E\subseteq K_P$ obtainable by a tower as
above satisfies
\[
                    [K_P:E]\ge55[EF_\omega:E].
\]
In fact $F_\omega\subseteq K_P$ for all large indices.
Under \eqref{eq:fivemoduli} the bound holds with $120$
in place of $55$. In particular $K_P$ itself cannot be obtained by such
a tower.
\end{corollary}
\begin{proof}
The basis of integral elements used for
\eqref{eq:smallsubdisc} gives
$\log d_{K_P}\ll_F d\log(2dH(f_P))$.
Taking traces of its elements to $E$ and choosing a
basis gives the same upper bound for $\log d_E$,
uniformly in $E$. Hence $\mathcal H(E)\le P^{1-c/2}$ for
large $P$ (we can decrease $c$). The leading coefficient
and discriminant are nonzero modulo all the primes
in the interval for large $P$. Indeed their absolute
norms have logarithms $O_F(d\log(2dH(f_P)))=o(P)$
by the determinant of the resultant of $f_P$ with its
derivative. Thus $r_{f_P}(v)=R_{K_P}(v)$, and
$R_{K_P}(v)\le[K_P:E]R_E(v)$ by counting extensions
of a place of relative degree one. Theorem~\ref{thm:moving}
now gives
\[
       1-o(1)\le\frac{[K_P:E]}{[EF_\omega:E]}
                              \left(\frac1{55}+o(1)\right).
\]
The denominator in this ratio is bounded by
$[F_\omega:F]$, which gives the asserted exact lower
bound for large $P$. With \eqref{eq:fivemoduli} use
Proposition~\ref{prop:movingsharp} in the same way.

For the inclusion we need one observation independent
of the tower assumption. Uniformly in \emph{any}
extension $W/F$ with $\mathcal H(W)\le P^{1-c'}$ for
a fixed $c'>0$, we have
\begin{equation}\label{eq:arbitraryfield}
       \frac1{\#\mathcal I(P)}
         \sum_{v\in\mathcal I(P)}R_W(v)\le 1+o(1).
\end{equation}
Indeed use the proof of \eqref{eq:movingexplicit} just
for the trivial character over $W$, with
$R(t)=\log\mathcal C(1_W)+[W:\Q]\log(3+|t|)$.
The conductor estimate is immediate from the hypothesis,
all coefficients are nonnegative, and the same majorants
give \eqref{eq:arbitraryfield}. Now take $W=K_PF_\omega$.
It meets the size bound by the same argument used for
$EF_\omega$. Every prime in the root sum splits
completely in $F_\omega$ since $b_v=2$. Thus
$R_W(v)=[W:K_P]R_{K_P}(v)$ there. The lower bound on
the root average gives $[W:K_P](1-o(1))\le1+o(1)$,
so $W=K_P$ eventually.
\end{proof}

The root average here follows, for example, if
$r_{f_P}(v)\ge m$ and $b_v=2$ simultaneously on a
proportion at least $1/m-o(1)$ of the interval for
fixed $m$. This applies to the smaller range of the
overlap criterion, but requires only a single interval
at each chosen scale. It does not supply the root
average or the size bound for arbitrary forms.

\subsection{Induced characters and nonnormal root fields}
\label{ssec:indmove}
\sectionopening{In this subsection, we replace the tower assumption by \eqref{eq:indmove} and the height bound \eqref{eq:indheight}. Theorem~\ref{thm:indmove} improves the constant in \eqref{eq:moving} to $1/120$ under \eqref{eq:fivemoduli}.}

The estimate for varying fields can apply without
a tower leading to the field under consideration. We
explain exactly where to impose a tower condition.
At the same time we improve the range of degrees
and discriminants.

For a number field $E$ over $F$ put $B=F_\omega$,
$W=EB$. Let $M$ be the Galois closure of $W/B$,
$G=\Gal(M/B)$, $H=\Gal(M/W)$. We use the following
condition on the permutation character on $G/H$:
\begin{equation}\label{eq:indmove}
    T=\Ind_H^G 1=\sum_{\nu=1}^r\Ind_{J_\nu}^G\xi_\nu ,
       \qquad D_\nu=M^{J_\nu}.
\end{equation}
Here each $\xi_\nu$ is a one-dimensional character,
and $D_\nu/B$ is obtainable by a tower of cyclic
prime-degree extensions. Repetitions and reducible
summands are allowed, and there are no subtractions.
In terms of groups the tower condition means there is a chain
$J_\nu=G_0\lhd G_1\lhd\cdots\lhd G_s=G$ with every
$[G_{i+1}:G_i]$ prime.

\begin{theorem}\label{thm:indmove}
Suppose $\pi$ is of type \eqref{eq:infty} and has no
solvable match. The bound \eqref{eq:moving} holds
along every sequence satisfying \eqref{eq:indmove}
and
\begin{equation}\label{eq:indheight}
        (\log d_E+[E:\Q]\log P)\log P=o(P).
\end{equation}
One has $120$ in place of $55$ under
\eqref{eq:fivemoduli}. Both bounds allow $E$ to
vary with $P$ and require no estimate on $d_M$.
\end{theorem}

Corollary~\ref{cor:sharpind} below strengthens
this result to $\mathcal H(E)=o(P)$ by an
additional sieve argument. The proof here gives
the conductor and zero-free estimates used there.

Before the proof, here are two sources of
\eqref{eq:indmove}. First if $E$ itself is obtainable
by a tower, then $W/B$ is also obtainable by a tower
by taking composita, and the single summand $T$ works.
Second, the following includes all metabelian groups.

\begin{lemma}\label{lem:indnil}
Suppose $G$ has an abelian normal subgroup $A$
with $G/A$ nilpotent. Then \eqref{eq:indmove} holds
for every $H$.
\end{lemma}

\begin{proof}
Consider the permutation representation of $AH$
on $AH/H$. Its restriction to $A$ is the regular
representation of $A/(A\cap H)$. For a character
$\chi$ of this quotient the vector with coefficient
$\overline{\chi(a)}$ at $aH$ spans the $\chi$-line.
These lines form a basis decomposition by finite
Fourier inversion. The group $H$ permutes the
displayed vectors by conjugation of the characters.
Let $H_\chi$ be the stabilizer in $H$. The sum of
lines in this orbit is induced from the line of
$AH_\chi$ with character $ah\mapsto\chi(a)$.
This is well-defined by triviality on $A\cap H$
and multiplicative by invariance under $H_\chi$.
Inducing the orbit sums to $G$ gives
\eqref{eq:indmove} by the coset model for induction.

For the chains, in a finite nilpotent group every
proper subgroup $L$ is properly contained in its
normalizer. Take the first term of the upper central
series not contained in $L$. Its elements commute
with $L$ modulo the preceding term, which lies in $L$.
Adjoin to $L$ a lift of an element of prime order of
the normalizer quotient and repeat until reaching
the whole group. Apply this in $G/A$ and take inverse
images.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:indmove}]
We retain the notation $\tau_{i,D}$ for the cuspidal
symmetric powers through degree four over a tower
field $D$, and use the proof of Theorem~\ref{thm:moving}
throughout. In particular these powers stay cuspidal
under any further cyclic tower. Since $D_\nu$ contains
$B$, all $\tau_{i,D_\nu}$ are self-dual.

\paragraph{A bound for the sum of the conductors.}
Regard $\xi_\nu$ as a finite-order idele class character
of $D_\nu$ by reciprocity, with the arithmetic
Frobenius convention. We have
\begin{equation}\label{eq:inddiscr}
  \sum_\nu[D_\nu:\Q]=[W:\Q],\qquad
        \prod_\nu d_{D_\nu}N\mathfrak f(\xi_\nu)=d_W .
\end{equation}
The first equality is \eqref{eq:indmove} at the
identity. For the second compare $\zeta_W(s)$ to
$\prod_\nu L_{D_\nu}(s,\xi_\nu)$. At a prime $u$ of
$B$ unramified in $M$ the coset action gives
\begin{equation}\label{eq:indcoset}
     T(\Frob_u^k)
        =\sum_\nu\sum_{\substack{z\mid u\text{ in }D_\nu\\
                                     f(z/u)\mid k}}
            f(z/u)\,\xi_\nu(\Frob_z)^{k/f(z/u)} .
\end{equation}
Indeed a cycle of length $f$ contributes only for
$f\mid k$, when the $k$th power acts on its $f$ lines
by the character of the $(k/f)$th power of the local
Frobenius. The two Euler products thus agree off
finitely many primes. Apply the reflection and
conductor argument of \eqref{eq:towerproduct} to
these two products of degree-one functions. All
finite local roots have modulus at most one and
all gamma shifts have nonnegative real part, as
required there. This proves \eqref{eq:inddiscr}.
Also, exactly one $\xi_\nu$ is trivial, since the
space of constant functions on the transitive set
has dimension one and an induced line contributes
an invariant vector precisely for the trivial line,
then with multiplicity one.

We sharpen \eqref{eq:growcost} to
\begin{equation}\label{eq:indtowercost}
               \log\mathcal C(\tau_{i,D})
                        \ll_{\pi,F} \mathcal H(D)
\end{equation}
for every tower field $D$. In a single step $K'/K$
of degree $h$ use the notation $\tau,\tau',m,\chi$
of \eqref{eq:towerproduct}. For the norm $Q(\tau)$
of the finite conductor the Bushnell--Henniart
inequality, as stated in \cite[proof of Lemma A.1,
p.~22]{Watt}, gives
$Q(\tau\otimes\chi)\le Q(\tau)(N\mathfrak f(\chi))^m$.
It is applied to a pair of ranks $m,1$ with
finite-order central characters. Therefore
\[
\begin{split}
    d_{K'}^m Q(\tau')
       &=d_K^{hm}\prod_\chi Q(\tau\otimes\chi)\\
       &\le d_K^{hm}Q(\tau)^h
                       \left(\prod_\chi N\mathfrak f(\chi)\right)^m
        =d_{K'}^m Q(\tau)^h .
\end{split}
\]
Thus $\log Q(\tau')/[K':\Q]$ never increases.

For the archimedean part put
$g(\tau)=\sum_\mu\log(3+|\mu|)$ with the complex
gamma factors already split. This changes the
logarithmic archimedean weight by $O_m([K:\Q])$
when comparing the definitions at a single field.
In comparing two fields use the exact equality
$g(\tau')=\sum_\chi g(\tau\otimes\chi)$ proved
at \eqref{eq:towerproduct}. Infinite components
of the characters $\chi$ are trivial except at
real places becoming complex. Even there a sign
twist changes a real shift from a one-dimensional
Weil summand by at most one and fixes the factor
from any two-dimensional summand
\cite[proof of Lemma A.1, pp.~23--24]{Watt}.
Indeed the latter summand is induced from
$\C^\times$, where the sign is trivial. Thus if
$r_1(K)$ counts real places, then
\[
    g(\tau')\le h g(\tau)
             +O_m(h r_1(K)-r_1(K')) .
\]
Here a real place that stays real has $h$ real
extensions because the step is Galois. After division
by $[K':\Q]$ the errors telescope, proving
\eqref{eq:indtowercost}.

For the rest of this proof write $\tau_{i,\nu}=
\tau_{i,D_\nu}$. By \eqref{eq:inddiscr},
\eqref{eq:indtowercost} and the conductor inequality
of \cite[Lemma A.1]{Watt},
\begin{equation}\label{eq:indtotal}
 \sum_\nu\sum_{i=0}^4
  \big(\log\mathcal C(\tau_{i,\nu})+
     \log\mathcal C(\tau_{i,\nu}\otimes\xi_\nu)\big)
       \ll_{\pi,F}\mathcal H(W)\ll_{\pi,F}\mathcal H(E).
\end{equation}
The last inequality was proved after \eqref{eq:growcost}
using only the cyclic extension $W/E$ cut out by
the restricted central character.

\paragraph{Twists in the explicit formula.}
For each $\nu$ consider
\[
           L_{ij,\nu}=L(s,\tau_{i,\nu}\times
                                  (\tau_{j,\nu}\otimes\xi_\nu)).
\]
The pole indicator at one is
$r_{ij,\nu}=\mathbf1_{\{i=j,\ \xi_\nu=1\}}$.
Indeed no $\tau_{i,\nu}$ can have a nontrivial finite
self-twist. Otherwise a power of the twisting
character gives one, say $\psi$, of prime order $h$.
Over the cyclic extension it cuts out, the diagonal
Rankin--Selberg product for the corresponding
cuspidal symmetric power agrees off finitely many
places with the product over $0\le b<h$ of
\[
 L\big(s,\tau_{i,\nu}\times
               (\widetilde\tau_{i,\nu}\otimes\psi^b)\big).
\]
This follows by the same calculation with roots as
in \eqref{eq:towerproduct}. Since the omitted factors
are regular and nonzero at one, the left side has
a simple pole and the right side a pole of order $h$,
a contradiction. Imaginary norm translates are again
excluded by the central characters.

Use
\[
 R_\nu(t)=
  \sum_{i=0}^4\big(\log\mathcal C(\tau_{i,\nu})+
       \log\mathcal C(\tau_{i,\nu}\otimes\xi_\nu)\big)
                 +[D_\nu:\Q]\log(3+|t|).
\]
The zero count \eqref{eq:movcount} holds with this
$R_\nu$, by the same Hadamard argument. The completed
function with its poles removed still has the
reflection $Z(s)=c\overline{Z(1-\bar s)}$ with
$|c|=1$ by unitarity, so the real-part identity
\eqref{eq:movder} is unchanged. The same holds
for pairings between all the cusps just listed
and their duals, using the same bound for
contragredient conductors.

The nonreal zero bound \eqref{eq:movzero} also
holds, and applies even at real zeros if $\xi_\nu$
is nonreal. These are the cases of
\cite[Theorems 1.2--1.3, p.~2]{Watt} with a
self-dual factor. To verify this directly, write
$A=\tau_{i,\nu}$ and $C=\tau_{j,\nu}\otimes\xi_\nu$.
For real $\xi_\nu$ both factors are self-dual, so
the proof of \eqref{eq:movsum} and \eqref{eq:movzero}
applies, treating them as distinct unless
$r_{ij,\nu}=1$. Otherwise $A,C,\widetilde C$ are
pairwise inequivalent, by the absence of the
self-twists $\xi_\nu$ and $\xi_\nu^2$. For a zero
$\beta+it$ use the entries
\[
         (A,0),\qquad(C,t),\qquad(\widetilde C,-t).
\]
For entries $(P_a,t_a),(P_b,t_b)$ take the product
$P_a\times\widetilde P_b$ at ordinate $t_a-t_b$.
This gives the same nonnegative square at unramified
primes as in \eqref{eq:movsum}, by unitarity. Only
the three diagonal terms introduce poles. But the pairs
$(2,1),(1,3)$ account for the given zero and
$(1,2),(3,1)$ account for its conjugate in the dual
product. The resulting inequality
\[
          \frac4{u+1-\beta}\le \frac3u+O(R_\nu(t))
\]
holds also at $t=0$. Taking $u$ a sufficiently
small positive constant times $1/R_\nu(t)$ proves
the claim.

Write $\Lambda_{ij,\nu}$ for the coefficients of the
negative logarithmic derivative of $L_{ij,\nu}$.
Taking real parts in \eqref{eq:movformula} and
summing over $\nu$ gives
\begin{equation}\label{eq:indexplicit}
 \Re\sum_\nu\sum_{\mathfrak a\subseteq\OO_{D_\nu}}^{\!*}
        \Lambda_{ij,\nu}(\mathfrak a)\,
                      w(\log N\mathfrak a-P)
         \le \mathbf1_{i=j}\,e^P W_w(1)+o(e^P).
\end{equation}
The star excludes the zero ideal and $W_w(s)=
\int w(v)e^{sv}\,dv$. Indeed only one character
is trivial. Real zeros may be discarded in an upper
bound. At $|t|\le P$ we have
\[
     \sum_\nu R_\nu(t)
      \ll_{\pi,F}\log d_E+[E:\Q]\log(3+P)
       =o(P/\log P)
\]
by \eqref{eq:indtotal} and \eqref{eq:indheight}.
Consequently each nonreal zero in this range
contributes $O_{w,L}(e^P P^{-L})$ for any fixed $L$,
and the total number of zeros is $O(P^2)$ there.
Above this range sum the counts in unit intervals,
using $\sum_\nu R_\nu(t)\ll P\log(3+|t|)$
and $|W_w(\rho)|\ll_w (1+|\Im\rho|)^{-4}$.
The gamma terms are $O_w([W:\Q]e^{(1-\delta_0)P})$.
This proves the summed estimate, with no need
to multiply a qualitative error by the number
of summands.

\paragraph{Reassembling the prime powers.}
Exclude the fixed bad rational primes and the
rational primes dividing $d_W$ or any conductor
of a character, twist or intermediate symmetric
power used in \eqref{eq:indexplicit} or in its
tower comparisons. The logarithms of the excluded
primes have sum bounded by a polynomial in $P$
by \eqref{eq:inddiscr}, \eqref{eq:indtowercost}
and \eqref{eq:indtotal}. Indeed each chain has
$O(\log(2[W:F]))$ steps, the number of chains
is at most $[W:B]$ and the intermediate
discriminants are bounded by those at their tops.
Every individual logarithm is $o(P)$, so no
prime in $\mathcal I(P)$ is lost. For the smoothed
sum all powers over the omitted rational primes
together contribute $o(e^P)$ by the bound $q^{1-\delta_0}$
for finite roots, just as for \eqref{eq:sharp120}.
In using this bound sum the residue degrees over
all $\nu$ above one rational prime, obtaining
at most $[W:\Q]$ by \eqref{eq:inddiscr}.

The remaining primes of $B$ are unramified in $M$.
Indeed take all embeddings of $W$ over $\Q$ in
the rows of the matrix of an integral basis. Its
determinant squared is $\pm d_W$. If inertia at a
rational prime outside the excluded set moved
one row, two distinct rows would coincide after
reduction at a prime of the normal closure,
contradicting the determinant. Hence it fixes
every conjugate of $W$ and in particular $M$.

Fix such a prime $u$ of $B$, write $q$ for its
norm, and let $t_k$ be the trace of the $k$th powers
of the two good roots of $\pi_B$ at $u$. Their
product is one and $t_k$ is real by unitarity.
For $z\mid u$ in $D_\nu$ of relative degree
$f\mid k$, the roots of the symmetric powers at
$z$ are the $f$th powers of the corresponding
roots at $u$ by the tower comparison. Thus, on
collecting the terms at $z^{k/f}$ in
\eqref{eq:indexplicit} for all such $z,\nu$,
\eqref{eq:indcoset} gives the coefficient
\[
     (\log q)\, T(\Frob_u^k)\, U_i(t_k)U_j(t_k).
\]
In particular the factor $T(\Frob_u^k)$ is
nonnegative, although the individual twists can
have nonreal coefficients. Multiply
\eqref{eq:indexplicit} by $(i+1)(j+1)$ and sum,
or use the coefficients of \eqref{eq:sharp120}
under \eqref{eq:fivemoduli}. All resulting good
coefficients are nonnegative.

For a prime $v$ in the sum in \eqref{eq:moving}
the determinant is one for large $P$, so $v$
splits in $B$. At $u\mid v$ we have $t_1=b_v$, and
\[
       \sum_{u\mid v} T(\Frob_u)
          =R_W(v)=[W:E]R_E(v).
\]
Indeed degree-one primes over $u$ correspond to
fixed cosets and each degree-one prime of $E$
over $v$ splits in $W/E$. The first-power lower
bounds and smooth majorants from
Theorem~\ref{thm:moving} and
Proposition~\ref{prop:movingsharp} give the two
assertions.
\end{proof}

\begin{corollary}\label{cor:indroots}
In Corollary~\ref{cor:movingroots} replace the
degree and height bound by
\[
               d\log(2dH(f_P))\log P=o(P).
\]
All its conclusions hold, with the index bound
now applying to every intermediate $E$ satisfying
\eqref{eq:indmove}. In particular the Galois closure
of $K_P/F$ cannot have a metabelian group for large
indices.
\end{corollary}
\begin{proof}
The same trace basis gives
$\log d_E\ll_F d\log(2dH(f_P))$. Also
$d(\log P)^2=o(P)$, immediately if $d\le\sqrt P$
and otherwise by $\log P<2\log d$.
Thus \eqref{eq:indheight} holds uniformly for
these intermediate fields. The resultant bound
still gives good reductions throughout the interval.
The index argument applies verbatim using
Theorem~\ref{thm:indmove}. For the inclusion
$F_\omega\subseteq K_P$, the estimate
\eqref{eq:arbitraryfield} holds with the size bound
\eqref{eq:indheight}, since the explicit formula
for the trivial character alone satisfies the
same estimates used for \eqref{eq:indexplicit}.
The compositum $K_P F_\omega$ meets this bound
as before. Finally the Galois closure group after
base extension is a subgroup of the original
Galois closure group, hence still metabelian
if the latter is metabelian. Apply
Lemma~\ref{lem:indnil} with the derived subgroup
as $A$ and $E=K_P$ in the index bound.
\end{proof}

\section{Real zeros forced by root counts}\label{sec:realzeros}
\sectionopening{In this section, $\pi$ is of type \eqref{eq:infty} with no solvable match. We show that root counts in an overfield force a quadratic character with a simple real zero close to $1$ (Theorem~\ref{thm:overfield} and Corollary~\ref{cor:oversmall}), determine which symmetric power products can have a real zero close to $1$ (Theorem~\ref{thm:nearzeros} and Corollary~\ref{cor:neartwists}), and give joint counts in solvable Galois fields (Theorem~\ref{thm:soldist} and Corollary~\ref{cor:soldouble}). The estimates of Section~\ref{sec:rootcondition} are used throughout.}
\subsection{A necessary quadratic zero in an overfield}
\label{ssec:overfield}
\sectionopening{In this subsection, we study the real zero forced by \eqref{eq:overmass}. Theorem~\ref{thm:overfield} compares the root count for $E$ with the contribution from an overfield $M$.}

One can still use a tower when the root field
itself does not satisfy \eqref{eq:indmove}. Pass
to a suitable overfield. The increase in the error
is the relative degree. The sharper prime
estimates proved in Corollaries~\ref{cor:sharpfield}
and \ref{cor:sharpind} below absorb this increase using
the smaller height of the underlying field.
The real zero term must be retained.

Write $B=F_\omega$ and
\[
  \langle h\rangle_P=\frac{1}{\#\mathcal I(P)}
                       \sum_{v\in\mathcal I(P)}h(v),
       \qquad A_P=\{v\in\mathcal I(P): |b_v-2|\le\epsilon_P\},
\]
where $\epsilon_P\ge0$ tends to zero.
For a field $D$ put
\[
     L_P(D)=\log d_D+[D:\Q]\log P,\qquad
       \Xi(D,P)=\min\left\{P/\mathcal H(D),
                                    \sqrt{P/[D:\Q]}\right\}.
\]

\begin{theorem}\label{thm:overfield}
Let $\pi$ be of type \eqref{eq:infty} with no solvable
match. Along a sequence $P\to\infty$ let $E/F$
be finite and let $M$ contain $EB$ and satisfy
\eqref{eq:indmove} over $B$. In particular $M/B$
may be solvable Galois. Set $h=[M:E]$ and
$\kappa=30/29$, or $\kappa=120/(119-\phi^{-2})$
under \eqref{eq:fivemoduli}. Suppose
\begin{equation}\label{eq:overmass}
 \begin{gathered}
   \mathcal H(M)=o(P),\qquad
    \langle R_E\mathbf1_{A_P}\rangle_P\ge1-\delta_P,
               \qquad 0\le\delta_P\to0,\\
                      \limsup\kappa h\delta_P<1 .
 \end{gathered}
\end{equation}
Then for all large indices $B\subseteq E$.
There is a quadratic extension $C/B$ in $M$
which is not contained in $E$. Its character
$\chi$ has a simple real zero $\beta_P$ of
$L_B(s,\chi)$, also a simple zero of $\zeta_M$.
For some $c>0$ depending only on $\pi,F,l$,
\begin{equation}\label{eq:overdefect}
    1-e^{-(1-\beta_P)P}\le
             (\kappa+o(1))h\delta_P+O(e^{-c\Xi(M,P)}).
\end{equation}
In particular $(1-\beta_P)P=O(1)$, and if
$h\delta_P\to0$ one can replace the left hand
side by $(1-\beta_P)P$.
Moreover $C$ is contained in every intermediate
field $E\subseteq D\subseteq M$ satisfying
\eqref{eq:indmove}. In particular $h$ is even
and the restriction of $\chi$ to $G_E$ is nontrivial.

If $P=P_n$ is increasing and
$\mathcal H(M_{n+1})=o(P_n)$, the hypotheses
are impossible. This includes bounded ratios
$P_{n+1}/P_n$. When $h\delta_P\to0$ the same
holds assuming only $\mathcal H(M_{n+1})=O(P_n)$.
\end{theorem}

We first prove the prime estimates and the descent
of a simple zero used in this theorem.

\begin{lemma}\label{lem:overcount}
For any sequence of fields $D/F$ with
$L_P(D)\log P=o(P)$ and any fixed $J>0$,
\begin{equation}\label{eq:overcount}
    \langle R_D\rangle_P
          =1-\frac{\int_0^l e^y (P+y)^{-1}
                              e^{-(1-\beta)(P+y)}\,dy}
                    {\int_0^l e^y(P+y)^{-1}\,dy}
             +O_J(P^{-J}).
\end{equation}
Here the fraction is omitted unless $\zeta_D$
has a real zero $\beta$ with
$1-\beta\le a/\mathcal H(D)$, for an absolute
constant $a>0$ chosen sufficiently small. There
is at most one such zero, counted with multiplicity.
The bound holds also for subfields of any one
field meeting this size bound.
\end{lemma}

\begin{proof}
For the trivial character of $D$ use
\eqref{eq:movformula} as in \eqref{eq:arbitraryfield}.
The same zero count and zero-free region hold
with
$R(t)\ll\log d_D+[D:\Q]\log(3+|t|)$.
Two real zeros with $1-\beta\le a/\mathcal H(D)$
would contradict \eqref{eq:movsum} with a single
entry, taking $u=10a/\mathcal H(D)$ and $a$
sufficiently small. The same argument counts
a multiple zero twice.

Here are details permitting an error of arbitrary
polynomial order. Fix an integer $K>J+3$ and put
$\Delta=P^{-K}$. Take smooth functions between
zero and one bracketing $\mathbf1_{[0,l)}$ and
equal to it off the $\Delta$-neighbourhoods of the
endpoints, supported in $[-\Delta,l+\Delta]$,
with derivatives of order $j$ bounded by
$O_j(\Delta^{-j})$. These are obtained by translating
and rescaling a fixed smooth step function.
Multiply by $P/(P+y)$ on the support and use
the resulting functions $w$ in \eqref{eq:movformula}.
Then
\[
        |W(\sigma+it)|\ll_j (1+\Delta |t|)^{-j}
                   \qquad(0\le\sigma\le1)
\]
by integration by parts, with the order zero bound
used at small $t$. Up to height $P^{K+2}$, the
parameter $R(t)$ is $o_K(P/\log P)$, so all zeros
apart from the one retained contribute
$O_{K,N}(e^P P^{-N})$ in total for every fixed
$N$. This follows from \eqref{eq:movzero}, the
real cutoff and a polynomial count from
\eqref{eq:movcount}. For greater heights sum the
unit-interval counts $O(P\log(3+|t|))$ with
the displayed transform bound, taking
$2j>K+N+6$. The gamma estimate is unchanged
as it uses only uniform bounds for $w$ and its
support. These arguments also apply to the
Rankin products in \eqref{eq:indexplicit}, with
the same accuracy for an upper bound when all
real zero terms are discarded.

For the trivial character, powers $k$ at primes
$z\mid v$ with $kf(z/v)\ge2$ contribute at most
$e^{P/2}$ times a polynomial in $P$, by counting
underlying primes, exponents and degrees.
The factor $P/(P+y)$ converts the logarithm of
the norm to $P$ in the remaining terms. After
division by $P$, the main integral and any
retained zero integral differ from their sharp
versions by $O(e^P\Delta/P)$. The same calculation
for $F$ gives $\#\mathcal I(P)$ with main term
$e^P\int_0^l e^y/(P+y)\,dy$ and relative error
$O_J(P^{-J})$, since any exceptional zero there
is fixed below one. This proves \eqref{eq:overcount}.
In a subfield $D$ of a field $M$ we have
$\log d_D\le\log d_M$ by the tower formula for
discriminants \cite[Proposition 12.27, p.~9]{Suth}.
Here the rings are integer rings, and all field
extensions in the tower $M/D/\Q$ are finite
separable. Thus the same proof applies.
\end{proof}

We use the idea of Heilbronn's theorem on
simple real zeros \cite[Theorem 1 and proof,
pp.~870--873]{Heilbronn}. We give the details, obtaining
the intermediate field assertion directly from
orders of Hecke functions and transfer from a
Sylow subgroup.

\begin{lemma}\label{lem:overdescent}
Let $M/B$ be finite Galois with group $G$ and
$0<\beta<1$. If $\beta$ is a simple zero of $\zeta_M$,
there is a real line character $\chi$ of $G$,
quadratic when $\zeta_B(\beta)\ne0$, such that
$L_B(s,\chi)$
has a simple zero at $\beta$. For $J\subseteq G$
the order of $\zeta_{M^J}$ there is one if
$J\subseteq\ker\chi$ and zero otherwise.
If $\zeta_M(\beta)\ne0$ then no intermediate
zeta function vanishes at $\beta$.
\end{lemma}
\begin{proof}
For an induced line $\Ind_J^G\xi$ assign the integer
$\ord_\beta L_{M^J}(s,\xi)$, using the finite
Hecke function over $M^J$. It is nonnegative by
the degree-one case of \cite[\S3.1, p.~5]{Thorner},
since the characters have finite order and we are
strictly inside the critical strip. The assignment extends to a linear
functional on their complex span. Indeed a linear
relation gives the same relation on logarithmic
derivatives off finitely many Euler factors, by
the coset computation of \eqref{eq:indcoset}.
The omitted factors have no zero or pole at $\beta$.
Taking residues preserves the relation. Characters
induced from cyclic subgroups already span the
class functions, since orthogonality to all of them
implies vanishing on each cyclic subgroup by
Frobenius reciprocity. Use the inner product linear
in its first variable and write the functional as
$\theta\mapsto\langle\theta,y\rangle_G$.

For a cyclic subgroup $U$ the Fourier coefficients
of $y|_U$ are nonnegative integers. Their sum is
the order of $\zeta_M$, since inducing the regular
representation of $U$ gives the regular representation
of $G$. Thus $y=0$ in the nonvanishing case, proving
the last assertion. For a simple zero, $y|_U$ is a
line character, in particular $|y(g)|=1$ everywhere
and $y(g^a)=y(g)^a$. The function is real because
conjugate Hecke characters have the same order
at a real point. On every subgroup its scalar
products with linear characters are nonnegative
integers, again by induction.

Take a Sylow $2$-subgroup $S$ and a chain from the
identity subgroup to $S$ with each step normal of
index two. Such a chain exists by the normalizer
argument of Lemma~\ref{lem:indnil}, since a finite
$2$-group has nontrivial centre if nontrivial, by
the class equation, and one can iterate in the
quotient by its centre. We recall the elementary
Sylow argument below in Theorem~\ref{thm:binarycandidate}.
Suppose $y|_V$ is a line and $V$ has index two in
the next group $U$. The line is invariant under $U$
by conjugacy invariance. It extends to $U$ by
assigning to $t\in U\setminus V$ either square
root of $y(t^2)$, as the conjugation and square
relations then hold. The two extensions sum to
the induced character, whose inner product with
$y|_U$ is one. Thus one extension has inner product
one and equals $y|_U$ by equality of norms. This
proves $y|_S$ is a line.

For left coset representatives $r_i$ of $S$ write
$g r_i=r_{\sigma_g(i)}s_i(g)$ with $s_i(g)\in S$.
Then $\prod_i y(s_i(g))$ is multiplicative in
$g$ by the coset multiplication rule. A cycle
of length $a$ contributes $y(r_i^{-1}g^a r_i)
=y(g)^a$, so this product is $y(g)^{[G:S]}=y(g)$
by odd index and reality. Thus $y$ is a line on
$G$. It is nontrivial if $\zeta_B(\beta)\ne0$.
Evaluating the functional on $\chi=y$ and on
$\Ind_J^G1$ proves the assertions.
\end{proof}

\begin{lemma}\label{lem:inddescent}
Suppose $W/B$ satisfies \eqref{eq:indmove} with
$B\subseteq W$ and normal closure $N/B$. Then
$\Gal(N/B)$ is solvable. For an absolute
constant $a_2>0$ suppose
\[
       \zeta_W(\beta)=0,\qquad 0<1-\beta\le
                       a_2/\mathcal H(W),\qquad
                               \zeta_B(\beta)\ne0.
\]
There is a quadratic field $C/B$ in $W$ whose
quadratic character $\chi$ has this zero.
For every $B\subseteq L\subseteq W$ the zeta
function of $L$ has this zero exactly when
$C\subseteq L$. All the indicated zeros are
simple. In the decomposition \eqref{eq:indmove}
precisely one summand has the zero, and it is
the unique one with $\xi_\nu=\chi|_{J_\nu}$.
\end{lemma}

\begin{proof}
Write $G=\Gal(N/B)$, $H=\Gal(N/W)$. A prime-step
subnormal chain to $J_\nu$ gives a solvable
permutation image on $G/J_\nu$. Indeed induct on
the length, first passing to the action modulo
the largest proper group in the chain. Its kernel
acts on the fibres through a subgroup of the
product of the conjugate shorter-chain images.
The induced line has abelian kernel over this
permutation image, since the kernel acts diagonally
on the coset lines. Thus every summand has solvable
image. The action on $G/H$ is faithful by definition
of the normal closure, so \eqref{eq:indmove}
embeds $G$ in a product of solvable groups. One
can also see triviality of the common kernel by
evaluating characters there.

By \eqref{eq:inddiscr} and its Euler comparison
the order of $\zeta_W$ at $\beta$ is the sum of
the orders of the line functions over $D_\nu$.
Each order is nonnegative, and the total is one
by Lemma~\ref{lem:overcount}. For the unique
summand carrying the zero put $D=D_\nu$,
$\xi=\xi_\nu$. We have
\[
            \mathcal H(D)+\log N\mathfrak f(\xi)
                                       \le\mathcal H(W).
\]
The character is real by the three-character
argument with $1,\xi,\bar\xi$ in
Theorem~\ref{thm:indmove}, applied at ordinate
zero. More explicitly, if the three characters
were distinct the four quotients involving $1$
would give $4/(u+1-\beta)\le3/u+O(\mathcal H(W))$
by the degree-one logarithmic derivative bound,
impossible for $u$ a small absolute multiple
of $1/\mathcal H(W)$ and $a_2$ sufficiently small.

Let $V=N^{\ker\xi}$, so $V=D$ or $V/D$ is
quadratic. Its zeta function has the zero and
$\mathcal H(V)\le2\mathcal H(W)$ by the conductor
formula. Theorem~\ref{thm:stepzero} below, with
$R=1$ for the tower to $V$, gives $C/B$ in $V$
as asserted. That theorem uses only
Lemma~\ref{lem:overdescent} and the degree-one
estimates here, independently of the present lemma.
If $\xi$ is nontrivial, $C$ cannot be contained
in $D$. Indeed $\zeta_D$ would have the zero
by persistence under solvable restriction, proved
after \eqref{eq:affinelines}, contradicting the
simplicity for $\zeta_V=\zeta_D L_D(s,\xi)$.
Thus in both cases $\chi|_{J_\nu}=\xi$. Taking
the inner product of \eqref{eq:indmove} with
$\chi$ gives
\[
       \mathbf1_{\chi|_H=1}
                          =\sum_\mu\mathbf1_{\xi_\mu=\chi|_{J_\mu}}.
\]
This proves $C\subseteq W$ and uniqueness of
the indicated line.

If $C\subseteq L\subseteq W$, persistence gives
the zero over $L$. Otherwise $LC/L$ is quadratic
and the character of this extension, being the
restriction of $\chi$, has the zero by the same
persistence. If $\zeta_L$ also vanished there,
$\zeta_{LC}$ would have a double zero. This is
impossible since $LC\subseteq W$ and
$\mathcal H(LC)\le\mathcal H(W)$ by root
discriminant monotonicity. The same real uniqueness
bound gives all the simplicity assertions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:overfield}]
All primes in $A_P$ split in $B$ for large $P$,
by the determinant argument of
Theorem~\ref{thm:moving}. Thus
$R_{EB}(v)=[EB:E]R_E(v)$ on $A_P$.
Corollary~\ref{cor:sharpfield} with $D=EB$ gives
$[EB:E](1-\delta_P)\le1+o(1)$, proving $B\subseteq E$.
Applied to $E$ it gives
\[
       \langle R_E\mathbf1_{\mathcal I(P)\setminus A_P}\rangle_P
                            \le \delta_P+O(e^{-c\Xi(E,P)}).
\]
Here and below we may decrease $c>0$ finitely
many times. By monotonicity of root discriminants,
$\mathcal H(E)\le\mathcal H(M)/h$. Thus
$\Xi(E,P)\ge\sqrt h\,\Xi(M,P)$, whence
$h e^{-c\Xi(E,P)}\ll e^{-c'\Xi(M,P)}$
for a suitable $c'>0$.

The following moment estimate holds for every
$E\subseteq D\subseteq M$ satisfying
\eqref{eq:indmove}. Such fields include $M$.
For these fields set
\[
       m_D=\langle R_D\rangle_P,\qquad
       d_D^*=\langle R_D\mathbf1_{\mathcal I(P)\setminus A_P}
                   \rangle_P .
\]
We have $R_D\le[D:E]R_E$, so
$d_D^*\le[D:E]\delta_P+O(e^{-c\Xi(M,P)})$.
Put
\[
      V(t)=\sum_{i=0}^3(i+1)U_i(t),\qquad V(2)=30.
\]
By the recurrence $U_i^2=1+U_{i-1}U_{i+1}$ for
$i\ge1$. Thus $V^2-30$ is a nonnegative linear
combination of off-diagonal products $U_i U_j$
with $0\le i<j\le4$. We claim
\begin{equation}\label{eq:overfirst}
               \langle R_D(V(b)^2-30)\rangle_P
                                      \le O(e^{-c\Xi(D,P)}),
\end{equation}
where $b(v)=b_v$. These traces are real where
$R_D$ is nonzero since $B\subseteq D$.

Use \eqref{eq:sharpinterval} for each induced
line as in Corollary~\ref{cor:sharpind}. Every
off-diagonal product has pole term zero. Its real
zeros can only lower the real part. The summed
error after normalization is $O(e^{-c\Xi(D,P)})$
by \eqref{eq:sharpaggregate}. Omit the bad
rational primes as in the same proof, with a loss
absorbed by this error. When the good coefficients
are reassembled, $V^2-30$ is bounded below by
$-30$ at every prime power since the traces of
the powers over $B$ are real. The permutation
weights are between zero and $[D:B]$. Thus
dropping terms with exponent times relative
degree over $F$ at least two contributes in an upper
bound at most $e^{-P/2}$ times a polynomial in
$P$, by the counting estimate in
Corollary~\ref{cor:sharpfield}. The remaining
degree-one coefficients give \eqref{eq:overfirst}
by the coset formula.

Since $V(b_v)^2\ge900-o(1)$ on $A_P$,
\eqref{eq:overfirst} gives
\[
             (900-o(1))(m_D-d_D^*)\le30m_D+O(e^{-c\Xi(M,P)}).
\]
Consequently
\[
        m_D\le(30/29+o(1))[D:E]\delta_P+O(e^{-c\Xi(M,P)}).
\]

Under \eqref{eq:fivemoduli} we can do better.
For each off-diagonal product we may take the
cutoff in \eqref{eq:sharpinterval} small enough
that no real zero is retained, by
Theorem~\ref{thm:nearzeros} and
Corollary~\ref{cor:neartwists} below, proved
independently of this argument. Thus we obtain
a two-sided estimate
\[
 \left|\langle R_D U_i(b)U_j(b)\rangle_P\right|
                         \ll e^{-c\Xi(D,P)}
                              \qquad (0\le i<j\le4).
\]
In discarding higher powers here, all good
roots have modulus one. The polynomials
$U_0U_j$ for $1\le j\le4$ and $U_iU_4$ for
$1\le i\le3$ are monic of degrees one through
seven. Together with one they are a basis through
degree seven. By the orthogonality for the nine
weights $\mu$ in Theorem~\ref{thm:nearzeros},
each of these seven products has $\mu$-mean zero.
Consequently for any fixed polynomial $S$ of
degree at most seven we have
\[
         \langle R_D S(b)\rangle_P
          =m_D\sum_{t\in\mathcal T}\mu(t)S(t)
                                        +O_S(e^{-c\Xi(D,P)}).
\]
Use the polynomial
\[
         S(T)=\frac{2-\phi^{-1}}{120}
                \frac{Q(T)}{(T-2)(T-\phi^{-1})},
\]
where $Q$ is the monic polynomial on that support.
Since $Q'(2)=120$ and $Q'(\phi^{-1})=-10\phi^{-2}$,
its values at $2,\phi^{-1}$ are $1,\phi^{-2}/12$
and its other values there vanish. On the support
it majorizes the indicator of two. As
$\mu(2)=1/120$, $\mu(\phi^{-1})=1/10$, we have
\begin{equation}\label{eq:sharpdegree7}
      m_D-d_D^*\le
       \frac{1+\phi^{-2}}{120}\,m_D+O(e^{-c\Xi(D,P)}).
\end{equation}
This gives the improved constant. Indeed for
large $P$ the only possible value on $A_P$
where $R_D>0$ is two.

Thus, for all these $D$,
\[
         m_D\le(\kappa+o(1))[D:E]\delta_P+
                                          O(e^{-c\Xi(M,P)}).
\]
In particular all the means stay uniformly below
one and tend to zero if $h\delta_P\to0$.
Corollary~\ref{cor:sharpfield} with $D=M$ forces
a retained simple real zero $\beta_P$. Its fraction
is at most $e^{-(1-\beta_P)P}$, proving
\eqref{eq:overdefect} and the stated boundedness.
When $h\delta_P\to0$ use $1-e^{-x}\sim x$ as
$x\downarrow0$. Also $\zeta_B(\beta_P)\ne0$
for large $P$ since $B$ is fixed.

Apply Lemma~\ref{lem:inddescent} to $M/B$,
as $(1-\beta_P)\mathcal H(M)=o(1)$. If $C\subseteq E$
then $\zeta_E$ has this zero as well. Its retained
fraction in Corollary~\ref{cor:sharpfield} is
bounded below by a positive constant since
$(1-\beta_P)(P+l)$ is bounded. This contradicts
$\langle R_E\rangle_P\ge 1-\delta_P$.
Conversely, each $D$ considered above has a
real zeta zero with $P(1-\beta)=O(1)$ by the
same argument. By persistence in the solvable
normal closure this is also a zero of $\zeta_M$,
so equals $\beta_P$ by uniqueness there.
Lemma~\ref{lem:inddescent} now gives $C\subseteq D$.

Finally, compare $\chi_n,\chi_{n+1}$ as characters
over $B$. If distinct they cut out a biquadratic
compositum $V/B$ with $\log d_V=O(P_n)$,
indeed $o(P_n)$ under the stronger height condition.
The two quadratic fields have the corresponding bound
by hypothesis and the discriminant inequality
in Lemma~\ref{lem:overcount}. The character
conductors have logarithmic norms at most those
logarithmic discriminants and the conductor of
their product divides the product of conductors.
Use the conductor product formula for $V/B$,
proved as in \eqref{eq:inddiscr} by decomposing
the regular character into its four lines.
The same factorization gives two zeros of
$\zeta_V$ counted with multiplicity within
$O(1/P_n)$ of one, or within $o(1/P_n)$ when
$h\delta_P\to0$. In either case both distances
are $o(1/\mathcal H(V))$, contradicting the
uniqueness in $1-\beta\le a/\mathcal H(V)$ proved in
Lemma~\ref{lem:overcount}, which requires no
size restriction for that assertion.
So these characters eventually agree at each
successive pair. A fixed Hecke function cannot
have zeros tending to one. This proves the final
assertion.
\end{proof}

\begin{corollary}\label{cor:oversmall}
Suppose $\pi$ is of type \eqref{eq:infty} and has
no solvable match. Take $f_P\in\OO_F[X]$ irreducible
over $F$ of bounded positive degree with
$\log(2H(f_P))=o(P)$ and
$\langle r_{f_P}\mathbf1_{A_P}\rangle_P\ge1-o(1)$.
If the Galois closure of the root field is solvable,
then the quadratic zero conclusion of
Theorem~\ref{thm:overfield} holds with
$(1-\beta_P)P=o(1)$. Such a sequence with solvable
closures cannot have bounded successive ratios of $P$.
\end{corollary}
\begin{proof}
Use $E$ the root field and $M$ the Galois closure
of $EB$ over $B$. Its group is a subgroup of
the solvable Galois closure group. Both the absolute
degree and $h$ are bounded. The determinant bound
for products of bases of conjugates used for
\eqref{eq:latrd} below gives
$\log d_M\ll_{B,\deg f_P}\log(2H(f_P))$
after taking the product also with a fixed
integral basis of $B$. The resultant bound gives
good reduction throughout the interval. Thus
\eqref{eq:overmass} applies.
\end{proof}

\paragraph{A limit of majorization by induced characters.}
One cannot extend \eqref{eq:indmove} to every
solvable group simply by majorizing the permutation
character with a bounded loss in the mean.
For an odd prime $p$ take the group $N$ of triples
in $\mathbf F_p^3$ with product
\[
     (x,y,z)(x',y',z')=(x+x',y+y',z+z'+xy')
\]
and $G=N\rtimes\langle t\rangle$ where $t$ is
an involution acting by $(x,y,z)\mapsto(-x,-y,z)$.
Write $T$ for the character on $G/\langle t\rangle$.
The centre of $N$ is the third coordinate, also
its derived subgroup by the commutator formula
$xy'-x'y$. On the quotient by this centre the
map $t-1$ is invertible, so $G'=N$.
Every proper subgroup reached by the chains in
\eqref{eq:indmove} lies in $N$, since the last
proper member is normal of prime index. All
inductions from these proper subgroups vanish on
$tN$, and the lines of $G$ are the trivial character
and the sign on $G/N$. Thus if any nonnegative real
combination of the allowed inductions majorizes
$T$, its mean, counting at least the coefficient
of the trivial line of $G$, is at least its value
at $t$. But $T(t)=p$ by counting the elements of
$N$ fixed by $t$ in the coset model. This precludes
any bound independent of $p$, even though $G$
has derived length three.

\subsection{Real zeros of the symmetric power products}
\label{ssec:nearzeros}
\sectionopening{In this subsection, we distinguish the diagonal and off-diagonal products near $s=1$. Theorem~\ref{thm:nearzeros} excludes real zeros of $L_{ij,D}$ there for $i\ne j$ and relates those of $L_{ii,D}$ to $\zeta_D$ for $1\le i\le3$.}

The argument of Theorem~\ref{thm:overfield} used
only the sign of a real zero term. With the five
trace moduli one can determine which of the
fifteen products in the higher moments can have
a very close real zero. We give the argument
since a separate zero-free region with a possible
exception for each product would not give this
conclusion.

Assume throughout this subsection that $\pi$ has
type \eqref{eq:infty}, has no solvable match and
satisfies \eqref{eq:fivemoduli}. Write $B=F_\omega$.
Let $D$ be any field reached from $B$ by a tower
of cyclic prime-degree extensions and write
\[
  L_{ij,D}(s)=L(s,\tau_{i,D}\times\tau_{j,D})
        \quad(0\le i\le j\le4),\qquad
        L_{00,D}=\zeta_D .
\]

\begin{theorem}\label{thm:nearzeros}
There is a constant $c>0$, depending only on
$F,\pi$, such that in the real interval
$1-c/\mathcal H(D)<s<1$ the following hold.
\begin{enumerate}
\item No $L_{ij,D}$ with $i\ne j$ has a zero.
\item For $1\le i\le3$ the real zeros of $L_{ii,D}$
are exactly those of $\zeta_D$, with multiplicities.
\end{enumerate}
For any sequence on which one of $\zeta_D,L_{44,D}$
has a real zero with $(1-\beta)\mathcal H(D)\to0$,
both have such a zero for all sufficiently late
indices. Denote them by $\beta_0,\beta_4$ respectively.
They are simple, and
\begin{equation}\label{eq:nearcomp}
  c_*\ \le\ \liminf\frac{1-\beta_4}{1-\beta_0}
    \ \le\ \limsup\frac{1-\beta_4}{1-\beta_0}
          \ \le\ 1+\phi^{-2}.
\end{equation}
Here
\[
    c_*=\sup_{0<a<1}
        \frac{\log\!\big(\phi^2/(1+(1+\phi^2)a)\big)}
             {\log(1/a)}
         \ \ge\ \frac{\log\!\big(9\phi^2/(10+\phi^2)\big)}{\log9}
         \ >\ \frac14 .
\]
In particular no product has such a sequence if
all degrees in the towers over $B$ are odd.
\end{theorem}

\begin{proof}
Consider an arbitrary sequence with a scale $P\to\infty$
satisfying
\[
                           \mathcal H(D)=o(P).
\]
There is no extra logarithmic factor here. We use
high derivatives at a real point to study the
zeros on the scale $1/P$.

\paragraph{Isolation and inheritance of zeros.}
For an intermediate field $K$ in a tower to $D$
consider the corresponding untwisted products.
At a step $K'/K$ also consider their twists by
characters $\eta$ of the step, twisting the second
factor. All the logarithmic conductors in the
zero estimates of Subsection~\ref{ssec:indmove}
are $O_{\pi,F}(\mathcal H(D))$ at bounded heights
by \eqref{eq:indtowercost} and the conductor product
for the characters of a cyclic step. Thus in
\[
                   |1-s|\le a_1/\mathcal H(D)
\]
with a sufficiently small fixed $a_1>0$ there is
at most one zero of each product, counted with
multiplicity, necessarily real, and there is none
for nonreal $\eta$. Indeed,
\eqref{eq:movzero} and its twisted version exclude
the nonreal zeros. For two real zeros use the
small-ordinate proof of \eqref{eq:movsum} with
$u=10a_1/\mathcal H(D)$. The lower bound on the
zero terms is $2/(1.1u)$ for identical representations
and $4/(1.1u)$ for distinct self-dual representations,
against pole terms $1/u$ and $2/u$. For nonreal
characters use the three entries from the proof
of Theorem~\ref{thm:indmove} at $t=0$.
Take $a_1$ small enough that this disk is to the
right of $1-\delta_0$.

The good Euler factors give
\begin{equation}\label{eq:nearpersist}
        L_{ij,K'}(s)\ \doteq\
                \prod_\eta L(s,\tau_{i,K}\times
                                      (\tau_{j,K}\otimes\eta)),
\end{equation}
where $\doteq$ permits removal of finitely many
local factors. This follows by raising the
pairwise products of the roots to the relative
residue degree. All removed factors are regular
and nonzero in this disk by the local bounds.
The products have no poles at real points strictly
below one in the disk. A zero there persists at
all later steps. A newly acquired zero must arise
at a quadratic step from the nontrivial quadratic
twist, since nontrivial characters of cyclic groups
of odd prime order are nonreal.

\paragraph{A positive weight for estimating zeros on this scale.}
For a fixed integer $r\ge4$ and a fixed $x>0$, put
$u=r/(xP)$ and for an Euler product $L$
as above form
\begin{equation}\label{eq:nearmoment}
   \mathcal M(L)=
   \left.\frac{u^r}{(r-1)!}
       \left(-\frac{d}{ds}\right)^{r-1}
                     \left(-\frac{L'}{L}(s)\right)
                                     \right|_{s=1+u}.
\end{equation}
Then uniformly among the indicated fields and twists
\begin{equation}\label{eq:nearvalue}
   \mathcal M(L)=\mathbf1_{\{i=j,\ \eta=1\}}
                  -\left(1+\frac{xP(1-\beta)}r\right)^{-r}
                  +o(1),
\end{equation}
with the second term omitted if there is no zero
in the disk. Here for an untwisted product take
$\eta=1$.

Indeed use the Hadamard expansion preceding
\eqref{eq:movder} and differentiate. The pole at
one and the possible zero give the displayed terms.
The term at zero and all gamma terms together contribute
$O_r(u^r(1+[K:\Q]))$ for a product over $K$, by
$\Re(1+u+\mu)\ge\delta_0$ and the series of
reciprocal $r$th powers in steps of two. To bound
the remaining zeros put $H_*=\mathcal H(D)$ and
$\sigma_0=1+1/H_*$. For a zero $\rho$ outside the
disk we have $|1+u-\rho|\gg |\sigma_0-\rho|$
since $\Re\rho<1$ and $|1-\rho|\ge a_1/H_*$.
Thus
\[
   \sum_{\rho\ {\rm outside}}|1+u-\rho|^{-r}
       \ll_r H_*^{r-1}
               \sum_\rho\Re\frac1{\sigma_0-\rho}
       \ll_r H_*^r .
\]
For the first inequality use $\sigma_0-\Re\rho\ge
1/H_*$ and $|\sigma_0-\rho|^{-1}\le H_*$.
The second follows from \eqref{eq:movsum} or its
twisted version with the two representations
at zero ordinate, the zero sum for one pair
being at most the total. This bounds the error by
$O_r((u H_*)^r)=o(1)$. The differentiated series
converge locally absolutely away from their poles
by the order-one bound, proving \eqref{eq:nearvalue}.

On the Dirichlet series side discard the rational
primes above which the tower comparison of
\eqref{eq:sharp120} excluded any place, also excluding
those under the conductors of the twists at the
step in use. For prime powers $z^k$ of $K$ over
all these primes the absolute contribution is
$O_r(u^r H_*^3)=o(1)$. Indeed their underlying
rational prime logarithms have sum
$O(H_*\log(2H_*))$ by
\eqref{eq:indtowercost}, the number of steps and
the bound for the discriminant. At $z$ the sum
over powers contributes at most
\[
       \ll_r u^r(\log q_z)
                     \sum_{k\ge1}(k\log q_z)^{r-1}q_z^{-k\delta_0}
        \ll_r u^r\log q_z .
\]
Sum the logarithms over $z$ above each rational prime
using $[K:\Q]\le H_*$. This also handles exceptional
places of the original fixed form. In particular
we need no uniform comparison at a ramified place.

At every remaining power let $t$ be the trace of
the corresponding powers of the two good roots of
$\pi_K$. Then
\[
             t\in\mathcal T=
             \{0,\ \pm1,\ \pm2,\ \pm\phi,\ \pm\phi^{-1}\}
\]
by the tower comparison and the power property of
\eqref{eq:fivemoduli}. The contribution of the
power to \eqref{eq:nearmoment} is
\begin{equation}\label{eq:nearweight}
    \frac{u^r(k\log q_z)^{r-1}\log q_z}
         {(r-1)!\,q_z^{k(1+u)}}\,
                  \eta(\Frob_z)^k U_i(t)U_j(t).
\end{equation}
The first factor is positive and independent of
$i,j,\eta$. We always make the same omissions for
the pairs being compared.

\paragraph{The first quadratic step.}
For each of the fifteen untwisted products at $D$
put $z_{ij}=P(1-\beta)$ for the zero in the disk
and $z_{ij}=\infty$ if there is none. Pass to a
subsequence with limits in $[0,\infty]$ and use
$z_{ij}$ also for the limits. Assume at least one
limit is finite. Every pair with finite limit has
a zero in the disk eventually, and this zero is
absent over $B$, since the functions there are
fixed with no accumulating zeros. Take the earliest
step at which any of these zeros occurs. This step
can vary with the index. Passing to another
subsequence, the nonempty set $\mathcal D$ of pairs
whose zero first occurs at this step is fixed.
By \eqref{eq:nearpersist} the step is quadratic.
Write $K$ for its lower field and $\eta$ for its
nontrivial character.

Before that step all fifteen untwisted moments
at $K$ tend to $\mathbf1_{i=j}$ by
\eqref{eq:nearvalue}. Indeed any earlier zero
persists to the top and must have scaled distance
tending to infinity. The positive weights in
\eqref{eq:nearweight} thus have a limiting
probability measure $\mu$ on $\mathcal T$, given
by
\[
\begin{array}{c|ccccc}
  t&0&\pm1&\pm2&\pm\phi&\pm\phi^{-1}\\ \hline
  \mu(t)&1/4&1/6&1/120&1/10&1/10
\end{array}
\]
with the weight for each separate sign.
To verify this, products $U_iU_j$ span all
polynomials of degree at most eight by monicity
and the possible sums $i+j$. Those polynomials
restrict to every function on the nine points.
The displayed measure has odd moments zero and
even moments through degree eight equal to
$1,1,2,5,14$, by $\phi^2+\phi^{-2}=3$.
Consequently its integrals of $U_k$ for
$1\le k\le8$ are zero by the recurrence.
The same recurrence gives
$U_iU_j=\sum_{h=0}^{\min(i,j)}U_{i+j-2h}$
by induction, proving the stated orthogonality
and the convergence.

Now multiply the weights by $-\eta(\Frob_z)^k$.
The new signed measures are dominated in absolute
value by the original positive ones. By
\eqref{eq:nearvalue} their limiting integrals of
$U_iU_j$ are
\[
   \begin{cases}
    (1+xz_{ij}/r)^{-r} &(i,j)\in\mathcal D,\\
    0 &\text{otherwise}.
   \end{cases}
\]
Here a zero in a twisted product propagates to
the corresponding product at the top, so the
choice of $\mathcal D$ indeed accounts for all
finite limits. By the spanning assertion these
integrals give a signed measure with density in
$[-1,1]$ relative to $\mu$. Send $r\to\infty$
after the sequence limit. Since the support is
finite we obtain densities $f_x$ in $[-1,1]$
such that
\begin{equation}\label{eq:neardensity}
      \sum_{t\in\mathcal T}\mu(t)f_x(t)U_i(t)U_j(t)
             =\mathbf1_{\{(i,j)\in\mathcal D\}} e^{-x z_{ij}}
                           \qquad(x>0).
\end{equation}
At $x=0$ take the right limit, interpreting the
right hand side as the indicator alone.

At zero no off-diagonal entry can equal one.
Equality in Cauchy--Schwarz for $|U_i|,|U_j|$
would force $|U_i|=|U_j|$ on the support, whereas
$U_i(2)=i+1$. The identity
\[
                  U_i^2-U_{i-1}U_{i+1}=1
                             \qquad(1\le i\le3)
\]
then makes the first four diagonal entries equal.
If only the last diagonal entry were one, we would
have $f_0=1$ wherever $U_4\ne0$. This set has mass
$3/5$, giving the first diagonal entry at least
$1/5$. As $\mathcal D$ is nonempty, the first
entry must be one. Hence $f_0=1$ everywhere and
$\mathcal D$ consists of all five diagonal pairs.

No further pair can acquire a zero with finite
scaled distance later. Indeed at the top the
limiting total mass of the positive weights,
in the same order of limits, is $1-e^{-x z_{00}}$.
As $x\downarrow0$ this tends to zero. All the
polynomials are bounded on the fixed support, so
each off-diagonal moment must tend to zero as well,
whereas such a zero would give limit $-1$ by
\eqref{eq:nearvalue}. This proves the off-diagonal
assertion of the theorem. Otherwise one could
take a sequence of off-diagonal real zeros with
$(1-\beta)\mathcal H(D)\to0$ and $P=1/(1-\beta)$.
The first-step argument would apply and exclude
the pair in question.

\paragraph{Comparison of distances.}
For $1\le i\le3$ we have the good Euler identities
\[
             L_{ii,D}\ \doteq\
                   \zeta_D\,L_{i-1,i+1,D}.
\]
Indeed the polynomial identity just used holds
at every good prime power. No omitted term
affects orders to the right of $1-\delta_0$,
so the off-diagonal assertion proves the second
assertion.

In \eqref{eq:neardensity} put $a=e^{-x z_{00}}$,
$b=e^{-x z_{44}}$. The signed measure
$(f_x-a)\mu$ annihilates degrees through seven,
since the first four diagonal entries are equal
for every $x$ and the off-diagonal entries vanish.
It takes the value $b-a$ on any monic polynomial
of degree eight, by using $U_4^2$. Put
\[
          Q(T)=T(T^2-4)(T^2-1)(T^4-3T^2+1).
\]
For $t=\phi^{-1}$ the Lagrange polynomial
$Q(T)/((T-t)Q'(t))$ therefore gives
\[
     f_x(t)=a+\frac{b-a}{\mu(t)Q'(t)}
                     =(1+\phi^2)a-\phi^2 b ,
\]
since $Q'(t)=-10\phi^{-2}$. Its upper bound one
and the right derivative at $x=0$ give
$z_{44}\le(1+\phi^{-2})z_{00}$.
If $z_{00}>0$, let $x$ vary so $a$ ranges over
$(0,1)$. Since $f_x(t)\ge-1$ we have
\[
            a^{z_{44}/z_{00}}=b
                         \le\frac{1+(1+\phi^2)a}{\phi^2}.
\]
Taking logarithms gives the lower bound $c_*$.
The numerical comparison follows by taking
$a=1/9$ and using $9\phi^2/(10+\phi^2)>\sqrt3$,
which follows by squaring and $\phi^4=3\phi^2-1$.

Finally start with either zero in the last
assertion of the theorem, taking $P$ the reciprocal
of its distance from one. In every subsequence we
can take limits as above. One scaled distance is
one, so the other is finite and positive, and the
ratio satisfies the claimed bounds. This proves
eventual existence and \eqref{eq:nearcomp}.
The quadratic step was necessary for every
nonempty set of finite limits, proving also the
odd-degree assertion.
\end{proof}

\begin{corollary}\label{cor:neartwists}
Let $\xi$ be a nontrivial finite-order character
over $D$, with $H_\xi=\mathcal H(D)+\log
N\mathfrak f(\xi)$. Uniformly over $D,\xi$ satisfying
the hypotheses above, no product
\[
              L(s,\tau_{i,D}\times
                            (\tau_{j,D}\otimes\xi))
\]
with $i\ne j$ has a real zero in
$1-c'/H_\xi<s<1$, for some $c'>0$ depending
on $\pi,F$. For $i=j\le3$ the zeros there are
exactly those of $L_D(s,\xi)$ with multiplicities.
For $i=j=4$ the last assertion on paired zeros
and the ratio \eqref{eq:nearcomp} holds for
the twisted products of indices $(0,0),(4,4)$,
with $H_\xi$ as height.
\end{corollary}
\begin{proof}
For nonreal $\xi$ use the three entries in
Theorem~\ref{thm:indmove} and the conductor
bound $\log\mathcal C(\tau_{i,D}\otimes\xi)
\ll H_\xi$. Otherwise the quadratic extension
$D'/D$ of $\xi$ satisfies
$\mathcal H(D')=2\mathcal H(D)+\log N\mathfrak f(\xi)$.
Use \eqref{eq:nearpersist} there for the off-diagonal
assertion. The good Euler identities proving the
other assertions for $i\le3$ apply also after
twisting all factors.

For the paired zeros any twisted zero tending to
one on the indicated scale would give the same
zero in the corresponding untwisted product over
$D'$. Its partner over $D'$ cannot come from the
untwisted product over $D$ along a subsequence.
Otherwise the theorem over $D$ would give a zero
in the original pair of indices there too, and
\eqref{eq:nearpersist} would yield at least two
zeros counted with multiplicity close to one in
that product over $D'$. This contradicts the
isolation proved above. Hence the partner comes
from the twist, proving the comparison.
\end{proof}

\subsection{Joint counts in solvable Galois fields}
\label{ssec:soldist}
\sectionopening{In this subsection, we count primes with simultaneous trace and Frobenius restrictions. Theorem~\ref{thm:soldist} keeps the contribution of a possible real character in the estimate.}

Retain the hypotheses of Subsection~\ref{ssec:nearzeros}.
Let $M/B$ be solvable Galois with group $G$, where
again $B=F_\omega$. The fields may vary with $P$,
subject to
\begin{equation}\label{eq:soldiscr}
                    \mathcal H(M)=o(P).
\end{equation}
No bounded degree assumption is imposed. We
describe the part of the Frobenius distribution
that can be examined by all the cyclic towers in $M$
at once.

\paragraph{The classes distinguished by subnormal subgroups.}
A subgroup $J$ is subnormal if
$J=G_0\lhd G_1\lhd\cdots\lhd G_s=G$ for some chain. In this solvable
group such chains refine to chains with cyclic
prime-order quotients. Indeed a nontrivial finite
solvable quotient has a nontrivial abelianization,
hence a normal subgroup of prime index, and one
can iterate. For $g\in G$ put
\[
 K_0=G,\qquad K_{i+1}=\langle aga^{-1}:a\in K_i\rangle,\qquad
 K(g)=\bigcap_{i\ge0}K_i .
\]
This is the smallest subnormal subgroup
containing $g$. In fact at each step of any chain
down to a given subnormal subgroup containing $g$,
the corresponding iterated normal closure is
contained in that step by induction. Write $K'= [K,K]$
when $K=K(g)$ and set
\[
          X_g=\bigcup_{a\in G} a(gK')a^{-1}.
\]
These sets form a partition. Indeed $g$ normally
generates $K$, so $K/K'$ is generated by $gK'$.
Any $y\in gK'$ normally generates $K$ as well.
The quotient by its normal closure is perfect
and solvable, hence trivial. Since $K(y)$ is
subnormal in $K$ by intersection of chains and
is contained in $K$, it is all of $K$. Thus
$X_y=X_g$ on the whole coset and then by conjugacy
on the displayed union.

The class functions constant on these parts are
exactly the span of
$\Ind_J^G\xi$ for subnormal $J$ and linear $\xi$.
Indeed a coset $aJ$ is fixed by $g$ precisely when
$a^{-1}K(g)a\subseteq J$. The contributing cosets
are therefore the same on $gK'$, and the character
on each line is constant there. Conversely put
$N_g=\{a\in G:a(gK')a^{-1}=gK'\}$. Then
\begin{equation}\label{eq:soldelta}
       \mathbf1_{X_g}
        =\frac{|K'|}{|N_g|}
           \sum_{\xi\in\widehat{K/K'}}
                 \overline{\xi(g)}\,\Ind_K^G\xi .
\end{equation}
Indeed the sum counts conjugators into $gK'$,
divided by $|K'|$, by the induced character
formula and abelian character orthogonality.
Any two conjugate cosets in the definition of
$X_g$ are equal or disjoint, since a point in
their intersection determines the conjugate of
$K$ as its smallest subnormal subgroup. Thus
the number of such conjugators is $|N_g|$ on
$X_g$. This proves the formula.

For example, if $K'$ is abelian then $X_g$ is a
single ordinary conjugacy class. Indeed
$K=\langle g,K'\rangle$ so that $K'$ is generated
by the commutators with $g$ on $K'$. These form
a subgroup by commutativity of $K'$, and conjugating
$g$ by $K'$ therefore gives the whole coset.
At the other extreme in the symmetric group on four
letters transpositions and four-cycles form one
part. Both normally generate the whole group,
since conjugate transpositions generate it, and
the product of two suitably chosen four-cycles
is a three-cycle, whose conjugates generate the
alternating group.

\paragraph{Prime counts.}
For $t\in\mathcal T$ and a class function $f$ on $G$
write
\[
   \mathcal A_P(t,f)=
      \frac1{\#\mathcal I(P)}
         \sum_{\substack{u\text{ prime of }B,\ P\le\log q_u<P+l\\
                                  \tr(\pi_{B,u})=t}}
                        f(\Frob_u).
\]
Here $\tr(\pi_{B,u})$ denotes the trace of the
two unitary-normalized Satake roots. Under
\eqref{eq:soldiscr} all places on the interval
are good for $M/B$ and the symmetric powers over
$B$ once $P$ is large. They are also good for the
comparison of the roots with those over $F$.
The normalization by primes of $F$, also when
$B\ne F$, gives total mass $1+o(1)$ by
Lemma~\ref{lem:overcount} for fixed $B$, since
primes of larger relative degree contribute
$O_{F,B}(e^{P/2})$ terms. In this argument primes
of $B$ of degree one over $F$ are counted with
their individual multiplicities, as in that lemma.

Write $\mu$ and $Q$ for the nine weights and
the monic degree-nine polynomial of
Theorem~\ref{thm:nearzeros}. Define
\[
      E_P(\beta)=
       \frac{\int_0^l e^y(P+y)^{-1}
                           e^{-(1-\beta)(P+y)}\,dy}
            {\int_0^l e^y(P+y)^{-1}\,dy}.
\]

\begin{theorem}\label{thm:soldist}
Assume \eqref{eq:soldiscr} and fix $0<\eta<c_*/2$.
For a sufficiently small constant $c_\eta>0$
choose $0<\Delta\le c_\eta/\mathcal H(M)$
with $P\Delta\to\infty$. Put
\[
 X=\min\{\Xi(M,P),P\Delta\},\quad
 \Xi(M,P)=\min\{P/\mathcal H(M),\sqrt{P/[M:\Q]}\},
 \quad \|f\|_1=|G|^{-1}\sum_{g\in G}|f(g)|.
\]
There are a real linear character $\chi$ of $G$
and numbers $e_0,e_4\in[0,1]$ such that
\begin{equation}\label{eq:soldist}
\begin{split}
 \mathcal A_P(t,f)
  ={}&\mu(t)\langle f,1\rangle_G\\
   &-\left(e_0\mu(t)+\frac{e_4-e_0}{Q'(t)}\right)
                   \langle f,\chi\rangle_G
       +O\left(e^{-cX}\|f\|_1\right)
\end{split}
\end{equation}
uniformly for complex $f$ constant on the $X_g$
and $t\in\mathcal T$. In particular
\begin{equation}\label{eq:soltwo}
  120\,\mathcal A_P(2,f)=
        \langle f,1\rangle_G-e_4\langle f,\chi\rangle_G
                         +O\left(e^{-cX}\|f\|_1\right).
\end{equation}
The constants, including $c>0$, may depend on
$\pi,F,l,\eta$. Taking $\Delta=c_\eta/\mathcal H(M)$
gives $X\gg_\eta\Xi(M,P)$ with $\pi,F$ fixed.

Take $e_0=e_4=0$ unless one of $\zeta_M,L_{44,M}$
has a real zero within $\Delta$ below one.
In the latter case $\chi$ is nontrivial quadratic
and $e_i=E_P(\beta_i)$ for $i=0,4$, with
$\beta_i$ simple real zeros of $L_{ii,M}$ and of
$L(s,\tau_{i,B}\times(\tau_{i,B}\otimes\chi))$,
satisfying
\[
     \max_{i=0,4}(1-\beta_i)\ll_\eta\Delta,\qquad
          c_*-\eta\le\frac{1-\beta_4}{1-\beta_0}
                      \le 1+\phi^{-2}+\eta .
\]
The limiting bounds \eqref{eq:nearcomp} hold
on any exceptional subsequence with
$\Delta\mathcal H(M)\to0$ or $|G|\to\infty$.
\end{theorem}

The estimate has the same relative precision for
an arbitrarily small part $X_g$. We use below
Theorems~\ref{thm:dsdensity} and
\ref{thm:sharpinterval}, proved independently
of these joint counts.

\begin{proof}
We first show that a close real zero at the top
descends to a line at the bottom. For a subnormal
$J\subseteq G$, $D=M^J$ and a line $\xi$ on $J$,
use the notation
\[
          Z_{i,D,\xi}=
             L(s,\tau_{i,D}\times(\tau_{i,D}\otimes\xi)).
\]
The characters are interpreted by reciprocity.
The conductors are uniform in these choices since
the cyclic extension $M^{\ker\xi}/D$ has conductor
product $d_{M^{\ker\xi}}$ when the factors $d_D$
are included. In particular
\[
       \mathcal H(D)+\log N\mathfrak f(\xi)
                                   \le 2\mathcal H(M).
\]
When $J_1$ is normal of prime index in $J$ we have
\begin{equation}\label{eq:solrestrict}
          Z_{i,M^{J_1},\xi|_{J_1}}\ \doteq\
                \prod_{\lambda\in\widehat{J/J_1}}
                                      Z_{i,D,\xi\lambda}.
\end{equation}
The proof of \eqref{eq:nearpersist} applies unchanged,
with the character values raised to the same
residue degree. The equality also holds for an
abelian quotient $J/J_1$ by the character formula
on Frobenius, since every character of a cyclic
subgroup extends and the number of extensions is the
same for each character. One sees extension by adjoining one element
at a time and taking a root of the prescribed value
at its first power in the subgroup. All these
identities preserve orders at real points in
$(1-\delta_0,1)$, where every factor has nonnegative
order.

Fix $i$ and a simple real zero $\beta$ of $L_{ii,M}$
in this interval. At most one line on any subnormal
$J$ can have a zero of $Z_{i,M^J,\xi}$ there at
$\beta$. Indeed use \eqref{eq:solrestrict} with
$J_1=J'$ and the trivial character upstairs, then
continue to $M$ by prime steps, retaining the
trivial character. Conversely there is such a
line on every subnormal $J$. Starting at the
identity subgroup with its unique line, pass up a
subnormal chain through $J$.

If $J_1$ is the
current group, the unique line there is invariant
under the next group. Conjugation preserves its
order by transport of primes in $M^{J_1}$, since
the untwisted roots at good primes come from $B$.
So the line extends to the next group by taking
a root at a lift of a generator of the cyclic
quotient, as in Lemma~\ref{lem:overdescent}.
Now \eqref{eq:solrestrict} gives an extension with
a zero, necessarily simple. Continuing to $G$,
we see that all these lines are the restrictions
of a single character of $G$, real by uniqueness
and conjugation of Hecke characters. Conversely
any zero of a $Z_{i,D,\xi}$ in the same interval
lifts to $M$ by repeated restriction in
\eqref{eq:solrestrict}.

\paragraph{Choosing both real zeros.}
Theorem~\ref{thm:nearzeros} supplies a radius
$a_1/\mathcal H(M)$ in which there are no
off-diagonal zeros, the first four products on the
diagonal have exactly the zeta zeros, and each
diagonal has at most one zero counted with
multiplicity. For the last assertion see the
isolation argument in that proof. We may take
$a_1$ arbitrarily small depending on $\pi,F,\eta$,
in particular small enough to exclude any fixed
untwisted zeros over $B$.

If either top product of index zero or four has
a zero within $\Delta$ of one, the theorem
provides a partner in the indicated radius, with
the ratio in the stated bounds, for $c_\eta$
sufficiently small. Indeed failure for arbitrarily
small $c_\eta$ would give a sequence to which
\eqref{eq:nearcomp} applies. The larger distance
is thus at most $C_\eta\Delta$ for a fixed
$C_\eta$. Both bottom characters are nontrivial.
Apply the same argument with
Corollary~\ref{cor:neartwists} at the bottom
for the character belonging to $\beta_0$.
Its height is at most $2\mathcal H(M)$, so
on decreasing $c_\eta$ its twisted partner has
distance at most $C_\eta^2\Delta$ and lifts to
the isolated top zero $\beta_4$. This proves
that the characters agree. For $i=1,2,3$ use
the identical zero statement for the twisted
products in that corollary. Finally, for the
quadratic extension $Y/B$ cut out by $\chi$,
\[
 H_\chi\le\mathcal H(Y)\le 2\mathcal H(M)/|G|
\]
by the conductor formula and monotonicity of
root discriminants. Thus along the subsequences
in the last assertion the scaled distances at
the bottom tend to zero, giving \eqref{eq:nearcomp}.

\paragraph{A single bound for all lines of a subgroup.}
For each subnormal $J$ put $D=M^J$, $D'=M^{J'}$
with $J'$ the commutator subgroup. For a line
$\xi$ of $J$ and $0\le i\le j\le4$ set
\[
  Z_{ij,D,\xi}=L(s,\tau_{i,D}\times
                               (\tau_{j,D}\otimes\xi)).
\]
The product of these functions over $\xi$ for
fixed $i,j$ is $L_{ij,D'}$ up to factors
invertible on the real interval $(1-\delta_0,1)$.
This is exactly the abelian calculation
\eqref{eq:solrestrict}, valid for distinct indices
also. Every zero in that interval lifts to
$L_{ij,M}$ with at least the same multiplicity
by the prime-step argument. No negative orders
intervene.

Use Theorem~\ref{thm:sharpinterval} on each
$Z_{ij,D,\xi}$ with
\[
 B_\xi=C_{\pi,F}(\mathcal H(D)+\log N\mathfrak f(\xi)),
                          \qquad h_\xi=25[D:\Q] .
\]
The analytic verification is the one in the proof
of Corollary~\ref{cor:sharpind} for a single
induced line. In particular the two positive
majorants are the products of the respective
cusps with their duals, including at ramified
places by \cite[(3.7), p.~7]{Thorner}. The pole
indicator is $\mathbf1_{i=j}\mathbf1_{\xi=1}$.
Indeed an isomorphism for a nontrivial twist
would contradict cuspidality after cyclic base
change to the field of its kernel. The nonreal
zero exclusion is the twisted estimate following
\eqref{eq:indtotal}. All fields used here are
obtained from $B$ by cyclic towers, since $J$
is subnormal and $G$ solvable. The conductor
formula for the abelian extension $D'/D$ gives
\[
          \sum_\xi B_\xi=C_{\pi,F}\mathcal H(D'),
                \qquad \sum_\xi h_\xi=25[D':\Q].
\]
Thus \eqref{eq:sharpaggregate} bounds the sum
of absolute errors over these lines by
$O(e^{-c\Xi(M,P)})$.

Take the real cutoff $a$ in \eqref{eq:sharpinterval}
small enough that $a/B_\xi<\delta_0$ for all
these products. Decrease $a_1$ and then $c_\eta$
so $a/B_\xi\ge a_1/\mathcal H(M)$ and the two
chosen zeros, if present, lie in that radius.
They contribute on precisely the lines
$\xi=\chi|_J$ by the descent just proved.
Every other retained real zero is at distance
greater than $\Delta$ below one. Their total
contribution over all $\xi$, in absolute value,
is $O(e^{-cP\Delta})$. Indeed they are counted
with multiplicities among the zeros of the
single product $L_{ij,D'}$, for which
\eqref{eq:dsdensity} at height one has
$\mathcal L\ll_{\pi,F}\mathcal H(D')$. The band
$k\Delta<1-\beta\le(k+1)\Delta$, $k\ge1$,
therefore contributes
\[
            \ll_l \exp\!\left(C(k+1)\Delta\mathcal H(D')
                                            -kP\Delta\right).
\]
For the last band one may truncate its upper
endpoint at one. The sum has the asserted bound
since $\mathcal H(D')=o(P)$ and $P\Delta\to\infty$.

\paragraph{Prime weights on one part.}
The normalization of \eqref{eq:sharpinterval}
for primes uses
$P e^{-P}\#\mathcal I(P)=I_P(1)+O(e^{-c\sqrt P})$
as in Corollary~\ref{cor:sharpfield}. The zero
integrals divided by $I_P(1)$ give $E_P(\beta)$.
Use a single tower to $D$ for all its lines and
omit the fixed bad places, ramification in $M$,
and rational primes dividing any intermediate
symmetric-power conductor. The latter have total
logarithmic mass $O_{\pi,F}(\mathcal H(D))$
by \eqref{eq:indtowercost}, since the heights
in a tower grow at least geometrically. Everywhere
else all Satake roots under consideration have
modulus one by \eqref{eq:fivemoduli} and cyclic
base change.

For a place $z$ of $D$ over $u$ of
$B$ all terms with $k f(z/u)\ge2$ there contribute
$O_{\pi,F,l}(P^3e^{-P/2})$ after normalization
and summation over $\xi$, by the same count as
in Corollary~\ref{cor:sharpfield}, using
$|\widehat{J/J'}|[D:\Q]=[D':\Q]\le P$.
The bad rational primes have total logarithmic
mass $O_{\pi,F}(\mathcal H(M))=o(P)$, so none occurs
under a place of $B$ in the interval. Their powers
over $D$ contribute $O_{\pi,F,l}(P^C e^{-\delta_0 P})$
in total by the local bound of
Theorem~\ref{thm:indmove}, since the numbers of
primes, places above them, exponents and lines
are polynomial in $P$.

Consequently for $f_\xi=\Ind_J^G\xi$ the coset
formula \eqref{eq:indcoset} gives
\[
\begin{aligned}
 \sum_{t\in\mathcal T}U_i(t)U_j(t)\mathcal A_P(t,f_\xi)
   &=\mathbf1_{i=j}\left(\mathbf1_{\xi=1}-
                          e_i^*\,\mathbf1_{\xi=\chi|_J}\right)
                                      +E_{ij,\xi},\\
 e_i^*&=e_0\ (i<4),\qquad e_4^*=e_4,\qquad
                 \sum_\xi |E_{ij,\xi}|\ll e^{-cX}.
\end{aligned}
\]
The two indicators are exactly
$\langle f_\xi,1\rangle_G,\langle f_\xi,\chi\rangle_G$
by reciprocity. Take $J=K(g)$ in \eqref{eq:soldelta}.
Since $X_g$ consists of $|G|/|N_g|$ disjoint cosets
each of size $|K'|$, the multiplier $|K'|/|N_g|$
is $|X_g|/|G|$. Hence the error on each indicator
is bounded by that part's mass times $O(e^{-cX})$.
Summing over parts with the values of $f$ gives
the error $O(e^{-cX}\|f\|_1)$.

Finally use the orthogonality of $U_0,\ldots,U_4$
for $\mu$ and the identity
\[
       \sum_{t\in\mathcal T}\frac{S(t)}{Q'(t)}
                                  =[T^8]S(T)
\]
for $\deg S\le8$ by Lagrange interpolation.
The right hand side of \eqref{eq:soldist}
therefore has all the moments just computed,
as only $U_4^2$ has degree eight. The products
span all functions on the nine points with a
fixed change of basis, proving \eqref{eq:soldist}.
At two, $Q'(2)=120$, which gives \eqref{eq:soltwo}.
\end{proof}

We use the following elementary fixed-point bound.
The hypothesis on normal generation will hold
automatically on the cosets $gK(g)'$.

\begin{lemma}\label{lem:third}
Let a finite solvable group $K$ act transitively
on $u>1$ points, with $K'$ transitive as well.
Assume $g$ normally generates $K$ and put
$r=\#\{y\in gK':y\ \text{has a fixed point}\}/|K'|$.
If $ur<3$, the permutation image is the symmetric
group on four points in its natural action,
$u=4$ and $ur=2$.
\end{lemma}

\begin{proof}
Pass to the faithful image, which preserves all
hypotheses and $r$ since the coset maps uniformly
onto the corresponding coset. Every element of
$gK'$ normally generates $K$ because the quotient
by its normal closure is solvable and perfect.
In particular no such element acts trivially.
The mean number of fixed points on the coset is
one by transitivity of $K'$. We induct on $u$
assuming $ur<3$. Choose a nontrivial minimal
normal subgroup $N$ of $K$ contained in $K'$.
It exists since $K'$ is transitive. It is elementary
abelian of prime exponent $p$, as its derived
subgroup is characteristic and proper by solvability,
then its $p$-torsion is characteristic and nonzero
for a suitable prime $p$.

\paragraph{A transitive minimal normal subgroup.}
If $N$ is transitive it acts regularly, since
a point stabilizer in an abelian transitive group
fixes all points. Identify the points with $N$,
using a base point. Then $K=N\rtimes L$, with $L$
the point stabilizer acting faithfully and irreducibly
on $N$ over $\mathbf F_p$. An invariant subspace
would give a normal subgroup. Elements act as
$x\mapsto a+hx$ for $h\in L$. Some member of
the coset fixes more than $u/3$ points, by its
average and $ur<3$. Its fixed set is a translate
of $\ker(1-h)$, which is proper. Thus $p=2$ and
$h-1$ has rank one. In characteristic two such an
invertible $h$ is a transvection. Indeed write
$(h-1)x=\ell(x)v$. Invertibility forces $\ell(v)=0$.
In particular $h^2=1$. The group $L$ is generated
by the conjugates of $h$.

We verify directly that $\dim_{\mathbf F_2} N=2$.
A minimal nontrivial normal subgroup $A$ of $L$
is elementary abelian as above and must have odd
order. In fact a $2$-group acting on the nonzero
vectors has a fixed point by odd cardinality, and
$N^A$ is $L$-invariant. Thus for this odd-order
$A$ we have $N^A=0$ by irreducibility and faithfulness.
Over an algebraic closure, decompose $N$ into
$A$-weight spaces. This is possible by simultaneous
diagonalization since elements of $A$ commute and
their orders are odd. The element $h$ cannot
centralize $A$, for then the image of $h-1$
would be an $A$-stable line over $\mathbf F_2$,
hence fixed pointwise. It therefore permutes
the weights nontrivially, since the action of
$A$ is faithful. A pair of interchanged weight
spaces contributes its common dimension to
$\rank(h-1)$, as $h^2=1$. So precisely one pair
is interchanged and each space in it is a line.

The coefficient Frobenius $x\mapsto x^2$ commutes
with $h$ and permutes the weights by squaring.
It must preserve this pair and cannot fix either
weight since no weight is trivial. Thus the pair
is an orbit of squaring. Each conjugate of $h$
also interchanges only a single squaring orbit
of length two and fixes all other weights. Hence
the sum of the first two lines is $L$-invariant
and defined over $\mathbf F_2$. For the latter
claim take a basis in reduced row echelon form.
The basis obtained by squaring its entries is the same by
uniqueness, so its entries lie in $\mathbf F_2$.
Irreducibility proves the dimension assertion.

Now $L\subseteq\GL_2(\mathbf F_2)$ permutes the
three nonzero vectors transitively, since otherwise
there is a fixed vector. It contains an involution
and hence has order six. Therefore $K$ is the full
symmetric group on four points. Its odd coset
consists of six transpositions and six four-cycles,
giving $r=1/2$, as asserted.

\paragraph{Several orbits.}
Suppose $N$ has $b>1$ orbits of equal size $a$.
Then $a>1$ by faithfulness. In the action on
these blocks, write $\bar r$ for the corresponding
proportion. Given any element $z$ whose permutation
of the blocks fixes one block, at least a fraction
$1/a$ of $zN$ fixes a point, by considering one point
in that block and using transitivity of $N$ on
it. Consequently $b\bar r\le ur<3$.
The induction hypothesis gives $b=4$ and the
full symmetric group on these four blocks.
Write $D$ for the kernel on blocks. The coset
$gK'$ maps uniformly onto the odd permutations.

Take $z\in gK'$ projecting to a transposition and
consider one of its two fixed blocks. Write
$N_i$ for the stabilizer in $N$ of any point of
the block, independent of the point since $N$ is
abelian. Identify the block with $N/N_i$. Then
$z$ acts affinely with linear part given by
conjugation. If this part is nontrivial, the
proportion of $zN$ having a fixed point in that
block is at least $p/a$, since the image of the
linear part minus the identity has size at least
$p$. Otherwise the condition is a single coset of
$N_i$ in $N$, and a member satisfying it fixes
the whole block pointwise.

Some $zN$ above a transposition must have fixed-point
proportion strictly less than $3/(2a)$, since
transpositions have proportion $1/2$ in the odd
coset and $ur<3$. The preceding paragraph forces
trivial linear parts on both fixed blocks. The
two stabilizers must coincide, since two cosets
of different subgroups of the same order have
intersection at most half the size of one coset.
The two required cosets must likewise coincide.
Thus there is an element $y\in zN$ fixing both
blocks pointwise. Equality of the stabilizers
on this pair implies equality on every pair,
as the block group is the full symmetric group.
Their common value is trivial by faithfulness.
In particular $y$ centralizes $N$. Since $y$
normally generates $K$ and $N$ is normal, $N$ is
central, so it has order $p$ by minimality and
$a=p$.

Next $D$ acts by translations of $N$ on each
block, since it commutes with the regular actions
of $N$. Thus $D$ embeds in $N^4$ and contains
the diagonal $N$. Conjugation by $K$ permutes
the four coordinates. If $D$ were larger, $D\cap K'$
would also contain a nondiagonal vector. Indeed
subtract from a nondiagonal vector its conjugate
interchanging two unequal entries, giving a
commutator with just two nonzero coordinates.
Thus $D\cap K'$ would project onto all of $N^2$
on any pair, since it contains the diagonal and
$|N|=p$. In $gK'$ each fibre over a transposition
is a coset of $D\cap K'$. On its two fixed blocks
the translations would therefore be independently
uniform, giving fixed-point proportion
$2/p-1/p^2\ge3/(2p)$ in the fibre. This would
contradict $ur<3$. Hence $D=N$.

\paragraph{Excluding the central extension.}
Let $V$ be the subgroup of order four consisting
of the identity and the double transpositions
on the blocks. Its preimage $A$ in $K$ acts
regularly on the $4p$ points, since $V$ acts
regularly on the blocks and $N$ acts regularly
on each. Thus $K=A\rtimes L$ where $L$ is the
stabilizer of a point fixed by $y$. This $L$
maps isomorphically onto a point stabilizer in
the symmetric group on the blocks. In particular
it permutes the three nonidentity elements of
$A/N=V$ as the full symmetric group on them.
Also $y^2=1$ since $y$ fixes a point and
projects to a transposition.

Identify the points with $A$ using that fixed
point. Conjugation $\alpha$ by $y$ fixes pointwise
the preimage $A_0$ of the two elements of $V$
fixed by $y$, since $y$ fixes both corresponding
blocks pointwise. Take $x\in A\setminus A_0$.
Then $w=x^{-1}\alpha(x)$ projects to the nonidentity
fixed element of $V$. Thus $w\in A_0$ and $w^2=1$
by $\alpha^2(x)=x$. Since $x^2\in N$, we have
$(xw)^2=x^2$, so $w$ commutes with $x$.
Now $A_0$ is generated by $w$ and the central
subgroup $N$, and $x$ together with $A_0$ generates
$A$. This proves that $A$ is abelian.

There is an $L$-invariant homomorphism $A\to N$
nontrivial on $N$. For odd $p$ use $x\mapsto x^2$.
For $p=2$ let $\sigma$ act by conjugation by an
element of order three of $L$, and use
$x\mapsto x\,\sigma(x)\,\sigma^2(x)$. The product
projects to the identity in $V$, is unchanged
on conjugating the operator by $L$ since the
subgroup of order three is normal there, and is
the identity map on $N$. In both cases centrality
of $N$ gives the asserted invariance. Extending
trivially over $L$ yields a homomorphism $K\to N$
nontrivial on $N\subseteq K'$, a contradiction.
This finishes the induction.
\end{proof}

\begin{corollary}\label{cor:soldouble}
Let $s=[B:F]$, $m=120s$. Along a sequence
$P\to\infty$ suppose there are polynomials of bounded
positive degree $d$, irreducible over $F$, of height
$H$ with $\log(2H)=o(P)$ and coefficients in
$\OO_F$.
Let $E$ be a root field over $F$ and let $M$ be
the Galois closure over $F$ of $EB$. Suppose
$\Gal(M/B)$ is solvable. If the reductions have
at least $m$ distinct roots at all but
$o(\#\mathcal I(P))$ of the primes in $\mathcal I(P)$
with $b_v=2$, then eventually
\[
                      d\ge 360s .
\]
Moreover $B\subseteq E$ and for the quadratic
character $\chi$ of Theorem~\ref{thm:soldist}
we have $(1-\beta_0)P\to0$. At every $g\in G$
with $\chi(g)=-1$ one has $120\mid |K(g)'|$.
The conclusion $d\ge360s$ alone still holds
eventually without a degree bound, by passing
to a bounded-degree subsequence in case of failure.
\end{corollary}

\begin{proof}
Both $[M:F]$ and $[M:E]$ are bounded and
\eqref{eq:soldiscr} holds by the same integral
basis bound as in Corollary~\ref{cor:oversmall}.
Reductions are good throughout the interval for
large $P$. By Lemma~\ref{lem:fixedinterval} below,
the proportion with $b_v=2$ tends to $1/m$.
Thus $\langle R_E\mathbf1_{\{b=2\}}\rangle_P\ge
1-o(1)$. Theorem~\ref{thm:overfield} applies
with $\epsilon_P=0$. In particular $B\subseteq E$
and the stated real zero occurs. By uniqueness
it is the zero used in Theorem~\ref{thm:soldist},
taking $\Delta=c_\eta/\mathcal H(M)$, so
$e_0,e_4\to1$ by the ratio bound there.
By Corollary~\ref{cor:sharpfield} the full mean of $R_E$
is at most $1+o(1)$. Consequently outside a set
of size $o(\#\mathcal I(P))$ the following equality
holds on the interval:
\begin{equation}\label{eq:soleq}
         R_E(v)=m\mathbf1_{\{b_v=2\}}.
\end{equation}
Indeed the negative part of the difference has
mean $o(1)$ by hypothesis, hence so does the
positive part, and the entries are integers.

Write $\Gamma=\Gal(M/F)$, $H_0=\Gal(M/E)$,
and let $T$ denote the permutation character on
$\Omega=\Gamma/H_0$, a set of size $d$. For
$u$ in $B$ of relative degree one over $v$ we have
$T(\Frob_u)=R_E(v)$ and $\tr(\pi_{B,u})=b_v$.
The other primes of $B$ are negligible in the counts.
Thus \eqref{eq:soleq} holds also with these two
quantities substituted.

We need the ordinary Frobenius proportions on $G$
also for functions of $T$. For every class function
$f$ bounded by one we have
\begin{equation}\label{eq:solordinary}
   \sum_{t\in\mathcal T}\mathcal A_P(t,f)
       =\langle f,1\rangle_G-e_0\langle f,\chi\rangle_G
                             +o(1).
\end{equation}
Indeed Theorem~\ref{thm:sharpclass} below with base
$B$ gives this estimate. The retained zero is
$\beta_0$ since $P(1-\beta_0)\to0$, and its
character is the same by the descent in
Lemma~\ref{lem:overdescent}. The normalizations by
the prime counts of $F$ and $B$ have ratio $1+o(1)$
by Corollary~\ref{cor:sharpfield}.

For $g$ with $\chi(g)=-1$ the part $X_g$ lies
in $\{\chi=-1\}$. Thus \eqref{eq:solordinary}
applies both to $\mathbf1_{X_g}$ and to the indicator
of those elements of $X_g$ where $T\notin\{0,m\}$.
By \eqref{eq:soleq} and bounded order, the latter
set is empty for large indices. Applying
\eqref{eq:solordinary} instead on $X_g\cap\{T=m\}$
and comparing with \eqref{eq:soltwo} on $X_g$ gives
\[
       \frac{\#\{y\in X_g:T(y)=m\}}{|X_g|}
                         =\frac1{120}+o(1).
\]
All sets used here can vary with the index, with
uniform errors. The equality is therefore exact
for large indices by bounded denominators.

Every conjugate coset forming $X_g$ has the same
proportion by conjugation, and distinct ones are
disjoint. Consequently
\begin{equation}\label{eq:solorbit}
             T(y)\in\{0,m\}\quad(y\in gK'),\qquad
           \frac{\#\{y\in gK':T(y)=m\}}{|K'|}
                      =\frac1{120}.
\end{equation}
This proves $120\mid |K'|$.

The average of $T$ on $gK'$ equals $s$ by
\eqref{eq:solorbit}. It counts precisely the orbits
of $K'$ in $\Omega$ that $g$ preserves. Indeed
an orbit not preserved gives no fixed points, and
on a preserved orbit of size $u$ each point is
fixed by a fraction $1/u$ of the coset by
transitivity. As $K=\langle g,K'\rangle$, each
preserved orbit is $K$-invariant. Its individual
average is one, yet it can contribute only on the
fraction $1/120$ of the coset from \eqref{eq:solorbit}.
In particular $u\ge120$.

On this orbit $K$ is transitive, $K'$ is transitive,
and $g$ normally generates $K$. Since $u>4$,
Lemma~\ref{lem:third} shows that the proportion
of $gK'$ contributing a fixed point on the orbit
is at least $3/u$. Thus $u\ge360$ by
\eqref{eq:solorbit}. The $s$ preserved orbits
are disjoint, proving $d\ge360s$.
\end{proof}

\paragraph{An equality case for the group estimate.}
Let $C=\Z/120$ and
\[
 V=\{(x_1,x_2,x_3)\in C^3:x_1+x_2+x_3=0\},
                \qquad K=V\rtimes S_3.
\]
Permute three copies of $C$ by $S_3$ and translate
them by the three coordinates. Then $K'=V\rtimes A_3$.
Indeed commutators with a transposition give all
translations of the form $(x,-x,0)$ in its two
positions, by varying the coordinate difference,
and these generate $V$ upon permuting the positions.
This also proves that any odd $g$ normally generates
$K$. Its normal closure contains these commutators
and all their conjugates, and maps onto $S_3$.
In particular $K(g)=K$ since a subnormal subgroup
containing $g$ must contain it in the last normal
step, and then successively at every step.
The derived group is transitive. Each odd element
fixes points on just the unmoved block if its
translation there is zero, and otherwise fixes
none. On the odd coset the probability of the
first alternative is $1/120$, and then there
are $120$ fixed points. Taking the product with
a cyclic group of order $s$ acting regularly
gives a transitive action of degree $360s$.
For the subgroup $K$ over the cyclic quotient
the fixed counts are multiplied by $s$, giving
\eqref{eq:solorbit} exactly. This example concerns
only the finite group restriction.

\section{A lattice criterion and the strip estimates}\label{sec:lattice}
\sectionopening{In this section, we relate the polynomial criterion to an upper bound for a mixed prime sum. We prove a criterion for a match on one interval at a time by lattices (Theorem~\ref{thm:latmix}) and refine it by two partitions and reductions to prescribed depths (Proposition~\ref{prop:twopart} and Theorem~\ref{thm:twopart}).
\par
An example shows that the obstruction persists under lower bounds for the heights of all rational subspaces (Proposition~\ref{prop:margslope}). We then estimate the two strip sums (Proposition~\ref{prop:costmix}), give a sufficient condition for them by a positive measure (Proposition~\ref{prop:prem}) and recover the column bound from first powers (Proposition~\ref{prop:colrecover}).}
\subsection{A lattice criterion on one interval at a time}
\label{ssec:latmix}
\sectionopening{In this subsection, we translate the polynomial criterion into conditions on subspaces chosen separately on each interval. Theorem~\ref{thm:latmix} states the equivalence for fixed compact data.}

We connect the polynomial criterion to an upper bound
for a mixed prime sum. We exhibit
separately the arithmetic content of that bound.
One needs reductions in which two subspaces meet
often, together with an upper estimate for their
heights. By determinants and explicit graph
subspaces we compute the least possible bound exactly.
No construction of the subspaces from a general
eigenform is asserted.

\begin{lemma}\label{lem:fixedinterval}
Let $\pi$ be of type \eqref{eq:infty} with no
solvable match, and suppose \eqref{eq:fivemoduli}
holds. For any fixed $l>0$ we have
\[
  \frac{\#\{v\in\mathcal I(P):b_v=2\}}
       {\#\mathcal I(P)}
              \ \longrightarrow\ \frac1{120[F_\omega:F]}.
\]
\end{lemma}
\begin{proof}
Use Proposition~\ref{prop:movingsharp} with $E=F$,
so $B=F_\omega$ is fixed. In \eqref{eq:movformula}
the zeros contribute $o(e^P)$ in absolute value,
including the real ones, by dominated convergence.
Indeed each $\Re\rho<1$, and $|W(\rho)|$ is
summable by rapid decay and \eqref{eq:movcount}.
Thus \eqref{eq:movingexplicit} is an asymptotic
equality with additive error $o(e^P)$. In the
sum for \eqref{eq:sharp120}, terms with $k f(w/v)\ge2$
for $w\mid v$ contribute $o(e^P)$ by bounded good
roots. For example there are $O(P)$ exponents to
consider and $O_F(e^{P/2})$ possible $v$, with
weight $O(P)$ per term. Fixed bad primes were
already treated there.

The remaining nonzero terms are precisely the
degree-one lifts of $v$ with $b_v=2$, counted with
multiplicity $[F_\omega:F]$ and weight
$120\log q_v$ before smoothing. In fact relative
degree one here means complete splitting, and
$b_v=2$ implies $d_v=1$. Smooth upper and lower
approximations to the interval indicator now give
the assertion since $\log q_v=P+O_l(1)$ there.
\end{proof}

Retain the compact group, projection, finite image
and notation $N,m,A$ of Subsection~\ref{ssec:overlap}.
We assume that $\pi$ has type \eqref{eq:infty} and
has no solvable match. Then
\[
              m=120[F_\omega:F].
\]
Indeed the proof of Corollary~\ref{cor:kronA5}
uses the algebraicity hypothesis only to obtain
finiteness. It gives projective image $A_5$ here,
and hence \eqref{eq:fivemoduli}. By \textup{(L2)}
every conjugacy class of the finite image occurs
among the good elements, so the determinant image
has order $[F_\omega:F]$ by Chebotarev and
\textup{(L1)}. The group order calculation is given
at the start of Subsection~\ref{ssec:binarycandidate}
below. Thus Lemma~\ref{lem:fixedinterval} supplies
an interval density $1/m$ for $A$, an assertion
stronger than a Dirichlet mean alone.

\paragraph{The polynomial data.}
Let $X=e^P$, $l=2/5$ and $\mathcal J=\mathcal I(P)$
for this width. Take a sequence $P\to\infty$ with
irreducible $f=f_P\in\OO_F[x]$ of positive degree
$d$ satisfying
\begin{align}
     d^2\log(2d H(f))&=o(\sqrt X), \label{eq:latheight}\\
   \#\{v\in A\cap\mathcal J:r_f(v)<m\}
                         &=o(\#\mathcal J). \label{eq:latmany}
\end{align}

For $F=\Q$, the root property $\mathrm R(m)$
suffices for both conditions. Use the corresponding data
as $\kappa\to\infty$, noting that $\#W_P/\#\mathcal J$
is bounded by the prime number theorem, and that
$P^2\exp(P/\kappa)=o(\sqrt X)$ along this sequence.
The smaller power of $d$ in \eqref{eq:latheight}
will come from retaining the fraction of Galois
cosets in a stabilizer.

Let $M$ be the splitting field of $f$ over $F$
and let $G=\Gal(M/F)$. A good reduction below
means that the leading coefficient and discriminant
are units at $v$. We have
\begin{align}
 \log d_M/[M:\Q]&\ll_F d\log(2dH(f)), \label{eq:latrd}\\
 \#\{v\in\mathcal J:\text{reduction is bad}\}&=o(\#\mathcal J).
                                                        \label{eq:latbad}
\end{align}
In fact take products of the integral spanning
elements preceding \eqref{eq:smallsubdisc}, now for
all $d$ conjugate fields, and multiply by a fixed
integral basis over $\Q$ of $F$. They span $M$
with conjugates bounded by $O_F(((d+1)H(f))^d)$.
Choose a basis from them. Bounding the determinant
by the product of row lengths gives
\eqref{eq:latrd}, since $[M:\Q]\le [F:\Q]d!$
and the discriminant of this lattice is an
integer square multiple of $d_M$. The resultant
bound in Corollary~\ref{cor:movingroots} gives
$O_F(d\log(2dH(f))/P)$ bad reductions on the
interval, proving \eqref{eq:latbad}.

\paragraph{The two widths and a submodular bound.}
Use the finite quotient
\[
        \Gamma=\operatorname{im}
        \big(K\xrightarrow{\ (\rho,p|_M)\ }
                         \rho(K)\times G\big)
\]
with uniform probability $\mu$, and let $H$ be
the kernel of its projection onto $\rho(K)$.
For a root $x$ of $f$ put
\[
         C=H\cap\{(\gamma,g)\in\Gamma: gx=x\},
                   \qquad j=[\Gamma:C].
\]
For a good reduction let $\theta_v$ be the proportion
of conjugates of the image of $F_v$ lying in $C$.
By transitivity and the Frobenius action on roots,
\begin{equation}\label{eq:latindex}
      \theta_v=\mathbf1_A(v)\frac{r_f(v)}d,
       \qquad d|\rho(\ker p)|\le j\le dm .
\end{equation}
Indeed $H$ is normal and a uniform conjugation
moves $x$ uniformly among all roots. For the index,
the stabilizer of $x$ before intersecting with
$H$ has index $d$ and its first projection contains
$\rho(\ker p)$. The absolute-value bars here denote
cardinality.

\paragraph{The exact index and projective descent.}
Write $E=F(x)$, $L=\overline F^{\,p(N)}$ as in
Subsection~\ref{ssec:persistfields}, and $k=|\rho(\ker p)|$.
For every fixed irreducible $f$ we have
\begin{equation}\label{eq:latdescent}
 \frac jd=k[L:L\cap E],\qquad
 {\cal M}_F(\mathbf1_A(v)r_f(v))=\frac dj .
\end{equation}
Indeed $C$ pulls back to $N\cap p^{-1}(G_E)$.
The stabilizer pulls back to $p^{-1}(G_E)$, whose
image under $\rho$ therefore has order $j/d$.
Modulo $\rho(\ker p)$ this image is the image of
$G_E$ in $G_F/p(N)=\Gal(L/F)$, since
$p^{-1}(p(N))=N\ker p$. Its fixed field in $L$
is $L\cap E$, whether or not $E/F$ is normal.
For the mean, average the indicator of $C$ over
conjugation in $\Gamma$. This gives a class function
of integral $1/j$ whose value at the good Frobenius elements is
$\theta_v$ outside finitely many primes. Apply
\textup{(L2)} and \eqref{eq:latindex}.

Consequently the maximum of these means over fixed
irreducible polynomials is $1/k$. It is attained
exactly when $L\subseteq E$, in particular by an
integral primitive element of $L/F$. In the present
icosahedral case the only possibilities for $k$ are
$1,2,120$. Indeed $\det\rho$ agrees with the pullback
by $p$ of the Galois character defining $F_\omega$
in the arithmetic Frobenius convention. The squared
difference has integral zero by \textup{(L1)} and
\textup{(L2)}, hence vanishes by continuity. Thus
$\rho(\ker p)$ lies in $\mathrm{SU}(2)$ and projects
to a normal subgroup of $A_5$. A trivial projection
leaves only the scalars $\{\pm 1_2\}$. A surjective
projection contains a projective involution, whose
determinant-one lift has opposite eigenvalues and
squares to $-1_2$, giving order $120$ for the subgroup.
These exhaust the possibilities by simplicity.

Thus a fixed mean strictly above $1/120$ is equivalent,
in the sense of existence of such a polynomial, to
factorization of the projectivization of $\rho$ through
$p$. In the same sense a mean strictly above $1/2$ is equivalent to full descent.
In particular the projective criterion leaves open the
central kernel of order two. Neither criterion needs a
hypothesis on zeros. The mean identity itself gives
no uniform estimate on one interval when $f$ varies.

\paragraph{A sign criterion on the projective field.}
Assume now that projective descent holds and let $P_0/F$
be the resulting $A_5$-extension. Then $k=1$ or $2$.
On $K_0=p^{-1}(G_{P_0})$ write $\rho(z)=\lambda(z)1_2$.
This defines a finite character invariant under conjugation
by $K$. In particular $b_v/2$ is a root of unity at good
primes split completely in $P_0$.

For any continuous finite character $\chi$ of $G_{P_0}$,
form the mean
\begin{equation}\label{eq:signcriterion}
 D(\chi)=\lim_{\sigma\downarrow1}\frac{1}{L_\sigma}
 \sum_{v\ {\rm split\ in}\ P_0}\;
 \sum_{w\mid v}\mathbf1_{\{b_v/2=\chi(\Frob_w)\}}q_v^{-\sigma},
\end{equation}
omitting the finitely many bad or ramified primes.
The normalization gives total mass one by Chebotarev.
We claim that
\[
 D(\chi)=\frac1{|\operatorname{im}
                 (\lambda/(\chi\circ p)|_{K_0})|}.
\]
Indeed let $h$ be the indicator on $K_0$ of equality of
the two characters, extended by zero to $K$. The sum
$\sum_{x\in K/K_0}h(x^{-1}zx)$ is independent of the
representatives and is a continuous class function.
At $z=F_v$ it vanishes unless $v$ splits completely.
In the split case the cosets correspond to the primes
$w$ above $v$, and conjugating the Frobenius lift by
$x$ gives the Frobenius at the corresponding prime,
up to inertia and conjugation in $G_{P_0}$. Thus the
sum is the inner count in \eqref{eq:signcriterion}.
By \textup{(L2)} its mean is $60\int_K h\,d\mu$,
the normalized measure of the kernel on $K_0$,
as asserted.

Hence a match exists exactly when some $D(\chi)>1/2$,
and that character then gives $D(\chi)=1$. Indeed
equality of the characters kills $\ker p$ under $\rho$.
Conversely if $\rho$ descends, its scalar restriction
gives $\chi$. If $k=2$, the ratio character takes the
value $-1$ on some element of $\ker p$, so no choice
of $\chi$ gives $D(\chi)>1/2$. No lift of the projective
representation was used in defining $D(\chi)$.

\paragraph{A weak comparison without prescribed infinite factors.}
In fact a match exists if and only if there is a unitary
isobaric sum $\Sigma$ of rank two over $P_0$ such that
\begin{equation}\label{eq:projectiveweak}
 \limsup_{\sigma\downarrow1}\frac{1}{L_\sigma}
 \sum_{v\ {\rm split\ in}\ P_0}\;
 \sum_{w\mid v}\mathbf1_{\{b_w(\Sigma)=b_v\}}q_v^{-\sigma}
 >\frac12 .
\end{equation}
Here $b_w(\Sigma)$ denotes the sum of the two good roots.
A match supplies two copies of its scalar character over
$P_0$ by the reciprocity convention in
Subsection~\ref{ssec:descent}. Conversely, on every
agreement the squared absolute trace is four, and $q_w=q_v$.
If $\Sigma$ were cuspidal, its entire second moment would
be one by Lemma~\ref{lem:means}, bounding the displayed
upper limit by $1/4$. Hence $\Sigma$ is a pair of unitary
Hecke characters. Equality in the triangle inequality
forces both uniformizer values at every agreement to be
$b_v/2$.

Let $n$ be the order of the image of $\lambda$, and let
$\eta$ be either character of the pair. Then $\eta^n$
takes the value one at all agreements. If $\eta^n$ were
nontrivial, Lemma~\ref{lem:means} over $P_0$ would give
\[
 {\cal M}_{P_0}\left(
 \left|\frac{1+\eta_w(\varpi_w)^n}{2}\right|^2
 \right)=\frac12 .
\]
The nonnegative summand is one at every agreement,
contradicting \eqref{eq:projectiveweak}. Thus $\eta$
has finite order. Its Galois character $\chi$ satisfies
$D(\chi)>1/2$, giving descent. Both characters therefore
pull back to $\lambda$ and coincide by surjectivity.
This argument uses traces only at split primes.
In particular, the existence of a unitary isobaric base
change with the residue-degree power rule at almost all
places would suffice. Constructing it for this nonsolvable
extension is still required if one uses that route.

\paragraph{A converse criterion with poles on the boundary.}
One can seek the comparison in \eqref{eq:projectiveweak}
by twisted functional equations. The following reduction
needs no list of exceptional twists.
Write $D=P_0$ in this paragraph. Suppose we have a restricted
tensor product $\tau$ of irreducible admissible generic local
representations of $\GL_2$ over $D$, with automorphic central
character and infinite factors of type \eqref{eq:infty}.
At almost all $w\mid v$ assume its good roots are the roots
of $\pi_v$ raised to $f(w/v)$. These have modulus one by
\textup{(L1)}. Make the following analytic assumptions.
\begin{enumerate}
\item For every unitary Hecke character $\xi$ of $D$ the
completed standard product of $\tau\otimes\xi$ and the
corresponding dual product converge absolutely sufficiently
far to the right, continue meromorphically and satisfy
the functional equation with the product of the local
epsilon factors as in \cite[Theorem~1.1, p.~987]{BK}.
The omitted local factors outside the good Euler product,
including the infinite ones, are holomorphic and nonzero
on $\Re s\ge1$ for both products.
\item For $\xi$ unramified at the finite places the completed
products are quotients of entire functions of finite order
and all poles lie on $\Re s=0,1$.
\end{enumerate}
Then $\pi$ has a match. These hypotheses concern the
local product over $D$. For instance a proposed argument
by induction of characters would have to establish the
analytic assertions, including the local constants.

To prove this, write $a_w$ for the good trace of $\tau$
and $\nu$ for the idele norm of $D$. For each unitary
$\xi$ unramified at the finite places put
$m_\xi=-\operatorname{ord}_{s=1}\Lambda(s,\tau\otimes\xi)$.
We have
\begin{equation}\label{eq:boundarybudget}
 {\cal M}_D(a_w\xi_w(\varpi_w))=m_\xi,\qquad
 \sum_{\xi\in J}|m_\xi|^2\le4
\end{equation}
for every finite set $J$ of distinct such characters.
Indeed the logarithm of the good Euler product along
$\sigma>1$ differs from the first prime sum by $O(1)$,
since $|a_w|\le2$ and the higher powers are bounded
in total by $4\sum_w q_w^{-2}$. At $1$ its logarithm
is $m_\xi L_\sigma+O(1)$ by meromorphy and the local
nonvanishing assumption, choosing a continuous branch
on the real interval. This gives the first assertion.
By Lemma~\ref{lem:means} the characters are orthonormal
in this mean. Expand the nonnegative square of
$a_w-\sum_{\xi\in J}m_\xi\overline{\xi_w(\varpi_w)}$
and use $|a_w|^2\le4$ to obtain the inequality.
It holds likewise for the dual.

Consequently at most four characters give a pole at
one, each of order at most two. The functional equation
gives the same bounds at zero by inversion of characters
and passage to the dual. Fix any good prime $w_0$ of $D$.
For $c=0,1$ let $J_c$ consist of the finite-place
unramified unitary characters giving a pole at $c$.
Use the nonzero polynomial
\[
 Q(Z)=\prod_{c=0,1}\prod_{\eta\in J_c}
      (Z-\eta_{w_0}(\varpi_{w_0})q_{w_0}^{1/2-c})^2 .
\]
A pole at $c+it$ for $\xi$ gives a pole at $c$ for
$\eta=\xi\nu^{it}$ since $\nu_{w_0}(\varpi_{w_0})=q_{w_0}^{-1}$.
Thus $Q(\xi_{w_0}(\varpi_{w_0})q_{w_0}^{1/2-s})$
cancels it with the required multiplicity. The resulting
entire products have finite order by the quotient argument
in Proposition~\ref{prop:twists}.

The monomials correspond to powers of $w_0$ dividing
$w_0^{\deg Q}$. Hence this single polynomial meets the
coefficient condition of \cite[Theorem~1.1, p.~987]{BK}.
The pole separation for the infinite factors and their
unitary twists is exactly the calculation in
Proposition~\ref{prop:twists}, including the correction
\cite[pp.~675--676]{BKc}. The theorem makes $\tau$
automorphic. Its central character is unitary since it
has modulus one at the good primes, by the norm-power
argument of that proposition. Thus a cuspidal outcome
is unitary. In the noncuspidal case the same argument
there with \cite[Theorem~10.10, p.~218]{JL} gives a pair
of unitary characters with the good roots of $\tau$.
Either outcome supplies \eqref{eq:projectiveweak} with
limit one, as required.

\paragraph{Induction of characters suffices.}
Keep the compact data and projective descent above and
write $D=P_0$. By \cite[Theorem~1.1(2)]{CompBI},
for every unitary Hecke
character $\xi$ of $D$ there is a unitary isobaric sum
$S_\xi$ over $F$ whose local parameters at \emph{every}
place $v$ have direct sum
\begin{equation}\label{eq:lineindprojective}
             \bigoplus_{w\mid v}
        \Ind_{W_{D_w}}^{W_{F_v}}\xi_w .
\end{equation}
Here the characters are viewed on Weil groups by local reciprocity, with
the geometric convention of Proposition~\ref{prop:lfn}
throughout the calculation of local factors.
This is induction of lines in degree
$60$. We prove that it implies a match, without presupposing
base change of $\pi$.

Write $V_v$ for the parameter of $\pi_v$. Take $\tau_w$
with parameter $V_v|_{D_w}$, retaining the monodromy
operator. At infinity restriction preserves
\eqref{eq:infty}, since both real signs become trivial
over $\C$. At finite places use
\cite[Theorems~1.2.2--1.2.3, pp.~13--14, and
(4.3.7), p.~46]{Wed}. To verify genericity, write the
parameter in Weil group times $\mathrm{SL}_2$ notation.
The real exponents of its bounded Weil blocks lie
strictly between $-1/2$ and $1/2$, by the local exponent
argument of Proposition~\ref{prop:lfn} and the tempered
dictionary in (4.3.7) just cited. Restriction preserves
the exponents since the normalized Weil norms restrict
to one another.

The endomorphism parameter has exponents
given by differences, strictly greater than $-1$.
A block of exponent $u$ with $\mathrm{SL}_2$ factor of
dimension $a$ has standard factor on the highest weight
line shifted by $u+(a-1)/2$, by the definition on the
kernel of monodromy. Its poles thus have real part
at most $-u$. The endomorphism factor is regular at one,
giving genericity by Theorem~1.2.3(3). The standard
factors of the restriction and its dual, also after
unitary twists, are nonzero and regular on $\Re s\ge1$.
The same follows at infinity from the gamma factors above.
The central character is the norm pullback of $\omega$
by determinant compatibility and reciprocity. These
local representations are unramified almost everywhere,
with the required powers of the roots by restriction of
Frobenius. They therefore define the required generic
restricted product.

Fix $\xi$ and put $U_w=(V_v|_{D_w})\otimes\xi_w$.
The tensor identity identifies the tensor of $V_v$
with \eqref{eq:lineindprojective} with the sum of
the inductions of $U_w$. Indeed in the function model
$f(hg)=h f(g)$ the map sends $z\otimes f$ to
$g\mapsto gz\otimes f(g)$, an isomorphism on each
coset. It respects the extra $\mathrm{SL}_2$ action.
Consequently
\[
   L(s,\pi\times S_\xi)=\prod_w L(s,U_w),
\]
including the infinite places and with no conductor powers
absorbed in $L$. Here we use the pair compatibility in
\cite[Theorem~1.2.2(2), p.~13]{Wed} and the definitions
in \cite[Lecture~8, pp.~62--63]{CogdellFields}.
At a finite place take the kernel of
monodromy first. In the induced Weil model the evaluation
of inertia invariants on coset representatives gives
$f(w/v)$ copies of the invariants under inertia upstairs.
Indeed the inertia orbits on cosets are indexed by
Frobenius powers modulo $f(w/v)$, and a value on one
representative must be fixed by the inertia stabilizer.
Frobenius cycles the copies with return map Frobenius
upstairs. The determinant on a cycle with return map $T$
is $\det(1-q_v^{-sf(w/v)}T)$, by block elimination.
This proves the equality even at ramified places.
For $\C/\R$ each inducing line of angular weight $m$
and norm exponent $it$ contributes
$\Gamma_\C(s+|m|/2+it)$ on both sides, by
\cite[pp.~402--406]{Knapp}. At $m=0$ the two real
factors multiply by the duplication formula. The same
argument applies to the dual.

Fix a nontrivial additive character $\psi$ of $\A_F/F$
and use its trace pullback upstairs, with self-dual
measures. Define
\[
 c_{w/v}(s)=
 \frac{\varepsilon(s,\Ind_{W_{D_w}}^{W_{F_v}}1,\psi_v)}
      {\varepsilon(s,1,\psi_v\circ\operatorname{Tr}_{D_w/F_v})}.
\]
Induction in dimension zero applied to $U_w-2\cdot1$
gives the factor $c_{w/v}(s)^2$ in passing from the
epsilon factor of $U_w$ to that of its induction
\cite[Appendix~A.2, (A.2.2)--(A.2.3), p.~117]{HarrisIHP}.
The product of the $c_{w/v}$ over all $w$ is one.
Indeed the permutation representation on embeddings
of $D$ has completed Artin product equal to the completed
zeta product of $D$ by the same local calculation.
Divide their functional equations, using
\cite[(A.2.1), p.~117]{HarrisIHP} for the permutation
representation and the trivial line upstairs. Both
dual products agree as well, so the quotient of the
global epsilon factors is identically one.

Finally apply \cite[Theorems~9.1--9.2, p.~74]{CogdellFields}
to $\pi$ and each unitary cuspidal summand of $S_\xi$,
interchanging the factors to put the larger rank first.
The global epsilon factor is the product of the local
ones \cite[(A.2.4), p.~118]{HarrisIHP}, hence the one
required upstairs by the preceding calculation.
The only possible poles are on $\Re s=0,1$, and only
equal ranks can contribute. The products are quotients
of entire functions of finite order by
\cite[Theorem~3.1, p.~6]{Thorner}, shifting $s$ by
an imaginary constant to restore the removed unitary
norm twists and removing the polynomial and exponential
completion factors there. Thus all hypotheses used for
\eqref{eq:boundarybudget} hold. This proves the implication.
By \cite[Theorem~1.1(2)]{CompBI}, \eqref{eq:lineindprojective} exists for all
$\xi$, including those of infinite order. The permutation representation alone corresponds
only to $\xi=1$.

\paragraph{Weak induction of lines suffices.}
In \eqref{eq:lineindprojective} it suffices to prescribe
the parameters at almost all finite places. We prove this
without identifying the full local induction at the omitted
places. Fix one $\xi$, write $A_v$ for the actual direct
sum of parameters of $S_\xi$ and $B_v$ for the proposed
sum in \eqref{eq:lineindprojective}. Write $S$ for a finite
exceptional set including infinity. All gamma factors use
the convention of Proposition~\ref{prop:lfn}.

\emph{Auxiliary functional equations.}
Let $T$ be a finite-image representation of $G_F$ of
dimension one or two with solvable image, taken in the
geometric convention. Both $T$ and its restriction to
$G_D$ have unitary automorphic realizations with the
prescribed parameters everywhere. For a sum of lines
use reciprocity. In the irreducible case use
Langlands--Tunnell as in Section~\ref{sec:split} and
Lemma~\ref{lem:fwdallv}, dualizing the Galois representation for
the change of convention. This applies separately over
each field, since a subgroup of a solvable group is solvable.
Consequently
\begin{equation}\label{eq:smalltestgamma}
  \prod_{v\in S}\gamma(s,A_v\otimes T_v,\psi_v)
   =\prod_{v\in S}\gamma(s,B_v\otimes T_v,\psi_v).
\end{equation}
Indeed the first product comes from the Rankin--Selberg
functional equations over $F$. For the second use the
standard functional equations over $D$ for the restriction
twisted by $\xi$. The local induction and global cancellation
calculation following \eqref{eq:lineindprojective} applies
with exponent $\dim T$ in place of two. Dividing cancels
the factors off $S$, including at any auxiliary ramification
of $T$. The same identity holds after twisting $T$ by
any finite-order global character.

We have $\det A_v=\det B_v$ everywhere. Indeed take
$T=1$ and repeat \eqref{eq:smalltestgamma} with
$\psi(ax)$ for any $a\in F^\times$. The local change
in a gamma factor is the determinant evaluated at $a$
times a norm power depending only on the rank and $s$,
by \cite[(3.6.6), p.~17]{TateNT} applied after the
norm shift. The monodromy correction is independent of
the additive character. The ranks agree, so the product
over $S$ of the determinant ratios is one on $F^\times$.
Weak approximation \cite[Theorem~7.20]{ANT} and continuity
give the assertion one place at a time.

\emph{Isolating the finite places.}
At a finite $v\in S$, twist the two parameters in
\eqref{eq:smalltestgamma} by the same sufficiently
ramified finite-order local character. The resulting
gamma factors agree. In fact the two Weil representations
have equal dimension and determinant. Their inertia
invariants and those of their duals disappear by the
open-kernel argument in Proposition~\ref{prop:lfn}.
Thus both the Euler factors and the monodromy corrections
are trivial. The remaining epsilon factors agree by
Deligne's twisting formula as recalled in
\cite[p.~10, formula immediately before Proposition~3.3]{CSTstab}.
Here one applies the formula to the Weil representations
themselves, before taking any exterior powers.

Choose these twists simultaneously at all finite places
in $S$, trivial at infinity, by \cite[Theorem~2.2, p.~7]{WangGW}
as in Lemma~\ref{lem:solvglobal}. Thus the two products
in \eqref{eq:smalltestgamma} agree over infinity alone.
Repeating with the twist trivial also at a chosen finite
$v\in S$ gives equality at that place alone. This works
for every $T$ under consideration. At infinity we may
in particular take any tuple of signs at the real places,
trivial at the complex ones, by globalizing the signs
by the same theorem. Using the two tuples of
\eqref{eq:infty} and multiplying yields equality of
the archimedean gamma products against $V_v$.

\emph{From the auxiliary parameters to the required pair.}
At a finite place we now have equality of gamma factors
against every finite-image two-dimensional local parameter
with zero monodromy by Lemma~\ref{lem:solvglobal}, and
against every finite-order line by Grunwald--Wang.
The line assertion extends to every quasicharacter by
translation of $s$, since its restriction to units has
finite order and we may first extend that restriction
by value one on a uniformizer. If the Weil part of
$V_v$ is irreducible it has finite image. Indeed a power
of Frobenius centralizes inertia and is scalar by Schur's
lemma, with finite-order determinant by
Lemma~\ref{lem:infcentral}. The parameter then extends
to the local Galois group as in the proof of
Theorem~\ref{thm:tracelocal}, and its monodromy is zero
since the kernel of monodromy is a nonzero invariant
space. Otherwise its semisimple Weil part is a sum of
two lines.

For the latter case gamma factors may be calculated
after forgetting monodromy, even in the tensor product.
Indeed use \cite[(4.1.6), pp.~20--21]{TateNT}.
On inertia invariants take Frobenius eigenvector chains
for the nilpotent operator, possible since Frobenius
is semisimple and the operator sends the $z$-eigenspace
to the $q_v^{-1}z$-eigenspace. One can choose a homogeneous
Jordan basis by taking eigenvector bases in the successive
quotients of $\ker N\cap\operatorname{im}N^j$ by
$\ker N\cap\operatorname{im}N^{j+1}$ and lifting each
vector through $N^j$ in its prescribed eigenspace.
For each link $z\to q_v^{-1}z$ put $X=q_v^{-s}$.
Restoring monodromy deletes the source from the standard
factor and the dual of the target from the dual factor,
and contributes the determinant correction $-zX$.
The ratio of gamma factors for this link is
\[
       (-zX)\frac{1-q_v^{-1}(q_v^{-1}z)^{-1}X^{-1}}
                      {1-zX}=1 .
\]
This proves the assertion and hence the equality of
gamma factors against $V_v$ at every finite place.

\emph{Separation of the standard factors.}
For the irreducible finite-image auxiliary parameter and for a unitary
line, both tensor parameters have standard and dual poles
strictly to the left of $1/2$. This follows from the
strict local exponent bound in Proposition~\ref{prop:lfn}
for each cuspidal summand, since the auxiliary parameter is bounded
and $B_v$ is induced from unitary characters. Thus the
gamma equality gives equality of standard factors and
of dual factors by pole separation and constant term one,
as in that proposition. For two lines with zero monodromy
apply this first to their unitary parts, then translate
each equality separately.

If $V_v$ has nonzero monodromy,
it is the two-dimensional special block with unitary
Weil character, by its unitary determinant. Tensoring
only changes the $\mathrm{SL}_2$ blocks and twists by
a unitary character, so the same strict pole separation
applies directly. At infinity the two tuples of signs
preserve the exponent bound. The gamma product equality
there similarly gives equality of the standard products
and their duals by the gamma divisor argument of
Proposition~\ref{prop:lfn}, using the pair definitions
in \cite[Lecture~8, pp.~62--63]{CogdellFields}.
Consequently the epsilon products agree as well.
This supplies exactly the comparisons needed in the
proof following \eqref{eq:lineindprojective}. Applying
\cite[Theorem~1.1(2)]{CompBI} gives the weak inductions
for all unitary characters of $D$.

\paragraph{Changing the field in the converse argument.}
For a finite extension $D/F$ of degree $d$, let
$\mathcal I_1(D/F)$ mean that every unitary Hecke
character of $D$ has a weak unitary isobaric induction
to $F$ of rank $d$. At almost every finite $v$ the
required roots are, with multiplicities,
\[
 \bigcup_{w\mid v}\{z:z^{f(w/v)}=\xi_w(\varpi_w)\}.
\]
This is precisely the good part of
\eqref{eq:lineindprojective}, by the cycle calculation
there. We first record an implication independent of
the compact group, for any unitary cusp $\pi$ of type
\eqref{eq:infty}:
\begin{equation}\label{eq:lineweakbc}
 \mathcal I_1(D/F)\quad\Longrightarrow\quad
 \text{$\pi$ has a weak unitary isobaric base change to $D$.}
\end{equation}
In the cuspidal case it has type \eqref{eq:infty}.
We give the changes needed in the preceding argument.

Neither normality of $D/F$ nor the degree entered the
local comparisons. The permutation representation uses
the set of embeddings even in the nonnormal case.
The solvable auxiliary representations restrict to
solvable ones over any $D$. Thus the construction through
\eqref{eq:smalltestgamma} and the ensuing factor comparisons
still apply. Finiteness of the central character follows
from Lemma~\ref{lem:infcentral}. To replace the use of
\textup{(L1)}, at the good places put
$a_w=\alpha_v^{f(w/v)}+\beta_v^{f(w/v)}$ and
$\theta=1/9$ as in Lemma~\ref{lem:means}.
Then
\begin{equation}\label{eq:fieldbudget}
 \limsup_{\sigma\downarrow1}\frac1{L_\sigma}
            \sum_w |a_w|^2q_w^{-\sigma}\le d .
\end{equation}
Indeed places of relative degree one contribute at
most $d$ times the second moment downstairs, and the
remaining unnormalized sum is at most
$4d\sum_v q_v^{-2(1-2\theta)}<\infty$.
The dual satisfies the same bound. Cauchy--Schwarz gives
absolute convergence of the first prime sums for
$\sigma>1$, and the logarithmic terms of higher degree
are bounded in total near one by a constant times
$\sum_w q_w^{-2(1-\theta)}$. Thus the proof of
\eqref{eq:boundarybudget} works with $d$ in place of
four, using the upper limit in the square estimate.
Replace the exponent two in $Q$ by $\lceil\sqrt d\rceil$.
The converse theorem again makes the restricted product
automorphic, with the prescribed infinite factors.

Its central character is the unitary norm pullback.
If the result is noncuspidal, the two quasicharacters
therefore have opposite real exponents. If their absolute
exponent were $c>0$, the reverse triangle inequality
would give $|a_w|\ge q_w^c-q_w^{-c}$ at almost all $w$.
Taking any fixed lower bound on this expression outside
a finite set contradicts \eqref{eq:fieldbudget} as the
bound tends to infinity. Thus the pair is unitary.
This proves \eqref{eq:lineweakbc} without a temperedness
hypothesis on the good roots.

\paragraph{A quintic induction in place of rank sixty.}
Return to the compact hypotheses and projective descent.
Take $D=P_0^{A_4}$ for a point stabilizer in $A_5$.
By \cite[Theorem~1.1(2)]{CompBI}, $\mathcal I_1(D/F)$ holds, now in rank
five. Apply \eqref{eq:lineweakbc} and then cyclic base
change over $D$ along the tower corresponding to
$A_4\supset V_4\supset C_2\supset1$, with $V_4$ the
Klein four group. The indices are $3,2,2$, each subgroup
normal in its predecessor. By the cyclic results in
Subsection~\ref{ssec:descent}, pairs lift by norm pullback
and unitary cusps lift to unitary cusps or pairs.
The powers of the good roots compose by multiplicativity
of residue degrees. Over $P_0$ this gives
\eqref{eq:projectiveweak} with limit one.
Five is the least possible degree of a nontrivial
intermediate field over $F$: an action on fewer than
five cosets would give a nontrivial homomorphism from
the simple group $A_5$ to a group of order at most $24$.

\paragraph{Two inductions without a compact parameter.}
Let $\pi$ be a unitary cusp of type \eqref{eq:infty}
without a solvable match. Let $P/F$ be any $A_5$-extension
and $D_5,D_6$ its fields of degrees five and six fixed
respectively by a point stabilizer and the normalizer
of a subgroup of order five. By \cite[Theorem~1.1(2)]{CompBI},
$\mathcal I_1(D_i/F)$ holds for $i=5,6$. Then $\pi$ has a
match with projective field $P$ if and only if
\begin{equation}\label{eq:twoindmass}
 \limsup_{\sigma\downarrow1}\frac{60}{L_\sigma}
 \sum_{v\ {\rm split\ completely\ in}\ P}
             |b_v|^2 q_v^{-\sigma}>1 .
\end{equation}
In that event the limit is four, since the matching
matrices at split primes are scalar and the normalized
split mass tends to one. This also proves necessity.

For sufficiency use \eqref{eq:lineweakbc} for both fields.
If the result over $D_i$ is a cusp, the quantity
$C_P$ of Proposition~\ref{prop:split2} over $D_i$
is greater than one. Indeed each split $v$ supplies
$i$ primes of norm $q_v$ with trace $b_v$, each
weighted by $[P:D_i]=60/i$. Both groups over $D_i$
are solvable, the second one being dihedral of order
ten. We obtain a finite representation $T_i$ over
$D_i$ matching the good roots and abelian on $G_P$.
For a pair, both characters are unitary by
\eqref{eq:fieldbudget}. The converse theorem
realizes the local product at infinity as well, so the
two inducing characters are trivial on the connected
infinite multiplicative groups by \eqref{eq:infty}
and the uniqueness argument of
Proposition~\ref{prop:split2}. Its finite-order argument
then applies, and the pair gives $T_i$ by reciprocity.

To see the gluing directly, work in a common finite
Galois quotient containing the data of $P$ and both
$T_i$, taking normal closures. Write $J_i$ for the
subgroup fixing $D_i$ and $\psi$ for an order-three
character of $A_4/V_4$ inflated to $J_5$. Form
\[
 t=\Ind_{J_6}\tr T_6-\Ind_{J_5}(\psi\tr T_5)
\]
with both inductions to the common group. The same
difference with the $T_i$ replaced by trivial lines
is one by \eqref{eq:fiveandsix} below (there the
subscripts refer to subgroup orders of cycles, not
field degrees). For $g=\Frob_v$ good and $j=1,2$,
a coset fixed by $g^j$ belongs to a $g$-orbit of length
$f\mid j$. It corresponds to a place of residue degree
$f$, at which the two roots are $\alpha_v^f,\beta_v^f$.
Thus the trace contributed before the character weight
is $\alpha_v^j+\beta_v^j$, using the $(j/f)$-th power
of the upstairs Frobenius. Factoring this out gives
$t(g^j)=\alpha_v^j+\beta_v^j$. The induction dimensions give $t(1)=2(6-5)=2$.
By Lemma~\ref{lem:means} and Chebotarev the character
norm squared is one. Integral multiplicities and
positive degree give an irreducible character, and
$(t(g)^2-t(g^2))/2=d_v$ gives the determinant.
Lemma~\ref{lem:fwdallv} yields a match.

On $G_P$ both induced terms restrict to sums of lines:
each is a sum over cosets of conjugates of an abelian
restriction. Hence the actual representation there has
only one-dimensional constituents by character
orthogonality. Its projective image on $G_P$ is abelian
and normal in the nonsolvable projective image $A_5$
by the classification used in Theorem~\ref{thm:induction}.
It is therefore trivial, and the surjection from
$\Gal(P/F)$ onto that projective image is an isomorphism.
This finishes the proof. The two weak inductions hold by \cite[Theorem~1.1(2)]{CompBI}.
The criterion does not construct a field satisfying \eqref{eq:twoindmass}; for $\pi$ of type \eqref{eq:infty}
one exists by Theorem~\ref{thm:c4ten} and the necessity just proved.

\paragraph{One quintic induction and an adjoint character.}
There is another way to dispense with the compact group.
Let $P/F$ be an $A_5$-extension, let $D=P^{A_4}$ and
use only $\mathcal I_1(D/F)$ among the inductions
above, which holds by \cite[Theorem~1.1(2)]{CompBI}. Fix an embedding
$\iota:\Gal(P/F)\hookrightarrow\mathrm{PGL}_2(\C)$
and write $u$ for the character of its action by
conjugation on trace-zero matrices. If the eigenvalue
ratio of a lift is $z$, then $u=1+z+z^{-1}$.
This is a single irreducible character of degree three.
Indeed its values at orders $1,2,3$ are $3,-1,0$.
At order five the two values are the roots of
$X^2-X-1$, each taken twelve times, since each cyclic
group of order five contributes twice to each value.
The squared norm is $(9+15+12\cdot3)/60=1$.

For any unitary cusp $\pi$ of type \eqref{eq:infty},
put
\[
       e_v=|b_v|^2-1-u(\Frob_v).
\]
Then $\pi$ has a match with projectivization conjugate
to $\iota$ composed with restriction to $P$ if and only if
\begin{equation}\label{eq:adjquint}
 \liminf_{\delta\downarrow0}\delta
 \sum_{f_v=1}|e_v|(\log q_v)q_v^{-1/2-\delta}<\infty ,
\end{equation}
where $f_v$ is the absolute residue degree and finitely
many bad primes are omitted. In particular the exact
adjoint comparison at almost all places suffices.
Necessity follows by unitarizing a finite image.
The converse needs an argument, since the adjoint
character alone loses the signs of the traces.

\emph{The representation over the quintic field.}
The series without the prefactor in \eqref{eq:adjquint}
converges for some $0<\delta<1/2$. Thus
$\sum_{f_v=1}|e_v|/q_v<\infty$.
At primes split completely in $P$ this compares
$|b_v|^2$ with four. The absolute degree-one primes
split completely in $P$ still have mean $1/60$, since
the sum of reciprocal norms at higher absolute degrees
converges. Hence their contribution alone to the
normalized second moment in \eqref{eq:twoindmass}
tends to four. Apply \eqref{eq:lineweakbc} over $D$.
Exactly the quintic part of the preceding argument
gives a finite match $T$ over $D$, a pair being allowed.
Its determinant is $\omega|_{G_D}$ by the good root
formula and Chebotarev, identifying the finite character
$\omega$ with its Galois character by reciprocity.

Write $G=G_F$, $H=G_D$, $N=G_P$, and $p:G\to A_5$
for the quotient. On $H$ the adjoint trace of $T$
equals $u\circ p$. Indeed at every good prime $w$ of
$D$ of absolute degree one the discrepancy is $e_v$
for the prime $v$ below, since $f(w/v)=1$.
Hence $\sum_w|e_v|/q_w<\infty$ over these $w$,
by the bound above with multiplicity at most five.
Both functions on $H$ factor through a common finite
quotient, so Chebotarev over $D$ gives equality everywhere.
In particular the projective kernel on $H$ is $N$:
a finite-order matrix has adjoint trace three exactly
when it is scalar.

After conjugation the projectivization of $T$ is
$\iota\circ p$ on $H$. We verify this directly
for the two embeddings of $A_4$. Send the first of
two specified generators of $V_4$ to $z\mapsto-z$
in each embedding. Its centralizer consists of
$z\mapsto az$ and $z\mapsto a/z$, by preservation of
the fixed pair. The second generator must have the
latter form, and rescaling makes it $z\mapsto1/z$.
The common centralizer is now $V_4$ itself.
The two images of a chosen element of order three
differ by an element of this centralizer, since they
act alike on $V_4$. Conjugation by $V_4$ realizes
all four possibilities: the order-three action fixes
no nonidentity element of $V_4$. This proves the claim.

\emph{Correcting the signs by an odd number of cosets.}
For $n\in N$ write $T(n)=\lambda(n)1_2$.
Then $\lambda$ is invariant under $G$. Indeed, work in
a finite quotient killing the normal core of $\ker T$.
At primes split in $P$ the traces at the five places of
$D$ are all $b_v$, so for the corresponding Frobenius
$n$ all five values $\lambda(x^{-1}nx)$, $xH\in G/H$,
agree. Chebotarev realizes every conjugacy class in
the image of $N$ this way, and conjugation only
permutes the five values.

Choose matrices $M(g)$ lifting $\iota(p(g))$ with
determinant $\omega(g)$, depending only on the pair
$(p(g),\omega(g))$. Their multiplicative defects
$c(g,h)$ defined by $M(g)M(h)=c(g,h)M(gh)$ are signs.
Choose representatives $x$ for the five left cosets.
Writing $gx=yh$ with $y$ the chosen representative
and $h\in H$, define signs $s(g,x)$ by
\[
          M(g)M(x)=s(g,x)M(y)T(h).
\]
Both the projective images and determinants agree.
For $g_2x=yh_2$ and $g_1y=zh_1$, associativity gives
\[
 s(g_1,y)s(g_2,x)=c(g_1,g_2)s(g_1g_2,x).
\]
Put $s(g)=\prod_x s(g,x)$. Multiplying the identities
gives defect $c(g_1,g_2)^5=c(g_1,g_2)$ for $s$.
Thus $R(g)=s(g)^{-1}M(g)$ is a representation of
determinant $\omega$, continuous with finite image
since the choices and $T$ factor through finite data.
For $n\in N$ write $M(n)=a1_2$. Then
$s(n,x)=a/\lambda(n)$ for every $x$, so $R(n)=T(n)$.
On $H$ the two lifts now differ by a quadratic or
trivial character of $A_4$, necessarily trivial since
three-cycles generate $A_4$.

\emph{The remaining primes.}
When $p(\Frob_v)$ has a fixed letter, a relative
degree-one place of $D$ gives agreement of the two
root pairs for $R$ and $\pi$. Otherwise the permutation
is a five-cycle. At the unique place above $v$ the
fifth powers of the two pairs agree, and both fifth
powers of the eigenvalues of $R$ are the same scalar.
In particular all good roots of $\pi$ lie in a fixed
finite set of roots of unity. Whenever $e_v=0$, the
two traces have equal squared modulus. For a pair of
unitary roots of product $d_v$ and sum $b$ one has
$b^2=d_v|b|^2$.

The two traces therefore agree up to
sign, so the pairs coincide up to a common sign.
A negative sign would negate the common nonzero fifth
power, which is impossible. Since the possible values
of $e_v$ now form a finite set, we have
$|b_v-\tr R(\Frob_v)|\ll |e_v|$ outside finitely
many primes. Apply Theorem~\ref{thm:cyclic} with
\eqref{eq:weighted} to $\tr R$, then
Lemma~\ref{lem:fwdallv}. For the exact comparison
the last appeal to Theorem~\ref{thm:cyclic} is unnecessary.
This proves \eqref{eq:adjquint} as a criterion. The
quintic weak inductions hold by \cite[Theorem~1.1(2)]{CompBI}; the existence of the prescribed adjoint data
is a separate hypothesis.

\emph{A scalar criterion without quintic induction.}
Keep the prescribed projective embedding and the
infinite type, but drop $\mathcal I_1(D/F)$.
Write $m_v=\ord(p(\Frob_v))$ and let $\alpha_v,\beta_v$
be the good roots of $\pi$. For a continuous finite
character $\chi$ of $N=G_P$ put
\[
 h_v=\begin{cases}
 \displaystyle\max_{w\mid v}
 \left|\alpha_v^{m_v}+\beta_v^{m_v}
              -2\chi(\Frob_w)\right|,&m_v\text{ odd},\\
 0,&m_v=2 ,
 \end{cases}
\]
where $w$ runs over places of $P$. We claim that
the prescribed match exists if and only if for some
such character
\begin{equation}\label{eq:quintoddscalar}
 \liminf_{\delta\downarrow0}\delta
 \sum_{f_v=1}\big(\sqrt{|e_v|}+h_v\big)
                (\log q_v)q_v^{-1/2-\delta}<\infty .
\end{equation}
This stronger weight on the adjoint error allows for
trace zero at involutions. With exact adjoint data
only the odd powers need to be compared. A match supplies
its scalar character on $N$, since the relative
residue degree in $P$ is $m_v$.

For sufficiency work in a finite quotient retaining
$p$, the finite determinant $\omega$ and all conjugates
of $\chi$, using the normal core as above. Retain
$G,N$ for the corresponding images. Every conjugacy
class occurs along degree-one primes with both errors
tending to zero. Indeed the unscaled sum converges
for some $0<\delta<1/2$, whereas reciprocal norms
diverge on each such class by Chebotarev. For $n\in N$
the values at the primes above $v$ in its class run
through $\chi(x^{-1}nx)$ for $x\in G$. As $m_v=1$,
all these values agree in the limit, and
$b_v\to 2\chi(n)$. Since $b_v^2=d_v|b_v|^2$ by
unitarity and $|b_v|^2\to4$, this proves
$\chi^2=\omega|_N$ and conjugation invariance.

For $g\in G$ choose a matrix lifting $\iota(p(g))$
of determinant $\omega(g)$. When $m=\ord(p(g))$
is odd there is a unique choice of sign giving
$m$-th power $\chi(g^m)1_2$, since both possible
scalar squares equal $\omega(g)^m$. Define $t(g)$
as its trace, and put $t(g)=0$ for $m=2$. This is
a class function and $t(n)=2\chi(n)$ on $N$.
At a good prime with Frobenius $g$,
\[
 |b_v^2-t(g)^2|=|e_v|,
\]
by the trace identity for unitary roots, also valid
for the lift since its ratio and determinant have
modulus one. Hence $b_v$ is within $\sqrt{|e_v|}$
of one of $\pm t(g)$. At odd order the wrong sign
has power sum $-2\chi(g^m)$. The power sum is a
polynomial in trace and determinant by the quadratic
recurrence. Since the group is finite, there is a
uniform radius $\epsilon>0$ about every wrong trace
within which $h_v\ge 2$. Thus
$|b_v-t(g)|\ll\sqrt{|e_v|}+h_v$: outside that radius
a nearest wrong sign contributes at least $\epsilon$ in
the square-root error and the signs differ by at
most four. At order two the estimate is immediate.

Apply Theorem~\ref{thm:cyclic} with \eqref{eq:weighted}.
We get agreement almost everywhere and
$2\chi(g^2)=t(g^2)=-2\omega(g)$ above involutions.
To see why this suffices, form the finite group
\[
 \{(g,M):[M]=\iota(p(g)),\ \det M=\omega(g)\}
 \big/\{(n,\chi(n)1_2):n\in N\}.
\]
The denominator is normal by invariance. This is a
central double cover of $A_5$ in which all lifts of
involutions square to one, since a trace-zero matrix
squares to minus its determinant times the identity.
The preimage of a Klein four group is elementary
abelian. Induce a sign character there nontrivial
on the central kernel and take its determinant.
The signed permutation matrices have degree fifteen,
so this sign character of the cover is still nontrivial
on the kernel. Its kernel maps isomorphically to $A_5$.
For each $g$ precisely one of its two matrices lies
over this splitting subgroup. Uniqueness makes the
choice multiplicative, with scalar restriction
$\chi$, hence trace $t$ by the odd-power rule and
trace zero above involutions. The representation is
irreducible since a reducible finite unitary image
would be abelian. Lemma~\ref{lem:fwdallv} now gives
the match. This argument does not construct $\chi$
from the adjoint data.

\emph{Removing the square root and the finite-order assumption.}
In \eqref{eq:quintoddscalar} one may replace
$\sqrt{|e_v|}$ by $|e_v|$ and simultaneously allow
any unitary Hecke character $\chi$ of $P$, using
$\chi_w(\varpi_w)$ in place of $\chi(\Frob_w)$.
We prove sufficiency, since necessity follows from
the same scalar restriction.

First, at completely split primes,
\[
 |4\chi_w(\varpi_w)^2-4d_v|
 \le (2+|b_v|)h_v+|e_v|.
\]
Here we used $b_v^2=d_v|b_v|^2$. When $h_v\le1$
we have $|b_v|\le3$, and otherwise the left side
is at most eight. Thus the difference is always
$O(h_v+|e_v|)$. Every absolute degree-one prime
of $P$ away from ramification lies over a completely
split prime of $F$ of absolute degree one. The new
bound implies convergence with reciprocal norm weights,
so the unitary character
$\chi^2/(\omega\circ N_{P/F})$ has mean one over $P$,
as higher absolute degrees have summable reciprocal
norms. Lemma~\ref{lem:means} gives equality to the
trivial character. Hence $\chi$ has finite order by
Lemma~\ref{lem:infcentral}.

We next show that \eqref{eq:adjquint} alone forces
adjoint agreement at all powers outside a finite set.
A quadratic self-twist is impossible. Its field is
disjoint from $P$, and the good primes inert there
and split in $P$ have positive density, with $b_v=0$
and $|e_v|=4$, contradicting reciprocal summability.
Thus $A=\operatorname{Ad}\pi$ is cuspidal by
\cite[p.~870, paragraph preceding Theorem~6.1]{KS}.
It is unitary since its central character is trivial.

Use Lemma~\ref{lem:boundary} also for finite order
twists of $A$. Its proof applies verbatim. Indeed
the completed functions are entire of order one
with strict local bounds by \cite[\S3.1, p.~5, (3.2)]{Thorner}.
For reflection use \cite[Theorem~3.1, p.~6]{Thorner}
with the trivial degree-one second factor. The twists
have finite central character, hence trivial central
character on the connected positive norm direction.
The reflected square sum in \eqref{eq:weightedL2}
uses the same Rankin--Selberg logarithm in degree
three by \cite[\S3.2, pp.~6--7]{Thorner}.
No degree restriction enters the residue argument.

For a quadratic or trivial Hecke character $\eta$
of $F$ put
\[
 C_\eta=D_{L(\,\cdot\,,A\otimes\eta)}-D_{u,\eta},
\]
using the cyclic inductions in the proof of
Theorem~\ref{thm:cyclic}. For a rational quadratic
character trivial at infinity let $\xi$ be its norm
pullback. In $C_\eta-C_{\eta\xi}$ the gamma factors
cancel within pairs, and the good terms with $kf_v$
even cancel as in \eqref{eq:quadshift}. For $k=f_v=1$
the discrepancy is bounded by $2|e_v|$.
At $k\ge3$ the adjoint roots are bounded both by
$q_v^{2/9}$ by \cite[p.~178]{KS4} and by
$(1+|b_v|)^2$ by the quadratic equation and unitary
determinant. Summing the geometric tails at $1/2$
thus contributes at most a constant times
$\sum_v(1+|b_v|^6)(\log q_v)q_v^{-3/2}$, finite
by \eqref{eq:eighth}. The finitely many bad places
contribute bounded sums by the strict local bounds.

For $k=1$ and $f_v\ge3$ the endpoint requires care.
With $0<\delta<1$, H\"older gives
\begin{align*}
 &\sum_{f_v\ge3}(1+|b_v|^2)(\log q_v)q_v^{-1/2-\delta}\\
 &\quad\ll
 \left(\sum_v(1+|b_v|^8)(\log q_v)q_v^{-1-\delta}\right)^{1/4}
 \left(\sum_{f_v\ge3}(\log q_v)q_v^{-1/3-\delta}\right)^{3/4}
 \ll \delta^{-1}.
\end{align*}
Indeed the first sum is controlled by \eqref{eq:eighth}
and the second by a constant times
$-\zeta'/\zeta(1+3\delta)$ by grouping above rational
primes. This suffices after multiplication by $\delta$.
Lemma~\ref{lem:boundary} now gives $C_\eta=C_{\eta\xi}$.

Fix an odd rational prime $\ell$ unramified in $F$,
outside the rational primes below the exceptional
places. Take $\xi$ from $\Q(\sqrt\ell)$, so it is
ramified at every $w\mid\ell$. The standard local
factor of $A_w\otimes\xi_w$ is one. Indeed the
unramified parameter is a sum of three unramified
lines with zero monodromy. Twisting makes its
inertia invariants zero by
\cite[Theorem~1.2.2(1)--(3), p.~13, (3.2.1), p.~37,
and (4.1.8), p.~41]{Wed}. The Frobenius convention
does not affect this vanishing. Each cyclic induction
term likewise has local factor one after twisting,
since the extension upstairs is unramified here
and restriction preserves the nontrivial inertia
character.

Fix $j\ge1$ and write $c_w$ for the contribution
at $w\mid\ell$ to the coefficient of $\ell^{-js}$
in $C_1$. Thus $\sum_{w\mid\ell}c_w=0$ by
$C_1=C_\xi$. For a specified $v\mid\ell$, choose
$a\in\mathcal O_F$ congruent to one modulo $v$
and to $\ell$ modulo $w^2$ for every other
$w\mid\ell$. The character $\eta$ of $F(\sqrt a)$
is trivial at $v$ and equal to $\xi_w$ at those
other places, since $a$ at $v$ and $a/\ell$
elsewhere above $\ell$ are units congruent to one,
hence squares. Now $C_\eta=C_{\eta\xi}$ gives
$c_v=\sum_{w\ne v,\ w\mid\ell}c_w$. Therefore
$c_v=0$. Setting $j=kf_v$ yields
\begin{equation}\label{eq:quintadjpowers}
 1+(\alpha_v/\beta_v)^k+(\beta_v/\alpha_v)^k
       =u\big(p(\Frob_v)^k\big)\qquad(k\ge1).
\end{equation}
In particular the original square-root error makes
only a finite contribution at degree one, proving
the strengthened criterion by \eqref{eq:quintoddscalar}.

\emph{Which induction remains after adjoint comparison?}
Assume only \eqref{eq:adjquint} in addition to the
prescribed embedding and the hypotheses on $\pi$.
Equation~\eqref{eq:quintadjpowers} realizes $u$ by
$A$. It also gives the weak induction of each
nontrivial cubic character of $A_4/V_4$ from $D$.
Indeed the eigenvalue ratio has exactly the order
of $p(\Frob_v)$, since its sum with its inverse
determines the unordered pair. At split primes
the roots are equal. The self-twist exclusion in
the proof of \eqref{eq:quintsplitexact} below
therefore applies directly to $\pi$, without any
permutation induction. The normalized symmetric
fourth is cuspidal and realizes $z$ of
\eqref{eq:quintdecomp}, by the same five-root
calculation there.

With $C,\lambda$ chosen for $u$ as in
\eqref{eq:quintdecomp}, the weak unitary isobaric
induction of $\lambda$ from $P^C$ is now equivalent
to the weak unitary isobaric induction of the trivial
line from $D$. In fact their characters are $u+y+z$
and $1+y$. From the first subtract the two cusps
just constructed, and from the second subtract the
trivial line. Either operation gives a virtual sum
with good character $y$ on all powers. The roots
in every term have modulus one, and $y$ has squared
norm one, so Proposition~\ref{prop:two}'s prime
orthogonality gives a single positive degree-four
cusp as in the argument below. Adding back the other
summands gives the reverse construction. This
equivalence supplies neither induction by itself.
In particular it does not replace the odd scalar
conditions required above.

\emph{Separating the sixth power without a fifth-power transfer.}
Under the same adjoint comparison, two more conditions
are equivalent to the inductions just considered.
They are weak unitary isobaric induction of $\lambda^2$
from $P^C$ and existence of a weak unitary isobaric
transfer $S$ for $\Sym^6\pi\otimes\omega^{-3}$.
Here weak transfer specifies only the roots outside
a finite set. The criterion of
\cite[Theorem~A$'$(b), p.~9]{Ram09} assumes modularity
of both the fifth and sixth powers. We use the
additional relation \eqref{eq:quintadjpowers}
to separate the constituents directly.

For $g=p(\Frob_v)$ and $r=\alpha_v/\beta_v$, the
seven required roots are $r^j$, $-3\le j\le3$.
Writing $u'$ for the opposite assignment as in
\eqref{eq:quintdecomp}, we have
\begin{equation}\label{eq:quintsixpair}
 \sum_{j=-3}^3 r^j=y(g)+u'(g).
\end{equation}
Indeed at orders one, two and three the sums are
$7,-1,1$. At order five the middle five roots sum
to zero, leaving $r^2+r^{-2}=u'(g)-1$. The formula
holds on all powers as well. Hence the character
for $\lambda^2$ is this sum plus $z$. Adding the
cusp realizing $z$ to $S$ gives that induction.
Conversely the induction contains this cusp once
by prime orthogonality and the inner product with
$z$, so removing it gives $S$.

Assume $S$ exists. Its squared prime norm is two,
so it has exactly two distinct cuspidal constituents
of multiplicity one. Each is self-dual since the
whole sum is self-dual by inversion of the good roots
and the degrees are different. Each has trivial
central character. Indeed its determinant is
quadratic or trivial and equals one at primes split
in $P$, excluding the quadratic case by disjointness
and Chebotarev. The smaller degree cannot be one
since $y+u'$ has mean zero. Nor can it be two.
At involutions a degree-two summand of determinant
one would have trace $\pm2$, contributing one to
its squared norm from this class alone, besides
the positive contribution from split primes.
Thus the degrees are three and four.

Let $b$ denote the good trace of the smaller cusp.
Its roots are closed under inversion and have product
one, so consist of one and a reciprocal pair.
At orders $1,2,3,5$ respectively,
\[
 b=3,\qquad b\in\{-1,3\},\qquad b\in\{0,3\},\qquad b\in\{u(g),u'(g)\},
\]
the last since only one root there is one. The following pointwise inequality separates
the first three orders:
\[
 b^2-b-\big(u'(g)^2-u'(g)\big)\ge0.
\]
At order five it is equality by the quadratic equation
for the two values. At orders two and three the excess
for the alternative $3$ is respectively four and six.
Its mean is zero since both traces are real with
mean zero and squared norm one. The exceptional
choices therefore have density zero.

Now $u(g)(b-u'(g))$ has mean zero by orthogonality
to $A$ and finite character orthogonality. Indeed
$A$ is absent from $S$ since $u$ is orthogonal
to $y+u'$. Off order five the product vanishes
apart from the density-zero set just found. At order
five it is either zero or $u(g)(u(g)-u'(g))$,
strictly positive for either value of $u(g)$.
Thus $b=u'(g)$ up to density zero. This last
exception can be removed without assuming automorphy
of $u'$. The degree-four constituent has trace $y(g)$
up to density zero, and we explain below how to
upgrade this comparison.

Write $B,R_0$ for the degree-three and degree-four
cusps. Outside the density-zero set the trace of
$B$ determines its reciprocal pair, so the full
roots of $R_0$ are those of $y$ by subtraction from
\eqref{eq:quintsixpair} on powers. By Kim's transfer
as stated in \cite[\S1, p.~1]{ARext} and
\eqref{eq:quintexterior}, the exterior square of
$R_0$ agrees with $A\boxplus B$ outside that set.
All roots have modulus one, so the constituents of
the transfer are unitary by their central exponents.
The squared prime norm of the difference is zero,
hence the two isobaric sums are equal by
Proposition~\ref{prop:two}'s calculation.

The proof of \eqref{eq:quinttensorpair} below now
applies to $R_0$ through the tensor decomposition.
Indeed its determinant is trivial, its exterior
square has two degree-three cusps and at every good
split prime its roots are all one. These are all
the properties used in the exclusions in that proof.
Thus $B$ is the adjoint of a degree-two cusp.
After unitarizing that cusp, its normalized fourth
power is cuspidal by the same split-prime argument
used above. Its trace $b^2-b-1$ agrees with $z(g)$
outside the density-zero set. Since $z$ already
has a cuspidal realization, prime orthogonality
again gives equality off a finite set. This excludes
$b=3$ at orders two and three.

Finally, at order five a wrong choice $b=u(g)$
would leave $R_0$ with two copies of each of
$r^2,r^{-2}$. Its exterior square would have trace
$4+r^4+r^{-4}=3+u(g)$, whereas $A\boxplus B$
has trace $2u(g)$. This would force $u(g)=3$.
Hence $B$ realizes $u'$ and $R_0$ realizes $y$
at all good places, yielding the permutation induction.
Conversely that induction supplies the cusp for $y$,
and its exterior square realizes $u+u'$ by
\eqref{eq:quintexterior}. Subtracting $A$ gives
a cusp for $u'$ by the norm-one argument, hence
also $S$ by addition. This proves the equivalences.

\emph{What survives without a fixed assignment.}
For a unitary degree-two cusp $\pi$, suppose only
that at almost all finite places the order of
$r=\alpha_v/\beta_v$ equals that of $g=p(\Frob_v)$.
No infinite type or choice between the two classes
of order five is needed. Then the following are
equivalent:
\begin{enumerate}
\item the trivial line of $D$ has a weak unitary
isobaric induction to $F$,
\item the normalized sixth power has a weak unitary
isobaric transfer,
\item every $\Sym^{2j}\pi\otimes\omega^{-j}$,
$j\ge1$, has a weak unitary isobaric transfer.
\end{enumerate}
We give the details since a prime-dependent exchange
of characters need not preserve character orthogonality.

Write $a_v=1+r+r^{-1}$ and
$c_v=u(g)+u'(g)-a_v$. These are the two adjoint
values in some order. As above, the split primes
exclude self-twists of $\pi$, its adjoint and its
symmetric cube. Thus $A$ is cuspidal and the
normalized fourth realizes $z$ by the cited
Gelbart--Jacquet and Kim--Shahidi criteria.
In particular $a_v$ has mean zero. Off order five
it equals $u(g)$, so on order five the two possible
values occur with the same respective masses as for
$u(g)$. Indeed their masses sum to $2/5$ and their
weighted sum is fixed by the mean, determining
both since the values differ. This also proves
existence of the limits by solving the two linear
equations before taking limits. Consequently the
joint prime averages of every polynomial in
\[
           (a_v,c_v,y(g),z(g))
\]
are exactly its group averages on $(u,u',y,z)$.
Here $y,z$ are constant across the two classes
in question. This assertion does not include an
extra variable distinguishing those classes.

At each prime choose the ordering of $u,u'$ giving
$a_v,c_v$ and retain it for every power of that
Frobenius. This is consistent since a trace
$1+r+r^{-1}$ determines the reciprocal pair.
Thus \eqref{eq:quintsixpair} holds with $c_v$
in place of $u'(g)$ and with the corresponding
choice on powers. If the sixth transfer exists,
the preceding proof now gives the permutation
induction. Indeed, the norm two, mean zero and
orthogonality to $A$ of the sixth trace follow
from the polynomial averages. The same degree
exclusions apply.

For the smaller trace $b$ the
nonnegative excess $b^2-b-(c_v^2-c_v)$ has mean
zero. Then $a_v(b-c_v)$ has mean zero and is
strictly positive at every wrong order-five choice,
vanishing elsewhere up to density zero. This gives
$B$ with trace $c_v$ up to density zero. The
exterior square comparison for $R_0$ uses only
$a_v+c_v=u(g)+u'(g)$ on all powers. The normalized
fourth comparison still uses $z$, and the final
wrong-choice contradiction becomes $3+a_v=2a_v$.
Thus $R_0$ realizes $y$ outside a finite set.

Conversely, given the permutation induction, its
cuspidal complement realizes $y$ and the exterior
square realizes $u+u'$ by \eqref{eq:quintexterior}.
Subtract $A$ virtually. The trace $c_v$ has squared
norm one by the polynomial averages, so the result
is a single positive cusp by the integral multiplicity
argument. This gives all five systems of roots
corresponding locally to $1,u,u',y,z$ in the chosen
order. To see that they suffice, the representation
$\Sym^{2j}\otimes\det^{-j}$ of $\GL_2(\C)$ kills
scalars and therefore restricts via $\iota$ to
$A_5$. Its irreducible multiplicities in this list
are nonnegative integers.

The list is complete
since its distinct irreducibles have squared degrees
summing to $1+9+9+16+25=60$. Use those multiplicities
in an isobaric sum of the five systems, taking $A$
for $u$ and the complementary cusp for $u'$.
At $v$ this amounts to evaluating the finite
representation at $g$ or its image under the
outer automorphism interchanging the two classes.
The choice gives ratio $r$ up to inversion, so the
roots are precisely $r^k$ for $-j\le k\le j$.
This proves the third condition, which includes
the second. The argument provides no identification
of $a_v$ with a fixed finite character across primes.

\emph{The odd powers and their signs.}
Under the same ratio-order hypothesis, the three
conditions are also equivalent to weak unitary
isobaric transfer of every symmetric power of $\pi$.
Indeed this last assertion includes the sixth after
a unitary twist. For the converse assume the
permutation induction and write $R$ for its cuspidal
complement, $B$ for the complementary adjoint cusp
with trace $c_v$. By \eqref{eq:quinttensorpair} and
uniqueness of cuspidal constituents we may arrange
that the two tensor factors have adjoints $A,B$
respectively. We can unitarize the factors by opposite
real norm twists since their central characters have
product one. The first is then a twist of $\pi$ by
\cite[Theorem~4.1.2, p.~90]{RamSL2}, since both are
unitary cusps and the good adjoint parameters agree.
The twisting character is unitary by comparison of
central characters. Move it to the second factor
and twist that factor further by $\omega$, obtaining
a cusp $\pi'$ with
\begin{equation}\label{eq:quintspin}
 \omega_{\pi'}=\omega,\qquad
 \operatorname{Ad}\pi'=B,\qquad
 \pi\boxtimes\pi'=R\otimes\omega .
\end{equation}
Indeed before the last twist the second central
character is $\omega^{-1}$, and twisting a degree-two
representation multiplies its central character by
the square of the twist.

Let $J$ be the inverse image of $\iota(A_5)$ in
$\SL_2(\C)$, with natural representation $U$.
Write $U'$ for the companion of trace
$\tr U(h^7)$ at $h\in J$ constructed before
\eqref{eq:companion}. Its roots are the seventh
powers of the natural roots, by the trace formula
also at $h^2$, so its determinant is one.
The odd irreducibles, on which $-1$ acts by $-1$,
are
\[
          U,\quad U',\quad \Sym^3 U,\quad \Sym^5 U .
\]
On odd-order lifts of orders $1,3,5,5$
the traces are respectively the rows
\[
 \begin{pmatrix}
 2&-1&t&t'\\
 2&-1&t'&t\\
 4&1&-1&-1\\
 6&0&1&1
 \end{pmatrix},\qquad
 t+t'=-1,\quad tt'=-1 .
\]
Here $t,t'$ are sums of inverse pairs of primitive
fifth roots. The last rows follow by evaluating
$x^3-2x$ and $x^5-4x^3+3x$ at the first row.
All traces vanish over involutions and negate on
opposite lifts. Thus the rows are orthonormal with
weights $(1,20,12,12)/60$, and their squared degrees
sum to $60$, exhausting the dimension left by the
five irreducibles inflated from $A_5$ in the regular
representation of $J$. The table also gives
$U\otimes U'$ of character $y$ and
$U\otimes\operatorname{Ad}U'\simeq\Sym^5 U$,
by multiplying the first row by the second and by
the square of the second minus one, respectively.

At a good prime choose $s_v^2=d_v$. Choose the
projective element as in the even-power proof,
and then its lift $h$ so that the roots of $s_v U(h)$
are those of $\pi_v$. This is possible since the
ratio determines a determinant-one pair up to
simultaneous sign. By \eqref{eq:quintspin},
\[
 (b_v/s_v)(b_v(\pi')/s_v)=y(g).
\]
If $b_v\ne0$, division gives $b_v(\pi')/s_v=\tr U'(h)$.
Otherwise the ratio is $-1$, so $c_v=-1$ and the
adjoint identity forces $b_v(\pi')=0$ too. The common
determinant now gives the full roots $s_v U'(h)$
in either case.

Accordingly the four rows multiplied by $s_v$ are
realized, with all their roots, by
\[
 \pi,\qquad \pi',\qquad \Sym^3\pi\otimes\omega^{-1},
       \qquad \pi\boxtimes B .
\]
The cubic transfer is cuspidal by the preceding
self-twist exclusions and \cite[Theorem~6.1,
pp.~870--871]{KS}. The last product is unitary
isobaric by \cite[Theorem~A, p.~838]{KS} for the
unitary cusps of degrees two and three. For every
$j\ge0$ decompose $\Sym^{2j+1}U$ into the four
odd irreducibles. Use its multiplicities in the
displayed list and twist the sum by $\omega^j$.
The scalar becomes $s_v^{2j+1}$ as required.
Changing the square root changes the lift by its
negative, leaving the roots unchanged. No global
choice of square roots or global lift of Frobenius
has been assumed.

\emph{One even power without a second cusp.}
Keep only the ratio-order hypothesis. For any fixed
\begin{equation}\label{eq:quintevenone}
               j\ge3,\qquad j\ne5,
\end{equation}
weak unitary isobaric transfer of $\Sym^{2j}\pi$
is equivalent to the permutation induction. For $j=5$
the corresponding criterion is existence of a cusp
realizing the complementary adjoint roots of trace
$c_v$. This last condition implies the fifth-power
transfer by the tensor identity just proved, with
the twist $\omega^2$.

To prove the assertions, normalize by $\omega^{-j}$.
In the finite decomposition used above let $m,n$
be the multiplicities of $y,u'$ respectively.
Put $e=j\bmod 5$ in $\{0,\ldots,4\}$ and write
$L_j=1,0,-1$ according as $j\bmod 3=0,1,2$.
Then
\[
 \begin{aligned}
 60m&=4(2j+1)+20L_j-12(2-e),\\
 60n&=3(2j+1)-15(-1)^j+12H_e,\qquad
 (H_0,\ldots,H_4)=(1,-2,0,2,-1).
 \end{aligned}
\]
Indeed the root sum at order five is respectively
$1,u,0,-u,-1$ as $e$ increases. Summing over the
two classes gives $2-e$, and weighting first by
$u'$ gives $H_e$. At orders two and three the
sums are $(-1)^j,L_j$, giving the stated inner
products. Increasing $j$ by thirty adds $(4,3)$.
For transparency the initial pairs, written as
two digits in order of increasing $j$, are
\[
\begin{array}{c|cccccccccc}
0\text{--}9&00&00&00&11&10&01&10&11&11&21\\
10\text{--}19&11&11&21&22&21&22&21&22&32&32\\
20\text{--}29&22&32&32&33&42&33&32&43&43&43 .
\end{array}
\]
Hence $|3m-4n|\le4$ throughout. Except for
$j=4,5,6$, the range $j\ge3$ gives $1\le n\le m\le2n$.

Suppose the transfer exists. Remove the known
trivial, adjoint and normalized fourth-power
constituents with their finite multiplicities.
These are their exact automorphic multiplicities
by the joint prime averages and cuspidal
orthogonality, since all roots have modulus one.
The residual sum has the roots of $m$ copies of
$y$ and $n$ copies of the complementary row, by
cancellation at every good prime. When just one
copy remains this proves the claim, including the
converse at $j=5$ by adding back the known terms.
When $m=n>0$, the squared prime norm alone need
not justify division by $m$. We therefore treat
all $1\le n\le m\le2n$ together.

Write $X_i$ for the traces of the distinct residual
cusps, $d_i$ for their degrees and $h_i$ for their
multiplicities. Their central characters have
thirtieth power trivial since all good roots have
order dividing thirty, by uniqueness for characters.
They equal one at split primes, so their cyclic
extensions lie in $P$ by Chebotarev applied to the
compositum. Perfection of $A_5$ makes them trivial.
Thus $d_i\ge3$ by the absence of a trivial line
and the involution norm argument above. We have
\[
 \sum_i h_i^2=m^2+n^2,\qquad
 \sum_i h_i d_i=4m+3n,\qquad
 \sum_i d_i^2\le25 .
\]
For the last inequality use the regular character
identity
\[
 60\,{\bf1}_{g=1}=1+3a_v+5z(g)+4y(g)+3c_v .
\]
The left side pairs with $X_i$ to give $d_i$
since the split density is $1/60$ and every root
there is one. The first three terms are orthogonal
to $X_i$. Thus the mean square of
$4y+3c-\sum_i d_i X_i$ is $25-\sum_i d_i^2$,
which proves the bound without assuming separate
pairings of $X_i$ with $y$ or $c$.

Cauchy's inequality gives
\[
 \sum_i d_i^2\ge\frac{(4m+3n)^2}{m^2+n^2}>18,
\]
since $24mn-2m^2-9n^2>0$ in this range.
The only degree lists are $(5)$ and $(4,3)$.
In the former case equality in the upper bound
forces $3m=4n$ by the first two identities.
Writing $(m,n)=(4k,3k)$ gives multiplicity $5k$.
At order five the trace would be $(-4+3c_v)/5$,
of quadratic norm $-1/5$, impossible for a sum
of roots of unity.

For degrees $(4,3)$ the multiplicity vector is
$(m,n)$ or its reflection in the line through
$(4,3)$, since both length and projection are fixed.
The reflected first coordinate is
$m-6(3m-4n)/25$. Integrality and the bound
$|3m-4n|\le4$ force the same vector in either case.
If $m=n$, cancellation of this common factor in
the root multiplicities gives the sixth transfer
by \eqref{eq:quintsixpair}, hence the induction.

Finally let $m>n$. The two cusps are self-dual
by inversion and their different degrees. At each
good prime the degree-three roots are one and a
reciprocal pair. For any root the difference of
its multiplicities in this triple and the
complementary triple, multiplied by $n$, is
divisible by $m$ by the residual root identity.
At orders three and five each nonidentity root
has multiplicity zero or one in each triple,
so these multiplicities agree. At order two the
multiplicity of $-1$ in each of the two degree-four
systems is even by the determinant. A discrepancy
in the triples would therefore require $2m$ to
divide $2n$, which is impossible. At the identity
all roots agree. This identifies the triple
everywhere outside the finite exceptional set,
and cancellation gives the degree-four system
$y$ there as well. Adding the trivial line proves
the induction. The reverse implication for every
$j$ was proved above.

\emph{How much does a second symmetric-cube preimage give?}
Keep the ratio orders, without assuming permutation
induction. Suppose a unitary degree-two cusp $\sigma$
outside the twist class of $\pi$ has the same symmetric
cube at almost all places. Write $D=P^{A_4}$ as before.
We prove that either the permutation induction exists
or at some real $1/2<\beta<1$ one has
\begin{equation}\label{eq:quintcubezero}
 \ord_\beta\zeta_D\ge 1+\ord_\beta\zeta_F .
\end{equation}
The distinction between cube equality and the extra
fifth-power identity is important here. Compare
\cite[conditions (sI-1)--(sI-3), pp.~2--3 of the preprint]{Ram10}.

First $\nu=\omega_\sigma/\omega$ satisfies $\nu^6=1$
by determinants of the cubes. At good primes split in
$P$ all four cube roots (the eigenvalues of the
symmetric cube) agree. The two roots of $\sigma$
are then equal, since consecutive monomials have
ratio one, and their common value differs from
that of $\pi$ by a cube root of unity. Hence $\nu^3$
is trivial there, so trivial everywhere by disjointness
and Chebotarev. Replacing $\sigma$ by $\sigma\otimes\nu$
preserves the cube and gives central character $\omega$.

Divide both pairs of roots by $s_v$ as above and
write the first pair as $q,q^{-1}$. The other pair
is either this pair or $q^3,q^{-3}$ since its
entries occur among the four cubic monomials.
In the second case cancellation requires
$\{q^9,q^{-9}\}=\{q,q^{-1}\}$. Thus the order
of $q^2$ divides four or five. At orders one and
two the new pair is unchanged. Only at order five
can it differ, and there $q^3,q^{-3}$ are precisely
$q^{\pm7}$ since $q^{10}=1$. In particular $\sigma$
has the same ratio orders. Neither cusp is dihedral
by the split-prime self-twist exclusion. Thus
$R_1=(\pi\boxtimes\sigma)\otimes\omega^{-1}$ is
cuspidal by \cite[Theorem~M, p.~54]{RamSL2},
and unitary by its trivial determinant.

Let $\mathcal E$ consist of good order-five primes
where the pairs coincide. Off $\mathcal E$ the tensor
roots are those of $y$ by the calculation for
\eqref{eq:quintspin}. On $\mathcal E$ the tensor
trace is $1+a_v$ instead of $-1$. At powers $k$
prime to five this gives the same discrepancy with
$a_v$ replaced by $a_{v,k}=1+r^k+r^{-k}$, while
at multiples of five the discrepancy vanishes.
In particular $\mathcal E$ has density zero since
both traces have mean zero and $2+a_v>1$ there.
More precisely, with the same finite omissions
upstairs and downstairs, put $Y=\zeta_D^S/\zeta_F^S$,
$Q=L^S(s,R_1)$ and $\mathcal D=-d\log/ds$. Then
for $\Re s>1$,
\[
 \mathcal D Q-\mathcal D Y
 =\sum_{v\in\mathcal E}\sum_{5\nmid k,\ k\ge1}
  (2+a_{v,k})(\log q_v)q_v^{-ks}.
\]
Both products are regular and nonzero at one by
the simple zeta poles and \cite[\S3.1, p.~5 and
Theorem~3.1, p.~6]{Thorner} with trivial second
factor. If the abscissa exceeds $1/2$, positivity
as in Proposition~\ref{prop:realzeros} gives a pole
there, necessarily below one. Its positive integral
residue is $\ord_\beta Y-\ord_\beta Q$.
Since $Q$ is holomorphic there and omitted zeta
factors are regular and nonzero, this proves
\eqref{eq:quintcubezero}.

Otherwise the positive series at $1/2+\delta$ is
$O(1/\delta)$ by meromorphy and simplicity of any
logarithmic derivative pole. Apply the proof of
\eqref{eq:quintadjpowers} to $R_1$ and $y$.
The first-power absolute error satisfies precisely
the required bound by positivity. All good roots
now have modulus one, so after quadratic cancellation
the terms of total exponent at least three converge
absolutely at $1/2$ by comparison with
$\sum_p (\log p)p^{-3/2}$. The same boundary
argument and ramified separation apply in degree
four by the cited general-degree local and analytic
results. This gives the roots of $y$ everywhere
outside a finite set and hence the permutation
induction.

In particular under the ratio orders the permutation
induction is equivalent to existence of such a
non-twist partner with the additional local identity
\[
 \Sym^5\pi_v\otimes\omega_v^{-2}
      \simeq \pi_v\boxtimes\operatorname{Ad}\sigma_v
 \qquad\text{at almost every good place}.
\]
Indeed \eqref{eq:quintspin} gives a partner with
distinct adjoint, identical cube by the two equal
cubic rows obtained from $U,U'$, and this fifth
power by the table. Conversely at a prime in
$\mathcal E$ the right trace divided by $s_v$
is $(q+q^{-1})a_v$ whereas the left gives
$(q+q^{-1})c_v$. They differ since the trace is
nonzero and $a_v\ne c_v$. Thus this hypothesis
removes $\mathcal E$ up to finitely many places.
No real-zero exclusion or existence of a partner
has been assumed in proving this equivalence.

\emph{Multiplicity and signs at the exceptional real point.}
Suppose the permutation induction fails in this
two-cusp setting. Take $\beta$ to be the abscissa
above and put $m=\ord_\beta Y-\ord_\beta Q\ge1$.
Let $W$ now denote the partial Artin product of
$u+u'$ and $J$ the product of the partial standard
functions of $\operatorname{Ad}\pi$ and
$\operatorname{Ad}\sigma$. Write
$n=\ord_\beta W-\ord_\beta J$.
Both adjoints are cuspidal by the split-prime
argument. The character $u+u'$ is induced from
the sign of the dihedral normalizer of $C$.
Indeed the six cosets give trace six at the
identity, minus two at involutions (each normalizer
contains five involutions), zero at order three and
one at order five. Thus $W$ is a Hecke product
holomorphic at $\beta$.

At a power indexed by $v\in\mathcal E$ and $5\nmid k$
the coefficient of $\mathcal D J-\mathcal D W$,
apart from $\log q_v$, is $2a_{v,k}-1=\pm\sqrt5$.
All others vanish. Hence
\begin{equation}\label{eq:quintcuberatio}
 2(\mathcal D Q-\mathcal D Y)-(\mathcal D J-\mathcal D W)
 =5\sum_{v\in\mathcal E}\sum_{5\nmid k,\ k\ge1}
                  (\log q_v)q_v^{-ks}.
\end{equation}
The signed series converges absolutely to the right
of $\beta$ by domination. Multiplying by $s-\beta$
and taking the limit from the right gives
\[
 \sqrt5\,|n|\le 2m-n,\qquad
 -\frac{1+\sqrt5}{2}m<n<\frac{\sqrt5-1}{2}m .
\]
The endpoints are excluded by integrality and $m>0$.
In fact the first-power sums on the two signs,
weighted by $(s-\beta)(\log q_v)q_v^{-s}$, tend to
$\tfrac12((2m-n)/5\pm n/\sqrt5)$ respectively.
Higher powers stay bounded before multiplication
since $2\beta>1$. Both limits are positive.

Let $Z$ denote the partial product of $z$, realized
by the normalized fourth power as above. The regular
character $1+4y+5z+3(u+u')$ gives
\begin{equation}\label{eq:quintcubemult}
 \ord_\beta\zeta_P=\ord_\beta\zeta_F+
 4(m+\ord_\beta Q)+5\ord_\beta Z+3\ord_\beta W
 \ \ge\ \ord_\beta\zeta_F+4m+3\max(n,0).
\end{equation}
Indeed $Q,J,Z$ are holomorphic at $\beta$ by the
standard cuspidal continuation used above, and
omitted zeta factors have order zero. In particular
the multiplicity upstairs is at least four.

\emph{Simultaneous Rankin--Selberg zeros.}
One can locate the same obstruction using only
standard and Rankin--Selberg products of known cusps
in the two-cusp setting. Write $A=\operatorname{Ad}\pi$,
$B=\operatorname{Ad}\sigma$ and let $V$ be the
normalized fourth power of $\pi$, with good trace
$z$. Use the common omissions $S$ throughout.
For products of two cusps write $[X,X']$ for the
order at $\beta$ of $L^S(s,X\times X')$. Put
\[
 (f,a,b,q,h,y_0,w)=\ord_\beta
 \big(\zeta_F^S,L^S(s,A),L^S(s,B),Q,Z,Y,W\big)
\]
componentwise. The upper triangle of the order
matrix is
\begin{equation}\label{eq:quintcubers}
\begin{array}{c|cccc}
 &A&B&R_1&V\\ \hline
 A& f+a+h&q+h&b+q+h&w+y_0+h\\
 B& & f+b+h&a+q+h&w+y_0+h\\
 R_1& & &f+a+b+q+h&w+y_0+2h\\
 V& & & & f+w+2y_0+2h .
\end{array}
\end{equation}
Here $y_0=m+q$ and $w=n+a+b$. In particular $Y$
is used only as the zeta quotient, without assuming
the permutation induction.

To verify the entire table let $x,x',r_0$ denote
the traces of any common good power for $A,B,R_1$,
and evaluate the finite characters on the corresponding
Frobenius power. We have
\[
 x^2=1+x+z,\quad (x')^2=1+x'+z,\quad
 xx'=r_0+z,\quad xr_0=x'+r_0+z,\quad
 x'r_0=x+r_0+z .
\]
Also $r_0^2=1+x+x'+r_0+z$. Indeed outside order five
the triples $(x,x',r_0)$ at orders one, two and three
are $(3,3,4),(-1,-1,0),(0,0,1)$ respectively.
At order five both $x,x'$ solve $X^2=X+1$, and
$r_0=xx'$ whether the original choices coincide or
are complementary. Finally, writing $w_0=u+u'$,
\[
 xz=x'z=w_0+y+z,\quad r_0z=w_0+y+2z,\quad
 z^2=1+w_0+2y+2z .
\]
These follow from the same triples since $z=0$
at order five. Products of traces give power sums
of tensor roots, so these identities give the Euler
product factorizations in the half-plane of absolute
convergence. Meromorphic continuation
\cite[Theorem~3.1, p.~6]{Thorner} gives
\eqref{eq:quintcubers}. All four cusps are unitary
with trivial central character, and omitted local
factors enter the partial products by multiplication
by polynomials in the local norm to the power $-s$.

It follows that $[A,V]=[B,V]\ge m$,
$[R_1,V]\ge m$ and $[V,V]\ge2m$ at a common real
point strictly between $1/2$ and $1$. More precisely,
\[
 \ord_\beta\zeta_P=[V,V]+2[A,V]+h .
\]
Thus multiplicity four forces $m=1$,
$f=q=h=w=0$, and $a+b=-n\in\{0,1\}$.
In this case $[A,B]=0$ and $[R_1,R_1]=a+b$.
The order identities and nonnegativity alone cannot
raise the lower bound four: the formal assignment
$y_0=m=1$ and $f=a=b=q=h=w=n=0$ gives a nonnegative
table attaining it. This last calculation makes no
assertion that such simultaneous zeros occur.

\emph{The odd products without the fifth-power identity.}
In the same two-cusp setting put
\[
 C_4=\Sym^3\pi\otimes\omega^{-1},
 \qquad C_6=\pi\boxtimes B .
\]
The first is cuspidal by the split-prime exclusions
above and \cite[Theorem~6.1, pp.~870--871]{KS}.
The second exists as a unitary isobaric sum by
\cite[Theorem~A, p.~838]{KS}. It too is cuspidal.
Indeed off $\mathcal E$ its roots after division
by $s_v$ are those of the last row of the binary
character table following \eqref{eq:quintspin}.
The squared absolute traces at orders one, two,
three and five are therefore $36,0,0,1$. All roots
have modulus one even on $\mathcal E$, so the
density-zero exception does not affect the squared
prime norm $(36+24)/60=1$. This proves cuspidality
by Proposition~\ref{prop:two}'s calculation.
Moreover $C_6\simeq\sigma\boxtimes A$ since the
same table is symmetric in the two degree-two
rows for this product, and on $\mathcal E$ the
degree-two parameters coincide. This does not
identify $C_6$ with a fifth power there.

For these four odd systems write $[X,X']_o$ for
the order at $\beta$ of
$L^S(s,X\times(X'\otimes\omega^{-1}))$.
Equivalently the second factor is contragredient:
each good system divided by $s_v$ is invariant
under inversion by its construction. Thus the
Rankin--Selberg continuation already used applies,
with opposite unitary norm twists cancelling.
In the notation of \eqref{eq:quintcubers}, put
$e=w+y_0+h$. The order matrix is
\begin{equation}\label{eq:quintcubeodd}
\begin{array}{c|cccc}
 &\pi&\sigma&C_4&C_6\\ \hline
 \pi& f+a&q&a+h&b+q+h\\
 \sigma& & f+b&b+h&a+q+h\\
 C_4& & & f+e&q+e+h\\
 C_6& & & & f+a+b+q+e+2h .
\end{array}
\end{equation}
To verify the table on all powers let $t,t'$ denote the traces
of the $k$-th powers of the two degree-two parameters
after dividing those parameters by $s_v$. Then
$t^2=1+x$, $(t')^2=1+x'$, $tt'=r_0$ in the
power notation of \eqref{eq:quintcubers}. The
other two normalized traces are
$c=t(x-1)=t'(x'-1)$ and $d=tx'=t'x$.
The twist cancels the scalar $s_v^{2k}$, so the
entries are obtained by ordinary multiplication.
In particular $tc=x+z$, $t'c=x'+z$,
$td=x'+r_0+z$ and $t'd=x+r_0+z$. Finally
\[
 c^2=1+xz,\qquad cd=r_0+z+x'z,\qquad
 d^2=1+x+x'+r_0+2z+xz .
\]
Substitution from \eqref{eq:quintcubers}'s proof
gives the table by equality of Euler products.

Hence the three entries involving only $C_4,C_6$
are at least $m$. The orders also recover the
positive residue using only automorphic products:
\[
 m= [C_4,C_4]_o-f-h-w-[\pi,\sigma]_o ,
\]
where $w$ is the order of the quadratic Hecke
product above. In the formal minimal example
following \eqref{eq:quintcubers}, the lower
two-by-two block consists of ones and every other
entry vanishes. Thus the combined nonnegativity
conditions still allow multiplicity four.

\emph{A single higher symmetric power.}
Return to the two-cusp hypotheses preceding
\eqref{eq:quintcubezero}, without assuming that
the permutation induction fails. For each fixed
integer $j\ge5$ we have the equivalence
\begin{equation}\label{eq:quintonepower}
 \begin{gathered}
 \Sym^j\pi\text{ has a weak unitary isobaric transfer}\\
 \Longleftrightarrow\quad
 \text{the trivial line of $D$ has a weak unitary
 isobaric induction to $F$.}
 \end{gathered}
\end{equation}
In particular no transfer for an intervening power
above four is needed. The reverse implication was
proved following \eqref{eq:quintspin}.

For the forward implication keep the common
determinant normalization of $\sigma$. Decompose
$\Sym^j U$ on the binary group used in
\eqref{eq:quintspin}, here writing $U$ for its
natural representation. According to parity replace
each irreducible by the corresponding entry below:
\[
\begin{array}{c|ccccc}
 \text{even character}&1&u&u'&y&z\\
 \text{system}&1&A&B&R_1&V\\ \hline
 \text{odd representation}&U&U'&\Sym^3 U&\Sym^5 U&\\
 \text{system}&\pi&\sigma&C_4&C_6&
\end{array}
\]
Take the isobaric sum with the given multiplicities
and twist by $\omega^{\lfloor j/2\rfloor}$.
All entries exist independently of the transfer
under consideration. In particular the construction
of $C_6$ uses only the degree-two by degree-three
product. Off $\mathcal E$ and the fixed bad set
this sum has the required roots by the binary table
and the choice of local lift. The set $\mathcal E$
has density zero. At all good places the roots of
both the candidate and the assumed transfer have
modulus one. Hence their squared prime difference
has mean zero. By Proposition~\ref{prop:two}'s
orthogonality argument the sums coincide, including
at every remaining good place outside a finite set.

Suppose such a place belongs to $\mathcal E$.
Choose the sign of $s_v$ to give the order-five
lift and put $t=b_v/s_v$, so $t^2+t=1$ and the
companion trace is $-1-t$. Divide all traces of
the full sums by $s_v^j$. In the odd list the
only errors (candidate minus required) are
\[
 U'\colon\ 2t+1,\qquad
 \Sym^5 U\colon\ t-2 .
\]
Indeed the second normalized trace is
$t(t^2-1)=-t^2=t-1$ instead of one.
In the even list the only errors are
\[
 u'\colon\ -2t-1,\qquad y\colon\ 2-t ,
\]
since the two adjoint traces now both equal $-t$
and the tensor trace is $t^2$ instead of minus one.
In each pair the errors are linearly independent
over $\Q$ by irrationality of $t$ and the nonzero
coefficient determinant. Both offending multiplicities
would therefore have to vanish.

To exclude this, the traces of $\Sym^j U$ at the
chosen lift cycle through $1,t,-t,-1,0$ starting
at $j=0$, by the recurrence with coefficients
$t,-1$. In odd degree, if only $U,\Sym^3 U$
occur with multiplicities $a,b$, this trace is
$at-b$. The five possibilities and nonnegativity
give $a+b\le1$, so the dimension is at most four.
In even degree suppose only $1,u,z$ occur with
multiplicities $a,b,c$.

The trace $a-bt$ gives
$a+b\le1$. At an order-three lift the trace
$a-c$ has absolute value at most one by the
recurrence with coefficients $-1,-1$. At a lift
of an involution the trace $a-b+c$ is $\pm1$
by the recurrence with coefficients $0,-1$.
If $a=1$ this forces $c=0$. If $b=1$ then
$c\le1$ and $-1+c=\pm1$ force $c=0$. Otherwise
$c\le1$. The dimension is at most five. These
bounds contradict $\dim\Sym^j U=j+1$ in the
respective ranges. Thus $\mathcal E$ is finite,
and $1\boxplus R_1$ gives the desired induction.
The argument does not construct the second cusp
or any first transfer above degree four.

\emph{One odd power without a given second cusp.}
Under the ratio-order hypothesis alone, let $l\ge5$
be odd. Weak unitary isobaric transfer of $\Sym^l\pi$
is equivalent to the permutation induction whenever
\begin{equation}\label{eq:quintoddone}
                  l\notin\{5,9,11,15,21\}.
\end{equation}
For each of the five excluded exponents it is
equivalent to weak unitary isobaric transfer of
$\Sym^5\pi$. We give the separation argument,
including the cases $l=7,13$ where the degree
bound alone allows two degree-four constituents.

Write $l=2j+1$ and twist the transfer by $\omega^{-j}$.
Use the odd table following \eqref{eq:quintspin},
with each row multiplied locally by $s_v$.
Let $n,m$ be the multiplicities of $U',\Sym^5 U$
in $\Sym^l U$. With $e=j\bmod 5$ and
$K_j=-1,1,0$ according as $j\bmod3=0,1,2$,
the table gives
\[
\begin{aligned}
60n&=2(l+1)-20K_j+12(-2,1,-1,2,0)_e,\\
60m&=6(l+1)+12(-1,-2,2,1,0)_e .
\end{aligned}
\]
Here indices start at zero. Indeed at the odd-order
lifts of order five the trace cycles through
$t,-1,1,-t,0$ by the recurrence above, and at
order three it is $K_j$. Increasing $j$ by fifteen
adds $(1,3)$ to $(n,m)$. The initial pairs in
order from $j=0$ through $14$ are
\[
 00,\ 00,\ 01,\ 11,\ 01,\ 01,\ 11,\ 02,\
 12,\ 12,\ 02,\ 12,\ 13,\ 13,\ 13 .
\]
Thus for $j\ge2$ either $n=0$ with $m=1,2$,
or $n=m=1$, or $m\ge2n>0$.

As in the even case remove the known rows $\pi,C_4$
by prime orthogonality. Indeed in every product
of a trace and a conjugate trace the scalar cancels
and the product descends to $A_5$, with the same
ordering of the two classes as for $a_v,c_v$.
The joint averages proved above therefore apply,
since the five even characters span the class
functions. For the remaining distinct cusps with
traces $X_i$, degrees $d_i$ and multiplicities
$h_i$, we obtain
\[
 \sum_i h_i^2=n^2+m^2,\qquad
 \sum_i h_i d_i=2n+6m,\qquad
 \sum_i d_i^2\le40 .
\]
For the bound take the function equal to $60$
times the common root of $\pi_v$ on split primes
and zero elsewhere. Its squared norm is $60$.
It pairs with each $X_i$ to give $d_i$, and
with the two removed rows to give $2,4$, even
if their multiplicities were zero. Subtracting
these orthogonal projections gives the inequality.

Each constituent with central character $\eta_i$
satisfies $\eta_i^2=\omega^{d_i}$. Indeed the quotient
is of finite order since its good values are products
of squares of eigenvalues of binary group elements.
It is trivial on split primes, hence globally trivial
by perfection as before. Over involutions the
roots divided by $s_v$ are all $\pm i$ (here $i$
denotes the imaginary unit), so their squared product
forces $d_i$ even. Now $\eta_i/\omega^{d_i/2}$ is
quadratic or trivial and trivial on split primes,
hence trivial. Thus every normalized constituent
has determinant one locally.

If $m\ge2n>0$, Cauchy's lower bound
$(2n+6m)^2/(n^2+m^2)$ exceeds $36$ since
$24mn>32n^2$. Without a degree-two constituent
the only lists allowed by the upper bound would
be $(4),(6),(4,4)$, all impossible.
For $m=n=1$ there are two distinct cusps of
multiplicity one and total degree eight.
Suppose both have degree four. At an order-three
prime choose the lift of order three. The residual
roots divided by $s_v$ have multiplicities $(2,3,3)$
at $1,\xi,\xi^{-1}$ for a primitive cube root $\xi$,
by the two rows. A degree-four part of determinant
one has multiplicities
\[
 (2,1,1),\quad(0,2,2),\quad(1,3,0),\quad(1,0,3),
\]
since the last two counts agree modulo three.
The first two are complementary and have squared
traces $1,4$, the last two have squared traces
$7,7$. The sum of the two squared prime norms
is therefore at least $(32+20\cdot5)/60>2$
from split and order-three primes alone.
This contradiction again gives a degree-two cusp.

We show that any such cusp $\sigma$ supplies the
hypotheses of \eqref{eq:quintonepower}. Its determinant
is $\omega$. A twist relating it to $\pi$ would
be quadratic or trivial, and trivial on split primes,
forcing equality, excluded by removal of $\pi$.
The same split-prime argument excludes quadratic
self-twists, so its adjoint is cuspidal. Write $b$
for the adjoint trace. The normalized pair has
product one. At split primes, involutions, order three
and order five respectively,
\[
 b=3,\qquad b=-1,\qquad b\in\{0,3\},\qquad b\in\{a_v,c_v,3\}.
\]
Consequently
\[
                 b^2-b-(c_v^2-c_v)\ge0
\]
with strict inequality precisely for the extra
choice $3$ at orders three and five. The mean
is zero by adjoint cuspidality and the joint
averages. These extra choices have density zero.
Elsewhere the normalized pair at orders one,
two and three is the original pair, taking the
same lift as for $\pi$. At order five either
primitive reciprocal pair gives the same four
cubic monomials, namely all nonidentity fifth
roots for the lift of order five. Thus the two
cubic transfers agree outside a density-zero set.
All good roots have modulus one, so the squared
prime difference has mean zero, giving equality
by Proposition~\ref{prop:two}'s argument.
Now \eqref{eq:quintonepower} applies with the
transfer of exponent $l$, which exists by \cite[Theorem~6.9 and Proposition~6.5]{CompFun}, applied with the weak products of \cite[Theorem~1.1(10)(a)]{CompBI}.

Finally $n=0$ occurs exactly at the five excluded
exponents in our range. If $m=1$ the remainder
already gives the normalized fifth power. If $m=2$
its squared norm four permits either one doubled
cusp or four distinct simple cusps. The latter
would include a degree-two cusp since the total
degree is twelve, hence would give the induction
by the preceding argument and therefore the fifth
power. In the former case cancel the common factor
two in the root multiplicities. Conversely the
normalized fifth power supplies all missing copies
when $n=0$, and induction supplies every power
as already shown. This proves both assertions.

\emph{The scalar obstruction for the tenth power.}
Assume the ratio orders. The weak unitary isobaric
tenth transfer exists by \cite[Theorem~6.9 and Proposition~6.5]{CompFun}, applied with the weak products of
\cite[Theorem~1.1(10)(a)]{CompBI}. We now descend its complementary
adjoint $B$ and give an exact criterion on split primes
for the remaining twist. By inversion of its good
roots $B$ is self-dual, and their product is one.
Apply \cite[p.~777, assertion in the abstract]{RamSelf}
over the number field $F$ to this cuspidal
$\GL_3$ representation. The possible quadratic
twist is trivial by the central character, since
the determinant of an adjoint is one. Thus
$B=\operatorname{Ad}\tau$ for a degree-two cusp
$\tau$, which we unitarize by a norm twist.
This step does not prescribe its central character.
Put $\nu=\omega_\tau/\omega$ and
$C(\rho)=\Sym^3\rho\otimes\omega_\rho^{-1}$
for $\rho=\pi,\tau$. Both normalized cubes are
unitary cusps by the same split-prime exclusions
and \cite[Theorem~6.1, pp.~870--871]{KS}, since
$\tau$ also has the prescribed ratio orders.

For each good prime of order one, three or five,
take the odd-order lift $h$ as in the odd table,
using the ordering determined by $\pi$. Write the
two parameters as $s_v U(h),s'_v U'(h)$ up to
conjugacy. Indeed the two adjoint traces specify
the respective reciprocal ratios, and the scalar
in each pair is unique since neither trace of
degree two vanishes. Write $\delta_v=s'_v/s_v$,
so $|\delta_v|=1$ and $\delta_v^2=\nu_v(\varpi_v)$.
At split primes this is simply the ratio of the
two repeated roots. Write $\mathbb M$ for the
normalized prime mean used above. For every
unitary Hecke character $\chi$, with good values
$\chi_v=\chi_v(\varpi_v)$, we claim
\begin{equation}\label{eq:quintscalarcube}
 60\,\mathbb M\!\left({\bf1}_{g=1}\delta_v\chi_v\right)
 ={\bf1}_{C(\tau)\otimes\chi\simeq C(\pi)} .
\end{equation}
In particular induction holds if and only if the
left side is nonzero for some $\chi$.

Indeed take the four prime products of the traces
of $\tau,C(\tau)$ with the conjugate traces of
$\pi,C(\pi)$, in the order
\[
 (\tau,\pi),\quad(C(\tau),\pi),\quad
 (\tau,C(\pi)),\quad(C(\tau),C(\pi)).
\]
At involutions all vanish. At the remaining primes
their values after removing $\delta_v$ are the
rows of the matrix
\[
 \begin{pmatrix}
 4&1&-1&-1\\
 8&-1&-t&-t'\\
 8&-1&-t'&-t\\
 16&1&1&1
 \end{pmatrix},
\]
with the columns ordered as in the odd table.
The combination of rows with coefficients
$(3,2,2,1)$ is $(60,0,0,0)$. Multiply by
$\delta_v\chi_v$ and take prime means. The first
three pairings vanish by cuspidal orthogonality,
since the degrees differ or the adjoints differ
at order five. The fourth gives exactly the right
side of \eqref{eq:quintscalarcube}. This proves
existence of the mean as well.

If the right side is one, the central characters
of the normalized cubes give $(\nu\chi^2)^2=1$.
At split primes equality of their repeated roots
gives $\delta_v\chi_v=1$, hence $\nu\chi^2=1$
globally by perfection and Chebotarev. Consequently
$\tau\otimes\chi$ has determinant $\omega$ and
the same unnormalized cube as $\pi$, since
$C(\tau\otimes\chi)=C(\tau)\otimes\chi$.
Its adjoint is distinct, so \eqref{eq:quintonepower}
applies with exponent ten. Conversely induction
gives $\pi'$ of \eqref{eq:quintspin}, with adjoint
$B$. It is a unitary twist of $\tau$ by
\cite[Theorem~4.1.2, p.~90]{RamSL2}. The odd table
gives $C(\pi')=C(\pi)$ at good places, hence globally,
proving the converse. The successful twist is unique,
since a quotient of two such twists is trivial on
split primes and has square one.

More precisely, if induction fails, all four
column means of $\delta_v\chi_v$ (each restricted
by the corresponding column indicator) exist and
vanish for every $\chi$. Indeed the displayed matrix
is invertible. The row combination above isolates
the first column, the first and last rows then
separate the second column from the sum of the
last two, and the middle rows distinguish the last
two since $t\ne t'$. In particular if a character
$\chi$ with $\chi^2=\nu^{-1}$ is available, the
two signs of $\delta_v\chi_v$ must each have half
the mass in each column in the failure case.
This conclusion uses the local ordering, which
can vary between primes. It leaves open the
exclusion of simultaneous vanishing in
\eqref{eq:quintscalarcube}.

\emph{Persistence under solvable extensions.}
In the setting of \eqref{eq:quintscalarcube}, let
$E/F$ be a tower of cyclic extensions of prime
degree. A twist identifying the normalized cubes
of the two base changes exists over $E$ if and
only if one exists over $F$. Thus passage to a
finite solvable Galois extension cannot by itself
remove the scalar obstruction.

Indeed at every stage $K$ the group of $PK/K$
is still $A_5$. At each cyclic step the intersection
with the current $A_5$ extension is trivial over
the current field by perfection. Base change both
degree-two cusps as in Subsection~\ref{ssec:descent}.
The good roots are raised to the residue degree,
so the complementary adjoint assignments persist
on powers. Each base change is cuspidal. Otherwise
it is a pair, and the ratio of the two characters
has thirtieth power trivial by the good roots
and equals one at primes split in $PK$. Perfection
and Chebotarev would force identical characters,
contrary to the ratio at involutions. The new
adjoints therefore give both complementary rows
over $K$, and the tenth transfer follows by the
finite decomposition in the proof of
\eqref{eq:quintevenone} for $j=5$.
Thus \eqref{eq:quintscalarcube} and uniqueness
hold anew at each stage. A successful twist
pulls up by the norm, by the good root formula.

For descent take one step $L/K$ with group
$G=\langle s\rangle$. A successful twist upstairs
is invariant under $G$, since conjugation preserves
the good base change parameters and the twist is
unique. Any invariant unitary Hecke character of
$L$ is $\chi\circ N_{L/K}$ for a unitary Hecke
character $\chi$ of $K$. To see this, write $J_L$
for the full id\`ele class group. For $x$ in the
norm kernel the product of its conjugates is one,
so assigning $x$ to $s$ defines a one-cocycle.

By $H^1(G,J_L)=0$ \cite[Ch.~VII, p.~219, proof of
Theorem~7.1]{CFT}, we have $x=s(y)/y$.
Thus the invariant character factors through the
norm image. The resulting character is continuous
on the norm-one part by compactness
\cite[Ch.~V, 4.4 and pp.~171--172]{CFT}, and on
the positive real factor by the continuous section
obtained by scaling at infinity. The norm image
is open with quotient $G$ by global reciprocity
\cite[Ch.~V, Theorem~5.3]{CFT}. Extend across
this quotient by choosing a $|G|$-th root of the
value on the $|G|$-th power of a lift of $s$.

Denote the left side of \eqref{eq:quintscalarcube}
over $K$ by $M_K(\chi)$. Then
\[
 M_L(\chi\circ N_{L/K})=
       \sum_{\lambda\in\widehat G} M_K(\chi\lambda).
\]
In fact higher relative residue degrees contribute
a bounded prime sum before normalization, and a
split prime contributes $|G|$ identical terms.
This is exactly the character sum on its Frobenius.
The normalizing prime sums have ratio tending to
one by the simple zeta poles. Since the left side
is one for the descended character's pullback,
exactly one summand is one. This gives descent
through the tower using only degree-two base change.

There is a further consequence when the twist
fails over $F$. Let $E/F$ be finite Galois with
nilpotent group $G$, and fix any conjugacy class
$\mathcal C$ in $G$. Each of the four vanishing
column means following \eqref{eq:quintscalarcube}
still vanishes with the additional restriction
$\Frob_v(E/F)\in\mathcal C$, for every unitary
$\chi$ over $F$. Indeed take $s\in\mathcal C$,
$H=\langle s\rangle$ and $K=E^H$. The field $K$
is reached by a cyclic tower. For any proper
subgroup of a finite nilpotent group the first
term of the upper central series escaping the
subgroup normalizes it, by the defining commutator
condition. Thus the subgroup grows inside its
normalizer by a prime index normal step, taking
a subgroup of prime order in the quotient.
Iteration and reversal give the tower.

Over $K$ apply vanishing to $\chi\circ N_{K/F}$
times each character of $H$ and use Fourier
inversion to impose Frobenius $s$ in $E/K$.
Again only relative degree one contributes to
the mean. For a downstairs Frobenius $g_0$ the
degree-one primes correspond to fixed cosets
$xH$ of $g_0$ on $G/H$, since these are precisely
the one-element orbits of the unramified
decomposition group. Their upstairs Frobenius
is $x^{-1}g_0x$. Exactly $|C_G(s)|/|H|$ such
cosets give $s$ if $g_0\in\mathcal C$, and none
otherwise, by counting conjugators. All local
columns and scalar ratios at these degree-one
primes are unchanged. Division by this positive
factor proves the assertion. We have used
nilpotence here to reach the cyclic fixed fields,
a step that need not hold for a solvable group.

\emph{What solvable Frobenius data can predict.}
Keep the failure assumption, but now let $E/F$
be any finite solvable Galois extension with group
$G$. Write $g_v$ for its Frobenius, and $I_v$
for the indicator of any one of the four columns
in the scalar comparison. For every part $X$ of
the partition in \eqref{eq:soldelta} we have
\begin{equation}\label{eq:quintscalarpart}
   \mathbb M\left(I_v\,{\bf1}_{g_v\in X}
                         \delta_v\chi_v\right)=0 .
\end{equation}
In particular every ordinary class works when
$G$ is metabelian, since the derived subgroup
of every subgroup is then abelian.

Indeed take any subnormal $H\subseteq G$ and
linear character $\lambda$ of $H$. The subnormal
chain refines to prime cyclic steps by solvability
of each quotient. Over $E^H$ apply column vanishing
with the norm pullback of $\chi$ times the Hecke
character of $\lambda$ by reciprocity. The same
degree-one calculation now weights each fixed
coset $xH$ by $\lambda(x^{-1}g_vx)$, so downstairs
the multiplier is $\Ind_H^G\lambda(g_v)$.
Equation~\eqref{eq:soldelta} proves the assertion.
Only the finite group identity there is used.
For $S_4$ this argument gives a single vanishing condition on
the union of transpositions and four-cycles,
since all these induced characters are constant
on that union.

There is nevertheless a quantitative obstruction
to prediction even by an arbitrary function
$f:G\to\C$ constant on ordinary conjugacy classes.
On the primes split in $P$ put $Z_v=\delta_v\chi_v$
and normalize means conditionally on this splitting,
writing $\mathbb M_P$ for $60$ times the restricted
mean and $\underline{\mathbb M}_P$ for its lower
limit. For each part put
\[
       f_X=|X|^{-1}\sum_{x\in X} f(x).
\]
Then
\begin{equation}\label{eq:quintscalarerror}
 \underline{\mathbb M}_P |Z_v-f(g_v)|^2
 \ \ge\ \sum_X\frac{|X|}{|G|}\,|f_X|^2 .
\end{equation}
Indeed $E\cap P=F$ since $A_5$ has no nontrivial
solvable quotient. Thus conditional on splitting,
the Frobenius classes in $G$ have the uniform
group weights by Chebotarev. On each part the
conditional average of the difference tends to
$-f_X$ by \eqref{eq:quintscalarpart}. Apply the
squared-mean inequality to the finite collection
of parts with the prime weights before taking
lower limits. In particular a unit-modulus
prediction has error at least $1/|G|$ from the
identity part alone. If $f$ is constant on each
part, expansion of the square gives the exact
mean $1+|G|^{-1}\sum_{x\in G}|f(x)|^2$.

For sign predictions one obtains a sharper counting
statement. Suppose $\chi^2=\nu^{-1}$ and $f$ takes
values in $\{1,-1\}$. On each part $X$ the two
values of $Z_v$ have equal conditional mass.
Consequently the lower conditional proportion
of disagreements among split primes is at least
\[
       \frac1{2|G|}\sum_X |X|\,|f_X| .
\]
Indeed on each part the absolute difference of
the positive-sign proportions bounds the disagreement
proportion from below. This gives disagreement
exactly $1/2$ for metabelian $G$ and at least
$1/4$ for $S_4$, since the even elements there
lie in the subnormal metabelian $A_4$ and hence
their parts are ordinary classes. In particular
no fixed finite solvable quotient can predict the
signs up to density zero in the failure case.
The bound from the identity alone is not uniform
as the quotient grows.

\emph{Separating the two odd classes of the symmetric group.}
The bound $1/4$ just obtained for $S_4$ improves
to exactly $1/2$ once we allow nonnormal cubic
base change. More generally, let $E/F$ be solvable
Galois with group $G$. Suppose $G$ has an abelian
normal subgroup $N$ such that $G/N$ embeds in
a finite product of copies of $S_3$ and a finite
abelian group. Then \eqref{eq:quintscalarpart}
holds for every ordinary conjugacy class in place
of $X$. Consequently on primes split in $P$ every
unit-modulus class prediction has mean squared
error two, and in the sign setting every sign
prediction disagrees with conditional proportion
$1/2$.

First consider any intermediate field $K$ reached
by cyclic prime steps and cubic steps, including
nonnormal ones. Both degree-two base changes exist
and stay cuspidal. Indeed $E$ is disjoint from $P$,
so the current projective quotient at every stage
is still $A_5$. The cyclic argument above applies.
For each nonnormal cubic step use
\cite[Theorem~1 and preceding definition, p.~172]{MaoRallis}.
The exceptional representation there is a twist
of quadratic induction, hence has a nontrivial
quadratic self-twist by the inducing extension's
character. This is impossible since at primes
split in the current $A_5$ field the trace is
nonzero, and some such primes are inert in that
quadratic extension. The central characters pull
back by norms, preserving unitarity, and the
unramified norm rule raises roots to the residue
degree. Thus the ratio orders and complementary
adjoints persist, and the local construction gives
the tenth transfer as before.

Failure of the twist over $F$ implies failure
over $K$. Otherwise a successful twist over $K$
would pull up to $E$ through cyclic steps, since
$E/K$ is solvable Galois. Both degree-two cusps
so obtained over $E$ agree with those reached
directly through cyclic steps from $F$, by the
good root formula and strong multiplicity one.
This contradicts cyclic descent to $F$. No descent
theorem across a nonnormal cubic step is required.

Fix $s\in G$. For each $S_3$ coordinate choose the
cyclic subgroup generated by the image of $s$,
using a subgroup of order three if that image is
trivial. Intersect $G$ successively with the inverse
images of these subgroups, and denote the final
subgroup by $H$. At each step the index is one,
two or three, by the orbit of the identity coset
in the corresponding $S_3$ coset space. Hence
$K=E^H$ is reached by the allowed steps. We have
$s\in H$, and $H/N$ is abelian by construction,
so $H$ is metabelian. Apply \eqref{eq:quintscalarpart}
over $K$ with the norm pullback of $\chi$ and
the $H$-conjugacy class of $s$ in $E/K$.
In the degree-one comparison the number of cosets
$xH$ with $x^{-1}g_vx$ in that class is
\[
       {\bf1}_{g_v\sim_G s}\,
               \frac{|C_G(s)|}{|C_H(s)|}.
\]
Indeed each element of the class has $|C_G(s)|$
conjugators when $g_v\sim_G s$, and one divides
the count by $|H|$. This proves the claimed
vanishing, and expansion of the squared error
gives the numerical assertions.

For $S_4$ use the normal Klein four group and
the quotient $S_3$ acting on the three partitions
into pairs. A transposition or four-cycle maps
to a transposition, so the subgroup used for
either has order eight and index three. Within
it these elements have different orders and are
separated. The same conclusion holds
for every subgroup of a finite product of copies
of $S_4$, by intersecting with the product of
the Klein four groups.

\emph{The exact range of the cyclic and cubic character multipliers.}
For a finite solvable group $G$ let $\mathcal H$
consist of subgroups reached from $G$ by descending
steps, each normal of prime index or of index three.
In the scalar problem every $\Ind_H^G\lambda$ with
$H\in\mathcal H$ and $\lambda$ linear is an available
multiplier in the vanishing assertion, by the cubic
argument and the degree-one comparison above.
We determine their span.

For $s\in G$ let $J$ be the intersection of all
members of $\mathcal H$ containing $s$. It belongs
to $\mathcal H$. Indeed intersecting a chain with
any subgroup preserves the allowed steps after
deleting repetitions. For a normal step this follows
by mapping into the prime cyclic quotient, and for
a cubic step the restricted index is an orbit size
at most three. An index-two step is normal.
Applying this to two chains in succession proves
closure under intersection. Put
\begin{equation}\label{eq:quintcubicpart}
          Y_s=\bigcup_{x\in G}x(sJ')x^{-1},
          \qquad J'=[J,J].
\end{equation}
Then the $Y_s$ partition $G$, and the span in
question consists exactly of the functions constant
on these parts.

To prove this, $s$ generates $J/J'$, since otherwise
a prime cyclic quotient killing $s$ would give a
smaller member containing it. Moreover $J$ has
no quotient $S_3$. Every element of $S_3$ belongs
to a proper subgroup of index two or three, which
would again give a smaller member. Thus every
index-three subgroup of $J$ is normal, by the
transitive coset action. Every $y\in sJ'$ therefore
has the same smallest member $J$ as $s$. Otherwise
intersect a chain reaching a smaller member with
$J$. Its first proper step would be a normal
prime-index subgroup containing $y$, impossible
since $y$ also generates the abelianization.

This proves the partition assertion by conjugation.
For the span, the fixed cosets for each induced
character are unchanged on $sJ'$ by minimality,
and so are the values of the linear character on
the conjugates contributing to the trace. Conversely
the proof of \eqref{eq:soldelta} applies with $J$
in place of $K$ since two conjugates of $sJ'$
meeting at a point have the same smallest subgroup
there and hence coincide. This gives every part
indicator. In particular if $C_{J'}(s)=1$ then
conjugation by $J'$ fills $sJ'$ by orbit counting,
so the part is an ordinary class.

This description cannot be refined by merely
passing to a larger finite quotient and averaging
back. Indeed for a surjection $q:\widetilde G\to G$
with kernel $D$, the image of an allowed chain
is allowed after repetitions are removed, by the
index formula. The average on each fibre of an
induced character from $\widetilde H$ is zero
if its linear character is nontrivial on
$\widetilde H\cap D$. Otherwise it is the induced
character from $q(\widetilde H)$ of the descended
character. To see this, averaging the matrices of
$D$ projects onto the invariant vectors. In the
induced function model these are functions constant
on $D$-cosets, whose equivariance under
$\widetilde H$ is exactly the stated condition.
Conversely a chain and linear character downstairs
pull back to the corresponding multiplier upstairs.

An obstruction exists even with nilpotent derived
group and coprime action. Take
\[
 T=Q_8\rtimes\langle a\rangle,\qquad
 Q_8=\{\pm1,\pm i,\pm j,\pm k\},\qquad
 |a|=3,
\]
with $a$ cycling $i,j,k$ in the quaternion group.
Then $[a,Q_8]$ generates $Q_8$, since the
commutators include $ji^{-1}=k$ and its cyclic
translates. Thus $T'=Q_8$, and $T$ has no quotient
$S_3$ since its abelianization has odd order.
The smallest member for $a$ is $T$ by the
first-step argument above. Its part $aQ_8$ contains
two classes of size four, represented by $a,-a$.
Indeed their orders are three and six, and the
centralizer in $Q_8$ is $\{\pm1\}$. The same holds
for $a^2Q_8$. Thus the multipliers do not distinguish
these classes.

In fact no positive uniform lower bound for sign
disagreement follows solely from vanishing against
these multipliers and uniform group weights.
Consider $G=T^r$. In a tuple $s$ call a coordinate
active if it lies outside $Q_8$. For each active
coordinate the individual quaternion factor lies
in $J'$ of \eqref{eq:quintcubicpart}. To verify
this, follow a chain containing $s$. While the
factor is present it is generated by commutators
with $s$, since the coordinate is conjugate to
$\pm a$ or $\pm a^2$. It survives every normal
prime step. In a cubic coset action its image
has order at most two, as a $2$-subgroup of $S_3$.
Conjugation by the image of $s$ preserves that
image and hence centralizes it. The commutator
description makes the image trivial. Thus the factor
survives to $J$ and lies in $J'$ as claimed.

Choose the uniform distribution on $T^r$. On a
tuple with an active coordinate predict $+1$ or
$-1$ according as the first active coordinate has
order three or six, and take the actual sign equal
to the prediction. On the remaining tuples predict
$+1$ and take a fair independent sign. This is a
class prediction. The conditional sign mean on
each part is zero, because the active coordinates
are fixed as a set on a part, and each active
quaternion coset varies uniformly there by the
factor inclusion just proved. Yet the disagreement
probability is only $3^{-r}/2$. This example is
a finite probability model for the character
constraints alone. It supplies no automorphic
pair with the indicated distribution.

\emph{Three further comparisons for the binary tetrahedral group.}
Suppose now $E/F$ has group $T$ as above and keep
the failure assumption of \eqref{eq:quintscalarpart}.
For $b=a,a^2$ let $\mathcal C_b^+,\mathcal C_b^-$
be the classes of $b,-b$ respectively. Use $I_1,I_3,
I_5,I_{5'}$ for the four prime indicators in the
matrix following \eqref{eq:quintscalarcube}, retaining
the local ordering at five. Write $Z_v=\delta_v\chi_v$
on their union for an arbitrary unitary $\chi$.
Let $\mathbb M_\sigma$ denote the normalized prime
sum with weights $q_v^{-\sigma}$ before taking
$\sigma\downarrow1$. Define
\[
 p_j^\pm(\sigma)=\mathbb M_\sigma
       \big(I_j\,{\bf1}_{g_v\in\mathcal C_b^\pm} Z_v\big),
 \qquad j=1,3,5,5'.
\]
Then, in this order of coordinates,
\begin{equation}\label{eq:quinttetbias}
 p^+(\sigma)=-p^-(\sigma)+o(1)
       =p_1^+(\sigma)(1,20,12,12)+o(1).
\end{equation}
In particular the mean on the positive class
conditional on projective order one differs by
$o(1)$ from the corresponding conditional means
at order three and at order five taken as a whole.
Indeed $E$ and $P$ are disjoint, giving mass
ratios $1:20:24$ by Chebotarev. This makes no
separate independence assumption about the two
local columns at five.

For the first equality, $bQ_8$ is a part of
\eqref{eq:quintcubicpart}. To separate the two
classes take the faithful representation $\theta$
of $T$ in the unit quaternions. Explicitly use
$i,j,k$ as quaternion units and take
$a=(-1-i-j-k)/2$. Direct multiplication gives
$a^3=1$ and conjugation cycles the units. The
usual matrices
\[
 i\longmapsto\begin{pmatrix}\sqrt{-1}&0\\0&-\sqrt{-1}\end{pmatrix},
 \qquad
 j\longmapsto\begin{pmatrix}0&1\\-1&0\end{pmatrix}
\]
give determinant one and trace twice the real
part for unit quaternions. The representation is
irreducible since $j$ exchanges the eigenlines
of $i$. Its trace on the two classes is $-1,+1$.
Langlands--Tunnell as in Subsection~\ref{ssec:descent}
gives a unitary degree-two cusp $\Theta$ realizing
$\theta$. The projective image of
$\theta$ is $T/\{\pm1\}=A_4$ (the cyclic factor
permutes the three nonidentity elements of the
Klein four group). In particular $\Theta$ is
not dihedral. Indeed a quadratic self-twist would
be trivial at all primes split in $E$ and thus
factor through $T$, which has odd abelianization.

The products $\pi\boxtimes\Theta$ and
$\tau\boxtimes\Theta$ are cuspidal by
\cite[Theorem~M, p.~54]{RamSL2}. Neither pair
of factors consists of twists, since at primes split
in $P$ with $g_v\in\mathcal C_a^+$ the first
factor is scalar and the second is not. All
three factors are nondihedral by the self-twist
exclusions. The products are unitary by their
central characters. Moreover no unitary twist
of either product equals either normalized cubic
cusp, since the same primes give absolute traces
two and four respectively.

Multiply the first three trace products following
\eqref{eq:quintscalarcube} by the real trace of
$\Theta$, twisting also by $\chi$ and any character
of $T/Q_8$. Place $\Theta$ on a degree-two
factor, using reality when the factor is conjugated.
Each pairing now has mean zero. The first compares
degrees four and two, and the next two compare the
inequivalent degree-four cusps just considered.
Fourier inversion on $T/Q_8$ restricts the sums
to $bQ_8$. Hence the first three matrix rows
annihilate $p^+-p^-$ up to $o(1)$. Subtracting
the middle rows equates the last two coordinates
up to $o(1)$ since $t\ne t'$. With these coordinates
equal to $z$ and the first two denoted by $x,y$,
the remaining equations are
$4x+y-2z=8x-y+z=0$ up to $o(1)$. This proves
\eqref{eq:quinttetbias} without assuming that the
individual limits exist.

The fourth row evaluates to $60$ on the vector
in \eqref{eq:quinttetbias}. Thus full separation follows from a weak
unitary isobaric transfer of $C(\tau)\boxtimes\Theta$
with the prescribed tensor roots, which exists by \cite[Theorem~1.1(10)(a)]{CompBI}. Indeed this transfer is cuspidal, hence unitary by \cite[Theorem~1.1(10)(a)]{CompBI}. Its squared trace
mean factors by disjointness, since the squared
absolute trace of $C(\tau)$ takes values
$16,0,1,1$ at orders $1,2,3,5$ and the other
factor is the squared absolute character of
$\theta$. Both factors have mean one. A degree-eight
cusp pairs to zero with every twist of $C(\pi)$,
supplying the missing row after the same Fourier
inversion. The remaining classes inside $Q_8$
are already separated by \eqref{eq:quintscalarpart}
since $Q_8$ is nilpotent and subnormal and its
derived group is abelian. Hence the two classes are fully separated. Without this
transfer, \eqref{eq:quinttetbias} alone would allow opposite
nonzero biases on the two classes.

\emph{A canonical degree-eight descent and the lost cube roots.}
Let $K=E^{Q_8}$ and $\kappa$ generate the character
group of $K/F$. Write $D_v$ for the desired local
tensor parameter $C(\tau)_v\otimes\theta(g_v)$
at a good prime. There exists a unique unitary
degree-eight cusp $D$ satisfying
\begin{equation}\label{eq:quintcubicroots}
 \begin{gathered}
 D^\vee\otimes\omega_\tau\simeq D,\qquad
 D(v)=D_v \quad(v\text{ split in }K),\\
 D(v)^3=D_v^3\quad(v\text{ inert in }K).
 \end{gathered}
\end{equation}
Here $D(v)$ denotes the good semisimple parameter,
equalities are up to conjugacy, and finitely many
places are omitted. These assertions use only
cyclic induction and base change.

Indeed let $M=E^{\langle i\rangle}$ and choose the
character $\lambda$ of $\langle i\rangle$ taking
$i$ to $\sqrt{-1}$. Its induction to $Q_8$ equals
$\theta|_{Q_8}$, since $j$ exchanges the two distinct
eigenlines. Base change $\tau$ through $K$ to $M$,
form $C(\tau_M)$, twist by $\lambda$ via reciprocity
and induce to $K$. Use the cyclic operations and
good root formula of Section~\ref{sec:induceddescent},
in particular \cite[Ch.~III, Definitions~4.1, 6.1
and Theorem~6.2]{AC}, \cite[Theorem~1.3, p.~523]{Mild}
and \cite[Proposition~2.3.1(2),(4), pp.~53--54]{RamSL2}.

The two base changes and the normalized cube
are cuspidal by the ratio-order argument. At each
good prime $w$ of $K$ the induced sum $W$ has the
tensor roots of $C(\tau_K)_w$ and
$\theta|_{Q_8}(\Frob_w)$. At split primes of $M/K$
this is the union for the two characters, and at
inert primes it follows by taking both square roots
of each squared cubic-parameter root times the
upstairs character value. Thus over $v$ the roots
are those of $D_v^{f(w/v)}$. The squared trace mean
is one by disjointness over $K$ of $PK$ and $E$,
using irreducibility on $Q_8$ and the same absolute
cubic traces as before. Hence $W$ is cuspidal.

Induce $W$ from $K$ to $F$. The resulting unitary
isobaric sum has three copies of $D_v$ at split
primes and all cube roots of the eigenvalues of
$D_v^3$ at inert primes. Its squared prime norm
is three. Indeed the trace vanishes at inert primes,
and at split primes the squared trace has conditional
mean nine by the same disjointness calculation,
with split density $1/3$. There are therefore three
distinct cusps of multiplicity one. Each has good
roots of modulus one. Base changing the sum back
to $K$ gives three copies of $W$ by the root formula.
Consequently every constituent base changes to a
positive number of copies of $W$, necessarily one,
so all degrees are eight. Twisting by $\kappa$
permutes the three cyclically, since invariance
of one central character would require $\kappa^8=1$.
The operation $X\mapsto X^\vee\otimes\omega_\tau$
preserves the sum by the local roots and reverses
this cycle. It fixes exactly one cusp, giving $D$.

For uniqueness, any further solution has the same
base change $W$. Inducing back its base change
amounts to adding its three twists by powers of
$\kappa$, by the same split and inert formulas.
It must therefore be the fixed constituent.
In particular a transfer of the prescribed tensor
roots, if it exists, equals $D$.

We can now localize the missing fourth comparison. Write
$e_v=\tr D_v-\tr D(v)$. In the notation of
\eqref{eq:quinttetbias} one has
\[
  -120p_1^+(\sigma)=
  \mathbb M_\sigma\!\left(
    {\bf1}_{g_v\in bQ_8}\chi_v e_v
               \overline{\tr C(\pi)_v}\right)+o(1).
\]
Indeed the term with $D(v)$ alone has mean zero
by degree and the three twists by $\kappa$.
The term with $D_v$ is the fourth row applied to
$p^--p^+$. Thus it would suffice to prove that
this error pairing tends to zero. This requires
less than identifying every inert root.

To illustrate the local ambiguity, restrict to
$g_v\in\mathcal C_b^+$ and divide the eight roots
by $s'_v$. At projective orders one and three
their prescribed multiplicities at $1,\zeta,\zeta^{-1}$
for a primitive cube root $\zeta$ are $(0,4,4)$
and $(2,3,3)$, respectively. This follows by
multiplying the normalized cubic roots by
$\zeta,\zeta^{-1}$. Replacing either triple by
$(4,2,2)$ respects inversion, determinant and
all cubed roots. It changes the respective traces
from $-4,-1$ to $2,2$. Even the squared norm and
the pairing against $\tau\boxtimes\Theta$ together
allow such changes in a model of local data.
Indeed their increments at order one are $-12,-12$
and at order three are $3,3$, since the normalized
comparison traces are $-2,1$. Altering mass $u$
at order one and $4u$ at order three for sufficiently
small $u>0$ preserves both averages. The available
masses have ratio $1:20$ by disjointness.
This calculation concerns just these constraints and
does not assert the existence of a second
automorphic descent.

\emph{Joint constraints on the two descents.}
Write $D_\tau=D$ and construct $D_\pi$ by the
same procedure. Under the failure assumption
they are inequivalent even up to unitary twist.
Indeed equality after twisting would give equality
of the two degree-eight systems over $K$ after
norm pullback. At primes split completely in $E$
the tetrahedral parameter is trivial, so cancelling
two identical copies gives the twisted equality of
normalized cubes there. After base change of the
two original degree-two cusps to $E$, this equality
of normalized cubes holds at all relative degree-one
primes outside a finite set. Higher relative degrees
have zero prime mass. Since the roots have modulus
one, orthogonality gives equality upstairs, contrary
to persistence of failure.

Fix a nontrivial coset $bQ_8$ and use its conditional
prime weights. Each descent has conditional squared
trace mean one and the two have conditional inner
product zero even after twisting either by a unitary
character. Indeed projection to the coset uses the
three powers of $\kappa$, and neither cusp has a
nontrivial cubic self-twist by degree. The same
projection gives orthogonality to each lower-rank
unitary cusp with bounded good roots.

A perfect sign prediction on this coset
requires the following estimate. Assume $\chi^2=\nu^{-1}$
and suppose $Z_v$ agrees with $\tr\theta(g_v)$
up to a set of prime mass zero on the coset at
projective orders one, three and five. For either
descent we then have
\begin{equation}\label{eq:quinttetbudget}
 \limsup_{\sigma\downarrow1}
 \mathbb E_\sigma\bigl(|\tr D_\rho(v)|^2
       \mid g_v\in bQ_8,\ \operatorname{ord}(g)=5\bigr)
       \le \tfrac34,\qquad \rho=\pi,\tau ,
\end{equation}
where $\mathbb E_\sigma$ uses the same normalized
prime weights as before conditioning and $g$ is
the projective Frobenius in $A_5$.

To see this for $D_\tau$, let $X$ be its trace
divided by $s'_v$ and multiplied by $-\tr\theta(g_v)$
on the three indicated orders. It is real by
twisted duality. Orthogonality to $\pi,C(\pi)$
and the normalized fifth transfer of $\pi$,
with $D_\tau$ twisted by $\chi$, makes $X$
orthogonal on this coset to the first, third and
fourth rows of the odd table. Indeed $Z_v$ supplies
the required sign up to a negligible set. The
fifth transfer is cuspidal by the squared trace
mean $(36+24)/60=1$. Orthogonality to
$\tau\boxtimes\Theta$ gives the second row
directly. These comparisons have no contribution
at involutions because the comparison traces vanish
there. The four rows are independent, so the
restricted first moments of $X$ at orders one
and three tend to zero, by solving the equations
before taking limits. For $D_\pi$ interchange
the two cusps and invert $\chi$, using the normalized
fifth transfer of $\tau$ supplied by $\tau\boxtimes A$
by the same table.

At orders one and three the eight roots after
this scalar and sign normalization have cube one.
They are invariant under inversion. Hence the
trace belongs to $\{-4,-1,2,5,8\}$ by counting
reciprocal pairs. On these values $X^2\ge X+2$.
The contribution of the two orders to the
conditional second moment is therefore at least
$2(1+20)/60$ in the limit inferior. Dropping
the nonnegative involution contribution leaves
at most $18/60$ for order five, of mass $24/60$.
This proves \eqref{eq:quinttetbudget}.

The bound is sharp for the stated local and
moment constraints. We describe a finite probability
model on a nontrivial coset only. Choose the
projective element uniformly, with the fixed
ordering of the table, and independently choose
the tetrahedral element uniformly on the coset.
Take $\chi=1$, $s_v=1$ and $s'_v=\tr\theta(g_v)$,
so the sign agrees exactly. For the two descents
choose their normalized reciprocal root sets
independently conditional on these data, using the
following rules for each. Normalize by dividing
by the corresponding scalar and multiplying by
$-\tr\theta(g_v)$ as above.
\begin{itemize}
\item At orders one and three take multiplicities
$(2,3,3)$ or $(4,2,2)$ at the cube roots of unity
with probabilities $2/3,1/3$, respectively.
The trace has mean zero and second moment two.
At order two retain the normalized tensor roots,
of trace zero.
\item At order five put $u=\exp(2\pi i/5)$ and
$\zeta=\exp(2\pi i/3)$. Take two reciprocal pairs
based at each of $u,u^2$, meaning pairs
$(u^k\zeta^h,u^{-k}\zeta^{-h})$ for $k=1,2$.
Their cubes are fixed for every choice of $h$.
Taking $h=1,2$ at each base gives trace one.
Taking all $h=0$ gives trace $-2$. Taking both
exponents zero at $u$ and $0,1$ at $u^2$ gives
trace
\[
 w=2(2\cos(2\pi/5))+2\cos(4\pi/5)
                   +2\cos(22\pi/15)
   =(\sqrt5-3)/2-2\sin(\pi/30).
\]
Thus $-3/4<w<0$, using $\sin x\le x$ for positive
$x$. A mean-zero mixture of $1$ and $-d$ has
second moment $d$, by assigning mass $d/(1+d)$
to one. Mixing these laws for $d=-w$ and $d=2$
therefore gives mean zero and second moment $3/4$.
\end{itemize}
All these multisets satisfy inversion, determinant
one and the required cubed roots. The conditional
mean-zero choices give zero pairing with every
trace determined by the original local data and
zero mutual pairing by conditional independence.
Each overall squared norm is
$(21\cdot2+24\cdot3/4)/60=1$. Thus the mutual and
lower-rank pairings of the descents on this coset
alone cannot exclude perfect prediction. The
model makes no assertion of global automorphy.

\emph{A discrepancy among four power sums.}
An arithmetic restriction follows from the small second
moment in \eqref{eq:quinttetbudget}. Continue to
condition on $g_v\in bQ_8$, and denote the resulting
weighted expectation by $E_\sigma$. Assume
$\chi^2=\nu^{-1}$ but allow mistakes in the prediction.
Put $S={\bf1}_{\operatorname{ord}(g)\in\{1,3\}}$
and $W={\bf1}_{\operatorname{ord}(g)=5}$. Let
$\epsilon_\sigma$ be the conditional mass of primes
with $S+W=1$ and $Z_v\ne\tr\theta(g_v)$, counting
no mistakes at involutions. For $\rho=\pi,\tau$ put
\[
 L_k(\sigma)=E_\sigma|\tr(D_\rho(v)^k)|^2,\qquad
 \mathcal L(\sigma)=\tfrac14
       \sum_{k\in\{1,7,11,13\}} L_k(\sigma).
\]
Here we take powers of the parameter before tracing.
Then
\begin{equation}\label{eq:quinttetconj}
 \mathcal L(\sigma)\ \ge\
       \frac{25}{14}-\frac{296}{49\sqrt3}\sqrt{\epsilon_\sigma}
           +o(1).
\end{equation}
Thus perfect prediction up to zero mass forces
$\liminf_{\sigma\downarrow1}\max_{k=7,11,13}L_k(\sigma)
\ge43/21$, since $L_1(\sigma)\to1$. Conversely,
an upper bound $\mathcal L(\sigma)\le1+o(1)$
would force
$\liminf_{\sigma\downarrow1}\epsilon_\sigma
\ge3(77/592)^2$.
The upper bound is an additional hypothesis.
The existence of the original cusp provides no
automatic transfer for its conjugate roots.

We prove the local estimate first. Use the real
normalized trace $X$ from the preceding proof,
with the corresponding scalar for each descent.
On $S=1$ the four powers permute the cube roots,
so all four squared absolute traces equal $X^2$.
On $W=1$ let $A$ be their average. We claim
\[
            A\ge 4-\frac{48}{49}(X+3/4)^2 .
\]
Indeed the normalized roots have cubes equal to
each primitive fifth root twice. Inversion and
the cubing rule therefore give exactly the two
pairs at each base $u,u^2$ described above, with
unordered choices of exponents from $\{0,1,2\}$.
The four powers give all units modulo fifteen up
to sign. For verification, the entries of the
following matrix are $4A$, indexed on both axes
by $00,01,02,11,12,22$ in that order:
\[
 \begin{pmatrix}
 16&25&25&76&46&76\\
 25&16&16&49&19&49\\
 25&16&16&49&19&49\\
 76&49&49&64&34&64\\
 46&19&19&34&4&34\\
 76&49&49&64&34&64
 \end{pmatrix}.
\]
To compute it, form the multiset $R$ of eight
exponents $\pm(3j+5h)$ modulo fifteen, taking
$j=1,2$ and the two chosen $h$ at each base.
Each entry is
\[
 \frac12\sum_{r,s\in R}
       (3{\bf1}_{3\mid r-s}-1)(5{\bf1}_{5\mid r-s}-1).
\]
This follows on expanding the squared absolute
trace and summing separately over nonzero residues
modulo three and five by the Chinese remainder
theorem. The factor one half removes opposite
units. Only the choice $12,12$ gives $A<4$. There $X=1$ and $A=1$,
giving equality in the claim.

For the global estimate set $X=0$ at involutions.
Since the omitted contribution to $L_1$ is
nonnegative, $E_\sigma WX^2\le 1-E_\sigma SX^2+o(1)$.
The local estimate and $X^2\ge X+2$ on $S=1$
give
\[
\begin{aligned}
 49\mathcal L(\sigma)
 &\ge 49 E_\sigma SX^2+
     E_\sigma W(169-72X-48X^2)\\
 &\ge 194 E_\sigma S+169 E_\sigma W-48
       + E_\sigma X(97S-72W)+o(1).
\end{aligned}
\]
The constant terms tend to $175/2$ by the masses
$21/60,24/60$. It remains to bound the signed term.

Write $B=97S-72W$ in the orthonormal basis of four
odd rows, with the original weights
$(1,20,12,12)/60$. Let $B_0$ be its projection on
the degree-two row belonging to $\rho$, and put
$B_1=B-B_0$. As in the proof of
\eqref{eq:quinttetbudget}, the direct comparison
with $\rho\boxtimes\Theta$ gives $E_\sigma XB_0=o(1)$.
The other three comparisons, retaining the sign
$Z_v\tr\theta(g_v)$ this time, give
$E_\sigma XB_1 Z_v\tr\theta(g_v)=o(1)$ on the
noninvolution columns. The table weights hold even on this coset.
Indeed the adjoint trace $a_v$ has conditional
mean zero by projection with the three powers
of $\kappa$, since every twist of the adjoint
cusp has mean zero. Off order five its values
are fixed by the order, whose conditional masses
are unchanged by disjointness. As before the sum
and weighted sum of the two remaining masses
determine them uniquely. Hence
\[
 E_\sigma B_1^2\le E_\sigma B^2+o(1)
     =\frac{21\cdot97^2+24\cdot72^2}{60}+o(1)<74^2
\]
near one. Subtract the signed comparison from
$E_\sigma XB_1$. The difference is supported on
the mistakes with multiplier two. To bound it, the
mistakes have the same asymptotic proportion on
each column. Indeed \eqref{eq:quinttetbias} gives
the signed sums with weights $Z_v\tr\theta(g_v)$
on the full coset proportional to $(1,20,12,12)$
up to $o(1)$. Subtract these from the column
masses and divide by two. Since the four masses
sum to $3/4$, the mistake contribution to
$E_\sigma B_1^2$ is at most
$(4/3)74^2\epsilon_\sigma+o(1)$.
Cauchy's inequality with $E_\sigma X^2\le1+o(1)$
now proves \eqref{eq:quinttetconj}.

\emph{A single power and the integral multiplicity constraint.}
Continue with the same conditional weights and let
$\alpha_\sigma$ be the mass of order-five primes on
the coset where the normalized trace $X$ is irrational.
In fact
\begin{equation}\label{eq:quinttetirr}
 \frac12\le \frac94\alpha_\sigma+
 \sqrt{\frac{37}{50}
   \left(1-(1-8\epsilon_\sigma/3)^2\right)}+o(1).
\end{equation}
Here and below an expression under a square root
may be replaced by its positive part. Thus perfect
prediction requires irrational traces on at least
$2/9$ of the coset in lower limit, or $5/9$ of
its order-five primes. If $\alpha_\sigma\to0$,
the lower limit of the mistake mass is at least
$\frac38(1-\sqrt{49/74})$.

Indeed at order five rationality of $X$ implies
$X=1$ or $-2$. To see this, keep the multiset
description in the proof of \eqref{eq:quinttetconj}.
Writing $X=\sum_{j=1}^4 u^j c_j$, each $c_j$ is
a sum of two cube roots of unity. The powers
$u,u^2,u^3,u^4$ are independent over $\Q(\zeta)$:
the four substitutions $u\mapsto u^k$ fixing
$\zeta$, for $k$ prime to five modulo five, give
an invertible Vandermonde matrix. Since
$\sum_{j=1}^4u^j=-1$, rationality gives $c_j=-X$
for every $j$. The only real sums are $2,-1$.
In particular $X^2+X=2$ there, while for any real
$X$ we have $2-X-X^2\le9/4$. Adding the inequality
on $S=1$ yields
\[
 1+o(1)\ge E_\sigma X^2
 \ge 2E_\sigma(S+W)+E_\sigma X(S-W)-\tfrac94\alpha_\sigma .
\]
Use the same projection argument as above with
$B=S-W$. Its coefficient on the direct degree-two
row is $(2-20+12)/60=-1/10$, so the residual
$B_1$ has squared norm $3/4-1/100=37/50$.
Writing $U_v=Z_v\tr\theta(g_v)$ on the four columns
and $r=1-8\epsilon_\sigma/3$, their common signed
proportion gives
$E_\sigma B_1^2U_v=r(37/50)+o(1)$.
Since $E_\sigma XB_1U_v=o(1)$, replace $B_1$ by
$B_1(1-rU_v)$ in its pairing with $X$. Its squared
norm is $(37/50)(1-r^2)+o(1)$. Cauchy's inequality
proves \eqref{eq:quinttetirr}.

Now define the good parameters
\[
            Y(v)=D_\rho(v)^{13}\,\omega_\rho(\varpi_v)^{-6},
\]
where the power is taken on each eigenvalue.
Suppose, as an extra hypothesis, that these are
realized by a finite integral combination $Y$ of
unitary cusps with good roots of modulus one.
Realization means equality of the local multisets
with signed multiplicities outside a finite set.
Then either $Y=D_\rho$, in which case
$\alpha_\sigma\to0$, or on each nontrivial cubic
coset
\begin{equation}\label{eq:quinttetvirtual}
                     \lim_{\sigma\downarrow1}L_{13}(\sigma)\ge7 .
\end{equation}

Write $D=D_\rho$. Removing a square root of the
central character of $\rho$ turns the operation
into the ordinary thirteenth power. At split
primes of $K/F$ this preserves the roots. Indeed
the normalized cubic roots are invariant under
this power at projective orders one, two and three,
and at five are the four primitive fifth roots
up to a common sign. The quaternion roots have
order dividing four. At inert primes the cubed
roots are preserved for the same reason, since
$\theta(g_v)^3$ is scalar. Moreover at inert
orders one, two and three the normalized roots
themselves have order dividing twelve by the
cubing rule. At order five, after the additional
sign normalization used for $X$, the thirteenth
power fixes $\zeta$ and acts transitively on the
four primitive fifth roots. Thus $Y=D$ implies
rationality of $X$ there by invariance and reality.

Let $R=1+\kappa+\kappa^2$ act by twisting.
Then $RY=RD$ by the local root identities,
since taking the union of the three twists at
inert primes depends only on the cubed roots.
Also $Y^\vee\otimes\omega_\rho=Y$ by inversion.
Both equalities hold in the integral group on
cusps by prime orthogonality. On each orbit of
the three twists the coefficients of $Y$ therefore
sum to zero except on the orbit of $D$, where
they sum to one. In particular singleton orbits
have coefficient zero.

On the orbit of $D$ the coefficients have the form
$(1-2h,h,h)$ for an integer $h$ by twisted duality.
A different three-element orbit preserved by this
duality has coefficients $(-2j,j,j)$ in a suitable
order, since duality reverses the cycle. Every
other nonzero orbit occurs with a distinct partner
of equal squared norm, each contributing at least
two since the integral entries sum to zero.
The global squared norm $N$ of $Y$ is the sum of
these squares. The two nontrivial cosets have the
same conditional squared norm $(3N-1)/2$.
Indeed the split coset has norm one by equality
with $D$ there, and the global pairing with the
$\kappa$-twist is real by integral multiplicities.
Fourier inversion therefore gives equal limits
on the other two cosets.

The contribution of the distinguished orbit is
$1-4h+6h^2$. Below five the only possibilities
for $N$ are one and three. One gives $Y=D$.
Three would give $Y=-D+D\otimes\kappa+
D\otimes\kappa^2$ with no further terms, so the
inert trace would be $-2\tr D(v)$. But on inert
primes split in $P$ the thirteenth power preserves
the normalized roots and the trace is nonzero
by the five possible integral values above.
Such primes have positive density, ruling out
three. This proves \eqref{eq:quinttetvirtual}.
In particular a genuine unitary isobaric realization
would give equality with $D$ by nonnegativity.
Neither realization is assumed in \eqref{eq:quinttetirr}.

\emph{Joint virtual realizations force equality.}
For the same descent $D$ consider all four systems
\[
 Y_j(v)=D(v)^{k_j}\omega_\rho(\varpi_v)^{(1-k_j)/2},
 \qquad (k_0,k_1,k_2,k_3)=(1,13,49,37).
\]
If all admit virtual realizations as above, then
\begin{equation}\label{eq:quinttetjoint}
                     Y_0=Y_1=Y_2=Y_3 .
\end{equation}
In particular the irrationality mass in
\eqref{eq:quinttetirr} tends to zero under this
joint hypothesis. We give the finite inequalities,
since a bound on one norm alone need
not suffice.

After removal of the scalar the roots have order
dividing sixty by the cubing rule and the split
formula. The four exponents satisfy
$k_j\equiv13^j\pmod{60}$, with $13^4\equiv1$.
Thus an equality of two systems implies its cyclic
translates by applying the same power to the local
roots and using orthogonality. The proof of
\eqref{eq:quinttetvirtual} works for each exponent
since all are one modulo twelve and prime to five.

In the period-two case the normalized order-five
multiset is invariant under exponent $49$, which
inverts $u$ and fixes $\zeta$. By inversion symmetry
the two exponents at each base must be $00$ or
$12$. When both bases have the same choice the
traces agree. Otherwise the two traces are
$2t-t'$ and $2t'-t$, with $t,t'$ the primitive
fifth-root pair sums. Their squares differ in
absolute value by $3\sqrt5$, since $t+t'=-1$.
The change of conditional squared norm is therefore
at most $3\sqrt5\cdot 24/60<6$, excluding period
two by \eqref{eq:quinttetvirtual}.

Suppose the period is four. On either nontrivial
cubic coset the conditional inner products of
any two systems belong to $1+3\mathbf Z$.
Indeed their global inner product $n$ is odd.
On the distinguished orbit the scalar product
of two vectors $(1-2h,h,h)$ is odd, and every
other contribution is even by the paired or
reversed orbits above. The local trace products
with conjugation are real by the common twisted
duality. The global pairing with a cubic twist
is an integer, so Fourier inversion again gives
equal conditional pairings on the two cosets.
Since the split pairing is one, each is $(3n-1)/2$.

At order five on the chosen coset write $x,y,z,t$
for the four real traces after removing the common
scalar and sign as for $X$. In the next calculation
let $\langle f\rangle$ denote the limit of
$E_\sigma Wf$ along a common convergent subsequence
for the finitely many local configurations.
Define
\[
 \begin{aligned}
 P&=(xy-x^2,xz-x^2,xt-x^2,yz-x^2),\\
 Q&=(y^2-x^2,z^2-x^2,t^2-x^2).
 \end{aligned}
\]
Since the four systems coincide elsewhere, each
$\langle P_i\rangle$ is a multiple of three and
each $\langle Q_i\rangle$ is at least six.
Also $\langle 1\rangle=2/5$ and
$\langle x^2\rangle\le13/20$, since the traces
at orders one and three have absolute value at
least one and total mass $21/60$.

The following rows assert pointwise inequalities
\[
 100mP_i-aQ_1-bQ_2-cQ_3+d x^2+
               eP_1+fP_2+gP_3\ \ge -h .
\]
\[
\begin{array}{rr|rrrr|rrr|r}
 i&m&a&b&c&d&e&f&g&h\\ \hline
 1&1&0&4&16&289&0&0&0&569\\
 1&-1&8&3&14&23&0&0&0&427\\
 2&1&23&0&51&3&-104&0&0&1779\\
 2&-1&14&0&4&0&-96&0&0&414\\
 3&1&13&0&0&317&-71&-26&0&257\\
 3&-1&0&0&0&0&-28&-89&0&3\\
 4&1&74&0&159&0&-536&-34&-133&3716\\
 4&-1&0&0&137&0&-1163&-208&-151&2031
\end{array}
\]
Once the preceding $\langle P_j\rangle$ vanish,
each row gives
\[
 100m\langle P_i\rangle\ge
      6(a+b+c)-13d/20-2h/5 .
\]
For the first seven rows the right sides exceed
$-300$, and the last gives $48/5$. The first
three pairs thus force successively
$\langle P_1\rangle=\langle P_2\rangle=
\langle P_3\rangle=0$, whereas the last forces
$-3<\langle P_4\rangle<0$. This contradiction
proves \eqref{eq:quinttetjoint} once the finite
inequalities are verified.

For
$0\le j\le7$ approximate $2\cos(2\pi j/15)$
by $C_j/M$, where $M=10^6$ and
\[
 C=(2000000,1827091,1338261,618034,
           -209057,-1000000,-1618034,-1956295).
\]
Each error is below $1/M$. Indeed for indices
$1,2,4,7$ the polynomial $X^4-X^3-4X^2+4X+1$
changes sign at the endpoints $(C_j\pm1)/M$,
and for $3,6$ use $X^2+X-1$ instead.
The polynomials follow by substituting
$X=r+r^{-1}$ for primitive fifteenth and fifth
roots respectively in the cyclotomic equations,
and decreasing cosine orders the roots.
The finite inequalities are checked by the
following integer verification. For $n\in\mathbf Z$ put
\[
 \rho(n)=\min(n\bmod 15,\ -n\bmod 15)\in\{0,\dots,7\},
\]
where residues modulo fifteen are nonnegative,
that is, lie in $\{0,\dots,14\}$. Let
\[
 D=\{00,01,02,11,12,22\},
\]
and for $v=v_1v_2$ and $w=w_1w_2$ in $D$, the two
digits of a pair being used separately, put
$R(v,w)=(3+5v_1,\,3+5v_2,\,6+5w_1,\,6+5w_2)$,
a list with repetitions retained. For
$k\in\{1,13,49,37\}$ define the integers
\[
 T_k(v,w)=\sum_{j\in R(v,w)}C_{\rho(kj)}
 =\sum_{l=1}^{2}\bigl(C_{\rho(k(3+5v_l))}
        +C_{\rho(k(6+5w_l))}\bigr),
\]
where the index of $C$ starts at zero as above.
Put $(x,y,z,t)=(T_1,T_{13},T_{49},T_{37})(v,w)$ and,
with indices starting at one,
\[
 \begin{aligned}
 (P_1,P_2,P_3,P_4)&=(xy-x^2,\,xz-x^2,\,xt-x^2,\,yz-x^2),\\
 (Q_1,Q_2,Q_3)&=(y^2-x^2,\,z^2-x^2,\,t^2-x^2).
 \end{aligned}
\]
For each of the eight rows $(i,m,a,b,c,d,e,f,g,h)$
of the table put
\[
 L(v,w)=100mP_i-aQ_1-bQ_2-cQ_3+dx^2
        +eP_1+fP_2+gP_3 .
\]
One verifies, for each of the eight rows, that
\[
 L(v,w)\ge(1-h)M^2\qquad
 \text{for all }(v,w)\in D\times D ,
\]
the $36$ pairs $(v,w)$ being ordered
lexicographically. As intermediate
values the floors of the eight minima
$\min_{(v,w)\in D\times D}L(v,w)$ divided
by $M^2$ are
\[
       -568,-426,-1778,-413,-256,-2,-3715,-2030 .
\]
Each trace approximation after division by $M$
has error at most $4/M$ and magnitude at most
eight, so each product has error at most $64/M$.
After expanding differences, the sum of absolute
coefficients in any row is below $4000$.
Thus the rounding error is less than one, proving
the claimed inequalities with room to spare.

\emph{An analytic substitute for joint virtual realization.}
Keep the four local systems $Y_i(v)$ but assume
no automorphy for $i>0$. Fix one nontrivial cubic
character $\kappa$ of $K/F$. For $0\le i\le j\le3$,
$(i,j)\ne(0,0)$, form the nine Euler products
\[
 H_{ij}(s)=\prod_v
 \det\bigl(1-\kappa_v q_v^{-s}
       Y_i(v)\otimes\overline{Y_j(v)}\bigr)^{-1}
\]
outside a common finite bad set, with $\kappa_v$
the uniformizer value. Suppose each product has
meromorphic continuation to a neighbourhood of
one. Then for some $\eta>0$ the exceptional set
satisfies
\begin{equation}\label{eq:quinttetanalytic}
 \sum_{\substack{v:\ Y_i(v)\ne Y_0(v)\\
                  \text{for some }i}} q_v^{-1+\eta}<\infty .
\end{equation}
In particular $\alpha_\sigma\to0$ in
\eqref{eq:quinttetirr}. We give a separate argument
because these hypotheses do not supply an integral
decomposition into cusps.

Put $b_{ij}(v)=\tr Y_i(v)\overline{\tr Y_j(v)}$,
which is real by the common twisted duality.
The logarithm of each product on the real axis
above one has first term
$\sum_v\kappa_v b_{ij}(v)q_v^{-\sigma}$ with
bounded remainder, by unit modulus of the roots.
Dividing by the prime normalizer gives limit
$-\ord_1 H_{ij}$ by the local meromorphic
factorization, since the continuous logarithm
differs from the local branch by a constant.
On the split coset the conditional mean of
$b_{ij}$ tends to one since the systems there
coincide with $D$ and $D$ has no cubic self-twist.
Thus the imaginary part gives equal limiting
averages on the other two cosets, and the real
part gives their common value
$1+3\ord_1 H_{ij}$. For $i=j=0$ that value is one
by cuspidal orthogonality.

The conditional squared norms are therefore at
least one. If any further norm is one, its pairing
with the original system is one by Cauchy's
inequality and the progression $1+3\mathbf Z$.
The traces then agree outside a set of zero
prime mass, since after normalization there are
only finitely many trace values. At order five
the traces determine the roots here. Indeed the
independence of $u^j$ over $\Q(\zeta)$ used in
\eqref{eq:quinttetirr} determines each sum of two
cube roots, and the six unordered sums are distinct.
At other orders the systems coincide already.
Consequently a period dividing two holds outside
a set of zero prime mass by applying powers as
in \eqref{eq:quinttetjoint}. Period two also
gives norm one for the remaining systems since
$3\sqrt5\cdot24/60<3$. Hence all agree up to
zero prime mass in this case.

It remains to exclude three norms at least four.
Retain $x,y,z,t,Q$ and $\langle\cdot\rangle$
from the preceding calculation. Now put
\[
 (A,B,C,D_*,E_*,F_*)=
 (xz,x t,xy,yz,zt,yt)-x^2(1,1,1,1,1,1).
\]
Each bracket is in $3\mathbf Z$, and
$\langle Q_j\rangle\ge3$. For each line below,
with $U$ given in the first column, we have
\[
 100mU-(a,b,c)\cdot Q+d x^2+
          eA+fB+gC+lD_*\ge-h .
\]
\[
\begin{array}{cr|rrrr|rrrr|r}
 U&m&a&b&c&d&e&f&g&l&h\\ \hline
 A&1&2&0&0&390&0&0&0&0&122\\
 A&-1&2&0&2&0&0&0&0&0&436\\
 B&1&6&0&0&307&-5&0&0&0&232\\
 B&-1&0&0&0&99&-71&0&0&0&61\\
 C&1&0&0&9&307&44&31&0&0&334\\
 C&-1&0&0&0&0&-317&-357&0&0&6\\
 E_*&1&0&0&342&10083&1330&1189&3567&0&13631\\
 E_*&-1&0&0&49&3130&553&226&806&0&1220\\
 D_*&1&0&0&68&0&-56&-221&-301&0&1527\\
 D_*&-1&0&23&0&0&-103&7&-554&0&529\\
 E_*&1&0&0&0&0&1&-540&-421&155&2515\\
 E_*&-1&0&0&132&0&-480&-309&-283&40&450\\
 F_*&1&0&3&0&0&-286&-84&-432&83&763\\
 F_*&-1&0&0&35&0&-35&55&-353&-196&23
\end{array}
\]
For verification use the integers $x,y,z,t$
of the integer verification above, evaluating
the new left side on these integers instead.
The floors of its minima divided by $M^2$ are
$2-h$ in all fourteen rows. The absolute coefficient
sum after expansion is below $25000$ in each row,
so the error is at most $25000\cdot64/M<2$.

Taking brackets gives the lower bound for
$100m\langle U\rangle$
\[
 3(a+b+c)-13d/20-2h/5-
       \langle eA+fB+gC+lD_*\rangle .
\]
The first two pairs give successively
$\langle A\rangle=\langle B\rangle=0$ since
both bounds exceed $-300$ in each pair.
The third gives $\langle C\rangle=-3$ or zero.
In the former case the fourth pair gives
$-300<100\langle E_*\rangle<0$, impossible.
For $\langle C\rangle=0$ the fifth pair gives
$\langle D_*\rangle=-3$ or zero. At $-3$ the
sixth pair gives $-600<100\langle E_*\rangle<-300$.
At zero the last pair gives
$-300<100\langle F_*\rangle<0$. Both contradict
integrality in multiples of three. This proves
agreement up to zero prime mass.

Finally every $H_{ij}$ now has order zero at one,
including $H_{00}$ defined by the same formula,
which is regular and nonzero by the Rankin--Selberg
results of Section~\ref{sec:induceddescent}.
For each $i>0$ take the logarithm of
$H_{ii}H_{00}/H_{0i}^2$ near one. The higher
prime powers are holomorphic for $\Re s>1/2$
by absolute convergence. On the real axis the
real part of the first prime term is
\[
        -\tfrac12\sum_v
          |\tr Y_i(v)-\tr Y_0(v)|^2 q_v^{-\sigma},
\]
since the difference vanishes on split primes.
It extends holomorphically across one by averaging
the holomorphic remainder after removal of higher
powers with its conjugate at $\bar s$. The positive
series therefore converges slightly to the left
of one. Indeed expand about a real point just to
the right of one within a disc of continuation
reaching to the left. Evaluating the Taylor series
at a smaller real argument in that disc gives
nonnegative terms after removal of the factor
$-1/2$, and interchanging the two sums recovers
the positive series there. The nonzero squared
differences have a positive minimum by the finite
normalized lists, so trace separation above gives
\eqref{eq:quinttetanalytic}. Meromorphy of the
nine products remains an extra hypothesis.

\emph{One positive sum using three of the products.}
There is a second analytic criterion with a different
hypothesis. Define
\[
          H=H_{03}H_{12}H_{13},\qquad
          P_v=3b_{00}(v)-b_{03}(v)-b_{12}(v)-b_{13}(v).
\]
Then $P_v$ vanishes off the exceptional set of
\eqref{eq:quinttetanalytic}, and on that set
\begin{equation}\label{eq:quinttetpositive}
       7/10<P_v<158,\qquad P_v\le3b_{00}(v)+32 .
\end{equation}
Consequently boundedness of $|H(\sigma)|$ as
$\sigma\downarrow1$ is equivalent to convergence
of $\sum_{\rm exceptional}q_v^{-1}$. Holomorphic
continuation of $H$ to a neighbourhood of one
implies \eqref{eq:quinttetanalytic}. If only
meromorphic continuation of this one product
is known, the remaining alternative is a pole of
order at most four.

In the local analysis only inert
order-five configurations matter, and there the
polynomial is $3x^2-xt-yz-yt$ in the notation
of \eqref{eq:quinttetjoint}. The two constant
configurations $(00,00)$ and $(12,12)$ give zero.
They are exactly the configurations invariant under
the thirteenth power, which permutes the four
primitive fifth roots transitively while leaving
the cube roots fixed. The following
calculation also examines minimality among products
of the nine $H_{ij}$ with nonnegative integral
exponents, using subtraction of their degree in
factors times $b_{00}$ to cancel identical traces.
Take the list of index pairs
\[
        01,02,03,11,12,13,22,23,33
\]
and number it from zero. For a multiset $J$ of
indices sum the corresponding differences
$b_{00}-b_{ij}$ and minimize over the 34 remaining
configurations. For sizes one, two, three the
largest such minima respectively lie in
$(-3.83,-3.81),(-2.44,-2.42),(0.74,0.76)$.
The last maximum occurs only for $J=(2,4,5)$,
with every other triple giving minimum below
$-0.89$. Thus the minimality assertion concerns
precisely this positive first-coefficient criterion.

To reproduce the bounds, use the integers
$x,y,z,t$ of the verification for
\eqref{eq:quinttetjoint} at the $34$ configurations
$(v,w)\in D\times D$ other than the two constant
ones, with zero-based indices as follows.
Put $(V_0,V_1,V_2,V_3)=(x,y,z,t)$, let
$(\alpha_s,\beta_s)$ be the index pair numbered
$s$ in the list above, $0\le s\le8$, and put
\[
 r_s(v,w)=x^2-V_{\alpha_s}V_{\beta_s}\quad(0\le s\le8),
 \qquad p(v,w)=r_2+r_4+r_5 .
\]
One verifies that each of the $34$ configurations
satisfies
\[
 74M^2<100p,\qquad 10p<1579M^2,\qquad
 10(p-3x^2)<315M^2 .
\]
For $n\in\{1,2,3\}$ and each nondecreasing $n$-tuple
$J=(j_1,\dots,j_n)$ with $0\le j_1\le\dots\le j_n\le8$
put
\[
 \mu(J)=\min_{(v,w)}\ \sum_{l=1}^{n}r_{j_l}(v,w),
\]
the minimum over the $34$ configurations.
For $n=1,2,3$ the floors of $\max_J\mu(J)$,
the maximum over nondecreasing $n$-tuples,
divided by $M^2/100$ are $-383,-244,74$ respectively,
and the second largest value of $\mu(J)$ for
triples gives $-90$.
Each normalized sum has error at most $384/M$
by the product estimate above. These margins prove
the stated bounds, including \eqref{eq:quinttetpositive}.

For the analytic claims, $H_{00}$ is regular
and nonzero at one. On the real axis above one,
\[
 \log|H(\sigma)/H_{00}(\sigma)^3|
       =\tfrac12\sum_v P_v q_v^{-\sigma}+O(1).
\]
Indeed the first coefficient before taking real
parts is $-\kappa_vP_v$, and the support is inert.
The remainder extends across one as in the proof
of \eqref{eq:quinttetanalytic}. This proves the
boundedness equivalence by positivity and excludes
a zero at one. In the holomorphic case the same
Taylor argument applied to the positive sum gives
the exponent saving. In the pole case, twice the
pole order equals the limiting normalized prime
average of $P_v$. On either inert coset the upper
limit of that average conditional on the coset is
at most $3(13/20)+32(2/5)=59/4$ by the same
order-five second moment bound used above.
The two cosets together have mass $2/3$, so the
order is at most $59/12<5$.

One cannot deduce the required boundedness simply
by a pointwise linear combination of the original
trace pairings. Fix all local data other than the
one descent and its cubic twists. Products of two
traces from the original list and their conjugates
then have degree at most two in the real variable
$x$ after removing the fixed scalar. For the four configurations
$(00,01),(02,01),(22,01),(02,12)$ the same
integer verification gives $x$ within $0.01$ of
$-0.59,0.13,0.85,3.57$, respectively, and $P_v$
within $0.02$ of $1.05,3.05,0.75,39.47$.
Thus $P_v-2$ changes sign three times in order
of increasing $x$, impossible for a quadratic.
This limitation of the local identities leaves
the analytic hypothesis on $H$ open.

\emph{Five meromorphy hypotheses and the possible poles.}
The conclusion \eqref{eq:quinttetanalytic} already
follows from meromorphy near one of the five functions
\begin{equation}\label{eq:quinttetfive}
       H_{02},\quad H_{03},\quad H_{01},\quad
       H_{12}H_{13},\quad H_{22}H_{23}.
\end{equation}
Neither of the last two products needs to be
separated into its factors. To see this, use
the same brackets on either nontrivial cubic coset
and set
\[
\begin{aligned}
 A&=xz-x^2,& B&=xt-x^2,& C&=xy-x^2,\\
 J&=yz+yt-2x^2,& L&=z^2+zt-2x^2 .
\end{aligned}
\]
By the logarithm calculation for
\eqref{eq:quinttetanalytic}, the five brackets
are three times the respective orders at one.
Indeed each difference subtracts the corresponding
number of copies of $b_{00}$, so its split term
vanishes and the cubic twist has real part $-1/2$
on both remaining cosets. If the product in
\eqref{eq:quinttetpositive} has a pole, then
$\langle B+J\rangle\le-3$. Otherwise the preceding
argument proves the desired result.

The following inequalities rule out the pole.
Each row gives
\[
 1000mU+a x^2+b(B+J)+cA+dB+eC\ge-h .
\]
\[
\begin{array}{cr|rr|rrr|r}
 U&m&a&b&c&d&e&h\\ \hline
 A&1&3838&0&0&0&0&1104\\
 A&-1&0&31&0&0&0&4373\\
 B&1&3052&0&-35&0&0&2228\\
 B&-1&991&0&-711&0&0&584\\
 C&1&3589&0&589&-49&0&2105\\
 C&-1&0&0&-3165&-3574&0&5\\
 J&1&22153&0&6025&-543&4070&23321\\
 J&-1&16218&0&216&535&6639&4\\
 L&1&0&1746&-8236&-3912&-7619&11912\\
 L&-1&0&0&-1018&-4176&-2087&4933
\end{array}
\]
For an integer verification substitute the same
36 quadruples of scaled integers from the loop
following \eqref{eq:quinttetjoint}. The floors of
the minima divided by $M^2$ are $4-h$ throughout.
The sums of absolute coefficients after expansion
are at most $60000$, so the error is below four.
Since $\langle x^2\rangle\le13/20$, we get
\[
 1000m\langle U\rangle\ge
 3b-13a/20-2h/5-\langle cA+dB+eC\rangle .
\]
The first two pairs give $\langle A\rangle=
\langle B\rangle=0$ successively, since both
bounds exceed $-3000$. The next pair gives
$\langle C\rangle\in\{-3,0\}$. For $-3$ the
fourth pair gives $-12<\langle J\rangle<-9$,
and for zero the last pair gives
$0<\langle L\rangle<3$. Both are impossible.

In contrast, the first-coefficient conditions
from separate meromorphy of $H_{03},H_{12},H_{13}$
alone permit every pole order from one through
four, even imposing the bound on $\langle x^2\rangle$.
We verify this statement about the finite moment
problem. Form a matrix with columns
\[
 (1,xt-x^2,yz-x^2,yt-x^2)^{\rm t}
\]
for the configurations $(00,01),(00,11),(22,01),
(22,11)$ in that order. Choose their masses by
solving the linear system with right side
$(2/5,0,-12,0)^{\rm t}$. The determinant lies in
$(976,979)$ and the four replacement determinants
lie respectively in
$(24,26),(321,323),(9,11),(33,35)$.
These bounds can be verified with the same scaled
traces: divide the integer quadratic entries by
$M^2$, enlarge each by $128/M$ in either direction,
and in each of the 24 signed determinant terms
use the least and greatest products of the interval
endpoints. Thus all masses are positive. The
respective $x^2$ are below $0.36,0.68,0.73,5.11$,
so $\langle x^2\rangle<0.43$. Use the same masses
on both cosets. This gives formal orders $0,-4,0$.
For order $-j$ in the middle position, $1\le j<4$,
mix the distribution in proportion $j/4$ with
mass $2/5$ at $(12,12)$, where all four traces
are one. The squared trace bound persists.
The original norm can be made one by retaining
zero trace at involutions and mixing squared
traces one and four at orders one and three:
the required contribution is between $21/60$
and $84/60$. This example concerns the indicated
moment conditions only. It neither constructs
meromorphic products nor asserts that poles occur.

\emph{A second-power constraint on the descent.}
One further prime mean is available without any
meromorphy hypothesis on the $H_{ij}$. For the
degree-eight descent $D=D_\rho$ put
\[
       R_v=\frac{\tr(D(v)^2)}{\omega_\rho(\varpi_v)},
       \qquad N_v=|\tr D(v)|^2 .
\]
Then on each of the three cubic cosets separately
\begin{equation}\label{eq:quinttetsecond}
                    E_\sigma R_v\longrightarrow1 .
\end{equation}
Here $E_\sigma$ denotes conditioning on the
specified coset, including the split one.

Indeed $R_v$ is real by twisted duality. On the
split coset the normalized squared-parameter trace
is the product of the trace of the square on the
binary cubic row and $\tr\theta(g_v^2)$. The first
factor takes values $4,-4,1,-1$ at projective
orders $1,2,3,5$ and has mean $-1$. The second
has mean $(2\cdot2-6\cdot2)/8=-1$ on $Q_8$.
Disjointness gives the assertion there. Moreover
$N_v$ has conditional mean one on all three cosets
as proved above.

Consider the incomplete symmetric square of $D$
twisted by $\omega_\rho^{-1}\kappa$. Its first
trace is $\kappa_v(N_v+R_v)/2$ by the symmetric
square identity and twisted duality. Apply
\cite[Theorem~7.1, p.~49 of the linked version]{Takeda}
to this cuspidal representation with unitary
central character and this unitary twist. Omit
the archimedean places, those above two and all
ramified places, enlarging by our fixed omissions.
The possible pole condition fails since
$\omega_D^2=\omega_\rho^8$ by duality and
$(\omega_\rho^{-1}\kappa)^8\omega_D^2=\kappa^8\ne1$.
Further unramified omissions multiply by
polynomials regular at one. Thus the normalized
prime mean of this first trace is a nonpositive
integer $-n$, by the logarithm calculation above.
The real and imaginary parts give conditional
means $1+3n$ for $(N_v+R_v)/2$ on each inert
coset. Hence $R_v$ has conditional mean $1+6n$.

At orders one and three $R_v=X$, since squaring
the normalized roots permutes inverse cube roots.
At involutions the normalized roots have cubes
$\pm\sqrt{-1}$, so each squared root has real part
at most $1/2$, giving $R_v\le4$. At order five
$R_v=y$, since $2\equiv-13\bmod15$ and inversion
preserves the normalized multiset. In particular
$R_v\le8$ there. Cauchy's inequality on orders
one and three bounds the conditional upper mean by
\[
             \sqrt{21/60}+4(15/60)+8(24/60)<7 .
\]
Thus $n=0$, proving \eqref{eq:quinttetsecond}.
This also gives mean zero for the normalized
exterior square trace $(N_v-R_v)/2$ on each
coset, without requiring an exterior square
transfer in degree eight.

\emph{Four meromorphy hypotheses suffice.}
We can now omit the last product of
\eqref{eq:quinttetfive}. More precisely,
\begin{equation}\label{eq:quinttetfour}
       H_{01},\qquad H_{02},\qquad H_{03},\qquad
       H_{12}H_{13}
\end{equation}
meromorphic near one imply \eqref{eq:quinttetanalytic}.
Even assuming only meromorphy of $H$ from
\eqref{eq:quinttetpositive}, its pole order is at
most three. To verify the latter improvement,
at order five we have $P_v\le5x^2-3y/2+22$.
At orders one and three $5N_v-3R_v/2\ge13/2$
by the integral trace list, and at involutions
this expression is at least $-6$. Thus on either
inert coset the upper mean of $P_v$ is at most
\[
  5-\tfrac32+22(24/60)-\tfrac{13}2(21/60)+6(15/60)
          <12 .
\]
Since the two cosets have total mass $2/3$,
twice the pole order is less than eight.

For \eqref{eq:quinttetfour} put
$(U_1,U_2,U_3)=(xy-x^2,xz-x^2,xt-x^2)$ at
order five. Their brackets are multiples of
three as before. Assume a pole, so
$\langle P_v\rangle\ge3$ on each inert coset
by the fourth and third hypotheses. For $a\ge b\ge0$,
\[
             \langle ax^2-by\rangle
             \le a-\tfrac{21}{60}(a+b).
\]
Indeed the full mean is $a-b$ by
\eqref{eq:quinttetsecond}. The orders one and
three contribute at least $21(a+b)/60$ since
$aX^2-bX\ge a+b$ on the five trace values,
and the involutions at least $-b$.

Use the following six inequalities at order five:
\[
 mU_i+ax^2-by-dU_1-eU_2-fP_v\ge-h .
\]
\[
\begin{array}{rr|rr|rrr|r}
 i&m&a&b&d&e&f&h\\ \hline
 1&100&238&33&0&0&0&371\\
 1&-100&52&36&0&0&0&58\\
 2&100&315&16&-23&0&0&185\\
 2&-100&136&136&397&0&3&149\\
 3&100&347&43&-3&-20&0&163\\
 3&-1000&241&241&2533&1560&544&3878
\end{array}
\]
For the integer verification use the same loop following
\eqref{eq:quinttetjoint}. Multiply the linear
term by $M$ and the constant by $M^2$. After
adding the right-hand constant $h$ to the left,
the six minima in scaled units exceed respectively
$0.82,0.67,0.54,1.07,1.06,1.52$ times $M^2$.
The errors after division by $M^2$ are at most
\[
 \bigl(64(2(|m|+|d|+|e|)+a+6f)+4b\bigr)/M ,
\]
smaller in each case. The same substitution gives
$2P_v\le10x^2-3y+43$ before rounding correction,
which proves the bound with constant $22$ above.

When preceding brackets vanish we obtain
\[
 m\langle U_i\rangle\ge
     -a+21(a+b)/60+3f-2h/5 .
\]
The six lower bounds in order are
$-291.55,-44.4,-273.15,-91.4,-275.7,8.5$.
The first two pairs force $\langle U_1\rangle=
\langle U_2\rangle=0$, and the last requires
$-3<\langle U_3\rangle<0$. This excludes the
pole. Thus the second-power mean rules out some
of the formal possibilities above, including the
fourth-order pole model. Meromorphy in
\eqref{eq:quinttetfour} remains to be established.

\emph{Sharp lower bound for irrationality with the second-power constraint.}
Suppose the sign prediction is perfect up to
zero prime mass on the chosen nontrivial cubic
coset as in \eqref{eq:quinttetbudget}.
At order five take the configuration $(22,00)$
in the notation of \eqref{eq:quinttetjoint}.
Write $u_*,v_*$ for its $x,y$ respectively and put
\[
        r_*=\frac{5/4}{2-u_*-u_*^2}.
\]
The lower conditional proportion of irrational
traces among the order-five primes on the coset
is at least $r_*$, between $0.5564$ and $0.5565$.
This slightly strengthens $5/9$. More importantly,
along any sequence attaining the bound, the lower
conditional proportion of involution primes on
the coset with incorrect tensor roots is at least
\begin{equation}\label{eq:quinttetcost}
                \frac{2}{15}r_*(v_*-u_*)>0.102 .
\end{equation}
Both bounds can be simultaneous equalities in
the local moment problem, even including
\eqref{eq:quinttetsecond}.

For the local computation, $u_*$ is the unique
closest trace to $-1/2$ among the 36 choices.
The integer verification following \eqref{eq:quinttetjoint}
gives the scaled trace $-559546$ for this choice
and the scaled thirteenth trace $817954$,
with all other scaled traces at distance more
than $90000$ from $-500000$. Each error is at
most four scaled units. Thus
\[
     2-x-x^2\le (2-u_*-u_*^2){\bf1}_{x\notin\Q},
\]
with equality just for $x=-2,1,u_*$. Indeed the
left side is $9/4-(x+1/2)^2$ and the rational
values were determined above. Conditional on order
five, the mean of $x$ tends to zero by the four
odd comparisons, and the upper mean of $x^2$
is at most $3/4$. This proves the bound.

Along a sequence attaining it, the mean of $x^2$
therefore tends to $3/4$ and the strict choices
have mass tending to zero by finiteness. The
limiting probabilities at $-2,1,u_*$ are
\[
       p_*=\frac{1-(1-u_*)r_*}{3},\qquad
       1-p_*-r_*,\qquad r_* .
\]
They are positive by the preceding numerical
intervals. Since $y=x$ for the rational choices,
the conditional mean of $y$ tends to
$h_*=r_*(v_*-u_*)$. The contribution to
$E_\sigma R_v$ from orders one and three tends to
zero by the same odd comparisons. By
\eqref{eq:quinttetsecond}, the conditional mean
of $R_v$ at involutions must tend to
$4-(8/5)h_*$. The prescribed tensor gives four
there: the normalized cubic roots square to $-1$
and the tetrahedral squared trace in the sense of
the trace of the square is $-1$. Since $R_v\ge-8$,
the deficit forces \eqref{eq:quinttetcost}.

To see sharpness, in the finite model following
\eqref{eq:quinttetbudget} use the three probabilities
above at order five in each column. At involutions
retain the prescribed roots except with probability
$2h_*/15$, when we use four copies each of
$\sqrt{-1}$ and $-\sqrt{-1}$ after normalization.
The cubed multiset still consists of four of each,
the trace remains zero and $R_v=-8$ on the altered
part. At orders one and three keep the original
mean-zero law of second moment two. This realizes
the required second-power mean as well as squared
norm one. Independent choices for the two descents
conditional on the original data again give vanishing
mutual and lower-rank pairings. In this model the
mixed order-five mean of $xy-x^2$ is
$r_*u_*(v_*-u_*)$. Its contribution after including
the order-five mass is strictly between $-1$ and
zero, so even this extremal model would be
excluded by meromorphy of $H_{01}$ alone, by the
multiple-of-three constraint. We do not infer
that meromorphy from the second-power identity.

\emph{What the exterior cube can distinguish.}
For a good parameter $D(v)$ divide by a square
root of $\omega_\rho(\varpi_v)$ and denote the power
traces by $p_j$, assigning weight $j$ to $p_j$.
All even-weight monomials are independent of the
square root. The normalized exterior and symmetric
cube traces are respectively
\[
       (p_1^3-3p_1p_2+2p_3)/6,\qquad
       (p_1^3+3p_1p_2+2p_3)/6
\]
by grouping triples of indices according to
repetition. Their difference in reverse order is
$p_1p_2$. At inert order-five primes this gives
$xy$ only after the further sign choice used for
$x$. Moreover an unnormalized cubic expression
carries the third power of the removed scalar.
There is a local obstruction even if both cubic
traces and the scalar are supplied.

Specifically, among polynomials of even weights
at most six in $p_1,p_2,p_3$, none except zero
vanishes on all the nonexceptional inert
configurations. Here exceptional has the meaning
of \eqref{eq:quinttetanalytic}, and we consider all
root lists allowed by the local cubing and inversion
rules. For a direct verification put $(a,b,c)=
(p_1,p_2,p_3)$. Evaluate the monomials
\[
 1,a^2,b,a^4,a^2b,ac,b^2,a^6,a^4b,a^3c,
                         a^2b^2,abc,b^3,c^2
\]
in order at the following fourteen triples:
\begin{itemize}
\item $(-2,-2,-2),(1,1,-2)$ from the two rational
order-five choices,
\item $(\sqrt3(4-i-2j),4-3i,0)$ for $(i,j)$
successively $(0,0),(0,1),(0,2),(1,2),(1,3),
(2,0),(2,1),(3,0)$,
\item $(a,a,8)$ for $a=-4,-1,2,5$.
\end{itemize}
The middle list uses $i,j,4-i-j$ reciprocal
pairs of twelfth roots with exponents $3,7,11$
respectively at involutions. The last list uses
cube roots at orders one and three. The evaluation
matrix has integer entries and determinant $12$
modulo $13$. To reproduce the reduction, replace
$\sqrt3$ by $4$ modulo $13$ and, in each successive
column, swap the first remaining nonzero pivot row
into place and subtract multiples of it to clear
below. The signed product of the pivots is nonzero.
This proves the obstruction, including for products
of two cubic traces. It is a statement about this
space of polynomials only.

There is, however, a positive criterion of weight at
most six using higher power traces. Put
$(a,b,c,d,e,f)=(p_1,p_2,p_3,p_4,p_5,p_6)$ and
\begin{equation}\label{eq:quinttetsix}
\begin{aligned}
 J_v={}&64+16a^2-4a^2b+4b^2+a^3c-4a^2d\\
       &{}-5abc+16ae+4bd-2c^2+8f .
\end{aligned}
\end{equation}
On inert primes $J_v$ is zero for nonexceptional
lists and lies strictly between three and $330$
for exceptional lists. At orders one and three
substitute $(a,a,8,a,a,8)$, and at involutions
use $c=0,d=-b,e=-a,f=-8$. At order five the
two rational configurations give respectively
$(-2,-2,-2,-2,8,-2)$ and $(1,1,-2,1,-4,-2)$.
All four substitutions give zero. For the remaining
34 configurations use the same four exponents
in $R(v,w)$ as in the integer verification for
\eqref{eq:quinttetjoint}, using $k=1,\ldots,6$
in the formula for $T_k(v,w)$. Substitute $T_k(v,w)/M$
for $p_k$. Multiplication by $M^4$ clears all
denominators. The minimum is between $3.07M^4$
and $3.08M^4$ and the maximum between $329M^4$
and $329.1M^4$. Each product of $l$ traces incurs
error at most $4l\,8^{l-1}/M$ by telescoping.
Summing with the displayed absolute coefficients
gives error below $0.03$ after division by $M^4$.

The resulting analytic hypothesis can
be stated without choosing square roots. At $v$
form the signed list of monomials obtained by
expanding $J_v$ in the eigenvalues, dividing each
term of weight $2j$ by $\omega_\rho(\varpi_v)^j$
when using the original eigenvalues. Multiply this
formal list by the three terms $2-\kappa_v-\kappa_v^2$,
distributing signs and multiplicities. Form the
Euler product with a factor $(1-\lambda q_v^{-s})^{-m}$
for each resulting value $\lambda$ of signed
multiplicity $m$. Its logarithm has first prime
sum $3\sum_{v\ {\rm inert}} J_v q_v^{-s}$, and
the higher powers converge absolutely for
$\Re s>1/2$ since the list lengths are uniformly
bounded and all values have modulus one. As for
\eqref{eq:quinttetpositive}, holomorphy near one
would imply \eqref{eq:quinttetanalytic}. This
criterion asks for analytic control of a specific
combination of weights up to six. The twisted
symmetric square argument does not provide it.

\emph{Integral reduction to four exterior traces.}
For the same normalized parameter write $A,B,C,D_4$
for its first four elementary symmetric functions,
the traces on the first four exterior powers.
The roots are reciprocal with product one, so the
next two functions are $C,B$. Newton's identities
give $J_v=2J_v^*$ with
\begin{equation}\label{eq:quinttetexterior}
\begin{aligned}
 J_v^*={}&32+8A^2-24B-4A^2B+64AC+8B^2\\
 &+9A^6-51A^4B+52A^3C+68A^2B^2-64A^2D_4\\
 &-71ABC-16B^3+40BD_4+3C^2 .
\end{aligned}
\end{equation}
Indeed substitute successively
$p_j=\sum_{i=1}^{j-1}(-1)^{i+1}e_i p_{j-i}
+(-1)^{j+1}j e_j$ in \eqref{eq:quinttetsix},
where $e_i$ is the $i$th elementary function.
The same computation on powers shows equality
of the corresponding signed local lists after
combining identical terms, since all power sums
agree. Thus this division by two is integral
already at the Euler factor level.

Within integral polynomials of even weights at
most six in these four variables, $J_v^*$ is the
unique one vanishing on the nonexceptional inert
lists and taking values in $(0,165]$ on all
exceptional lists. In particular its maximum is
minimal in this class. The restriction on weights
is important. We give details of the finite verification.

Use the ordered monomials
\[
\begin{gathered}
 1,A^2,B,A^4,A^2B,AC,B^2,D_4,\\
 A^6,A^4B,A^3C,A^2B^2,A^2D_4,ABC,B^3,BD_4,C^2 .
\end{gathered}
\]
In these coordinates a basis for the integral
polynomials vanishing on the nonexceptional
lists is given by the rows of the following
matrix, displayed in two consecutive blocks:
\[
\begin{pmatrix}
0&6&-8&1&-9&23&8&-16\\
0&-4&8&1&1&-13&0&16\\
-32&4&16&7&-29&-11&24&-16
\end{pmatrix}
\quad
\begin{pmatrix}
0&-1&2&3&-2&-7&0&0&0\\
3&-16&13&21&-16&-13&-8&16&0\\
0&-1&-5&7&8&4&-8&8&-3
\end{pmatrix}.
\]
To verify vanishing, use the fourteen triples
above with fourth power traces $-2,1$ for the
first two, $-b$ for the middle eight and $a$
for the last four. These give zero by substitution
using Newton's identities. The dimension is at
most three since the fourteen independent evaluations
on the first three power traces persist under
the triangular change of variables. The maximal
minors on columns $(1,2,3)$ and $(4,9,11)$ are
$-512$ and $-57$. Thus the rows are independent,
and the coefficients of any integral polynomial
in their rational span are integers by Cramer's
rule and coprimality. Finally \eqref{eq:quinttetexterior}
is the combination $(4,3,-1)$ of the rows,
and it vanishes on all the required lists.
For the other rows the remaining verifications reduce
to the same middle formula with $0\le i\le4$,
$0\le j\le4-i$, and the last formula with $a=8$.

Let $V$ be the matrix of values of
the three rows at the 36 order-five choices,
in lexicographic order as before, numbering from
zero. We describe the precision used. With
$M=10^{12}$ use the same cosine table construction
as above with numerators
\[
\begin{gathered}
 2M,\ 1827090915285,\ 1338261212718,\ 618033988750,\\
 -209056926535,\ -M,\ -1618033988750,\ -1956295201468 .
\end{gathered}
\]
The same sign-change argument gives error below
$1/M$. For each of the four exponents $r$ in
the list $R$ used above take $c_r$ from this table
at the least absolute residue modulo fifteen,
dividing by $M$. Use coefficients of degrees one
to four of $\prod_{r\in R}(1+c_r T+T^2)$ as
$A,B,C,D_4$. Evaluate the three rows and round
to the nearest multiple of $10^{-4}$, obtaining
$\widehat V$. The error per entry is below
$0.0002$. Indeed $|e_j|\le8^j$ throughout the
interpolation since each quadratic has roots
of modulus one. Changing four cosines changes
$e_j$ by at most $4\cdot8^{j-1}/M$ by telescoping.
Thus the error before rounding is at most
$183\cdot24\cdot8^5/M$ by the largest absolute
row sum.

On rows $21,20,30$ the rounded matrix is
\[
 10^{-4}\begin{pmatrix}
 -576469&1289025&-84106\\
 -939187&1596872&1018481\\
 -243722&114884&-680702
 \end{pmatrix}.
\]
For the corresponding exact submatrix $V_0$ put
\[
 B_0=10^{-6}\begin{pmatrix}
 25420&-18321&-30554\\
 18739&-7852&-14064\\
 -5939&5235&-6125
 \end{pmatrix}.
\]
Multiplication with the indicated error gives
$\|B_0V_0-I\|_\infty<0.001$ in maximum absolute
row sum and $\|B_0\|_\infty<0.075$. Hence
$\|V_0w\|_\infty\le165$ implies
$\|w\|_\infty<13$. The remaining integer verification concerns
the integral matrix $10^4\widehat V$, whose rows
are numbered $0,\dots,35$ as for $V$. Put
$N=\{0,\dots,35\}\setminus\{0,28\}$ and
\[
 \ell_n(w)=10^4\sum_{k=1}^{3}\widehat V_{nk}w_k
 \qquad(n\in N,\ w\in\mathbf Z^3).
\]
One verifies by a finite computation that
\[
 \bigl\{w\in\mathbf Z^3:\ |w_k|\le13\ (1\le k\le3),\
   -100\le\ell_n(w)\le1650100\ \text{for all }n\in N\bigr\}
 =\{(0,0,0),\,(4,3,-1)\}.
\]
The tolerance exceeds $39\cdot0.0002$ in original
units. The first is excluded by positivity,
and the second works by \eqref{eq:quinttetsix}.
This proves uniqueness. The fourth exterior trace
enters multiplied by $-64A^2+40B$. The preceding
independence argument excludes a replacement
in the same weight range using only the first
three exterior traces. Analytic control of the
individual symmetric square does not supply
these products of traces.

\emph{A sharp criterion in the second power trace alone.}
Allowing higher weights gives a different description
of the analytic difficulty. Write
\[
 S=(-8,-5,-4,-2,-1,1,2,4,5,8),\qquad
 U(X)=(64-X^2)\prod_{r=1,2,4,5}(X^2-r^2)^2 .
\]
Among real polynomials in $p_2$ vanishing on all
nonexceptional inert lists and strictly positive
on every exceptional list, the least degree is
eighteen, attained by $U$.

Indeed the values on the nonexceptional lists
are precisely $S$, by the formulas at orders
one, two, three and five above. In the nine
successive open intervals between these ten
points the counts among the 34 exceptional
lists, with repetitions retained, are
\[
                    2,\ 2,\ 5,\ 4,\ 8,\ 2,\ 7,\ 2,\ 2 .
\]
We verify this directly with the integer numerators
$C_i$ of the cosine table at $M=10^{12}$ above,
indexed from zero. For each of the 36 rows other
than rows zero and 28 form
$T=\sum_{r\in R}C_{\min(2r\bmod15,-2r\bmod15)}$
with residues in $[0,14]$. Add one to the count
for interval $i$ when $MS_i+4<T<MS_{i+1}-4$. The error in $Mp_2$
is below four, so the counts, which sum to 34,
establish the assertions. This proves positivity
of $U$. For minimality choose one exceptional
value in each interval. Between consecutive chosen
values an admissible polynomial has a prescribed
root and is positive at both ends, so the total
real root multiplicity there is at least two.
The outermost two prescribed roots add another
two to these sixteen.

In fact the signed Euler product $Z_U$ formed
as for \eqref{eq:quinttetsix}, replacing $J_v$
by $U(p_2)$ and retaining $2-\kappa_v-\kappa_v^2$,
satisfies
\begin{equation}\label{eq:quinttetsecondonly}
 \log Z_U(s)=3\sum_{v\ {\rm exceptional}}
 \sum_{\substack{m\ge1\\(m,15)=1}}
 \frac{U(p_{2m}(v))}{m q_v^{ms}}
 \qquad(\Re s>1).
\end{equation}
Indeed the twist factor at power $m$ kills split
places and multiples of three. At orders one
and three the powered roots still give cube
roots up to sign. At involutions odd powers
preserve the twelfth-root possibilities, and
even powers give cube roots up to sign since
the cubes of the original roots are $\pm i$.
At order five multiples of five likewise give
cube roots up to sign. For $(m,15)=1$ powering
permutes the order-five configurations, preserving
invariance or noninvariance under the thirteenth
power by invertibility. This proves the identity
with the logarithm defined by the Euler expansion.

Consequently holomorphy of $Z_U$ near one is
equivalent to \eqref{eq:quinttetanalytic}.
Indeed the latter gives absolute convergence of
the logarithm in a neighbourhood of one by the
uniform bound on $U$ over $[-8,8]$. Conversely
$Z_U(\sigma)\ge1$ for real $\sigma>1$, so a
holomorphic extension has a local logarithm
agreeing with the series there. At a real centre
just above one its Taylor series converges at
some real point below one. Expanding to the left,
all terms obtained by differentiating the series
in \eqref{eq:quinttetsecondonly} are nonnegative
after including the Taylor increments. Summing
in either order gives convergence at that point.
Keep $m=1$ and use the positive minimum on the
finite exceptional set of configurations.
This criterion uses products of up to eighteen
second power traces. Control of their first
moment leaves the required holomorphy open.

\emph{The rational part and a symmetric square criterion.}
On the inert order-five lists the four substitutions
$m=1,2,4,8$ represent all units modulo fifteen
up to inversion. For a function $f$ of the second
power trace put
\[
 \overline f=\tfrac14\sum_{j=0}^3 f(p_{2^{j+1}}).
\]
For rational polynomials this is the rational
part under the cyclotomic Galois action. Replacing
$U$ by $4\overline U$ in the logarithm of
\eqref{eq:quinttetsecondonly} preserves the
holomorphy criterion by the same positivity
argument. The remaining part $U-\overline U$
has zero orbit sum, which by itself says nothing
about cancellation over primes.

There is a much smaller invariant with the same
support. Put
\[
 B_v=\sum_{i=0}^3
 \frac{\tr(\operatorname{Sym}^2 Y_i(v))}{\omega_\rho(\varpi_v)} .
\]
At the indicated places this is
$\frac12\sum_{w=x,y,z,t}(w^2+w)$, counting all
four entries with multiplicity. Indeed the
second power traces are the same four entries
in cyclic order, since $2\equiv-13\bmod15$,
and squaring removes the extra common sign.
In particular $B_v=2\overline f$ for $f(X)=X^2+X$.
The exact distribution over local choices is
\[
\begin{array}{c|rrrrrrrr}
 B_v&4&7&10&19&22&25&34&37\\ \hline
 \text{count}&2&4&8&4&2&8&4&4 .
\end{array}
\]
To verify this with integers put
$c(h)=(3{\bf1}_{3\mid h}-1)(5{\bf1}_{5\mid h}-1)$.
This is the sum of the $h$th powers of the
primitive fifteenth roots by inclusion and
exclusion. For each of the six unordered digit
pairs $i$ and each of the six pairs $j$, concatenate
$3+5i_1,3+5i_2,6+5j_1,6+5j_2$ and their negatives
to give $l_1,\ldots,l_8$. Increment the column
indexed by
$\frac12\sum_{a=1}^8\sum_{b=a}^8 c(l_a+l_b)$.
Indeed the full unit sum counts both inverse
representatives of each symmetric square trace.
The two occurrences of four are $(00,00)$
and $(12,12)$.

Thus $d_v=(B_v-4)/3$ on inert order-five places,
extended by zero elsewhere, takes values in
$\{0,1,2,5,6,7,10,11\}$ and is nonzero exactly at the
exceptional places. Let $\xi$ be a primitive
fifteenth root. Define
\begin{equation}\label{eq:quinttetrational}
 Z(s)=\prod_v\prod_{r=0}^{14}
        (1-\xi^r q_v^{-s})^{-c(r)d_v}.
\end{equation}
The logarithm is exactly
$15\sum_v d_v\sum_{(m,15)=1}q_v^{-ms}/m$,
since summing $c(r)\xi^{rm}$ over $r$ gives
fifteen for units and zero otherwise by geometric
summation. Thus $Z$ is holomorphic near one
if and only if \eqref{eq:quinttetanalytic} holds,
by the proof for \eqref{eq:quinttetsecondonly}.

To identify the missing factors explicitly, let
$L_v$ be the permutation matrix of projective
Frobenius on five letters. Form the signed local
list given by the tensor product
\[
 (L_v^5-L_v)\otimes(2-\kappa_v-\kappa_v^2)
 \otimes\left(\bigoplus_{i=0}^3
   \omega_\rho(\varpi_v)^{-1}\operatorname{Sym}^2 Y_i(v)
   -4{\bf1}\right),
\]
where $L_v^5$ means powering eigenvalues. Its Euler
product equals $Z(s)^3$. Indeed the first trace
at power $m$ is five precisely at order five
with $5\nmid m$, and zero otherwise, since fifth
powering preserves fixed points at all other
orders. The second trace is three precisely
on inert places with $3\nmid m$, and zero otherwise.
When both survive, powering preserves $B_v$
by the unit action, giving $45d_v$ for the product
trace. This proves the identity on the domain
of absolute convergence. The untwisted and cubic
character twists of the original symmetric square
alone provide neither the restriction to order
five nor the other three powered systems.
Indeed even on order-five lists the invariant
$B_v$ cannot be a linear combination of $1,N_v,R_v$
with fixed coefficients. Indeed $ax^2+by$ must
agree on the two rational lists, so $a=b$.
On $(00,12)$ and $(12,00)$ the two distinct
values of $x$ sum to $-1$ and squaring the roots
interchanges the two traces, so equality there
forces $a=-b$. The remaining constant cannot
give the displayed distribution.

\emph{Induction from a subgroup of order five.}
There is a single character quotient criterion over a
degree-twelve field. Let $G=\operatorname{Gal}(P/F)$,
let $C$ have order five, and put $N=N_G(C)$,
$M=P^C$, $M_0=P^N$. The six subgroups of order
five account for the 24 elements of that order,
and $N$ is dihedral of order ten, acting on $C$
through inversion and the identity. Indeed the
centralizer of a five-cycle in the symmetric group
is its cyclic group, and reversal of the cycle
is even. Let $\lambda$ be a faithful character of
$C$ and $\epsilon$ the nontrivial character of $N/C$.
As class functions one has
\begin{equation}\label{eq:quinttetindfive}
\begin{aligned}
 5{\bf1}_{\operatorname{ord}=5}
 &=\operatorname{Ind}_C^G(2{\bf1}-\lambda-\lambda^2)\\
 &=\operatorname{Ind}_N^G
 \left(2{\bf1}+2\epsilon-\operatorname{Ind}_C^N\lambda
                    -\operatorname{Ind}_C^N\lambda^2\right).
\end{aligned}
\end{equation}
Indeed an element of order five fixes exactly
two cosets on $G/C$, giving inverse elements
$h,h^{-1}$ in $C$, since it generates a unique
subgroup of that order. The four nontrivial
fifth roots sum to $-1$. At the identity the
inducing virtual dimension vanishes, and at
other orders no coset is fixed. The second
formula follows by induction in stages, grouping
cosets above each coset of $N$.

Denote by $T_v$ the last two tensor factors
preceding \eqref{eq:quinttetindfive} in the
construction of $Z^3$, thus omitting $L_v^5-L_v$.
For $w\mid v$ in $M$ let $f_w$ be its relative
residue degree and $h_w$ its Frobenius in $P/M$.
Define $Q_j$ by taking at $w$ the signed list
$\lambda(h_w)^j T_v^{f_w}$ with variable
$q_w^{-s}$, for $j=0,1,2$. Powers here apply
entrywise. Omit all places over the original
bad set. Then for $\Re s>1$,
\[
 Z(s)^3=\frac{Q_0(s)^2}{Q_1(s)Q_2(s)},\qquad
 \log\frac{Q_0}{Q_j}(s)
 =9\sum_{v\ {\rm exceptional}}d_v
 \sum_{\substack{m\ge1\\(m,15)=1}}
 \frac{2-\lambda(h)^{jm}-\lambda(h)^{-jm}}{m q_v^{ms}}
 \quad(j=1,2),
\]
where $h$ is either of the two choices at $v$.
In fact each cycle on $G/C$ of length $f_w$
contributes to the $m$th logarithmic coefficient
only for $f_w\mid m$, then with multiplier
$f_w\lambda(h_w)^{jm/f_w}$ in units of $1/m$.
This follows by substituting $q_w=q_v^{f_w}$.
It is exactly the contribution of the fixed
cosets of the $m$th power in that cycle to the
induced character, since the return after $f_w$
steps represents $h_w$. Hence the character
difference vanishes unless the powered Frobenius
has order five. In that case the original element
also has order five, and the two fixed cosets
give the displayed pair. The cubic factor kills
multiples of three and split places. The remaining
trace is $3(B_v-4)=9d_v$. Adding the two logarithms
now gives the asserted identity.

For either $j=1,2$ the numerator in the inner
sum lies between $(5-\sqrt5)/2$ and $(5+\sqrt5)/2$.
Thus holomorphy at one of \emph{either} quotient
$Q_0/Q_j$ is equivalent to \eqref{eq:quinttetanalytic}
by the positive series argument above. Separate
continuations of all three products are unnecessary.

The passage to $M$ in this calculation is only
an identity of good Euler factors. Although
$M/M_0$ is quadratic, neither $M_0$ nor $M$ can
even be contained in a tower of cyclic extensions
starting at $F$. Each has normal closure $P$,
since the core of either proper subgroup is
trivial by simplicity. A cyclic tower has solvable
normal closure. Indeed after taking the normal
closure of the preceding stage, the compositum
of the conjugates of the next cyclic step over
it has Galois group contained in a product of
cyclic groups, proving the assertion by induction.
Thus the cyclic construction of $D_\rho$ does
not give this base change. Even a lift of that
one cusp would leave the other powered lists in
$T_v$ to be justified. Assuming the quotient
regular on the strength of the formal induction
would therefore leave the analytic question open.

\emph{The ground-field factors and the pole threshold.}
Let $y$ be the degree-four permutation complement
and $z$ the normalized fourth-power character of
degree five as above. Up to switching $u,u'$,
\[
 \operatorname{Ind}_C^G({\bf1}-\lambda)=1+u-y,
 \qquad
 \operatorname{Ind}_C^G({\bf1}-\lambda^2)=1+u'-y .
\]
Indeed the right sides vanish at orders one,
two and three by the respective columns
$(u,u',y,z)=(3,3,4,5),(-1,-1,0,1),(0,0,1,-1)$.
At order five $y=-1$, $z=0$, and the two sides
give the two numbers $2-\lambda(h)^j-\lambda(h)^{-j}$
in some order, interchanged on squaring.
Cancelling $y$ leaves a multiple of $u-u'$,
which changes sign unless the multiple is zero.
In fact the three columns just given show that
a linear combination of $1,u,u',z$ vanishing
off order five must be a multiple of $u-u'$.
But the same columns and $uu'=-1$ at order five
give $y=uu'-z$. Thus a quadratic expression
suffices.

Write $A=\operatorname{Ad}\pi$, $B=\operatorname{Ad}\tau$
and $V=\Sym^4\pi\otimes\omega^{-2}$.
For $H=A$ or $B$ form the virtual local lists
\[
 W_H={\bf1}+H+V-A\otimes B,\qquad
 K_H=(2-\kappa-\kappa^2)\otimes W_H .
\]
These use the ratio orders and complementary
adjoints in the tenth-power setting. At every
power the two adjoint traces are the two values
of $u,u'$ in some order, since powering the
ratios preserves this unordered description.
Consequently the powered trace of $W_H$ vanishes
off order five and takes one of
$(5\pm\sqrt5)/2$ at order five. No fixed global
choice of the two conjugacy classes for $A$ is
required. In particular the individual products
below need not have been identified with the
individual $Q_0/Q_j$.

Write $L(S)$ for the good Euler product of a
signed list $S$ and set
\[
 \mathcal B_v=\bigoplus_{i=0}^3
 \omega_\rho(\varpi_v)^{-1}\operatorname{Sym}^2Y_i(v).
\]
Then for either choice of $H$ we have
\begin{equation}\label{eq:quinttetthreshold}
 \eqref{eq:quinttetanalytic}
 \quad\Longleftrightarrow\quad
 L(K_H\otimes\mathcal B)
 \text{ is meromorphic near one with pole order at most eight}.
\end{equation}
In the affirmative case the pole order is exactly
eight. Indeed the logarithm of
$L(K_H\otimes\mathcal B)/L(K_H)^4$ has precisely
the expansion for $Q_0/Q_j$ above with the inner
numerator replaced by the powered trace of $W_H$.
This follows from the same support calculation
and $B_v-4=3d_v$ there. The uniform positive
bounds are unchanged, so the quotient is holomorphic
near one exactly under \eqref{eq:quinttetanalytic},
and then is nonzero there at one.

It remains to treat the denominator. For
$\eta=1,\kappa,\kappa^2$ we have
\[
 L(W_H\otimes\eta)=
 \frac{L(\eta)L(H\otimes\eta)L(V\otimes\eta)}
 {L((A\otimes\eta)\times B)} .
\]
The last product is Rankin--Selberg. Both adjoints
are unitary cusps, and $V$ is the unitary cusp
realizing $z$ above (its squared prime norm is
$(25+15+20)/60=1$). The adjoints are self-dual
and distinct by their order-five traces. Neither
nontrivial cubic twist of $A$ can equal $B$,
since primes split in $P$ and inert in $K$
exist by disjointness and Chebotarev and give
distinct traces $3\eta_v$ and $3$. Thus by the
pole and nonvanishing argument of
Proposition~\ref{prop:two}, including the omitted
factors, only $L(1)$ contributes a pole at one,
simple. Taking twice the trivial twist minus
the other two gives pole order two for $L(K_H)$,
as required. This use of Rankin--Selberg controls
the denominator. In the numerator the same
tensor pair occurs with the additional symmetric
square lists, for which the pole bound in
\eqref{eq:quinttetthreshold} remains open.

\emph{Integral pole orders under perfect prediction.}
Suppose the prediction in \eqref{eq:quinttetbudget}
is perfect up to zero prime mass on one nontrivial
coset. Suppose also, for each $H=A,B$, that
\[
 L(W_H\otimes\mathcal B\otimes\kappa^j),
                 \qquad j=0,1,2,
\]
are meromorphic near one. With poles counted
positively and zeros negatively their orders
must be
\begin{equation}\label{eq:quinttetorders}
 (4+2n_H,-n_H,-n_H),\qquad
 1\le n_H\le10,\quad n_H\in\mathbf Z .
\end{equation}
Thus the pole order in \eqref{eq:quinttetthreshold}
would be $8+6n_H$. The signed difference satisfies
$|n_A-n_B|\le(n_A+n_B)/\sqrt5$. All ten diagonal
possibilities $n_A=n_B$ survive the local moment
conditions described below.

Write $w_H$ for the first trace of $W_H$.
On each cubic coset its conditional mean is one.
Indeed $L(W_H\otimes\eta)$ above has a simple
pole for $\eta=1$ and is regular and nonzero
for the two other twists, so Fourier inversion
gives the assertion. On the split coset at order
five $B_v=4$. The four systems coincide there,
and the normalized cubic row has squared trace
one and second power trace $-1$. The quaternion
row contributes respectively $4,2$ at scalar
elements and $0,-2$ otherwise, hence $N_v+R_v=2$
in both cases. Thus $w_H B_v$ has split mean
four. It is real, and its three Fourier coefficients
are the integer pole orders by the logarithm
argument for \eqref{eq:quinttetanalytic}. The two
nontrivial coefficients are conjugate and hence
equal. Fourier inversion gives equal means
$4+3n_H$ on the inert cosets and the orders
in \eqref{eq:quinttetorders}, with $n_H$ the
limiting conditional mean of $w_Hd_v$ there.
The difference bound follows from
$|w_A-w_B|=(w_A+w_B)/\sqrt5$ on the support.

On the specified coset condition further on
order five. In any limiting law we have
$E x=0$, $E x^2\le3/4$ by the second moment estimate,
and $E y\ge0$ by \eqref{eq:quinttetsecond},
since orders one and three contribute zero and
involutions contribute at most one before this
further conditioning. Thus $d_v$ cannot vanish
almost surely, since the two rational values
$-2,1$ with mean zero give second moment two.
Nor can $d_v$ be identically eleven. Indeed on
all 36 rows
\[
             100d_v\le1065-80x+18x^2-13y .
\]
For an integer verification use the table at $M=10^{12}$
in the proof of \eqref{eq:quinttetexterior}, with
$X,Y$ the sums of the four numerators at exponents
$R,2R$ respectively. The minimum of
$(1065-100d_v)M^2-80MX+18X^2-13MY$ exceeds
$4M^2$, using the integer formula for $B_v$.
The error after division by $M^2$ is at most
$(4\cdot93+18\cdot64)/M$. Taking expectations
gives $100E d_v\le1078.5$. Since $w_H$ is strictly
positive at order five and has mean one on the
whole coset, $0<n_H<11$ as asserted.

For sharpness at the level of these moments,
use the model following \eqref{eq:quinttetbudget}
on both nontrivial cosets, changing only the
order-five law. Use the same probabilities in
each order-five column, independently for the
two descents given the original data. For
$n=1,10$ solve for the probabilities on the
indicated five rows, numbered from zero as in
\eqref{eq:quinttetexterior}, with
\[
             E(1,x,x^2,y,d_v)=(1,0,3/4,0,n).
\]
\[
\begin{array}{c|c|c}
 n&\text{rows}&\text{floors of 1000 times the approximate probabilities}\\ \hline
 1&8,13,25,26,28&82,383,56,210,267\\
10&3,21,23,27,30&386,18,462,86,45
\end{array}
\]
To reproduce the last column form the rational
matrix with columns $(1,X/M,X^2/M^2,Y/M,d_v)^t$
and multiply its inverse by the prescribed
column of expectations. In both cases the maximum
absolute row sum of the inverse is below five.
The exact matrix differs by at most $320/M$
in the same norm. Hence the exact solution
differs in maximum norm by at most
$(1600/M)/(1-1600/M)$ by the geometric series
for the inverse, proving positivity. Convex
interpolation gives every intervening integer.
The unchanged involution law contributes one
to the second power mean and the other orders
contribute zero. The squared norm and zero
pairings hold as before. Since the conditional
mean of $d_v$ at each order-five column is $n$,
both weighted means on the full coset are $n$.
This verifies compatibility with the six integer
orders and the indicated moments only. It gives
no meromorphic continuation or examples of
global poles.

\emph{A forced simple zero for the fourth system.}
The individual symmetric squares give a stronger
restriction even without the factors $W_H$.
Keep perfect prediction on one nontrivial coset
and put
\[
 S_i(v)=\omega_\rho(\varpi_v)^{-1}
                   \operatorname{Sym}^2 Y_i(v),
 \qquad F_i(s)=L(S_i\otimes\kappa)(s).
\]
If $F_1,F_2,F_3$ are meromorphic near one, then
\begin{equation}\label{eq:quinttetsimple}
                      \ord_1 F_3=1
\end{equation}
in the convention counting zeros positively.
Here the fourth system $Y_3$ uses exponent $37$
modulo sixty. This conclusion assumes no
meromorphy for the products involving $W_H$.

Indeed on the split coset all four traces of
$S_i$ have mean one by \eqref{eq:quinttetsecond}
and the squared norm calculation. They are real
by twisted duality. For $i>0$ the complex mean
after twisting by $\kappa$ is $-\ord_1 F_i$,
as for \eqref{eq:quinttetanalytic}. Its imaginary
part forces the two inert coset means to agree,
and its real part gives their common value
$1+3\ord_1 F_i$. For $S_0$ this value is one
by the untwisted coset calculations. In particular
the original twisted symmetric square has order
zero by the meromorphy used there.

In any limiting law conditional on order five
on the specified coset write
\[
 P=y^2+z-x^2-y,\qquad Q=z^2+t-x^2-y,\qquad
 R=t^2+x-x^2-y .
\]
The traces of $S_i-S_0$, $i=1,2,3$, are half
these differences, since squaring advances the
four exponents up to inversion after removal
of the common sign. Elsewhere on the coset the
systems agree. Order five has mass $2/5$, hence
\[
            (EP,EQ,ER)=15(\ord_1 F_1,\ord_1 F_2,\ord_1 F_3).
\]
As above $Ex=0$, $Ex^2\le3/4$, $Ey\ge0$.

For each row in the following table the expression
$100U-bx-cR-dQ+ex^2-fy$ is strictly greater than
$h$ on all 36 choices.
\[
\begin{array}{c|rrrrr|r}
 U&b&c&d&e&f&h\\ \hline
 R&400&0&0&200&0&-212\\
 -R&-400&0&0&0&200&-2647\\
 Q&0&0&0&100&0&-666\\
 -Q&450&-185&0&385&86&-1077\\
 P&-100&0&-25&700&0&751\\
 -P&1500&-270&-140&850&0&-675
\end{array}
\]
For verification use the numerator table with
$M=10^{12}$ as before. Sum at the four exponents
$1,2,4,8$ to give $X,Y,Z,T$ respectively, each
sum taken over the four members of the exponent
list. Form $Y^2+MZ-X^2-MY$ and the two analogous
expressions for $Q,R$, replacing $(Y,Z)$ in
the first two terms by $(Z,T),(T,X)$.
Use these integers for the differences and
$MX,X^2,MY$ for the other monomials. The floors
of the six minima after division by $M^2$ are
respectively $-211,-2646,-665,-1076,752,-674$.
Each difference has error at most $136/M$ by
telescoping, and the total error in any row is
less than $140000/M$.

The first pair gives $-3.62<ER<26.47$, so
$ER=0$ or $15$. If zero, the next pair gives
$-7.41<EQ<13.6575$, forcing $EQ=0$. The last
pair then gives $1.135<EP<13.125$, impossible.
This proves \eqref{eq:quinttetsimple}. In
particular meromorphy of the first two indicated
products and regular nonvanishing of the third
would rule out perfect prediction. The available
twisted symmetric square theorem applies to
$D_\rho=Y_0$. The local power construction does
not establish cuspidality or even automorphy
of $Y_3$, and the order-zero calculation for
$F_0$ has not been transferred to $F_3$.

\emph{Exterior squares and a single weighted Rankin product.}
First suppose that, in addition to the assumptions
of \eqref{eq:quinttetsimple}, the three products
for $\omega_\rho^{-1}\bigwedge^2 Y_i$ twisted by
$\kappa$ are meromorphic near one, $i=1,2,3$.
Equivalently one can add the three diagonal
$H_{ii}$ instead, since each is the product of
the corresponding symmetric and exterior factors
by twisted duality. In the order-five law on the
specified coset one then has
\[
                       Ex=Ey=Ez=Et=0 .
\]
Indeed subtract the exterior trace from the
symmetric trace to obtain the normalized second
power trace. Its split mean is one. The same
Fourier argument puts its inert mean in
$1+3\mathbf Z$. Off order five it agrees with
the original second power trace, of full coset
mean one. Hence $E(z-y),E(t-y),E(x-y)$ all lie
in $(15/2)\mathbf Z$. As $Ex=0$ and every trace
has absolute value below $7.15$ by the 36-row
table, first $Ey=0$ and then $Ez=Et=0$.

This does not yet contradict the forced zero.
In the finite model following \eqref{eq:quinttetbudget}
change only the order-five law, in each column,
to give
\[
 E(1,x,y,z,t,x^2,y^2,z^2,t^2)
       =(1,0,0,0,0,3/4,63/4,63/4,63/4).
\]
Use rows $1,2,3,9,10,13,23,30,31$ in the
zero-based numbering above. Taking the indicated
vectors as columns with the approximate traces
at $M=10^{12}$ and multiplying the inverse by
the target column gives probabilities with
floors after multiplication by one thousand
\[
              49,\ 102,\ 40,\ 102,\ 86,\ 93,\ 238,\ 134,\ 151 .
\]
The inverse has maximum absolute row sum below
three and the matrix error in that norm is at
most $576/M$, so the exact solution is positive
by the same geometric series estimate as before.
The three powered squared norms now have inert
mean $1+(2/5)15=7$ and their second power traces
have mean one. Their symmetric and exterior
traces thus have inert means four and three,
against split means one and zero. Taking the
same law on both inert cosets gives twisted
orders one for each square and two for each
diagonal product, counting zeros positively.
These are consistent first moments, without
any assertion of meromorphy.

There is a shorter way to exclude perfect
prediction under a different analytic assumption.
It involves only the original $D=D_\rho$, with
no powered companions. Define the signed product
\begin{equation}\label{eq:quinttetweightedrankin}
 \mathcal R(s)=L\bigl(\kappa\otimes
      (A-B)^{\otimes2}\otimes D\otimes D^\vee\bigr)(s).
\end{equation}
If $\mathcal R$ is meromorphic near one then
on each inert coset the conditional mean of
$N_v$ at order five exists and is at least one.
In particular this one assumption contradicts
the upper bound $3/4$ in \eqref{eq:quinttetbudget}
under perfect prediction.

Indeed at every power the squared adjoint trace
difference is five at projective order five
and zero otherwise, regardless of the ordering
of the adjoints. Thus the trace before twisting
is $5{\bf1}_{\operatorname{ord}=5}N_v$ at first
powers. Its split mean is two. At order five
the squared cubic trace is one and the squared
quaternion trace averages $(2\cdot4+6\cdot0)/8=1$
independently by disjointness. The order-five
mass is $2/5$. Since the trace is real, a
meromorphic continuation gives equal inert
means $b$ by the imaginary part of the twisted
prime mean, and $(2-b)/3$ is an integer by its
real part. Here all higher powers are summable
near one by boundedness, as before. Nonnegativity
forces $b\ge2$. Dividing by $5(2/5)$ proves
the assertion.

By \cite[Theorem~1.1(10)(a)]{CompBI} both tensor lists $A\otimes D$ and $B\otimes D$ have
weak isobaric realizations over $F$, unitary by Theorem~\ref{hyp:Ram} as in the paragraph on real exponents
after Proposition~\ref{prop:finiteauxind}.
Expanding the square in \eqref{eq:quinttetweightedrankin}
then gives two diagonal Rankin products divided
by the two crossed products, each with $\kappa$
on the first argument and the dual on the second,
since both adjoints are self-dual. The usual
meromorphy used in Proposition~\ref{prop:two}
applies constituent by constituent. Hence $\mathcal R$ is meromorphic
near one, and perfect prediction is excluded. The present
argument requires only the quotient. Standard
Rankin theory for $A,B,D$ separately does not
establish its continuation, and the construction of $D$ does not use these
degree-twenty-four transfers.

\emph{What cubic base change recovers in the weighted criterion.}
Write $\mathcal R_j$ for \eqref{eq:quinttetweightedrankin}
with $\kappa^j$ in place of $\kappa$, so
$\mathcal R_1=\mathcal R$. The product of all
three has a meromorphic continuation with a double
pole at one. To see exactly what is lost, first
use the binary character identity
\[
  (\operatorname{Ad}U-\operatorname{Ad}U')
                    \otimes\Sym^3 U=U-U' .
\]
The same identity holds with $\Sym^3 U'$ on the
left. Indeed away from order five both differences
have trace zero, and at order five the left trace
on an odd lift is $-(t^2-t'^2)=t-t'$ by the table
following \eqref{eq:quintspin}. Opposite lifts
negate both sides. Equality at all powers gives
the signed root identity.

For the desired parameter $C(\rho)_v\otimes\theta(g_v)$
the signed tensor with $A-B$ therefore has roots
of $s_{\rho,v}(U-U')(h)\otimes\theta(g_v)$ with
the common scalar belonging to $\rho$. Here we
order the rows locally using $\pi$ and take the
corresponding lift, with $s_{\pi,v}=s_v$ and
$s_{\tau,v}=s'_v$ at odd orders. At involutions
the difference vanishes as a signed list. Thus
substituting the two actual degree-two parameters
in the difference would require aligning their
scalars. Pairing the signed list with its own
dual cancels the common scalar directly. Its
character at every power is that of the virtual
representation of $G\times T$ given by
\[
       J(g,h)=5{\bf1}_{\operatorname{ord}(g)=5}
                                  |\tr\theta(h)|^2 .
\]
This expression is independent of the local
ordering. Disjointness identifies the product
group with $\operatorname{Gal}(PE/F)$.

Let $\mathcal A_j=L(J\otimes\kappa^j)$. These
products have pole orders $2,0,0$ respectively
and no zero at one. Indeed the first factor of
$J$ is induced as in \eqref{eq:quinttetindfive}.
The second equals the trivial character plus
the induction to $T$ of any nontrivial character
of $Q_8/\{\pm1\}$ inflated to $Q_8$. On $Q_8$
the three conjugates are the three nontrivial
characters of the Klein four group, and outside
$Q_8$ the squared trace is one. External products
of induced lines are induced lines on the product
group by the coset formula. Twisting restricts the
twist to the inducing subgroup. Thus the Euler
products reduce by the same cycle calculation
to Hecke products, with orders given by trivial
multiplicities by Lemma~\ref{lem:means} and its
proof. The first factor has mean two. The second
has mean one on each cubic coset, proving the
orders claimed.

By \eqref{eq:quintcubicroots} the actual and desired
lists agree over $K$, that is, after taking the
relative residue-degree powers. More precisely,
on $\Re s>1$,
\begin{equation}\label{eq:quinttetcubicerror}
 \log\frac{\mathcal R_j}{\mathcal A_j}(s)
 =5\sum_{\substack{v\ \mathrm{inert}\\
                  \operatorname{ord}(g)=5}}
 \ \sum_{\substack{m\ge1\\(m,15)=1}}
 \frac{\kappa_v^{jm}(|\tr(D(v)^m)|^2-1)}{m q_v^{ms}} .
\end{equation}
Indeed at those powers the tetrahedral squared
trace and the absolute square of the binary cubic
trace are both one. All other terms agree by
the split or cubed identity or vanish by the
order restriction. Summing in $j$ gives
$\prod_{j=0}^2\mathcal R_j=\prod_{j=0}^2\mathcal A_j$.
This proves the double pole assertion but cancels
every term of the discrepancy.

In fact let $\zeta$ be the value of $\kappa$
on a coset where prediction is perfect up to
zero prime mass. With the Euler logarithm,
\[
 \liminf_{\sigma\downarrow1}
 \frac{\Re\big((1-\bar\zeta)\log\mathcal R_1(\sigma)\big)}
      {\log(1/(\sigma-1))}\ \ge\ \tfrac14 .
\]
The higher powers in \eqref{eq:quinttetcubicerror}
are bounded near one and the reference logarithm
is bounded there. The other inert coset contributes
zero since $\Re((1-\bar\zeta)\bar\zeta)=0$.
On the chosen coset the multiplier is $-3/2$,
the order-five mass among all primes is $2/15$,
and the upper conditional mean of $N_v-1$ is
at most $-1/4$. Multiplication gives the bound.
If prediction is perfect on both cosets, adding
the two inequalities gives lower logarithmic
growth at least $1/6$ for $\log|\mathcal R_1|$
in these units. Thus an estimate on just one
projection of the logarithm could replace the
continuation assumption. The cubic product
identity supplies no such estimate.

\emph{Untwisted orders and the two positive weights.}
Assume perfect prediction up to zero prime mass
on both nontrivial cosets. If $\mathcal R_0$ is
meromorphic near one, it has a simple pole and
for some $c>0$
\begin{equation}\label{eq:quinttethalf}
 |\mathcal R_1(\sigma)|\sim c(\sigma-1)^{-1/2}
                  \qquad(\sigma\downarrow1).
\end{equation}
Indeed let $m_1,m_2$ be simultaneous subsequential
limits of the conditional means of $N_v$ at order
five on those cosets. The untwisted pole order is
$(2+2m_1+2m_2)/3$, between $2/3$ and $5/3$
by \eqref{eq:quinttetbudget}. Its integrality
forces $m_1+m_2=1/2$. The double pole of the
threefold product and
$\mathcal R_2(\sigma)=\overline{\mathcal R_1(\sigma)}$
give \eqref{eq:quinttethalf} by division, with
positive leading coefficient since the quotient
is positive on the real axis.

One more untwisted continuation would suffice
to exclude this case. Put
\[
       P_H=L(W_H\otimes D\otimes D^\vee),\qquad H=A,B .
\]
Then $P_A P_B=\mathcal R_0$ by equality at every
power. If $\mathcal R_0$ and either $P_H$ are
meromorphic near one, both $P_H$ are. Each must
have a pole. In fact their first coefficients
$w_H N_v$ are nonnegative. Without assuming
independence of the local adjoint ordering and
quaternion class, use the uniform lower bound
$w_H\ge(5-\sqrt5)/2$ at order five. Thus each
split conditional lower mean is at least
$(5-\sqrt5)/5$ by the known split mean two of
the sum. This positive bound alone forces a
pole by the logarithm calculation. The two poles
contradict simplicity of the pole of $\mathcal R_0$.
In particular meromorphy of the two $P_H$ alone
would also suffice.

The weighted second power trace by itself has
a limitation here. In the moment problem it is
possible to have $m_1=m_2=1/4$ and integer orders
for all three untwisted products obtained by
weighting $N_v,R_v$ and $(N_v+R_v)/2$ by
$5{\bf1}_{\operatorname{ord}=5}$. For a direct
verification modify the finite model of
\eqref{eq:quinttetbudget} on both cosets. On
each order-five column take
\[
                  E(1,x,x^2,y)=(1,0,1/4,1/4)
\]
using rows $1,2,10,26$. As in the preceding
matrix computations, take the four indicated vectors
as columns with denominator $10^{12}$ for the
traces. The approximate inverse has maximum
absolute row sum below three and the floors of
one thousand times the approximate probabilities
are $137,52,488,321$. The matrix error is at most
$256/10^{12}$ in that norm, so the exact solution
is positive by the geometric series bound.

At involutions use $(N_v,R_v)=(0,-8)$ with
probability $1/30$, $(12,4)$ with probability
$1/15$, and $(0,4)$ otherwise. These use
$(i,j)=(4,0)$, an equal mixture of $(0,1),(0,3)$,
and $(0,2)$ respectively in the twelfth-root
formula preceding \eqref{eq:quinttetsix}. Thus
the trace still has conditional mean zero.
Orders one and three are unchanged. The full
coset means of $N_v,R_v$ are respectively
\[
 \frac{21}{60}\,2+\frac{15}{60}\,\frac45+
             \frac{24}{60}\,\frac14=1,\qquad
 \frac{15}{60}\,\frac{18}5+\frac{24}{60}\,\frac14=1.
\]
The split order-five means of both traces are
one by the quaternion computation above. Thus
the three weighted global means are all one,
as required for compatibility with simple poles.
This concerns only the indicated moments, without
producing global Euler products with these poles.

\emph{A degree-eight restriction and four degree-two constituents.}
Return to $M=P^C$ and the character $\lambda$ of
order five in \eqref{eq:quinttetindfive}. At each
good $w\mid v$ of $M$ write $D_M(w)=D(v)^{f_w}$.
The untwisted comparison can equally use
\[
 \frac{L_M(D_M\otimes D_M^\vee)}
      {L_M(\lambda^j\otimes D_M\otimes D_M^\vee)},
                      \qquad j=1,2 .
\]
Indeed their product is $\mathcal R_0$ by the
cycle calculation for \eqref{eq:quinttetindfive},
and each has nonnegative first coefficients
after grouping over $F$, with the same positive
split lower bound as for $P_H$. More directly,
inserting the norm pullback $\kappa_M$ into
both numerator and denominator for both $j$
gives product $\mathcal R_1$. The realization
$\Delta$ of $D_M$, the restriction of $D$ by
\cite[Theorem~1.1(2)]{CompBI}, gives all these comparisons by ordinary
Rankin theory over $M$.

In fact this realization has the form
\begin{equation}\label{eq:quinttetfourlines}
        \Delta=\boxplus_{i=1}^4 X\otimes\lambda^i
\end{equation}
for a unitary degree-two cusp $X$ of $M$.
To prove this, group the cuspidal constituents
of $\Delta$ into orbits under twisting by $\kappa_M$,
writing $m_o$ for the total multiplicity in an
orbit $o$ and $s_o$ for its stabilizer size in
the cubic group. Allow zero multiplicities on
all translates by $\lambda$. We claim
\[
 \sum_o s_o m_o m_{\lambda^j o}=
 \begin{cases}4& j=0,\\3&1\le j\le4.\end{cases}
\]
By prime orthogonality the left side is the sum
over the three cubic twists of the pairings of
$\Delta$ with $\Delta\otimes\lambda^j$ so twisted.
Indeed for each ordered pair of constituents
in the corresponding orbits there are precisely
$s_o$ twists identifying them. All roots are
bounded since they occur in $D_M$. The sum
conditions the prime mean on splitting in $MK/M$.
At such places the split or cubed rule gives
the desired tensor parameter since the relative
degree power makes the cubic character trivial.
The projective element belongs to $C$ and the
tetrahedral element to $Q_8$, independently
uniform for class averages by disjointness and
Chebotarev over $M$. The squared trace of the
cubic row is sixteen at the identity of $C$
and one elsewhere. The quaternion squared trace
has mean one. The five Fourier coefficients
are therefore $(16+4)/5$ and $(16-1)/5$,
proving the claim.

No occupied orbit is fixed by $\lambda$, since
a constituent would then equal a twist of itself
by $\lambda$ times a cubic character. Determinants
force its degree to be divisible by five. The
squared norm four above would allow only one
such constituent of degree five and multiplicity
one in its orbit, leaving degree three. In fact
the latter possibility is excluded directly by
summing all five pairings. To make this explicit,
group the $o$ into cycles of $\lambda$. A fixed
orbit contributes $5s_o m_o^2$ to this sum and
a free cycle contributes $s_o(\sum m_o)^2$.
A fixed occupied orbit must have $s_o=1$ by
degree, and all remaining orbits lie in free
cycles by degree. They have $\sum s_o m_o^2=3$,
so their contribution is at most nine, since
$\sum m_o\le3$ and $\sum s_o m_o\le3$.
This gives at most fourteen instead of sixteen.

With only free cycles, their total contribution
is at most $(\sum_o s_o m_o)^2\le16$. Equality
requires just one occupied cycle, all positive
$m_o$ equal to one, and $s_o=1$ there, since a
cycle with $s_o>1$ gives a strict loss on squaring.
Thus four of the five orbits occur, with one
constituent each, necessarily of degree two.
Choose a representative $X_0$ of the missing
orbit. The constituents are
$X_0\otimes\lambda^i\kappa_M^{a_i}$ for
$i=1,\ldots,4$, with exponents modulo three.

The nonidentity automorphism of $M/M_0$ fixes
$\kappa_M$ and inverts $\lambda$. It preserves
$\Delta$ by the good root formula and prime
orthogonality. It must preserve the missing
orbit as well, so takes $X_0$ to a cubic twist
of itself. Its square is the identity, hence
this twist is trivial since $s_o=1$. Thus
$a_{-i}=a_i$. Duality followed by twisting by
the pullback of $\omega_\rho$ also preserves
$\Delta$ and the missing orbit. It sends $X_0$
to $X_0\otimes\kappa_M^b$ for some $b$, giving
$a_{-i}=b-a_i$. All four exponents coincide,
proving \eqref{eq:quinttetfourlines} after
absorbing their common twist.

For a good inert prime of projective order five
choose a relative degree-one place of $M$, which
exists by the fixed coset count. The four
$\lambda^i$ values sum to $-1$ and their cubes
also sum to $-1$. Hence $N_v=|\tr X(w)|^2$
and $|\tr(X(w)^3)|=2$ by the cubed rule, since
the binary cubic row has absolute trace one and
the tetrahedral cube is scalar. Both roots have
modulus one, so their ratio is a cube root of
unity and $N_v$ is one or four. At projective
order one the two sums are four and the cubed
trace of $D(v)$ has absolute value eight,
giving $N_v=16$ or $64$. At order three $N_v\ge1$
by the integral trace list.

Thus the lower
contributions on each inert coset already sum to
$(16+20+24)/60=1$. The norm mean one forces
equality in these lower bounds and zero trace
at involutions outside a set of zero prime mass,
by finiteness of the trace possibilities.
In particular even the pointwise order-five
bound excludes perfect prediction on one coset.
The split pairings used here are computable
without $\Delta$. Their interpretation as integer
multiplicities, and the comparison of the actual
inert roots with \eqref{eq:quinttetfourlines},
use the realization over $M$.

\emph{Identifying the degree-two constituent and descending the ratio.}
In fact, under the ratio orders (the tenth transfer exists as above),
the simultaneous existence of the two restrictions
$\Delta_\pi,\Delta_\tau$ just considered implies
the quintic permutation induction. It suffices
to argue under failure of that induction, so the
preceding norm and sign calculations apply.

Let $\Theta_M$ correspond to $\theta$ restricted
to $M$, by Langlands--Tunnell as in
Subsection~\ref{ssec:descent}. The image is still
$T$ by disjointness. For either $\rho$ we claim
\begin{equation}\label{eq:quinttetchar}
 X_\rho=\Theta_M\otimes\alpha_\rho,\qquad
 \alpha_\rho^2=\omega_\rho\circ N_{M/F}
\end{equation}
for a unitary Hecke character of $M$. Indeed it
suffices first to compare squared absolute traces
at relative degree-one primes, since higher degrees
have zero prime mass. The projective order there
is one or five. On the split cubic coset the
binary cubic row has absolute trace four or one,
respectively, exactly the absolute value of
$\sum_{i=1}^4\lambda^i$ there. Hence the squared
trace of $X_\rho$ is that of $\Theta_M$. On the
inert cosets the saturation following
\eqref{eq:quinttetfourlines} gives squared trace
one in both cases outside zero prime mass, which
again agrees. Lifting the omitted set contributes at
most a factor twelve in the prime sum. The
adjoint traces therefore agree off zero prime
mass, and the adjoints are equal by the unitary
isobaric adjoint transfer and bounded-root
orthogonality as in Proposition~\ref{prop:two}.
Here the adjoint trace is the squared absolute
trace minus one. Apply \cite[Theorem~4.1.2,
p.~90]{RamSL2} to the two unitary cusps. The
twist is unitary by central characters. Twisted
duality fixes $X_\rho$ with the twist by the
pulled-back $\omega_\rho$, by $2a_i=b$ in the
preceding proof. Since $\Theta_M$ is self-dual
with no nontrivial self-twist, this proves the
square identity. Indeed any self-twist is quadratic
by determinants and trivial on primes split in
$EM/M$, so factors through $T$ by Chebotarev,
where no quadratic quotient exists.

Put $\beta_\rho=\alpha_\rho\circ N_{P/M}$.
Two evaluations at good primes $w$ of $P$ over
$v$ are decisive:
\begin{equation}\label{eq:quinttetsquares}
 \beta_\rho(w)=
 \begin{cases}
 s_{\rho,v}&v\text{ split in }P,\ \text{inert in }K,\\
 -\omega_\rho(\varpi_v)&
             \operatorname{ord}(\Frob_v(P/F))=2 .
 \end{cases}
\end{equation}
Here characters at primes denote uniformizer
values. On passing to $P$ the four lines in
\eqref{eq:quinttetfourlines} become trivial.
For $f=f(w/v)$ this identifies $D_\rho(v)^f$
with four copies of $\beta_\rho(w)\theta(g_v)^f$.
Cube this identity and use \eqref{eq:quintcubicroots}.
In the first case $f=1$ and the normalized cubic
parameter before tensoring is scalar $s_{\rho,v}$.
In the second $f=2$ and its square is scalar
$-\omega_\rho(\varpi_v)$ since the determinant-one
lift has square $-I$. In each case $\theta(g_v)^{3f}$
is scalar, by the orders in $T$. Thus the two
sides of \eqref{eq:quinttetsquares} have equal
cubes, and they have equal squares by
\eqref{eq:quinttetchar}. This gives the evaluations
without choosing a global square root.

Write $\beta=\beta_\tau/\beta_\pi$ and let
$\nu_L=\nu\circ N_{L/F}$ for intermediate fields.
Then $\beta^2=\nu_P$. For $g\in G$ the quotient
$\beta^g/\beta$ is quadratic or trivial and is
one on the first set of primes in
\eqref{eq:quinttetsquares}. This set contains,
up to zero prime mass over $P$, all primes inert
in $PK/P$, since relative degree one in $P/F$
means complete splitting. A nontrivial quadratic
character cannot be one on this set by disjointness
from the cubic extension and Chebotarev. Hence
$\beta$ is $G$-invariant.

Let $V_4\subset G$ be a Klein four subgroup, let
$J_2\subset V_4$ have order two, and set
$L=P^{V_4}$, $L'=P^{J_2}$. By the cyclic character
descent proved after \eqref{eq:quintscalarcube},
$\beta=\psi\circ N_{P/L'}$ for a unitary character
$\psi$ of $L'$. Then $\psi^2/\nu_{L'}$ is trivial
or the quadratic character of $P/L'$ by reciprocity.
At primes of $L'$ of degree one over $F$ inert
in $P$, the second evaluation in
\eqref{eq:quinttetsquares} gives
$\psi(\varpi)^2=\beta(w)=\nu(\varpi_v)$, because
the two minus signs cancel. Such primes have
positive mass by Chebotarev over $L'$ and removal
of higher degrees. Thus $\psi^2=\nu_{L'}$.

Restrict $\psi$ by the diagonal id\`ele embedding
to a character $\psi_0$ of $L$. Its square is
$\nu_L^2$. At degree-one primes of $L$ inert
in $L'/L$, the unique prime above in $L'$ splits
in $P/L'$ since every nonidentity element of
$V_4$ has order two. Hence $\psi_0$ there is
$\beta(w)=\nu(\varpi_v)$, again by the second
evaluation. A quadratic character trivial at
almost all inert primes in this density sense is
trivial: the defining quadratic extension itself
gives value $-1$ there, and any other quadratic
extension is independent. Thus $\psi_0=\nu_L$.
For the nonidentity automorphism $\sigma$ of
$L'/L$ we get
\[
 \psi^\sigma\psi=\psi_0\circ N_{L'/L}
                  =\nu_{L'}=\psi^2 .
\]
Descending once more gives a unitary character
$\gamma$ of $L$ with $\beta=\gamma\circ N_{P/L}$.

Finally $[L:F]=15$. Let $\xi$ be the restriction
of $\gamma$ to the id\`ele classes of $F$ times
$\nu^{-7}$. At every good $v$ split in $P$ and
inert in $K$, all fifteen local values of $\gamma$
are $\delta_v$ by the first evaluation. Therefore
$\xi_v=\delta_v^{15}\nu_v^{-7}=\delta_v$.
Apply \eqref{eq:quintscalarcube} under failure
to $\xi^{-1}\kappa^j$ for $j=0,1,2$. Fourier
inversion forces the restricted mean of
$\delta_v\xi_v^{-1}$ on split primes of $P$ in
either inert cubic coset to vanish. It is instead
$1/180$ by disjointness. This contradiction proves
the implication. The two degree-eight restrictions
exist by \cite[Theorem~1.1(2)]{CompBI}. The cyclic
descents of characters take place above $L$ and
do not construct those restrictions.

\emph{A scalar correlation criterion independent of the tetrahedral field.}
Keep only the ratio orders (the tenth transfer exists as above).
The quintic permutation induction is equivalent
to the existence of a unitary Hecke character
$\beta$ of $P$ with $\beta^2=\nu_P$ satisfying
the following two conditions. First, with $w$ ranging
over primes of $P$ of relative degree one over $v$,
require
\begin{equation}\label{eq:quinttetcorrelation}
 \limsup_{\sigma\downarrow1}
 \left|\frac{1}{L_\sigma}
 \sum_{f(w/v)=1}\delta_v\overline{\beta(w)}
                           q_w^{-\sigma}\right|>\frac38 .
\end{equation}
Here $L_\sigma=\log(1/(\sigma-1))$ and the sum
omits bad primes. Second, for infinitely many $v$
of projective order two require
$\beta(w)=\nu(\varpi_v)$ for some $w\mid v$.
For necessity take the pullback of the inverse
of the successful twist in \eqref{eq:quintscalarcube}.
The correlation then tends to one, and the second
condition follows from the square of the character
since $f(w/v)=2$.

We prove that the first condition forces invariance.
Let $\beta_1,\ldots,\beta_n$ be the distinct
$G$-conjugates of $\beta$. Averaging over these
conjugates preserves the sum by permutation of
primes, up to harmless finite omissions. Thus
its limiting upper absolute value is bounded by
the prime mean over $P$ of
$|\sum_i\beta_i(w)|/n$. By character orthogonality
this is at most $1/\sqrt n$ by Cauchy--Schwarz.
If $n>1$, then $n\ge5$ by simplicity and $n$
divides sixty. Only five and six need closer
examination.

All ratios $\beta_i/\beta_j$ are quadratic or
trivial. Their joint signs specify a vector of
$n$ signs modulo simultaneous negation. In
additive notation the image is a nonzero
$G$-stable subspace of
$\mathbf F_2^n/\langle(1,\ldots,1)\rangle$.
Indeed the signs relative to the first coordinate
are characters, and conjugation permutes the
coordinates modulo a common sign. The vectors
are uniformly distributed on that subspace by
Chebotarev for the compositum of the quadratic
fields over $P$. The absolute sum is well defined
on sign classes.

For $n=5$ the action is the full alternating
group by faithfulness and order. Choose the
even-weight representative of each class. The
orbit of a vector of weight two spans all even
vectors, and differences of distinct weight-four
vectors have weight two. Hence all sixteen classes
occur. The normalized mean is
$(5+5\cdot3+10)/(16\cdot5)=3/8$.
For $n=6$ a stabilizer of order ten normalizes
its unique subgroup of order five and so is
its full normalizer. The action is doubly
transitive since this subgroup fixes just one
of the six points and permutes the other five
cyclically. A nonzero invariant subspace contains
a class of weight two.

Indeed representatives
can have weights one, two or three, and in the
odd cases adding two distinct translates modulo
the constant vector gives a nonzero even class.
Such translates exist since a fixed odd class
would give an invariant singleton or a partition
into two triples, impossible by double transitivity.
All weight-two classes therefore occur and span
the even subspace. On its sixteen classes the
normalized mean is $(6+15\cdot2)/(16\cdot6)=3/8$,
and on the odd coset it is $6\cdot4/(16\cdot6)=1/4$.
This proves the invariance assertion.

For invariant $\beta$ the involution condition propagates
to all good primes of that order outside a finite
set. Indeed use $J_2,L',\psi$ as in the preceding
descent. Every involution is conjugate into $J_2$,
so above each such $v$ there is a prime of $L'$
of degree one inert in $P$. Invariance makes
$\beta(w)$ independent of $w\mid v$. Hence
$\beta(w)/\nu(\varpi_v)$ equals the value of
$\psi^2/\nu_{L'}$ there, which is constantly
one or constantly minus one by reciprocity.
The second condition forces one. The Klein four
descent now gives $\gamma$ and $\xi$ as above.
At split $v$ all fifteen factors are $\beta(w)$,
so $\xi_v=\beta(w)^{15}\nu(\varpi_v)^{-7}=\beta(w)$.
Each such prime gives sixty degree-one primes
of $P$. The sum in \eqref{eq:quinttetcorrelation}
therefore has the limit of \eqref{eq:quintscalarcube}
with $\chi=\xi^{-1}$, necessarily one. This proves
sufficiency.

\emph{A single degree-four restriction.}
Equivalently it suffices, and is necessary, that
the good list $\tau\otimes\pi^\vee$ admit a weak
unitary isobaric restriction to $P$. Indeed at
relative degree-one primes the list consists of
four copies of $\delta_v$. Its squared prime norm
over $P$ is sixteen. If the distinct cusps in a
realization have multiplicities $m_i$ and degrees
$d_i$, orthogonality gives
$16=\sum m_i^2\le(\sum m_i)^2\le(\sum m_i d_i)^2=16$.
Thus there are four copies of one character
$\beta$. Its square is $\nu_P$ by equality at
relative degree-one primes and character
orthogonality. At involutions the squared roots
of the two degree-two parameters are respectively
$-\omega_\tau(\varpi_v)$ and $-\omega(\varpi_v)$,
so $\beta(w)=\nu(\varpi_v)$ there. This supplies
both conditions. Conversely \eqref{eq:quintspin}
identifies the degree-four list up to a unitary
twist with the permutation complement, trivial
on restriction to $P$.

One may equally require that restriction over
$P^{A_4}$ alone. From there one reaches $P$
by a cyclic tower through the Klein four subgroup
and a subgroup of order two, using ordinary
cyclic base change on each constituent. Conversely
the permutation complement restricts to the
permutation representation on four letters of
$A_4$, the sum of the trivial line and the
induction of a nontrivial character of the Klein
four group. Indeed the three conjugates sum to
minus one at its nonidentity elements and the
induced character vanishes at order three.
Cyclic induction of this line and restoration
of the twist give the asserted realization.
The restriction from $F$ to the quintic field
exists: \cite[Theorem~1.1(10)(a)]{CompBI} realizes $\tau\otimes\pi^\vee$ over $F$,
\cite[Theorem~1.1(2)]{CompBI} restricts it, and the restriction is unitary by Theorem~\ref{hyp:Ram} as in the
paragraph on real exponents after Proposition~\ref{prop:finiteauxind}.

\emph{The negative sign and the data needed at degree one.}
For an invariant $\beta$ with $\beta^2=\nu_P$,
write $e$ for the common sign of
$\beta(w)/\nu(\varpi_v)$ above good involutions,
outside the finite omissions. Then $e=1$ is
equivalent to $\beta$ being a norm pullback
from $F$. Indeed the positive case gives $\xi$
above, whose pullback equals $\beta$ at all
relative degree-one primes of $P$, hence globally
by character orthogonality. Conversely if $\beta$
is pulled back from $\xi$, then $\xi^2/\nu$
is trivial by perfection of $G$: its restriction
to $P$ is trivial, so it factors through $G$
by reciprocity. Thus the sign is positive.

More explicitly write $\epsilon'$ and $\epsilon$
for the quadratic characters of $P/L'$ and
$L'/L$ in the Klein four argument. In the negative
case the same evaluations give
\[
 \psi^2=\nu_{L'}\epsilon',\qquad
 \psi_0=\nu_L\epsilon,\qquad
 \psi^\sigma/\psi=\epsilon'.
\]
For the middle identity, the restriction of
$\epsilon'$ to the id\`ele classes of $L$ is
trivial: at split primes of $L'/L$ the two
quadratic values agree and multiply to one,
and inert primes split in the next step.
Consequently $(\psi_0/\nu_L)^2=1$, and the value
$-1$ on inert primes of relative degree one
over $F$ forces $\psi_0/\nu_L=\epsilon$ by
Chebotarev. Pullback gives the last identity.
Thus the second cyclic descent fails for either
choice of $\psi$. In particular if a real place
$v$ becomes complex in $P$, then
$\nu_v(-1)=e$. Choose an embedding above $v$
with conjugation generating $J_2$, possible by
conjugacy of involutions. It gives a real place
of $L'$ where $\epsilon'(-1)=-1$ by local
reciprocity. Evaluate $\psi^2/\nu_{L'}$ at $-1$,
using that any character has square one there.
A single such place with $\nu_v(-1)=1$ therefore
makes the second condition automatic.

When $\nu=\mu^2$ over $F$ the obstruction has a
finite description. In the negative case
$\beta/(\mu\circ N_{P/F})$ is a nontrivial invariant
quadratic character. Its quadratic field over
$P$ is Galois over $F$ by invariance, giving a
central double cover of $G$. Each lift of an
involution squares to the nontrivial central
element, since the relative Frobenius is the
square of the downstairs Frobenius and the
quadratic character there equals $-1$. Chebotarev
applies to every lift. The inverse image of $V_4$
is quaternion: lifts of two distinct generators
square to the central involution, and cannot
commute since their product also has order four.
Their commutator lies in the central kernel and
is therefore its generator, giving the quaternion
relations. This description alone does not
exclude the negative case for a scalar correlation.

In contrast, one can weaken the quintic
restriction condition to the following two trace
conditions. Put $D_5=P^{A_4}$. Require a unitary
isobaric sum $\Pi$ of degree four over $D_5$ with
\begin{itemize}
\item trace $4\delta_v$ at every place above
almost every $v$ split in $P$,
\item trace of the square equal to
$4\nu(\varpi_v)$ at the degree-one place above
infinitely many good $v$ of projective order two.
\end{itemize}
An involution fixes just one of the five letters,
so this last place exists and is unique. Both
conditions are necessary by the full restriction
already proved under permutation induction.

For sufficiency take cyclic base changes of $\Pi$
up to $P$ as above, obtaining $\Pi_P$. Even with
no pointwise bound at the remaining primes, its
Rankin product with its dual has pole order at
least sixteen. Indeed its incomplete logarithm
on the real axis above one has nonnegative
coefficients $|\tr(\Pi_P(w)^m)|^2/m$ at the prime
powers by unitarity. Retaining only first powers
at relative degree-one primes gives at least
$16L_\sigma+O(1)$, since all higher relative
degrees contribute a bounded sum to the ordinary
prime normalizer.

The pole calculation of
Proposition~\ref{prop:two} gives order
$\sum m_i^2$ by the constituent multiplicities,
so the degree bound forces four copies of one
character $\beta$ as before. In particular
$\beta^2=\nu_P$ and the correlation is one.
Above the specified degree-one place of $D_5$
the relative degree in $P$ is two. Thus cyclic
base change converts the second condition to
$4\beta(w)=4\nu(\varpi_v)$. This supplies the
involution condition and proves sufficiency. Merely
imposing conditions at degree-one primes over $F$ in $P$
itself would omit this second-power condition.

\emph{One character on the quintic field.}
In fact the involution condition disappears for
a character pulled back from $D_5$. For a unitary
Hecke character $\alpha$ of $D_5$, let
$\beta=\alpha\circ N_{P/D_5}$, and denote the
limsup on the left of \eqref{eq:quinttetcorrelation}
by $c(\beta)$, now without imposing any square
condition. We have the following equivalence:
\begin{equation}\label{eq:quinttetline}
 \text{quintic permutation induction}
 \quad\Longleftrightarrow\quad
 \exists\,\alpha\ \text{as above with }c(\beta)>1/\sqrt{10}.
\end{equation}
If only characters with $\beta^2=\nu_P$ are allowed, the threshold
can be reduced to $3/10$. In either case the
necessary example has correlation one by norm
pullback of the inverse successful twist.
The criterion can be evaluated entirely on the quintic
field, since at split primes the sum over $P$
is twelve times the corresponding sum of
$\delta_v\overline{\alpha(w)}$ over the five
places $w$ of $D_5$.

Assume failure. The conjugate orbit of $\beta$
has size one or five since its stabilizer contains
$A_4$. In the invariant case $\beta$ descends
to $F$ even without the square condition. Indeed
the restriction of $\alpha$ to the id\`ele classes
of $F$ pulls back to $\beta^5$ on $P$. To verify
this compare at the degree-one primes of $P/F$,
where the five factors coincide by invariance,
and apply character orthogonality. Also $\beta$
descends cyclically to $P^C$ for $|C|=5$.
Restricting this descended character to the
id\`ele classes of $F$ similarly gives a pullback
equal to $\beta^{12}$. Since five and twelve are
coprime, $\beta$ is a pullback. Its correlation
vanishes by \eqref{eq:quintscalarcube}.

In the other case write $\beta_i$ for the five
conjugates and put
$Z(w)=\delta_v\sum_i\overline{\beta_i(w)}/5$
on relative degree-one primes. Its normalized
mean has the same absolute limsup as in \eqref{eq:quinttetcorrelation}.
If $\beta^2\ne\nu_P$, no product $\beta_i\beta_j$
equals $\nu_P$. Otherwise the equivariant involution
$\beta_i\mapsto\nu_P/\beta_i$ would preserve the
orbit and have a fixed point by odd cardinality,
contrary to the assumption. Thus $Z^2$ has mean
zero by character orthogonality and
$\delta_v^2=\nu(\varpi_v)$. Also $|Z|^2$ has
mean $1/5$. Consequently the mean of
$(\Re(e^{i\phi}Z))^2$ tends to $1/10$ uniformly
in the phase $\phi$, by expansion. Applying
Cauchy--Schwarz with the phase making the
current mean real and nonnegative proves
$c(\beta)\le1/\sqrt{10}$.

If $\beta^2=\nu_P$, put
$\xi=(\alpha|_F)\nu^{-2}$ using diagonal
restriction. At split primes its value is
$\prod_i\beta_i(w)/\nu(\varpi_v)^2$.
Thus the five signs $\beta_i(w)/\xi_v$ have
product one. Their sum $S$ has values $5,1,-3$
with probabilities $1/16,10/16,5/16$,
by the five-letter calculation above: the product
condition picks out exactly one representative
of each sign class. We have
$Z=(\delta_v/\xi_v)S/5$, and
$\delta_v/\xi_v$ has mean zero over these primes
of $P$ by \eqref{eq:quintscalarcube} under failure.
Subtracting the term with $S$ replaced by one
therefore gives
$c(\beta)\le(4+5\cdot4)/(16\cdot5)=3/10$.
This proves both thresholds.

There is also a restriction on the possible
constituents of the degree-four comparison $\Pi$
above if only its split-prime condition is imposed.
Its cyclic base change to $P$ is still four
copies of $\beta$, with $\beta^2=\nu_P$ and
$c(\beta)=1$. Every cuspidal constituent $\Sigma$
of degree $d$ thus has base change consisting of
$d$ copies of $\beta$, by uniqueness of the
unitary isobaric decomposition. If $d$ is odd
the character
\[
  \alpha=\omega_\Sigma
            (\nu\circ N_{D_5/F})^{-(d-1)/2}
\]
pulls back to $\beta$, by the determinant formula
on good roots. This proves induction by
\eqref{eq:quinttetline}. Moreover $d^2\le12$:
at primes of $D_5$ split completely in $P$ the
trace has absolute value $d$, and their density
is $1/12$. Retaining just these primes in the
positive diagonal Rankin logarithm gives
$d^2/12\le1$ by the simple pole for $\Sigma$.
Under failure the only remaining degree pattern
is therefore $2+2$, allowing repetition. This
argument does not construct the character in
\eqref{eq:quinttetline} or exclude that pattern.

\emph{The two degree-two constituents and their exterior square.}
Continue under failure with a $\Pi$ satisfying
the split-prime condition. Write $\eta$ for a
generator of the characters of $A_4/V_4$ over
$D_5$, and $U_3$ for the degree-three representation
of $A_4$ induced from a nontrivial character of
$V_4$. Its traces at orders one, two and three
are $3,-1,0$. We claim that for a single unitary
cusp $\Sigma$ over $D_5$,
\begin{equation}\label{eq:quinttetpair}
 \Pi=(\Sigma\otimes\eta^i)\boxplus(\Sigma\otimes\eta^j),
 \qquad \omega_\Sigma=\nu_{D_5},\qquad
                 \operatorname{Ad}\Sigma\ \text{realizes }U_3 .
\end{equation}
Exponents are taken modulo three. Indeed the
central character of either constituent divided
by $\nu_{D_5}$ pulls back trivially to $P$ by
the two copies of $\beta$. Hence it factors
through the abelianization of $A_4$, and there
is a unique cubic twist normalizing the determinant.
This twist leaves the base change unchanged.

For any normalized constituent, the roots at a
good prime $u$ of $D_5$ raised to the order of
its Frobenius in $P/D_5$ are both $\beta(w)$
for $w\mid u$. Thus they have modulus one.
At the identity they coincide. At order two
they square to $-\nu_{D_5}(u)$ by the negative
sign, so are opposite by the determinant. Here
it suffices initially to use primes of relative
degree one over $F$, as the rest have zero
prime mass. At order three the ratio is a cube
root of unity, giving squared trace four or one.

The mean squared trace is one by cuspidality,
and the lower contributions already sum to
$(4+8)/12=1$. Hence the squared trace is one
at order three outside zero prime mass. The
adjoint traces agree with $U_3$ there and on
the other two orders. Cyclic induction realizes
$U_3$ by the three conjugate lines, and bounded
prime orthogonality identifies this transfer
with the adjoint, as in \eqref{eq:quinttetchar}.
In particular the squared trace is one at every
good order-three prime after finite omissions.
At order two the adjoint likewise gives zero
trace for the original pair.

The normalized constituents now have identical
good roots. At order three put
$s=\beta(w)/\nu_{D_5}(u)$, so $s^2=\nu_{D_5}(u)$
and $s^3=\beta(w)$. The two roots are $s$ times
the two primitive cube roots by the product,
cube and distinctness conditions. The other
orders are determined already. This proves
\eqref{eq:quinttetpair} by orthogonality.

At a relative degree-one prime $u$ of order
three over $v$, the required tensor trace is
$\delta_v$ by the odd table, while the trace
of $\Pi$ is $-s(\eta(u)^i+\eta(u)^j)$.
Since $\delta_v/s=\pm1$, agreement forces
$\{i,j\}=\{1,2\}$ and $s=\delta_v$, and these
conditions suffice. Indeed two equal cube roots
give a sum of modulus two, and the only real sum
of distinct cube roots is $-1$. At involutions
both first traces vanish regardless of the twists.

There is a criterion using only the exterior square
of the proposed comparison. In the sense of
good local lists we have under failure
\begin{equation}\label{eq:quinttetpairext}
 \nu_{D_5}^{-1}\bigwedge^2\Pi
   =\eta^{2i}\oplus\eta^{2j}\oplus\eta^{i+j}\oplus U_3 .
\end{equation}
Indeed the two determinants give the first two
lines and the cross term is the endomorphism
representation times $\eta^{i+j}$, with $U_3$
unchanged by cubic twisting. Thus for $i\ne j$
each of the three cubic twists of the normalized
exterior square has a simple pole at one. For
$i=j$ one has pole order three and the other
two are regular and nonzero. This follows directly
from the Hecke products of the lines and the
nontrivial inducing character for $U_3$, using
the cycle formula and Lemma~\ref{lem:means}.
At involutions the exterior trace is two.

By contrast the full restriction under induction
has normalized exterior square $U_3\oplus U_3$.
Indeed the permutation complement restricts to
$1\oplus U_3$, its restoring twist squares to
$\nu_{D_5}$ by \eqref{eq:quintscalarcube}, and
$\bigwedge^2 U_3=U_3$ by self-duality and trivial
determinant of the even permutation action.
The exterior trace at involutions is $-2$ and
all three twisted products are regular at one.
Consequently induction is equivalent to existence
of a split-prime comparison $\Pi$ for which all
three normalized exterior products are holomorphic
near one. If one also requires first-trace
agreement at infinitely many degree-one primes
of order three, it suffices to require holomorphy
of the untwisted product. These are criteria for a
proposed comparison and do not supply one.

\emph{Constructing the residual pair from the negative sign.}
Conversely suppose given a $G$-invariant unitary
character $\beta$ on $P$ with $\beta^2=\nu_P$
and negative involution sign. This assumption
alone gives a unique degree-two cusp $\Sigma$
on $D_5$ with central character $\nu_{D_5}$ and
base change $\beta\boxplus\beta$ to $P$. Its
other two cubic twists exhaust the remaining
cusps of degree two with that base change.
No agreement with $\delta_v$ is needed for the
construction.

Indeed take $V_4$ inside the point stabilizer
$A_4$ and use the tower $P/L'/L/D_5$ above.
Induce $\psi$ from $L'$ to $L$. Since
$\psi^\sigma/\psi=\epsilon'\ne1$, this gives a
unitary cusp $Y$ with base change
$\psi\boxplus\psi\epsilon'$ by quadratic induction
\cite[Proposition~2.3.1(2),(4), pp.~53--54]{RamSL2}.
In particular its further base change to $P$
is two copies of $\beta$. Its determinant is
$\psi_0\epsilon=\nu_L$: at split primes of
$L'/L$ take the product of the two values and
at inert primes take the product of the opposite
square roots of the upstairs value.

Denote induction in the whole
tower by $\mathcal I(\beta)$. It is two copies
of the cyclic induction of $Y$ from $L$ to
$D_5$. In fact the first induction gives
$\psi\boxplus\psi\epsilon'$ by the split and
inert root formulas, and both summands induce
to $Y$. Here and below the cyclic operations are
those used in \eqref{eq:quintcubicroots}. At a
good prime $u$ of $D_5$ of order $f$ in $A_4$,
the roots of $\mathcal I(\beta)$ consist of all
$f$th roots of $\beta(w)$, each repeated $12/f$
times. This follows by taking successive roots
along each chain of primes, since the residue
degrees multiply and all $w\mid u$ give the same
value by invariance. Base change to $P$ thus
gives twelve copies of $\beta$.

Let $\Lambda$ be any degree-$d$ unitary cusp
whose base change to $P$ consists of $d$ copies
of $\beta$. Its roots have modulus one since
their $f$th powers do, and the pairing with
$\mathcal I(\beta)$ gives multiplicity exactly
$d$. Indeed only primes split completely in
$P/D_5$ contribute, with trace product $12d$
and mass $1/12$. Conversely every constituent
has this base change by uniqueness of isobaric
decomposition over $P$. As $\mathcal I(\beta)$
is doubled, every $d$ is even. Since the sum of
the $d^2$ is twelve, there are exactly three
distinct cusps, all of degree two. Twisting by
$\eta$ permutes them freely by the determinant,
and precisely one has the required central
character, since its quotient by $\nu_{D_5}$
before normalization factors through $A_4/V_4$.
This proves uniqueness and gives the explicit
cubic descent
\[
        \operatorname{AI}_{L/D_5}Y
        =\Sigma\boxplus(\Sigma\otimes\eta)
                    \boxplus(\Sigma\otimes\eta^2).
\]
The adjoint and local trace argument for
\eqref{eq:quinttetpair} used only the base change,
determinant and negative sign, so applies here.

Consequently, under failure of permutation
induction, a split-prime comparison exists if
and only if there is such a negative-sign $\beta$
with $\beta(w)=\delta_v$ above almost every split
$v$. Necessity follows from the maximal norm
argument and \eqref{eq:quinttetcorrelation}.
For sufficiency any unordered pair, allowing
repetition, of the three cusps just constructed
works. The character is unique if it exists,
by equality at relative degree-one primes of
$P$. If one requires agreement of first traces
at almost all relative degree-one primes of
$D_5$, one must additionally have
$\beta(w)=\delta_v^3$ above almost all $v$ of
order three. This condition suffices with the
two nontrivial twists, by $s=\beta(w)/\nu(\varpi_v)$
and the trace criterion after \eqref{eq:quinttetpair}.
Indeed orders one, two and three exhaust the
elements fixing a letter. This construction
does not produce a negative-sign character
with the specified split values.

\emph{Excluding exact split agreement by quadratic twists.}
We can now remove the involution condition for exact
split agreement. Under the ratio orders (the tenth transfer exists
as above), quintic permutation induction is
equivalent to the existence of a unitary character
$\beta$ of $P$ such that
\begin{equation}\label{eq:quinttetsplitexact}
 \beta(w)=\delta_v\quad(w\mid v)
 \quad\text{at almost every $v$ split completely in $P$}.
\end{equation}
In particular the split-prime condition on $\Pi$
alone suffices. More generally one may allow a
set of exceptional split primes $\mathcal E$
with $\sum_{v\in\mathcal E}(\log q_v)/\sqrt{q_v}$
finite. Necessity follows by the successful twist.
For sufficiency, the character has square $\nu_P$
and is invariant by character orthogonality,
since primes of higher relative degree or above
$\mathcal E$ have zero prime mass over $P$.
Its correlation is one. It remains to recover
the involution values. We give the analytic
argument because the prime-square terms are
precisely where the negative sign would occur.

For a quadratic or trivial character $\xi$ of
$F$ trivial at infinity form the quotient
\[
 Z_\xi(s)=
 \frac{\displaystyle\prod_{(U,V)}
 L(s,(U\otimes\xi)\times V^\vee)^{m(U,V)}}
 {L_P(s,\beta\,(\xi\circ N_{P/F}))},
\]
using the four ordered pairs and multiplicities
$3,2,2,1$ in the proof of \eqref{eq:quintscalarcube}.
Use full finite factors. At a good prime $v$
with projective order $f$, the numerator power
trace before twisting is zero unless $f\mid k$.
Indeed apply the same four-row identity to the
$k$th powers of the roots. A power of order
five still has complementary adjoints, and
at order two both odd traces vanish. When
$f\mid k$, the trace is
$60r_v^{k/f}$, where $r_v$ is the quotient
of the scalar $f$th powers of the $\tau$ and
$\pi$ parameters. In particular $r_v=\delta_v$
at split primes and $r_v=\nu(\varpi_v)$ at
involutions. The denominator power trace is
zero unless $f\mid k$, then $60\beta(w)^{k/f}$
by invariance and the $60/f$ primes of norm
$q_v^f$. Thus first traces agree off $\mathcal E$
and finitely many primes.

Choose a finite set of bad places containing
the finite omissions, all ramification and
the places over two. Take $\xi$ locally trivial
at the bad places. Write
\[
 B_\xi(s)=\frac{d}{ds}\log\frac{Z_1(s)}{Z_\xi(s)} .
\]
At bad places the factors cancel. At unramified
good places the difference of power traces is
multiplied by $1-\xi_v^k$, killing every even
power. At good places where $\xi$ ramifies all
twisted factors are one. Indeed the tensor of
the two unramified parameters acquires a ramified
scalar on inertia by \cite[Theorem~1.2.2(1)--(3),
p.~13 and \S3.2.1, p.~37]{Wed}; the unramified
extensions upstairs have unchanged inertia.
These finitely many remaining untwisted factors
have unit-modulus roots. The first-power error
is absolutely summable with logarithmic weight
at $1/2$ by assumption, and the terms $k\ge3$
are bounded there in absolute sum by a constant
times $\sum_v(\log q_v)q_v^{-3/2}$. Thus $B_\xi$
is bounded on $\Re s\ge1/2$ by its series, first
in the open half-plane and then by continuity.
In particular its meromorphic continuation has
no poles on the boundary.

To justify reflection, use \cite[Theorem~3.1,
p.~6]{Thorner} for the unitary cuspidal pairs
and for the Hecke functions with trivial second
factor. Unitary norm twists merely translate
the variable vertically after normalizing central
characters on the positive real factor. Remove
the pole-clearing polynomials, which are invariant
under reflection for the normalized variable,
and use the meromorphic functional equations.
The gamma factors cancel between the two twists
of each term since $\xi$ is trivial at infinity.
Hence the logarithmic derivative satisfies
$B_\xi(s)=c_\xi-\overline{B_\xi(1-\bar s)}$
for a conductor constant $c_\xi$. The dual
finite coefficients are the complex conjugates
by unitarity. This makes $B_\xi$ bounded and
entire, hence zero by Liouville and its limit
on the positive real axis.

Fix any remaining good prime $v$ above a rational
prime $p$ outside the bad rational primes. By
weak approximation choose a totally positive
element of valuation one at $v$, locally square
at every other place above $p$ and at all bad
places. Its quadratic character is an allowed
$\xi$, ramified at $v$. In the coefficients of
$B_\xi$ at powers of $p$ only the untwisted
comparison at $v$ remains. Uniqueness of the
absolutely convergent Dirichlet series therefore
gives $\beta(w)=r_v$ by taking $k=f$. In particular
the involution sign is positive. This proves
\eqref{eq:quinttetsplitexact} as a criterion by
\eqref{eq:quinttetcorrelation}. It also rules
out the residual pair with exact split agreement
under failure, since the split-prime comparison
already supplied such a $\beta$. The argument
uses no meromorphic continuation of the
degree-twenty-four tensor products. A correlation
limit of one without a bound on the exceptional
set does not justify the absolute convergence
at $1/2$ used here.

\emph{An endpoint criterion on a single cyclic coset.}
Let $K_1/F$ be cyclic of odd degree $h$, let
$\chi$ have order $h$ and cut out $K_1$, and
fix a primitive $h$th root $\zeta$. Allow $h=1$.
Let $\mathcal S$ consist of the good primes $v$
of absolute degree one split completely in $P$
with $\chi_v=\zeta$. For a unitary character
$\beta$ of $P$ put
$B_v=60^{-1}\sum_{w\mid v}\beta(w)$ on $\mathcal S$.
Then under the same hypotheses quintic permutation
induction is equivalent to existence of such a
$\beta$ with
\begin{equation}\label{eq:quinttetendpoint}
 \liminf_{\lambda\downarrow0}\lambda
 \sum_{v\in\mathcal S}
 \frac{|\delta_v-B_v|\log q_v}{q_v^{1/2+\lambda}}
 <\infty .
\end{equation}
In particular a count $O(\sqrt X/\log X)$ of
exceptions of norm at most $X$ on just this
coset suffices, by partial summation and the
bound two for each difference. Necessity again
uses the successful twist.

We first recover invariance and the square.
The series without the initial $\lambda$ converges
at some $\lambda<1/2$, so the discrepancy is
summable with reciprocal norm weights. At each
prime in $\mathcal S$,
\[
 \frac1{60}\sum_{w\mid v}|\beta(w)-\delta_v|^2
 =2\Re(1-\bar\delta_v B_v)\le2|\delta_v-B_v|.
\]
Thus $\beta^2/\nu_P$ and each $\beta^g/\beta$
for $g\in G$ have conditional mean one on the
coset $\chi\circ N_{P/F}=\zeta$ over $P$, by
Cauchy--Schwarz. Indeed the omitted primes of
absolute degree greater than one have summable
reciprocal norms, and absolute degree one over
$P$ here means a prime of $P$ of norm a rational
prime, necessarily over a split prime of $F$.
The pullback character still has order $h$ by
disjointness. Fourier inversion and character
orthogonality give zero conditional mean for
every character outside its powers, and the
$j$th power has conditional mean $\zeta^j$.
Primitivity therefore gives the two asserted
identities.

Use the quotients $Z$ above also with twists by
$\chi^j$, taking the norm pullback in the denominator.
Include the ramification of $\chi$ in the bad set.
For each auxiliary quadratic $\xi$ trivial there
and at infinity, apply the boundary argument to
\[
 \frac1h\sum_{j=0}^{h-1}\zeta^{-j}
   \frac{d}{ds}\log\frac{Z_{\chi^j}(s)}
                             {Z_{\chi^j\xi}(s)} .
\]
At places unramified for both twists this restricts to
$\chi_v^k=\zeta$ and multiplies the discrepancy
by $1-\xi_v^k$. At good places ramified for
$\xi$ the same restriction applies to the untwisted
comparison with multiplier one. In particular
the first-power contributions of absolute degree
one satisfy \eqref{eq:boundary} by
\eqref{eq:quinttetendpoint}. Second powers cancel
apart from finitely many places. First powers of
absolute degree two contribute at most
\[
  O_F\left(\sum_p(\log p)p^{-1-2\lambda}\right)
      =O_F(1/\lambda)
\]
by the zeta logarithmic derivative, and terms of
total degree at least three are summable at
$1/2$. Bad places cancel exactly.

The proof of Lemma~\ref{lem:boundary}
applies to this complex linear combination.
The completed pairs have identical gamma factors
within each difference and the meromorphic
reflection and order bounds used in the disk
argument by \cite[Theorem~3.1, p.~6]{Thorner}
as above. Both coefficient sequences in
\eqref{eq:weightedL2} are $O_F(\log n)$, since
bad places cancel even after conjugating each
individual series. The first square sum follows
from \eqref{eq:boundary} as in the lemma and the
second from $\sum_n(\log n)^2 n^{-1-2a}<\infty$.
The reflected coefficients keep the Fourier
weights while conjugating the twists, thus
restricting to the inverse coset. No endpoint
estimate on that coset is used. Reflection of
the individual orders and the two square sums
are sufficient, so the displayed combination
vanishes.

Finally choose good primes of projective order
two with $\chi_v^2=\zeta$. They have positive
density by Chebotarev since $h$ is odd and the
extensions are disjoint. Ramify $\xi$ at one
such place at a time as before. Its second-power
coefficient survives the projection, forcing
$\beta(w)=\nu(\varpi_v)$. This proves the positive
sign. The descent preceding
\eqref{eq:quinttetcorrelation} gives a character
$\xi_0$ over $F$ pulling back to $\beta$.
The mean of $\delta_v\overline{\xi_0(v)}$ on
$\mathcal S$ is one by the discrepancy bound.
Under failure it would be zero by applying
\eqref{eq:quintscalarcube} to
$\xi_0^{-1}\chi^j$ and projecting onto that
coset, a contradiction.

\emph{Square classes in finite quotients.}
Let $E_1/F$ be a finite abelian extension with
group $H$, and fix $a\in H$. Replace the condition
$\chi_v=\zeta$ in \eqref{eq:quinttetendpoint}
by $\Frob_v(E_1/F)=a$. If $a$ is a square in
$H$, the resulting condition is again equivalent to
quintic permutation induction. This includes
the identity in any such group and every element
of odd order. The powers at
split primes remove a possible character ambiguity
before the powers at involutions are used.

Indeed $PE_1/P$ has group $H$ by perfection.
Repeating the conditional mean computation,
a character with mean one on this coset is now
the pullback of a character of $H$ trivial on
$a$. This applies to $\beta^2/\nu_P$ and to
each $\beta^g/\beta$. The latter ratios are thus
$G$-invariant. The map sending $g$ to this ratio
is consequently a homomorphism to an abelian
group, hence trivial. We obtain
\[
 \beta^g=\beta,\qquad \beta^2=(\nu\mu)_P,\qquad
                 \mu\in\widehat H,\quad \mu(a)=1 .
\]
Replace the cyclic projector by
$|H|^{-1}\sum_{\chi\in\widehat H}\overline{\chi(a)}$
applied to the respective $\chi$-twisted terms.
All boundary estimates are unchanged. Ramifying
the auxiliary quadratic character at one good
place as before proves
\begin{equation}\label{eq:quinttetselectedpowers}
 \beta(w)^{k/f}=r_v^{k/f}
 \quad\text{if}\quad f\mid k,\qquad
       \Frob_v(E_1/F)^k=a ,
\end{equation}
where $f$ is the projective order and $w\mid v$.
This holds outside a fixed finite set for every
$k\ge1$, even though the hypothesis involves only
absolute degree-one primes.

For each $b$ with $b^2=a$ take $k=2$ first at
primes split in $P$ with Frobenius $b$ in $E_1$.
Then $\beta(w)^2=\delta_v^2=\nu(\varpi_v)$, so
$\mu(b)=1$. Such primes exist by disjointness
and Chebotarev. As the roots form a coset of
$H[2]$, $\mu$ is trivial on $H[2]$ and therefore
$\mu=\rho^2$ for some $\rho\in\widehat H$.
Indeed $\mu$ defines a character $b^2\mapsto\mu(b)$
on the squares, which extends to $H$ by taking
roots successively on adjoining generators.
In particular $\rho(a)=1$. Replace $\beta$ by
$\beta/\rho_P$ without changing the endpoint condition.
Its square is $\nu_P$. At involutions with
Frobenius $b$ in $E_1$, again with $k=2$,
the original value is $\nu(\varpi_v)$ and the
divisor is $\rho(b)^2=1$. This proves the positive
sign for the corrected character. Its descent
and the projection of \eqref{eq:quintscalarcube}
now give the conclusion as before.

For a nonsquare $a$ the argument up to
\eqref{eq:quinttetselectedpowers} still applies,
but all $k$ with $\Frob_v(E_1/F)^k=a$ are odd. In particular
every coefficient with such $k$ at a projective
involution is zero on both sides, since its
projective order does not divide $k$. With
$\nu\mu$ in place of $\nu$, the invariant
character still has a common involution sign.
If this sign is positive it descends to $F$,
and the coset mean again gives induction.
Thus failure would require the negative sign.
The argument does not exclude it on a nonsquare
coset.

There is a corresponding nonabelian version.
Let $E_1/F$ now have finite group $H$ and suppose
$a=b^2$ where $\langle b\rangle$ is subnormal
in $H$. The endpoint condition with Frobenius in the
conjugacy class of $a$ is sufficient if the fixed
field $L=E_1^{\langle b\rangle}$ is reached from
$F$ by a tower of cyclic extensions of prime
degree. This tower condition holds, for example,
when $H$ is solvable and $\langle b\rangle$ is
subnormal, by refining a subnormal chain using
composition series of the solvable quotients.
In particular it holds for nilpotent $H$ by the
normalizer argument following
\eqref{eq:quintscalarcube}.

Apply the square case over $L$ to $E_1/L$ and
the element $a$. The ratio and tenth-power
hypotheses persist by the cyclic argument above,
and we use the pullback of $\beta$ to $PL$.
At an absolute degree-one prime of $L$ the
prime below has relative degree one in this
step. Splitting in $PL/L$ therefore implies
splitting in $P/F$, and the prescribed Frobenius
lies downstairs in the specified class. The
scalar ratio is unchanged. The sixty primes
above this place in $PL$ map bijectively to
those above the downstairs prime in $P$, since
the latter prime splits completely there, and
the local norm pullbacks have degree one.
Thus the error sum upstairs is bounded by
$[L:F]$ times the downstairs sum up to finitely
many omissions. The successful twist over $L$
descends by persistence under the cyclic tower.
Necessity again follows from the successful twist
over $F$.

\emph{Signed character sums in the endpoint criterion.}
There are two ways to allow a finite integral
combination $T=\sum_j m_j\beta_j$ of unitary
Hecke characters of $P$, with arbitrary signs.
First take all split primes of absolute degree
one, with no auxiliary coset restriction. In
\eqref{eq:quinttetendpoint} one may use
$B_v=60^{-1}\sum_{w\mid v}T(w)$. Even with this
averaging the condition implies induction.

Indeed put $S=60^{-1}\sum_{g\in G}T^g$ in the
complex group algebra of characters, combining
equal terms. At split primes $S(w)=B_v$. Write
$[k]S$ for the operation raising each character
to its $k$th power with coefficients unchanged.
The quadratic twist argument gives
\begin{equation}\label{eq:quinttetadams}
                 [k]S=S^k,\qquad S^2=\nu_P .
\end{equation}
To see this, in the logarithmic derivative
comparison replace the Hecke term by the sum
of the terms for $\beta_j$ with weights $m_j$.
At first powers over split primes its trace is
$60B_v$, and the other first traces vanish.
The estimates are unchanged up to the fixed
sum of absolute multiplicities. After ramified
separation, at every remaining split prime and
every $k$ we obtain $([k]S)(w)=\delta_v^k$.
Taking $k=1$ first gives the displayed identities
at all relative degree-one primes outside finite
omissions. Character orthogonality over $P$
then gives the group algebra identities by
taking the squared mean of each difference.

Let $\Gamma$ be the finitely generated abelian
group generated by the support of $S$ and
$\nu_P$. For every odd $k$, the support of
$S\nu_P^{(k-1)/2}$ lies in $\Gamma^k$ by
\eqref{eq:quinttetadams}. Hence all ratios of
support characters belong to the intersection
of $\Gamma^k$ over odd $k$. This is the finite
subgroup $J$ of elements of power-of-two order:
on the free part divisibility by every odd integer
forces zero, and on the torsion part one can
take $k$ divisible by its odd part. Divide $S$
by a support character $\beta_0$ to obtain
$R\in\mathbf Q[J]$. Its square is the single
element $\nu_P/\beta_0^2$ of $J$. Thus evaluating
$R$ at any character of $J$ gives a root of
unity. By finite Fourier inversion each coefficient
times $|J|$ is a rational algebraic integer,
hence an integer. In particular all coefficients
of $S$ have power-of-two denominator, and their
squares sum to one by Parseval.

On an orbit of size $n$ a coefficient is also
an integer divided by $n$, by the definition
of $S$. A nonzero orbit therefore contributes at least
$n/2^{2v_2(n)}$ in the sum of squares. Here
$n\mid60$, and nontrivial orbits have $n\ge5$.
For $n=5,6,10,12,15,20,30,60$ this lower bound
exceeds one except at twelve. At twelve a
nonzero contribution at most one must be
$12/16$, leaving $1/4$, which no further orbit
can supply. Thus $S$ is a single invariant
character with coefficient $\pm1$, necessarily
$+1$ by $[2]S=S^2$ (evaluate at the trivial
character of $\Gamma$). This proves the assertion
by the one-character criterion.

Second, for any square $a$ in the finite abelian
quotient $H$ above, allow $T$ but use the error
\[
           \frac1{60}\sum_{w\mid v}|\delta_v-T(w)|
\]
in the endpoint sum. In this case cancellation
inside each $T(w)$ is allowed. Group the
characters modulo the pullbacks of $\widehat H$
and retain representatives $\gamma_i$. On
the coset $a$ the expression becomes
$\sum_i c_i\gamma_i(w)$ with $c_i$ sums of
integer multiples of character values at $a$.
The conditional mean of $|T^2-\nu_P|^2$ is
zero by boundedness and reciprocal summability
of the error. Group the terms of $T^2-\nu_P$
in the same way. Distinct groups are orthogonal
on the coset by Fourier inversion, so each
grouped coefficient vanishes. Applying every
cyclotomic automorphism raising the values at
$a$ to their $r$th powers gives the identical
vanishing on the coset $a^r$. Consequently
$|T|=1$ there, and conditional orthogonality
gives $\sum_i|\sigma(c_i)|^2=1$ for every such
automorphism $\sigma$. Every nonzero $c_i$ is
an algebraic integer whose conjugates have
absolute value at most one, hence all have
absolute value one by the nonzero integral norm.
Exactly one coefficient survives. Thus on the
given coset $T=c\gamma$, with $|c|=1$.

The constant phase causes no
descent problem. As before $\gamma$ is invariant
and $\gamma^2=(\nu\mu)_P$ with $\mu(a)=c^{-2}$:
the conjugate ratios have conditional mean one
and the square quotient has mean $c^{-2}$,
so Fourier inversion applies. Use coefficient
$c$ on the Hecke logarithmic derivative in the
projected boundary argument. For each $b^2=a$
the split second powers give $c\mu(b)=1$,
and at involutions with Frobenius $b$ the
identity is $c\gamma(w)=\nu(\varpi_v)$. Thus
$\mu$ kills $H[2]$ and has a square root $\rho$
with $\rho(a)=c^{-1}$. The corrected character
$\gamma/\rho_P$ agrees with $T$ on the given
coset and has positive involution sign. This
proves sufficiency. Both variants are necessary
by taking one character as before.

\emph{Averaging before taking absolute values on a coset.}
Suppose $a$ is a square of order $m$ in $H$
with $(m,15)=1$. Then the signed condition on this
coset also works with the smaller error
\[
           \left|\delta_v-\frac1{60}\sum_{w\mid v}T(w)\right|.
\]
The order restriction is on the element alone.
We give the details since the averaging can
introduce denominators even for integral $T$.

Take $S$ as in \eqref{eq:quinttetadams}, and
let $\Gamma$ now contain its support, all the
conjugates of the characters in $T$, $\nu_P$,
and the subgroup $D$ of pullbacks from $\widehat H$,
taking just the group generated by these.
Put $\Lambda=\Gamma/D$. Extend $d\mapsto d(a)$
on $D$ to a homomorphism $\ell$ on $\Gamma$
with values in roots of unity. This is possible
by adjoining the finitely many generators in
turn, taking a root when the new generator has
finite order modulo the previous group, and
assigning one otherwise. Define an algebra map
\[
       \Phi(\gamma)=\ell(\gamma)[\bar\gamma]
                          \quad(\gamma\in\Gamma)
\]
to the group algebra of $\Lambda$, where brackets
denote basis elements. A finite expression
vanishes in conditional mean square on $a$
exactly when its image vanishes. Indeed grouping
modulo $D$ gives orthogonal terms there, and
$\ell$ adds just a unit phase to each grouped
coefficient. Write $U=\Phi(S)$ and $V=\Phi(\nu_P)$.

Apply the projected comparison giving
\eqref{eq:quinttetselectedpowers}, with the
signed Hecke sum as in \eqref{eq:quinttetadams}.
For split primes on $a$ all powers $k\equiv1\bmod m$
are retained. At such primes the denominator
trace divided by sixty is $([k]S)(w)$, even
if the individual summands are not invariant.
Hence $U^2=V$ by the first-power equality and
$\delta_v^2=\nu(\varpi_v)$, and
$\Phi([k]S)=U^k$ for these $k$. For
$k\equiv1\bmod 2m$ the support of
$UV^{(k-1)/2}$ therefore lies in $\Lambda^k$.
The ratios of support elements of $U$ belong
to the finite subgroup $J$ of torsion in
$\Lambda$ supported on primes dividing $2m$.
Indeed the free part disappears by unbounded
divisibility, and for each prime power coprime
to $2m$ we can choose $k$ divisible by that
power by the Chinese remainder theorem.

Divide $U$ by one basis element of its support.
The result belongs to the group algebra of $J$
and squares to a single basis element times a
root of unity. Fourier inversion as before shows
that $|J|c$ is an algebraic integer for each
coefficient $c$ of $U$. For every embedding
$\sigma$ of a common cyclotomic coefficient
field, Parseval gives
$\sum_c|\sigma(c)|^2=1$, counting one coefficient
per support element, since the squared identity
persists after applying $\sigma$.

Consider an orbit of size $n$ in $\Lambda$.
The action on the corresponding basis of the
image algebra permutes the elements with phases
$\ell(g\gamma)/\ell(\gamma)$, independent of
the lift since $G$ fixes $D$ pointwise.
On the stabilizer of a basis index these phases
form a character. If it is nontrivial the invariant
sum has zero coefficient there. Otherwise each
monomial of $T$ projecting into this orbit
contributes to a fixed coefficient of $U$ its
integer multiplicity times a root of unity
divided by $n$, since all $60/n$ transports to
that index have the same phase. Thus $nc$ is
an algebraic integer, and the absolute values
on the orbit agree under every embedding.

By B\'ezout's identity and $(m,15)=1$, it follows
that $2^{v_2(n)}c$ is an algebraic integer.
For a nonzero orbit its contribution to Parseval
averaged over embeddings is at least
$n/2^{2v_2(n)}$, by the arithmetic-geometric
mean inequality and the nonzero integral norm.
As before only size twelve could occur besides
a singleton. A size-twelve orbit would contribute
at least $3/4$, leaving no room for any other
orbit. But then $12|c|^2=1$, so the algebraic
integer $(4c)\overline{(4c)}$ would be $4/3$.
This excludes it. Exactly one singleton remains.
Thus on the given coset $S$ equals a single
character times a unit phase, outside finite
omissions. The phase argument above completes
the proof. For orders divisible by three or
five this denominator estimate need not follow
from the indicated progression of powers.

\emph{The square-root coefficients for arbitrary orders.}
There is a further restriction even when $3$ or
$5$ divides $m$. Keep the averaged signed condition on
a square $a$, with no order restriction. For each
index $x$ of the support of $U$ choose a representative
$\gamma_x$ in $\Gamma$ and write $S$ on the coset
$a$ as $\sum_x c_x\gamma_x$. Thus the coefficients
of $U$ are $c_x\ell(\gamma_x)$. Put
\[
 \mathcal F=\{x:x^2=\bar\nu_P,\ c_x\ne0\},
 \qquad \mu_x=\gamma_x^2/\nu_P\in D\quad(x\in\mathcal F),
\]
where the bar here denotes the image in $\Lambda$.
Then some $x\in\mathcal F$ admits a representative
with square exactly $\nu_P$. More precisely, for
every $b^2=a$,
\begin{equation}\label{eq:quinttetrootfiber}
 \sum_{\substack{x\in\mathcal F\\\mu_x\in D^2}}
                        c_x\mu_x(b)=1 .
\end{equation}
The corresponding sum for each other class of
$D/D^2$ is zero.

Indeed the projected comparison at split primes
with auxiliary Frobenius $b$ gives
$([2]S)(w)=\nu_P(w)$. On this coset $[2]S$ is
$\sum_x c_x\gamma_x^2$: a factor $d\in D$ in a
term over $x$ now contributes $d(b)^2=d(a)$,
so even terms grouped to zero stay zero.
Group by the squared indices in $\Lambda$ and
use conditional orthogonality on $b$. In the
group with index $\bar\nu_P$ this gives
$\sum_{x\in\mathcal F}c_x\mu_x(b)=1$, and in
each other group the corresponding coefficient
is zero. Now vary $b$ over $bH[2]$. Restrictions
to $H[2]$ distinguish the classes of $D/D^2$
by the square-root argument above. Fourier
inversion on $H[2]$ proves
\eqref{eq:quinttetrootfiber}. Replacing a
representative by $\gamma_x d$ leaves the
summand unchanged since $c_x$ changes by
$d(a)^{-1}$. Thus one may normalize every
representative in the indicated sum to square
to $\nu_P$.

In particular the averaged condition suffices for
induction at any square $a$ if the ratios of
the normalized representatives in
\eqref{eq:quinttetrootfiber}, taken modulo $D$,
generate a group of rank at most three over
$\mathbf F_2$. This condition holds if
$\dim_{\mathbf F_2}\Lambda[2]\le3$. To prove it,
let $J_0$ be the group of ratios in the quotient.
The indices in the sum are permuted by $G$,
since $G$ fixes $D$ pointwise and preserves
$\nu_P$ and the support.

Thus $J_0$ is stable.
Its linear action is trivial: a nontrivial action
of the simple group $A_5$ would be faithful,
whereas the orders $1,6,168$ of the invertible
linear groups of dimensions one through three
are prime to five. For any index $x$ in the sum,
$g\mapsto (gx)/x$ is then a homomorphism into
$J_0$, hence trivial by perfection. Thus the
support contains a singleton orbit. Its coefficient
is an algebraic integer by the stabilizer argument,
and Parseval averaged over embeddings forces
all other coefficients to vanish. The single
phase argument again gives induction.

Consequently any failure of this averaged condition
to imply induction requires both a faithful
action on at least four independent quadratic
ratios modulo $D$ and torsion of order divisible
by three or five among the support ratios in
$\Lambda$. For the latter assertion one can
replace $J$ in the preceding Fourier inversion
by the group generated by the support ratios
themselves. If its order is prime to fifteen
the same denominator proof applies. We have
not excluded the simultaneous occurrence of
these two obstructions.

\emph{The rank-four possibilities.}
Suppose $\dim J_0=4$ and no singleton occurs in
the support. In the affine space $X=x_0J_0$ for
one normalized index $x_0$ of
\eqref{eq:quinttetrootfiber}, the only possible
orbit sizes and corresponding total coefficients
are as follows. We include missing indices with
coefficient zero and use representatives squaring
to $\nu_P$ throughout $X$.
\[
\begin{array}{c|c}
 \text{orbit sizes}&\text{total coefficients in that order}\\ \hline
 1,15 &(0,1)\\
 1,5,10 &(0,A,1-A),\quad A\in\{-1,0,1\}\\
 6,10 &(A,1-A),\quad A\in\{-1,0,1,2\}
\end{array}
\]
These are necessary conditions only.

Indeed $X$ is stable and its linear action is
faithful by the preceding argument. An element
of order five has no nonzero fixed vector in
$J_0$, since a fixed vector would leave a
three-dimensional quotient with trivial action
of that element, making its square the identity
in characteristic two. Hence it has exactly one
affine fixed point. Every orbit of size prime to
five must contain such a point. No proper orbit
has size two, three or four by simplicity and
the orders of the permutation groups.

Thus the
unique size prime to five is one or six by
divisibility by sixty. In the latter case a
five-point orbit is impossible since its affine
sum (the sum relative to any origin, translated
back) would be fixed by the whole group. In the
former case three five-point orbits would give
an element of order three at least seven fixed
points, since a permutation of order three on
five letters fixes two. Its fixed space through
the fixed origin has dimension at most two:
a fixed hyperplane would again force its square
to be the identity. This gives the listed sizes.

For the coefficient assertion choose a normalized
lift $\gamma_0$ of $x_0$. Each point of $X$ has a
normalized lift by multiplying $\gamma_0$ by
products of quadratic ratios. Two choices differ
by an element of $D[2]$, trivial on $a=b^2$.
Thus normalized coefficients are constant along
orbits without any phase. In the finite group
$K$ generated by all support ratios consider
$W=U/\Phi(\gamma_0)$, so $W^2=1$. Its Fourier
values are signs. At each $j\in J_0$ the coefficient
of $W$ is the normalized coefficient at $x_0j$
times $\ell(\gamma_{x_0j}/\gamma_0)$, a sign.
These signs form a character of $J_0$ since
$\ell$ kills $D[2]$. Fourier inversion on $K$
makes the coefficients on $J_0$ rational, as
every character takes real signs there.

Hence
each orbit total is an integer by the orbit
denominator argument. Moreover the Fourier
transform of the normalized coefficients relative
to $x_0$ has absolute value at most one. Indeed
the sign character merely permutes frequencies,
and restriction of coefficients to $J_0$ averages
the Fourier values over extensions of a character
to $K$, by orthogonality.

The totals sum to one by
\eqref{eq:quinttetrootfiber}. For the last two
rows Parseval gives $A^2/n+(1-A)^2/10\le1$
with $n=5,6$ respectively, allowing only
$-1,0,1,2$. For $n=5$ take the fixed point as
origin. The five vectors in the smaller nontrivial
orbit span the space, since their span admits a
nontrivial action and dimension below four is
impossible. Their sum is zero, being fixed, so
this is their only independent relation. There
is a character negative on four and positive on
the fifth. Its sums on the two nontrivial orbits
are $-3$ and $2$ since its sum on the space is
zero. At $A=2$ this gives $-6/5-2/10=-7/5$,
contradicting the Fourier bound. This proves
the table.

\emph{An involution bound in rank four.}
In fact in rank four the averaged condition implies
induction if the Sylow two-subgroup of $K$ is
$J_0$ and $G$ acts trivially on the odd part of
$K$. The latter holds, for example, for cyclic
odd part by perfection. Also, independently of
these extra hypotheses, every reduced denominator
of an orbit total divided by its orbit size in
the table must divide $|K|$, by Fourier inversion
of $W$. Thus the first row requires $15\mid m$,
and the second requires $5\mid m$.

To prove the bound, fix an involution $h$ and put
$M=P^{\langle h\rangle}$. For each supported $x$
form the character
\[
        \theta_x=(\gamma_x|_{C_M})/\nu_M
\]
using the inclusion of id\`ele classes into those
of $P$ (equivalently, composition with the natural
map). This character has finite order. Indeed the
ratio $\gamma_x/\gamma_0$ has finite order since
its image belongs to $K$ and $D$ is finite, while
the restriction of $\gamma_0^2=\nu_P$ is $\nu_M^2$.
Its norm pullback satisfies
\[
       (\theta_x)_P=\gamma_x\gamma_x^h/\nu_P
\]
by the norm formula. Choose $b^2=a$. On primes
of $M$ of degree one over $F$ with Frobenius
$(h,b)$ in $PE_1/M$, the projected comparison
at $k=f=2$ gives
\[
                  \sum_x c_x\theta_x(\varpi)=1 .
\]
Indeed these primes are inert in $P$, so the
uniformizer remains a uniformizer upstairs,
where the auxiliary Frobenius is $a$. The
averaged trace is $S(w)$ since the primes above
$v$ are conjugate and each occurs twice in the
group sum. The comparison divides this value by
$r_v=\nu(\varpi_v)$.

Average conditionally on $(h,b)$. This is a
nonempty class since $P$ and $E_1$ are disjoint.
By reciprocity and Chebotarev in the compositum
over $M$ of $PE_1$ and the fields of the finite
characters $\theta_x$, a term averages to zero
unless $\theta_x$ factors through
$\langle h\rangle\times H$. Indeed the higher
relative degrees omitted have bounded prime sum
at one, and the average over the kernel of
restriction is zero for a nontrivial character.
In the surviving case write
$\theta_x=\epsilon_x\otimes d_x$ on this product.
Then $\gamma_x\gamma_x^h/\nu_P$ is the pullback
of $d_x$. Averaging also over $bH[2]$ gives
\begin{equation}\label{eq:quinttetinvolutionfiber}
 1=\sum_{\substack{x:\ \theta_x\ {\rm factors}\\
                         d_x\in\widehat H^2}}
             c_x\epsilon_x(h)d_x(b).
\end{equation}
Changing $\gamma_x$ by a pullback from $d\in
\widehat H$ changes $d_x$ by $d^2$, compensated
by the factor $d(a)^{-1}$ on $c_x$. In particular
all phases in this formula have modulus one.

Every survivor satisfies $x(hx)=x_0^2$ in
$\Lambda$. Write $x=x_0jt$ with $j\in J_0$ and
$t$ of odd order in $K$. Since $(hx_0)/x_0$
lies in $J_0$, the odd component gives $t^2=1$
under the trivial-action hypothesis. Thus $x$
belongs to $X$ and is fixed by $h$. In the
absence of a supported singleton the sum of
absolute coefficients on these fixed points is
strictly less than one, as follows.

An orbit of size $n$ with stabilizer $B$ has
$n\,\#\{s\in B:\operatorname{ord}(s)=2\}/15$
fixed points of $h$, by counting incidences
with the fifteen conjugate involutions. For
$n=15,5,10,6$ the respective counts are
$3,1,2,2$. Indeed a subgroup of order four is
Klein four, the action on five points identifies
$G$ with the alternating group there by simplicity
and perfection, and groups of orders six and ten
inside $G$ have normal Sylow subgroups of orders
three and five with all elements outside them
involutions (there are no elements of order six
or ten). The three rows therefore give respectively
\[
 \frac3{15},\qquad
 \frac{|A|}{5}+\frac{2|1-A|}{10}\le\frac35,
 \qquad
 \frac{2|A|}{6}+\frac{2|1-A|}{10}\le\frac{13}{15}.
\]
This contradicts \eqref{eq:quinttetinvolutionfiber}
and proves the assertion. Extra two-primary
ratios or nontrivial action on the odd part can
allow contributions outside $X$, for which these
fixed point counts alone do not suffice.

\emph{Exchanged pairs and cancellation on the odd part.}
Retain rank four and $K=J_0\times O$ with $O$
of odd order, now allowing any action on $O$.
If induction fails, the support outside $X$
must contain at least two $G$-orbits. In fact
one of them must have size $12,20,30$ or $60$,
and at most four of its indices can contribute
to \eqref{eq:quinttetinvolutionfiber} for a
given $h$.

Write each index as $yt$ with $y\in X$, $t\in O$.
The action respects both coordinates. The necessary
condition $x(hx)=x_0^2$ says $hy=y$ and $ht=t^{-1}$.
For $t\ne1$ the two indices $yt,yt^{-1}$ are
distinct. We first count the possible exchanges.
For either the pair of indices or the pair
$\{t,t^{-1}\}$, the point stabilizer $B$ has
index two in the set stabilizer if an exchange
occurs.

Thus $|B|$ divides $30$. Orders $30,15,10,6$
are impossible for $B$: the first by simplicity,
the next two by the indices two and three of the
set stabilizer, and the last because an index-five
subgroup is alternating on four letters and has
no quotient of order two (it is generated by
three-cycles). Thus $|B|=1,2,3$ or $5$. For the
pair of indices this gives the asserted orbit
sizes $n=60/|B|$. For each index at most $|B|$
involutions exchange it with its prescribed
partner. Since the partner map is equivariant,
counting incidences gives at most $n|B|/15=4$
indices per involution.

The coefficients satisfy a further constraint.
Choose the normalized lifts $\gamma_y$ on $X$
and for each $t$ choose a finite odd-order lift
$\tau_t$ in $\Gamma$, with $\tau_1=1$. Such a lift
exists by discarding the two-primary part of any
lift, which has finite order since $D$ is finite.
Write $c_{y,t}$ for the grouped coefficient relative
to $\gamma_y\tau_t$, zero for missing terms. Then
\begin{equation}\label{eq:quinttetoddcancel}
                  \sum_{y\in X} c_{y,t}=0
                  \qquad(t\ne1).
\end{equation}
Indeed evaluate $W$ on the characters of $K$
whose restriction to $J_0$ is the sign character
$j\mapsto\ell(\gamma_{x_0j}/\gamma_0)$.
As the remaining character $\eta$ of $O$ varies,
the resulting signs are
\[
       \sum_{t\in O}\eta(t)\ell(\tau_t)
                        \sum_{y\in X}c_{y,t}.
\]
Their mean is one by \eqref{eq:quinttetrootfiber},
so all equal one. Fourier inversion gives
\eqref{eq:quinttetoddcancel}.

Suppose there is only one outside orbit. It must
contribute by the strict bounds on $X$. Fix a
contributing index $yt$. Its fiber at $t$ is a
single orbit under the stabilizer of $t$, of
order $1,2,3$ or $5$ by the pair argument.
Transport by a stabilizer element $g$ multiplies
the coefficient by $(\tau_t^g/\tau_t)(a)$,
since the quadratic ambiguity in transporting
$\gamma_y$ is trivial on $a$. This multiplier
is a character of the stabilizer of odd order,
because the ratios belong to $D$ and have odd
order. By \eqref{eq:quinttetoddcancel} it must
be nontrivial. Thus the stabilizer has prime
order three or five and the fiber has more than
one point. The index stabilizer is trivial,
giving $n=60$.

Finally each surviving term in
\eqref{eq:quinttetinvolutionfiber} is real.
Indeed choose a lift with $\gamma_x\gamma_x^h
=\nu_P$ by dividing by the pullback of a square
root of $d_x$. The coefficient at $hx$ relative
to $\gamma_x^h$ equals that at $x$ by invariance.
It also equals its complex conjugate: on the
coset $a$ one has $S=\nu_P\overline S$ since
$S^2=\nu_P$ there and all characters are unitary.
Grouping this equality gives the assertion
because $\gamma_x^h=\nu_P/\gamma_x$. With this
lift the remaining multiplier is just a sign.
Thus the contribution on $X$ is rational and
the outside contribution is a nonzero integral
multiple of the common absolute coefficient $u$
of the outside orbit. Hence $u$ is rational.
But if $C$ is the sum of squared coefficients
on $X$, Parseval gives $(60u)^2=60(1-C)$.
In the order of the table, with $A$ increasing,
these values are
\[
                56;\qquad 24,54,48;\qquad
                         26,54,50,14.
\]
None is a square. This contradiction proves
the claimed two-orbit requirement.

\emph{Odd projections and the necessity of five-torsion.}
Continue to assume rank four and $K=J_0\times O$.
We prove that failure requires $5\mid |O|$ and
at least two distinct $G$-orbits of nonidentity
odd coordinates, regardless of the number of
outside orbits.

For a character $\lambda$ of $J_0$ set
\[
 B_\lambda(t)=\ell(\tau_t)
       \sum_{y\in X}\lambda(y/x_0)c_{y,t}.
\]
As above $\sum_t B_\lambda(t)\eta(t)$ is a sign
for every character $\eta$ of $O$ (absorb the
fixed sign character into the quadratic frequency).
Work in a common cyclotomic integer ring with
odd integers inverted, denoted by $R$. In $R[O]$
the element
\[
 E_\lambda=\tfrac12\left([1]-\sum_t B_\lambda(t)[t]\right)
\]
is an idempotent: its evaluations are zero or
one and Fourier inversion divides only by $|O|$.
In particular $B_\lambda(t)\in2R$ for $t\ne1$.

Suppose first that $5\nmid |O|$. The denominator
restriction on $X$ leaves only the last row with
$A=1$, so the coefficients there are $1/6$ on
six points and zero elsewhere. The fifteen
nontrivial characters of $J_0$ form one orbit.
Indeed each order-three element has exactly one
fixed point in $X$: the six-point orbit has
stabilizer of order ten, and on the ten-point
orbit the order-six stabilizers each contain two
three-cycles, giving $10\cdot2/20=1$ fixed point.
An order-five element also has just one fixed
point. Thus for either order the linear part
minus the identity is invertible, also on the
dual. A nontrivial character stabilizer therefore
has order dividing four by Cauchy's theorem,
proving transitivity. In particular
$|B_\lambda(1)|$ is constant for nontrivial
$\lambda$, since changing affine origin introduces
only a sign. As $B_1(1)=1$, Parseval gives
\[
       1+15|B_\lambda(1)|^2=16/6,\qquad
       \sum_{t\ne1}|B_\lambda(t)|^2=8/9
                         \quad(\lambda\ne1).
\]
The second equality uses the sign evaluations
on the odd dual.

For $t\ne1$, $3B_\lambda(t)/2$ is an algebraic
integer. Indeed $60B_\lambda(t)$ is integral by
the orbit denominators and $|O|B_\lambda(t)$
by Fourier inversion. Their integer multipliers
have greatest common divisor dividing three.
Now $B_\lambda(t)\in2R$ removes the denominator
two by B\'ezout. For nontrivial $\lambda$ the
sum of squared absolute values of these algebraic
integers is two under every cyclotomic embedding,
since the displayed identity is preserved by
conjugation of coefficients. Each nonzero term
contributes at least one on average over embeddings
by its integral norm. Also $B_\lambda(t^{-1})=
\overline{B_\lambda(t)}$ by reality of the signs.
Hence exactly one inverse pair occurs for each
nontrivial $\lambda$, with magnitude $2/3$ at
either point.

This assignment of pairs is equivariant.
Indeed transporting a fiber multiplies all its
coefficients by the same phase from the odd
lift, since the normalized quadratic lifts
differ after transport only by $D[2]$. The affine
change of origin contributes a further common
sign. All supported nonidentity odd coordinates
occur in the pairs by inversion in $\lambda$
and \eqref{eq:quinttetoddcancel}. Thus the pairs
form one orbit whose size divides fifteen.
At least one pair is exchanged by an involution
by \eqref{eq:quinttetinvolutionfiber} and the
strict fixed point bound on $X$. Hence their
union is transitive, of size $60/p$ with point
stabilizer order $p=1,2,3$ or $5$ by the pair
argument. Since $30/p$ divides fifteen, $p=2$.
Each pair therefore occurs just once. Inverting
in $\lambda$ at any such $t$ gives
$|c_{y,t}|=(2/3)/16=1/24$ for every $y$.
This contradicts integrality of $60c_{y,t}$,
whose squared absolute value would be $25/4$.
Thus $5\mid |O|$.

Suppose now that all supported nonidentity odd
coordinates form a single orbit $Y$. They generate
$O$ and inversion preserves $Y$. Some $\lambda$
gives nonconstant evaluations of $E_\lambda$
by inversion in $\lambda$. Reduce modulo a
maximal ideal of $R$ above two. The evaluations
remain nonconstant since zero and one stay
distinct. Hence some coefficient at $t\in Y$
survives. Squaring the idempotent in characteristic
two shows $t^2\in Y$, as squaring is bijective
on $O$. The point stabilizer again has order
$p=1,2,3$ or $5$.

For $p>1$ its normalizer
modulo the stabilizer has order two: for $p=2$
the centralizer has order four by the involution
class size, and for $p=3,5$ there are ten and
six conjugate cyclic subgroups by counting cycles.
An element taking $t$ to $t^2$ normalizes this
stabilizer, and the nonidentity coset already
takes $t$ to $t^{-1}$. Thus $t^3=1$.
For $p=1$ the elements taking $t$ to $t^2$ and
$t^{-1}$ commute, since their two products
agree on $t$ and its stabilizer is trivial.
The second element is an involution, whose
centralizer is a Klein four group. The first
element therefore squares to the identity,
so $t^4=t$ in this case too. This forces $O$
to have exponent three, contradicting $5\mid|O|$.

\emph{Two distinct odd projections.}
These too are impossible, so failure requires
at least three outside orbits. Indeed the partner
map $yt\mapsto yt^{-1}$ preserves the support
by $S=\nu_P\overline S$ on the coset. One of
the two orbits contains a contributing index and
therefore its partner. Thus both orbits are
separately stable under the partner map. In
each odd projection the point stabilizer has
order $1,2,3$ or $5$ by the pair argument.
Each fiber is now transitive and sums to zero,
so the transport character is nontrivial and
each fiber has size three or five. Both outside
orbits have size sixty.

For either fiber choose $\lambda$ giving one
positive sign and all other signs negative, up
to simultaneous reversal. For three points the
two differences from one point are independent,
so this is possible. For five points the cyclic
stabilizer of order five fixes a unique affine
origin. Relative to it the five vectors span
the space, since the action has no fixed vector
and no invertible group in dimensions one to
three has order divisible by five. Their only
independent relation is their zero sum, allowing
four negative signs. Thus again $B_\lambda(t)$
is twice a coefficient up to a unit phase and
$u^2,v^2\in R$. Consequently $60(1-C)$ belongs
to $3600R$, leaving only $48$ in the list by
divisibility by sixteen. This is the second row
with $A=1$. The fixed indices in $X$ contribute
at most $1/5$ in absolute value, whereas the two
outside orbits together contribute at most
\[
          4(u+v)\le 4\sqrt{2(1-C)/60}
                      =4\sqrt{2/75}<4/5.
\]
This contradicts \eqref{eq:quinttetinvolutionfiber}.

\emph{Three distinct odd projections.}
Still assuming rank four and $K=J_0\times O$,
we show that if there are exactly three outside
orbits, at least two must have the same projection
to $O$. Suppose otherwise. Each fiber is transitive
and its transport character is nontrivial by
\eqref{eq:quinttetoddcancel}. For an orbit stable
under the partner map, the preceding argument
therefore gives size sixty and squared coefficient
magnitude in $R$.

First suppose the partner map exchanges two
orbits. Only the third contributes outside $X$.
Its contribution is bounded by
$4\sqrt{(1-C)/60}$. Comparing with the fixed
point bounds on $X$ leaves only the last row
with $A=-1,2$. Indeed for the first row, for
$A=0,1$ in the second and for $A=0,1$ in the
third, the deficit is at least $2/3>4/\sqrt{60}$.
For $A=-1$ in the second the deficit is at least
$2/5>4\sqrt{(2/5)/60}$.

The two exchanged orbits have the same size
$n$ and magnitude $v$ by conjugation. We claim
$n^2v^2\in R$ and, if $n=60$, even $v^2\in R$.
The first follows from the orbit denominator.
For the second, the stabilizer of an odd coordinate
admits a nontrivial odd-order character, so it is
cyclic of order three or five, or alternating on
four letters. Indeed indices two through four
are impossible, index five gives the point
stabilizer in the alternating action, and the
subgroups of orders six and ten are generated
by involutions by the Sylow argument above.
The remaining orders follow by divisibility
and perfection. If $n=60$ the stabilizer acts
freely on the fiber, so order twelve is impossible
since each orbit in $X$ has at most ten points
in the last row. The three- or five-point sign
isolation above now proves the claim.
Writing $u$ for the magnitude on the third orbit,
\[
              60(1-C)=3600u^2+120nv^2 .
\]
For $n=60$ this lies in $4R$, and the same holds
otherwise since $n$ is then $15$ or $30$ or a
divisor of one of these (the fiber size is a
multiple of the order of the transport character,
and for the alternating stabilizer it divides
twelve and is at most ten). More explicitly,
cyclic stabilizers give size sixty, while the
alternating stabilizer gives $5$ times three
or six. Neither $26$ nor $14$ belongs to $4R$,
a contradiction.

Now suppose all three outside orbits are stable.
As for two distinct projections, $60(1-C)\in
3600R$ leaves only $48$. If the three magnitudes
are $u_i$, the outside contribution is at most
\[
              4\sum_i u_i\le4\sqrt{3(4/5)/60}=4/5 .
\]
The deficit is at least $4/5$, forcing equality
and $u_i=1/15$ for all three.

At any fixed maximal ideal above two,
the union over $\lambda$ of supports of the
reduced $E_\lambda$ generates $O$. Indeed every
character trivial on the generated subgroup
preserves all reduced evaluations by translation,
hence also the original evaluations because zero
and one remain distinct. Fourier inversion then
places every $B_\lambda$ inside that subgroup,
and inversion in $\lambda$ places the entire odd
projection there. This proves the assertion by
generation. In the equality case every supported
odd coordinate $t\ne1$ itself survives for some
$\lambda$: sign isolation makes the corresponding
coefficient of $E_\lambda$ have squared modulus
$1/225$, a unit in $R$, so the coefficient is
a unit too. Consequently squaring permutes the
three projected orbits.

For a cycle of length $s\le3$ a group element
sends $t$ to $t^{2^s}$. The normalizer calculation
above gives $t^{2^s}=t^{\pm1}$. The order of $t$
is divisible by the stabilizer order $p=3$ or
$5$, since $\tau_t^{\operatorname{ord}(t)}$ lies
in $D$ and the transport has order $p$.
Thus for $s=1,2,3$ the possible orders are,
respectively, $3$, $3$ or $5$, and $7$ or $9$
with $7$ excluded by transport. In particular
each projected point has purely three-primary
or purely five-primary order. Both types must
occur: Fourier inversion of $W$ gives
$|K|^2/225$ an algebraic integer, so $15\mid|K|$.

For fixed $\lambda$, the sign evaluated on
$\eta$ is therefore a constant plus separate
functions of the three-primary and five-primary
components of $\eta$. They cannot both be
nonconstant: a nonzero difference in the first
variable forces the same ordered pair of distinct
signs for every value of the second. Choose
$\lambda$ isolating one sign in a three-primary
fiber. This frequency is nontrivial and its
three-primary function is nonconstant. Yet in
each five-primary fiber the five coefficients
are a nonzero scalar times the five distinct
fifth roots of unity by transport. Their signed
sum can vanish only for constant signs, since
$1+X+\cdots+X^4$ is irreducible over $\mathbf Q$
by Eisenstein after translation by one. The
five points affinely span $X$ by the unique
relation argument above, so their signs are
not constant. The five-primary function is also
nonconstant, the required contradiction.

\emph{The necessity of three-torsion.}
In fact, still in rank four with $K=J_0\times O$,
failure requires $15\mid |O|$. It remains to
exclude $3\nmid |O|$. Under this assumption
$5B_\lambda(t)/2$ is an algebraic integer for
$t\ne1$ by the same argument as for
$3B_\lambda(t)/2$ above, now using
$\gcd(60,|O|)\mid5$. The sum of squares of
the absolute values of these algebraic integers
is at most $25/4$ under every embedding, by
Parseval applied to the sign evaluations.
Thus for each $\lambda$ there are at most six
nonidentity points in the support of $B_\lambda$,
by averaging over embeddings.

Fix one maximal ideal above two. For each
$\lambda$ with nonconstant sign evaluations,
the reduced idempotent has a nonidentity point
$t$ in its support. All successive squares of
$t$ remain there. Their inverses are in the
\emph{original} support by reality of the signs,
which suffices even if reduction does not commute
with complex conjugation. Hence the orbit under
squaring modulo inversion has length at most
three. The order of $t$ divides $2^s\pm1$ for
some $1\le s\le3$, and is prime to six, so is
five or seven.

The powers and inverses exhaust
the nonidentity points of the cyclic subgroup
$\langle t\rangle$. A second such subgroup
would require at least eight nonidentity points.
Thus the reduced support generates just
$\langle t\rangle$, and the original support
is contained there too, by the translation
argument above applied to this single idempotent.
Order seven is impossible: $B_\lambda(1)$ would
be the mean of seven signs, of reduced denominator
seven by nonconstancy, whereas $60B_\lambda(1)$
is an algebraic integer. Consequently each
nonconstant frequency determines a unique
subgroup of order five, with all four nonidentity
points surviving reduction.

These subgroups depend equivariantly on $\lambda$
by the transport formula for the original support.
Each occurs for at least two frequencies. Indeed
if $t\ne1$ lay in the support for only one such
$\lambda$, Fourier inversion in the quadratic
variable would give
\[
 60\ell(\tau_t)c_{y,t}
       =\lambda(y/x_0)\frac{3}{2}
                         \frac{5B_\lambda(t)}{2}.
\]
The left side is integral, whereas the last
factor on the right is a unit locally at the
chosen ideal since the idempotent coefficient
survives. Multiplying by two and reducing gives
a contradiction.

By the strict bound on $X$, some outside term
contributes to \eqref{eq:quinttetinvolutionfiber}.
Its odd coordinate $t$ is inverted by $h$ and
occurs at some frequency by inversion. The orbit
of its subgroup has size at most seven since only
fifteen nontrivial frequencies are available and
each subgroup needs at least two. Its size also
divides the size of an orbit of those frequencies.
Each nontrivial frequency orbit has size divisible
by five since an element of order five acts
without nonzero fixed vectors on the dual.
As the sizes sum to fifteen, they are $5,10$
or $15$. Excluding indices two through four in
$G$, the subgroup orbit thus has size one or
five. Its stabilizer is $A_5$ or $A_4$, both
generated by three-cycles. Such a group acts
trivially on a cyclic group of order five since
its automorphism group has order four. This
contradicts $ht=t^{-1}$ and proves the assertion.

\emph{Pure prime powers and mixed orders.}
We can exclude two odd projections regardless
of the number of outside orbits. In fact, in
the same rank-four situation, for every prime
$p$ dividing the reduced denominator of
$B_\lambda(1)$ there must be a nonidentity
$p$-power order point in the support of
$B_\lambda$. To see this, write $O=O_p\times O'$
with $O_p$ its Sylow $p$-subgroup. Average the
sign evaluations over the characters of $O'$
with the character of $O_p$ fixed. This gives
\[
 \sum_{t\in O_p}B_\lambda(t)\eta(t)
       \ \in\ \frac1{|O'|}\mathbf Z .
\]
If the required point were absent the left
side would be $B_\lambda(1)$, a contradiction.
In particular each nonconstant sign function
requires a prime-power point: its mean is a
rational number strictly between $-1$ and $1$
and is nonzero since $|O|$ is odd.

Conversely, it is impossible for all nonidentity
odd coordinates to have prime-power order.
Otherwise for each $\lambda$ the sign function
would be a constant plus separate functions on
the primary factors. As in the three-projection
argument, at most one could be nonconstant.
Thus whenever the sign function is nonconstant
its support away from the identity is confined
to the primary factor singled out by its mean
denominator. In each row of the rank-four table
this prime would have to be the same for all
such $\lambda$.

Indeed, in the first row the
absolute mean is $1/15$ for every nontrivial
frequency, already requiring two primes. In
the second row the coefficients at $t=1$ have
denominators dividing ten, so the odd mean
denominator can only involve five. In the last
row the nontrivial frequencies are transitive
by the order-three and order-five fixed point
calculation above, independent of $A$. Hence
the means there agree up to sign. The trivial
frequency always gives constant sign one by
\eqref{eq:quinttetoddcancel}. Fourier inversion
in $\lambda$ would therefore place all supported
odd coordinates in a single primary factor,
contrary to generation and $15\mid|O|$.

Suppose there are just two nonidentity odd
orbits. Some odd coordinate is inverted by an
involution by the strict bound on $X$ and
\eqref{eq:quinttetinvolutionfiber}. Thus one
orbit is inversion stable and so is the other,
since inversion permutes them. By generation
from the reduced supports there is a surviving
$t$ of order divisible by five. Its successive
squares survive, and $t^2$ is not conjugate
to $t$ by the single-orbit normalizer argument
(including the trivial stabilizer case), which
would give $t^3=1$. Hence the two orbits are
those of $t$ and $t^2$. All their points have
the same order, contradicting the necessity
of both prime-power and mixed orders. Thus at
least three distinct nonidentity odd projections
are necessary. Since three outside orbits with
distinct projections were already excluded,
at least four outside orbits are necessary.

\emph{Counting generators of mixed order.}
In fact at least five outside orbits are necessary
under the same hypotheses. The reason is that
the full support is stable under all powers prime
to the exponent of $O$. Indeed, for $\eta\in
\widehat O$ put $s_\lambda(\eta)=\sum_t
B_\lambda(t)\eta(t)$. Then
\[
 B_\lambda(t)=\frac1{|O|}\sum_\eta
                 s_\lambda(\eta)\eta(t)^{-1},
 \qquad
 \sigma_r B_\lambda(t)=B_\lambda(t^r),
\]
where $\sigma_r$ raises roots of unity of order
dividing the exponent to their $r$th powers.
Here $s_\lambda(\eta)=\pm1$ is rational.
Inverting in $\lambda$ gives the same conjugacy
for $\ell(\tau_t)c_{y,t}$ with $y$ fixed, since
the quadratic characters take rational values.
Thus for every supported $yt$ all $yt'$ with
$t'$ generating $\langle t\rangle$ occur. Indeed
any unit modulo the order of $t$ lifts to a unit
modulo the exponent by avoiding the remaining
prime divisors via the Chinese remainder theorem.

Fix a mixed order $n$ occurring in this way,
let $B$ be the stabilizer of $t$, and let $N$
stabilize $\langle t\rangle$ as a subgroup.
The quotient $N/B$ embeds in the unit group
modulo $n$. Write $d=|N/B|$. Among the generators
of this cyclic group the number of distinct
$G$-orbits represented is exactly $\varphi(n)/d$:
any element carrying one generator to another
lies in $N$, and the quotient acts freely.
Every such orbit requires at least two outside
orbits above it unless $B$ admits a nontrivial
odd-order character. Indeed if the fiber is a
single $B$-orbit, the zero sum
\eqref{eq:quinttetoddcancel} forces nontrivial
transport, as before. The stabilizer is the same
for every generator.

We have $d\le5$. A proper subgroup of
$A_5$ has order $1,2,3,4,5,6,10$ or $12$ by
the index bounds above. The groups of orders
six and ten have abelian quotients of order at
most two: conjugation by an outside involution
inverts the normal odd cyclic subgroup, as
otherwise there would be elements of order six
or ten. In $A_4$ the commutator subgroup is
the Klein four group, since the quotient is
cyclic and the three nonidentity double
transpositions are conjugate. Finally $A_5$
itself is perfect. In particular if $d=4$ or
$5$ then $B$ is trivial. If $d=3$ it is trivial
or Klein four. Thus whenever $d\ge3$ each
projected orbit requires at least two outside
orbits.

Since $n$ has at least two distinct odd prime
divisors, $\varphi(n)\ge8$ and $4\mid\varphi(n)$.
For $d\le2$ we obtain at least four outside
orbits directly. For $d\ge3$ there are at least
two projected orbits and the same lower bound
follows by the fiber argument. A pure prime
power must also occur, giving the fifth orbit.
In particular three odd projections would require
exactly two mixed projections. Then
$\varphi(n)=2d$ forces $d=4$ and $\varphi(n)=8$,
hence $n=15$ by the prime factor formula. The
mixed projections are regular since $B$ is
trivial. This also proves directly the exclusion
of four outside orbits without any restriction
on the number of odd projections.

\emph{An integral norm bound on the number of mixed orbits.}
In fact every mixed cyclic subgroup occurring
in the support, together with its conjugates,
requires at least eight outside orbits. In
particular failure in rank four with $K=J_0
\times O$ requires at least nine outside orbits,
counting also a pure prime power.

First, among all supported indices there are at
most $225$ whose coefficients belong to $R$.
Indeed write $c$ for a coefficient of $W$, which
differs from the corresponding grouped coefficient
only by a root of unity. The orbit denominator
gives integrality of $60c$. If $c\in R$, some
odd integer times $c$ is integral, so $15c$ is
an algebraic integer by B\'ezout. For $c\ne0$
the arithmetic-geometric mean inequality applied
to the squared absolute values of the conjugates
of $15c$ now gives
\[
      \frac1{[L:\mathbf Q]}\sum_{\sigma:L\hookrightarrow
        \mathbf C}|\sigma(c)|^2\ge\frac1{225}
\]
in a common cyclotomic field $L$. The sum over
all coefficients of the left side is one by
Parseval for the sign evaluations of $W$ under
each embedding. In particular four size-sixty
orbits with all coefficients in $R$ are impossible.

For a supported $t\ne1$, suppose a character
of $J_0$ has one sign on a specified point of
the fiber in $X$ and the opposite sign everywhere
else in that fiber, using $x_0$ as origin.
Then \eqref{eq:quinttetoddcancel} makes
$B_\lambda(t)$ twice the corresponding coefficient
up to a root of unity. Since $B_\lambda(t)\in2R$,
that coefficient belongs to $R$. This applies
to every point of a fiber of size two or three,
and also to every point of a five-element orbit
of a cyclic group of order five when that orbit
is the whole fiber, by the affine independence
proved above.

Return to the mixed cyclic subgroup with notation
$B,N,d,n$ as before. Write $k=\varphi(n)/d$.
Let $r$ be the number of $B$-orbits in the
fiber over $t$. This number is identical for
each generator by the Galois calculation, which
preserves the set of supported $y$ individually.
Since two points in the same fiber are conjugate
precisely when they are $B$-conjugate, the number
of outside orbits over all generators of all
conjugates of the subgroup is exactly $kr$.

Suppose $kr<8$. For $d=1$ already $k\ge8$.
For $d=3$ or $5$, $k$ is divisible by four
and $r\ge2$. There remain two cases.
\begin{itemize}
\item If $d=2$, then $k=4$ or $6$ and $r=1$.
The subgroup $B$ has index two in $N$ and
admits a nontrivial odd-order transport character.
By the subgroup count for exchanged pairs its
order is three or five. The fiber is transitive
and cannot be a singleton by cancellation, so
its size is $|B|$. Each outside orbit has size
sixty and all its coefficients belong to $R$
by the sign criterion.
\item If $d=4$, then $B$ is trivial, $k\ge2$
and $r\ge2$. Thus $r$ is two or three and is
the size of the fiber. Again all outside orbits
in question have size sixty and their coefficients
belong to $R$.
\end{itemize}
In both cases $kr\ge4$, contradicting the
integral norm bound. This proves the assertion.

\emph{Plane sums and the nine-orbit case.}
Fix $t\ne1$ and write $a_y=60\ell(\tau_t)c_{y,t}$
on the sixteen points of $X$. The reduction of
this function in $R/2R$ is affine linear over
$\mathbf F_2$. Indeed all its character sums
are $60B_\lambda(t)\in 8R$. Each affine plane
is cut out by two independent sign conditions,
so its indicator is a signed sum of four
characters divided by four. Its $a_y$-sum is
therefore in $2R$. Taking the four points
$0,u,v,u+v$ relative to any origin gives
additivity after subtracting the constant term
for independent $u,v$, and for dependent pairs
this holds automatically in characteristic two.
This argument uses the entire quotient $R/2R$
and does not require it to be a field.

In particular, if the fiber has fewer than
eight points or its complement affinely spans
$X$, then $30\ell(\tau_t)c_{y,t}\in R$ throughout
the fiber. Indeed the zero set of a nonzero
affine function is empty or a proper affine
subspace, of size at most eight.

Suppose now that there are nine outside orbits.
Exactly eight lie over a single conjugacy class
of mixed cyclic subgroups and one over a pure
prime power. For the latter, some nonconstant
sign has a mean denominator divisible by three
or five, since it is odd, larger than one and
divides sixty. The sole pure projection must
therefore have prime base three or five. All
generators are conjugate, so the full unit group
of this prime power is an abelian quotient of
a subgroup of $A_5$. For powers of five this
is impossible since even modulo five the quotient
would be cyclic of order four, whereas the only
possible quotient of order four above is Klein
four.

For powers of three beyond three the unit
group has order at least six. Thus the pure
points have order three. No mean denominator
contains five, and Fourier inversion in $J_0$
divides only by sixteen. Hence no coefficient
on $X$ has denominator divisible by five. The
table leaves just the last row with $A=1$,
so $60(1-C)=50$. The pure orbit has size sixty
with coefficients in $R$: the point stabilizer
has index two in the set stabilizer of the inverse
pair and the fiber is transitive, so the same
sign isolation as for $d=2$, $r=1$ applies.

The mixed order $n$ is divisible by five since
the supported odd coordinates generate $O$.
Consequently $8\mid\varphi(n)$ by the prime
factor formula. With $kr=8$ and $kd=\varphi(n)$,
an odd $d$ forces $k=8$ and $r=1$, hence $d=1$
since $d\ge3$ would require $r\ge2$.
We compare orbit contributions to $60(1-C)$.
An orbit of size $q$ with coefficient magnitude
$u$ contributes $60qu^2$. This lies in $4R$
if $q=60,20$ or $12$ and $30u$ is integral
at two in the sense that $900u^2\in R$.
For $q=15$ the orbit denominator already gives
the assertion. For $q=30$ it suffices either
that $u^2\in R$ or that two such orbits of equal
magnitude be counted together, since $900u^2\in R$
by the orbit denominator. In particular the
pure contribution belongs to $4R$.

\begin{itemize}
\item For $d=4$ the point stabilizer is trivial
and $r\le4$. The plane bound applies and all
orbit sizes are sixty.
\item For $d=2$ we have $r=1$ or $2$. The
transitive case was handled by sign isolation.
Otherwise $|B|=1,2,3$ or $5$ by the index-two
subgroup count. For order one or two the fiber
has at most four points. Any size-thirty orbit
requires a fixed point of $B$ of order two,
so the fiber then has at most three points and
sign isolation applies. For order three the
fiber has at most six points and orbit sizes
are twenty or sixty. For order five the orbit
sizes are twelve or sixty. The only fiber size
above seven is ten, consisting of two five-point
orbits. Its complement contains another five-point
orbit, since the action has one fixed point and
three orbits of length five. This orbit affinely
spans $X$, so the plane bound still applies.
\item For $d=1$ the transitive fiber has nontrivial
odd transport. Thus $B$ is cyclic of order three
or five, or alternating on four letters. The
cyclic cases give size sixty and sign isolation.
For the alternating group the fiber size divides
twelve, is divisible by three by transport, and
is at most ten by the last row of the table.
The orbit size is therefore fifteen or thirty.
Inversion pairs distinct projected orbits since
$d=1$, and the paired coefficients have equal
magnitudes by conjugation.
\end{itemize}
Thus all contributions together lie in $4R$,
contrary to $50\notin4R$. Failure requires at
least ten outside orbits.

\emph{Two pure orbits and the ten-orbit case.}
Suppose exactly ten outside orbits occur.
There is just one conjugacy class of mixed cyclic
subgroups, since each requires at least eight
orbits. If there were only one pure orbit it
would have order-three coordinates as before,
so the mixed order would be divisible by five.
Then $8\mid\varphi(n)$ makes $k=\varphi(n)/d$
even since $d\le5$, excluding $kr=9$.
Thus there are eight mixed and two pure orbits.

The same generator count $kr$ applies to any
pure cyclic subgroup with its conjugates, using
its own $n,d,k,r$. A single orbit of this kind
requires order three: the unit group of a higher
odd prime power or larger prime cannot occur as
a full multiplier group, by the subgroup bounds
and the exclusion of a cyclic quotient of order
four. For two orbits together $k=1$ again gives
order three. If $k=2$ and $r=1$, nontrivial
transport forces $d\le2$ and $\varphi(n)=2d$
leaves only three or five. Consequently both
pure orbits have the same coordinate order,
three or five.

For order three the argument on mean denominators
again gives $60(1-C)=50$, and the mixed order
is divisible by five. All eight mixed orbits
together contribute an element of $4R$ by the
nine-orbit calculation. The pure orbits together
do so too. If each comes from a separate cyclic
subgroup up to conjugacy, each is the single
pure orbit considered there. Otherwise $d=2$
with two stabilizer orbits in one fiber, or
$d=1$ with transitive fibers paired by inversion.
The corresponding cases of the same calculation
apply verbatim: they used only the stabilizer
orders, the number of fiber orbits and the
last row of the table. This contradicts
$50\notin4R$.

For order five the pure projections have $d=2$
and $r=1$. The point stabilizer has order three
or five, and its transport character has order
dividing five since $\tau_t^5\in D$. It must
therefore have order five. Both outside orbits
have size sixty with coefficients in $R$ by
sign isolation. Each contributes at least $16$ in
$60(1-C)$ averaged over embeddings, since
$60\cdot60/225=16$. The mixed order must also
be divisible by five. Indeed every nontrivial
quadratic frequency is nonconstant on the pure
part in the sense that its Fourier sum over
the odd dual has nonzero coefficients there,
by the fifth-root calculation above. Some such
frequency also has a mixed coefficient by
inversion and \eqref{eq:quinttetoddcancel}.
If the mixed order were prime to five the two
parts would be separate nonconstant summands
on complementary factors, impossible for signs.

No mean denominator contains three since there
is no pure three-primary point. Thus the table
leaves the second row or the last with $A=0$,
by inversion on $J_0$. The second row with
$A=-1$ has $60(1-C)=24$, already too small.
In all remaining cases the fixed points on $X$
contribute at most $1/5$ in absolute value.
If the mixed multiplier order is one, no mixed
coordinate is conjugate to its inverse. The two
pure orbits contribute at most
$4\sqrt{2/60}<4/5$ by Cauchy--Schwarz and
Parseval, contrary to
\eqref{eq:quinttetinvolutionfiber}.

The remaining mixed multiplier orders are two
and four as in the nine-orbit case. Each mixed
orbit now contributes at least four on average in
$60(1-C)$. Indeed for size $q=60,20,12$ the
plane estimate makes $30c$ integral at two,
and $qc$ is integral globally. Hence
$\gcd(30,q)c$ is an algebraic integer: combine
$q$ and an odd multiple of $30$ and use also
integrality of $60c$ (for $q=20,12$ the odd
part of $q$ already divides $30$).
The averaged contribution is therefore at least
$60q/\gcd(30,q)^2$, respectively $4,12,20$.
For size thirty sign isolation gives integral
$15c$ and contribute at least eight. Thus the total
contribution is at least $8\cdot4+2\cdot16=64$, exceeding
sixty. This proves that at least eleven outside
orbits are necessary.

\emph{Projection to the five-primary subgroup.}
Suppose the pure coordinates of order five form
two outside orbits over a single conjugacy class
of cyclic subgroups, as above. Every such coordinate
must be the five-primary component of some mixed
coordinate. Indeed, fix a nontrivial $\lambda$.
At all twenty-four pure points $t$ of order five
we have $B_\lambda(t)\ne0$ by the fifth-root
calculation. Write $O=O_5\times O'$ with $O_5$
the Sylow five-subgroup.

If $t$ is missing from
the mixed projection, the Fourier coefficient
at $t$ of the sign function on $\widehat O_5$
obtained by fixing the character of $O'$ is
precisely $B_\lambda(t)$: the other terms above
$t$ are absent. Thus $|O_5|B_\lambda(t)/2$ is
integral by inversion of the zero-one function.
Since $60B_\lambda(t)$ is integral too,
$5B_\lambda(t)/2$ is integral by B\'ezout.
If one such point is missing, all are missing
by conjugation and powering by units, which
commute with projection. Their total contribution
to Parseval averaged over embeddings is then
at least $24\cdot4/25>1$, impossible.

\emph{Eleven outside orbits.}
Again only one conjugacy class of mixed cyclic
subgroups occurs. With one or two pure orbits,
the mixed order is divisible by five, either by
generation or by the preceding projection result.
Thus $k$ is even, excluding nine mixed orbits.
For ten mixed orbits we have $k=2$ or $10$.
The latter would give $r=1$, hence $d\le2$,
contrary to $8\mid kd$. The former gives $d=4$
and $r=5$, so all mixed orbits have size sixty
and the plane estimate applies. The single pure
orbit then gives exactly the contradiction
$50\in4R$ from the nine-orbit case.

There remain three pure orbits. If these include
order five, there are two such orbits and one
of order three, by the generator count (the
order-five multiplier group is cyclic of order
at most two). The three pure orbits have size
sixty with coefficients in $R$ and together contribute
at least $48$. The mixed order is divisible by
five by projection. The mixed multiplier orders
two and four again contribute at least $32$ in total.
For multiplier order one the mixed stabilizer
is cyclic of order three or five or is $A_4$,
by transitivity and odd transport. The cyclic
cases alone contribute at least $8\cdot16$ by sign
isolation. The alternating case cannot project
to a pure order-five point: the stabilizer of
the component would contain $A_4$, whereas
each of the twenty-four points has stabilizer
of order five. This exhausts the possibilities.

Without order five, a pure subgroup accounting
for all three orbits either has $k=1$ and order
three, or has $k=3$, $r=1$ and $d\le2$. In the
latter case $\varphi(n)=6$ for its order $n$,
so $n=7$ or $9$. Transport has order dividing
$n$, excluding seven since $d=2$ forces the
nontrivial odd transport to have order three
or five. If the three orbits come from several
classes, all have order-three coordinates by the
one- and two-orbit counts. In particular all
pure points are three-primary. Thus the mixed
order is divisible by five and the mixed
contribution belongs to $4R$, while the required
total is $50$. For order nine the pure fibers
are transitive triples and sign isolation applies.
For order three with several classes the earlier
calculations already put each class contribution
in $4R$.

It remains to treat order three with $d=2$ and
three $B$-orbits in a fiber. Here $|B|$ is one,
two, three or five. For trivial $B$ use sign
isolation. For order two the fiber has at most
six points, so write $b_y=30\ell(\tau_t)c_{y,t}
\in R$ by the plane bound. The two-point $B$-orbits
have equal coefficients within each pair because
transport has odd order. They give size-sixty
orbits and hence contributions in $4R$. Among
the three $B$-orbits at most two can be singletons
unless the whole fiber has size three, already
settled by isolation. By cancellation the sum
of the singleton $b_y$ lies in $2R$, so the sum
of their squared magnitudes lies in $2R$ too
(for two terms reduce the equality modulo $2R$
and conjugate). Their size-thirty contributions
are twice these squares, as required.

For order three a fiber of size at least eight
must consist of three triples, since there is
only one fixed point. Its complement contains
the fixed origin and two triples spanning
complementary planes, as each triple sums to zero
and consists of all nonzero vectors of its plane.
For order five transport is trivial since it
has order dividing three. Thus the affine
reduction of $a_y$ modulo $2R$ is invariant
under the order-five action. Its linear part
vanishes since the generator minus the identity
is invertible. The reduction is therefore zero
because the three orbits omit at least one
point. In both cases the plane argument gives
$30\ell(\tau_t)c_{y,t}\in R$, and the orbit
sizes are $60,20$ or $12$. This completes the
contradiction modulo four. At least twelve
outside orbits are necessary.

\emph{Restrictions at every odd prime.}
We can constrain $O$ independently of the number
of outside orbits. In fact $O$ has exponent
fifteen. For each $\lambda$, among the nonidentity
points with $B_\lambda(t)\ne0$ there are at most
three cyclic subgroups of order five and at most
five of order three, counting each subgroup once.

To prove this, fix any prime $p\mid |O|$, write
$O=O_p\times O'$ as before and fix a character
$\xi$ of $O'$. The sign function on $\widehat O_p$
obtained by fixing $\xi$ has Fourier coefficients
\[
       D_\xi(t)=\sum_{v\in O'} B_\lambda(tv)\xi(v)
                              \qquad(t\in O_p).
\]
Thus $60D_\xi(t)$ is integral. For $t\ne1$,
$|O_p|D_\xi(t)/2$ is integral by Fourier inversion
of the zero-one function. Putting $g=\gcd(60,|O_p|)$,
B\'ezout gives integrality of $gD_\xi(t)/2$
since $|O_p|$ is odd. Parseval and averaging
over embeddings as above give at most
$\lfloor g^2/4\rfloor$ nonidentity points of
support. For $p>5$ this is zero. For $p=3,5$
it is two and six respectively. Since the signs
are rational the support contains all generators
of each cyclic subgroup represented, so in
either case it is contained in a single subgroup
of order $p$: higher orders would require at
least $p(p-1)$ points and two distinct lines
at least $2(p-1)$. Here a line means a subgroup
of order $p$. Inversion in $\xi$ and $\lambda$
therefore shows that every supported odd point
has order dividing fifteen. These points generate
$O$ and $15\mid|O|$, proving the exponent assertion.

For a line $L\subset O_p$ use $L^*=L\setminus
\{1\}$. For each $\xi$ at most one vector
$(D_\xi(t))_{t\in L^*}$ is nonzero, and its
Euclidean norm is at most one. Averaging over
$\xi$ recovers the pure coefficients, so the
triangle inequality gives
\[
        \sum_{L\subset O_p,\ |L|=p}
             \left(\sum_{t\in L^*}|B_\lambda(t)|^2
             \right)^{1/2}\le1 .
\]
If the vector on $L^*$ is nonzero its entries
are all the conjugates of a nonzero element
of $\mathbf Q(\zeta_p)$, counted with multiplicity,
by the sign formula. Moreover $15B_\lambda(t)/2$
is integral for $t\ne1$ by the original inversion
and orbit denominators. The integral norm and
arithmetic-geometric mean inequality thus bound
each nonzero summand below by $2\sqrt{p-1}/15$.
This proves both line counts.

In particular no pure order-five fiber can be
transitive under the stabilizer of its odd point.
Otherwise transport has order five, forcing that
stabilizer to be cyclic of order five by the
subgroup list. The point orbit has size twelve,
meeting at least six lines. The whole fiber is
a five-point orbit, so the fifth-root calculation
makes all these lines occur for every nontrivial
$\lambda$, exceeding the bound of three.

There is a related restriction at order three.
A transitive pure order-three fiber requires
stabilizer $A_4$. Indeed the only other possibility
by transport is a cyclic group of order three.
In that case the point orbit has size twenty,
meeting at least ten lines, with each fiber
consisting of three points carrying a common
nonzero factor times the three cube roots of
unity. For each line, the coefficients at its
generators are nonzero for precisely twelve
quadratic frequencies: vanishing requires equal
signs on the triple, imposing two independent
linear conditions on $\lambda$. Thus there
would be at least $120$ incidences of lines with
nontrivial frequencies, exceeding $15\cdot5$.
In particular a single outside orbit over an
entire conjugacy class of pure cyclic subgroups
is impossible, since $A_4$ cannot have index
two in a subgroup of $A_5$.

The same line bounds hold even after including
the projections of \emph{all mixed terms} at
that frequency. For every line $L$ hit by the
$p$-primary projection of the support, choose
$v_L\in O'$ so that $B_\lambda(tv_L)\ne0$
for some $t\in L^*$. All $p-1$ such entries
are then nonzero by powering with units equal
to one modulo the other prime. Multiply the
vector on $L^*$ in the conditional calculation
by $\overline{\xi(v_L)}$ before averaging. The
multiplier can be chosen independently on each
line without changing the norm bound, giving
\[
        \sum_L\left(\sum_{t\in L^*}
                 |B_\lambda(tv_L)|^2\right)^{1/2}
                  \le1 .
\]
For each summand with $v_L\ne1$ replace $v_L$
successively by all generators of its cyclic
group and average the inequalities, choosing
these replacements independently. By the Chinese
remainder theorem the resulting entries as $t$
and the replacement vary run through the full
cyclotomic conjugates with multiplicity. The
root mean square within each vector dominates
the arithmetic mean of the absolute values.
After averaging over replacements the latter
is at least $2/15$ by the integral norm as
before. Thus the same lower bound
$2\sqrt{p-1}/15$ holds on average per projected
line, proving the claim.

\emph{Mixed fibers have at least four points.}
We retain the rank-four hypotheses. First, any
transitive mixed fiber must have point stabilizer
$B=A_4$ up to conjugacy. Indeed a cyclic stabilizer
of order three or five would give a three- or
five-point orbit with sign isolation. This contributes
at least four size-sixty orbits integral at two
since $d\le2$ and $\varphi(15)=8$, contradicting
the integral norm bound. The subgroup list and
nontrivial transport give the assertion.

Now let $t$ have order fifteen. If its fiber
has size $s=2$ or $3$, all coefficients over the
generators of all conjugates of $\langle t\rangle$
belong to $R$ by sign isolation. There are
$8s\cdot60/|N|$ such indices, so this number
is at most $225$. When $s=2$, $|N|\ge5$.
Orders five and ten are impossible since $N$
preserves the fiber by powering and an element
of order five has only one fixed point on $X$.
Order sixty would force $B=G$ and the table
has no invariant two-point subset.

For orders
six and twelve the subgroup $B$ contains an
element of order three, since the multiplier
group has order dividing eight. This element
fixes both points. Their index stabilizers
therefore have orders divisible by three and
are contained in $B$. If $q$ denotes the size
of one of the resulting index orbits, then
$q\in\{5,10,20\}$. Its coefficient $c$ satisfies
that both $qc$ and $15c$ are integral, hence
$5c$ is integral. The averaged scaled contribution
is at least $60q/25\ge12$. The eight or more
mixed orbits already exceed the available sixty.

For $s=3$ the count gives $|N|\ge7$. Again an
element of order five cannot preserve this set,
so $N=A_4$ and $B=N$ since the multiplier group
has order dividing eight. There is a three-point
orbit of $A_4$ on $X$: otherwise all three
points would be fixed, which the table excludes
(a fixed point must belong to an orbit of size
one or five, and in a five-point orbit $A_4$
fixes only one). Only the case $1,15$ is possible.
Indeed a point in the triple has stabilizer
containing a Klein four group, impossible in
the six- and ten-point orbits, and the five-point
orbit restricts to orbits of sizes one and four.

Use the fixed point of $X$ as origin. The dual
action is transitive on the fifteen nonzero
frequencies: the number of fixed vectors for
each group element is unchanged on dualizing,
so averaging gives the same number of orbits
as on $X$. Each nontrivial frequency has mean
$-1/15$, hence needs a pure five-primary point.
The five conjugate cyclic subgroups represented
by $t$ each occur at twelve frequencies, since
transport on a triple gives the three cube roots
up to a common factor.

Thus at each nontrivial
frequency exactly $5\cdot12/15=4$ of these
subgroups occur. Their order-five components
all lie on one line $L$: otherwise the five
conjugate subgroups would give five different
lines by primeness of five, exceeding the bound
of three at that frequency. The line $L$ is
therefore fixed by $G$, hence pointwise fixed
by perfection. No pure point on any such fixed
line can occur. Indeed the fiber contains no
fixed origin by the singleton exclusion, and
on the remaining fifteen points the coefficients
would be constant by transitivity and trivial
transport (the transport character of $G$ is
trivial), contradicting cancellation.

Fix a nonzero frequency $\lambda$. For each
order-five line $M$ let $P_M$ be the proportion
of characters $\xi$ of $O_3$ for which the
conditional sign has a nonzero Fourier coefficient
on $M^*$. Then $\sum_M P_M\le1$. Parseval in
$\xi$ gives
\[
 P_L\ \ge\ \sum_{u\in L^*}\sum_{v\in O_3}
                      |B_\lambda(uv)|^2
       \ \ge\ 4\cdot8\cdot4/225=128/225 .
\]
Indeed each of the four cyclic subgroups supplies
eight conjugates, with $15/2$ times each a
nonzero algebraic integer. Each line with pure
support requires $P_M\ge4/15$ by the vector
triangle inequality above. Since $L$ has no
pure support and $128/225+8/15>1$, exactly
one line has pure support at each nonzero
frequency.

This equivariant assignment has image an orbit
of size five or fifteen, by transitivity and the
absence of fixed lines in the image. For any
nonidentity point $u$ on an assigned line, the
set of frequencies with $B_\lambda(u)\ne0$
therefore has size one or three. In the latter
case the line stabilizer $A_4$ is transitive on
the three frequencies and fixes $u$ since it
has no quotient of order two or four. Its
transport character at $u$ is trivial since it
has order dividing five. Thus the three values
are equal, using the fixed origin. In either
case inversion at that origin gives
\[
      60\ell(\tau_u)c_{x_0,u}
            =\frac{15}{4}\sum_\lambda B_\lambda(u)
\]
where we take $x_0$ here to be the fixed origin
and choose its normalized lift accordingly.
The left side is integral. Since the number of
equal nonzero terms is odd and $15B_\lambda(u)/2$
is integral, $15B_\lambda(u)/4$ is integral.
The four conjugates now require $P_M\ge8/15$
on the assigned line, the same contradiction.
This rules out three-point mixed fibers.

\emph{Four points and a variance bound.}
Suppose a mixed fiber has exactly four points.
We show that it must be an affine plane and that
its conjugate cyclic subgroups project onto
fifteen distinct order-three lines and five
distinct order-five lines.

The group $N$ cannot contain an element of order
five since this would fix all four points.
For $|N|=6,12$ an element of order three belongs
to $B$ and fixes at least one of the four points.
The orbit of such a point in the full support
has size $q=5,10$ or $20$, since its stabilizer
has order divisible by three and lies in $N$.
By the plane estimate $30c\in R$ for every
coefficient in these fibers. Thus for $q=5,10,20$
the averaged scaled contribution is at least $12,6,12$
respectively by combining the orbit denominator
with $30c\in R$. For $|N|=12$ we have $d=1$
and $B=A_4$.

The four points cannot form one
orbit by odd transport and cancellation. As
$A_4$ has no subgroup of index two, there is
a fixed point of $B$, giving $q=5$ over each
of eight projections, impossible. For $|N|=6$
the point stabilizer has order three or six.
If $d=1$ there are eight projections and if
$d=2$ there are four with $B$ cyclic of order
three. In either case a fixed point of the
order-three subgroup contributes at least $48$ over
the projections. For $d=2$ the other three
points contribute at least four per projection
(their orbit sizes are twenty or sixty).
For $d=1$ any remaining orbit has size
$10,20,30$ or $60$, hence contributes at least two
per projection. This again exceeds sixty.

If $|N|=3$, then $d=1$ since $d$ divides
$\varphi(15)=8$. Thus $B=N$ fixes a point of
the four-point fiber, giving an index orbit of
size twenty over each of eight projections.
The same lower bound gives $8\cdot12>60$.

There are $1920/|N|$ indices in these fibers
and each contributes at least $60/900$ by integrality
of $30c$. Thus $|N|=4$ is the only possibility,
and the contribution is at least $32$. The four points
are an affine plane, since otherwise sign
isolation applies at each of the $480$ indices.
On the plane the coefficients sum to zero.
Each nonzero Fourier coefficient on the plane
gives four nonzero $B_\lambda(t)$ by extending
its frequency to the full space. Each of these
has mean square over embeddings at least $4/225$.
As there are $120$ odd coordinates here, Parseval
in $\lambda$ gives a scaled contribution of at least
$60\cdot120\cdot4\cdot(4/225)/16=32$ per
nonzero plane frequency, with the same number
of frequencies throughout by conjugation and
powering. Thus there is exactly one. In particular
the coefficients on each plane are proportional
to a single character.

The fifteen cyclic subgroups give sixty incidences
with the fifteen nontrivial frequencies. Their
order-five lines cannot all be distinct, by the
bound of three per frequency. The stabilizer
of each component line contains $N$, a Klein
four group, and the two stabilizers intersect
in $N$. The only strictly larger possibilities
are $G$ and the unique $A_4$ containing $N$
(the double transpositions in $N$ have a common
fixed letter). Thus the order-three lines are
distinct, and the order-five lines number one
or five.

Suppose there is just one order-five line $L$.
It is fixed pointwise by $G$. Choose a frequency
$\lambda$ incident with at least four of the
cyclic subgroups, and select four of them.
Write their generators as $v_i u$, $1\le i\le4$,
with $u$ generating $L$ and $v_i$ of order three.
We may choose the $v_i$ conjugate to one another:
each cyclic subgroup is a conjugate of the first,
and conjugation fixes $u$. For a character $z$
of $L$ define
\[
      F_i(z)=\sum_{w\in L} B_\lambda(v_i w)z(w).
\]
This is the conditional Fourier coefficient at
$v_i$ on the three-primary group, averaged over
all characters of $O_5$ restricting to $z$.
Before this averaging at most one of the four
coefficients can be nonzero, since the $v_i$
represent distinct lines. Its magnitude is $2/3$
by the Fourier transform of a nonconstant sign
on three points. Therefore $\sum_i|F_i(z)|\le2/3$.

The four functions after subtracting their means
are proportional by constants of modulus one.
To verify this, transport the first fiber by a
group element taking $v_1$ to $v_i$. Use product
lifts $\tau_{v_i}\tau_w$ for $v_iw$. Every lift
$\tau_w$ is invariant: its conjugate ratios in
$D$ form a homomorphism from the perfect group
$G$. Hence the transport phase from the odd lift
is independent of $w$. The normalized quadratic
lifts contribute no phase, and changing the
quadratic frequency by transport only changes
the nonzero Fourier sum on the plane by a sign.
Indeed the two frequencies agree on the direction
of the plane by uniqueness of its nonzero
frequency, and the plane itself is unchanged
as $w$ varies over $L^*$ by powering. This sign,
including the change of affine origin, is thus
also independent of $w$. The factors from
$\ell$ have constant ratio by the product choice.
This proves the proportionality for the sums
over $w\ne1$.

Consequently $4|F_1(z)-F_1(z')|\le4/3$ for
all $z,z'$. The variance of $F_1$ is at most
$(20/50)(1/3)^2=2/45$ by the mean squared
pairwise difference formula on five points.
The same estimate holds after every cyclotomic
embedding: the conditional signs remain signs,
and the proportionality constants are roots
of unity. Yet by Parseval the variance is
$\sum_{w\in L^*}|B_\lambda(v_1w)|^2$, whose
average over embeddings is at least $16/225$.
This contradiction excludes the fixed line.
It remains to exclude the five-line case.

For any one of the fifteen order-three lines
there are at most two order-five lines paired
with it in the mixed support. Indeed any further
pair has stabilizer contained in the Klein four
stabilizing the order-three line. Its orbit of
pairs has at least fifteen members. Each pair
accounts for eight odd points, and at each such
point there are at least four supported indices.
If there are fewer than eight indices, the plane
estimate gives averaged scaled contribution at least
$4\cdot60/900$ there. Otherwise the denominator
sixty gives at least $8\cdot60/3600$. Thus every
further orbit contributes at least $16$, leaving room
for at most one after the original $32$. Its
size must be fifteen since any larger size is at
least thirty. It therefore adds only one pair
per order-three line.

Again choose a frequency incident with four
of the original pairs. For each of their four
distinct order-three lines take a generator $v_i$.
Consider the full conditional coefficients
\[
       H_i(\xi)=\sum_{w\in O_5}B_\lambda(v_iw)\xi(w)
                       \qquad(\xi\in\widehat O_5).
\]
Their supports are pairwise disjoint by the
one-line restriction on the three-primary side.
Each function is a constant plus one or two
nonconstant functions of line coordinates, one
of which is the original order-five line of the
pair. If two occur, these coordinates are
independent and uniform on sets of size five.
A sum of two such nonconstant functions can
vanish on at most seventeen of the twenty-five
points: the count is the scalar product of the
two lists of value multiplicities after absorbing
the constant and negating one function. Each
list has sum five and maximum at most four, so
its squared norm is at most $4^2+1^2=17$.
Consequently the support proportion is at least
$8/25$. Four such proportions would exceed one.

At least one $H_i$ therefore depends on just
one line and is nonzero on a whole level set
of its coordinate. Every other $H_j$ vanishes
on that level set. If it involved two lines,
one of them would have to be the given line
or both would restrict nontrivially. In the
first case the other summand remains nonconstant
on the level set, which is impossible. In the
second case their restrictions might cancel
if the three lines were coplanar. But already
one function of two lines is impossible by
support sizes if there are two such functions:
$2(8/25)+2(1/5)>1$. Hence at least three
functions depend on just one line, necessarily
the same line by disjointness. Each occupies
at least one of its five levels. A fourth
function of two lines would have to vanish
on three distinct parallel levels.

If neither
line is the common line and the restrictions
are dependent, take their independent coordinates
$u,v$ over $\mathbf F_5$. The common coordinate
is then $au+bv$ with $ab\ne0$. Vanishing of
$f(u)+g(v)$ on even two levels forces $g$ to be
invariant by a nonzero translation, hence constant.
Independent restrictions cannot cancel either.
Thus all four original pairs use the same
order-five line. This contradicts the fact that
the fifteen pairs project equivariantly onto
five lines with three pairs above each.
We conclude that every mixed fiber has at least
five points.

\emph{Fibers of five to seven points.}
In this range the only possibility left by the
following argument is six points with $N=B=A_4$
up to conjugacy. The fiber must then be a single
six-point orbit with nontrivial cubic transport.

Write $s$ for the fiber size. The plane estimate
gives integrality of $30c$ for each coefficient:
it gives this at two and $60c$ is integral.
Hence the $480s/|N|$ indices contribute at least
$32s/|N|$ in the scaled average. For $s=5$
at least one point can be isolated by signs.
Indeed the points either are affinely independent
or have a four-point plane as their unique
affine relation, and the point off the plane
can be isolated. Thus one point per fiber has
integral $15c$, raising the bound to $256/|N|$.
For $s=7$ and $|N|\le4$ the contribution is at least
$56$, leaving no room for pure points since the
table gives $60C\ge4$. Thus $|N|\ge5$ in both
odd cases, and $|N|\ge4$ for six points.

For $N=G$ also $B=G$ and transport is trivial.
The table permits at these sizes only a single
orbit or a singleton together with a five-point
orbit. The former violates cancellation and the
latter gives a supported singleton. For $|N|=5$
or $10$ a five-cycle has one fixed point, excluding
seven. At size five all points admit sign isolation,
giving at least $240$ coefficients integral at
two. At size six the unique fixed point is
preserved by $N$ since the subgroup of order five
is normal. Its full orbit has size six or twelve.
For size six the orbit denominator gives contribution
at least ten over each of eight projections.
For size twelve integrality of $30c$ and $12c$
gives contribution at least twenty over each of at least
four projections. Both are impossible.

For $|N|=6,12$ even one fiber point fixed by a
three-cycle gives a contradiction. The calculation
for four points applies for $|N|=6$: a fixed
point contributes at least $48$ over the projections
and at least one further orbit is necessary,
contributing at least $16$ in total. For $|N|=12$
we have $B=N=A_4$ and the fixed point has
full orbit size five or twenty, contributing at
least twelve over each of eight projections.
This excludes both odd sizes, since the number
of fixed points is congruent to $s$ modulo three.
For size six with $B=N=A_4$ the only remaining
decompositions are six or three plus three.
The latter is impossible since each three-point
orbit is fixed pointwise by the normal Klein
four group. A nonidentity involution has at
most four fixed points on $X$ by the orbit counts
above. This proves the assertion for $A_4$.

To treat the smaller stabilizers, any six-point
fiber has at least six nonzero quadratic Fourier
coefficients. If its affine span has dimension
three, at least three frequencies on that span
are needed: a sum of at most two characters with
coefficients has either full support, half support
or zero support there. Each frequency extends
twice. In dimension four there is a unique
nonempty affine relation. If it has size four,
the two points off the plane are independent
modulo its direction after moving the origin
onto the plane. At each of four plane frequencies
the two independent signs off the plane give at
least two nonzero sums.

If the relation has size
six, all even sign patterns occur up to common
sign, since restrictions of affine linear
functions have dimension five. Apart from the
constant pattern, these patterns correspond to
the fifteen pairs. By cancellation a pair gives
zero precisely for two opposite coefficients.
At most nine pairs can be opposite, by grouping
coefficients up to sign and using $ab\le(a+b)^2/4$
on each group. This proves the bound.

For $|N|=4$ at least one component line has
fifteen conjugates by uniqueness of the $A_4$
containing $N$. This would require at least
$15\cdot6$ incidences with frequencies, exceeding
even the three-primary bound $15\cdot5$.

Finally let $|N|=6$. A subgroup containing
$N$ is either $N$ or $G$, since $A_4$ has no
index-two subgroup. The five-primary line must
therefore be fixed by $G$ since $10\cdot6>15
\cdot3$. The three-primary lines are distinct.
There are at most seven active frequencies per
fiber since $10\cdot8>15\cdot5$. We verify that
the variance argument above still applies.

Let $g$ generate the order-three subgroup of
$N$, necessarily contained in $B$. The fiber
consists of two triples. Choose a fixed origin
for $g$ (the affine sum of any orbit of length
three works). Its linear action splits into
the fixed space and the image of $g-1$, by
the idempotent $1+g+g^2$ over $\mathbf F_2$.
The latter space has dimension two or four:
it is a vector space over the field defined by
$X^2+X+1$. Each triple is a translate by a
fixed vector of the nonzero points of a plane
in this image.

If the image has dimension four, the two planes
are complementary. With nontrivial transport
a frequency nontrivial on just one plane gives
a nonzero sum (six choices). Among the nine
frequencies nontrivial on both, at most three
cancel since the three nontrivial sums on each
plane are twice distinct multiples of cube roots
of unity. This exceeds seven. With trivial
transport the two triples have opposite constant
coefficients by cancellation. The nonzero sums
are then four times the first coefficient up to
sign, at the six frequencies nontrivial on just
one plane.

If the image has dimension two, the triples are
parallel with nonzero fixed translation between
them. Trivial transport gives eight nonzero sums:
the triples have opposite coefficients and every
plane frequency has nonzero sum on a constant
triple. For nontrivial transport the ordered
coefficients on the second triple are proportional
to those on the first, matching by translation.
Unless the ratio is $1$ or $-1$, all twelve
frequencies nontrivial on the plane survive.
Thus the ratio is a sign and the six surviving
sums are four times a chosen first coefficient
up to signs and cube roots of unity.

In both remaining patterns the ratios of nonzero
frequency sums are independent of the nonidentity
five-primary generator $w$ when the three-primary
generator is fixed. Indeed replacing $w$ by
another generator applies a cyclotomic automorphism
fixing the cube roots and signs. Transport between
the conjugate fibers introduces only a common
phase independent of $w$ by the product lifts
used above. At least four conjugate pairs occur
at some frequency since $10\cdot6=60$. Their
four centered functions $F_i$ are therefore
proportional by roots of unity, exactly as in
the four-point calculation. The variance bounds
$2/45$ and $16/225$ contradict one another again.
This finishes the reduction.

\emph{Exclusion of the alternating six-point orbit.}
Suppose $N=B=A_4$ as in the remaining case.
The cubic transport character is nontrivial on
each subgroup of order three, since its kernel
is Klein four. If the two triples for a three-cycle
lie in complementary planes, a frequency trivial
on one and nontrivial on the other gives twice
a single coefficient up to phase. Thus $15c$ is
integral for every coefficient in the fiber,
by transitivity and integrality of $15B_\lambda(t)/2$.
Each of eight orbits of size thirty then contributes
at least $60\cdot30/225=8$, impossible.

The parallel case has a three-cycle with four
fixed points on $X$, so the table forces the
case $1,5,10$. Use the fixed origin and denote
the five vectors by $e_1,\ldots,e_5$. Their
only relation is their zero sum, so the remaining
ten vectors are the distinct $e_j+e_k$ for
$j<k$. For $B$ fixing letter $i$, the six-point
orbit consists of the pairs avoiding $i$.
The three partitions of the other four letters
into two pairs are permuted cyclically modulo
the Klein four group. Thus opposite pairs have
equal coefficients, with the three values forming
a common nonzero multiple of the cube roots of
unity.

Write $t=vu$ with $v$ of order three and $u$
of order five. The subgroup $B$ fixes both.
The orbit of $v$ has size five: if $G$ fixed
$v$, the transport on its lift would be trivial
by perfection, and transport on the lift of
$u$ has order dividing five, so could not give
the cubic character. The five conjugates $v_i$
represent distinct lines since their number
is odd and the action transitive. Index them
by their stabilizers. Transport the pair $(v,u)$
to $(v_i,u_i)$, which is well defined since
$B$ fixes both coordinates. The $u_i$ either
coincide or represent five distinct lines by
the same argument.

Take $\lambda$ negative on two of the $e_j$
and positive on the others. For each of the
three positive letters $i$, the signs on the
four letters avoiding $i$ split two against two.
In one partition the two pairs both have
positive sign and in the others both pairs
have negative sign. Thus $B_\lambda(v_i u_i)$
is four times a coefficient up to phase. The
same holds for every nonidentity power of $u_i$
by conjugacy of the Fourier coefficients.

First suppose all $u_i$ coincide. For the three
positive letters form the functions $F_i$ from
the four-point argument using the common line.
Their centered functions agree up to roots of
unity: transporting between fibers contributes
a common phase independent of the five-primary
generator by the product lifts, and the choice
of partition changes the sum only by a cube
root, unchanged by powering fixing $v_i$.
As before $\sum_i |F_i(z)|\le2/3$. Multiply
each function by its aligning phase and take
the average of the three. This function has
absolute value at most $2/9$ and its centered
part agrees with that of the first function up
to phase. Hence the variance is at most $4/81$
under every embedding. The lower bound $16/225$
on average still holds, a contradiction.

Now suppose the five lines are distinct. Any
three $u_i$ are linearly independent over
$\mathbf F_5$. Otherwise by transitivity on
triples every triple would be dependent and
all five would span a plane. A three-cycle
fixing two letters would fix a basis of this
plane and could not permute the other vectors.
At the chosen frequency the three positive
letters already attain the bound
of three projected five-primary lines. Thus the
three conditional coefficients
\[
 H_i(\xi)=\sum_{w\in O_5} B_\lambda(v_iw)\xi(w)
\]
are constants plus sums of functions of three
independent coordinates $\xi(u_j)$, with $j$
running through the positive letters. Each is
nonconstant in its own coordinate by the nonzero
coefficient above. Yet at each $\xi$ at most
one of the three is nonzero.

Indeed this last property is impossible for
such functions. Vary one coordinate between
two levels that change its own function. The
difference of the two vectors $(H_1,H_2,H_3)$ is a fixed
nonzero vector independent of the other coordinates.
It has at most two nonzero entries since each
vector has at most one. In an entry where the
difference vanishes, the two values must both
be zero: a common nonzero value would force
the entire difference to vanish. That entry
therefore vanishes identically on a full level
of a coordinate other than its own, contradicting
its nonconstant summand in its own independent
coordinate. This proves that every mixed fiber
has at least eight points.

\emph{A restriction on simultaneous directions.}
At any fixed quadratic frequency draw an edge
between a line of $O_3$ and a line of $O_5$
if their product contains a mixed point with
nonzero $B_\lambda$. Then either all edges
share a vertex or there are exactly four edges
forming a complete two-by-two rectangle. This
holds also for linearly dependent directions.

Indeed, for each active three-primary line choose
a generator $v$ and form
\[
 H_v(\xi)=\sum_{w\in O_5} B_\lambda(vw)\xi(w),
                        \qquad \xi\in\widehat O_5.
\]
Here active means hit by the projection of the
support, including pure points. The functions
have disjoint supports, and each nonzero value
has absolute value $2/3$. The corresponding
conditional sign on $\widehat O_3$ is determined
by that nonzero value: its nonconstant Fourier
coefficients are the value and its conjugate,
and two nonconstant signs differing by a constant
coincide. This uniqueness argument also works
with the primes interchanged if we keep the
vector of all four nonconstant coefficients on
the line. By powering, a nonzero entry implies
that all four entries are nonzero for the
conditional sign.

Suppose both sides have at least two active
lines. No active line can then have degree at
most one. Otherwise its conditional coefficient
vector depends on at most one coordinate and
is constant nonzero on a whole level of that
coordinate (or everywhere). The full conditional
sign is identical throughout that level by
uniqueness. Fixing a character on the other
side now gives a sign depending on at most one
line, constant on that level. Any different
line coordinate takes all values there, so the
sign can depend only on the specified line.
Fourier inversion contradicts the presence of
a second active line on that side.

If a three-primary line has degree $m$, its
support proportion for $H_v$ is at least $4m/25$.
Indeed $3H_v/2$ has absolute value zero or one
and each of its $4m$ nonconstant Fourier
coefficients becomes integral on multiplication
by five. Apply Parseval and average over embeddings,
noting that the nonzero conditional values after
scaling are roots of unity. Thus three or more
active three-primary lines would force exactly
three, each of degree two, since
$(2+2+3)4/25>1$.

Each of these three functions is a constant plus
two nonconstant functions on independent five-valued
coordinates. Its support occupies at least eight
of the twenty-five pairs as above. At least two
must attain eight by disjointness. Equality in
the multiplicity bound forces both value lists
to have multiplicities four and one, matched
for cancellation. The support is therefore the
union of one exceptional row and one exceptional
column with their intersection deleted.
Two such supports cannot be disjoint.

Indeed
their coordinate pairs share a direction since
there are at most three five-primary lines.
Call that coordinate $x$. At the exceptional
$x$ of the first support, four fifths of the
level is occupied, so the second exceptional
$x$ must differ. At any other level except the
two exceptional ones the supports each occupy
$1/5$. If the two remaining coordinates
are independent on that level the supports
intersect. Otherwise write the coordinates as
$y$ and $ay+bx$ over $\mathbf F_5$, with $a\ne0$.
Writing the two exceptional $x$ values as
$r,s$ and the other exceptional values as $u,w$,
disjointness on the levels $r,s$ forces
$au+br=w=au+bs$. Hence $b=0$, and the two
supports coincide on every other level.
This contradiction leaves exactly two active
three-primary lines.

There cannot now be three active five-primary
lines. Their three conditional coefficient
vectors on $\widehat O_3$ would each be a sum
of a constant and two nonconstant vector functions
of the two independent coordinates. They have
disjoint supports. Vary the first coordinate
between two levels changing one vector. The
difference is supported on at most two of the
three lines, so the remaining vector must vanish
identically on the first level by the difference
argument above. This contradicts its nonconstant
second summand. The degree bound now proves the
rectangle assertion.

\emph{Eight-point fibers.}
Every mixed fiber of size eight is an affine
hyperplane in $X$. Indeed, suppose first that
$30c\in R$ for all its coefficients. By powering
and transport this holds throughout the conjugate
generator fibers, so the scaled contribution is at least
$256/|N|$. Thus $|N|\ge5$. A five-cycle cannot
preserve eight points since it has just one fixed
point on $X$. For $|N|=6,12$ a three-cycle must
fix at least two points of the fiber. The same
fixed point contribution calculation as for five to
seven points excludes both: for order twelve
one such orbit already contributes at least $96$,
and for order six it contributes at least $48$ with
a further orbit contributing at least $16$.

Thus the affine function $a_y\bmod 2R$ is
nonzero. Its zero set contains the eight omitted
points and therefore is exactly an affine
hyperplane. The complementary hyperplane is
the fiber, on which the residue is constant
and nonzero. In particular every index orbit
there has size divisible by four, since otherwise
the orbit denominator would give $30c\in R$.
If $\kappa$ is the nontrivial character constant
on the two parallel hyperplanes separately,
$B_{\lambda\kappa}(t)=\pm B_\lambda(t)$ with
the sign fixed by the supported hyperplane.
Thus active frequencies for this mixed point
come in pairs, neither member being trivial
by cancellation.

\emph{The sign in the rectangle case.}
When the complete rectangle occurs, use coordinates
$x,y$ on the two ternary lines and $z,w$ on the
two five-primary lines. There are signs $R(x)$
and $S(y)$ of mean $1/3$ and nonconstant signs
$P(z)$ and $Q(w)$ such that, after ordering the
lines, the full sign at this frequency is
\[
       \frac{R(x)+S(y)}2 P(z)+
       \frac{R(x)-S(y)}2 Q(w).
\]
Indeed the two vectors of nonconstant five-primary
coefficients at fixed $x,y$ have disjoint supports
as functions of $x,y$. Each is a sum of a constant
and two nonconstant vector functions of $x,y$
separately. For two levels of $x$ giving a nonzero
difference, both vector entries of that difference
are nonzero: otherwise the unchanged entry must
vanish on an entire level, impossible by dependence
on $y$. Hence at every $y$ the two values occupy
opposite axes. There are at most two distinct
levels up to identical values, since three axes
would be required for three different levels.
There are exactly two, and likewise for $y$.
Assign positive signs to the larger classes.
The resulting two-by-two array alternates axes,
and additivity forces opposite corners on the
same axis to be negatives. The nonconstant
Fourier vector determines the entire sign by
uniqueness, proving the formula.

The mean is $\operatorname{mean}(P)/3$, and the
only pure order-five line present is that of $P$.
For each generator $u$ on it,
$15B_\lambda(u)/2$ is nonzero modulo $2R$.
Indeed it is up to sign a sum of one or two
distinct fifth roots, by taking the minority set
of $P$. Two distinct fifth roots remain distinct
in residue characteristic two since $1-\zeta_5$
has norm five.

Consequently the rectangle is impossible when
the nontrivial quadratic frequencies are transitive.
Otherwise every such frequency assigns one pure
line, equivariantly. Its orbit size is one, five
or fifteen. For an assigned generator $u$, one,
three or fifteen frequencies contribute, permuted
transitively by the line stabilizer. This stabilizer
fixes $u$ and has trivial transport when the orbit
size is one or five, by perfection or generation
by three-cycles and the order-five bound on
transport. When the size is fifteen there is only
one contributing frequency. Thus the values agree
up to signs from affine translation. But
\[
   \sum_\lambda \frac{15}{2}B_\lambda(u)
                   =120\ell(\tau_u)c_{x_0,u}
                      \ \in\ 2R .
\]
An odd number of equal nonzero residues cannot
give zero. In particular only the $1,5,10$ case
can admit a rectangle.

\emph{Stabilizers of eight-point fibers.}
We show that $N$ has order two or four. The contribution
using denominator sixty is at least $64/|N|$,
excluding the trivial group. For $|N|=2$ the
contribution is at least $32$. No five-cycle can
preserve the hyperplane. If $3\mid |N|$, a
three-cycle in $B$ has at least two fixed points
on the fiber. This forces the $1,5,10$ case, since
otherwise it has only one fixed point on $X$.
Use the five-vector model with fixed origin.
A hyperplane is specified by a character negative
on two or four letters and a choice of sign.
For $|N|=3$, the fixed points give two orbits
of size twenty per generator projection and
the remaining six points give two triples
(the fixed space on $X$ has size four and
the number of fixed points on the fiber is two).
The contribution per projection is at least
$2\cdot3+2\cdot1=8$ by the orbit denominators.
There are eight projections, impossible.

For $|N|=12$ the character is negative on four
letters, with exceptional letter $i$. The
hyperplane must be the negative level since
the positive one contains a $B=A_4$-fixed
origin and every orbit size is divisible by
four. Its points are $e_j,e_i+e_j$ for $j\ne i$.
Transport is trivial because the stabilizer
of $e_j$ contains a three-cycle. Consequently
the two four-point orbits have opposite constant
coefficients. A frequency negative on four letters
with exceptional letter different from $i$ gives
four times a coefficient up to sign. Thus each
such frequency sees four of the five conjugate
pairs of lines.

The three-primary and five-primary
line orbits each have size one or five. The latter
orbit must be a singleton by the bound of three
lines. The former then has size five since the
pairs are distinct. This is the fixed five-line
variance contradiction: the four displayed
frequency sums are proportional up to signs on
each fiber, independently of the generator on
the fixed line, and transport between fibers
contributes a phase independent of that generator.
Thus the four centered functions again have
variance at most $2/45$ and at least $16/225$
on average.

For $|N|=6$ the defining character is negative
on a pair of letters $I$, since $N$ cannot lie
in an $A_4$. Its order-three subgroup cycles the
other three letters. This subgroup fixes two
fiber points, so transport on it is trivial.
Partition the quadratic frequencies into pairs
modulo the defining character, equivalently
pair each subset $S$ of letters with $S\triangle I$. On the eight resulting
classes the three-cycle has two fixed classes
and two orbits of length three: the fixed ones
come from the four even subsets constant on the
complement of $I$. The trivial class gives zero.
If just the other fixed class survived, inversion
on the hyperplane would give coefficients equal
up to sign. Since a fixed point of the three-cycle
has index orbit size dividing twenty, all the
coefficients would have integral multiple twenty.
This contributes at least $80\cdot8\cdot60/400=96$.

Therefore some three-class orbit survives,
giving six frequencies per fiber. The five-primary
line must again be fixed, since otherwise it
has ten conjugates and $60>15\cdot3$. The
three-primary lines are thus distinct. Within
the chosen three-class orbit all six sums agree
up to sign for each generator, with the signs
independent of the generator, by trivial transport
on the three-cycle and the hyperplane identity.
Transport this family of six frequencies along
with the pair of lines. This is well defined:
one family consists of the two-letter subsets
meeting $I$ once, the other of the two-letter
subsets disjoint from $I$ and their symmetric differences with $I$.
Both families are stable under $N$. Among the
sixty incidences some frequency occurs at least
four times. The same fixed five-line variance
argument gives a contradiction.

For order two there is a further constraint.
The thirty pairs of lines give $240$ odd points.
If four frequencies survived at each, the scaled
contribution by Parseval would be at least
$60\cdot240\cdot4\cdot(4/225)/16=64$.
Thus precisely one frequency pair occurs per
odd point, by powering and equivariance. The
coefficients on the hyperplane are consequently
proportional to a single character by inversion.
We now compare the two possible stabilizers.

\emph{Exclusion of order two and reduction for Klein four.}
Fix the conjugacy orbit $\mathcal D$ of the
mixed pair of lines in question. Say that a
frequency meets an edge of $\mathcal D$ if the
Fourier coefficient is nonzero at a generator,
hence at every generator. Write $b$ for the
number of frequency pairs meeting each edge,
using the hyperplane pairing above. Thus $b=1$
for $|N|=2$. For $|N|=4$ there are fifteen edges
and $120$ generators, giving scaled contribution at least
\[
           60\cdot120\cdot 2b\cdot(4/225)/16=16b .
\]
Also at most five edges can occur at any frequency
by the simultaneous direction restriction.
Counting incidences gives $30b\le75$, so $b\le2$.

Suppose $|N|=2$ or $b=2$. In either case there
are sixty incidences and some frequency meets
at least four edges of $\mathcal D$. They cannot
lie in a rectangle. Indeed this would be the
entire rectangle, and in the only possible case
$1,5,10$ the frequency stabilizer is an $A_4$
or a group of order six (the action on even
subsets of five letters). It must fix both
five-primary lines separately because exactly
one has pure support at that frequency. But in
any one orbit of lines such a stabilizer fixes
at most one line. Both subgroups are maximal
and self-normalizing: the order-six subgroup
cannot lie in $A_4$, and simplicity excludes
normality. Hence a fixed line either has full
stabilizer or determines the given maximal
subgroup uniquely within that orbit.

The edges therefore share a five-primary line
$L$, since there are at most three five-primary
lines at a frequency. In fact $L$ is the only
active five-primary line there by the degree
argument for simultaneous directions. Its
stabilizer contains $N$ up to conjugacy and
has order at least $4|N|$ by counting incident
edges in $\mathcal D$. Thus its order is
$10,12$ or $60$. Order ten is impossible:
the center of this star is equivariantly
assigned to the entire frequency orbit, whose
size $5,10$ or $15$ cannot be divisible by six.
For the other two orders the stabilizer fixes
$L$ pointwise and acts trivially on its lifts,
by the order-five transport argument.

Choose a generator $u$ of $L$ and transport one
incident edge to each of the others by this
stabilizer. Let $v_i$ be the transported generators
of the three-primary lines. At the chosen
frequency the conditional coefficients are
functions on $\widehat L$,
\[
              F_i(z)=\sum_{w\in L}B_\lambda(v_iw)z(w).
\]
Their supports are disjoint. After subtraction
of their means these functions lie in at most
$b$ proportionality classes. To see this, pull
each frequency back to the first edge by the
chosen transport. There are just $b$ pairs there.
The product lifts of $v_iw$ give transport phases
independent of $w$, as the lifts on $L$ are fixed.
The change of affine origin contributes a sign
independent of $w$. Within a frequency pair the
ratio of the two nonzero sums is also a fixed
sign, because the hyperplane is unchanged on
passing between generators. This proves the
claim for the nonconstant terms of the functions.

Two centered functions must therefore be
proportional. Their difference after rescaling
is constant, and this constant is zero by
evaluation at a point of the support of a third
function. This contradicts disjointness and
nonvanishing. We conclude that $N$ is Klein four
and $b=1$. In particular the coefficients on
the hyperplane are a scalar multiple of a
character.

\emph{The center and its transport.}
For the remaining eight-point case we show that
the frequencies are transitive, and the fifteen
edges in $\mathcal D$ have centers on five
order-three lines with nontrivial cubic transport.
Here the center at a frequency is the common
line of its incident edges.

First the two component stabilizers contain
$N=V_4$ and intersect in $N$. Thus at least one
component orbit has size fifteen, by uniqueness
of the $A_4$ containing $N$. In the $1,5,10$
case the two frequencies of an edge form a
$V_4$-stable pair. In the five-letter model
only one nonzero frequency is fixed by $V_4$:
it is negative on its four-letter orbit.

Thus
the pair must be interchanged and both are
negative on two letters, since the other
four-letter subsets form an orbit of length
four. Each of the ten frequencies therefore
meets three edges. These cannot be three edges
of a rectangle, since three edges would repeat
a component on both sides. Hence there is a
star, and its center is fixed by the frequency
stabilizer of order six. The center stabilizer
also contains a Klein four group and so must
be $G$, by maximality of the order-six group.
It fixes each generator and each lift of the
center by perfection.

This is impossible by the centered function
argument, which works for either prime. Indeed
at a star with at least two edges there is only
one active line on the center side, by the degree
argument. For each leaf take the conditional
Fourier coefficient at a chosen generator as
a function of the character on the center.
Choose the generators by transport from a
single edge. The functions have disjoint
supports and are nonzero. Since $b=1$, their
centered parts are proportional when the
transport on the center is trivial, exactly by
the product-lift argument above. Three such
functions are impossible. This excludes the
$1,5,10$ case.

In the other cases every nonzero frequency meets
two edges of $\mathcal D$, and rectangles are
excluded. The center stabilizer contains $N$
properly and is $G$ or $A_4$. It fixes the
center pointwise. Suppose its transport is
trivial. The two conditional leaf functions
have proportional centered parts. Their difference
after rescaling is a nonzero constant by
disjointness, so their supports partition all
levels of the center. In particular there can
be no additional leaf. Each function is constant
on its own support and the same is true of the
whole nonconstant Fourier vector on that leaf,
by powering. Thus the conditional sign itself
is constant as a function of the level within
each part.

Let $p$ be the center prime, $q$ the leaf prime.
At a generator $u$ of a leaf, if the part has
size $j$, the pure coefficient $B_\lambda(u)$
is $j/p$ times the corresponding coefficient
of a nonconstant sign on $q$ points. Therefore
$15B_\lambda(u)/2$ reduces modulo a maximal
ideal above two to zero exactly when $j$ is
even. Indeed $pq=15$ and the minority subset
contributes one or two distinct $q$th roots
up to sign; distinct roots remain distinct
in characteristic two. Each frequency gives
exactly one odd part. Each leaf occurs at just
two frequencies, since the leaf orbit has size
fifteen, its edges in $\mathcal D$ are unique
and no additional leaf occurs. The integral
identity $\sum_\lambda 15B_\lambda(u)/2\in2R$
forces an even number of odd parts for each
leaf. This contradicts the total of fifteen.
The center therefore has nontrivial transport,
forcing stabilizer $A_4$ and center prime three.

\emph{The three levels.}
At each of the fifteen frequencies the two
designated five-primary leaves now occupy
disjoint nonempty subsets of three levels.
In fact each occupies a single level and the
remaining level gives a constant sign. To see
this, any third leaf, if present, is assigned
equivariantly and so its orbit size divides
fifteen. It cannot belong to the designated
orbit. Indeed the frequency stabilizer is a
Klein four group and would fix this third leaf.
Its stabilizer would then be that Klein four
group, and the center attached to the leaf in
$\mathcal D$ would have stabilizer the unique
$A_4$ containing it. This determines the center
uniquely within the orbit of five centers,
since $A_4$ is self-normalizing. Hence the
extra edge would already belong to $\mathcal D$
at this frequency, which is impossible.

If a third leaf occurs, it occurs at every
frequency by transitivity. Its pure coefficient
scaled by $15/2$ is nonzero modulo two, by
the singleton level calculation. The number
of frequencies assigning any such leaf is odd,
and their scaled coefficients at a fixed generator
agree up to signs by the same stabilizer argument
as for the pure line of a rectangle. No designated
leaf contributes there. This again contradicts
the integral sum identity.

Finally, if the two designated parts cover all
three levels, their sizes are one and two at
every frequency. Transport of the
center lift can rotate levels, but it preserves
their sizes. Indeed in the product lifts the
transport factor on powers of a center generator
is a character of the center, giving a translation
on its dual. The centered coefficient vectors
for the two leaves thus agree up to a translation
and a common scalar phase after compatible choices
of generators (componentwise phases suffice).

This follows by the same frequency pairing as
before, since the transport phase on a product
is the product of the separate phases. The leaf
with singleton support has identical vector
values at its two zero levels, so the other
vector takes only two distinct values as well.
One is zero, hence it is constant on its two
occupied levels. The odd-part count applies
again. Thus only two singleton levels and one
constant level remain.

\emph{Summing the pure leaf powers.}
We now exclude the remaining eight-point case.
Fix an involution $h$. No center generator can
be inverted by $h$ because the center stabilizer
$A_4$ fixes it pointwise. Hence neither a pure
center term nor a mixed term contributes to
\eqref{eq:quinttetinvolutionfiber}. By inversion
in the quadratic frequencies the three-level
description accounts for all odd coordinates:
only pure leaves remain to be considered outside
$X$.

At most two leaf lines are inverted by $h$.
Indeed each leaf stabilizer is a Klein four
group, and $h$ belongs to just one such group
$V$ since its centralizer has order four.
Exactly three leaves have stabilizer $V$, by
conjugacy of the five Klein four groups. The
normalizer $A_4$ acts transitively on these
three leaves, since the stabilizer of each
inside the normalizer is $V$. Its conjugation
also permutes the three involutions transitively.
The action of $V$ on a leaf line is either
trivial or has kernel of order two. In the
second case the three kernels are consequently
distinct, proving the bound.

We verify that the four nonidentity powers of
an inverted leaf enter with the same involution
multiplier as the underlying point of $X$.
For a generator $u$ take an odd-order lift
$\tau$ and put $d=\tau\tau^h\in D$. Divide
$\tau$ by the unique square root of $d$ in the
odd part of $D$. Then $\tau^h=\tau^{-1}$ and
$\tau^5=1$, since $\tau^5\in D$ is both fixed
and inverted and has odd order. In particular
$\tau$ restricts trivially to $C_M$ for
$M=P^{\langle h\rangle}$: on that group its
values equal their inverses. Use the lifts
$\gamma_y\tau^j$ for $yu^j$ with $\gamma_y$
normalized as above. Their characters $\theta_x$
are all $\theta_y$, so the factorization and
square conditions, as well as the multiplier
when they hold, are independent of $j$. This
also applies at a point with zero coefficient
by inserting that point with coefficient zero.

For the two frequencies $\lambda_1,\lambda_2$
incident with this leaf, let $P_i$ be the
nonconstant sign on its singleton level as a
function on the dual of $\langle u\rangle$,
and let $m_i$ be its mean. Write $\widehat P_i$
for its Fourier coefficients with the same
inversion convention as $B_\lambda$. Thus
$B_{\lambda_i}(u^j)=\widehat P_i(u^j)/3$ for
$1\le j\le4$, and all other frequencies vanish
there. Inverting first on $J_0$ and then on
the leaf gives
\[
 \sum_{j=1}^4 c_{y,u^j}
   =\frac1{48}\sum_{i=1}^2 \lambda_i(y/x_0)
             \bigl(P_i(\eta)-m_i\bigr),
       \qquad \eta(u)=\ell(\tau)^{-1}.
\]
The indicated character exists since $\tau^5=1$.
The absolute value of this real sum is at most
$1/15$, since $|P_i(\eta)-m_i|\le8/5$.

Moreover the sum is constant on $X^h$. Indeed
the two frequencies are individually fixed by
$V$. Their stabilizers have order four by
transitivity, and each meets $V$ in a subgroup
of order at least two since $V$ preserves the
pair. Distinct Klein four groups have trivial
intersection. Now $X^h$ has four points by the
table and fixed point counts. On the vector
space $J_0$ the image of $h-1$ is contained
in its kernel and both have dimension two.
An invariant frequency kills this image, hence
is constant in affine coordinates on $X^h$.

It follows from \eqref{eq:quinttetinvolutionfiber}
and the triangle inequality that for a single
real number $\Delta$ with $|\Delta|\le2/15$,
\[
                 1\le \sum_{y\in X^h}|c_{y,1}+\Delta|.
\]
Indeed $\Delta$ is the sum over inverted leaves
just calculated, and each common multiplier
has modulus one or the entire group is omitted.
In the $1,15$ case the bound on the right is
$1/5+8/15<1$. In the $6,10$ case the cases
$A=0,1$ similarly give at most $1/3+8/15<1$.
For $A=-1$ the correction is smaller than both
coefficient magnitudes and there are two fixed
points of each type. Thus the right side is
\[
          2|-1/6+\Delta|+2|1/5+\Delta|=11/15.
\]
Finally $A=2$ would give $C=4/6+1/10$ and
$|B_\lambda(1)|=13/15$ for every nontrivial
frequency, since $1+15|B_\lambda(1)|^2=16C$.
But the absolute mean over the three levels
is at most $(1+2\cdot3/5)/3=11/15$.
This contradiction in every case proves that
each mixed fiber has at least nine points.

\emph{Nine-point mixed fibers.}
Suppose a mixed fiber has nine points. Then
$5\nmid |N|$, since an element of order five
has just one fixed point on $X$. If the affine
reduction of $a_y$ is nonzero, its zero set
contains seven points and hence has size eight.
The support consists of an affine hyperplane
and one further point. Pair the frequencies
by multiplication by the character defining
that hyperplane. In each pair at least one
sum survives, since a signed difference isolates
twice the contribution of the further point.
Thus $(60/|N|)8\le15\cdot5$ by the edge bound.
If the reduction vanishes, $30c$ is integral
throughout and the contribution is at least $32\cdot9/|N|$,
strictly below $56$ as a lower bound since pure
points are required. Consequently $|N|=6$ or
$12$, with only $12$ possible for nonzero
reduction.

In the latter group $N=A_4$ no supported point
can be fixed by a three-cycle. Indeed $B=N$
and such a point has full orbit size five or
twenty. In the size-twenty case the four points
in its $N$-orbit need not have integral $30c$
when the reduction is nonzero. In that case
instead use the unique point off the hyperplane:
the hyperplane is unique since two distinct ones
have union of size at least twelve. Thus $N$
fixes this point, giving contribution at least $8\cdot12$
from its size-five orbit. For zero reduction
the earlier contributions for both sizes apply.

The remaining $A_4$-orbits have lengths three,
six or twelve, so nine requires a triple. Its
stabilizer is the normal Klein four group.
The full stabilizer in $G$ containing this group
can only be that group, its unique containing
$A_4$, or $G$. Thus a triple requires the
$1,15$ case. On the fifteen points the stabilizers
are the five conjugate Klein four groups, each
occurring three times by transitivity. The other
four groups meet $A_4$ trivially, leaving a
single orbit of twelve. This excludes nine.

For $|N|=6$ the fixed-point contribution argument for
six points still applies, since $30c$ is integral
and a fixed point of the three-cycle lies in an
$N$-orbit of size at most two, leaving another
orbit. We have three triples and at most seven
active frequencies by the edge bound. Use the
fixed origin and splitting for $g$ as before.
If the moving space has dimension two, fix any
of its three nontrivial frequencies. Summing
on each triple gives a nonzero value, either
minus its constant coefficient or twice one
of its coefficients for nontrivial transport.
These three values occur at distinct translations
in the fixed plane. Their Fourier transform has
at least three nonzero entries, since a linear
combination of at most two characters on four
points cannot have support three. This gives
at least nine active frequencies.

In moving dimension four each triple is the
punctured line over $\mathbf F_4$ in its direction.
For trivial transport the three constants sum
to zero. Each nontrivial frequency annihilating
one line is nontrivial on both others and gives
four times the constant on that line. This again
gives nine frequencies. For nontrivial transport
the dual action also has no nonzero fixed vector,
and the Fourier coefficients transform by a
nontrivial cubic character by change of variables.

Thus at most two dual triples occur. Inverting
one such triple gives twelve nonzero values,
since precisely the four points annihilating
its plane give zero. For two triples the dual
planes are complementary. Six points are
nontrivial on exactly one plane, and of the
nine nontrivial on both at most three cancel,
since the three nonzero sums on each plane
are distinct and the two restrictions vary
independently. In either case nine supported
points are impossible. Every mixed fiber
therefore has at least ten points.

\emph{Ten-point mixed fibers.}
Suppose first that the affine reduction is
nonzero. There is again a unique hyperplane
in the support, now with two further points
$p,q$. Their coefficients have integral $30c$
by reduction and the global denominator.
Pairing frequencies as before, the signed
difference isolating the two points is, up to
a common nonzero factor and a sign,
\[
                 c_{p,t}+\lambda(p/q)c_{q,t}.
\]
Each sign occurs on four of the eight pairs,
since $p/q$ is a nonidentity vector in the
direction of the hyperplane. At least four
frequencies survive, forcing $|N|\ge4$ by
$(60/|N|)4\le75$. No five-cycle preserves the
hyperplane. If $|N|=12$, $A_4$ fixes both
further points, impossible by the size-five
orbit contribution. For $|N|=6$ the order-three subgroup
fixes both. If $B=N$, they give either two
size-ten orbits or one size-twenty orbit per
projection, contributing at least twelve per
projection over eight projections. If $|B|=3$
they give two size-twenty orbits per projection
over four projections, each orbit contributing
at least twelve. Both bounds use integrality
of $30c$.

Thus $|N|=4$ and each of fifteen edges has
four or five active frequencies. Necessarily
$c_{p,t}=\pm c_{q,t}$, and the sign is independent
of the generator by cyclotomic conjugacy of
the sums with the common lift factor included.
Exactly four pairs have nonzero signed difference.
Call an incidence single if the paired frequency
is inactive. A pair with zero difference cannot
contribute just once, so with four incidences
all four are single, and with five exactly three
are single. In a single incidence the surviving
sum is therefore $\pm4\ell(\tau_t)c_{p,t}$.

If there are four incidences per edge, some
frequency meets at least four edges, all singly.
With five, every nontrivial frequency meets
five edges and some frequency has at least
three single incidences by counting $15\cdot3$
of them. In either case the rectangle exclusion
for four conjugate edges in the eight-point
argument applies verbatim, since it used only
the frequency stabilizer and the pure line of
the rectangle. Thus these edges share a
five-primary line, necessarily fixed by $G$
since its stabilizer has order at least
$4|N|=16$. On transporting the single incidences
back to one edge, their sums are proportional
by signs up to transport phases independent
of the five-primary generator, as the line
has fixed lifts. Hence the centered functions
$F_i$ of two single incidences are proportional.
As before, evaluation on the support of a third
forces the original functions to be proportional,
contrary to their disjoint nonempty supports.

Now let the reduction vanish. The contribution
$320/|N|<56$ requires $|N|\ge6$. For orders
six and twelve a three-cycle fixes a supported
point since $3\nmid10$, impossible by the
fixed-point contributions above (again an orbit of
at most two points for the order-six group
leaves another orbit). For $N=G$ transport
is trivial and the table allows only a single
ten-point orbit, contradicting cancellation.

It remains to consider $|N|=10$. For a generator
$t=vu$ of the mixed cyclic subgroup, with $v,u$
of orders three and five respectively, the stabilizer
$B$ of $t$ contains the subgroup $C$ of order five
in $N$, since $d=|N/B|$ divides eight. If $B=C$
there are $8/d=4$ generator projections, and if
$B=N$ there are eight. In either case there are
six conjugate pairs of lines, by $[G:N]=6$.
The action of $C$ on the fiber gives two orbits
of length five since it has just one fixed point
on $X$. Use that fixed point as origin.

Suppose first that transport on $C$ is nontrivial.
The five-primary line cannot be fixed by $G$.
Indeed in that case $G$ fixes $u$ by perfection,
and for a lift $\tau_u$ the ratios
$\tau_u^g/\tau_u\in D$ define a homomorphism
on $G$ since $D$ is fixed pointwise. Thus they
are trivial. For a lift $\tau_v$ the analogous
ratios on $C$ have cube one since $\tau_v^3\in D$,
so are trivial as well. The product lift would
give trivial transport on $C$, a contradiction.
The line stabilizer contains $N$ and hence equals
$N$, since any strictly larger proper subgroup
would have index two or three in $G$. The six
pairs therefore have distinct five-primary lines.

The active quadratic frequencies at $t$ form a
nonempty union of free $C$-orbits. Indeed the
trivial frequency vanishes by cancellation, and
a generator of $C$ minus the identity is invertible
on the direction space and hence on the dual.
If just one orbit occurred, its five Fourier
coefficients would be a common nonzero multiple
of the five distinct fifth roots of unity, by
change of variables and nontrivial transport.
Those five frequencies span the dual, since
an invertible linear group in dimension at most
three over $\mathbf F_2$ has order prime to five.
Their sum is zero by invariance. In Fourier
inversion a signed sum of the five roots vanishes
only for constant signs, by irreducibility of
the fifth cyclotomic polynomial. All negative
signs are impossible by the zero sum of the
frequencies, and all positive signs occur only
at the origin by spanning. The fiber would have
fifteen points. Thus at least ten frequencies
occur on each conjugate pair, giving at least
$6\cdot10>15\cdot3$ incidences with five-primary
lines, contrary to the projected line bound.

Transport on $C$ is therefore trivial. The two
five-point orbits have opposite constant
coefficients by cancellation.

Each five-point orbit spans the linear
space, since a proper invariant span of dimension
at most three admits no element of order five
(the general linear groups in these dimensions
have order prime to five). Its sum is fixed,
hence zero, giving the only relation. Thus
the character patterns on each orbit are all
even sign patterns, each occurring once. Among
nontrivial frequencies the sum on the orbit
is $-3$ at five frequencies and $1$ elsewhere.
Those five form a single orbit on the dual
since no nontrivial frequency is fixed.
The two sets of five are distinct by Fourier
inversion of the two orbit indicators, hence
disjoint. Exactly ten frequencies survive,
each giving the same sum up to sign, with
sign ratios independent of the generator.

There are six conjugate edges and hence sixty
incidences. Again some frequency meets at least
four conjugate edges, forcing a common fixed
five-primary line by the same rectangle argument
and the stabilizer bound $4|N|=40$. The same
proportionality contradiction applies to any
two of these edges using a third. This proves
that every mixed fiber has at least eleven
points.

\emph{Eleven-point mixed fibers.}
For a support of size eleven, nonzero affine
reduction again forces a unique hyperplane,
since the zero set contains at least five
points and two distinct hyperplanes have union
of size at least twelve. Write $p,q,r$ for
the three remaining supported points. Pairing
frequencies by the defining character, the
signed difference of the two sums in each pair
is, up to a nonzero factor,
\[
             c_{p,t}+\lambda(q/p)c_{q,t}
                       +\lambda(r/p)c_{r,t}.
\]
Each of the four sign choices occurs twice
among the eight pairs, since $q/p,r/p$ are
independent in the direction of the hyperplane.
At most one choice gives zero. Indeed two
zeros differing in one sign would force the
corresponding coefficient to vanish, and two
differing in both signs would force $c_{p,t}=0$.
Thus $(60/|N|)6\le75$. Since a five-cycle
cannot preserve the hyperplane, only orders
six and twelve remain.

A three-cycle in $N$ belongs to $B$ and fixes
at least two points of the hyperplane by
counting modulo three. Hence transport on
this cycle is trivial, and the case is $1,5,10$
as in the eight-point argument. The cycle
must permute $p,q,r$ transitively, since
otherwise it fixes at least five points of $X$.
Consequently the three coefficients coincide.
All eight displayed differences are now nonzero
since a sum of three signs is odd. This excludes
order six by $10\cdot8>75$. For order twelve
the three points form an $A_4$-orbit of size
three, which requires the $1,15$ case by the
Klein four stabilizer argument for nine points.
This finishes the nonzero reduction case.

For zero reduction the contribution bound
$352/|N|<56$ leaves orders ten, twelve and
sixty. At order ten the unique fixed point of
a five-cycle belongs to the support by counting
modulo five and is preserved by $N$ by normality.
As for six points its full orbit has size six
or twelve, contributing at least ten over each of
eight projections or twenty over each of four,
respectively. At order twelve a three-cycle
fixes a supported point by counting modulo
three. Its full orbit has size five or twenty,
contributing at least twelve per projection over
eight projections since $30c$ is integral.
Finally for $N=G$ the only union of orbits
of size eleven in the table includes a singleton,
which is excluded since $B=G$. Thus every
mixed fiber has at least twelve points.

\emph{The complement of a twelve-point fiber.}
We show that the four missing points must
form an affine plane. Otherwise they span an
affine hyperplane $H$ preserved by $N$. Let
$T$ denote the four supported points of $H$.
They too are affinely independent, since their
sum in affine coordinates equals the sum of
the missing four (all eight sum to zero), which
is nonzero. The affine reduction vanishes on
$H$ by spanning, so $30c$ is integral on $T$
whether or not the reduction vanishes globally.

Pair frequencies by the character defining $H$.
The signed combination isolating $H$ gives
twice the sum over $T$, including the common
lift factor. Up to simultaneous sign the eight
pairs give all eight sign patterns on $T$,
by independence of the three differences from
one point. At most three patterns have zero
sum, with equality only if the four coefficients
are equal up to sign. Indeed given one vanishing
pattern, absorb its signs into the coefficients.
Any further vanishing pattern up to overall sign
must negate exactly two entries, since no entry
vanishes. It partitions the entries into two
opposite pairs. Of the three pairings at most
two work, since otherwise the first entry is
opposite to each of the others, contradicting
zero total. If two work, their union is a
four-cycle of opposite entries, as asserted.

Thus $(60/|N|)5\le75$, and five-cycles cannot
preserve $H$. For $|N|=6,12$ a three-cycle
fixes a point of $T$. At order twelve this
contributes at least twelve over each of eight
projections as before. At order six the
$B$-orbit of this point in $T$ has size at
most two and contributes at least $48$ over the
projections. The remaining points of $T$
contain another orbit, contributing at least $16$:
for $B=N$ the full orbit size is a multiple
of ten dividing sixty, with minimum contribution two
per projection by integrality of $30c$ and
the orbit denominator. For $|B|=3$ the size
is twenty or sixty with minimum contribution four
per projection. In both cases these contributions
already exceed the upper bound together.

Only $|N|=4$ remains. All fifteen edges must
have exactly five active frequencies and every
nontrivial frequency meets five edges. Each
of the five nonvanishing patterns therefore
has just one active member of its frequency
pair. By the equality case above each active
sum is $\pm4$ or $\pm8$ times the same lifted
coefficient on $T$. In particular the ratios
are rational, hence unchanged on replacing
the generator by cyclotomic conjugacy. The
five edges at any nontrivial frequency share
a five-primary line by the direction restriction.
Its stabilizer has order at least $5\cdot4$,
so the line is fixed by $G$. Transport back
to one edge now gives proportional centered
functions $F_i$ exactly as for ten points:
the rational ratios and the transport phases
are independent of the five-primary generator.
Disjointness of three nonempty supports again
contradicts this proportionality. This proves
the plane assertion.

\emph{Small stabilizers for a missing plane.}
Choose an origin in the missing plane and write
$U$ for its direction. Group the active frequencies
of one edge by their restriction to $U$. In
each group the sums $B_\lambda(t)$, corrected
by the signs for this change of origin, add
to zero. Indeed these are the Fourier coefficients
on $J_0/U$ of the partial transform on $U$
using one extension of the restriction, and
the value on the identity coset vanishes.
Each nonempty group thus has size at least
two. A single group of two is impossible:
inverting two opposite coefficients gives
support on just two cosets. If $k$ frequencies
are active per edge, we obtain
\[
                  3\le k\le 75|N|/60 .
\]
In particular $|N|\ge3$.

We use the following consequence of transport.
If four or more conjugate edges meet at a
frequency, they share a five-primary line $L$
by the rectangle exclusion above. Its stabilizer
has order at least $4|N|$, hence is $A_4$ or
$G$ and acts trivially on the line and its
lifts. Pulling back the frequency to one edge
by these transports must give distinct active
frequencies there. Indeed a repetition would
give proportional centered functions $F_i$,
impossible in the presence of a third disjoint
support. Even two members of a group of size
two cannot both occur, since their ratio is
a fixed sign for all generators by the missing
plane identity. For $|N|=3$ we have $k=3$
and sixty incidences, forcing at least four
conjugate edges at some frequency, a contradiction.

Suppose $|N|=4$. There are fifteen edges.
If $k=5$ each frequency meets five edges but
the groups have sizes two and three, impossible
by the preceding observation. If $k=4$, no
frequency meets five edges and the average
is four, so all meet four. This excludes the
$1,5,10$ case, since the twenty incidences on
the orbit of five frequencies would have to
be divided equally among fifteen edges. The
four active frequencies on one edge form a
single group, since two pairs are impossible.

Fix a frequency and its four incident edges.
The four pullbacks exhaust that single group.
Consequently there are constants $d_i\ne0$
such that
\[
                   \sum_{i=1}^4 d_i F_i(z)
                      \quad\text{is constant on }\widehat L .
\]
Indeed at every nonidentity $w\in L$ the
missing plane identity gives the same signed
relation on the four coefficients at the
reference edge, using the product of its
chosen three-primary generator with $w$.
The signs and the transport phases are
independent of $w$, yielding the displayed
relation by inversion. The constant is nonzero
by disjointness and nonvanishing. Thus all
five levels are covered, with one support of
size two and three of size one.

The stabilizer of the frequency is a Klein
four group, since the nontrivial frequencies
are transitive in the remaining cases. It
preserves the unique edge with two levels.
In fact it fixes the common line and its
lifts, and a change of leaf generator merely
conjugates the conditional coefficient if
inverted, leaving the support unchanged.
On the fifteen conjugate edges this Klein
four group fixes exactly three and has all
other orbits of length four, since the five
conjugate edge stabilizers each occur three
times and intersect pairwise trivially. An
invariant four-element subset containing a
fixed edge is therefore impossible.

It follows that for $|N|=4$ only $k=3$ remains.
Every nontrivial frequency then meets exactly
three conjugate edges: four are impossible by
the pullback observation and the average is
three. The three active frequencies at an
edge have the same restriction to $U$.

\emph{Three frequencies at a Klein four edge.}
We exclude this last case of order four.
As in the eight-point argument, at least one
component orbit has size fifteen. Thus the
three incident edges at each frequency cannot
belong to a rectangle and share a center.
The side of the center is the same throughout:
the component with fifteen conjugates cannot
repeat. The other component has stabilizer
$A_4$ or $G$, and the leaf determines its edge
in the chosen orbit.

In the $1,5,10$ case take a frequency in the
orbit of ten. The center stabilizer contains
its order-six stabilizer and a Klein four
group, hence is $G$ and has trivial transport.
Transporting the three edges back to one edge
gives at most two different frequencies, since
only two of its three active frequencies belong
to the orbit of ten by counting $10\cdot3$
incidences over fifteen edges. Repetition gives
the same centered proportionality contradiction
as before, valid for either center prime.

Now the frequencies are transitive. Suppose
first that the center has trivial transport.
Fix a frequency and transport its three edges
back to one edge. Again there can be no
repetition, so the three pullbacks exhaust
the active group. The missing plane identity
then gives a constant linear combination of
the three conditional leaf functions with
nonzero multipliers, as for four edges.
The supports partition all levels, and no
other leaf occurs.

More explicitly, let $u$ generate the reference
leaf, and use the three pullback frequencies
$\lambda_i$ at this same leaf. Write $H_i$
for the conditional coefficient at $u$ as a
function of the character on the center, of
prime order $p$. The three supports remain
disjoint in these coordinates, since center
generators and lifts are fixed and the leaf
generators can be chosen compatibly. There
are signs $\epsilon_i$ from the change to an
origin in the missing plane such that
$\sum_i\epsilon_i H_i=C_0$ is constant, by
vanishing of every nonconstant Fourier term.
Thus on its support of size $j_i$ the function
$H_i$ equals $\epsilon_i C_0$. These are the
only frequencies with pure coefficient at $u$,
since all levels are occupied at every frequency
and the leaf determines its edge. Therefore
\[
       \sum_\lambda \frac{15}2 B_\lambda(u)
        =\frac{15}{2p}C_0\sum_i\epsilon_i j_i .
\]
The signed sum is odd since $\sum_i j_i=p$.
Also $(15/p)C_0/2$ is nonzero modulo a prime
above two by the minority subset calculation
on a nonconstant leaf sign. This contradicts
the integral sum identity.

It remains to treat a ternary center with
nontrivial cubic transport and stabilizer $A_4$.
Each of the three five-primary leaves occupies
one level. Fix a leaf generator $u$ and its
three frequencies $\lambda_i$. In the coordinates
of this fixed edge let $z_i$ be their occupied
levels and $P_i$ their nonconstant signs on
the dual of the leaf. The missing plane identity
now says that
\[
       \sum_i\epsilon_i\widehat P_i(u)
                         {\bf1}_{z_i}(z)
\]
is constant on the three levels. If the levels
are distinct, the three signed coefficients
coincide and the preceding odd sum argument
applies with $j_i=1$. Exactly two distinct
levels are impossible since the constant would
be zero but a singleton term survives. Thus
all three levels coincide for this fixed leaf,
and $\sum_i\epsilon_i\widehat P_i(u)=0$.

Apply the involution calculation for eight
points. Again no center or mixed term enters,
and at most two leaves are inverted. Each
inverted leaf contributes, with the same
normalization $\tau^5=1$ as there,
\[
    \frac1{48}\sum_{i=1}^3\lambda_i(y/x_0)
                      (P_i(\eta)-m_i)
\]
to the coefficient at $y$, with $m_i$ the mean
of $P_i$ and $\eta(u)=\ell(\tau)^{-1}$. By powering, $\sum_i\epsilon_i
P_i$ is constant on the five points. Its value
is $1$ or $-1$ since all three signs vary.
After a common sign change there is exactly
one negative sign at every point, partitioning
the five points into three nonempty sets.
If the part containing $\eta$ has size $j$,
the sum of the three absolute deviations is
$4(5-j)/5\le16/5$. Hence each leaf contributes
at most $1/15$ and the combined real correction $\Delta$ satisfies $|\Delta|\le2/15$.
The correction is constant on $X^h$ as before.
Indeed a frequency stabilizer preserves its
three edges, hence fixes each by the orbit
lengths one and four. It thus equals each edge
stabilizer, which equals the leaf stabilizer.
All three frequencies on an inverted leaf are
therefore fixed by $h$ and kill the direction
of $X^h$. The involution bound now fails in
the $1,15$ case since $1/5+8/15<1$. In the
$6,10$ case the right side is at most
$1/3+8/15<1$ for $A=0,1$ and equals
$11/15$ for $A=-1$ as before. Finally $A=2$
would require absolute mean $13/15$, exceeding
$3/5$ since all three levels carry nonconstant
five-point signs. This excludes order four.

\emph{An alternating stabilizer of the missing plane.}
Let $N=A_4$, so $B=N$, and denote its normal
Klein four group by $V$. In the $1,5,10$ case
let $i$ be the fixed letter. Besides $0,e_i$
the orbits are the two sets of four
$e_j$ and $e_i+e_j$ for $j\ne i$, and the six
pairs avoiding $i$. Neither four-point orbit
is a plane, since each sums to $e_i\ne0$.
Thus only the two cases with transitive nonzero
frequencies remain.

On $J_0$ itself the fifteen nonzero vectors
are also transitive, since neither three-cycles
nor five-cycles fix a nonzero vector, as on
the dual. Each vector stabilizer is Klein four.
Consequently $J_0^V$ has four elements and is
the fixed space of every nonidentity element
of $V$, by the same count of stabilizers.
The direction $U$ of the missing plane is
$J_0^V$. Indeed a three-cycle acts transitively
on the three nonzero vectors of $U$, and the
image of $V$ in their permutation group is
a two-group normalized by that cycle, hence
trivial. Each $h\ne1$ in $V$ has
$\operatorname{im}(h-1)=U$ by rank and
$(h-1)^2=0$ on the vector space. Thus $V$
preserves each coset of $U$ in $X$, using
an origin in the invariant missing plane.
A three-cycle permutes the three supported
cosets cyclically, since its linear action
minus the identity is invertible both on
$J_0$ and on the quotient.

In the $1,15$ case the missing plane must be
the singleton together with the $V$-fixed
triple, by the restriction of the fifteen-point
orbit to $A_4$. The remaining orbit is free,
so each supported coset is a single $V$-orbit.
In the $6,10$ case the six-point orbit remains
transitive under $A_4$: its stabilizers in
$A_4$ have order at most two by divisibility.
On the ten points the stabilizers have order
at most three, since $A_4$ has no subgroup
of order six. The missing plane must therefore
be a four-point orbit there, leaving a second
six-point orbit. Each supported coset contains
two points of each six-point orbit by cyclic
symmetry. The two pairs are $V$-orbits since
the order-two stabilizers belong to $V$.

We claim that the coefficient is constant on
each supported coset in both cases. Transport
is trivial on $V$, so only the second case just
considered needs proof. Write $a,b$ for the
two pair values on one coset. On the other
two they are multiplied by the same successive
powers of a cube root $\omega$ from transport
by the three-cycle. In a four-point plane two
disjoint pairs are parallel, and their common
direction cycles through all three directions
of $U$ on passing through the cosets. Thus
for every nontrivial character of $U$ exactly
one supported coset has pair direction in its
kernel. At each of the four extensions of this
character the other two cosets cancel internally,
and the sum is
\[
         \pm 2\ell(\tau_t)\omega^j(a-b)
                    \qquad (j=0,1,2).
\]
If $a\ne b$, these twelve frequencies on each
of five conjugate edges give exactly four such
incidences at every nontrivial frequency by
transitivity. Rectangles are excluded in these
cases, so the four edges share a five-primary
line, fixed by $G$ since its stabilizer has
order at least $4\cdot12$. Pull the four
frequencies back to one edge. Their ratios
are signs times cube roots by the displayed
formula, unchanged on varying the five-primary
generator while fixing the ternary one by
cyclotomic conjugacy. As in the six-point
argument the four centered conditional functions
are proportional, contradicting disjointness.
This proves the claim.

Cancellation now forces $\omega$ to be primitive,
since the three coset values are a nonzero
multiple of $1,\omega,\omega^2$. Only the
three nontrivial frequencies trivial on $U$
survive, each giving eight times a lifted
coset coefficient up to sign: the signs on
the three cosets isolate one value against
the other two. Hence exactly one of the five
conjugate edges occurs at each nontrivial
frequency. Its ternary line has stabilizer
$A_4$, since a globally fixed line would have
trivial transport and the five-primary lift
cannot supply the cubic character.

\emph{Additional lines at an alternating edge.}
Call the unique incident edge from this orbit
at a nontrivial frequency its designated edge.
There must be another edge at every such
frequency. Otherwise by transitivity each has
only its designated edge. Neither side could
have another active line even from pure terms:
a conditional coefficient on a line of degree
zero would be constant nonzero, excluding the
designated line on that side by disjointness.
The trivial frequency has no outside terms.
Inversion would thus restrict all supported
odd coordinates to components on lines with
stabilizer $A_4$ or $G$. Both stabilizers fix
their respective lines pointwise by generation
by three-cycles. No involution can then invert
a nonidentity supported odd coordinate, since
it would stabilize each of its nontrivial
component lines. This contradicts the fixed
point bound in \eqref{eq:quinttetinvolutionfiber}.

Thus we have a star with at least two leaves,
since rectangles are excluded. Let $p$ be its
center prime and $q$ the other prime. Write
$L$ for the center and take a generator $u$
of the designated leaf. At a fixed frequency
$\lambda$ the function
\[
       H(z)=\frac q2\sum_{w\in L}B_\lambda(uw)z(w)
                           \qquad(z\in\widehat L)
\]
vanishes at some level and is nonzero at another,
by disjointness and the presence of both edges.
Here only $L$ is active on the center side by
the simultaneous direction restriction. At each
nonzero level the value is, up to sign, the
sum of one or two distinct $q$th roots by the
minority subset calculation. Hence it survives
reduction modulo any prime above two. In
particular $15B_\lambda(uw)/2$ cannot belong
to $2R$ for every $w\ne1$ in $L$, since then
$H$ would be constant after reduction.

This excludes the $6,10$ case. Indeed each of
the two six-point orbits in the fiber gives a
full orbit of size thirty, so $30c$ is integral.
For $w\ne1$ the eightfold coefficient formula
above gives $15B_\lambda(uw)/2$ equal up to
sign to $60$ times a lifted coefficient, in
$2R$ as claimed.

Even in the $1,15$ case the center cannot be
ternary. Suppose it is. At each frequency
the designated five-primary leaf occupies
one or two levels, with the same number
everywhere by transitivity. Transport preserves
these sizes because the character from changing
a center lift merely translates the levels.
No additional leaf can belong to the designated
leaf orbit. Indeed that orbit has size one
or five. In the latter case the frequency
stabilizer is Klein four and fixes the designated
letter, acting transitively on the other four.
At most two additional leaves are available.

If the designated leaf occupies just one level,
its pure coefficient scaled by $15/2$ survives
modulo two. For a fixed such leaf the assigning
frequencies form a single orbit under its
stabilizer, of size three or fifteen. Their
scaled coefficients agree up to signs since
the stabilizer fixes the generator and has
trivial five-primary transport. No other
frequency contributes there. This contradicts
$\sum_\lambda 15B_\lambda(u)/2\in2R$.
If the designated leaf occupies two levels,
there is a unique additional leaf, occupying
one level. Apply the same argument to this
equivariant assignment instead. Its orbit size
divides fifteen and is one, five or fifteen.
In the last case only one frequency contributes,
so no transport assertion is needed. This
again contradicts the sum identity.

Consequently in the alternating case only
the $1,15$ case with a five-primary center
and at least two ternary leaves remains.

\emph{Counting inverted ternary levels.}
We finish the alternating case by counting
pairs consisting of a nontrivial frequency
and a level of its five-primary center.
At each level the conditional sign is constant
or depends on exactly one ternary leaf. The
frequency stabilizer $V_\lambda$ is Klein four
and fixes each occupied leaf individually.
Indeed it stabilizes the center, whose stabilizer
is $A_4$ or $G$ and fixes its generators and
lifts. Transport thus leaves each level in
place. More explicitly, in the conditional
coefficient at a transported leaf generator
the phase from its lift and the affine sign
are independent of the center power, so the
nonzero levels are unchanged. Disjointness
then gives the assertion.

Fix an involution $h$ and let $V$ be the unique
Klein four group containing it. If $h$ inverts
an occupied ternary line, its stabilizer contains
$V_\lambda$ and cannot be $A_4$ or $G$ since
these fix their lines pointwise. Thus it is
$V_\lambda=V$. There are exactly three such
candidate frequencies, namely those with
stabilizer $V$. At each of them at least one
level belongs to the designated leaf, which
cannot be inverted. Among the at most twelve
remaining frequency-level pairs each occupied
leaf is inverted by at most two involutions of
$V$, by the action on a cyclic group of order
three. The counts for the three involutions
are equal by conjugation under the normalizer
$A_4$, which preserves this family of frequencies
and the designation. Hence at most eight pairs
have a leaf inverted by $h$.

No five-primary component can be inverted, so
only pure ternary powers need be added to the
fixed points in \eqref{eq:quinttetinvolutionfiber}.
For each inverted ternary line use the same
odd square-root normalization as for inverted
five-primary leaves, now giving $\tau^3=1$
and trivial restriction to $C_M$. Both powers
then use the multiplier of the underlying $y$.
For a generator $u$ of the line, its contribution
to the coefficient at $y$ is
\[
 \sum_{j=1}^2 c_{y,u^j}
  =\frac1{16\cdot5}
     \sum_{(\lambda,z)}
       \lambda(y/x_0)
       \bigl(P_{\lambda,z}(\eta)
                 -\operatorname{mean}(P_{\lambda,z})\bigr),
 \qquad \eta(u)=\ell(\tau)^{-1},
\]
where the sum runs over pairs occupied by this
line and $P_{\lambda,z}$ is the corresponding
ternary sign. Indeed averaging over the five
levels gives the pure Fourier coefficients,
and inversion on the line with the constant
term omitted gives the displayed difference.
Each difference has magnitude at most $4/3$.
Summing over inverted lines thus contributes at most
$8\cdot(4/3)/80=2/15$ at each fixed point.
The involution identity would give
$1\le 1/5+4\cdot2/15$, a contradiction.

We conclude that a twelve-point mixed fiber
requires $|N|=6$, since a five-cycle cannot
preserve the four missing points.

\emph{Excluding the order-six stabilizer.}
We finish the twelve-point case. Let $\mathcal D$
be the orbit of ten edges with stabilizer
$N\simeq S_3$. Recall that $3\le k\le7$ active
frequencies occur at a reference edge $e$.
This set is $N$-stable by transport and powering.
Each component line has stabilizer $N$ or $G$
by maximality. Thus each component either
determines its edge in $\mathcal D$ or is
common to all ten. In particular three edges
of $\mathcal D$ cannot be part of a rectangle,
since that would require a repeated component
on each side, with neither component constant.
Whenever two or more of these edges occur in
a star, its center is fixed by $G$, with trivial
action on its generators and lifts.

We note a consequence for any such star
at a frequency $\lambda$. For each incident
edge $g_i e$ of $\mathcal D$ consider the
$N$-orbit of $g_i^{-1}\lambda$ on the reference
edge. If two orbits agree, the two elements
$g_i$ can be adjusted on the right by elements
of $N$ to give identical pullbacks. Transport
a common generator of the reference leaf by
these adjusted elements. Since the center and
its lifts are fixed, the conditional coefficients
of the two transported generators as functions
on the center dual have proportional centered
parts: for every nonidentity center power the
two coefficients differ by the same phase,
from the leaf lift and affine change of origin.

Thus the two functions differ after rescaling
by a constant. It cannot be zero by disjointness
and nonvanishing, so the supports partition all
levels. In particular this repetition is impossible
with a third incident edge. It is also impossible
if the frequency stabilizer exchanges the two
edges, since their supports then have equal
size and the center has odd order. The support
size is independent of the leaf generator by
powering the conditional sign coefficients.

In the transitive cases a three-cycle acts freely
on the nonzero frequencies, so $k=3$ or $6$.
Each frequency meets $10k/15$ edges of
$\mathcal D$, necessarily in a star since
rectangles are excluded. For $k=6$ the four
edges give at most two pullback orbits, a
contradiction. For $k=3$ the two edges give
the same pullback orbit. The Klein four
frequency stabilizer exchanges them since
it cannot lie in an order-six edge stabilizer.
This is again impossible.

In the five-letter case write $I$ for the
two letters preserved as a set by $N$, and
$J$ for the complementary triple. On the
frequencies negative on four letters the
$N$-orbits have lengths two and three according
as the omitted letter belongs to $I$ or $J$.
If $r$ of these frequencies occur at $e$, each
of the five frequencies meets $10r/5=2r$
edges of $\mathcal D$. Hence $r\le2$ by the
five-edge bound. Equality would give four
edges in a star with only one pullback orbit.
Thus $r=0$.

On the frequencies negative on two letters
the orbits are $I$, the three pairs in $J$,
and the six cross pairs. Indeed the permutations
of $J$ act on $I$ by their sign, and the
stabilizer of a letter in $J$ can interchange
the letters of $I$. Each of the ten frequencies
now meets $k$ edges, so $k\le5$. As $k\ge3$,
only the triple with or without the singleton
is possible. This gives at least three edges
in a star with at most two pullback orbits,
the final contradiction.

Thus under the rank-four hypotheses with
two-primary part $J_0$, every mixed fiber
has at least thirteen points.

\emph{Mixed fibers with at most three missing points.}
In fact every mixed fiber fills $X$. Suppose
its size $s$ is thirteen, fourteen or fifteen.
If the $k$ active frequencies span an affine
space of dimension $r$ in the dual, translation
by any vector annihilating the differences of
these frequencies multiplies the coefficient
function by a common sign, by Fourier inversion.
Hence $2^{4-r}$ divides $s$. Thus $k\ge r+1$
is at least five for odd $s$ and at least four
for $s=14$. Since
\[
                  (60/|N|)k\le75 ,
\]
we have $|N|\ge4$. The order-six argument
just given applies unchanged, since it used
only $3\le k\le7$ and the two frequency actions.

We record a useful criterion for the other orders.
Whenever at least four conjugate edges meet
a frequency, they form part of a star with
five-primary center by the rectangle exclusion
for four conjugate edges. Its stabilizer has
order at least $4|N|$, hence is $G$ in our
range. The pullback argument for order six
therefore requires at least as many distinct
$N$-orbits of active frequencies at the reference
edge as there are meeting edges. Indeed only
the trivial action on the center and its lifts
was needed to align two pullbacks.

If $|N|=4$, then $k=4$ or $5$. Some frequency
meets at least $k$ conjugate edges by averaging
over the fifteen nontrivial frequencies. Thus
all $k$ frequencies at the reference edge are
fixed by $N$. This is impossible since even
one involution has only three nonzero fixed
frequencies: its affine fixed set has four
points by the table and its linear part minus
the identity has the same rank on dualizing.

Let $N=A_4$, so $B=N$. No supported point
can be fixed by $N$, since a size-five orbit
contributes at least twelve over each of eight
projections. In the $6,10$ case the orbit sizes
under $N$ are $6,4,6$ as above, so at most
three points cannot be omitted unless none
are omitted. In the five-letter case both
fixed points must be missing, leaving the
two four-point orbits and the six-point orbit
intact. This contributes at least
\[
           8(60/20+60/20+60/30)=64
\]
by the full orbit denominators. In the $1,15$
case the orbit sizes are $1,3,12$, so only
$s=15$ remains. The dual nonzero frequencies
split into orbits of sizes three and twelve
under $N$, by the same Klein four stabilizer
count as on the fifteen points. Thus $k\ge5$
forces $k\ge12$. The five conjugate edges
give at least sixty incidences, contradicting
the four-edge criterion since there are only two
possible pullback orbits.

All remaining orders are divisible by five.
A five-cycle has only one fixed point, so the
missing set must be a singleton and $k\ge5$.
For $N=G$ the only possible support without
a singleton is a single fifteen-point orbit
or the union of the five- and ten-point orbits.
The first contradicts cancellation by trivial
transport and the second already contributes at
least $8(60/5+60/10)$.

For $|N|=5$ or $10$ a five-cycle acts freely
on nonzero frequencies, so $5\mid k$. If
$|N|=5$, then $k=5$, giving sixty incidences
but only one pullback orbit. If $|N|=10$,
then $k=5$ or $10$, and the latter gives
sixty incidences with at most two pullback
orbits. Both sixty-incidence cases fail the
four-edge criterion.

Finally suppose $|N|=10$ and $k=5$. Both
component stabilizers are $N$ or $G$ by
maximality, so three conjugate edges cannot
belong to a rectangle and any repeated
component is fixed by $G$. The five active
frequencies form one orbit under $N$. In the
five-letter case they must therefore lie in
one $G$-orbit. If it has size five, each
frequency there meets six edges, exceeding
the bound of five. If it has size ten, each
meets three edges in a star with just one
pullback orbit, impossible. In the transitive
cases each frequency meets two edges in a star,
since rectangles are excluded. Its Klein four
stabilizer interchanges them, since four does
not divide ten. The two equal pullback orbits
would therefore partition the odd number of
center levels into equal parts, again impossible.
This proves the assertion.

\emph{Full fibers and small frequency sets.}
We now show that every mixed edge must have
$N$ Klein four and $k=2$ or $3$. First $N=G$
is impossible: a full fiber either includes
a singleton or has a size-six orbit contributing
ten over each of eight projections. For $A_4$
a fixed point is again too expensive, and in
the $6,10$ case the three orbits contribute at least
$8(60/30+60/20+60/30)=56$, impossible since
$60C\ge4$ and pure points are required.
The arguments for orders five and ten used
only $k>0$, divisibility by five and the edge
bound, so apply without change.

Order six requires $k\le2$ by the order-six
argument, and in fact $k=1$: only the five-letter
case allows fewer than three, and the sole
invariant two-element set there consists of
the two four-letter subsets omitting a letter
of $I$. It gives four edges per frequency in
that orbit, which is impossible. Order four
requires $k\le3$ as before. For order three
the incidence bound gives $k\le3$. Equality
forces four conjugate edges somewhere, hence
a five-primary center with stabilizer $A_4$
or $G$, acting trivially on its lifts. Four
pullbacks to three frequencies are impossible.

If $k=2$, the two frequencies must be fixed
by a three-cycle, forcing the five-letter case.
There is just one invariant two-letter subset,
so a four-letter frequency occurs. The twenty
conjugate edges then give at least four
incidences somewhere on the orbit of five,
again impossible. At order two, $k\le2$ and
equality gives sixty incidences with only two
pullbacks available. Here the five-primary
center at four conjugate edges has stabilizer
of order at least eight, and order ten is
excluded as in the eight-point argument by
the equivariant assignment to an orbit of
six lines. The remaining orders twelve and
sixty give the same contradiction. Finally
order one requires $k=1$.

\emph{A single frequency forces a product.}
Suppose $k=1$ at a mixed edge. At its unique
frequency $\lambda$ every mixed generator $t$
of that edge satisfies
\[
 B_\lambda(t)=\pm16\ell(\tau_t)c_{y,t},
 \qquad \frac{15}2 B_\lambda(t)\in2R
\]
by inversion and the orbit denominator. This
edge cannot lie in a star with another edge,
by the conditional coefficient reduction used
for the alternating stabilizer. Nor can it lie
in a rectangle: the rectangle formula gives
on each edge a product of two nonconstant
sign coefficients divided by two up to sign.
After scaling by $15/2$ this is up to sign
a product of minority sums on three and five
points, nonzero modulo every prime above two.
Hence this is the only edge at $\lambda$ and
no other line is active, since a line of degree
zero would exclude the active line on its side.

Write the sign on the two dual lines as
$S(x,z)$ and put $E=(1-S)/2$. Its mixed
Fourier coefficients vanish after reduction
modulo a prime above two, since they are
$-B_\lambda(t)/2$ and fifteen is odd.
Inverting over the two lines in the residue
field gives
\[
 E(x,z)+E(x,z_0)+E(x_0',z)+E(x_0',z_0)=0
                     \pmod{2}
\]
for any base levels $x_0',z_0$, since each
remaining term depends on at most one variable.
The four entries are integers, so this is an
ordinary parity identity. Exponentiating with
base $-1$ gives $S(x,z)=P(x)Q(z)$ for two
nonconstant signs, for instance $P(x)=S(x,z_0)$
and $Q(z)=S(x_0',z)S(x_0',z_0)$.

It follows that $60c_{y,t}$ is an algebraic
unit. Indeed up to a root of unity it equals
$15B_\lambda(t)/4$, a product of the two
minority sums. Each is a root of unity or a
root of unity times $1+\zeta$ for a primitive
fifth root $\zeta$, a unit by $\Phi_5(-1)=1$.
Thus $B$ is trivial: any nonidentity element
of prime order in $B$ fixes a point of $X$
by the fixed-point counts, and that point
is supported since the fiber is full. Its
orbit size $m$ is a proper divisor of sixty,
so $60c=(60/m)(mc)$ cannot be a unit.

Furthermore the $60/|N|$ conjugate edges
must have distinct frequencies, forcing
$|N|\ge4$. Since $N/B$ embeds in the multiplier
group of a cyclic group of order fifteen and
$B=1$, only order four remains among the
possibilities above. All fifteen nontrivial
frequencies therefore occur exactly once and
are transitive. The five-primary line assigned
to each is the only active line on that side.
Its pure coefficient scaled by $15/2$ is a
unit: the ternary mean is $\pm1/3$ and the
other factor is the five-point coefficient.
As in the rectangle argument each assigned
line occurs at one, three or fifteen frequencies,
with equal scaled coefficients up to signs
at a fixed generator. This contradicts the
integral sum identity modulo two, excluding
$k=1$ and proving the asserted restriction.

\emph{Closing the rank-four case with no additional
two-primary ratios.}
We prove that at a square $a$ the averaged condition
suffices for induction if $\dim J_0=4$ and the
Sylow two-subgroup of $K$ is $J_0$, with no
assumption on the action on the odd part.
Indeed suppose there is no supported singleton.
A mixed edge is necessary by the prime-power
argument above. Fix its orbit $\mathcal D$ of
fifteen edges. At least one component occurs
on just one edge of $\mathcal D$ since the two
component stabilizers intersect in a Klein four
group and this group lies in a unique $A_4$.

In the five-letter case, the two or three active
frequencies of the reference edge include a
pair interchanged by its Klein four stabilizer.
Indeed on the nonzero frequencies it has one
fixed point, and all orbits of length two are
on two-letter subsets. Thus each two-letter
frequency meets three edges of $\mathcal D$.
They cannot be in a rectangle since one
component never repeats. Their common center
is fixed by $G$: its stabilizer contains both
the order-six frequency stabilizer and a Klein
four group. But the three pullbacks belong to
one orbit under the reference edge stabilizer.
This contradicts the aligned pullback argument.

In either remaining case, every nonzero frequency
meets $k\ge2$ edges of $\mathcal D$. All the
edges at that frequency form a star, including
any from other orbits. By transitivity its
center prime $p$ is independent of the frequency.
Write $q=15/p$. The center stabilizer contains
an edge stabilizer properly, hence is $A_4$
or $G$. It fixes the center pointwise, and its
transport on lifts is trivial on every Klein
four subgroup since the transport has odd order.
In particular the frequency stabilizer
$V_\lambda$ preserves every center level and
hence every occupied leaf individually. Here
we use disjointness of the supports of conditional
coefficients as in the count of inverted ternary
levels. No other line is active on the center
side by the simultaneous direction restriction.

Fix an involution $h$ and let $V$ be its Klein
four group. No center component can be inverted.
Any inverted leaf has stabilizer exactly
$V_\lambda=V$, since the larger possibilities
fix the line pointwise. There are three nonzero
frequencies with stabilizer $V$, forming a set
$\mathcal L$. Let $n$ count the occupied levels
over these three frequencies, with multiplicity
in the frequency, so $0<n\le3p$. Each occupied
pair of frequency and level contributes to at
most two inversion counts among the three
involutions in $V$. Conjugation by the normalizer
permutes these involutions transitively and
preserves the family being counted, even if
it translates center levels. Consequently the
set $\mathcal I$ of pairs inverted by $h$ has
size at most $2n/3\le2p$. In particular at
least one occupied pair is omitted.

For each $\lambda\in\mathcal L$ and each
center level $z$ let $P_{\lambda,z}$ be the
conditional sign on the leaf dual, or the
constant sign for an unoccupied level, and
$m_{\lambda,z}$ its mean. Then
$\sum_z m_{\lambda,z}=pB_\lambda(1)$.
Fix $y\in X^h$ and put $s_\lambda=\lambda(y/x_0)$.
These signs are independent of $y$ since the
direction of $X^h$ is the image of $h-1$.
By the inverted leaf calculation, using the
normalized lift for each inverted line and
writing $\eta_{\lambda,z}$ for the resulting
evaluation character on that leaf, we have
\[
 1\le\sum_{y\in X^h}|c_{y,1}+\Delta|,\qquad
 \Delta=\frac1{16p}\sum_{(\lambda,z)\in\mathcal I}
      s_\lambda\bigl(P_{\lambda,z}(\eta_{\lambda,z})
                                  -m_{\lambda,z}\bigr).
\]
Indeed the only outside contributions are pure
leaf powers. Averaging over the $p$ center levels
and inverting on the leaf gives the difference
from the mean, with the same involution multiplier
as at the underlying fixed point. This gives a
single real correction on all four fixed points.
Each difference has magnitude at most $2(q-1)/q$,
so $|\Delta|\le(q-1)/(4q)\le1/5$.

For a strict upper bound, each summand is at
most $1-s_\lambda m_{\lambda,z}$. This majorant
is nonnegative on all levels and strictly
positive at every occupied level, including
one omitted from $\mathcal I$. Hence
\[
 16\Delta < 3-\sum_{\lambda\in\mathcal L}
                         s_\lambda B_\lambda(1).
\]
The three frequencies together with the trivial
one are exactly the annihilator of the direction
of $X^h$: they are the nonzero $h$-invariant
frequencies and the trivial one. Orthogonality
and $B_1(1)=1$ give
\[
  1+\sum_{\lambda\in\mathcal L}s_\lambda B_\lambda(1)
       =4T,\qquad T=\sum_{y\in X^h}c_{y,1}.
\]
Thus $-1/5\le\Delta<(1-T)/4$.

For clarity put $D(u)=\sum_{y\in X^h}|c_{y,1}+u|$.
The fixed-point counts and the rank-four table
give the following endpoint values:
\[
\begin{array}{c|c|c|c}
 \text{row and parameter}&T&(1-T)/4&D(-1/5)\\ \hline
 1,15&1/5&1/5&3/5\\
 6,10\quad A=-1&1/15&7/30&11/15\\
 6,10\quad A=0&1/5&1/5&3/5\\
 6,10\quad A=1&1/3&1/6&7/15\\
 6,10\quad A=2&7/15&2/15&13/15
\end{array}
\]
Indeed the first row uses one zero and three
copies of $1/15$, the others two copies each
of $A/6$ and $(1-A)/10$. At the upper endpoint
all four shifted coefficients are nonnegative,
so $D((1-T)/4)=1$. Convexity gives $D(\Delta)<1$,
contradicting the involution inequality. The
result follows from the singleton argument.
It leaves open larger quadratic rank and
additional two-primary ratios in rank four.

\emph{Splitting off fixed two-primary factors.}
The same implication holds if the Sylow two-subgroup
of $K$ is $J_0\times Z$ with $G$ fixing $Z$
pointwise. We allow arbitrary exponent on $Z$.
Write $K=J_0\times Z\times O$ with $O$ odd.
As before assume there is no supported singleton.
Choose lifts $\rho_z$ of $z\in Z$, with $\rho_1=1$.
They are fixed by $G$: the map $g\mapsto
\rho_z^g/\rho_z$ is a homomorphism into $D$
and $G$ is perfect. Write $c_{y,z,t}$ relative
to $\gamma_y\rho_z\tau_t$ with the quadratic
and odd lifts used above.

First the cancellation over $X$ extends to
every nonidentity pair $(z,t)$. Indeed evaluate
$W$ at the sign character on $J_0$ used for
\eqref{eq:quinttetoddcancel}, allowing arbitrary
characters on $Z\times O$. The mean of the
resulting signs is $\sum_y c_{y,1,1}=1$ by
\eqref{eq:quinttetrootfiber}, since the normalized
square roots in the support lie in $X$ by
definition of $J_0$. Thus every sign is one
and inversion proves the cancellation.

For each $\xi\in\widehat Z$ specialize the group
algebra on $Z$ by evaluation at $\xi$, putting
\[
         c^\xi_{y,t}=\sum_z c_{y,z,t}
                               \ell(\rho_z)\xi(z).
\]
The specialized element still squares to one,
since evaluation is multiplicative. Its coefficients
are $c^\xi_{y,t}$ times the same quadratic sign
and odd lift factor as before. Thus all sign
evaluations, Parseval under every embedding and
the sum and cancellation identities hold for
this array. The orbit denominators and transport
laws also persist: adjoining a fixed $z$ changes
neither the index stabilizer nor the transport
phase, and the extra factors are roots of unity.
A supported singleton cannot appear by summation,
since each of its original indices would be fixed.
We may replace $O$ separately for each $\xi$ by
the subgroup generated by its surviving odd
coordinates, as every character of that subgroup
extends by adjoining generators and taking roots.

It remains to recover the involution bound for
one specialization. Fix $h$ and put
\[
 Z_*=\{z\in Z[2]:\rho_z^2\in D^2\}.
\]
This is a subgroup since changing a lift changes
the square by a square in $D$. For $z\in Z_*$
normalize $\rho_z^2=1$. For each odd $t$ inverted
by $h$, normalize $\tau_t^h=\tau_t^{-1}$ by
the odd square-root construction. Its restriction
to $C_M$ is trivial. The condition
$x(hx)=x_0^2$ requires $y\in X^h$, $z^2=1$
and $ht=t^{-1}$. For these indices the norm
pullback of $\theta_x$ is $d_h(y)\rho_z^2$, where
\[
        d_h(y)=\gamma_y^h/\gamma_y\in D[2].
\]
Indeed $\rho_z^h=\rho_z$, $\tau_t\tau_t^h=1$ and
$\gamma_y^2=\nu_P$. The ratio lies in $D$ since
$hy=y$ in $\Lambda$, and its square is
$\nu_P^h/\nu_P=1$.

The factor $d_h=d_h(y)$ does not depend on
$y\in X^h$. The action of $G$ on $J_0$ is faithful,
since a trivial action gives a supported
singleton. Thus $G\subset\mathrm{GL}_4(\mathbf F_2)\cong A_8$.
Under this isomorphism the transvections are the
$105$ involutions of cycle type $2^4$. A subgroup
isomorphic to $A_5$ has orbits of sizes
$5,1,1,1$ or $6,1,1$ on eight letters, so its
involutions have type $2^2$. Hence $h$ has two
Jordan blocks of size two on $J_0$, and
$J_0^h=(h-1)J_0$. For $y,y'\in X^h$ write
$y/y'=k^h/k$ and choose a lift $\kappa$ of $k$.
Then $\gamma_y/\gamma_{y'}=\kappa^h\kappa^{-1}e$
with $e\in D$, and
\[
   \frac{d_h(y)}{d_h(y')}
   =\frac{(\kappa^2)}{(\kappa^2)^h}=1,
\]
since $\kappa^2\in D$ is fixed by $G$, and $e^h=e$, as $G$ fixes $D$ pointwise.

The square condition in
\eqref{eq:quinttetinvolutionfiber} therefore
requires $z\in Z_h$, where
\[
  Z_h=\{z\in Z[2]:d_h\rho_z^2\in D^2\}.
\]
This set does not depend on the lifts, and it is
empty or a coset $z_0Z_*$. If it is empty, no
index satisfies the conditions and
\eqref{eq:quinttetinvolutionfiber} reads $1=0$,
which is impossible. Otherwise rescale
$\rho_{z_0}$ by an element of $D$, which keeps it
fixed by $G$, so that $\rho_{z_0}^2=d_h^{-1}$.
For $z=z_0z'$ with $z'\in Z_*$ use the lift
$\rho_z=\rho_{z_0}\rho_{z'}$, which is fixed by $G$.
This is allowed since $c_{y,z,t}\ell(\rho_z)$ does
not depend on the lift. For $z'\in Z_*$ the norm
pullback of $\rho_{z'}|_{C_M}$ is one, so by
reciprocity $\rho_{z'}|_{C_M}$ factors through
$\langle h\rangle$. Denote its value at $h$ by
$\alpha_{z'}$.

Let $m_y$ denote the multiplier of the index
$yz_0$ in \eqref{eq:quinttetinvolutionfiber},
computed with the lift $\gamma_y\rho_{z_0}$ and set
to zero when the conditions fail. It has modulus
zero or one. The multiplier at $yz_0z't$ is then
$m_y\alpha_{z'}$ for $z'\in Z_*$ and $ht=t^{-1}$.
Moreover $\psi=\alpha/\ell$ is a character on
$Z_*$. Indeed the discrepancy between the
product of two normalized lifts and the lift
of the product belongs to $D[2]$. It evaluates
trivially under $\ell$ since $a$ is a square,
and restricts trivially to $C_M$ since for the
inclusion $\iota:C_M\to C_P$ we have
$N_{P/F}(\iota u)=N_{M/F}(u)^2$.

Average uniformly over all extensions $\xi$
of $\psi$ to $Z$. For such $\xi$ and $z=z_0z'$,
\[
   \alpha_{z'}=\frac{\ell(\rho_z)\xi(z)}
                    {\ell(\rho_{z_0})\xi(z_0)} .
\]
For $z\notin z_0Z_*$ the average of
$\xi(z)\xi(z_0)^{-1}$ is zero by orthogonality
on $Z/Z_*$. Thus the involution identity becomes
\[
  1=\mathop{\rm Avg}_{\xi}\
     \frac{1}{\ell(\rho_{z_0})\xi(z_0)}
     \sum_{y\in X^h}m_y\sum_{ht=t^{-1}}c^\xi_{y,t}.
\]
The factor $(\ell(\rho_{z_0})\xi(z_0))^{-1}$ has
modulus one, as $\ell$ and $\xi$ take values in
roots of unity. For $Z_h=Z_*$ take $z_0=1$, with $\rho_{z_0}$ the rescaled lift of $1$ (not $\rho_1=1$).
In particular one specialization satisfies
\[
       1\le\sum_{y\in X^h}
                   \left|\sum_{ht=t^{-1}}c^\xi_{y,t}\right|.
\]
This is precisely the inequality needed above.
To make the dependence explicit, the rank-four
table uses only the action on $X$, the coefficient
sum, orbit integrality and the Fourier signs.
The strict fixed-point bounds therefore still
require an inverted nonidentity odd coordinate,
as used to force the factors three and five
in the odd order. The mixed-fiber counts use
the sign, transport and denominator properties
just verified. In the inverted leaf arguments
the displayed inequality gives the same common
correction by summing all inverted powers before
taking absolute values. In particular no equality
of the involution sums for all specializations
is required. These arguments give the same
contradiction for the chosen $\xi$, proving the
extension. The direct product hypothesis here
does not follow merely from trivial action on
the quotient by $J_0$ without a splitting argument.

\emph{Detecting a fixed complement.}
Write $K_2$ for the Sylow two-subgroup and
assume $G$ acts trivially on $Q=K_2/J_0$.
We continue in rank four with faithful linear
action, using additive notation for these groups.
In the five-letter case the fixed complement
exists automatically. In the other cases the
obstruction is a homomorphism from $Q/2Q$ to
a plane over $\mathbf F_2$, which we describe
explicitly.

Each coset $Y$ of $J_0$ in $K_2$ is an affine
$G$-space with the same linear action. It has
at most one fixed point since $J_0^G=0$. If
every coset has one, these points form the
required subgroup by uniqueness. The orbit
count in the rank-four table applies to $Y$
independently of any coefficient assumptions.
In the five-letter model a three-cycle fixes
four vectors on $J_0$ and hence four points
on $Y$: an affine fixed point exists by taking
the affine sum of a three-cycle orbit of odd
length. But in a $6,10$ action it fixes just
one point. Thus each $Y$ has a fixed point,
and the preceding induction result applies.

For a direct criterion valid in both models, choose
two distinct subgroups $C_1,C_2$ of order five.
Write $s_i(Y)$ for the unique $C_i$-fixed point
in $Y$, which exists since a generator minus
the identity is invertible on $J_0$. Each $s_i$
is a homomorphic section of $K_2\to Q$ by
uniqueness. Its values are fixed by the whole
normalizer of $C_i$. These two normalizers
intersect in a group of order two. Indeed there
are six subgroups of order five, with normalizers
of order ten, and $C_1$ acts freely on the other
five since their normalizers have a unique
subgroup of order five. Thus the first normalizer
acts transitively on those five with stabilizer
of order two. Write $h$ for the common involution.
The difference
\[
      \partial:Q/2Q\longrightarrow J_0^h,\qquad
      \partial(Y\bmod 2Q)=s_1(Y)-s_2(Y)
\]
is well defined since $2J_0=0$. The target has
dimension two by the involution count. The
normalizers generate $G$ since a proper subgroup
containing one has order ten. Hence $\partial$
vanishes at a coset precisely when that coset
has a $G$-fixed point. In particular
\[
       K_2/(J_0+K_2^G)\simeq\operatorname{im}\partial .
\]
Every coset with nonzero obstruction has orbit
sizes $6,10$.

\emph{Sharpness for abstract actions.}
For the action transitive on nonzero vectors
the plane bound cannot be reduced by the module
structure alone. We give the details to separate
this obstruction from the arithmetic restrictions
on the support. The five planes $J_0^V$ for the
five Klein four subgroups partition the nonzero
vectors, since each vector stabilizer is exactly
one such subgroup. Choose two planes as coordinate
summands. The other three are graphs of invertible
maps between them, with pairwise invertible
differences. Use one graph to identify the two
summands. The other maps are then the two
fixed-point-free permutations of the three
nonzero vectors of a summand, namely $A,A^2$
for $A^2+A+1=0$. Thus we can view $J_0$ as
$\mathbf F_4^2$ with these five planes as its
lines, letting a primitive element act by $A$
on each summand.

The additive automorphisms preserving every
one of these lines are precisely the nonzero
scalars. Indeed preservation of the axes and
the diagonal gives the same linear map on each
summand, and preservation of the graph of $A$
forces it to commute with $A$, hence to be
$\mathbf F_4$-linear. As $G$ permutes the lines
it normalizes this scalar group of order three
and centralizes it by perfection. Thus $G$
acts linearly over $\mathbf F_4$, with determinant
one again by perfection, and preserves the
alternating determinant pairing $b$.

On $J_0$ put $f(x_1,x_2)=x_1x_2$. Its polar
form is $b$. Consequently for each $g$ there
is a unique $d_g\in J_0$ with
\[
          f(g^{-1}x)-f(x)=b(d_g,x)^2 .
\]
Indeed the difference is additive and homogeneous
of degree two, so its unique square root is a
linear functional. Invariance of $b$ gives
$d_{gr}=d_g+g d_r$. There is no $v$ with
$d_g=gv-v$ for all $g$, since then
$f(x)+b(v,x)^2$ would be invariant. A degree-two
homogeneous function constant on all nonzero
vectors must vanish by scaling, contradicting
its nonzero polar form.

Now act on the additive group
$J_0\oplus\mathbf F_4$ by
\[
             g(x,t)=(gx+t d_g,t).
\]
The cocycle identity verifies the action.
For every $t\ne0$ a fixed point would give
the forbidden $v=x/t$ in characteristic two.
Thus the obstruction is injective on the
four-element quotient in this abstract example.
This construction makes no assertion that
such an action occurs for the character ratios
of the averaged condition.

\emph{Concentration of the pure two-primary terms.}
Continue to assume that $Q$ has trivial action
and the nonzero vectors of $J_0$ are transitive,
with no supported singleton. Use $s_1$ to write
$K_2=J_0\oplus s_1(Q)$ as abelian groups.
We show that outside $X$ all supported indices
with trivial odd coordinate belong to at most
one coset $Y_u=Xs_1(u)$, writing the action
on indices multiplicatively. If present, $u$
has order two, $Y_u$ has orbit sizes $6,10$,
and its two orbit totals, after a common change
of phase, are $1,-1$ in some order.

Choose a lift $\rho_u$ of $s_1(u)$, with
$\rho_0=1$. For $g\in G$ the quotient
$\rho_u^g/\rho_u$ maps into $J_0$ and hence
has square in $D$. These squares form a
homomorphism in $g$, since $D$ is fixed,
so are trivial by perfection. Transport of
$\gamma_y\rho_u$ therefore differs from the
chosen lift at the new index only by $D[2]$.
In particular the coefficients relative to
these lifts are constant on each orbit in
$Y_u$. Denote them after multiplication by
$\ell(\rho_u)$ by $a_{y,u}$. This absorbs the
common phase, leaving only the fixed quadratic
sign in the coefficients of $W$. For $u\ne0$
their sum over $y$ vanishes by the sign average
used for a fixed complement: that average uses
only an abelian direct product decomposition.

Each $Y_u$ has type $1,15$ or $6,10$ by the
three-cycle count. For $u\ne0$ the former
gives zero throughout by cancellation since
the singleton is absent. In the latter write
the totals as $\alpha_u,-\alpha_u$, in order
of increasing orbit size, and put $\alpha_u=0$
for the former type. The orbit denominators
make $\alpha_u$ an algebraic integer. A nonzero
class contributes at least $1/6+1/10=4/15$ in the
unscaled average of Parseval over embeddings,
by the integral norm. Since $X$ already
contributes positively, there are at most
three such classes. By Fourier inversion of
the signs the coefficients at an element of
order $d$ belong to $\mathbf Q(\zeta_d)$
and conjugation by a unit power carries them
to the coefficients at the corresponding power.
For $u\ne0$ of order $d$ each $j+s_1(u)$,
$j\in J_0$, has order $d$, and odd powering
leaves $j$ unchanged. Hence all generators of
$\langle u\rangle$ occur if one does. It follows
that $d=2$ or $4$.

Fix a nontrivial frequency $\lambda$ of $J_0$
and set
\[
 b_\lambda(u)=\sum_y\lambda(y/x_0)a_{y,u}.
\]
For each character $\xi$ of $Q$ we have
\[
 \left|\sum_u b_\lambda(u)\xi(u)\right|\le1
\]
by averaging the signs over the odd dual,
absorbing the fixed quadratic sign as usual.
The inequality still holds with the sum
restricted to any subgroup of $Q$, for every
character there, by averaging over extensions.
For a supported $u\ne0$ one has
$b_\lambda(u)=\pm8\alpha_u/15$. Indeed the
character sum on the six-point orbit has
constant magnitude over nonzero frequencies
by transitivity up to affine signs. Its square
is $(16\cdot6-6^2)/15=4$ by Parseval, and
the complementary sum is its negative.
In particular
\[
             |b_\lambda(0)|+\frac8{15}|\alpha_u|
                           \le1
              \qquad(\operatorname{ord}(u)=2),
\]
by both characters of the order-two subgroup,
since the two coefficients are real.

If $u$ has order four, $\alpha_u$ is a nonzero
Gaussian integer and $b_\lambda(-u)$ is the
conjugate of $b_\lambda(u)$. On the cyclic
subgroup compare the two evaluations with
$\xi(u)=z$ and $-z$ for $z=1,i$. Their difference
is $4\operatorname{Re}(zb_\lambda(u))$ and
has magnitude at most two. Both components
of $b_\lambda(u)$ thus have magnitude at most
$1/2$, impossible since one is at least $8/15$.

For order two the nonzero $\alpha_u$ are
ordinary integers, hence $\pm1$ by the bound,
which also gives $|b_\lambda(0)|\le7/15$.
If two distinct nonzero classes occur, restrict
to the group of order four they generate.
When the third nonzero class is absent,
the two independent signs can be chosen to
add both magnitudes to $|b_\lambda(0)|$,
exceeding one. When all three occur, choose
a character making the signs of the three
nonconstant terms coincide: multiplying the
three original signs gives the required common
sign, and the two generators can be assigned
accordingly. The magnitude is at least
$(24-7)/15>1$. This proves concentration.

Finally any surviving $u\ne0$ satisfies
$\rho_u^2\notin D^2$, since otherwise a normalized
supported square root outside $X$ would occur.
In particular this class cannot contribute
directly to \eqref{eq:quinttetinvolutionfiber}:
a fixed index there would require the square
condition on its lift, and an index in $Y_u$
has square $\bar\nu_P$, so the necessary
product condition already forces it to be fixed.

\emph{The signs prescribed by an involution.}
We return to arbitrary $K_2$ in faithful rank
four. The exact lift condition in the involution
identity yields a restriction on entire families
of sign evaluations. Write $\sigma$ for the
character of $J_0$ defined by applying $\ell$
to quadratic lifts. Then
\[
                  W(\chi)=1
        \qquad(\chi\in\widehat K,\ \chi|_{J_0}=\sigma).
\]
Indeed the average over these extensions is
one by \eqref{eq:quinttetrootfiber}, and each
evaluation is a sign. This uses no splitting.

For an involution $h$ put
\[
 L_h=\{k\in K:\text{some lift }\delta\in\Gamma
                      \text{ satisfies }\delta^h\delta=1\}.
\]
This subgroup contains $(h-1)K$ by taking
ratios of conjugate lifts. For each such
$\delta$ its restriction to $C_M$ factors
through $\langle h\rangle$ by the norm formula
and reciprocity, with value $\epsilon_\delta(h)$
at $h$. Thus
\[
            \beta_h(k)=\epsilon_\delta(h)/\ell(\delta)
\]
is a character on $L_h$. Indeed two permitted
lifts differ by $D[2]$, trivial both under
$\ell$ and on $C_M$ as above, and products
of permitted lifts are permitted. Moreover
\[
      L_h\cap J_0=(h-1)J_0=J_0^h,\qquad
      \beta_h|_{J_0^h}=\sigma|_{J_0^h}.
\]
The first equality chain follows from inversion
on $L_h$, exponent two on $J_0$ and equality
of image and kernel of $h-1$ in rank four.
For the second assertion take the ratio of
an $h$-conjugate quadratic lift to the original
lift. It restricts trivially to $C_M$ and is
itself quadratic.

An index $x$ in $x_0K$ is eligible for
\eqref{eq:quinttetinvolutionfiber} precisely
when it has a lift $\gamma$ with
$\gamma\gamma^h=\nu_P$. Indeed the square
condition allows division by a square root
in $D$, and conversely the exact product
makes the norm pullback of $\theta_x$ trivial.
Choose one contributing index $x_*=x_0k_*$
and such a lift $\gamma_*$. The eligible set
is exactly $x_*L_h$. For $\chi|_{L_h}=\beta_h$,
averaging $W(\chi)$ over those extensions
after multiplication by $\chi(k_*)^{-1}$ gives
\[
 \mathop{\rm Avg}_{\chi|_{L_h}=\beta_h}
       W(\chi)\chi(k_*)^{-1}
      =\ell(\gamma_*/\gamma_0)\epsilon_*(h)^{-1},
\]
where $\epsilon_*(h)$ is the value of
$\theta_{x_*}$ on $h$ for this lift. Indeed
orthogonality retains precisely the eligible
indices. With lifts $\gamma_*\delta$ the
remaining factors $\ell(\delta)\beta_h(k)$
are $\epsilon_\delta(h)$, and the involution
identity gives the formula. The average has
modulus one, so every summand equals it.

By compatibility on $J_0^h$ we may impose
$\chi|_{J_0}=\sigma$ simultaneously. Since
$W(\chi)=1$ on this family, $\chi(k_*)$ is
constant there. The characters trivial on
$J_0L_h$ therefore annihilate $k_*$, proving
$k_*\in J_0L_h$. In particular some $y_h\in X$
is eligible, even if its coefficient is zero.
It lies in $X^h$ by the product condition, and
then all of $X^h=y_hJ_0^h$ is eligible. Using
$y_h$ in place of $x_*$ and determining the
constant on the simultaneous extensions gives
\begin{equation}\label{eq:quinttetinvolutionsigns}
 W(\chi)=\lambda(y_h/x_0)
 \quad\text{if}\quad
 \chi|_{L_h}=\beta_h,\qquad
 \chi|_{J_0}=\sigma\lambda,\qquad
 \lambda\in\widehat J_0^{\,h}.
\end{equation}
Every indicated pair of restrictions extends,
since an invariant $\lambda$ kills $(h-1)J_0$.
This formula retains the exact subgroup $L_h$:
inversion modulo $D$ alone would not justify
the square condition.

\emph{Transport of the two-primary frequencies.}
Suppose again that $Q$ has trivial action
and the nonzero vectors of $J_0$ are transitive.
For every nonzero frequency $\lambda$, its
Klein four stabilizer fixes every extension
of $\lambda$ to $K_2$. Indeed for any of its
involutions $h$ every coset of $J_0$ in $K_2$
has an $h$-fixed point by the affine orbit
counts. Hence $(h-1)K_2=(h-1)J_0$, annihilated
by the extensions. A chosen extension can
therefore be transported consistently over
the orbit of $\lambda$. Here the frequency
is taken after absorbing the fixed quadratic
sign, so in evaluating $W$ one multiplies the
extension by $\sigma$ extended trivially on
$s_1(Q)$.

For any fixed two-primary evaluation character
the resulting element on $O$ still has sign
evaluations and coefficients integral after
multiplication by sixty, by summing the original
coefficients against roots of unity. Thus the
conditional one-line bounds at each odd prime
continue to apply. For a two-primary character
as in \eqref{eq:quinttetinvolutionsigns} on
$J_0$ and $L_h\cap K_2$, its odd sign function
is prescribed on all extensions of $\beta_h$
from $L_h\cap O=\{t\in O:ht=t^{-1}\}$, the
last equality following from odd square-root
normalization. This argument does not supply
the separate orbit denominators after inversion
of a family of independently transported
frequencies.

\emph{Comparing two involutions.}
Under the same trivial action on $Q$ and
transitivity on nonzero vectors, there is a
$G$-fixed character $\gamma$ in $\Gamma$ with
\[
                 \gamma^2=\nu_P,\qquad
                 \bar\gamma\in x_0 K_2 .
\]
We do not claim that its coefficient is nonzero.

Choose distinct involutions $h,r$ in one Klein
four group $V$. Write $U_0=J_0^V=J_0^h=J_0^r$.
We first verify that $\beta_h$ and $\beta_r$
agree on $L_h\cap L_r$. On the odd part take
a lift of odd order inverted by both. Indeed
if $\tau$ is any odd-order lift then both
$\tau\tau^h$ and $\tau\tau^r$ lie in $D$.
Their ratio is trivial: $hr$ carries $\tau$
to itself times the ratio or its inverse,
and applying $hr$ twice squares this odd-order
factor since $D$ is fixed. Dividing $\tau$
by the odd square root of the common product
gives the required lift. Both restriction
signs are then one.

On the two-primary part let $k$ belong to
the intersection. Its image in $Q$ has order
dividing two, and $k^2$ is fixed by $G$ since
all translates of $k$ differ by elements of
$J_0$. Thus $k^2\in J_0^G=\{1\}$, so $V$
fixes $k$. Its coset $kJ_0$ consequently has
a $G$-fixed point $z$: the alternative $6,10$
has no $V$-fixed point since neither stabilizer
order is divisible by four. Write $k=zj$ with
$j\in U_0$. Both characters agree at $j$ by
the preceding restriction calculation. Since
$z\in L_h\cap L_r$ and every lift of $z$ is
$G$-fixed by perfection, a lift inverted by
$h$ is quadratic and inverted by both. Its
two restriction signs agree by conjugacy of
$h$ and $r$ in $G$, transporting their fixed
fields and the restricted character together.
This proves compatibility.

The common extensions $\chi$ to $K$ therefore
exist, and their restrictions to $J_0$ are
$\sigma\lambda$ with $\lambda$ trivial on
$U_0$, hence invariant under both involutions.
By \eqref{eq:quinttetinvolutionsigns} they all
give $\lambda(y_h/y_r)=1$. Varying $\chi$ by
every character trivial on $L_hL_r$ shows that
$y_h/y_r\in L_hL_r$ by finite character duality.
As the ratio belongs to $K_2$, its factorization
can be taken in the respective two-primary
parts. In particular the two eligible cosets
\[
           y_h(L_h\cap K_2),\qquad y_r(L_r\cap K_2)
\]
meet in some $x$. Write $x=x_0 k$ with $k\in K_2$.
The product condition for $h$ implies that $k^2$
maps to the identity in $Q$, since $h$ fixes
$Q$ and $hx_0/x_0\in J_0$. Again $k^2=1$.
Thus $x^2=\bar\nu_P$ and both involutions fix
$x$. The affine space $xJ_0$ is $G$-stable and
contains a $V$-fixed point, so has a $G$-fixed
point $x'$. The ratio $x'/x$ lies in $U_0$,
preserving eligibility. Choose an eligible
lift $\gamma$ of $x'$ for $h$. Every lift of
this fixed index is invariant by perfection,
so $\gamma\gamma^h=\nu_P$ gives the assertion.

In particular, when $X$ has orbit sizes $6,10$,
the element $k'=x'/x_0$ has order two and a
quadratic lift $\gamma/\gamma_0$. The coset
$k'J_0$ has no fixed point, since otherwise
division of $x'$ by that point would give a
fixed point of $X$. Thus the obstruction
$\partial$ must already be nonzero on the
image in $Q$ of ratios admitting quadratic
lifts. Moreover the entire coset $x'J_0$ has
zero coefficients: all its indices admit
normalized square roots and every supported
such index lies in $X$. This explains why
existence of the invariant lift alone does
not finish the singleton argument.

\emph{The three restrictions at a Klein four group.}
Retain the hypotheses of the comparison and
recenter at the invariant lift by putting
$W'=U/\Phi(\gamma)$. Let $\epsilon$ be the
value at $h$ of the character
$(\gamma|_{C_M})/\nu_M$ of $\langle h\rangle$.
This sign is independent of the involution
by conjugacy. The unit-modulus averaging argument
with $\gamma$ in place of $\gamma_*$ now gives
\[
                 W'(\chi)=\epsilon
          \qquad\text{whenever }\chi|_{L_h}=\beta_h .
\]
Indeed the index of $\gamma$ is eligible and
the averaging factor from the change of origin
is removed by division. The argument only
requires that the eligible coset contain this
index, even if its coefficient vanishes.

Write $L_{h,2}=L_h\cap K_2$ and denote its
image in $Q$ by $R_V$ for $1\ne h\in V$.
This image is the same for all three involutions
by conjugation and trivial action on $Q$.
It lies in $Q[2]$, and $L_{h,2}$ consists of
$h$-fixed elements of order dividing two, since
their squares lie in $J_0^G$ as above. Its
kernel over $R_V$ is $U_0$. Use additive notation
on $K_2$ and define the homomorphism
\[
    p_h:R_V\longrightarrow J_0/U_0,\qquad
    p_h(u)=j+U_0\quad\text{if }j+s_1(u)\in L_{h,2}.
\]
Thus $p_h(u)$ records the entire fixed plane in
that coset: one fixed point and all translates
by $U_0$ exhaust the four fixed points.

Extend $\sigma$ trivially across $s_1(Q)$,
calling the extension $\widetilde\sigma$.
On $L_{h,2}$ the quotient
$\beta_h/\widetilde\sigma$ descends to a
character $\kappa$ of $R_V$, independent of
$h$. To verify independence, let $g$ conjugate
$h$ to $r$ in the normalizer of $V$. A permitted
lift $\delta$ of $j+s_1(u)$ transports to a
permitted lift at $r$ with the same restriction
sign. The ratio $\delta^g/\delta$ is quadratic:
its square belongs to $D$ and these squares
form a homomorphism on $G$ as for $\rho_u$.
Its $\ell$-value is therefore $\sigma$ of the
difference of the two indices in $J_0$. This
sign cancels in the quotient, proving the claim.

Fix a nontrivial $\lambda$ trivial on $U_0$,
viewed also as a character of $J_0/U_0$.
On $K_2$ write the evaluation character as
\[
      \chi_2(j+s_1(u))=\sigma(j)\lambda(j)\xi(u),
                   \qquad \xi\in\widehat Q .
\]
The exact restriction for $h$ is now
\[
       \chi_2|_{L_{h,2}}=\beta_h|_{L_{h,2}}
       \quad\Longleftrightarrow\quad
       \xi|_{R_V}=\kappa\,(\lambda\circ p_h).
\]
Each distinct prescription admits $|Q|/|R_V|$
extensions, and different prescriptions have
disjoint extension sets.

Put $e=\dim_{\mathbf F_2}\partial(R_V)$, using
the natural map to $Q/2Q$ in this notation.
For distinct $h,r$ the kernel of $p_h-p_r$
is precisely the kernel of $\partial$ on $R_V$.
Indeed equal fixed planes give a $V$-fixed
point and hence a $G$-fixed point of the coset,
and the converse follows from that common point.
For $e=0$ all three prescriptions coincide.
For $e=2$ every difference is surjective onto
$J_0/U_0$, so the three prescriptions are
pairwise distinct. For $e=1$ choose $u$ outside
the common kernel. The three $p_h(u)$ are
distinct in the four-element plane. A nonzero
linear functional takes one value twice and
the other once on any such triple. As the
pairwise differences vanish on the common
kernel of index two, this gives exactly two
prescriptions, one shared by two involutions.

Finally the odd restrictions are simultaneously
soluble. On the odd-order lifts of $O$ define
\[
      \ell_V(\tau)=
          \left(\prod_{g\in V}\ell(\tau^g)\right)^{1/4},
\]
taking the unique odd-order fourth root. This
is an invariant character agreeing with $\ell$
on the odd part of $D$. Thus $\ell_V/\ell$
descends to a character $\eta_0$ of $O$. On
a lift of odd order inverted by $h$ the numerator
is one, so $\eta_0$ agrees with $\beta_h$ on
$L_h\cap O$ for all three involutions.
Consequently for every prescription met by
$\xi$ the odd sign function
$\eta\mapsto W'(\chi_2\eta_0\eta)$ equals
$\epsilon$ throughout $\widehat O^{\,h}$ for
each associated $h$. Indeed the annihilator
of the inverted subgroup is exactly that fixed
character group, since $(h-1)O$ equals the
inverted subgroup by bijectivity of squaring
on $O$. In particular the three fixed-character
conditions need not all apply to the same
two-primary evaluation.

\emph{Parity excludes the $6,10$ affine action.}
Although the three prescriptions can differ,
their odd means can be compared. We use the
original origin $x_0$ and $W$, retaining the
assumptions that $G$ fixes $Q$ pointwise, the
nonzero vectors of $J_0$ are transitive and
there is no supported singleton. Fix $V$ and
a nontrivial $\lambda$ killing $U_0=J_0^V$.
For every $\xi\in\widehat Q$ use the character
$\chi_2$ above and form the sign
\[
             F_\xi(\eta)=W(\chi_2\eta_0\eta)
                         \qquad(\eta\in\widehat O).
\]
We first verify that $F_\xi$ is $V$-invariant
even when $\xi$ meets none of the prescriptions.

Indeed expand $S$ using the lifts
$\gamma_y\rho_u\tau_t$ with $y\in X$, $u\in Q$,
$t\in O$ and odd-order $\tau_t$. A term with
relative coefficient $c_{y,u,t}$ contributes
\[
       c_{y,u,t}\lambda(y/x_0)\ell(\rho_u)
                         \xi(u)\ell_V(\tau_t)\eta(t)
\]
after division by $\Phi(\gamma_0)$ and evaluation.
The two copies of the quadratic sign cancel.
For $1\ne h\in V$, the two-primary index
$ys_1(u)$ moves within its affine coset by
an element of $U_0$: this coset has an $h$-fixed
point and $(h-1)J_0=U_0$. Thus the $\lambda$
factor is unchanged. The transported two-primary
lift differs from the chosen one by $D[2]$,
as proved for the pure terms. The discrepancy
on the odd lift is in the odd part of $D$ and
its value at $a$ cancels against the change of
$\ell_V(\tau_t)$, since $\ell_V$ is invariant
and agrees with $\ell$ there. Transport therefore
only replaces $\eta(t)$ by $\eta(ht)$ in this
sum, proving the invariance.

Now for each $1\ne h\in V$ choose $\xi_h$
meeting its prescription, allowing different
choices for different involutions. By
\eqref{eq:quinttetinvolutionsigns},
$F_{\xi_h}(\eta)=\lambda(y_h/x_0)$ on
$\widehat O^{\,h}$. Elsewhere the characters
come in pairs with equal signs. Each pair
changes the sum from the constant-sign sum
by zero or by $\pm4$, and $|O|$ is odd. Hence
in the rationals with odd denominators
\[
       \operatorname{mean}(F_{\xi_h})
                   \equiv\lambda(y_h/x_0)\pmod4 .
\]
On the other hand for every $\xi$ the mean is
$\sum_u b_\lambda(u)\xi(u)$, unaffected by
translation by $\eta_0$. By pure two-primary
concentration this differs from $b_\lambda(0)$
by zero or by $\pm8/15$. In particular the
residue modulo four is independent of $\xi$.
Since the two signs have distinct residues,
$\lambda(y_h/x_0)$ is independent of $h$.

This holds for all three nontrivial characters
of $J_0/U_0$. They separate its points, so the
three fixed planes $X^h=y_h U_0$ coincide.
Their points are fixed by $V$, impossible in
the $6,10$ case. Thus only the $1,15$ case can
remain. In this case we may take the fixed index
as origin, even though its coefficient is zero:
it belongs to $X$ and admits a normalized lift.
Then $b_\lambda(0)=-1/15$ at every nontrivial
frequency, and every odd mean belongs to
\[
                    \{-1/15,\ 7/15,\ -9/15\}.
\]
All three numbers are congruent to one modulo
eight in the rationals with odd denominators,
so even the divisibility obtained when all
negative signs come in free $V$-orbits would
not by itself eliminate this case.

\emph{Four-dimensional sign restrictions.}
Continue in the $1,15$ case with fixed origin.
Fix the odd evaluation character arbitrarily.
The resulting coefficients on $K_2$ are integral
after multiplication by four. Indeed they are
integral after multiplication by sixty by the
orbit denominators and after multiplication by
$|K_2|$ by inversion of signs. The assertion
follows by B\'ezout. Consequently the normalized
Fourier coefficients of the sign on any translate
of a subgroup of $\widehat K_2$ are also integral
after multiplication by four: restriction groups
the original coefficients with root-of-unity
weights.

For a subgroup of exponent two these
normalized coefficients are rational, hence in
$\tfrac14\mathbf Z$. On any affine binary
four-space the number $n_-$ of negative values
is therefore even, since the mean is $1-n_-/8$.
More generally the binary indicator of negative
values on any affine binary space of characters
has polynomial degree at most three. In binary
coordinates the multilinear coefficient on a
set of variables is the sum modulo two over
the corresponding coordinate subspace, by
expanding the polynomial and summing each
monomial. For four or more variables partition
that subspace into four-dimensional translates
to obtain zero.

We apply the parity assertion with $V$ as above.
Choose $h\ne1$ in $V$ and choose the section
$s_1$ using a subgroup of order five normalized
by $h$. Such a subgroup exists by conjugacy of
involutions and the order-ten normalizer. Then
$s_1(Q)$ is fixed pointwise by $h$, so $p_h=0$.
For $\lambda\in\widehat J_0$ write
\[
 F_{\lambda,\xi}(\eta)=W(\chi_2\eta_0\eta),
 \qquad \chi_2(j+s_1(u))=\sigma(j)\lambda(j)\xi(u).
\]
For every $\eta\in\widehat O^{\,h}$ and every
$\xi$ the four signs with $\lambda$ trivial
on $U_0$ form a character of the plane
$D_V=\widehat{J_0/U_0}$. In fact the sixteen
signs have even negative count, and those
outside $D_V$ occur in equal pairs under $h$.
For this last assertion the transport calculation
for $F_\xi$ applies with $\lambda$ replaced
by $h\lambda$ on transport: both the origin
and the section are now fixed by $h$ and the
quadratic lift discrepancies disappear as before.
The fixed frequencies are precisely $D_V$.
The trivial frequency gives one, so the product
of the other three signs is one, exactly the
character condition on this plane.

\emph{Filling the missing prescription.}
Put $R_0=\ker(\partial|_{R_V})$. We claim that
\[
 F_{\lambda,\xi}(\eta)=1
 \quad\text{for all }\lambda\in D_V,\quad
 \eta\in\widehat O^{\,V},\quad
 \xi|_{R_0}=\kappa|_{R_0}.
\]
Indeed the prescriptions for any nontrivial
$\lambda$ give the value one since the origin
is fixed and can serve as $y_h$ in
\eqref{eq:quinttetinvolutionsigns}. The three
maps $p_h,p_r,p_{hr}$ for $V=\langle h,r\rangle$
vanish on $R_0$ by the difference-kernel
calculation and $p_h=0$. The possible characters
$\xi|_{R_V}/\kappa$ in the claim therefore
range over $\widehat{R_V/R_0}$. For dimension
$e=0$ or $1$ the prescriptions already exhaust
these possibilities at every nontrivial
$\lambda$.

For $e=2$ both $p_r$ and $p_{hr}$ induce
isomorphisms from $R_V/R_0$ to $J_0/U_0$, as
does their sum. The three prescribed characters
after dividing by $\kappa$ are
\[
        1,\qquad \lambda\circ p_r,\qquad
                        \lambda\circ p_{hr}.
\]
The omitted fourth character is
$\lambda\circ(p_r+p_{hr})$. As $\lambda$ runs
over the three nontrivial frequencies of $D_V$,
these omitted characters are distinct. For
fixed $\xi$ at most one of the three signs
therefore remains undetermined. Since $\eta$
is fixed by $h$, the character condition just
proved forces that sign to be one also. This
proves the claim on the common fixed locus.
For $\eta$ fixed only by $h$ the character
condition still holds, but the prescriptions
from the other two involutions need not apply.

\emph{One prime on a single involution's fixed locus.}
Keep the $h$-fixed section and let $\xi$ extend
$\kappa|_{R_0}$. For $p=3$ or $5$ fix the
character on the other primary components of
$O$ at a $V$-fixed value in the translated
coordinates $\eta$. Vary the $p$-component
over $\widehat O_p^{\,h}$. For the three
nontrivial $\lambda\in D_V$ the resulting
signs have the following possibilities:
\begin{itemize}
\item all three are one,
\item one is one and the other two are the
same nonconstant sign on a single line,
\item for $p=5$ all three vary on the same
line. On the two inverse pairs of nonidentity
levels two different signs are respectively
the unique positive sign.
\end{itemize}
In both nonconstant cases the line lies in
$O_p$, is fixed pointwise by $h$ and is inverted
by both other involutions. The signs on it
are even and equal one at the identity level.

Indeed first allow the entire dual $\widehat O_p$.
By the conditional one-line bound, each nonconstant
sign factors through evaluation on a line of
order $p$, uniquely determined by its nonconstant
Fourier support. This sign is $V$-invariant by
the transport calculation since the other
coordinates are fixed. The line is thus stable
under $V$. If $V$ acted trivially there, every
level would already be attained by a $V$-fixed
character: extend the level arbitrarily, multiply
its four translates and take the unique fourth
root in the odd character group.

This would
make the sign identically one by the common
fixed locus result. Hence $V$ acts through
inversion with kernel generated by one of
its involutions. A character fixed by either
inverting involution has identity level on
this line. Conversely all levels occur on the
fixed locus of the kernel generator by the
same averaging argument with two translates.
This proves the assertion about individual
lines, including constancy at one on the two
other fixed loci.

The three restricted signs have product one by
the character property on $D_V$. Two varying
on distinct lines would have a product depending
on neither single coordinate alone. More precisely,
all pairs of levels occur by extending from the
span and averaging under $h$. Each nonconstant
sign has a nonzero mean since $p$ is odd, so
their product has nonzero Fourier coefficients
on both separate lines, by multiplying a
nonconstant coefficient of one by the mean
of the other. These lines stay distinct on the
fixed locus by the same surjectivity. The product
therefore cannot equal the third sign. Thus
all variation uses one line. At the identity
the signs are positive. On each inverse pair
they are all positive or exactly two are negative.
For $p=3$ there is just one pair. For $p=5$
there are two, and all three signs vary exactly
when the two negative pairs of signs are distinct.
This proves the list.

There is a joint bound even though the sections
adapted to different involutions need not agree.
Put $M_0=|Q|/|R_0|$ and keep the same fixed
complementary odd coordinates. For each of the
three involutions take a section fixed by it
and count the triples of the second and third
types over the $M_0$ allowed $\xi$. Write $a_p$
and $b_p$ for the respective totals over all
three involutions. Then
\[
             2a_p+3b_p\le3M_0,\qquad
             a_p+b_p\le3M_0(1-2^{-e}).
\]
For the first bound, changing the section adds
a homomorphism $d:Q\to J_0$. On $R_0$ each
section takes the unique globally fixed value:
a global fixed point is in particular fixed
by the chosen order-five group. Thus $d$ is
zero there. At fixed $\lambda$ the very same
two-primary evaluation is obtained by multiplying
$\xi$ by $(\sigma\lambda)\circ d$, preserving
the allowed set. The full prime slice for each
of the $3M_0$ evaluations is consequently the
same in all three counts, and can vary on at
most one involution's fixed locus by the kernel
description. For the second bound, in each
adapted section the $M_0/2^e$ extensions of
$\kappa$ on $R_V$ give identically positive
triples by the prescription for that involution.
Neither bound requires that a character fixed
by $h$ on the complementary components be fixed
by $V$ automatically. We have imposed the latter
condition throughout this count.

\emph{Joint variation with positive axes.}
Fix a nontrivial $\lambda\in D_V$ and an
extension $\xi$ of $\kappa|_{R_0}$. Write
$F=F_{\lambda,\xi}$ in the translated odd
coordinates, with identity levels denoted by
zero. Suppose
\[
                       F(x,0)=F(0,z)=1
\]
on the ternary and five-primary axes respectively.
Then the mean $-9/15$ is impossible. At mean
$-1/15$ the negative set has the following form.
There is a center line of prime order $p$ and
for each nonzero center level $s$ a leaf line
$L_s$ of the other prime order $q$. At level
$s$ the sign is negative exactly when the
character on $L_s$ is nontrivial.

Indeed the odd sign is nonconstant by the mean
list. The conditional one-line bounds leave
only the two indicated primes. Both axes being
positive, there must be a mixed term, since
otherwise the two separate summands would
both be constant. The direction restriction
and rectangle formula apply to this individual
sign: their proofs use the one-line property,
the sign evaluations and integrality of sixty
times each Fourier coefficient, all preserved
at fixed two-primary character. A rectangle
is impossible, since setting both ternary
coordinates to zero gives up to sign one of
the two nonconstant five-point signs. Thus
there is a star, with only one active line
on the center side by the degree argument.
For a single edge either endpoint may be used,
as a degree-zero active line is impossible.

At center level zero the conditional sign is
identically one. At any other level it is one
at leaf level zero and is constant or depends
on one line. Let $n_s$ count the negative levels
on that line, taking $n_s=0$ for a constant
sign. Then
\[
       \frac{1-\operatorname{mean}(F)}2
           =\frac1{15}\sum_{s\ne0} n_s
           \le\frac{(p-1)(q-1)}{15}=\frac8{15}.
\]
This excludes $-9/15$ and gives the stated
equality case, since every $n_s$ must then
equal $q-1$.

Suppose further that $F$ is one on
$\widehat O^{\,h}$ for each nonidentity $h\in V$.
This already implies positivity on both axes:
a varying axis has a line fixed pointwise by
some such $h$, hence all its levels occur on
that fixed locus. The center line is stable
under $V$ by uniqueness on its side. It cannot
be fixed pointwise by $V$. Otherwise every
occupied level has a $V$-stable leaf line.
Some involution fixes that line pointwise as
well, and independent averaging on the two
primary factors realizes a negative value on
its fixed locus.

Thus $V$ acts nontrivially
on the center. Let $h_0$ generate the kernel.
At each occupied level $h_0$ preserves the leaf
line by uniqueness and must invert it, again
by positivity on the fixed locus. Consequently
the negative levels on it occur in inverse pairs.
Also $n_s=n_{-s}$ by transport under either
other involution. In particular if the mean
is $7/15$, the sum is four, so precisely one
inverse pair of center levels is occupied and
each uses one inverse pair of negative leaf
levels.

As an application let $e=0$. Every $\xi$
extending $\kappa|_{R_0}$ then meets all
three prescriptions, since $R_0=R_V$ and all
$p_h$ vanish in the adapted section. The extra
pure two-primary class from the concentration
argument cannot occur. Otherwise its index
$u$ has order two and its torsor has type
$6,10$. Since $X$ has a fixed origin this
means $\partial(u)\ne0$, so $u\notin R_0$.
Among the extensions of $\kappa|_{R_0}$ both
values of $\xi(u)$ occur by character duality
on $Q/R_0$. As $b_\lambda(0)=-1/15$ and
$b_\lambda(u)=\pm8/15$, one choice gives
mean $-9/15$, a contradiction. All the
indicated signs therefore have mean $-1/15$
and the equality pattern above.

\emph{One generator per line excludes zero obstruction
on the inverted subgroups.}
We show that $e=0$ is impossible under the
standing assumption of no supported singleton.
First the image $R_V$ is independent of $V$,
since all involutions are conjugate and the
action on $Q$ is trivial. So is $\kappa$ for
a single fixed section $s_1$, by the transport
calculation for $\beta_h/\widetilde\sigma$,
which used only conjugacy. When $e=0$, over
$R_V$ this section takes the unique globally
fixed values, so $p_h=0$ for every involution
even without adapting the section. Fix one
extension $\xi$ of $\kappa$ to $Q$.

For each nontrivial frequency $\lambda$ let
$V$ be its stabilizer. In the original odd
coordinates put
\[
       E_\lambda(\eta)=\frac{1-W(\chi_2\eta)}2,
       \qquad
       \chi_2(j+s_1(u))=\sigma(j)\lambda(j)\xi(u).
\]
Use the same $\xi$ and section for every
frequency. The four-dimensional parity result
and the identically positive trivial frequency
give $\sum_{\lambda\ne1}E_\lambda(\eta)=0$
modulo two for every $\eta$. Hence the sum
of their Fourier coefficients at each odd
point is zero modulo two, by inversion with
odd denominator. Work in cyclotomic integers
with odd integers inverted, reduced modulo
a fixed prime above two.

We can separate this conclusion by frequency
stabilizer at every mixed point. Indeed, in
the translated coordinates for $V$ the sign
has the equality pattern just proved. Its
center line has stabilizer exactly $V$: it
is preserved by $V$ with nontrivial action,
whereas every larger subgroup containing $V$
acts trivially on a stable line of order three
or five. Each leaf is inverted by the involution
generating the kernel on the center. If two
patterns share a mixed point of Fourier support,
the two component lines are the same. If the
centers agree, their stabilizers agree. If
the centers are interchanged, the involution
inverting the first leaf belongs to the
stabilizer of the second center, and distinct
Klein four groups intersect trivially. Again
the stabilizers agree. Translation multiplies
a Fourier coefficient by a root of unity,
so this argument applies also before translation.

Thus for each $V$ the sum over its three
nontrivial fixed frequencies vanishes modulo
two at every mixed Fourier index. Translate
all three indicators by the same $\eta_0$ for
$V$, preserving this vanishing. Choose once
and for all one generator $v_L$ of each ternary
line and one generator $w_M$ of each five-primary
line. On the translated indicators apply the
linear functional
\[
                 E\longmapsto
                 \sum_{L,M}\widehat E(v_Lw_M)
\]
in the residue field. Its value is one on
every equality pattern. To see this, let $c$
be the chosen center generator of order $p$,
and let $q$ be the leaf prime. At each nonzero
center level $s$ the indicator is the indicator
of a nontrivial character on the assigned leaf
$L_s$. Its Fourier coefficient at the chosen
generator of that leaf is $-1/q$, and it
vanishes at generators of all other leaf lines
by orthogonality. Thus, summing over the center
levels, the displayed functional before reduction
is
\[
             -\frac1{pq}\sum_{s\ne0}s(c)^{-1}
                  =\frac1{15}.
\]
Here $s$ runs through the nonidentity characters
of the center, and the calculation permits
repeated leaves and either choice of center
prime. Reduction gives one as asserted. The
three values therefore sum to one in residue
characteristic two, contradicting the vanishing
at every mixed index.

Consequently in faithful rank four with trivial
action on $Q$ the averaged condition suffices for
induction whenever $\partial(R_V)=0$. This
includes the case $R_V\subseteq 2Q$, with no
requirement that the whole extension split.
Any remaining failure requires a class in
$Q[2]$ represented by an exactly inverted lift
whose coset in $K_2$ has no $G$-fixed point.

\emph{Separating the three signs without vanishing obstruction.}
Keep a single section $s_1$ chosen using an order-five
subgroup and any $\xi$ extending $\kappa|_{R_0}$.
We claim for each $V$ that
\[
           \prod_{1\ne\lambda\in D_V}
                  F_{\lambda,\xi}(\eta)=1
           \qquad(\eta\in\widehat O).
\]
The common fixed locus result applies in this section
too. Indeed the difference from any adapted section
vanishes on $R_0$, so the change in $\xi$ at each
frequency preserves the restriction there.

First, on each mixed edge of an individual sign
one endpoint has stabilizer in $G$ exactly $V$,
and the other has stabilizer meeting $V$ nontrivially.
As before it suffices for the first assertion to find
a $V$-stable endpoint with nontrivial action.
For a star the center is stable, and the kernel
on it contains an involution preserving each leaf
by uniqueness at an assigned center level. If the
center is fixed pointwise, every leaf is stable
under all of $V$. No such leaf can be fixed
pointwise, since then all levels on it and at
its assigned center would be attained together
on $\widehat O^{\,V}$ by averaging. A nonconstant
conditional sign would contradict positivity there.

In a rectangle the unique pure five-primary line
is stable, hence so is the other five-primary line.
Setting $z=w=0$ in the rectangle formula gives
exactly one of $\pm R(x),\pm S(y)$, since
$P(0),Q(0)$ are signs. This restriction is
$V$-invariant, so its unique ternary line is
stable and the other ternary line is stable too.
If both endpoints of an edge were fixed pointwise,
vary its ternary level with the other ternary
level zero. Both equality and inequality of
$R(x),S(y)$ occur, so one can select the branch
using the given five-primary endpoint. Varying
its level now gives a negative sign. All these
choices occur on the common fixed locus, since
on each primary side the two distinct lines
are independent and the prescribed levels
on their span are invariant. Extension followed
by averaging realizes them. This contradiction
proves the assertion for rectangles.

It follows that a mixed index cannot be shared
between two different $V$'s. Its endpoint of
exact stabilizer $V$ would have stabilizer
meeting the second Klein four group nontrivially.
Thus global parity for the $E_\lambda$ again
gives vanishing modulo two of the mixed coefficients
separately for each triple. Translate each triple
by its common $\eta_0$ and let $T_V$ be the sum
of the three translated indicators in the residue
field. With $x,z$ now denoting the full primary
characters, Fourier inversion gives
\[
                T_V(x,z)=T_V(x,0)+T_V(0,z),
\]
since $T_V(0,0)=0$ and only pure and constant
terms remain. Each nonconstant individual axis
restriction uses one stable line with nontrivial
action by the common fixed locus argument.
Hence every nonconstant Fourier index of $T_V$
has line stabilizer exactly $V$. Undoing the
translation preserves this support. Global
parity thus forces each such coefficient to
vanish separately for each $V$. The constant
is zero by evaluation at the translated origin.
This proves the product identity.

\emph{Eliminating the extra two-primary class.}
If that class $u$ occurs, its affine type $6,10$
again gives $u\notin R_0$. Choose two allowed
extensions with opposite values at $u$. For
the first extension let $n_i$ be fifteen times
the negative proportion of the $i$th sign in
one triple. The mean formula gives $n_i=4$ or
$12$, and for the other extension all three
numbers change to $16-n_i$. For either choice
the product identity gives at most two negatives
at each point, and a negative in any one position
requires another. Thus the sum is at most thirty
and each number is at most the sum of the other
two. Three twelves violate the first bound,
and a single twelve violates the second. One
of the two choices has an odd number of twelves,
a contradiction.

Consequently every nontrivial frequency has
odd mean $-1/15$ for every $\xi$. For an allowed
extension the three signs are simultaneously
positive on a proportion $3/15$, and each
specified pair is negative on a proportion
$4/15$. Indeed the three pair proportions
have pairwise sums $8/15$ by the individual
means and the product identity.

\emph{A hyperplane isolates a single frequency.}
In fact, for every $\xi$ extending $\kappa|_{R_0}$
and every quadratic character $\alpha$ of $Q$
trivial on $R_0$, we have
\[
        F_{\lambda,\xi\alpha}=F_{\lambda,\xi}
        \qquad(1\ne\lambda\in D_V).
\]
We first record the linearity of the separation
argument. In the original odd coordinates write
$E_{\mu,\zeta}$ for the indicator previously
denoted by $E_\mu$, displaying the choice of
extension $\zeta$ of $\kappa|_{R_0}$. In any
relation over $\mathbf F_2$ between these indicators
with $\mu\ne1$, the terms belonging to each
frequency stabilizer already sum to zero.
Indeed the mixed support argument concerns each
sign individually and applies to two different
extensions just as to a single extension. Thus
the partial sum for each stabilizer has no mixed
coefficients modulo two. Its translation by the
common $\eta_0$ still vanishes at the origin
by common fixed locus positivity. The two axes
therefore recover it, and the nonconstant terms
on those axes have exact line stabilizer $V$
for the partial sum belonging to $V$. As before
these terms cannot cancel across stabilizers,
and evaluation at the translated origin disposes
of the constant.

Suppose $\alpha\ne1$. Choose a hyperplane
$H\subset\widehat J_0$ meeting $D_V$ in precisely
$\{1,\lambda\}$, by extending a linear functional
on the plane with this kernel. In the fixed
splitting of $K_2$, the characters
\[
        (\sigma\mu,\xi\alpha^i)
        \qquad(\mu\in H,\ i=0,1)
\]
form a translate of a binary four-space, since
the last direction is independent of the three
directions in $H$. Holding the original odd
character fixed and applying four-dimensional
parity gives the identity of functions
\[
       \sum_{1\ne\mu\in H}
            (E_{\mu,\xi}+E_{\mu,\xi\alpha})=0
                        \quad\text{over }\mathbf F_2 .
\]
The trivial frequency contributes zero at both
extensions. Separation for $V$ leaves only the
two terms at $\lambda$, proving the assertion
after translation. This also shows why the
restriction on $\alpha$ matters, since positivity
at the translated origin was used at both extensions.

\emph{Conclusion for trivial action on the quotient.}
At a square $a$, in faithful rank four the averaged
condition suffices for induction if $G$ acts trivially
on $Q=K_2/J_0$. Indeed the preceding reductions
under failure of induction left the $1,15$ action.
Fix one extension $\xi$ of $\kappa$ on all of
$R_V$, common to all the triples. For any
$1\ne h\in V$ the map $p_h$ vanishes on $R_0$,
since $s_1$ selects the globally fixed point
there. Hence $\lambda\circ p_h$ extends to a
quadratic character $\alpha$ of $Q$ trivial on
$R_0$. Indeed $R_V\cap 2Q\subseteq R_0$
because $\partial$ factors through $Q/2Q$.
The character thus defines a linear functional
on the image of $R_V$ in $Q/2Q$, which extends
to that whole vector space. Now $\xi\alpha$
meets the prescription for $h$. By
\eqref{eq:quinttetinvolutionsigns} and the fixed
origin, $F_{\lambda,\xi\alpha}$ is one on
$\widehat O^{\,h}$. The hyperplane argument
transfers this conclusion to $F_{\lambda,\xi}$
for all three involutions at once.

Each of these signs has mean $-1/15$, so each
has the equality pattern with positive axes.
For the three translated indicators at $V$ the
product identity says their sum modulo two is
zero. Yet the functional summing one mixed
coefficient per pair of lines takes value one
on each of them, giving a sum of one. This
contradiction finishes the proof for arbitrary
$\partial(R_V)$.

\emph{Size and lifting restrictions on a moving quotient.}
Continue at a square $a$ in rank four and suppose
the averaged condition holds but induction fails. Then
\[
   \dim_{\mathbf F_2} Q/2Q\ge4,\qquad |K_2|\ge256.
\]
Indeed the action on $Q$ is nontrivial by the
preceding conclusion. The kernel of reduction
of $\operatorname{Aut}(Q)$ on $Q/2Q$ is a
two-group. Filter it by the conditions
$(g-1)Q\subseteq 2^iQ$ for $i\ge1$. Successive
quotients inject by $g-1$ into the additive
homomorphisms from $Q$ to $2^iQ/2^{i+1}Q$,
since the product of two differences maps
into $2^{2i}Q$. The filtration terminates.
Thus simplicity forces faithful action on
$Q/2Q$, giving the dimension bound by the
order-five criterion and the size bound by $|J_0|=16$.

The intersection $J_0\cap2K_2$ is zero or all
of $J_0$. Indeed an invariant proper nonzero
subspace and its quotient would both have
dimension below four, so a five-cycle would
act trivially on both and its square would act
trivially on $J_0$. In the zero-intersection
case the exact sequence
\[
 0\longrightarrow J_0\longrightarrow K_2/2K_2
       \longrightarrow Q/2Q\longrightarrow0
\]
forces at least eight generators. In the other
case at least four cyclic factors have order
at least four, since $(2K_2)[2]$ contains $J_0$.

When $G$ acts transitively on the nonzero
vectors of $J_0$, this second case requires
at least five generators of $K_2$. Otherwise
the four cyclic factors all have order at
least four and $K_2[2]=J_0$. Doubling identifies
$K_2[4]/2K_2[4]$ equivariantly with $J_0$,
so the given action lifts to the free module
of rank four over $\mathbf Z/4$.

To see the contradiction, use the $\mathbf F_4$
description above. Two distinct involutions
in $V$ are upper unipotent in a basis starting
with their common fixed line. Scaling the other
basis vector makes their upper entries $1$
and a primitive element of $\mathbf F_4$.
Thus in binary blocks their upper entries are
$I,A$ with $A^2+A+I=0$. Lift this binary basis
to the free module, which gives a basis since
the determinant is odd. Write the lifted
involutions for $T=I,A$ as
\[
 \begin{pmatrix}
 I+2B_T & \widetilde T+2C_T\\
 2E_T & I+2D_T
 \end{pmatrix},
\]
where the correction blocks are binary and
$\widetilde T$ is any lift of $T$. Squaring
and comparing the upper blocks gives
$TE_T=0$ and $T+B_T T+T D_T=0$ over
$\mathbf F_2$. In particular
$D_T=I+T^{-1}B_T T$. Comparing upper right
blocks in the two orders of multiplication
now gives
\[
 B_I A + A B_I + A
       = I+B_A+A^{-1}B_A A .
\]
Apply $P(B)=\sum_{i=0}^2 A^{-i}B A^i$.
This fixes matrices commuting with $A$,
has image commuting with $A$ and is unchanged
by conjugation by $A$. The left side becomes
$A$ and the right side $I$, a contradiction.

In particular at $|K_2|=256$ in the transitive
case only the elementary abelian group of rank
eight remains. Indeed $Q$ then has exponent
two, so $2K_2\subseteq J_0$ and the alternative
$2K_2=J_0$ would give exactly four generators.
The lifting obstruction is specific to the
transitive action. The five-letter module lifts
by permuting the coordinates in the sum-zero
submodule of $(\mathbf Z/4)^5$, free on the
four differences with the last basis vector.
This module example does not establish that
any such group occurs in the averaged condition.

\emph{Eliminating the elementary group of order $256$.}
Suppose $K_2$ is elementary of order $256$ in
the preceding failure scenario. Both $J_0$ and
$Q$ are faithful binary modules of dimension four.
They are irreducible by the five-cycle argument.
The map sending $k\in K_2$ to the square of a
lift modulo $D^2$ is a homomorphism to $D/D^2$
with trivial target action. It kills $J_0$ and
so factors through $Q$, whence it vanishes.
Thus every $k$ has a quadratic lift. In particular
every supported index in $x_0 K_2$ belongs to
$X$, by the definition of $J_0$. The odd means
are consequently unchanged for all extensions
of any one quadratic frequency.

We prove that $K_2=J_0\oplus Z$ equivariantly.
A splitting over a Klein four group $V$ suffices,
since summing the translates of a $V$-equivariant
section over the fifteen left cosets gives a
$G$-equivariant section in characteristic two.
For each module the linear orbit count gives
the five-letter model or the transitive model.
The five-letter sum-zero module restricts to
the regular module of $V$, by deleting the
fixed letter. A regular quotient splits by
lifting one basis element and translating.
A regular submodule splits by dualizing the
same argument since the permutation basis
identifies the regular module with its dual.

Suppose then that both modules are transitive.
Use the $\mathbf F_4$ description on each,
choosing coordinates so that the elements of
$V$ act in both by
\[
             U_t=\begin{pmatrix}1&t\\0&1\end{pmatrix},
                  \qquad t\in\mathbf F_4 .
\]
Indeed the two additive parametrizations differ
by scaling and possibly squaring, the six
invertible binary maps of the field. A generator
of the order-three complement in the normalizer
can be taken diagonal in both by choosing its
other eigenline as second axis before scaling.
Its eigenvalues are distinct, since conjugation
cycles the three nonidentity elements of $V$.
The diagonal matrices agree since determinant
is one and the ratio of entries specifies the
same action on $t$.

Choose a binary section equivariant under this
order-three group by summing three translates.
For $g$ in the normalizer let $c_g=g s g^{-1}-s$
be its error, a map $Q\to J_0$. It satisfies
$c_{gr}=c_g+g\cdot c_r$ for the conjugation
action on maps. Split each error uniquely into
a linear and a squaring-semilinear part over
$\mathbf F_4$, since every binary map of the
field has the form $x\mapsto ax+bx^2$ by
counting and uniqueness. Both parts separately
satisfy the same identity.

For the linear part $B_t$ at $U_t$, the square
relation makes $B_t$ commute with $U_t$. For
$t\ne0$ this gives equal diagonal entries and
zero lower left entry. All such matrices commute
with every $U_r$, so $B_t$ is additive in $t$.
Conjugation by the order-three generator preserves
the diagonal and cycles the nonzero parameters,
forcing the diagonal to vanish by additivity.
The upper entry scales just as $t$ under that
generator, hence equals $bt$ for a constant $b$.
This error is $U_t D_0 U_t^{-1}-D_0$ for
$D_0=\operatorname{diag}(b,0)$.

The semilinear maps form a regular module over
$\mathbf F_4$ for $V$. Indeed their matrices
transform by $M\mapsto U_t M U_{t^2}^{-1}$.
The translates of the matrix unit in position
$(2,1)$ have entries $t,t^3,1,t^2$ in row
order, giving a basis by polynomial interpolation.
In the resulting function model with translation
action, any error $d_g$ on $V$ is $g\cdot f-f$.
Set $f(x)=d_{x^{-1}}(1)$ for $x\in V$ and apply
the error identity to $x^{-1}g$ to obtain
$f(g^{-1}x)-f(x)=d_g(x)$. Subtracting both
corrections from the section proves the splitting.

\emph{Projection along the moving complement.}
For $z\in Z$ choose a quadratic lift $\rho_z$.
Its $\ell$-value defines a character on $Z$,
since $D[2]$ evaluates trivially at the square
$a$. Use the representatives $\gamma_y\rho_z\tau_t$
as in the fixed complement argument. Evaluate
on $Z$ at this character, giving the array
\[
                 c'_{y,t}=\sum_{z\in Z}c_{y,z,t}.
\]
The two copies of the quadratic sign cancel.
The coefficients at $t=1$ are unchanged by
the support observation above. Sign evaluations,
Parseval and cancellation follow as for a fixed
complement. Transport is unchanged because the
discrepancy in transporting a quadratic lift
of $z$ to one of $gz$ lies in $D[2]$.

Here the orbit denominators must be verified.
For a projected index with orbit size $n$, its
stabilizer acts on the fiber by permutations
with a common phase independent of $z$. If the
sum is nonzero this phase must be one for every
stabilizer element. Thus on each stabilizer orbit
of size $m$ the coefficients coincide, and
$nm$ times that coefficient is integral by the
original orbit denominator. Summing proves
integrality of $n c'_{y,t}$. A projected singleton
with nonzero coefficient would now exhaust
Parseval averaged over embeddings by the integral
norm bound, impossible since the original
nonsingleton terms on $X$ remain.

Finally every $\lambda\in\widehat J_0^{\,h}$
extends invariantly by taking it trivial on
$Z$. The projection also meets the exact
restriction on $L_h\cap Z$. Indeed
$Z^h=(h-1)Z$ by the rank-four involution count
on $Q$, and
\[
        (h-1)K_2\subseteq L_h\cap K_2
                     \subseteq K_2^h=(h-1)K_2 .
\]
On this image $\beta_h$ equals the character
given by $\ell$ on quadratic lifts, by taking
ratios of conjugate quadratic lifts. Hence
\eqref{eq:quinttetinvolutionsigns} applies at the
chosen specialization for all such $\lambda$
and odd extensions of $\beta_h|_{L_h\cap O}$.
Average those evaluations after multiplication
by $\lambda(y_h/x_0)$. Orthogonality over
$\widehat J_0^{\,h}$ retains $y\in X^h$,
and averaging on the odd side retains the
inverted $t$. For their normalized inverted
odd lifts the restriction to $C_M$ is trivial,
so $\ell(\tau_t)\beta_h(t)=1$. We obtain
\[
             1=\sum_{y\in X^h}\sum_{ht=t^{-1}}c'_{y,t}.
\]
This implies precisely the involution inequality
used in the fixed complement proof. All its
other specialized array conditions have just
been verified, yielding the same contradiction.
Thus at order $256$ only the five-letter action
with $K_2\simeq(\mathbf Z/4)^4$ remains possible.

\emph{The order-four permutation lift and its coordinate sums.}
Consider now the remaining case of order $256$.
There is an equivariant identification
\[
 K_2=\{(k_1,\ldots,k_5)\in(\mathbf Z/4)^5:
                         \textstyle\sum_i k_i=0\}
\]
with permutation action. Indeed reduction modulo two
identifies via doubling with the five-letter module
$J_0$. Take a letter stabilizer $A_4$ and its normal
Klein four group $V$. After deleting the fixed
letter the reduced module is regular for $V$.
Lift a basis vector and sum its four translates.
This lifts the vector with ones off the fixed
letter and zero there. Sum the three translates
under an order-three complement to get an
$A_4$-fixed lift with the same reduction.
Its five translates sum to zero since any
nonzero fixed vector would give a nonzero fixed
vector in $J_0$ by taking a suitable multiple.
The five translates generate by reduction modulo
two, since a subgroup generating modulo doubles
also contains all doubles by multiplying by two.
Thus the map from the permutation module sending
the basis to these translates kills the constants
and induces an isomorphism on the sum-zero summand
by order, as five is a unit.

Choose the fixed point of $X$ for $x_0$. Its
normalized lift $\gamma_0$ is fixed by perfection.
There is an equivariant homomorphic choice of
lifts $\rho_k$ of $K_2$ of exponent dividing four.
Indeed the fourth power modulo $D^4$ of any lift
defines an invariant homomorphism to a trivial
module. This is zero, since the five generators
above have the same image with sum zero.
Lift a regular basis generator for $V$ to an
element of exponent dividing four. Its translates
project to a basis over $\mathbf Z/4$ by reduction
modulo two, so they define a $V$-equivariant
section. In additive notation on the lift group,
sum its fifteen translates over $G/V$ and multiply
by three, since $45\equiv1\bmod4$. This gives
the asserted section.

Write $c_{k,t}$ relative to $\gamma_0\rho_k\tau_t$
with the usual odd lifts. Absorb the character
$k\mapsto\ell(\rho_k)$ by using its inverse in
the evaluation of $W$. Thus the signs are
\[
      F_\psi(\eta)=\sum_{k,t}c_{k,t}\psi(k)
                                      \ell(\tau_t)\eta(t),
      \qquad \psi\in\widehat K_2,\quad \eta\in\widehat O.
\]
For each coordinate character $\omega_j(k)=i^{k_j}$
we claim that $F_{\omega_j}$ and $F_{\omega_j^{-1}}$
are identically one. Fix either character $\psi$
and the Klein four group $V$ fixing $j$. For each
nonidentity $h\in V$ the inverted subgroup of
$K_2$ is $(h-1)K_2$, since deleting $j$ gives two
swapped pairs and an inverted pair has entries
$u,-u$. Hence $L_h\cap K_2=(h-1)K_2$ and
$\beta_h$ there is $\ell(\rho_k)^{-1}$ by
equivariance and the ratio of conjugates formula.
Since $\psi$ is $h$-invariant, the two-primary
restriction is met. By \eqref{eq:quinttetinvolutionsigns}
with $y_h=x_0$, after translation by the common
$\eta_0$ from $\ell_V$ the sign is one on all
three fixed loci $\widehat O^{\,h}$. It is also
$V$-invariant in these coordinates by equivariance
of $\rho$ and invariance of $\ell_V$.

The nonzero Fourier support is stable under
the whole letter stabilizer: transporting an
odd lift changes it by a factor in $D$ independent
of $k$, and the character $\psi$ is unchanged.
This support assertion requires no invariance
of $\ell_V$ under the order-three complement.
Both axes are positive by the one-line argument,
since a varying axis line would be fixed pointwise
by some involution in $V$.

If the sign varies,
the positive axes argument forces a star with
a unique center on its primary side, using only
the conditional one-line bounds and rectangle
formula. Its center is stable under $A_4$, so
$V$ acts trivially on it since $A_4$ is generated
by elements of order three and the line has
order three or five. At any center level giving
a varying leaf, that leaf is then stable under
$V$ and fixed pointwise by some involution in
$V$. Averaging extensions under this involution
realizes every leaf level together with the
chosen center level on its fixed locus, a
contradiction. Constant leaf slices are positive
by the center axis. This proves the claim.

The other two powers of $\omega_j$ are trivial
on $J_0=2K_2$, so they too give one by the
root average. Fourier inversion now gives
\[
 \sum_{k:\ k_j=r}c_{k,t}
           ={\bf1}_{r=0}{\bf1}_{t=1}
       \qquad (r\in\mathbf Z/4,\ t\in O).
\]
For example let $C_s$ denote the total pure
coefficient at $t=1$ on the permutations of
a sorted digit tuple $s$. These are single
$G$-orbits since a repeated digit permits a
parity change. Their totals are Gaussian
integers by inversion of signs on indices of
order dividing four and the orbit denominators.
Negating the digits conjugates the total.
Counting digits equal to two in the last display
and summing over the five coordinates gives
\[
  0=2+2A+2\operatorname{Re}
           (C_{00112}+C_{11123}+3C_{11222})
             +2C_{01223}.
\]
Indeed the two quadratic orbits contribute
$4A+2(1-A)$, and the indicated order-four
orbits and their negatives exhaust the remaining
tuples with a digit two, with $01223$ its own
negative up to permutation.

\emph{Nine possibilities for the pure coefficients.}
There is a short finite reduction using only
Gaussian integer arithmetic. Put
\[
 (x,y,z,w)=(C_{01111},C_{11123},C_{00112},C_{11222}),
 \qquad (u,r,v)=(C_{00013},C_{01133},C_{01223}).
\]
The last three totals are real. The coefficients
are constant within each orbit at $t=1$ by
equivariance. Besides the displayed variables
and their conjugates under digit negation,
the only totals are $C_{00000}=0$,
$C_{02222}=A$ and $C_{00022}=1-A$.
The following list is necessary:
\[
\begin{array}{c|rrrr|c}
 A & x&y&z&w&\text{range}\\ \hline
 -1&0&0&0&0&\\
 0&0&-1&b&0& b=-1,0,1\\
 0&0&0&b&0& b=-1,0,1\\
 0&0&bi&-bi&0& b=-1,1
\end{array}
\]
Here $i^2=-1$. To recover the other entries use
\[
 \begin{aligned}
 r&=-2\operatorname{Re}(x+y),\\
 v&=-1-A-\operatorname{Re}(z+y+3w),\\
 u&=-v-2\operatorname{Re}(z+w).
 \end{aligned}
\]
The middle equation is the digit count above.
For the others, inversion over the characters
trivial on $2K_2$ gives zero total at every
nonzero reduction modulo two, since all their
odd means are one. Sum over reductions with
four and two odd digits respectively.

We give the exhaustive calculation.
Parseval on $K$ bounds the sum of squared absolute
pure coefficients by one. Multiplying by sixty
and using the orbit sizes gives
\[
 \begin{split}
 24|x|^2+6|y|^2+4|z|^2+12|w|^2
 +3u^2+2r^2+v^2\\
 {}+12A^2+6(1-A)^2\le60 .
 \end{split}
\]
For each sorted tuple $s$ above let $P_s$ be
its distinct permutations. Run $d$ over the
same sorted tuples and compute
\[
 M_d=\sum_s C_s\,\frac{60}{|P_s|}
                   \sum_{k\in P_s}i^{d\cdot k}.
\]
This is sixty times the odd mean at the character
$k\mapsto i^{d\cdot k}$. These tuples cover the
dual up to permutation since adding a constant
to all entries makes their sum zero uniquely
modulo four. The Gaussian integer $M_d$ is real,
and division by sixty gives an average of signs
over an odd number of characters. Thus
$|M_d|\le60$ and $M_d\equiv4\pmod8$, since
the reduced numerator and denominator are odd.
The two coordinate orbits require $M_d=60$
at $01111$ and $03333$.

The table is obtained by the following finite enumeration. For $c=24,6,4,12$ respectively take
each real and imaginary part of $x,y,z,w$ from
$-\lfloor\sqrt{60/c}\rfloor$ through
$\lfloor\sqrt{60/c}\rfloor$. Discard each pair
$(a,b)$ with $c(a^2+b^2)>60$. For each tuple
of surviving pairs compute $r,v,u$ as above and
impose the following conditions cumulatively:
\[
\begin{array}{c|rrr}
  &A=-1&A=0&A=1\\ \hline
 \text{squared norm bound}&85&1250&485\\
 \text{two coordinate means}&23&234&105\\
 \text{bound and congruence for every }M_d&1&8&0
\end{array}
\]
Explicitly, for each $d,s$ and $j\in\mathbf Z/4$
let $n_j$ be the number of distinct permutations
$k$ of $s$ with $d\cdot k\equiv j\pmod4$. Then
$\operatorname{Re}M_d$ is the sum over $s$ of
\[
 \frac{60}{|P_s|}
 \big((n_0-n_2)\operatorname{Re} C_s+
                    (n_3-n_1)\operatorname{Im} C_s\big).
\]
Retaining a tuple
only when it satisfies the indicated
conditions gives the nine entries above. This computation
concerns means alone and does not establish
realizability by signs on the odd dual.

\emph{A single four-cycle in the case $A=-1$.}
In this case the pure totals outside $J_0$ vanish.
The odd mean at a character with two odd digits
is $-3/5$, and at all other characters it is one.
Indeed the sums of the character on the five
and ten quadratic points are respectively $1,-2$
for two odd digits and $-3,2$ for four, with
coefficients $-1/5,1/5$. Thus at every fixed
odd argument $\eta$ the negatives lie over the
ten pairs of letters, indexing reduction modulo
two of the character digits. Each pair has
sixteen lifts. The expected number of negatives
is $160\cdot4/5=128$.

We show that at a fixed $\eta$ either every
pair has constant sign across its lifts, or
exactly the four edges of one four-cycle have
varying signs. Each varying sign is a nontrivial
binary character up to sign on its fiber, with
the same character for all four edges.

Write $B=\widehat K_2$ in additive digit notation,
$H=2B$ and $E(d)=(1-F_d(\eta))/2$, identifying
$d$ with its evaluation character. Four times
every normalized Fourier coefficient of $F$ on
$B$ is a Gaussian integer. Indeed multiplication
by sixty gives integrality by orbit denominators,
and multiplication by $256$ gives integrality by
sign inversion, which also places the coefficient
in $\mathbf Q(i)$. For each pair $e$ choose a
lift $d_e$. For a nontrivial character $m$ of
$H$ put
\[
           D_e=\sum_{b\in H}E(d_e+b)m(b).
\]
Then $|D_e|\le8$. Choose $k\in K_2$ representing
$m$ by evaluation. At every $k+j$, $j\in J_0$,
the Gaussian integrality just proved gives
\[
 \frac1{32}\sum_e i^{-d_e\cdot k}
                i^{-d_e\cdot j}D_e\in\mathbf Z[i].
\]
The first phase is real or imaginary according
to the binary dot product of $e$ with the
reduction of $k$. The second runs over the
binary characters on $B/H$ as $j$ varies.

Separate the real and imaginary parts, working
on each of the two affine hyperplanes of eight
points cut out by that dot product. Each contains
at most six pairs: a nonzero even subset of
five letters has size two or four, with six or
four pairs meeting it oddly. On the hyperplane
let $f$ equal the signed $D_e$ from the first
phase and zero elsewhere within it. Every
unnormalized binary Fourier sum of $f$ is
divisible by $32$, since every character on
the direction space extends and the translation
only adds a sign. Write the sums as $32a_l$.
Parseval gives
\[
            \sum_l a_l^2
            =\frac1{128}\sum_e |f(e)|^2
            \le3 .
\]
If nonzero, there must be exactly two entries
$\pm1$: inversion expresses $f$ as four times
a sum of signed characters, and a zero of $f$
forces an even number of entries. Thus its
support is an affine plane of four pairs, with
magnitude eight throughout. Four distinct pairs
summing to zero over the binary field form a
four-cycle, since their simple graph has only
even degrees.

Magnitude eight forces the negative set on
each such fiber to be precisely one of the
two levels of $m$, leaving no other nontrivial
frequency there. Two different contributions,
whether from different $m$ or opposite phase
parts, would therefore need edge-disjoint
four-cycles. The complement of a four-cycle
on five vertices consists of a star and two
disjoint diagonals, which contains no four-cycle.
This proves the assertion.

In particular the number of negatives is a
multiple of $32$ by the Fourier coefficient at
zero. At the common translated origin for a
Klein four group fixing a letter, at most $96$
negatives occur. Indeed each of the six pairs
among the other four letters is swapped by
one involution in this group and admits an
invariant lift (put $1$ on the pair, $2$ at
the fixed letter and zero elsewhere). That
lift has positive sign by the same involution
prescription as for the coordinate characters.
At most four of these six fibers can vary,
contributing at most $32$ negatives altogether,
and the four remaining pairs contribute at most
$64$. Since the average is $128$, a slice with
$160$ negatives must occur as well.

\emph{The varying character records the missing letter.}
Continue with $A=-1$. View the nontrivial
character $m$ of $H$ as the nonempty even subset
of letters given by the reduction of $k$.
For fixed $e,m$ let
\[
        g_{e,m}(\eta)=D_e(\eta)/8,\qquad
        \delta_{e,m}=\Pr_\eta(g_{e,m}\ne0)
\]
with uniform probability on the odd dual.
This function takes values $0,1,-1$ and has
mean zero, since all sixteen lifts have the
same odd mean. We claim
\[
              g_{e,m}\ne0\ \Longrightarrow\
                         \delta_{e,m}>1/15 .
\]
Indeed each Fourier coefficient of $g_{e,m}$
becomes integral upon multiplication by $15$.
The orbit denominators and the definition via
the signs give integrality after multiplication
by $16\cdot60$, whereas inversion from integer
values gives it after multiplication by $|O|$.
Their greatest common divisor divides fifteen.
For any nonzero coefficient, every conjugate
has modulus at most $\delta_{e,m}$ since
conjugation only powers the roots of unity in
the inversion formula. The nonzero algebraic
integer obtained after multiplication by fifteen
has absolute norm at least one. Thus
$\delta_{e,m}\ge1/15$. Equality is impossible
since the support has even size by zero mean
and $|O|$ is odd.

The probabilities are constant on $G$-orbits
of $(e,m)$. Indeed in the formula for $F_\psi$
one may view $\ell(\tau_t)\eta(t)$ as evaluation
by an extension of $\ell$ on the odd part of
$D$ to the group of odd-order lifts of $O$.
These extensions are permuted by transport
since $D$ is fixed. Equivariance of the
two-primary lifts thus permutes the odd
arguments simultaneously for all frequencies.
Changing $d_e$ within a fiber changes at most
the sign of $g_{e,m}$.

On a varying cycle the dot product of $m$ with
every edge is the same, by the separation of
real and imaginary parts above. The indicator of $m$
on the four vertices is therefore constant
or alternating. In the alternating case $m$ is
a diagonal pair by even cardinality. Each edge
then meets $m$ in exactly one letter. The
ordered incidence $(e,m)$ has trivial stabilizer
in $A_5$, since the three distinguished letters
are individually fixed. All sixty incidences
would have probability greater than $1/15$.
Their sum would exceed four, although at most
four incidences occur at any argument. Thus
only the constant case survives, forcing $m$
to consist of all four vertices.

For each pair $e$ the sign on its lifts therefore
depends only on the three even digits outside
$e$. At a varying argument it is, up to sign,
$(-1)^{d_j/2}$ for the missing letter $j$,
since $d_j$ is even and the sum of all digits
is zero modulo four. All eight choices of the
three even digits occur, with two choices of
the odd digits for each. There must be some
variation: otherwise inversion along $H$ would
put the entire support in $J_0\times O$,
contrary to the definition of $K$ by support
ratios. The thirty incidences $(e,j)$ with
$j\notin e$ form one orbit, since a transposition
within $e$ adjusts permutation parity. Their
common probability $\delta$ satisfies
\[
        \frac1{15}<\delta<\frac2{15},\qquad
        \Pr_\eta(\text{a varying cycle})=\frac{30\delta}{4}.
\]
The upper bound is strict by the existence of
a slice with $160$ negatives. For a given pair
the eight resulting signs, viewed as functions
of $\eta$, have disagreement probability exactly
$l\delta$ when their three even digits differ
in $l$ positions. Indeed only one position can
govern variation at any given argument.

\emph{Overlap of two positive sets.}
We next exclude $A=-1$. Measure sets of odd
arguments in units of $1/15$ of the total.
Each positive set for a lift of a pair has
size three in these units. Fix a pair and take
the lift with all three outside digits two as
reference. The three changes obtained by changing
one outside digit have disjoint disagreement sets,
each of size $15\delta<2$. Thus each new positive
set overlaps the reference in size strictly
greater than two.

By the direction restriction each such positive
set has a center coordinate of prime order $p$
and, at each center level, a subset of the
levels of a single coordinate of the other
prime order $q$. Indeed the rectangle would
give absolute mean at most $1/3$, whereas here
it is $3/5$. A single pure coordinate must have
order five by the positive proportion, and
can be used as the leaf at every ternary level
when a ternary coordinate exists. In the absence
of any ternary coordinate distinct positive
sets on single five-primary lines have overlap
at most $3/5$ in our units, which already
contradicts the required overlap. In a center
description the numbers of positive leaf levels
sum to three, counting a full slice as $q$.

First suppose the two sets admit the same
center coordinate, identifying coordinates
up to a change of generator. The level counts
must agree everywhere, since otherwise summing
the smaller counts gives at most two. On a
changed level the two leaf directions must
differ, since distinct subsets of equal size
on one line lose at least one unit of overlap.
For a level count $a$ the loss on distinct
lines is $a-a^2/q$ by independence. Thus
there is just one changed level, with $a=1$
for $q=5$ and $a=1$ or $2$ for $q=3$.
The resulting probabilities of disagreement
are $24/225$ and $20/225$, respectively.

If the centers have the same prime but distinct
directions, write $a_i,b_j$ for the two lists
of counts. The overlap is at most
$\sum_{i,j}\min(a_i,b_j)/p$ by independence
of the centers. For $p=5$ this is at most
$9/5$ since $\min(a,b)\le ab$ for nonnegative
integers. For $p=3$ it is at most two if either
list has a zero, by summing over its at most
two occupied levels. Otherwise both lists
are all ones. If either set uses one identical
leaf condition throughout, use the other center
for both sets. In the remaining case at most
five of the nine pairs of conditions agree,
since each multiplicity list is bounded by
two and sums to three (the maximal dot product
is $2^2+1$). Unequal conditions have overlap
at most $1/5$ of a leaf level. The total is
at most $(5+4/5)/3<2$.

It remains to compare a ternary center with
a five-primary center. Form the three-by-five
grid of their levels. In each row the first
set either selects whole cells or occupies a
fraction $a/5$ in every cell using an independent
five-primary line. The second set has the
analogous column description with fractions
$b/3$. In a cell with two fractional conditions
the fractions multiply, since they concern
different primes. If either description uses
only whole cells, both sets can use the other
center. Otherwise write $r,s$ for the total
sizes in fractional rows and fractional columns,
respectively, and $d$ for the number of shared
whole cells. The overlap multiplied by fifteen
is at most
\[
 15d+3(3-s-d)r+5(3-r-d)\min(s,2)+rs .
\]
Indeed a fractional column has at most two
positive ternary levels, and the final term
sums the products on fractional intersections.
For $1\le r,s\le3$ and $0\le d\le3-\max(r,s)$
the maxima over $d$, in increasing row and
column order, are
\[
              \begin{pmatrix}
              31&27&23\\23&20&16\\21&15&9
              \end{pmatrix}.
\]
Thus only $r=s=1,d=2$ can give overlap greater
than two. Here two whole cells are shared and
the remaining fractional pieces overlap in
size $1/15$, giving disagreement $28/225$.

\emph{Three changes and the cycle count.}
The last case cannot occur. Since $\delta$ is
common, all three comparisons would have that
form. In either orientation the reference set
has a unique center direction: on the opposite
side it uses exactly two different lines, with
two units on one and one on the other. Both
are active by restriction to their occupied
levels, so no opposite center is possible.
The exceptional piece of size one is intrinsic,
being the slice using the less frequent line
by positive size. Every change would remove
$14/15$ of this same piece, contrary to disjointness.

Consequently each change is on a single level
of a common prime $p$, determined by $\delta$.
If the reference set uses that prime nontrivially
its center line is unique, by its Fourier support
on that side. Otherwise the reference is a
single five-primary condition with ternary
centers. Even then two changes cannot use
independent center directions. Their changed
levels would occur together, and on the
reference leaf condition each replacement
retains only $1/5$ of that condition, leaving
a common removal. Hence there is one center
line throughout. The changed levels are distinct.
Indeed on one level the two changes would each
remove a fraction $1-a/q$ of the reference
condition and add a fraction $a/q$ of its
complement. One fraction exceeds half since
$q$ is odd, forcing intersection.

A three-cycle permuting the outside letters
preserves the reference and cycles the three
changes. It therefore cycles their three
distinct center levels. More explicitly, the
projection of each disagreement set to the
center primary factor is a whole level of the
center line, since the changed leaf conditions
are distinct and independent of the other
center coordinates. Transport acts affinely on
the odd dual by its description on extensions
of $\ell$. The direction of a level determines
the line, so transport preserves this line
and acts affinely on its $p$ levels. For $p=5$
the affine group has order twenty and cannot
cycle three levels. Hence $p=3$ and all three
levels are used.

Fix now an arbitrary ternary argument. Each
of the ten pairs has exactly one possible
missing letter for variation at that argument,
and variation actually occurs for some choice
of the five-primary argument by the whole-level
projection. Group the pairs by this assigned
letter. Each nonempty group contains at least
four pairs: at a choice giving distinct values
the entire four-cycle has that same missing
letter. Thus at most two letters are assigned.
But a pair containing all assigned letters
could not receive any of them, since its
assigned letter must be outside the pair.
This contradiction excludes $A=-1$.

\emph{Inversion on the fibers with four odd digits.}
We are left with $A=0$. Keep $B,H,E,D_e$ from
the four-cycle argument, now allowing $e$ to be
any even subset of the letters, including the
empty set. We show that for fixed $\eta$ every
fiber is constant or carries a single nontrivial
character up to sign. On fibers of weight four
the sign is unchanged by $d\mapsto-d$.

Indeed for a given nonzero binary frequency $m$
the real phase hyperplane $e\cdot m=0$ contains
the empty set, whose lifts all have positive sign.
Thus at most seven of its eight entries are
nonzero. The same integrality and Parseval
calculation gives $\sum_l a_l^2\le7/2$, so
the presence of a zero again forces either
vanishing or an affine plane of four entries
of magnitude eight. Whenever $|D_e|=8$, the
entire fiber is determined by that character.
In particular for a fixed fiber, either some
nontrivial real phase term determines it, or
all nonconstant terms have imaginary phase.

Negation on the fiber translates it by $2d_e$
since the group has exponent four. On a
character $m$ this translation has eigenvalue
$(-1)^{e\cdot m}$. Hence in the second alternative
the sum of the signs at $d$ and $-d$ is twice
the fiber mean. For weight four the fiber contains
a coordinate character together with its inverse,
both positive. The mean must then be one.
The first alternative is already invariant
under negation. This proves inversion symmetry
there. On each imaginary phase hyperplane
$e\cdot m=1$ there is consequently a zero:
choose the weight-four subset omitting a letter
of $m$. The same seven-entry argument applies,
proving the assertion for all fibers. For each
$m$ and phase separately the varying fibers
are therefore absent or form a plane of four.

\emph{Removing five of the eight arrays.}
For a weight-four subset missing $j$ take the
lift with digit zero at $j$ and ones elsewhere.
Write $d=d_e+b$ with $b\in H$. In the remaining
arrays the odd means at the following representatives,
multiplied by fifteen, are
\[
\begin{array}{c|rrrr}
 y&01111&01133&11123&12333\\ \hline
 -1&15&15&-9&-9\\
 0&15&-1&3&3\\
 i&15&-1&15&-9\\
 -i&15&-1&-9&15
\end{array}
\]
These are $M_d/4$ from the finite sum above.
The two rightmost tuples are negatives up
to permutation, so inversion excludes both
nonreal choices of $y$.

If $y=-1$, all lifts with $d_j=0$ give one,
since their digit tuples are $01111,03333$ or
$01133$. Thus the only possible nonconstant
sign on this fiber is $(-1)^{b_j/2}$, corresponding
to $m=e$. Its probability of occurrence is
$4/5$ by the mean at $d_j=2$. The expected
number of varying weight-four fibers is four.
But at each argument they require distinct
real phase planes of four fibers apiece, since
their frequencies are distinct. Such planes
are disjoint by uniqueness on each varying
fiber, and there are only fifteen nonempty
subsets of even cardinality. At most three
can occur, a contradiction.

\emph{Restrictions on the three remaining arrays.}
Now $y=0$ and $z=-1,0,1$. All pure coefficients
are real, so the odd means are invariant under
negation on every fiber. Hence at an imaginary
phase incidence the function $D_e/8$ has
mean zero by translation by $2d_e$. Every
nonzero such incidence has probability strictly
greater than $1/15$ by the norm argument
above. It can only involve a pair $e$.
For $m$ of weight four the pairs meeting $m$
oddly form a star, whose four edges do not
sum to zero and thus cannot form an affine
plane. For $m$ of weight two the four pairs
would form a four-cycle, with $m$ a diagonal.
At most one such cycle can occur at a time
since two cannot be edge-disjoint. The same
orbit of sixty incidences as before yields
a contradiction. Thus every variation is on
a real phase plane.

For weight four the sign is positive at the
chosen lift $d_e$. Its expansion in $b$ at
each odd argument is therefore either the
constant one or a single character with
coefficient one. The coefficient of $m=e$
in the odd mean vanishes since every pure
total of weight four is zero. Indeed averaging
first in $\eta$ retains $t=1$, then extracting
$m$ on $H$ retains just the indices reducing
to $m$. The frequency $e$ can thus never
occur. The remaining possible frequencies
are the six pairs contained in $e$, since
$e\cdot m=0$. Their probabilities are equal
by the letter stabilizer, transitive on those
pairs, and sum to $4/5$ since the average of
the weight-four row over the sixteen lifts is
$(2\cdot15-6+8\cdot3)/(16\cdot15)=1/5$.
Each therefore has probability $2/15$.

\emph{The pair averages leave only $z=0$.}
Fix a pair $e$ and choose its representative
with entries $1,3$ on $e$ and zeros elsewhere.
The sign on its lifts depends only on the
three outside coordinates $d_j/2\in\mathbf F_2$ for $j\notin e$.
Indeed negation interchanges the two possibilities
on $e$ for each choice outside. If the number
of nonzero outside coordinates is $0,1,2,3$, respectively,
the odd mean multiplied by fifteen is
\[
          3,\qquad -5-4z,\qquad -5+8z,\qquad 3-12z
\]
by the digit sum for $M_d$ at $00013,00112,01223,11222$,
respectively. The normalized binary Fourier
coefficients of this list on $\mathbf F_2^3$
are, per character of weight $0,1,2,3$,
\[
                 -3,\qquad 0,\qquad 2-2z,\qquad 6z .
\]
Indeed for a character of weight $l$ the
multipliers on the four listed means are
the coefficients of $(1-X)^l(1+X)^{3-l}/8$.
At each odd argument just one character occurs
with coefficient $1$ or $-1$. Averaging and
taking absolute values therefore gives
\[
                   3+3|2-2z|+6|z|\le15 .
\]
This excludes $z=-1$. The character of weight
three corresponds to $m=e$, since the binary
digits of $b\in H$ after division by two sum
to zero modulo two. If $z=1$, this character
occurs with probability at least $6/15$ on
each of ten pair fibers. Each occurrence
requires a distinct plane, giving at least
four planes on average with room for only
three. Thus $z=0$.

\emph{Equality on the planes indexed by pairs.}
For each fixed odd argument consider a plane
with frequency $m$ a pair. Its four fibers
lie among the seven nonzero points of
$m^\perp$. They are drawn from $m$ itself,
the three pairs disjoint from $m$, and the
three weight-four sets containing $m$.
Let $s$ be the signed coefficient on the
fiber $m$ if present, zero otherwise. Let
$D$ here denote the sum of signed coefficients
on the disjoint pairs in this plane, and $w_4$
its number of weight-four sets. Then
\[
                          D+s\le w_4 .
\]
To verify this, write $p_1,p_2,p_3$ for the
three disjoint-from-$m$ pairs. They sum to
zero, and the weight-four sets are $m+p_i$.
The plane is the level one of a nonzero binary
linear form on $m^\perp$, since it avoids zero.
If the form vanishes at $m$, it selects two
$p_i$ and the corresponding two $m+p_i$, so
$D\le2=w_4$. If it is one at $m$ and zero
on all $p_i$, then $D=0$ and $w_4=3$, giving
strict inequality. Otherwise the plane consists
of $m$, two $p_i$ and one weight-four set.

In this last case take $k$ with digits $1,3$
on $m$ and zero elsewhere in the real phase
calculation. The phases $i^{-d_e\cdot k}$ on
the four chosen lifts are $-1$ at $m$ and
$1$ elsewhere, using the lift with ones on
each weight-four set. The weight-four sign
at that lift is positive. If the two disjoint
pair signs are $a,b$, integrality of the
Fourier sum divided by $32$ says
$-s+a+b+1$ is divisible by four, since
$D_e$ is $-8$ times the signed coefficient.
Thus $s=-ab$ and $D+s=a+b-ab\le1=w_4$,
with equality unless both signs are negative.

Sum the inequality over pair frequencies,
with absent planes contributing zero. The
expected sum of $D$ is $30\cdot2/15=4$ from
the weight-two characters on the outside coordinates.
The expected sum of $s$ is zero by the weight-three
coefficient. The expected sum of $w_4$ is
$5\cdot4/5=4$ by the weight-four calculation.
Hence equality holds on every plane at every
argument. In particular the three-weight-four
configuration never occurs. With two weight-four
sets both disjoint pair signs are positive,
and with one at most one disjoint pair sign
is negative.

One consequence concerns the Fourier coefficient
at the above $k$ of type $00013$. Four times
this coefficient at fixed odd argument is the
indicator of a plane at $m$ with both disjoint
pair signs positive. Indeed the normalized sum
over each of the sixteen lifts extracts its
signed coefficient times the indicated phase,
leaving the sum over fibers divided by four
after scaling. This gives one for the two
positive signs in either permitted configuration
and zero otherwise. The indicator has probability
$1/5$, since its mean is $4C_{00013}/20=1/5$.
Thus precisely two such planes occur on average.

\emph{Cosets of index fifteen exclude the last array.}
Fix a pair $m$, take $k$ with digits $1,3$ on
$m$ and zeros elsewhere, and let $p$ range
over the three pairs outside $m$. Write $2p$
for the vector with twos on $p$ and zero
elsewhere. Four times the Fourier coefficient
on $B$ at $k+2p$ is the negative of an
indicator $ {\bf1}_{T_{m,p}}$ on the odd dual.
More precisely its event consists of the
following alternatives for the plane at $m$:
\begin{itemize}
\item With two weight-four sets, $p$ is the
omitted outside pair.
\item With one weight-four set, $p$ is the
outside pair with negative sign.
\end{itemize}
In particular the three events at $m$ are disjoint.

Indeed, write $u,v$ for the two selected outside
pairs and $r$ for the third. Adding $2p$ multiplies
the phased contributions at $e$ by $(-1)^{p\cdot e}$.
For the plane $u,v,m+u,m+v$ the original four
contributions are all positive. They all change
sign for $p=r$, and exactly two do otherwise.
For the plane $m,u,v,m+r$ the original list
is either all positive or, interchanging $u,v$
if necessary, $(-1,-1,1,1)$. The multipliers
at $p=u,v,r$ are respectively
\[
       (1,1,-1,-1),\quad (1,-1,1,-1),\quad
                         (1,-1,-1,1).
\]
Averaging the four products gives the claim,
independently of the order of the digits on $m$.
The mean of the indicator is $-4C_{01223}/60
=1/15$, since $C_{01223}=-1$ in the last
array.

Each $T_{m,p}$ is a coset of index fifteen.
Indeed the normalized Fourier coefficients of
its indicator become integral after multiplication
by fifteen, by the original orbit denominators
and the factor four in its definition. Every
conjugate of each coefficient has magnitude at
most $1/15$ by the indicator formula. Thus every
nonzero coefficient has magnitude exactly $1/15$
by the integral norm. Equality in the triangle
inequality makes the corresponding character
constant on the event. Let $L$ be the group of
all such characters. Every member gives a nonzero
coefficient, and Parseval gives $|L|=15$.
The event lies in one coset of the annihilator
of $L$ and fills it by size. Equivalently, it
prescribes one level on a ternary line and one
on a five-primary line. These lines are unique
as the primary parts of $L$.

Transport permutes the events according to
their two pair indices by equivariance of the
lifts and the action on odd extensions described
above. In particular transport acts affinely
on the odd dual, carrying the lines by its
linear action and the levels by the induced
affine maps. Two events are disjoint precisely
if at some prime they prescribe different levels
on the same line. Indeed distinct lines at one
prime admit arbitrary simultaneous levels by
character extension, and the primes are independent.

The three events at fixed $m$ have a common
ternary line with three distinct levels. To see
this, a three-cycle on the complementary letters
cycles the events. At whichever prime separates
the first two, it therefore preserves the line
and cycles three different levels. This is
impossible at five since the affine group on
five levels has order twenty. Moreover the
ternary lines for distinct $m$ are distinct.
The stabilizer of $m$ has order six and is
maximal in $A_5$: a larger proper subgroup
would have order twelve or thirty, and an
order-twelve subgroup is a point stabilizer
with no index-two subgroup. If the line were
shared, its stabilizer would therefore be all
of $G$. Its action on three levels would be
trivial by simplicity, contrary to the cycle.

Now let $m,n$ be disjoint pairs. Whenever
$p$ is outside $m$ with $p\ne n$ and $q$ is
outside $n$ with $q\ne m$, one has
\[
                    T_{m,p}\cap T_{n,q}=\varnothing .
\]
Indeed if both planes have two weight-four
sets, each contains $m+n$. If just the plane
at $m$ has two, it contains $n$, which belongs
also to the plane at $n$, and likewise with
roles reversed. If both have one, each contains
its own indexing pair and must avoid the other.
The omitted outside pair at $m$ must then be
$n$, and conversely at $n$. Again both contain
$m+n$. All these intersections contradict the
uniqueness of the varying frequency on a fiber.

Since the ternary lines differ, all four cross
comparisons require a common five-primary line
with conflicting levels. Thus the two choices
at $m$ other than $n$ prescribe the same line,
and varying $n$ gives the same line for all
three choices. The resulting lines agree for
disjoint pairs and hence for all pairs, since
two intersecting distinct pairs have a common
disjoint pair. This global line has trivial
action on its levels by simplicity and the
order twenty of the affine group. The ordered
disjoint pair indices form one orbit under $G$,
as parity can be adjusted inside the first
pair. All prescribed five-primary levels must
therefore agree, the final contradiction.

Consequently at a square $a$ in rank four the
averaged condition suffices for induction whenever
$|K_2|\le256$. Any remaining failure in this
rank requires $|K_2|\ge512$ and nontrivial
action on $K_2/J_0$.

\emph{Fixed factors beside the order-four permutation module.}
The last exclusion extends to
$K_2=M\oplus Z$ equivariantly, where $M$ is the
sum-zero permutation module over $\mathbf Z/4$,
$2M=J_0$ and $G$ fixes $Z$ pointwise. There
is no exponent restriction on $Z$. As before
suppose there is no supported singleton.
Use the fixed origin and equivariant fourth-order
lifts on $M$ constructed above. For $z\in Z$
choose any lift $\delta_z$, with $\delta_0=1$.
Every such lift is fixed, since its conjugate
ratios give a homomorphism from $G$ to $D$.

For any involution $h$ one has
\[
      L_h\cap K_2=(h-1)M\oplus (L_h\cap Z).
\]
Indeed the projection of any inverted element
to $M$ lies in $(h-1)M$ by the swapped pairs
description, and this whole image is already
in $L_h$. On $Z$ the subgroup and restriction
character are independent of $h$. An inverted
lift there must be quadratic since it is fixed,
and conversely a quadratic lift works for every
$h$. Its restriction signs agree by conjugacy
of the involutions, and its $\ell$-value does
not change. Fix a character $\xi$ of $Z$
extending this common $\beta_h|_{L_h\cap Z}$.

With coefficients relative to
$\gamma_0\rho_k\delta_z\tau_t$ put
\[
       c'_{k,t}=\sum_{z\in Z}c_{k,z,t}
                                   \ell(\delta_z)\xi(z).
\]
This is specialization on $Z$ in the signs
after absorbing the lift character on $M$.
Thus sign inversion and Parseval hold, transport
uses exactly the same odd phases, and the orbit
denominators persist because adjoining $z$
does not change a stabilizer. The projected
origin has zero coefficient since all its
preimages are singleton orbits. On $2M$ the
sum of the projected pure coefficients is one:
average over all characters on $M$ trivial on
$2M$ and over the odd dual, using the identity
$W(\chi)=1$ for $\chi|_{J_0}=\sigma$ before
specialization. Consequently the rank-four
table applies anew. In particular its parameter
$A$ is computed from the projected coefficients,
without assuming that the old totals persist.
The exact sign prescription holds for every
$h$-fixed frequency on $M$ and the indicated
odd extensions by the displayed decomposition
and the choice of $\xi$.

These are the properties used in the order-four calculation
except for the use of support generation in
the case $A=-1$. If variation on the lift fibers
is entirely absent, inversion gives support
in $2M\times O$. Every $h$-fixed character of
$2M$ extends to an $h$-fixed character of $M$:
after deleting the letter fixed by $h$, lift
the binary character digits equally on each
of the two swapped pairs. Hence the restricted
array retains the sign prescription. Averaging
over these fixed characters and the prescribed
odd extensions gives
\[
              1=\sum_{k\in(2M)^h}
                       \sum_{ht=t^{-1}}c'_{k,t}
\]
by orthogonality, with the odd lifts normalized
to be inverted in this sum. This is the involution
bound used in the earlier proof for $J_0\times O$.
All its other array conditions hold by the
specialization above, including absence of
supported singletons since each projected
singleton has only fixed preimages. This excludes
the case without variation. When there is
variation, transport gives the thirty incidences
as before and the four-cycle contradiction
applies. The $A=0$ argument uses no generation
requirement. This proves the extension.

\emph{The next group order.}
If $|K_2|=512$ under failure in rank four,
then $Q$ has order $32$ and is elementary
abelian. Otherwise $Q/2Q$ has dimension four
by the faithful action bound, and doubling
induces a surjection to $2Q$ of order two.
This contradicts irreducibility of the
four-dimensional module. Hence $2K_2$ is zero
or $J_0$ by irreducibility of $J_0$.

Suppose $2K_2=J_0$ and the action on $J_0$
is the five-letter action. Doubling on $Q$
with values in $J_0$ has one-dimensional kernel
$T$. Its quotient $J_0$ is regular over a Klein
four group, so the lifting and odd-index summation
argument gives a $G$-stable complement $Q'$ to
$T$. The preimage $M$ of $Q'$ in $K_2$ has
order $256$ with $2M=J_0$ and exponent four,
hence is the order-four permutation module by
the preceding construction. On the other hand
$K_2[2]$ maps onto $T$ with kernel $J_0$.
This latter sequence splits as well, by dualizing
the regular-module argument for $J_0$ and again
summing over the fifteen cosets. Its section
has fixed image $Z$ of order two, disjoint
from $M$ since $Q'\cap T=0$. Thus $K_2=M\oplus Z$,
which was just excluded. At this order a failure
therefore requires either elementary $K_2$ or
the transitive action on the nonzero vectors
of $2K_2=J_0$.

\emph{The transitive action with one additional binary factor.}
Suppose $|K_2|=512$, $2K_2=J_0$ and the nonzero
vectors of $J_0$ are transitive. Both extensions
\[
 0\to J_0\to K_2[2]\to T\to0,\qquad
 0\to T\to Q\xrightarrow{\,2\,}J_0\to0
\]
are nonsplit as $G$-modules. A section in the
first would give a quotient of $K_2$ by its
image, and a section in the second would give
the preimage of its image in $K_2$. Either
group has order $256$, exponent four and doubles
isomorphic to $J_0$, contradicting the transitive
lifting obstruction.

Here the extra binary coordinate changes the
matrix calculation. Fix a Klein four group $V$
and write $R=(\mathbf Z/4)^2$ with reduction
identified with $\mathbf F_4$. Write $\bar x$
for reduction and $2u$ for twice any lift of
$u\in\mathbf F_4$. We can choose coordinates
$(x,y,z)\in R\oplus R\oplus\mathbf F_2$ such
that the three involutions $h_t$, indexed by
$t\in\mathbf F_4^\times$, satisfy
\[
 (h_t-1)(x,y,z)=
   \big(L_t y+2t^2z,\ 2t^2\bar y^2,\
                      \operatorname{Tr}(t^2\bar y)\big),
\]
where $L_t$ is additive with reduction
multiplication by $t$, and the trace is to
$\mathbf F_2$. We only need these properties
of $L_t$.

To prove the formula, choose a generator of
the normalizing group of order three acting
on the two field coordinates of $J_0$ by
$\omega,\omega^2$, respectively, with $\omega$
primitive. As in the transitive splitting
calculation the involutions act there by $U_t$,
and conjugation sends $t$ to $\omega^2t$.
Lift the two coordinates equivariantly for
this order-three group. Explicitly, on each
copy of $R$ lift the corresponding scalar by
using the companion matrix of $X^2+X+1$ or
its square in a compatible binary basis.
Choose an additive map from the two copies
to $K_2$ inducing the specified identification
after doubling, then sum its three conjugates.
Doubling still gives the same identification.
The map is injective since it is injective on
elements killed by two. A fixed lift of the
generator of $T$ in $K_2[2]$ is obtained by
the same three-term sum, completing the coordinates.

Initially the difference $h_t-1$ has form
\[
 \left(2B_t\bar x+L_t y+2c_t z,\
       2E_t\bar x+2D_t\bar y+2d_t z,\
       f_t(\bar x,\bar y)\right)
\]
with binary linear maps, since the action on
$T$ is trivial. Apply its square, which equals
$-2(h_t-1)$. The last coordinate shows
$f_t(u,0)=0$ for every $u$. The first coordinate
at $(x,0,z)$ then gives $E_t=d_t=0$.
The relation $h_s h_t=h_{s+t}$ now shows
that $B_t,D_t,c_t,f_t$ are additive in $t$
with value zero at zero: the product of the
two difference maps contributes only to the
first coordinate from $y$.

Conjugation by the order-three generator yields
\[
 B_t u=btu^2,\qquad D_t u=dt^2u^2,\qquad
 c_t=ct^2,\qquad f_t(0,u)=\operatorname{Tr}(ft^2u)
\]
for constants in $\mathbf F_4$. Indeed in the
bilinear maps the monomials are $t^i u^j$ with
$i,j\in\{1,2\}$ by the binary linear map formula.
Under $(t,u)\mapsto(\omega^2t,\omega u)$ only
$tu^2$ has weight $\omega$, and under
$(t,u)\mapsto(\omega^2t,\omega^2u)$ only
$t^2u^2$ has weight $\omega^2$. The scalar map
$c_t$ has weight $\omega$, and for the third
coordinate $f_t$ the invariant monomials $t^2u,tu^2$
have conjugate coefficients.

Comparing the first coordinate of the square
on $(0,y,0)$ gives
\[
       (1+cf)t\bar y+(b+d+cf^2)\bar y^2=0 .
\]
Here the correction from the binary coordinate
is $ct^2\operatorname{Tr}(ft^2\bar y)$ after
identifying doubles with field elements.
Thus $cf=1$. Scaling both old field coordinates
by writing them as $c$ times the new ones
makes $c=f=1$, using any invertible lift of
the scalar. With the new constants $b+d=1$.
Replacing $y$ by $y+2b\bar x^2$ adds $b$ to
both $b$ and $d$ in the difference formula,
giving the asserted coordinates.

\emph{Fixed characters and the inverted subgroup.}
For $t\ne0$ the image of $h_t-1$ is exactly
\[
 \{(X,2\bar X^2,\operatorname{Tr}(t\bar X)):X\in R\},
\]
since $L_t$ is invertible. Summing these images
gives
\[
 [V,K_2]=\{(X,2\bar X^2,z):X\in R,\ z\in\mathbf F_2\}.
\]
Indeed two distinct traces differ somewhere,
giving the last coordinate separately. Each
image and their sum meet $J_0$ in $J_0^V$,
the first doubled coordinate. Thus each of
the four characters of $J_0$ trivial on $J_0^V$
has four $V$-fixed extensions and eight
$h_t$-fixed extensions to $K_2$, by taking
characters of the corresponding quotients.
The other characters have none.

Finally $h_t k=-k$ requires $\bar y=0$ and,
writing $y=2u$, just $\bar x=tu+t^2z$.
There are thirty-two such elements. Hence
$L_{h_t}\cap K_2$ is either the displayed
sixteen-element image or the whole inverted
subgroup. An element of the latter outside
the image is $(X,0,1)$ with $\bar X=t^2$.
The module calculation alone does not decide
whether it has an exactly inverted lift, nor
does invariance of an evaluation character
alone impose the required $\beta_{h_t}$ value.

\emph{Affine orbits above nonzero doubles.}
Choose $x_0\in X$ fixed by the normalizing
order-three group, taking the affine sum of
an orbit of length three if needed. Write the
translation of $x_0$ by $h_t$ as $(2at^2,0,0)$
for some $a\in\mathbf F_4$. Indeed it belongs
to $J_0^{h_t}$ by the square relation, and
conjugation scales the first coordinate by
$\omega$ when $t$ is multiplied by $\omega^2$.
In the coset of $X$ obtained by adding $(0,0,z)$,
$z\in\mathbf F_2$, the parameter becomes $a+z$.
This coset has a $G$-fixed point exactly when
$a=z$. In fact the condition for a $V$-fixed
point with second coordinate $2u$ is
$tu+(a+z)t^2=0$ for every $t$, equivalent to
$u=0$ and $a=z$. A $V$-fixed point gives a
$G$-fixed point by the affine sum of its fifteen
translates indexed by $G/V$.

Fix a nonzero double in $J_0^V$. Its stabilizer
is precisely $V$. Above it the coordinates
relative to $x_0$ have prescribed $\bar x\ne0$,
$y=2u$ and either value of $z$. On the four
choices of $x$ at fixed $u,z$, the action is
translation by
\[
                   2(tu+(a+z)t^2).
\]
Thus for $a=z$ there are four singletons at
$u=0$ and three free orbits elsewhere. For
$a\ne z$ there is one free orbit at $u=0$
and two orbits of size two at each $u\ne0$,
since $t\mapsto tu+(a+z)t^2$ then has exactly
two zeros. Multiplying sizes by fifteen gives
the $G$-orbits above all nonzero doubles, once
per listed orbit. In particular one cannot
assume the linear orbit counts in both cosets.

\emph{Comparing the restrictions on the images.}
Write $a_{\rm aux}=b^2$ for the auxiliary
square here, to distinguish it from the affine
parameter $a$. On the preimage of $K_2$ in
$\Gamma$ choose a character $\theta$ extending
$d\mapsto d(b)$ on $D$, invariant under the
normalizing group of order three. Such an
extension exists by finite character duality:
the preimage is finite, and one may first
extend arbitrarily, then take the product of
the three translates. On its two-primary part
raise the product to an inverse of three
modulo the exponent there. On the odd part,
which lies in $D$, retain the original character.
In particular $\theta^2/\ell$ descends to a
character $\chi_*$ of $K_2$ restricting to
$\sigma$ on $J_0$, since $\theta^2$ is trivial
on quadratic lifts.

For $j\in J_0$ and any lift $\delta_j$ define
\[
 q_t(j)=\theta(\delta_j^{h_t}/\delta_j).
\]
This is independent of the lift since $D$
is fixed. It is a sign by choosing quadratic
lifts. It is trivial on $J_0^V$: every such index is
$(h_t-1)j'$ and the corresponding ratio of
quadratic lifts is itself fixed by $h_t$.
Consequently for some $c\in\mathbf F_4$
\[
 q_t(2u,2v,0)=(-1)^{\operatorname{Tr}(ct^2v)}.
\]
Indeed at $t=1$ this is the nondegenerate
trace pairing, and conjugation replaces
$(t,v)$ by $(\omega^2t,\omega^2v)$.
The formula is unchanged by this substitution.

Let $I_t=(h_t-1)K_2$. On its element
$k=(X,2\bar X^2,\operatorname{Tr}(t\bar X))$
we obtain
\[
        (\beta_{h_t}/\chi_*)(k)
                 =(-1)^{\operatorname{Tr}(ct\bar X)} .
\]
To see this, choose $l=(x,y,z)$ with
$k=(h_t-1)l$. The lift $\delta_l^{h_t}/\delta_l$
restricts trivially to the fixed field, so the
quotient in question is the inverse square of
$\theta$ on this ratio. This equals $q_t(2l)$
since $\delta_l^2$ lifts $2l$, and
$\bar X=t\bar y$. For distinct $s,t$ the
intersection of $I_s$ and $I_t$ has
$\operatorname{Tr}((s+t)\bar X)=0$, equivalently
$(s+t)\bar X\in\{0,1\}$. Both possibilities
occur. Thus the restrictions agree on their
intersection exactly when $\operatorname{Tr}(c)=0$.
In that case $c\in\mathbf F_2$ and a simultaneous
extension on $K_2$ is $\chi_*(x,y,z)(-1)^{cz}$.

In particular if $L_{h_t}\cap K_2=I_t$ and
$\operatorname{Tr}(c)=0$, then $a=0$.
Indeed the image equality holds for all three
involutions by conjugacy. Multiply the common
extension by arbitrary characters trivial on
$[V,K_2]$, and use the common odd extension
$\eta_0$ from $\ell_V$. The restrictions on
$J_0$ then run through $\sigma\lambda$ for
all $\lambda$ trivial on $J_0^V$. By
\eqref{eq:quinttetinvolutionsigns} all three
values $\lambda(y_{h_t}/x_0)$ must agree.
The fixed planes in $X$ therefore coincide,
giving a $V$-fixed point and hence $a=0$.
When the exactly inverted subgroup is larger,
compatibility on the images alone does not
justify this last inference.

\emph{The extra generator and all three prescriptions.}
Put $g_t=(0,2t,1)$. It is inverted by $h_t$
and lies outside $I_t$ by the image formula.
In the larger case write
\[
       L_{h_t}\cap K_2=I_t+\langle g_t\rangle,
       \qquad (\beta_{h_t}/\chi_*)(g_t)=(-1)^\epsilon .
\]
The exponent $\epsilon\in\{0,1\}$ is independent of $t$.
Indeed the order-three generator transports
$g_t$ to $g_{\omega^2t}$ and transports an
exactly inverted lift to one with the same
restriction sign. In the quotient by $\chi_*$
the denominator on this lift is $\theta^2$,
also preserved by that generator.

Write $\lambda(2u,2v,0)=(-1)^{\operatorname{Tr}(lv)}$
for $l\in\mathbf F_4$. Every two-primary
character restricting to $\sigma\lambda$ is
of the form
\[
 \chi_2(x,y,z)=\chi_*(x,y,z)\,
        (-1)^{\operatorname{Tr}(d\bar x)+rz}\,\xi_l(y),
 \qquad d\in\mathbf F_4,\quad r\in\mathbf F_2,
\]
where $\xi_l$ ranges over the four extensions
of $2v\mapsto(-1)^{\operatorname{Tr}(lv)}$ to $R$.
Thus the prescription for $h_t$ is exactly
\[
 \begin{aligned}
 d&=l^2+(r+c)t,\\
 r+\operatorname{Tr}(lt)&=\epsilon
                 &&\text{only in the larger case}.
 \end{aligned}
\]
In fact evaluation on $I_t$ uses
$\operatorname{Tr}(l\bar X^2)=
\operatorname{Tr}(l^2\bar X)$, and evaluation
at $g_t$ gives the second condition.
Whenever the prescription holds,
\eqref{eq:quinttetinvolutionsigns} gives
\[
          W(\chi_2\eta_0\eta)=
                        (-1)^{\operatorname{Tr}(lat)}
              \qquad(\eta\in\widehat O^{\,h_t}),
\]
since the fixed plane has second coordinate
$2at$ relative to $x_0$.

Suppose $\operatorname{Tr}(c)=0$ and the
larger case holds. Take $r=c$, $d=l^2$ and any $l\ne0$.
If $\epsilon+c=1$, the two nonzero values of
$t$ with $\operatorname{Tr}(lt)=1$ have sum
$l^{-1}$. Comparing the two prescribed signs
at $\eta=1$ gives $\operatorname{Tr}(a)=0$.
If $\epsilon+c=0$, only $t=l^{-1}$ is prescribed
at this choice of $r,d$. The sign there is
$(-1)^{\operatorname{Tr}(a)}$, and there is no
second prescription to compare. In particular
the conclusion $a\in\mathbf F_2$ from the
pair comparison requires $\epsilon+c=1$.

If $\operatorname{Tr}(c)=1$, no $r$ equals
$c$, so for fixed $l$ the three involutions
prescribe disjoint sets of extensions already
on their images. In either trace case the image
condition alone implies invariance of the
translated odd sign under $h_t$. Indeed a
two-primary lift $\delta$ contributes the factor
$\ell(\delta)\chi_2(\bar\delta)$, where here
$\bar\delta$ denotes its index in $K_2$.
Transport multiplies this by one since the
ratio of conjugate lifts restricts trivially
to the fixed field and $\chi_2$ agrees with
$\beta_{h_t}$ on $I_t$. The ratio
$\gamma_0^{h_t}/\gamma_0$ is quadratic with
index in $J_0^V$, so its factor is also one
by the restriction $\sigma\lambda$. The odd
lift factor $\ell_V$ is invariant. These
computations are independent of representatives
since lift discrepancies in $D$ cancel against
the coefficient changes. Thus only the odd
argument is transported. For every extension
meeting the full prescription, pairing off the
nonfixed odd arguments now gives
\[
  \operatorname{Avg}_{\eta\in\widehat O}
            W(\chi_2\eta_0\eta)
     \equiv (-1)^{\operatorname{Tr}(lat)}\pmod4
\]
in the rationals with odd denominator. Each
pair changes the sum from the prescribed
constant by a multiple of four.

There is also a support consequence when $a=1$
and the larger case holds, independent of $c$.
The point $x_0+(0,0,1)$ in additive torsor
notation is fixed by $V$. The unique $G$-fixed
point in this translated coset differs from it
by an element of $J_0^V$. For each $t$ the
point $x_0+(0,2t,0)$ lies in $X^{h_t}$ and is
eligible. Adding $g_t$ gives the indicated
$V$-fixed point, still eligible. Since $J_0^V$
lies in $I_t$, the $G$-fixed point is eligible
as well. Every lift of that point is invariant
by perfection, so an eligible lift has square
$\nu_P$. The entire translated coset therefore
admits normalized lifts and has zero coefficients
by the definition of $J_0$.

\emph{A congruence for each individual extension.}
In fact the affine parameter $a$ must vanish
in all the cases just considered. We prove that
for every $l\ne0$ and all the displayed choices
of $d,r,\xi_l$, the odd mean satisfies
\[
         15\operatorname{Avg}_{\eta\in\widehat O}
                   W(\chi_2\eta_0\eta)\equiv-1\pmod4 .
\]
This retains divisibility by four
even before averaging over the four choices of
$\xi_l$.

Let $P(k)$ be the coefficient at $k\in K_2$
with trivial odd coordinate after multiplying
the coefficients of $W$ by $\chi_*$. Thus in
terms of lifts relative to $\gamma_0$ the
multiplier on a lift $\delta_k$ is $\theta(\delta_k)^2$.
Write $\psi=\chi_2/\chi_*$. The mean before
multiplication by fifteen is $\sum_k P(k)\psi(k)$.
For $g\in G$ the transformed relative index is
$k'=gk+gx_0-x_0$ in torsor notation. The ratio
of normalized origin lifts is quadratic, hence
\[
           P(k')=P(k)\,
                  \theta(\delta_k^g/\delta_k)^2.
\]
This formula also holds at zero coefficients.
If $g$ fixes $2k$, the multiplier is one.
Indeed it is the value of $\theta$ on the
ratio of conjugates of a lift of $2k$. For
$2k\ne0$ its stabilizer is Klein four, and for
each nonidentity member $g$ we have
$2k\in(g-1)J_0$. Taking a ratio of conjugate
quadratic lifts therefore gives a $g$-fixed
lift of $2k$. For $2k=0$ the claim follows
from the trivial lift.

First take a class $q\in Q$ with nonzero double
$j$. Its stabilizer is the entire stabilizer
$V_j$ of $j$: in the coordinates adapted to
$V_j$ the second coordinate of a representative
is even and the difference formula takes values
in $J_0$. The action on its sixteen indices
partitions them into orbits of sizes $n=1,2,4$
as above, each consisting of translations by
a subgroup of $J_0$ (at fixed second coordinate
and binary factor). The coefficient $P$ is
constant there, and $15n$ times that coefficient
is integral by the orbit denominator since
the full orbit has size $15n$. Summing $\psi$
over the translations gives zero or $n$ times
a root of unity. Thus
\[
             B(q)=15\sum_{k\bmod J_0=q}P(k)\psi(k)
\]
is an algebraic integer for each such class.

Return to the original $V$ and put $v=\bar y$.
For $v\ne0$ each orbit of $V$ on these classes
has size four, since $h_t$ changes $\bar x$
by $tv$. Transport from $q$ to $h_tq$ multiplies
$B(q)$ by
\[
 (-1)^{\operatorname{Tr}(((d+l^2)t+(r+c)t^2)v)} .
\]
Indeed the origin displacement is killed by
$\lambda$, the change of $\psi$ follows from
the difference formula and the multiplier for
$P$ is $q_t(2k)$. This sign is an additive
character of $t$, including the identity at
zero. Each orbit sum is therefore zero or four
times an algebraic integer. This part disappears
under averaging over $\xi_l$ by orthogonality,
but already vanishes modulo four individually.

For $v=0$ and $X=\bar x\ne0$ define
\[
       A(X,u,z)=15\sum_{\bar x=X} P(x,2u,z).
\]
It is integral by the same orbit argument
since these four indices are a union of
$V$-orbits. The sum over $u$ is zero for
each $X,z$: the signs at every extension of
$\sigma$ are one, so inversion on $Q$ after
averaging the odd variable gives cancellation
at every nonzero class. The order-three
generator fixes $x_0$ and preserves $\theta$,
giving $A(X,u,z)=A(1,Xu,z)$. Thus the contribution
for each $z$, apart from $(-1)^{rz}$, is
\[
 \begin{aligned}
 \sum_{X\ne0,u} A(X,u,z)(-1)^{\operatorname{Tr}(dX+lu)}
 &=\sum_w A(1,w,z)
      \sum_{X\ne0}(-1)^{\operatorname{Tr}((d+(lw)^2)X)}\\
 &=4 A(1,d^2/l,z).
 \end{aligned}
\]
Here $w=Xu$, $X^{-1}=X^2$ and the missing
zero term cancels after summing over $w$.

It remains to count the two cosets in $K_2[2]$.
On each, $P$ is constant on the full affine
orbits by the lift calculation. The translated
coset $z=1$ has total zero by cancellation.
If it has a fixed point its coefficients vanish
by the singleton exclusion and cancellation.
Otherwise its orbit totals are $\alpha,-\alpha$
in increasing order of orbit size, with $\alpha$
integral. In either coset of type $6,10$ the
six-point orbit has no point with $u=0$:
those four points form a free $V$-orbit since
$a+z\ne0$.

The order-three
generator cycles three of the four points at
$u=0$ and fixes the fourth. That fixed point
cannot lie in the six-point orbit since three
does not divide ten, so the whole free orbit
is excluded. The other three values of $u$
are cycled, giving two points each. The sums
of $(-1)^{\operatorname{Tr}(lu)}$ on the two
orbits are consequently $-2,2$. Thus the
translated contribution after scaling is
$-8(-1)^r\alpha$. On $X$ the scaled contribution
is $3-8A$ for the $6,10$ case and $-1$ for the
$1,15$ case, since the fixed origin has zero
coefficient. This proves the congruence, as
a rational algebraic integer is an integer.

For each $t\ne0$ and each $l\ne0$ we may choose
$r$ with $r+\operatorname{Tr}(lt)=\epsilon$ if this condition is present
and then choose $d$ by the image condition.
The earlier prescribed mean congruence now
forces $(-1)^{\operatorname{Tr}(lat)}=1$.
Nondegeneracy of the trace pairing gives $a=0$.
In particular $X$ has a fixed origin regardless
of the size of the exactly inverted subgroup
or the value of $\operatorname{Tr}(c)$.

\emph{A finite bound on the order-four coefficients.}
The origin $x_0$ is now fixed by $G$, since
the fixed point is unique even under the
chosen order-three group. Choose $x_*\in R$
with reduction one. In the fiber $\bar x=1$,
$y=2u$ index the first coordinates by
$x=x_*+2s$, $s\in\mathbf F_4$. On each
$V$-orbit of size $n$ record $15nP(x,2u,z)$.
These numbers are Gaussian integers by sign
inversion and the orbit denominators. Negation
sends $s$ to $s+1$ and conjugates the number.
Write $A_z(u)=A(1,u,z)$. The following list
gives all the entries:
\begin{itemize}
\item For $z=0,u=0$ write $p_s$ for the four
singleton entries. Their sum is $A_0(0)$.
For $z=0,u\ne0$ there is one real entry $A_0(u)$.
\item For $z=1,u=0$ there is one real entry
$A_1(0)$. For $z=1,u\ne0$ the two entries
$b_u^+,b_u^-$ are indexed by the sign of
$(-1)^{\operatorname{Tr}(us)}$, since the
translation subgroup is $\{0,u^2\}$ in the
$s$ coordinate. Their sum is $A_1(u)$.
They are real at $u=1$ and conjugate otherwise.
\end{itemize}
Thus the $A_z$ are integer valued with sum zero
for each $z$. Transport to the other doubles
changes entries by at most a sign since the
multiplier is the ratio evaluation on a
quadratic lift of the double. Parseval, scaled
by sixty, gives
\[
 \begin{split}
 4+16\alpha^2+4\sum_s|p_s|^2+
 \sum_{u\ne0}A_0(u)^2+A_1(0)^2
 +2\sum_{u\ne0}(|b_u^+|^2+|b_u^-|^2)\le60 .
 \end{split}
\]
Here $\alpha$ is the integer total on the six
points of the translated coset, so $|\alpha|\le1$.
Indeed an entry $N$ contributes $4|N|^2/n$
after scaling since its full orbit has size
$15n$. The first two terms are the contributions
of $K_2[2]$.

\emph{The four means at fixed $l,d,r$.}
Let $M$ denote fifteen times the odd mean,
with $l\ne0$. As $\xi_l$ varies its average is
\[
 M_0=-1-8(-1)^r\alpha+
     4\big(A_0(d^2/l)+(-1)^r A_1(d^2/l)\big).
\]
Put $S_g=\sum_s p_s(-1)^{\operatorname{Tr}(gs)}$
and $D_g=b_g^+-b_g^-$ for $g\ne0$.
Choose a base extension of $\xi_l$'s prescribed
restriction and index the four choices by
multiplying it by $(-1)^{\operatorname{Tr}(j\bar y)}$.
Then
\[
 M(j)=M_0+4\sum_{v\in\mathcal V}
             (-1)^{\operatorname{Tr}(jv)}N_v,\qquad
 \mathcal V=\{v\ne0:(d+l^2)v+(r+c)^2v^2=0\},
\]
where $N_v$ is a real integer satisfying
\[
      |N_v|=
       \left|S_{lv}+(-1)^rD_{lv}\right|.
\]
In particular no nonconstant term occurs when
exactly one of $d+l^2,r+c$ vanishes. When
both are nonzero there is one term, giving
two equal pairs, possibly coincident. When
both vanish there are three possible terms.

Indeed the set $\mathcal V$ is exactly the
condition that the transport character in the
orbit sum for $\bar y=v$ be trivial, using
$\operatorname{Tr}(at^2)=\operatorname{Tr}(a^2t)$.
For a surviving $v$ take the two representatives
with $\bar x=0$, one for each $z$. To evaluate
their sums use the element acting on $J_0$ by
$(X,Y)\mapsto(v^{-1}Y,vX)$. This exists since
the faithful determinant-one action has order
$60=|\mathrm{SL}_2(\mathbf F_4)|$. It normalizes
the order-three group, hence fixes its unique
nonzero fixed element in $K_2$, namely $(0,0,1)$.
On $Q$ it preserves the binary coordinate:
the extra linear functional on the two field
coordinates would be invariant under the
order-three group and therefore zero.
It sends $(x_*,0,0)$ to $(2u_*,y_*,0)$ with
$\bar y_*=v$, and consequently
\[
 (x_*+2s,2u,z)\longmapsto
          (2u_*+2v^{-1}u,y_*+2vs,z).
\]
The transport factor for $P$ is common to all
these points, since their double is the same.
The transformed first coordinate reduces to zero,
so $d$ contributes no phase. Apart from the
common factor $\xi_l(y_*)$ the character
weight is therefore
\[
         (-1)^{\operatorname{Tr}(lvs)+rz}.
\]
Summing first over $s$ kills the free orbits,
retains $S_{lv}$ for the singletons and retains
only $u=lv$ among the two-point orbits, with
difference $D_{lv}$ and the claimed relative
sign. This gives the magnitude formula. The
sum is real by conjugation under negation in
each class of $Q$, and integral by the earlier
orbit argument. This proves the expansion.

For example, for $d+l^2\ne0$ and $r+c\ne0$
we obtain the necessary bound
\[
 |M_0|+4\left|S_{lv}
             +(-1)^rD_{lv}\right|
                         \le15 .
\]
In all cases orthogonality also gives
$M_0^2+16\sum_{v\in\mathcal V}|N_v|^2\le225$.
These restrictions use the individual signs
and leave the phases in the three-term case
undetermined.

\emph{The unordered means and the width bound.}
In fact the individual phases are unnecessary.
Put
\[
    w=d^2/l,\qquad
    H_r(w)=A_0(w)+(-1)^r(A_1(w)-2\alpha),\qquad
    n_r(g)=|S_g+(-1)^r D_g|.
\]
Then $M_0=-1+4H_r(w)$. The nonzero field
elements $g=lv$ occurring in the expansion are
precisely those with
\[
                        w=1+(r+c)g^2 ,
\]
by squaring $d=l^2+(r+c)^2v$ and using $l^3=1$.
For each $r$ and $g\ne0$ this selects a $w$,
and every $w$ is available as $d$ varies.

The four integers $(M(j)+1)/4$ lie in $[-3,4]$.
Their range has width at least twice the sum
of the two largest occurring magnitudes $n_r(g)$,
padding with zeros if necessary. Indeed two
distinct nonzero binary characters of the
$j$-plane are independent. Choose their signs
to maximize the two contributions and then
reverse both. The third character, their product,
is unchanged. For just one term the same width
bound follows by reversing it. Thus the two
largest magnitudes sum to at most three.

Now $S_1,D_1$ are real integers with $S_1$ even.
For $g=\omega,\omega^2$ both $S_g,D_g$ are
purely imaginary even multiples of $i$, by
pairing $s$ with $s+1$ and using conjugacy
of the two entries $b_g^\pm$. Hence in the
three-term case at least one of the latter
two magnitudes vanishes. The exact multiset
of the four integers is therefore
\[
       H_r(w)\ \pm n'\ \pm n'',
\]
with independent signs and repetitions, where
$n',n''$ are the two largest magnitudes just
described. In particular the mean bounds amount
exactly to
\[
           -3+n'+n''\le H_r(w)\le4-n'-n'' .
\]
There is no remaining choice of a product of
three nonzero signs.

Using both values of $r$ at a fixed $g$ now
gives $|S_g|+|D_g|\le3$ since the two numbers
lie on the same real or imaginary axis. For
$g\ne1$ the bound improves to two. In particular
if the singleton entries are not all real,
then $|S_\omega|=|S_{\omega^2}|=2$ and
$D_\omega=D_{\omega^2}=0$. Indeed the two
imaginary sums divided by $2i$ are, up to
sign, the sum and difference of the imaginary
parts of $p_0,p_\omega$, hence have equal
parity and absolute value at most one. In this
case $c$ cannot belong to $\mathbf F_2$, since
$r=c,w=1$ would give both magnitudes two.
Finally binary Parseval on $p_s$ and the
sum and difference identities on $b_u^\pm$
rewrite the upper bound as
\[
 4+16\alpha^2+\sum_{z=0}^1\sum_u A_z(u)^2
       +\sum_{g\ne0}(|S_g|^2+|D_g|^2)\le60 .
\]
This verifies the normalizations.
Indeed averaging $M(j)^2$ first over $j$,
then summing over $w,r$ for fixed $l\ne0$,
gives
\[
 8+32\left(16\alpha^2+\sum_{z=0}^1\sum_u A_z(u)^2
                      +\sum_{g\ne0}(|S_g|^2+|D_g|^2)\right)
\]
by the zero sums of $A_z$ and the single
occurrence of each $g$ for each $r$.
This calculation uses the relative sign
$(-1)^r$ even when $d$ is nonzero.

\emph{A lower bound for the terms with nontrivial odd coordinate.}
In the transitive case under consideration,
at least $3/10$ of the squared coefficient norm
lies outside $K_2$. We give the finite calculation
including the counts before using any additional
fixed locus conditions.

Set $x_w=A_0(w)$ and $y_w=A_1(w)-2\alpha$.
Write $(s_g,d_g)=(S_g,D_g)$ at $g=1$ and
$(S_g/i,D_g/i)$ at the other two indices.
These are ordinary integers. Put
\[
 T=\sum_w(x_w^2+y_w^2)+\sum_{g\ne0}(s_g^2+d_g^2).
\]
Since $\sum_w A_1(w)=0$, the pure contribution
to Parseval is exactly $(4+T)/60$. The following
table counts ordered arrays, retaining both
signs of each nonzero parameter and distinguishing
$\omega$ from $\omega^2$. Its three middle
columns give the counts by $\alpha$.
\[
\begin{array}{c|rrr|r}
 c&-1&0&1&\max T\\ \hline
 0&36&2663&92&38\\
 1&92&2663&36&38\\
 \omega,\ \omega^2\ \text{(each)}&86&5727&86&38
\end{array}
\]

An enumeration by four small
lists reproduces the table. At $g=1$ take $s_1\in\{-2,0,2\}$ and
$|d_1|\le3-|s_1|$. At each other index take
$(0,0),(\pm2,0),(0,\pm2)$, requiring
$|s_\omega|=|s_{\omega^2}|$ as proved above.
For each triple compute
\[
 L_r(w)=\sum_{\substack{g\ne0\\1+(r+c)g^2=w}}
                     |s_g+(-1)^r d_g|.
\]
Only the case of three terms could distinguish
this sum from the sum of the largest two.
Discard a triple if any $L_r(w)>3$. This is
necessary since the three-term case already
has a zero magnitude.

For each $w=0,1,\omega,\omega^2$ list the
pairs of integers $-3\le x\le4$, $-3\le y\le3$
satisfying, for $r=0,1$,
\[
          -3+L_r(w)\le x+(-1)^r y\le4-L_r(w).
\]
The starting intervals follow by adding and
subtracting the two inequalities with widths
omitted. At $w=0$ require $x\equiv s_1\bmod4$,
since $A_0(0)-S_1=4\operatorname{Re}p_\omega$.
At $w=1$ require $y\equiv d_1\bmod2$ by the
sum and difference of the two integer entries.
At both other $w$ require $y$ even by conjugacy.
Take one pair from each list. Count the tuple
once if $\sum x_w=0$ and $\sum y_w=-8\alpha$,
and take the maximum of the displayed $T$ over the counted tuples.
For an equivalent arithmetic verification, start with the
multiset consisting of $(0,0,\sum_g(s_g^2+d_g^2))$ with
multiplicity one. For each list replace each
current triple $(p,q,t)$ by the triples
$(p+x,q+y,t+x^2+y^2)$ for all its pairs,
adding multiplicities at coincidences. Sum
the final multiplicities at $(0,-8\alpha,t)$
over $t$ and the initial triples. These enumerations
give the table, so the pure mass is at most
$42/60$ as asserted. The enumeration imposes
necessary conditions only.

When $c\in\mathbf F_2$ and $L_{h_t}\cap K_2=I_t$,
there is an additional condition. At $r=c,w=1$
the four signs are invariant under $V$ in
the translated odd coordinates and positive
on each involution's fixed locus by the image
condition and $a=0$. Their negative sets consist
of free $V$-orbits. Both axes are positive by
the one-line argument, so the negative proportion
is at most $8/15$ by the positive axes bound.
Thus each scaled mean is at least $-1$ and
congruent to $15$ modulo eight, since the odd
mean is one modulo eight. Equivalently the
four integers $(M(j)+1)/4$ belong to $\{0,2,4\}$.
It suffices to verify that
$x_1+(-1)^c y_1-L_c(1)$ belongs to this set,
since the four values differ by even integers
and already satisfy the upper bound. Inserting
this condition in the list for $w=1$ gives counts
$(18,497,3)$ for $c=0$ and $(3,497,18)$ for
$c=1$ in the same column order.

\emph{A simultaneous restriction on the thirty-two extensions.}
We can raise the lower bound just obtained to $17/30$.
For this we use all restrictions to $J_0$ at the
same odd argument, even though the means were computed
for just one nonzero restriction at a time.

Fix $\eta$ and expand
\[
 F(\psi)=W(\chi_*\psi\eta_0\eta)
       =\sum_{k\in K_2} C(k)\psi(k).
\]
Then $4C(k)\in\mathbf Z[i]$. Indeed the orbit
denominators give integrality after multiplication
by sixty, and inversion of the signs gives Gaussian
integrality after multiplication by $512$, since
$K_2$ has exponent four. Take their greatest common
divisor and use that the algebraic integers in
$\mathbf Q(i)$ are Gaussian integers.
For $\lambda\in\widehat J_0$ choose an extension
$\psi_\lambda$ to $K_2$, taking $\psi_1=1$.
The normalized Fourier coefficients on the extensions
$\psi_\lambda\xi$, $\xi\in\widehat Q$, are real and equal to
\[
 b_\lambda(q)=\psi_\lambda(k_q)
          \sum_{j\in J_0} C(k_q+j)\lambda(j)
\]
for any lifts $k_q$ of $q\in Q$. Since $F$ is one
on the extensions of the trivial restriction,
$b_1(q)={\bf1}_{q=0}$. Subtracting this row gives
\[
 2\psi_\lambda(k_q)^{-1} b_\lambda(q)
 =2{\bf1}_{q=0}-\sum_{\lambda(j)=-1}4C(k_q+j).
\]
Thus $2b_\lambda(q)$ is an ordinary integer.
Moreover when $2k_q\ne0$ and $\lambda(2k_q)=1$,
even $b_\lambda(q)$ is integral. Indeed the real
part of the right side modulo two is a linear
functional of $\lambda$ over $\mathbf F_2$, by
additivity in $\lambda$ of $(1-\lambda(j))/2$ modulo two.
It vanishes on the entire opposite hyperplane
$\lambda(2k_q)=-1$, where the left side is purely
imaginary. That hyperplane spans the whole space,
by taking differences and adjoining one of its
points. This proves the extra divisibility.

Put $E=\{q:2k_q\ne0,\ \lambda(2k_q)=1\}$.
By Parseval either there is one coefficient of
modulus one or there are four of modulus $1/2$.
In the latter case none belongs to $E$. Therefore
for the normalized Fourier transform of
$M=15\operatorname{Avg}_\eta F$ on this fiber,
\[
       2\sum_{q\in E}|\widehat M(q)|
           +\sum_{q\notin E}|\widehat M(q)|\le30
\]
by the triangle inequality.

Write $U_0(w)=x_w$, $U_1(w)=y_w$
and set
\[
 R=\sum_{z=0}^1\sum_{\nu\in\widehat{(\mathbf F_4,+)},\,\nu\ne1}
       \left|\sum_w\nu(w)U_z(w)\right|,
 \qquad m_g=|s_g|+|d_g|.
\]
The resulting additional condition is
\[
         2(R+4m_1)+1+8|\alpha|
                      +4(m_\omega+m_{\omega^2})\le30 .
\]
Indeed use the affine coordinates $(d,r,j)$ with
a fixed initial choice of $\xi_l$. For zero
$j$-frequency the expansion $-1+4H_r(w)$ gives
$R$ at nonzero $d$-frequencies since $d\mapsto w$
is additive and bijective. These indices belong to
$E$. The two remaining coefficients have moduli
$1,8|\alpha|$ and zero double. At nonzero
$j$-frequency $v$ put $g=lv$. Each $r$ gives a
single $d$ with a possible term $4N_v$.
At each of the four dual indices for $d$, summing
the absolute values over the two dual indices for
$r$ thus gives
\[
 \tfrac12(|a+b|+|a-b|)=\max(|a|,|b|)=m_g,
\]
where $a,b$ are the two signed amplitudes of
moduli $|s_g+d_g|,|s_g-d_g|$. Here the double
is nonzero and $\lambda(2k_q)=(-1)^{\operatorname{Tr}(g)}$,
so exactly $g=1$ receives the extra weight.

In the preceding four-list enumeration, impose this
condition before counting each tuple. Compute
the three nonconstant sums for each $z$ by
putting plus signs at zero and one other field
element and minus signs elsewhere. For each binary
$c$ there remain $357$ tuples, of which $22$
have $T=22$. For each nonbinary $c$ the counts
are $437$ and $14$ respectively. In both cases
none has $T>22$. Thus the pure mass is at most
$26/60$, proving the improved bound. This does
not assert realizability of the surviving tuples.

\emph{Classification of the half-integral supports.}
Continue to fix the odd argument. Write
$\Delta(q)=2k_q$. This is a surjection $Q\to J_0$
with kernel of order two. Call a column active
if some entry $b_\lambda(q)$ is nonintegral.
There are only three possibilities for the set
of active columns. It is empty, or it consists
of two or three whole fibers of $\Delta$.
More precisely, the nonempty possibilities are
as follows, with $u,v$ independent in the last
two lines and $u\ne0$ in the first.
\[
\begin{array}{c|c|c}
 \text{doubles of active columns}&
 \text{vectors on the respective fibers}&
 \text{number of nonintegral rows}\\ \hline
 0,u & u,u &8\\
 u,v,u+v &u,v,u+v&12\\
 0,u,v &u+v,u,v&12
\end{array}
\]
A column with vector $t$ has half-integral
entries exactly where $\lambda(t)=-1$.
The table gives necessary patterns, without
claiming that all signs can be realized.

Indeed the reduction of $2b_\lambda(q)$ modulo
two is a linear functional of $\lambda$. For
$\Delta(q)=0$ this follows from the real part
of the preceding subtraction formula. For a
nonzero double use its imaginary part, which
vanishes when $\lambda(\Delta(q))=1$ and agrees
modulo two with $2b_\lambda(q)$ on the other
half. Thus an active column of nonzero double
has exactly that double as vector. Assign zero
to each inactive column.

Let $D$ be the span of the vectors and $e$ its
dimension. If $e>0$, every nontrivial character
of $D$ is negative on exactly four vectors counted
with multiplicity. Indeed it extends to $J_0$,
and Parseval gives four half entries in the row.
If $n$ is the number of active columns, the
character sums of their vectors are therefore
$n$ at the identity and $n-8$ elsewhere.
Inverting on $D$ gives multiplicity $8/2^e$
at each nonzero vector. In particular $e\le3$.

In every nonintegral row the four column indices
sum to zero in $Q$. To see this, multiply the
four signed Fourier terms, each rescaled to modulus
one, at any $\xi\in\widehat Q$. Their sum is
$\pm2$, so their product is always $-1$.
Dividing by its value at the identity proves
the assertion. In particular their doubles sum
to zero. Their vectors also sum to zero when
$e=2,3$, since they are then two repeated pairs
or an affine plane. Thus in these dimensions
the active columns above zero that occur in a
row have vectors summing to zero. There are at
most two such columns, so if either is active
both must have the same nonzero vector.

For $e=1$ all four columns must lie over zero
and the unique nonzero vector, forcing the first
line. For $e=2$ each nonzero vector occurs twice,
and the preceding pairing gives exactly the
last two lines. For $e=3$ each vector occurs
once, so neither column above zero is active.
Only two rows are integral, indexed by the
annihilator of $D$. In particular the column
$q=0$ has squared norm at most two. But with
$k_0=0$ orthogonality gives
\[
 \sum_\lambda |b_\lambda(0)|^2
    =\sum_{j\in J_0}|4C(j)|^2\ge4,
\]
since the Gaussian integers $4C(j)$ sum to four
and each squared modulus dominates its real
part. This contradiction excludes $e=3$.
The same inequality in the second line forces
all four integral rows to be supported at zero.
There the four nonzero values of $4C(j)$ on
$J_0$ are all one, since equality requires each
Gaussian integer to be zero or one.

\emph{Counting one column per odd pairing.}
We now obtain a lower bound of $19/30$ for the
mass outside $K_2$. For each nonidentity $\lambda$
retain both columns over each nonzero double $t$
with $\lambda(t)=1$. Over each $t$ with
$\lambda(t)=-1$ retain just one of the two,
chosen to capture the entire contribution of
that pair to the absolute sum of the averaged
Fourier coefficients.

To justify the choice, take first the coordinates
used to compute $M$. The latter pairs have
$g=lv\in\{\omega,\omega^2\}$, with the two
columns differing in the dual index for $r$.
Since at most one of $s_g,d_g$ is nonzero,
the amplitudes $a,b$ in the preceding calculation
have equal modulus. One of $a+b,a-b$ therefore
vanishes. Make this choice after averaging,
and use it for every odd argument.

The same calculation of absolute sums applies
to every nonidentity restriction. Indeed $G$ is
transitive on these restrictions by the natural
$\mathrm{SL}_2(\mathbf F_4)$ action and the
nondegenerate trace pairing. In the transport
formula for $P$, the multiplier
$\theta(\delta_k^g/\delta_k)^2$ is a character
of $k$, by multiplicativity and independence of
the lift, and is trivial on $J_0$ by the
quadratic lifts. The translation $gx_0-x_0$
belongs to $J_0$. Thus changing variables in
the sum for the averaged Fourier coefficient
permutes columns by $q\mapsto gq$, changes
the chosen extension by a character trivial
on $J_0$ after transport, and introduces at
most a common unit factor from the translation.
Neither the absolute values nor the distinction
between the two types of pairings changes.

At a fixed odd argument let $L$ be the sum of
$|b_\lambda(q)|$ over the retained columns and
all nonidentity rows, and let $Z$ be the sum
over those rows in the unique nonzero column
of double zero. We claim
\[
                       L\le12,\qquad L+Z\le14 .
\]
When there are no active columns at least four
integral rows are used at zero by the norm bound,
so $L+Z\le12$. In the second line of the table
all integral rows are used at zero. Each of the
twelve remaining rows contributes one to $L$
from two retained halves and nothing to $Z$.
In the first and third lines the zero column
uses eight halves, hence at least two integral
rows as well. These eight rows with a half at
zero each give one half to $Z$ and one half
to $L$, since the other pair has nonzero double
with negative pairing. Any remaining nonintegral
row contributes one to $L$ alone. Thus in the
first line the half entries give $(L,Z)=(4,4)$
before counting at most six further integral
rows away from zero. In the third they give
$(8,4)$ before at most two such rows. This proves
both bounds.

Average and apply the triangle inequality.
The fifteen equal absolute sums for the averaged
rows cancel the scaling by fifteen in $M$.
Consequently, on writing
\[
        B=R+4(m_1+m_\omega+m_{\omega^2}),
        \qquad B\le12,\qquad B+8|\alpha|\le14 ,
\]
the last two inequalities are necessary.
Applying them in the four-list count gives
$263$ tuples for each $c$, with maximum $T=18$
attained by $54$ tuples in each count.
The pure mass is thus at most $22/60$, as required.

\emph{Strictness from the fixed odd argument.}
In fact
\[
                         B+8|\alpha|<12 .
\]
We first compare the absolute sums with squared
norms, retaining the same columns as above.
At each odd argument the sum of squares over
all columns of nonzero double and all rows is
at least $L$. Indeed an integral row contributes
its full squared norm if its nonzero entry is
retained. In a nonintegral row the nonzero
entries over any nonzero double occur in pairs
by the table, necessarily with negative pairing.
The two squares then add to the absolute value
of the single retained entry.

Write $k_*=(0,0,1)$ and split the total squared
norm of the sixteen rows according to the two
columns of double zero and the remaining columns.
By orthogonality,
\[
 16\ \ge\ \sum_{j\in J_0}|4C(j)|^2
       +\sum_{j\in J_0}|4C(k_*+j)|^2+L.
\]
The second sum has average at least $8|\alpha|$.
Indeed each Gaussian integer has squared modulus
at least its modulus. Averaging and applying the
triangle inequality gives at least four times
the sum of the absolute values of the pure
coefficients on this coset, which have constant
values on the two orbits of totals $\alpha,-\alpha$.
The average of $L$ is at least $B$ as above.

Suppose equality holds in $B+8|\alpha|\le12$.
The first sum must then be four at every odd
argument. Since the entries $4C(j)$ sum to four,
they are the indicator of a four-element set
$S$ in $J_0$. Moreover zero never belongs to
$S$, since the pure coefficient at the fixed
origin is zero and all these indicators are
nonnegative.

Now take the translated odd argument $\eta=1$.
Here $S$ is $V$-invariant. Indeed in the sum
defining $C(j)$ the odd lift factor is $\ell_V$,
which is invariant. On the quadratic lift of
$j$ the combined factor from $\ell$ and $\chi_*$
is one by the definition of $\sigma$. The origin
is fixed since $a=0$, and the ratio of conjugate
origin lifts is quadratic in $D$, with trivial
factor. Thus transport simply permutes the terms
of the sum into those for $h_tj$.

There are only three nonzero points of $J_0^V$.
Hence $S$ contains some $(2u,2v,0)$ with $v\ne0$.
Its translates $(2(u+tv),2v,0)$ already exhaust
$S$, an affine plane. Choose $l$ with
$\operatorname{Tr}(lv)=1$. For the corresponding
restriction $\lambda$,
\[
 b_\lambda(0)=\tfrac14\sum_{j\in S}\lambda(j)=-1 .
\]
This is the average of the signs on all thirty-two
extensions, so every one is negative. Yet for
any fixed $t\ne0$ choose $r$ satisfying
$r+\operatorname{Tr}(lt)=\epsilon$ if this condition is present and set $d=l^2+(r+c)t$.
The involution prescription gives a positive
sign at this very argument since $a=0$. This
contradiction proves strictness.

Keeping just $B+8|\alpha|<12$ in addition to
the original four-list conditions gives for each
$c$ the following distribution:
\[
\begin{array}{c|rrrrrrr}
 T&0&2&3&4&6&8&16\\ \hline
 \text{count}&1&6&4&6&6&18&8
\end{array}
\]
Thus at least $2/3$ of the squared norm
lies outside $K_2$ in the transitive case under
consideration.

\emph{A bound on each nonconstant sum in $R$.}
For $z=0,1$ and any nontrivial additive character
$\nu$ of $\mathbf F_4$ we have
\[
                   \left|\sum_w\nu(w)U_z(w)\right|\le3 .
\]
This uses the number of distinct columns needed
to realize large coefficients in different rows.

Fix an odd argument and take a column $q$ with
nonzero double $t$. On the eight rows with
$\lambda(t)=1$ the entries are integers by the
simultaneous restriction. If any is nonzero,
at least four are nonzero. Indeed inversion of
the formula for $b_\lambda(q)$ gives
\[
 4\operatorname{Re} C(k_q+j)
   =\tfrac14\sum_{\lambda(t)=1}
         \lambda(j)\psi_\lambda(k_q)^{-1} b_\lambda(q).
\]
The other phases are purely imaginary. The
left side is integral, and some such sum is
nonzero by character orthogonality. Each term
on the right before division by four is zero
or a sign. This proves the assertion. Each
of these columns therefore consumes at least
four units of squared norm, separately from
the at least four units in column zero. There
can be at most three such columns.

For fixed $l\ne0$ the sum in question is, up
to sign, the scaled averaged coefficient at
$q=(X,0,z)$ in the coordinates $(\bar x,\bar y,z)$
on $Q$, where $X\ne0$ is determined by
$\nu(d^2/l)=(-1)^{\operatorname{Tr}(dX)}$.
Its double is in $J_0^V$ and pairs trivially
with $\lambda$. Transport this row and column
together by $G$. The row stabilizer is $V$,
since it fixes the row and its index is fifteen.
It fixes $q$ by the difference formula with
$\bar y=0$. Moreover the double also has
stabilizer $V$ by transitivity on nonzero
vectors. We thus get fifteen pairs with distinct
rows and distinct columns, all with the same
absolute averaged coefficient by transport.

At each odd argument the sum of the absolute
entries at the fifteen positions is at most
three by the column count. Taking averages and
using the triangle inequality gives the claimed
bound, since the fifteen positions cancel the
factor fifteen in $M$.

To apply this bound, for each $z$ and each
$i\in\mathbf F_4^\times$ discard a tuple if
\[
    \left|2(U_z(0)+U_z(i))-\sum_w U_z(w)\right|>3 .
\]
The previous distribution becomes
\[
\begin{array}{c|rrrrr}
 T&0&2&3&4&16\\ \hline
 \text{count for each }c&1&6&4&6&2 .
\end{array}
\]
Both remaining tuples at $T=16$ have
$\alpha=\pm1$, $x_w=0$, $y_w=-2\alpha$ for
all $w$, and all $s_g,d_g$ zero. Thus if the
translated coset has zero orbit totals, the
mass outside $K_2$ is at least
$1-(4+4)/60=13/15$. The two tuples with
nonzero totals still require a separate argument.

\emph{A forced order-five line in the two exceptional tuples.}
Suppose $|\alpha|=1$ and choose $r_-\in\mathbf F_2$
by $(-1)^{r_-}\alpha=1$. For each $l\ne0$
and $r=r_-$ the scaled mean is $-9$ for every
$d$ and every extension $\xi_l$. Fix such a sign
with at least one involution prescription.
Write its odd arguments as $(x,z)$ on the
ternary and five-primary duals, respectively,
using zero for the translated origins. Its
positive set $P$ has proportion $1/5$ and
contains $(0,0)$ by the prescription and $a=0$.

On the axis $x=0$ the positive set is the
inverse image of either one or three levels
on a unique order-five line. Every prescribing
involution inverts this line. Indeed for each
$z$ with $(0,z)\in P$ the conditional ternary
proportion is at least $1/3$ by the one-line
bound. Thus at most $3/5$ of that axis is
positive. Its sign must vary, so it determines
one line, unique by Fourier inversion.
Invariance under each prescribing involution
preserves the line. A pointwise fixed line
would allow all five levels on the fixed locus
by averaging extensions, contradicting the
prescription. Hence the involution acts by
inversion. The positive levels consist of
zero and at most one inverse pair.

In the three-level case we have the more
precise description
\[
 P=\{(x,z):z|_L\in S,\quad x|_{T_{z|_L}}=0\},
\]
where $L$ is the five-primary line, $S$ the
three levels and each $T_s$ a ternary line.
Indeed equality in the proportion bound forces
the ternary slices outside these levels to be
empty and those inside to have proportion
$1/3$, hence to be kernels. At fixed $x$ each
nonempty five-primary slice must depend on $L$,
since levels on any different line project onto
all five levels on $L$. Thus the kernels depend
only on $z|_L$. In particular every prescribing
involution inverts $T_0$ as well, by the same
fixed locus argument. In the one-level case
the ternary slice at $z=0$ need not have
proportion $1/3$ by this argument.

For each $t\ne0$ this argument applies on choosing
$l\ne0$ with $\operatorname{Tr}(lt)=\epsilon+r_-$
if required, then $d=l^2+(r_-+c)t$. In particular
if $c\in\mathbf F_2$, $L_{h_t}\cap K_2=I_t$
for all $t\ne0$ and $r_-=c$, the same sign
at $d=l^2$ has all three prescriptions. This
is impossible since a product of two inversions
on the line is the identity. Thus in this case
of the smaller subgroup only $\alpha=-(-1)^c$
can survive among the exceptional tuples.

In the larger subgroup case with $r_-=c$ and
$\epsilon+c=1$, the two prescribing involutions
have product $h_{l^{-1}}$. Consequently the
line has kernel of action exactly
$\langle h_{l^{-1}}\rangle$ in $V$. Its
stabilizer in $G$ is exactly $V$: any larger
subgroup containing $V$ has order twelve,
twenty or sixty. Order twenty is excluded by
simplicity and the index-three action. A subgroup
of order twelve fixes a letter, since otherwise
its orbit sizes would be two and three and the
even permutations preserving that partition
have order six. Hence it is $A_4$. Both $A_4$
and $A_5$ are generated by three-cycles and
act trivially on a stable line of order five.
Thus the line has fifteen conjugates. For the
three choices of $l$ in this case the lines
are distinct by their different kernels.

\emph{At most seven five-primary lines at a fixed ternary argument.}
Fix a ternary argument $x$ and let $\psi$ vary
over all $512$ two-primary characters in the
translated coordinates. Call an order-five line
active at $x$ if for some $\psi$ the conditional
sign varies on this line. Each active line is
used by at least $64$ characters.

Indeed choose two levels of the line giving
opposite signs at some character $\psi_0$. Let
$H(\psi)$ be half the difference of the two
averages over five-primary arguments at these
levels, with $x$ fixed. By the one-line property
$H$ takes values $0,\pm1$, and vanishes whenever
the sign uses a different line, by independence
of levels. It is nonzero at $\psi_0$. Each
normalized Fourier coefficient of $H$ on
$\widehat K_2$ belongs to $\frac18\mathbf Z[i]$.
In fact the coefficients before averaging and
taking the half difference belong to
$\frac14\mathbf Z[i]$ by the fixed odd argument
calculation. The level averages introduce only
odd denominators, and inversion of the integral
values of $H$ introduces only powers of two.
Intersecting the two bounds gives the assertion.
Consequently
\[
   1\le\sum_k|\widehat H(k)|
       \le8\sum_k|\widehat H(k)|^2
       =8\operatorname{Avg}_\psi |H(\psi)|^2 .
\]
Inversion at $\psi_0$ gives the first inequality since
$|H(\psi_0)|=1$. For the second, each nonzero coefficient
has modulus at least $1/8$. The equality is Parseval's identity.
For distinct lines the sets of characters using them are disjoint,
and the $32$ extensions of the trivial restriction
have constant positive sign. Thus there are at
most $\lfloor480/64\rfloor=7$ active lines.

For a line $L$ with fifteen conjugates the
proportion of ternary arguments at which it is
active is therefore at most $7/15$. Here it
is necessary to average over the ternary
argument. Transport on extensions of the lift
character acts by an affine bijection on each
primary dual, since two extensions differ by
a character and the linear action respects
primary factors. The change of origin only
multiplies a sign at fixed two-primary character
by a constant sign, since the origin displacement
lies in $J_0$. Thus transport permutes the
two-primary characters and carries activity
to activity on the conjugate line at the
transported ternary argument. All fifteen
proportions agree, even if the chosen ternary
origin moves.

Return to the prescribed sign of mean $-9/15$
and suppose its five-axis line $L$ has fifteen
conjugates. For this sign the ternary arguments
where $L$ is used form exactly the kernel of a
single ternary line. In the three-level case
all three $T_s$ above must coincide. Indeed
the union of their kernels is exactly the
set of arguments using $L$, as the positive
levels are then nonempty and at most three.
Two distinct kernels already cover $5/9>7/15$.

In the one-level case the rectangle formula
is impossible since its mean has modulus at
most $1/3$. Variation on the five-primary side
alone would use $L$ everywhere. Thus the star
description applies. If the center is ternary,
only its zero level can use $L$, since two
levels have proportion $2/3$. This proves
the kernel assertion in this case. If the
center is five-primary it must be $L$. The
five ternary slices indexed by its levels
have positive proportions $n_s/3$ with
$\sum_s n_s=3$. At most three levels can ever
be positive, so each nonempty slice contributes
its entire positive set to the arguments using
$L$. Each $n_s$ is therefore at most one.
The three nonempty slices must be the same
affine ternary hyperplane, since distinct
ones have union of proportion at least $5/9$.
They contain zero by positivity at the origin,
contradicting the one-level assumption.

In particular the two-prescription case with
$r_-=c$ and $\epsilon+c=1$ requires a ternary
line stable under $V$. Indeed the individual
sign is $V$-invariant by the image conditions,
and the kernel just obtained determines its
line uniquely. This conclusion concerns the
chosen sign. Other two-primary characters can
in principle use $L$ at further arguments.

\emph{A common hyperplane and exclusion of $r_-=c$.}
We show that every two-primary character using
the preceding line $L$ uses it on exactly the
same ternary hyperplane $H$. Here we still
assume that the orbit of $L$ has size fifteen.
The union of the sets of use contains $H$ and
has proportion at most $7/15$.

Indeed a star with ternary center uses $L$ on
a union of affine hyperplanes. Each must equal
$H$ by the bound on the union of two distinct
hyperplanes. With five-primary center $L$,
compare the ternary signs at two levels of $L$.
The set of use is the union of their disagreement
sets over all pairs of levels. For constant
signs or signs on a common ternary coordinate
each disagreement set is empty, the whole space
or a union of parallel hyperplanes.

For two nonconstant signs on independent ternary
coordinates the disagreement occupies four or
five of the nine pairs of levels. Five exceed
the bound. In the four-point case, translating
the minority levels to zero, the pairs have
exactly one zero coordinate. No affine line
is contained in these four points: each coordinate
axis contains just two, and any other line meets
each axis at most once. If $H$ is defined on
these coordinates it therefore meets the
disagreement set in proportion at most $2/9$
of the whole space. If independent of them the
intersection has proportion $4/27$. Either way
the union has proportion at least $5/9$, again
impossible. The rectangle formula gives the
same bound since the two branches are selected
by agreement and disagreement of independent
ternary signs. A sign depending on the five-primary
side alone would use its line everywhere.
This proves the common hyperplane assertion.

Transport now assigns a single affine hyperplane
to each of the fifteen conjugates. Two intersecting
hyperplanes for different lines require disjoint
sets of two-primary characters, by evaluating
at an argument in the intersection. In particular
if the fifteen ternary directions were distinct,
we would need at least $15\cdot64>480$ characters.
The stabilizer of the direction of $H$ contains
the stabilizer of $L$. In the case where the
latter is $V$, the former must therefore be
$A_4$ or $G$ by the subgroup argument above.

It cannot be $G$, since the action on the three
levels would then be trivial by simplicity,
making all fifteen hyperplanes equal. Thus it
is $A_4$, acting by a three-cycle on the levels
since a trivial action gives the same contradiction.
In particular $V$ acts trivially on these levels.
The fifteen conjugates occur in five triples
of parallel hyperplanes, each triple using all
three levels. Exactly five lines of the orbit
are active at every ternary argument.

Suppose now $r_-=c$. Take $d=l^2$ for any
$l\ne0$. The image conditions hold for all
of $V$, so the individual sign is $V$-invariant.
At least one involution $h$ prescribes positivity,
since $\operatorname{Tr}(lt)\in\mathbf F_2$, if required, takes
both values as $t$ runs through nonzero elements.
The five-axis line $L$ is therefore stable under
$V$ and inverted by $h$, and its stabilizer
is exactly $V$ as before. The conclusions about
$H$ apply. The three-level case is impossible:
its ternary line would be inverted by $h$,
whereas $V$ fixes all three levels.

In the one-level case the sign has ternary
center with zero level $H$. At every center
level the sign is positive at five-primary
argument zero, since the level can be realized
on the $h$-fixed locus by averaging. Hence each
of the three conditional positive proportions
is at least $1/5$, and all are exactly $1/5$
by their average. Each level thus uses a
$V$-stable five-primary line inverted by $h$.
These three lines are distinct: a repeated
line would have fifteen conjugates but be
active on proportion at least $2/3$.
They must belong to the same orbit. Indeed
each orbit so obtained contributes at least
$15/3=5$ active lines on average by transport,
and two such orbits exceed seven.

Finally the $V$-stable lines in the orbit of
$L$ correspond to $N_G(V)/V$, since the
stabilizer is exactly $V$. The normalizer is
the point stabilizer $A_4$: it preserves the
unique letter fixed by $V$, and the three
double transpositions on the other four letters
are permuted by that stabilizer. Its quotient
cycles the three involutions, so the kernels
of the actions on the three lines are precisely
the three subgroups of order two in $V$.
Only two lines are inverted by $h$, a
contradiction. Thus for binary $c$ only
$\alpha=-(-1)^c$ remains possible among
the exceptional tuples, in either subgroup case.

\emph{The remaining stabilizers of the prescribed lines.}
Continue to assume $|\alpha|=1$. Consider all
the five-axis lines forced by the negative mean
and at least one prescription, and include
their conjugates. Either they form a single
orbit of size ten, or they form at most three
orbits of size six. The respective stabilizers
are the normalizers of cyclic subgroups of
orders three and five.

First, every active five-primary line is active
on a proportion at least $1/3$ of the ternary arguments.
This follows directly from the star and rectangle
descriptions: a nonempty set of use for one
character contains a ternary level or a
disagreement set on independent coordinates
of proportion at least $4/9$, or is the whole
space. Thus even counting all active lines there
are at most $21$, by averaging the bound seven.

For any line inverted by an involution its
stabilizer has even order. Order two would
give thirty conjugates. Orders twelve and sixty
are impossible by generation by three-cycles,
and orders twenty and thirty by simplicity
and the coset actions. This leaves orders four,
six and ten. In order four the stabilizer is
the unique Klein four containing the involution,
as seen from its centralizer in $A_5$. For
orders six and ten the Sylow subgroup of odd
order is normal by the Sylow counts, and its
normalizer has precisely the stated order:
there are ten subgroups of order three and six
of order five, by counting cycles and applying
Sylow conjugacy.

Suppose a prescribed line has stabilizer $V$.
We need only the single prescribing involution
$h$, without invariance of the individual sign
under the rest of $V$. The common hyperplane
argument gives five active lines in this orbit
at every argument, and its ternary direction
has stabilizer $A_4$ acting transitively on
the levels. As $h$ fixes the levels, the
three-level case is again impossible. The
ternary center argument therefore gives at
each level a five-primary line inverted by $h$,
used on that entire level.

No such line can lie outside the original
orbit. Indeed at most two further lines are
active at each argument, so an additional
orbit would have size at most six and hence
exactly six. Its lines would each be active
on a proportion exactly $1/3$ of the arguments. In
particular the line used on the given center
level would have precisely that level as its
entire set of activity. Its stabilizer of
order ten would preserve the direction of
this level, impossible inside $A_4$. Thus all
three lines come from the original orbit.
They are distinct by the common hyperplane
description, and stable under $V$ since their
stabilizers are Klein groups containing $h$.
Again only two are inverted by $h$. This
excludes the orbit of size fifteen.

Finally suppose a prescribed line has orbit
size ten and there is another orbit of prescribed
lines. That other orbit contributes at least
two active lines on average. Each line of the
ten is therefore active on proportion at most
$1/2$. The argument giving the initial ternary
hyperplane for the prescribed sign and then
the common hyperplane for all characters applies
unchanged: the comparisons used there are with
$5/9$ and $2/3$, both strictly above $1/2$.
The direction stabilizer contains the subgroup
of order six, which is maximal.

Indeed the
only possible proper larger orders are twelve
and thirty, and a subgroup of order six cannot
lie in $A_4$ since that would give an index-two
quotient of a group generated by three-cycles.
If the direction stabilizer is $G$, simplicity
makes all the levels fixed. Otherwise the ten
directions are distinct. In either case the
ten hyperplanes intersect pairwise, requiring
$10\cdot64>480$ distinct two-primary characters.
This contradiction proves the alternatives.
In particular in the single orbit of size ten
the activity proportion of each line must be
at least $5/9$ by the same argument with any
strict upper bound below $5/9$.

\emph{Small supports exclude both exceptional tuples.}
We prove that $\alpha=0$. First we sharpen
the fixed-slice count. For any nonzero half
difference $H$ of level averages as above, if
its support has size $m\le80$, that support is
a coset of a subgroup of order $64$ in
$\widehat K_2$.

Indeed $a_k=8\widehat H(k)$ is a Gaussian
integer of modulus at most $8m/512\le5/4$.
Every nonzero $a_k$ is therefore a fourth root
of unity. By Parseval their number $n$ is
$m/8\le10$. At each support point $\psi$ the
$n$ phases
\[
                H(\psi)a_k\psi(k)\qquad(a_k\ne0)
\]
sum to eight by inversion. Their total deficit,
measured by $1-\operatorname{Re}$ of each phase,
is $n-8$. For fourth roots this deficit is
unchanged by inversion and subadditive under
multiplication: a nonidentity factor contributes at
least one and the maximum deficit is two.
For three support points $\psi_1,\psi_2,\psi_3$
multiply their phases coordinatewise, inverting
the middle list. The real part of the sum is
at least $n-3(n-8)>0$. But the sum is
\[
 8H(\psi_1)H(\psi_2)H(\psi_3)
              H(\psi_1\psi_2^{-1}\psi_3).
\]
Thus the support is closed under this ternary
operation. Translating one point to the identity
gives a subgroup. Its order is a power of two
between $64$ and $80$, proving the claim.

In particular if at most $80$ characters use
an active line, the entire set of such characters
is one coset of size $64$. It is the union of
the supports for the various pairs of levels,
and two distinct cosets of size $64$ have
intersection of size at most $32$ (translate
a common point to the identity). Their union
would already have size at least $96$.

Work now at the translated ternary origin.
For each $1\ne h\in V$ take one prescribed
sign of mean $-9/15$ as above, and denote its
five-axis line by $L_h'$. In what follows, a prescribed
character is the two-primary character indexing such a sign.
Variation on an odd primary component refers to the sign
function indexed by that character.
Transport by $V$ preserves this slice since the
odd lift factor is invariant. The stabilizer
of $L_h'$ in $V$ is precisely $\langle h\rangle$
by the orders six and ten just proved.
Thus the three choices give three disjoint
pairs of active lines, since $V$ is abelian
and the stabilizers of the pairs' members
differ from pair to pair. The two members of
each pair have equally many characters by
transport. As there are at most $480$ available
characters, one of the chosen $L_h'$ has at
most $80$. Its set of characters is therefore
a coset $\psi_0 U$ with $|U|=64$, where we
take $\psi_0$ to be the prescribed character.

On this coset the action is as follows. In the
coordinates after division by $\chi_*$, transport
by $s\in V$ sends $\psi$ to $\psi'$ with
\[
       \psi'(sk)=\psi(k)\,q_s(2k)^{-1}
                     \qquad(k\in K_2),
\]
where $q_s=q_t$ for $s=h_t\ne1$ and $q_1=1$.
Indeed the ratio of the two-primary lift factors
is $\theta(\delta_k^s/\delta_k)^2=q_s(2k)$
by squaring the lift. The origin is fixed and
the odd factor transports without a change of
origin. In particular the action is affine
with linear part the dual action. Since $h$
preserves the line, it preserves the coset,
so the annihilator $U^\perp\subset K_2$ is
$h$-stable and has order eight.

Every $k=(x,y,z)$ in $U^\perp$ has $\bar y=0$.
Indeed if it has order four then
$2U^\perp$ has order two: an abelian group
of order eight and exponent four containing
such an element is of type $(4,2)$. Its unique
nonzero double is fixed by $h$, hence belongs
to $J_0^h=J_0^V$. This gives $\bar y=0$,
which also holds for elements killed by two.

For these $k$, every $s\in V$ satisfies
$(s-1)k\in J_0^V$ by the difference formula,
and $q_s(2k)=1$. The character $\psi_0$ is trivial
on $J_0^V$ by its restriction $\lambda$. Thus
its transport agrees with $\psi_0$ on $U^\perp$,
using the displayed formula also for $s^{-1}$.
It belongs to $\psi_0U$ by character duality.
Taking $s\notin\langle h\rangle$ gives a
character using both $L_h'$ and the distinct
line $sL_h'$ on the same slice, a contradiction.

Consequently only the seventeen tuples with
$\alpha=0$ remain for each $c$. In the transitive
case $|K_2|=512$, $2K_2=J_0$ under consideration,
the lower bound $13/15$ for the mass outside
$K_2$ now holds without any further condition
on the translated orbit totals.

\emph{Exclusion of every prescribed mean $-9/15$.}
In fact the preceding contradiction only needs
one prescribed sign of this mean. To see why,
put $b=lt$ for a prescription at $h_t$. Then
\[
 w=1+(r+c)^2b^2,\qquad
 r+\operatorname{Tr}(b)=\epsilon
                \quad\text{in the larger subgroup case}.
\]
The multiset of the four scaled means as $\xi_l$
varies depends only on $w,r$ for the fixed array.
For any other $t'\ne0$ take $l'=b/t'$ and
$d'=(l')^2+(r+c)t'$. This preserves the condition
$r+\operatorname{Tr}(b)=\epsilon$ when imposed, and one of the four extensions
again has scaled mean $-9$. Thus all three
involutions have characters at the same translated
origin. This argument does not require invariance
of that origin under the order-three complement.

The dependence of the exclusion
on the exceptional tuples was only in supplying
these characters. For each character the proportion
$1/5$ and the fixed locus prescription give the
inverted five-axis line. If its stabilizer is
$V$, the common hyperplane and three inverted
lines argument uses only that individual sign,
the seven-line bound and transport. Hence each
of the three stabilizers has order six or ten.
The disjoint pairs and small coset argument
then applies verbatim, since each character still
restricts trivially to $J_0^V$ after division
by $\chi_*$. This proves the exclusion.

The resulting count is as follows, with the larger
case counted for either fixed value of $\epsilon$.
\[
\begin{array}{c|c|rrrr|r}
 c& L_{h_t}\cap K_2 &T=0&T=2&T=3&T=4&\text{total}\\ \hline
 \mathbf F_2&\text{either}&1&6&2&0&9\\
 \mathbf F_4\setminus\mathbf F_2&I_t&1&6&4&0&11\\
 \mathbf F_4\setminus\mathbf F_2&
 I_t+\langle g_t\rangle&1&6&4&2&13
\end{array}
\]
The seventeen tuples are treated as follows.
In the following list all unmentioned entries
are zero. For $T=0,2$ there is either the zero
tuple or a $+1$ and a $-1$ at distinct nonzero
indices of $x$. None gives $-9$.
For $T=3$ we have $d_1=\pm1$ and
$y_1=-y_0=\pm1$. A scaled mean $-9$ requires
the term at $g=1$ and $(-1)^r y_w=-1$.
For nonbinary $c$ the term occurs only at
$w=1+r+c$ outside $\mathbf F_2$, where $y_w=0$.
For binary $c$ take $r=c$, so $w=1$ for all
$b$ and both values of $\operatorname{Tr}(b)$ are available.
This excludes $(-1)^c y_1=-1$. For $r\ne c$
the term occurs at zero, giving the same
$(-1)^r y_0=(-1)^c y_1$, hence no further exclusion.

For $T=4$ there is a single $d_g=\pm2$.
Whenever its term occurs the four scaled means
include $-9$. Again $r=c$ suffices in the binary
case. Otherwise the term occurs precisely when
$b=g(r+c)$, by equating the two expressions
for $w$ and using $(r+c)^3=1$. This always
works in the smaller subgroup case. In the
larger case the required value of $\epsilon$ is
\[
       \epsilon=\operatorname{Tr}(gc)
                      +r(1+\operatorname{Tr}(g)).
\]
For $g=1$ one choice of $r$ always works.
For the other two indices exactly one has
$\operatorname{Tr}(gc)\ne\epsilon$, leaving its
two signs. In particular the mass outside
$K_2$ is at least $53/60$ when $c$ is binary
or the smaller subgroup occurs.

\emph{The boundary mean $-5/15$.}
Suppose a prescribed sign has this mean, so its
positive proportion is $1/3$. For at least one
such sign the entire five-primary axis is positive.
We prove this by first excluding a possible
configuration of ternary arguments.

For any order-five line with fifteen conjugates,
every character using it must do so on one and
the same ternary hyperplane. To extend the earlier
proof beyond the prescribed mean $-9/15$, the
only issue is the absence of an initial
hyperplane. In its absence the star and rectangle
analysis of disagreements leaves only sets of
the form
\[
       \{x:\text{exactly one of }u(x),v(x)
                            \text{ is zero}\},
\]
where $u,v$ are affine ternary coordinates with
independent linear parts. Indeed any larger
disagreement would exceed $7/15$. We call the
span of these two linear parts the direction
space of this set.

Two different such sets cannot occur for the
same line. With equal direction spaces their
union has proportion at least $5/9$ by counting
on the common nine-point quotient. With disjoint
direction spaces the events are independent.
If the spaces meet in dimension one, condition
on the common coordinate. The events are then
independent, each with conditional proportion
at most $2/3$, since the four points contain
no affine line. The intersection thus has
proportion at most $(2/3)(4/9)$, again giving
a union larger than $7/15$. Thus the set is
unique and its direction space is intrinsic.
Moreover sets with different direction spaces
always intersect. In the dimension-one
intersection case each occupies at least two
of the three levels of the common coordinate,
since a level is an affine line of three points
and cannot contain all four points. Two such sets of levels
meet, and on a common level the two events are
independent, each of positive proportion. The
common coordinate need not take all three values:
on $(\pm1,0),(0,\pm1)$ the form $x+y$ omits zero.

The fifteen conjugate sets would therefore
require disjoint sets of two-primary characters
whenever the direction spaces differ. The
stabilizer of a direction space contains the
Klein four stabilizing the corresponding line.
If it equals that Klein group, the count is
at least $15\cdot64$. For stabilizer $A_4$
there are five groups of three sets on a common
nine-point quotient. Within each group two of
the three sets must intersect since $3\cdot4>9$,
requiring at least $5\cdot128$ characters in
total. Finally if the direction space is stable
under $G$, the affine action on the quotient is
trivial: its affine group has order $9\cdot48$,
prime to five, and $G$ is simple. All fifteen
sets would coincide. Each alternative exceeds
the available $480$ characters. This proves
the hyperplane assertion.

Now suppose a prescribed sign of positive
proportion $1/3$ varies on the five-primary
axis. Its line is inverted by the prescribing
involution $h$ as before. It cannot have
fifteen conjugates. Otherwise its hyperplane
has direction stabilized by $A_4$ and all
levels fixed by $h$. The rectangle is excluded
by the disagreement calculation. In a star
with five-primary center, some two ternary
slices differ, necessarily on that hyperplane.
They depend only on its defining coordinate:
independent nonconstant slices would disagree
on a proportion at least $4/9$, and a single variable
giving the hyperplane determines its direction.
Comparing each other slice to either differing
slice gives the same conclusion. Off the
hyperplane the sign is then constant on each
of the other two ternary levels, necessarily
positive by realizing that level on the fixed
locus with five-primary argument zero. This
already exceeds the total positive proportion.

For a ternary center, its zero level is the
hyperplane. Each level contributes at least
one positive five-primary level by the same
fixed locus argument. The three counts sum to
five, so none is constant. Each line is inverted
by $h$. The earlier stabilizer argument applies:
five lines of the original orbit are active
everywhere, an additional orbit of six would
force a subgroup of order ten inside $A_4$,
and the original orbit cannot supply three
distinct lines inverted by $h$ and stabilized
by its Klein group. This rules out fifteen
conjugates in both cases.

Consequently whenever the axis varies its line
has stabilizer of order six or ten. If every
prescribed sign of mean $-5/15$ varied there,
holding $lt$ and $r$ fixed as before would give
three characters with disjoint pairs of lines.
The small coset contradiction would apply.
Hence for some prescribed character the sign is positive on the entire
axis. For this character every fixed five-primary
argument gives a ternary positive set containing
zero, of proportion at least $1/3$. Equality
of the average forces every such set to be
the kernel of a ternary line. For five-primary
arguments fixed by $h$ that line is inverted
by $h$, since its kernel contains the whole
$h$-fixed ternary locus.

\emph{Six five-primary directions at the boundary mean.}
We show that a prescribed mean $-5/15$ requires
an orbit of six order-five lines on each of
which the stabilizing subgroup of order five
acts transitively on the five levels of the
dual by translations.

Choose the character with ternary kernels just
constructed. On the five-primary dual use an
origin fixed by the normalizer $A_4$ of $V$,
obtained by averaging an orbit with multiplicity
over its twelve elements, since twelve is
invertible on this primary group. This is a
$V$-fixed argument in the previous coordinates.
At this argument the ternary kernel has a line
$T$ inverted by the prescribing $h$. It must be
stable under $V$. Otherwise its stabilizer in
$V$ is $\langle h\rangle$, and transporting by
the order-three complement gives three disjoint
pairs under $V$ on this same five-primary slice.

Indeed the conjugated stabilizers in $V$ are
the three distinct subgroups of order two.
Transport may translate the ternary levels,
but preserves their directions. The bound of
seven and the small coset argument apply with
the primes exchanged: the half differences
still average over odd sets and the two-primary
annihilator calculation is unchanged. Each
transported character is still trivial on $J_0^V$
after division by $\chi_*$, since the complement
normalizes $V$ and preserves $\theta$. This
gives the same contradiction as before.

The stabilizer of $T$ in $G$ is exactly $V$,
since $h$ inverts it and neither $A_4$ nor
$G$ acts nontrivially on a stable ternary line.
Thus $T$ is active on at most $7/15$ of the
five-primary arguments. The ternary kernels of the corresponding
sign function cannot be constant. Their variation
must be governed by a single five-primary
line $L$. Indeed at least two ternary directions
occur, and a rectangle is impossible by the
mean formula, so the star has five-primary
center. Write $T_s$ for the ternary line at
level $s$ of $L$, with $T_0=T$. The center
is stable under $h$ by uniqueness.

The orbit of $L$ has size at most fifteen,
since two distinct kernels disagree on $4/9$
of the ternary arguments and $7/(4/9)<16$.
Size fifteen is impossible by the common
hyperplane assertion, as $4/9>1/3$.
Suppose the stabilizer is $A_4$ or $G$.
As it contains $h$, in either case it contains
$V$ and acts trivially on $L$ (the unique
letter fixed by $h$ determines the point
stabilizer). Then $h$ fixes all five levels
and inverts each $T_s$. To handle this case
and the remaining orders we give the following
additional count.

In that case $A_4$ acts trivially on the
levels too, since its generators of order
three act trivially in the affine group of
order twenty. Every level contains an
$A_4$-fixed argument by averaging. Thus the
argument for $T$ applies separately to each
$T_s$, giving stabilizer $V$. For each $s$
the three conjugates of $T_s$ under $A_4$
are active throughout this level.

If the center
has stabilizer $G$, the levels are fixed by
$G$ and all fifteen conjugates are active
there, impossible. Otherwise for each level
the fifteen conjugates are active in triples
on the corresponding transported levels of
the five different center lines. These five
triples are disjoint, since the stabilizer
of $T_s$ is contained in the center stabilizer.
If $k$ levels give ternary lines from one
orbit, this forces each of its fifteen lines
to be active on at least $k/5$ of the arguments:
within $V$-stable lines of the orbit there is
only one normalizer triple. Summing over the
orbits gives at least $15\cdot5/5=15$ active
lines on average, again impossible.

The remaining center stabilizers have orders
six or ten by the subgroup count. Let $m=10$
or $6$ be the number of centers. Transport the
incidence of $T$ with the zero level of $L$.
The stabilizers of the two directions meet in
$\langle h\rangle$, so there are thirty
incidences. Each ternary direction is incident
with two centers, and each center with $30/m$
ternary directions. We may view the ternary
directions as edges joining their two centers.

For $m=6$ these are all pairs of centers, since
the order-five subgroup fixing one center
cycles the other five (it normalizes no other
Sylow five-subgroup). For $m=10$ identify the
centers with the pairs of letters fixed by
the corresponding order-three subgroups.
The two centers incident with $T$ are the
two transposed pairs of $h$: they are distinct
and $h$ preserves both pairs. Thus the edges
are exactly the fifteen unordered pairs of
disjoint pairs of letters, by transitivity.
In both cases the graph has no repeated edges.

If the center stabilizer fixes its distinguished
level, every incident edge is active there.
For six centers, two distinct lines admit their
two distinguished levels simultaneously, giving
$5+5-1=9$ active edges. For ten centers take
two intersecting pairs of letters. At most
six lines lie in the span of the two corresponding
five-primary lines. Of the at least four centers
outside that span choose one other than the
unique pair disjoint from both original pairs.
The three levels can be realized simultaneously
by independence. At most one edge joins two
of these centers, so at least $3\cdot3-1=8$
edges are active. Both counts contradict seven.

Finally $h$ fixes the distinguished level, and
together with the normal cyclic subgroup of
odd order generates the center stabilizer.
An order-three subgroup acts trivially on
five levels by the affine group order. Thus
only six centers remain, and the order-five
subgroup must act by nontrivial translations,
as claimed.

\emph{The possible kernels at the five levels.}
Write the six centers as vertices of the complete
graph just obtained. At each vertex its five
levels correspond bijectively to its incident
edges. Indeed the order-five subgroup cycles
both lists and transports the original incidence.
At each level the ternary kernel of the character
must use the designated edge line or a single
$G$-fixed ternary line common to all exceptions.

To prove this, each of the fifteen edge lines
is active throughout the union of its two
designated level sets. These are independent
affine hyperplanes on the five-primary dual,
so the union has proportion $9/25$. A third
distinct affine hyperplane would contribute
at least $1/5-2/25$ more, since two distinct
hyperplanes are disjoint or meet in proportion
$1/25$. But $12/25>7/15$, violating the bound
for this orbit. This rules out every assignment
of an edge line to a wrong level.

The remaining average number of active ternary
lines is at most
\[
                  7-15\cdot9/25=8/5 .
\]
A further direction used on a whole level
therefore has orbit size at most eight. By
simplicity and the subgroup orders the only
possibilities are one, five and six. In an
orbit of size five the stabilizer of a direction
is a point stabilizer $A_4$. It acts transitively
on the six centers: its intersection with each
center stabilizer has order at most two by
divisibility, hence its orbit has size at least
six. Thus each direction in this orbit is used
on at least one level of each center. Already
two centers give $5\cdot9/25>8/5$ active lines
on average from this orbit alone.

In an orbit of size six the direction stabilizer
is a normalizer of order ten. If it preserves
the given center, it is the full stabilizer
there, so transport uses the direction on all
five levels. Otherwise it takes the center to
at least one other center, again giving at least
$9/25$ per direction. Both are impossible.
A fixed direction is used at all levels by
transport under the order-five group, so at
most one such direction occurs. Here activity
at all levels allows the two-primary character
to vary.

For the original character $h$ inverts the
five-primary center. Indeed conjugation by $h$
inverts the translating subgroup of order five,
so its linear part on the levels is inversion.
As $h$ fixes level zero, it pairs the other
four levels by negation. The character is
$h$-invariant and uses the designated line at
zero. Consequently it replaces either neither,
one or both of the two opposite pairs by the
fixed direction.

There is a further restriction if a replacement
occurs. At a five-primary argument let each
vertex select the neighbor specified by its
level. If $D$ counts the pairs selecting one
another, at least $6-D$ edge lines are active.
For each of the fifteen pairs the probability
of mutual selection is $1/25$ by independence
of two levels, so $\operatorname{Avg}D=3/5$.
On proportion at least $2/5$ there is no mutual
selection. There the fixed direction and six
edge lines exhaust the seven available lines.
At least six of their seven sets of two-primary
characters must be cosets of size $64$: otherwise
the equalities and bounds for small supports,
with primes exchanged, give at least
$5\cdot64+2\cdot81>480$ characters.

\emph{An overlap contradiction excludes the boundary mean.}
Fix an edge and denote its two designated
five-primary hyperplanes by $A,B$. For an
individual two-primary character the set of
arguments using this ternary line, if nonempty,
is one of
\[
                 A,\quad B,\quad A\cup B,\quad
                 A\mathbin{\triangle}B .
\]
To prove this, recall that the union over all
characters already contains $A\cup B$ and has
proportion at most $7/15$. Less than $3/25$
is available outside $A\cup B$. Thus any full
hyperplane occurring must be $A$ or $B$.

By the star and rectangle descriptions it
remains to consider disagreements of signs on
two independent five-primary coordinates.
Indeed a five-primary center gives whole levels,
a ternary center gives a union of disagreements
by comparing pairs of levels, and the rectangle
branches give agreement or disagreement, with
agreement converted to disagreement by reversing
one sign. Constant or parallel comparisons give
whole levels. For independent nonconstant signs
with $i,j$ positive levels the number of pairs
in the disagreement is $5(i+j)-2ij$. For
$1\le i,j\le4$ only eight and eleven are at
most $25\cdot7/15$. Up to interchanging and
simultaneously complementing the signs these
come from $(1,1)$ and $(1,2)$.

In either case an affine line in the coordinate
plane contains at most four disagreement points.
This follows by counting on rows and columns,
and on a line projecting bijectively to both
coordinates the bound is even $i+j$. A
hyperplane independent of the coordinates
captures only a fifth of the disagreement.
Thus $A,B$ together capture at most $8/25$,
excluding eleven. For eight the disagreement
is the symmetric difference of two levels.
Both must be $A,B$: if neither is, the two
given hyperplanes each meet the disagreement
in proportion at most $2/25$, by intersecting
its two levels. If just one is, the other
captures at most $1/25$ more outside that
level, giving at most $5/25$ in total. Both
bounds leave at least $3/25$ outside. This
proves the list, which is closed under nonempty
unions.

Let $n$ count the characters using the edge on
$A$ alone, and $p$ those using it on the union
or symmetric difference. The count for $B$
alone is also $n$ by the transitive action on
the thirty incidences. Both numbers are
independent of the edge. A character counted
by $p$ cannot use another edge. Indeed its
set of use depends on two five-primary
directions, ruling out a five-primary center.
With ternary center only the center line is
used on that side, and in a rectangle the
other branch has proportion at least $16/25$,
too large for another edge. To see explicitly
that no single coordinate suffices, the two
proportions $9/25,8/25$ are not multiples
of $1/5$. A character counted on single
hyperplanes can occur at most five times by
disjointness. Counting over all edges gives
\[
      6n+15p\le480,\qquad 64\le n+p\le80 .
\]
Here $n+p$ is the number using the edge at
any point of $A\setminus B$, so the lower
bound follows from the half differences.
The small support argument strengthens this
to $n+p=64$ and gives $9p\le96$, hence $p\le10$.

Take the edge $T$ of the original character
$\psi_0$, with $A$ the zero level at its
original center. This character uses $T$ exactly
on $A$, since no other level of that center
is allowed for $T$. The set of characters
using $T$ at a point of $A\setminus B$ is
independent of the point by the list and is
a coset $\psi_0U$ of size $64$. The corresponding
coset on $B\setminus A$ intersects it in
exactly $p$ characters.

The involution $h$ preserves both endpoints
and their designated levels, hence preserves
$\psi_0U$ under affine transport. As in the
small coset argument $U^\perp$ has order eight
and all its doubles lie in $J_0^V$. For
$s\in V\setminus\langle h\rangle$, transport
therefore sends $\psi_0$ into $\psi_0U$, since
the character is trivial on $J_0^V$. But $s$
preserves the edge and exchanges its endpoints,
so the two cosets intersect. Moreover
$U^\perp\cap sU^\perp$ has order at least two.
If $U^\perp$ contains an element of order four,
its nonzero double is fixed by $s$. Otherwise
the two groups are three-dimensional subspaces
of the five-dimensional $K_2[2]$. Their sum
thus has order at most $32$ in either case.
The intersection of the two cosets consequently
has size at least $512/32=16$ by duality,
contradicting $p\le10$. This excludes every
prescribed mean $-5/15$.

Imposing this additional exclusion on the
previous list gives
\[
\begin{array}{c|c|rrrr|r}
 c &\text{case}&T=0&T=2&T=3&T=4&\text{total}\\ \hline
 \mathbf F_2&\text{smaller or larger with }\epsilon=c&1&0&2&0&3\\
 \mathbf F_2&\text{larger with }\epsilon\ne c&1&4&2&0&7\\
 \mathbf F_4\setminus\mathbf F_2&\text{smaller}&1&2&0&0&3\\
 \mathbf F_4\setminus\mathbf F_2&\text{larger}&1&4&0&2&7
\end{array}
\]
One may reproduce the table by taking both
values $r\in\mathbf F_2$ and all three nonzero $b$, imposing
$r+\operatorname{Tr}(b)=\epsilon$ only in the
larger case. At $w=1+(r+c)^2b^2$ discard the
tuple if any of $H_r(w)\pm n'\pm n''$ equals
$-1$, since the scaled mean is four times
this integer minus one.

\emph{Two prescriptions at a common image character.}
Suppose $c$ is binary. Take $r=c$, $d=l^2$
with $l\ne0$, so each of the four signs is
$V$-invariant. We claim that a sign with scaled
mean $-1$ or $3$ can satisfy at most one of
the three prescriptions. In fact if it satisfies
even one, its scaled mean must be $-1$ and it
has a ternary center with positive counts
$5,1,1$ in some order.

Fix a prescribing involution $h$. First suppose
some five-primary line of this sign has orbit
size fifteen. Its use on exactly one ternary
hyperplane was proved above. In a rectangle
the two proportions of use would be $4/9,5/9$,
so this case is a star. With a five-primary
center the same comparison of differing ternary
slices as for the boundary mean shows that the
sign depends on the ternary argument only
through the coordinate defining the hyperplane.
With ternary center this is already the center
coordinate. Its direction has stabilizer $A_4$
containing $V$, since $V$ preserves the center
coordinate line in the ternary center case,
and preserves the unique five-primary line
and hence its hyperplane in the other case.
Thus $V$ fixes all three levels.

At every level the five-primary slice is positive
at zero by the prescription. Each varying slice
therefore uses a $V$-stable line inverted by
$h$, with one or three positive levels. Such
a line has fifteen conjugates. Two distinct
orbits would contribute at least ten active
lines on average. Also the same line cannot
be used twice. Among the three $V$-stable
members of the one orbit only two are inverted
by $h$, and only one is inverted by two given
distinct involutions. The sum of the three
positive counts must be seven or nine. With
at most two varying slices the only possibility
is $5,1,1$, requiring two distinct lines and
therefore only one prescription. In particular
there is a ternary center.

It remains to justify that some line of orbit
size fifteen must occur. Suppose otherwise.
The five-primary axis is identically positive,
since variation there would give a $V$-stable
line inverted by $h$. This excludes a rectangle
by setting both ternary coordinates to zero.
Both primes occur, since the reduced denominator
of either mean is fifteen.

For a ternary center, suppose first that $V$ acts
nontrivially on it. Its fifteen
conjugates force activity on proportion at
most $7/15$. But the zero level is identically
positive, and the two other levels together
have six or eight negative levels out of
twice five. At least one has negative proportion
at least $3/5$, forcing the center to be active
there by comparison with zero. Thus $V$ must
fix every level. Each varying leaf is then
$V$-stable and inverted by $h$ by the fixed
locus prescription, a contradiction.

Finally a five-primary center is $V$-stable
and hence fixed pointwise under our assumption.
Its stabilizer contains $V$ and cannot equal
$V$ by the excluded orbit size, so is $A_4$
or $G$. Every center level is fixed by $V$.
Each varying ternary slice is positive at zero
and uses a $V$-stable line inverted by $h$,
so has exactly one positive level. Constant
slices have three. Thus four or three of the
five slices vary, respectively.

As in the
six-center argument, the normalizer $A_4$
fixes every level and transports each varying
ternary line through a triple. With stabilizer
$G$ all fifteen lines would occur on a single
level. With stabilizer $A_4$, each varying
level contributes three to the average number
of active ternary lines: for a fixed center
the levels are disjoint, and for distinct
centers the triples are disjoint since each
ternary line has stabilizer a Klein group
whose normalizer determines the center in
this orbit. Thus the average is at least nine,
again impossible. This proves the claim.

For the smaller subgroup all three prescriptions
hold. In the larger case with $\epsilon\ne c$
exactly two hold. The zero tuple gives scaled
mean $-1$, and at $T=2$ the remaining choices
have $x_1=0$ or $1$, giving $-1$ or $3$.
At $T=3$ the four scaled means include $-1$
since $(-1)^c y_1=1$ and $|d_1|=1$.
We have therefore excluded both cases. For
binary $c$ only the larger subgroup with
$\epsilon=c$ remains, with one prescription
per character and three candidate tuples.

\emph{Exclusion of the last binary case.}
Take a common image character of scaled mean
$-1$ as in the preceding paragraph. Its two
varying five-primary lines belong to a single
orbit of fifteen. For each line $L$ in this
orbit let $S_L$ be the set of two-primary
characters using it somewhere. Every member
uses it on exactly the same ternary hyperplane
$H_L$ by the common hyperplane result. The
size $m$ of $S_L$ is independent of $L$.
At any ternary argument five lines of this
orbit are active, so $64\le m\le96$.
Equality at the upper end would use all $480$
available characters at every argument. This
is impossible since the chosen character has
a whole level with constant positive sign.

In fact $m=64$. For any nonzero half difference
of level averages at a point of $H_L$, let
$m'$ be its support size. In the notation
of the small support argument
\[
             m'/8=\sum_k |a_k|^2,\qquad
                    a_k=8\widehat H(k)\in\mathbf Z[i].
\]
The sum on the right is even: modulo two each
norm is the sum of the real and imaginary parts,
and $\sum_k a_k=8H(1)$. Thus $m'<96$ forces
$m'\le80$. Each such support is a coset of
size $64$, and two distinct ones would already
require $96$ characters. Their union is $S_L$,
so $S_L=\psi_0 U$ for any character $\psi_0$
using $L$, with $|U|=64$.

For either of the original two lines, $U^\perp$
is $V$-stable. It contains an element of $J_0$
outside $J_0^V$. Otherwise $\psi_0$ would be
trivial on $U^\perp\cap J_0$, since its restriction
$\lambda$ kills $J_0^V$. Its restriction to
$U^\perp$ would then extend trivially across
$J_0$ and hence to $K_2$, giving an element
of $S_L$ trivial on $J_0$, which is impossible.
The differences under $V$ of an element
$(2u,2v,0)$ with $v\ne0$ fill $J_0^V$.
Thus $U^\perp$ contains this plane and one
more independent vector of $J_0$. Its order
is eight, so $U^\perp\subset J_0$. Consequently
$S_L$ contains all extensions of $\lambda$.
By transport every $S_L$ in the orbit is a
union of entire restriction classes.

We record the signs on such a coset. At a fixed
argument in $H_L$ the five-level signs of any
two members of $S_L$ agree up to an overall
sign. Indeed each pair of levels gives either
an identically zero half difference or one
supported on all of $S_L$, so the partition
into equal signs is the same. For a nonzero
half difference the ratio between its values
at $\psi_0\xi$ and $\psi_0$, for $\xi\in U$,
is a character of $U$. To see this, precisely
eight coefficients $a_k$ are nonzero and all
are units. At each support point the eight
phases in inversion must agree since their
sum has modulus eight. The ratio is therefore
$\xi(k)$ for any one of these indices $k$.

In particular the relative sign on extensions
of any given restriction is a character of
$\widehat Q$, independent of the restriction
inside $S_L$. It is also independent of the
argument in $H_L$. Indeed each member uses
$L$ on a single ternary level. A rectangle
cannot give this proportion, and in a star
with five-primary center comparison of the
ternary slices as above forces dependence
only on the coordinate defining $H_L$. For
a ternary center this is immediate. Thus
triviality of the relative character is a
property of $L$ alone, preserved by transport
since the affine bijection on extensions
carries each restriction class onto a restriction
class and the origin displacement belongs to
$J_0$. It holds for all fifteen lines or none.

At the original $l$, all four common image
characters have the same prescription. On
each of the two varying levels they must agree
with the character: the ternary level is fixed
by $h$ and can be attained on its fixed locus,
and the five-primary argument zero is fixed.
The two levels therefore each have sign sum
$-3$ on five levels. Even full positivity on
the remaining level gives scaled mean at most
$-1$. This excludes $T=3$, which requires
a scaled mean $7$ among the four.

For the zero tuple every extension has scaled
mean $-1$. If the two relative characters
were nontrivial, some $\xi\in\widehat Q$ would
be negative under both, since two nonzero
binary linear forms are equal or independent.
The extension $\psi_0\xi$ would then have two
sign sums $+3$, giving scaled mean at least
$3+3-5=1$. Thus both characters are trivial.
Every extension agrees on the two varying
levels and must be identically positive on
the third to attain $-1$. This proves equality
of the full odd signs throughout the restriction
class. Transport gives the same conclusion for
every nontrivial restriction, and the trivial
row was constant already. Inversion now puts
the support in $J_0\oplus O$, contradicting
generation of $K$ by support ratios. This
finishes the exclusion of binary $c$.

\emph{The ternary slice for a prescribed scaled mean $-1$.}
Choose any five-primary argument fixed by the
normalizer $A_4$ of $V$, as in the six-center
argument, and use it as origin. For every
prescribed sign of scaled mean $-1$ the entire
ternary slice there is positive.

Suppose it varies on a line $T$. The prescribing
involution $h$ inverts $T$, and the order-three
transport and small coset argument at the fixed
five-primary argument again gives stabilizer
$V$ for $T$. This step used only variation at
that argument, the prescription and triviality
of the character on $J_0^V$. Hence $T$ is active
on proportion at most $7/15$.

First exclude a rectangle. In the rectangle
formula the five-point sign $P$ has mean
$-1/5$, hence two positive levels. The branch
using $T$ is selected by disagreement with
$Q$ or $-Q$. With $j$ positive levels for
this latter sign the disagreement has $10+j$
points out of twenty-five. Thus $j=1$ and the
set of use $E$ has eleven points on the quotient.
Every affine line there contains at most four
of them, and lines containing four are parallel:
an oblique line contains at most three, and
only the direction varying the coordinate with
one positive level can give four.

In fact every character using $T$ must do so
on exactly $E$ (identifying sets with their
inverse images). Outside $E$ its proportion of activity is at most
$7/15-11/25=2/75$. A whole hyperplane
would add at least $1/25$. Thus by the
disagreement calculation for edge lines every
nonempty comparison has eight or eleven points
on a two-coordinate quotient. If its direction
space differs from that of $E$, conditioning
on the comparison coordinates leaves at most
$4/5$ probability of $E$, by the affine line
bound. The comparison would add at least
$8/125$. On the same quotient even one new
point exceeds $2/75$, and an eight-point
comparison has two nonparallel lines containing
four points each. Only $E$ itself remains.

The fifteen conjugate sets with different
direction spaces intersect pairwise whenever
the spaces differ, since each set projects
onto every level of every nonzero linear form
on its quotient. Indeed both coordinate
projections are full and a missing oblique
level would identify the two binary signs
under a bijection, impossible with different
positive counts. Thus distinct direction
spaces require disjoint sets of characters.
As in the nine-point argument, fifteen spaces
require $15\cdot64$ characters and five spaces
require at least $5\cdot128$, since three
sets of size eleven cannot be disjoint on
twenty-five points. One invariant space would
give trivial affine action: the linear action
has determinant one by perfection, and the
only nonidentity involution of
$\mathrm{SL}_2(\mathbf F_5)$ is $-I$ by
diagonalization. Simplicity therefore forces
trivial linear action, and then trivial
translations. This too requires $15\cdot64$
characters, excluding the rectangle.

For a ternary center the zero level is positive
at the five-primary origin and both other
levels are negative there by inversion under
$h$. Let their five-point positive counts be
$i,j,j$, respectively, using invariance to
identify the latter counts. Thus $i+2j=7$.
The zero slice differs from each other slice
on proportion at most $7/15$. This excludes
$(5,1)$ by the difference in counts. For
$(1,3)$ and $(3,2)$ independent coordinates
give respectively $14/25$ and $13/25$ disagreement.
Hence all slices use the same five-primary
coordinate, so this too is a five-primary
center situation.

Let $L$ be this center, or the original
five-primary center. It is $h$-stable. Its
orbit has size at most fifteen by the general
one-third activity bound and the even stabilizer
orders. Size fifteen would force dependence
on the single ternary coordinate of its common
hyperplane by comparison of slices. The
stabilizer of that direction is $A_4$ and
contains $h$, so $h$ cannot invert $T$.
For stabilizer $A_4$ or $G$ all five levels
are fixed by the normalizer of $V$. Each
varying ternary slice has one positive level
by the prescription and inversion, and each
constant slice has three. Thus four vary,
which exceeds the bound seven by the normalizer
triple count above.

For stabilizer of order six or ten we can
now use exactly the earlier incidence and
overlap contradictions. To specify their
hypotheses, $T$ has stabilizer $V$, is used
throughout the zero level of $L$, and the
two stabilizers meet in $\langle h\rangle$.
These data give the thirty incidences and
force the six-center graph with translations.
No assumption on the remaining four slices
is needed: the two designated hyperplanes of
each edge already preclude a third, and the
character uses $T$ on a union of whole levels
of $L$, hence exactly on its zero level.
Its restriction kills $J_0^V$, so the two
cosets again intersect in at least sixteen
characters against the upper bound ten.
This finishes the proof of slice positivity.

\emph{Simultaneous positivity in the nonbinary case.}
In this paragraph a prescription is always
for a nonzero $l$ and an involution in $V$.
No prescribed character can use a $V$-stable
five-primary line of orbit size fifteen.
Indeed, if it uses such a line $L$, its
hyperplane $H_L$ has direction stabilized by
the normalizer $A_4$ of $V$. The five triples
of the orbit have distinct directions, and
the three lines in its own triple are precisely
the $V$-stable ones. Hyperplanes from different
triples intersect, so the character uses no
line of the orbit outside this triple.

As in the last binary case let $m$ be the
common number of characters using each line.
If $m=96$, every nontrivial restriction at
every ternary argument must use a line in the
orbit. Thus our character must use all three
members of its triple. One is fixed pointwise
by the prescribing involution, which fixes
all ternary levels of this direction as well.
Realizing the corresponding ternary level and
every five-primary level on the fixed locus
contradicts variation. Here we use that the
sign on $H_L$ depends only on the five-primary
argument, as proved in the relative sign
calculation for an orbit of size fifteen.

If $m<96$, the same parity and annihilator
argument gives a coset of size $64$ containing
every extension of the given restriction.
That argument needs only that $V$ stabilizes
the line and the character kills $J_0^V$ after
division by $\chi_*$. Let $h_t$ now generate
the kernel of $V$ on $L$. For this same $l$
we can impose the prescription at $h_t$:
choose $r$ with $r+\operatorname{Tr}(lt)=\epsilon$ if necessary
and then $d=l^2+(r+c)t$. This extension still
uses $L$, again contradicting the fixed locus.
This proves the assertion for either value of $m$.

Every surviving tuple has a prescription of
scaled mean $-1$ for each of the three involutions.
For $T=0$ this is automatic. For $T=4$ the
nonzero term avoids all prescriptions by the
condition $r+\operatorname{Tr}(b)=\epsilon$. For $T=2$ one may always take
$w=0$, since $x_0$ in the array is zero.
Indeed choose $b=(r+c)^{-1}$, which has trace
one for either $r$ since $c$ is nonbinary,
and take $r=\epsilon+1$ if necessary.

Let $X_V$ be the $V$-fixed ternary arguments
in the translated coordinates. At each $x\in X_V$
there is an involution $h$ for which \emph{all}
its prescribed signs of scaled mean $-1$ are
positive on the entire five-primary slice at
$x$. Otherwise select a varying sign for each
involution. Its line is inverted by that
involution since $x$ is fixed. It cannot be
$V$-stable by the preceding exclusion, as a
$V$-stable inverted line has stabilizer exactly
$V$. Thus we obtain three disjoint pairs of
active lines under $V$ on the same slice.
The small support contradiction applies:
one pair has at most eighty characters per
line, and its prescribed character kills $J_0^V$,
so a translate of the character would use both
members. Constant slices are positive by the
prescription.

In particular take any such $x$ as ternary
origin, retaining the $A_4$-fixed five-primary
origin. For this $h$ each indicated sign is
positive on both axes by the preceding ternary
slice result. The positive axes equality case
therefore applies. If the center is ternary,
its direction is active on at least $4/5$
of the five-primary arguments, by comparing
the zero level with one nonzero level. Thus
it has at most eight conjugates. If the center
is five-primary, the same comparison gives
activity at least $2/3$ and at most ten
conjugates. The center is stable under $h$
by uniqueness on its side. If inverted by
$h$, it consequently has exactly six conjugates
in the ternary case and six or ten in the
five-primary case, by the even stabilizer
orders. If fixed pointwise by $h$, each leaf
is inverted by $h$ since its occupied center
level is attainable on the fixed locus.

\emph{A covering by three affine subspaces.}
For $1\ne h\in V$ let $E_h\subset X_V$ be the
set of arguments at which every sign prescribed
by $h$ with scaled mean $-1$ is positive on
the whole five-primary slice. Either all three
sets equal $X_V$, or they are the three parallel
hyperplanes of a single ternary coordinate,
permuted cyclically by the normalizing group
of order three.

Indeed transport by the complement cycles the
prescriptions. It preserves the two-primary
normalization by invariance of $\theta$ and
the fixed origin, and acts affinely on the
ternary arguments, preserving $X_V$ since it
normalizes $V$. On the five-primary side the
whole slice is used. Thus the three sets are
conjugate, and all are nonempty by the covering
proved above. For each sign involved, choose a
point in $E_h$ as ternary origin.

By the positive
axes equality case, the set of ternary arguments
giving a positive five-primary slice is the zero
level of the center for a ternary center, and
the intersection of the zero levels of the
ternary leaves for a five-primary center.
This follows because each nonzero center level
has every nonzero leaf level negative. Restriction
to $X_V$ and intersection over signs therefore
give affine subspaces. Three proper affine
subspaces can cover a finite ternary space
only if each has proportion $1/3$ and they
are disjoint. Nonparallel hyperplanes intersect,
proving the dichotomy.

Suppose the parallel alternative holds and a
ternary center contributes a proper constraint
on $X_V$. Its line must have orbit size five.
Indeed it is fixed pointwise by $h$, since a
line inverted by $h$ is constant on $X_V$.
The size bound eight and the subgroup orders
leave one, five and six. A $G$-stable line
would have trivial action even on its levels
by simplicity, contrary to the cycle of the
three restricted hyperplanes.

For size six its stabilizer of order ten acts
trivially on the line, since it is generated
by $h$ and a group of order five. We may
therefore choose nonzero vectors $v_i$ on
the six lines permuted by $G$. The action on
the six indices is doubly transitive by the
Sylow five-subgroup calculation. The $V$-orbits
are three pairs: no point stabilizer contains
$V$, and each involution fixes two indices
by counting the six stabilizers with five
involutions each against the fifteen conjugate
involutions. The complement cycles these pairs
since it cycles their stabilizers in $V$.

Restriction of a vector to the fixed dual
$X_V$ is represented by its $V$-average, namely
$(v_i+v_j)/2$ for a pair $\{i,j\}$. Indeed
averaging on the dual separates invariant
vectors by character extension. The three
averages lie on the same nonzero line by
parallelism. They are equal since the complement
has order three and acts trivially on a stable
ternary line. Thus the three pair sums agree.
Transport gives this equality in each of the
five conjugate matchings. These matchings
partition the fifteen pairs by transitivity
and counting. Summing the five pair sums
incident with $i$ gives
\[
       \sum_{j\ne i}(v_i+v_j)=4v_i+\sum_jv_j .
\]
The left side is independent of $i$, whereas
four is nonzero in characteristic three.
This contradicts distinctness of the lines.

For the resulting five ternary centers the
stabilizer is the normalizer $A_4$, since it
contains $h$. Each of the two occupied levels
uses a five-primary line inverted by $h$.
Its orbit size is six or ten by the activity
bound and exclusion of stabilizer $V$.
Size ten is impossible. Indeed the stabilizer
of order six takes the ternary center through
three centers, since its intersection with
$A_4$ contains $h$ and has order two by
divisibility. The five center directions are
independent in triples: $A_5$ acts transitively
on triples of letters and a ternary plane has
only four lines. The given five-primary line
is therefore active on at least
$1-(2/3)^3=19/27$ of the arguments, exceeding
$7/10$. Hence both leaves have orbit size six.
Each is active on at least $19/27$ by the
same argument, since a stabilizer of order
ten takes the center through all five choices.
They must belong to the same orbit since
$12\cdot19/27>7$.

\emph{Only six-element center orbits can impose a proper constraint.}
First note a strengthening of the small support
bound at a point $x\in X_V$. If a prescribed
character uses a five-primary line there, the
line has at least $96$ characters on that slice.
Indeed its stabilizer in $V$ is generated by
the prescribing involution, by inversion and
the exclusion of $V$-stable inverted lines.
Below $96$ the parity argument for half
differences gives a single coset of size $64$.
The annihilator argument then puts a translate
of the character by an element outside that
stabilizer in the same coset, which is impossible.
The same bound holds for the other member of
the pair by transport.

Suppose a ternary center imposes a proper
constraint as above. In the orbit of six
five-primary lines, the two lines inverted by
$h$ form one $V$-pair. Indeed $h$ fixes exactly
two indices in this orbit and $V$ fixes none.
Since $V$ fixes the three center levels, both
members of the pair are active on both occupied
levels by transport, even if the original
character used just one of them. The normalizing
complement cycles the three pairs and cycles
the levels, by the parallel alternative and
surjectivity of the center coordinate on $X_V$.
Thus at each argument at least four lines are
active, and any absent lines belong to a single
pair of this matching.

The same applies at each of the five conjugate
centers. As their matchings partition the
fifteen pairs, no two lines can be absent at
once. At a point of $X_V$ absences occur in
pairs, so all six lines are active. The four
lines forced by the original center and its
normalizing complement require at least $96$
characters each, since the complement transports
prescriptions and preserves $X_V$. This needs
at least $4\cdot96+2\cdot64=512$ characters,
exceeding $480$. No ternary center therefore
imposes a proper constraint.

In the parallel alternative take a sign imposing
a proper constraint for $h$. Its five-primary
center $L$ must be inverted by $h$: if fixed
pointwise, every leaf is inverted by $h$ and
therefore constant on $X_V$, contrary to the
proper constraint. We next exclude orbit size
ten, even for a five-primary center inverted
by $h$ without the proper constraint. Activity
of $L$ has proportion at most $7/10$. Each
nonzero center level makes $L$ active outside
one ternary hyperplane, by comparison with
the positive zero level. These hyperplanes
must all coincide, since their distinct
complements would cover at least $8/9$.
Call their common hyperplane $H$.

In fact no two-primary character uses two of
the ten conjugates. By transport each conjugate
$L_i$ is active outside the transported hyperplane
$H_i$, with activity of proportion at most $7/10$.
Only $7/10-2/3=1/30$ is therefore available on
$H_i$. The hyperplane is unique, since two distinct
complements would cover $8/9$. Hence the
stabilizer of $L$ preserves $H$, and the ternary
direction stabilizer is either this maximal
subgroup of order six or all of $G$. In the
latter case even the levels are fixed, giving
ten active lines simultaneously. In the former
the ten ternary directions are distinct.

A sign varying on the five-primary side alone,
or a star with five-primary center, uses just
one five-primary line: in a star a pure term
on another line would be used everywhere, so by
the one-line property no edge could be used.
A star with ternary center $\lambda$ uses each
leaf on a union of levels of $\lambda$. A level
meeting $H_i$ meets it in proportion at least
$1/9$, so every level used for $L_i$ is parallel
to $H_i$. Use of two conjugates would make their
directions equal. In a rectangle the two
five-primary lines are used on the agreement and
the disagreement set of two signs on independent
ternary coordinates. The agreement set has five
of the nine points of the quotient by these two
coordinates. It meets every ternary hyperplane
in proportion at least $1/9$: a hyperplane
defined on these coordinates contains a whole
fiber, since the four complementary points contain
no affine line, and otherwise the intersection
has proportion $5/27$. Hence the line used on the
agreement set is none of the conjugates, and the
rectangle uses at most one of them. A four-point
disagreement set need not meet $H_i$: on
$(\pm1,0),(0,\pm1)$ the form $x+y$ omits zero.
This is not needed. Thus the sets of two-primary
characters using the ten lines are disjoint,
requiring at least $10\cdot64>480$ characters.
This proves the six-element assertion.

In particular, in the parallel case the
proper constraints obtained from one character
by the complement force activity on exactly
four of the six lines at every $x\in X_V$.
Indeed each of the three prescribed characters
has positivity set on $X_V$ exactly its own
hyperplane, since that set is proper and
contains the corresponding $E_h$. Its center
varies elsewhere, as level zero is positive.
This gives two active pairs requiring at least
$384$ characters. The last pair cannot be
active since it would require another $128$.

\emph{The affine shifts exclude the parallel alternative.}
We prove $E_h=X_V$ for all three involutions.
Assume otherwise and take a proper constraint
with five-primary center $L$ as above. Index
the five letters by $\mathbf Z/5$ so that the
stabilizer $D$ of $L$ acts by translations and
reflections. This is possible by numbering along
the cycle of order five, since the involutions
in its normalizer act by inversion on that cycle.
Take $V=V_0$, where $V_i$ denotes the Klein
group fixing letter $i$. Then $D\cap V_0$
is generated by the prescribing $h$.

Write $X$ here for the full ternary argument
space with its affine action, and let $X_i$
be the fixed locus of $V_i$. In $X_0$ the
center $L$ is inactive on the entire hyperplane
$E_h$, by the last count. Transport by $D$
gives a hyperplane $P_i\subset X_i$ on which
$L$ is inactive, with $P_0=E_h$. This assignment
is well-defined since $D\cap V_0$ fixes $X_0$
pointwise.

Work on affine functions $X\to\mathbf F_3$ with
the action by inverse substitution. Put
\[
 e_i=\tfrac14\sum_{v\in V_i} v,\qquad Z=\sum_i e_i .
\]
Here $e_i$ on functions is composition with
the affine projection onto $X_i$ obtained by
averaging the four translates of an argument.
In particular a $V_i$-invariant affine function
is determined by its restriction to $X_i$.
Choose an affine equation $\phi_0=0$ for $P_0$
on $X_0$, extended by this projection, and
transport it by $D$ to $\phi_i$. Thus $D$
permutes these five functions exactly.
The normalizer of $V_0$ acts on $\phi_0$ by
addition of constants, some nonzero: the
complement cycles the three parallel levels,
and projection commutes with this normalizer.
Consequently for every $g\in G$ the difference
$g\phi_j-\phi_{gj}$ is constant, by composing
with elements of $D$ carrying the two indices
to zero. In particular $S=\sum_i\phi_i$ is
$G$-invariant, since $gS-S$ defines a homomorphism
to the additive group of $\mathbf F_3$.

For $j\ne i$ the group $V_i$ permutes the other
four letters regularly. Since $4=1$ in the
coefficient field, we have
\[
 e_i\phi_i=\phi_i,\qquad
 e_i\phi_j=S-\phi_i+C_{ij}\quad(j\ne i)
\]
for constants $C_{ij}$. Set $C_{ii}=0$.
The row sums vanish by applying $e_i$ to $S$.
By $D$-equivariance the off-diagonal entries
depend only on $j-i$ up to sign. Thus $C$
is circulant with first row $(0,b,-b,-b,b)$.
In fact $b\ne0$. Otherwise for every $v\in V_i$
we would have $e_i\phi_j=e_i\phi_{vj}$, whereas
$e_i(v\phi_j)=e_i\phi_j$. As $v\phi_j-\phi_{vj}$
is constant it would vanish. The conjugate
Klein groups generate $G$ by simplicity, so
all of $G$ would permute the five functions
exactly, contrary to the nonzero translations
of $\phi_0$ by its letter stabilizer.

The column sums vanish as well. Summing over
$i$ gives $Z\phi_j=2\phi_j$. Also $Z$ commutes
with every $e_i$ since conjugation permutes
the five averaging operators. Finally
\[
                         C^2=5I-J ,
\]
where $J$ is the all-ones matrix. Indeed
$b^2=1$, the squared row length is four and
the dot products with the shifts by one and
two are both $-1$.

Choose a ternary leaf equation $f=0$ of the
original character imposing a proper constraint
on $X_0$. At every point of $P_i$ the line
$L$ is inactive, so the corresponding sign is constant
in its five-primary coordinate there. Its
zero center level is positive, hence every
leaf equation holds there. In particular
$f$ vanishes on all five $P_i$. Thus
$e_i f=a_i\phi_i$ for scalars $a_i$, with
$a_0\ne0$. Put $A=\sum_i a_i$. Computing
$e_i Zf=Z e_i f$ in the two orders gives
\[
      (A-a_i)S-A\phi_i+(Ca)_i=0 .
\]
If $A\ne0$, this expresses $\phi_i$ as a
$G$-invariant function, impossible. Hence
$A=0$ and $Ca=Sa$. Evaluating at any fixed
argument gives a scalar $s\in\mathbf F_3$
with $Ca=sa$. But $Ja=0$ and therefore
$s^2a=5a=2a$, impossible since $a\ne0$ and
two is not a square in $\mathbf F_3$.

It follows that every prescribed sign of
scaled mean $-1$ is positive on the entire
five-primary slice at every $V$-fixed ternary
argument. In particular the positive axes
equality description now applies to all these
signs with a common choice of origins.

\emph{Positivity on the other fixed space and the six centers.}
Let $Y_V$ be the fixed space of $V$ on the
five-primary dual, using the $A_4$-fixed origin.
Every prescribed sign of scaled mean $-1$ is
positive on the entire ternary slice at every
point of $Y_V$. Thus all its ternary directions
have zero $V$-average, and so do all its
five-primary directions.

To prove this, start with the positive axes
star above. A ternary center must be inverted
by the prescribing involution $h$. Indeed its
coordinate vanishes on $X_V$. Orbits of size
one or five would have a stabilizer containing
$V$ and acting trivially, impossible by duality
on the fixed spaces. For size six the $V$-orbit
is a pair. If $h$ fixed the center pointwise,
the $V$-average of a generator would be half
the sum of two vectors on distinct lines, again
nonzero. These exhaust the sizes by the bound
eight. In particular the center has orbit size
six and is not $V$-stable.

Consider for this sign the set of $z\in Y_V$
where the ternary slice is identically positive.
It is a linear subspace, since the equality
description imposes either vanishing on both
five-primary leaves or vanishing on the
five-primary center. Suppose this subspace is
proper. Transport the sign by the order-three
complement to obtain three such proper subspaces.
The complement preserves the five-primary
origin, and the ternary argument ranges over
the whole dual despite any affine shift. Three
proper subspaces cannot cover $Y_V$, since
each has proportion at most $1/5$. At a point
outside their union we have three varying
ternary slices, as each is positive at the
ternary origin by the prescription. Their
lines are inverted by the respective involutions.

None of these lines can be $V$-stable. This
was proved for a ternary center. In the other
case the five-primary center is fixed pointwise
by its prescribing involution, since inversion
would make its coordinate vanish on $Y_V$.
If its stabilizer contains the normalizer
$A_4$ of $V$, all its levels are attainable at
$A_4$-fixed arguments by averaging, contradicting
the ternary slice positivity already proved
there.

The remaining stabilizers have orders
six or ten by the bound on the center orbit.
A $V$-stable inverted ternary leaf would have
stabilizer exactly $V$. Its incidence with the
given five-primary level then gives precisely
the graph and coset contradiction used for the
prescribed scaled mean $-1$. The distinguished
level here may be nonzero: the argument uses
only that $h$ preserves it and that the character
uses the leaf throughout the level. In the
six-center graph no further level of that
center can use the leaf, by the third hyperplane
bound. The two cosets therefore intersect by
the same transport of the character.

The three varying slices now give disjoint
pairs of lines under $V$, impossible by the
small support argument at this common fixed
argument. This proves positivity over $Y_V$.
The assertions about averages follow from
the equality description and duality: a
direction vanishes on the fixed dual exactly
when its average under $V$ is zero. For a
five-primary center this excludes pointwise
fixing by $h$, since its orbit under $V$
would be a singleton or a pair with nonzero
average. The size-ten exclusion above now
shows that either kind of center has six
conjugates and is inverted by $h$.

\emph{Five-primary leaves of a ternary center.}
Each such leaf also has six conjugates, with
its stabilizer acting nontrivially. Indeed
each leaf is used on a full ternary level, so
its orbit size is at most $21$. A singleton
has nonzero average. In an orbit of size five
one can choose generators permuted exactly
by $G$, because $A_4$ acts trivially on the
line. A zero average would require the four
generators outside one letter to sum to zero,
since the remaining letter is fixed by $V$.
Transport to every letter and subtract to
obtain equal generators, impossible. Size
fifteen is excluded by the common hyperplane
result: the use on a full level identifies
the direction of that hyperplane with the
ternary center, which has six conjugates
instead of five.

For sizes ten and twenty the stabilizer of
order six or three, respectively, moves
the ternary center through at least three
distinct directions, as the intersection with
its order-ten stabilizer has order at most two.
Any three of the six ternary directions are
independent. Otherwise by double transitivity
every pair spans a plane containing the same
number $k$ of the six directions, with $k=3$
or $4$. For $k=3$ the other five directions
through a given point would partition into
pairs, and for $k=4$ the fifteen pairs would
partition into sets of six. Both are impossible.
Thus the leaf would be active on proportion
at least $19/27>7/10$, exceeding the bound
for either orbit. This leaves only size
six by the subgroup orders. The stabilizer
acts nontrivially since otherwise the $V$-pair
would have nonzero average. The two leaves
belong to the same orbit because $h$ exchanges
the two nonzero center levels.

\emph{Five characters exclude a ternary center.}
Index the two orbits of six lines by the six
Sylow five-subgroups of $G$, assigning to a line
the unique such subgroup in its stabilizer.
This indexing is equivariant and bijective
since the normalizer has order ten. Write $T_i$
for the ternary lines and $L_j$ for the
five-primary lines.

We first give a criterion for a line on either
side to have at least $96$ such characters at a fixed
argument on the opposite side. Suppose a
two-primary character and its four translates
by the nonidentity elements of a subgroup $P$
of order five all use the line at that argument.
We do not require the argument to be fixed by
$P$. On restriction to $J_0$ the transport is
linear, since the squared lift multiplier is
trivial there by the quadratic lift calculation.

Thus the product of the five restrictions is
$P$-invariant and hence trivial: the stabilizer
of any nontrivial restriction has order four
by transitivity on the fifteen restrictions.
If fewer than $96$ characters use the line,
they form one coset of size $64$ by the small
support argument and its parity refinement,
valid on either side. The product of the first,
third and fifth characters divided by the second
and fourth is in the coset, yet restricts
trivially to $J_0$ since the restrictions have
exponent two. This contradicts positivity of
the entire trivial row.

Suppose first that the two leaves are distinct.
For each $T_i$ choose a transported character
with this center and take its five translates
including itself under the subgroup indexed
by $i$. Each uses $T_i$ except on proportion
$1/25$ of five-primary arguments. Indeed the
constant center level agrees with both remaining
levels precisely when two independent affine
leaf equations hold. At least $4/5$ of the
arguments therefore retain all five characters
by the union bound. On the exceptional set
we can still count $64$ such characters whenever the
first character survives. Thus the average number
of characters using $T_i$ is at least
\[
             64\cdot24/25+32\cdot4/5>80.
\]
Summing over six disjoint sets of such characters at
each argument contradicts the bound $480$.

Suppose next that the leaves coincide.
The six $T_i$ are linearly independent. To see
this, their span has dimension at least four,
since a nontrivial action of the simple group
$A_5$ is faithful and
$|\mathrm{GL}_3(\mathbf F_3)|=(27-1)(27-3)(27-9)$
is prime to five. The same order obstruction
applies in smaller dimension by adjoining
trivial coordinates. The kernel of the sum map
from the external direct sum of the six lines
to their span thus has dimension at most two,
so $G$ acts trivially on it. But a fixed vector
of the external sum has each component fixed
by the corresponding stabilizer, which contains
an involution acting by inversion. Hence the
kernel is zero.

The original zero center level is preserved
by the full stabilizer: the order-five subgroup
acts trivially on three levels, and $h$ fixes
zero and generates the stabilizer together
with that subgroup. Transport therefore gives
a well-defined affine hyperplane $B_i$ for
each $T_i$. By independence choose a single
ternary argument outside all six hyperplanes,
prescribing a nonzero level relative to each.
For each $L_j$ transport the original character
to have this common leaf, then take its five
translates under the subgroup indexed by $j$.
Their centers may differ, but every translate
uses $L_j$ at the chosen argument because both
levels outside its own $B_i$ use that leaf.
This forces at least $6\cdot96>480$ such characters,
again impossible.

Consequently every prescribed sign of scaled
mean $-1$ in this case has a five-primary center
and at least two distinct ternary leaves. Indeed
a single common ternary leaf would permit the
same description with that leaf as center.

\emph{The five-primary center and the strict count.}
Take a prescribed sign of scaled mean $-1$,
which exists for every remaining tuple as
proved above. For each of the six conjugate
five-primary centers choose a transported
character and its four other translates by the
order-five subgroup stabilizing that center.
At a ternary argument call the center full if
all five chosen characters use it, and present
if at least one does. A chosen character which
does not use its center is constant on that
five-primary slice. Indeed one center level
has constant sign and each other level agrees
with it exactly on one affine ternary leaf
hyperplane. Failure to use the center is
therefore the simultaneous satisfaction of
all these leaf equations. The original equations
are homogeneous and their transports are
consistent, since all are transported together.
Their common rank $d$ is at least two by
the exclusion of a single leaf.

If $d\ge3$, the center is present on proportion
at least $26/27$ and full on proportion at least
$22/27$ by the union bound. Its average number
of such characters is at least
$64\cdot26/27+32\cdot22/27>80$
by the five-character criterion. This is impossible
for six centers. Suppose then that $d=2$.
If the leaf plane is stable under the order-five
subgroup of the center, that subgroup acts
trivially on its affine levels, since the affine
group of the ternary plane has order
$9\cdot8\cdot6$, prime to five. All five
failure sets coincide, so each center is full
on proportion $8/9$, again impossible since
$96\cdot8/9>80$. Stability here transports
to all six centers by conjugation.

Otherwise the five translates of the plane
together span at least four dimensions, since
a nontrivial action of order five is impossible
in dimension at most three over $\mathbf F_3$.
Consequently each center is absent on proportion
at most $1/81$: absence imposes all five systems
of affine equations. Each center is full on
proportion at least $1-5/9=4/9$.

Let $N$ count the full centers at a ternary
argument. When all six are present,
$6\cdot64+32N\le480$ gives $N\le3$.
Equality would exhaust every character of
nontrivial restriction. Yet at any of the
three nonfull centers a chosen character that does not use that center has
nontrivial restriction and constant slice,
so is unavailable to every center. Thus
$N\le2$ whenever all six are present. Even
allowing $N\le6$ everywhere else gives
\[
  \frac83=6\cdot\frac49\le\operatorname{Avg}N
     \le 2+4\cdot\frac6{81}<\frac83,
\]
a contradiction.

This excludes the entire transitive alternative
with $|K_2|=512$ and $2K_2=J_0$, including the
nonbinary parameters. Together with the
five-letter exclusion it shows that a failure
of the averaged condition in rank four at order
$512$ requires $K_2$ elementary abelian of
rank nine.

\emph{An elementary group of rank nine with a split extension.}
Suppose $K_2$ is elementary of order $512$.
We exclude failure when $Q$ has a trivial
one-dimensional quotient and the sequence
$0\to J_0\to K_2\to Q\to0$ splits over $G$.
The latter condition holds in particular for
the five-letter $J_0$, by the regular submodule
and odd-index argument at order $256$.
No splitting of the trivial quotient of $Q$
is needed.

Write $K_2=J_0\oplus Z$ equivariantly and
let $U\subset Z$ be the kernel of the indicated
quotient. The action on $U$ is faithful, since
otherwise the action on $Z$ would factor through
the additive group of maps $Z/U\to U$, contrary
to the faithful action on $Q$. Thus $U$ is
irreducible by the five-cycle argument. The
square-of-lift map to $D/D^2$ vanishes on $U$,
so choose quadratic lifts $\rho_u$ there, with
$\rho_0=1$. Off $U$ choose lifts $\rho_z$ all
having the same square, by multiplying a single
lift by quadratic lifts from $U$. The discrepancy
$\rho_z^g/\rho_{gz}$ always lies in $D[2]$.
This choice also covers the case where every
element has a quadratic lift.

The character $u\mapsto\ell(\rho_u)$ has two
extensions $\xi$ to $Z$. For each form
\[
 c^\xi_{y,t}=\sum_{z\in Z} c_{y,z,t}
                           \ell(\rho_z)\xi(z)
\]
using representatives $\gamma_y\rho_z\tau_t$.
The weight equals one on $U$ and is constant
on its other coset, since the two factors
from a quadratic lift cancel. The two choices
give opposite weights there. Thus the weights
are $G$-invariant, without requiring invariance
of the individual factors. The discrepancy in
$D[2]$ contributes no phase at the square $a$.
The moving complement calculation therefore
gives the same transport and orbit denominators:
on a stabilizer orbit in a fiber the weight is
constant and is a root of unity, so the same
integrality argument applies. Specialization
preserves signs and Parseval, and the trivial
row gives $\sum_y c^\xi_{y,t}={\bf1}_{t=1}$.

Neither specialization has a supported singleton.
Otherwise the integral norm and Parseval force
that specialization to be supported there alone,
so by the sum identity the singleton is $(y,1)$
with coefficient one. The average of the two
coefficients there is $\sum_{u\in U}c_{y,u,1}$.
Only $u=0$ can contribute since the indices
have quadratic ratios to $y$ and all supported
normalized square roots belong to $X$. That
term too is zero since $y$ is fixed and the
original array has no supported singleton.
The other specialization would therefore have
coefficient $-1$ there, exhausting Parseval
and contradicting its sum identity.

Fix an involution $h$. On $L_h\cap U$ the
prescribed character $\beta_h$ agrees with
$\ell(\rho_u)$, since
$L_h\cap U=U^h=(h-1)U$ and ratios of conjugate
quadratic lifts give the prescription on this
image. Thus at least one of the two extensions
agrees with $\beta_h$ on $L_h\cap Z$, by
extending from $U+(L_h\cap Z)$. Moreover
\[
 L_h\cap K_2=J_0^h\oplus(L_h\cap Z)
\]
since every element on the left is fixed and
$J_0^h\subseteq L_h$. For this extension the
same averaging of \eqref{eq:quinttetinvolutionsigns}
over invariant quadratic frequencies and the
prescribed odd extensions as at order $256$
gives
\[
       1=\sum_{y\in X^h}\sum_{ht=t^{-1}}c^\xi_{y,t}
\]
with inverted odd lifts in this sum. This is
the required involution bound. The fixed
complement proof now contradicts the verified
array conditions.

In particular if the square-of-lift map on
$K_2$ is nonzero, it supplies the required
trivial quotient of $Q$ by composing with a
linear functional nonzero on its image.
In that case failure requires a nonsplit
extension with transitive $J_0$.

\emph{Matching the two extension classes.}
Continue with a trivial one-dimensional quotient
of $Q$, and now write $U$ for its kernel in
$Q$. Under failure the sequence
\[
    0\longrightarrow U\longrightarrow Q
       \longrightarrow\mathbf F_2\longrightarrow0
\]
must split, even though $K_2\to Q$ cannot split.

Indeed $U$ is faithful and irreducible by the
same argument as above. Its preimage is
$J_0\oplus U$ after choosing a $G$-section
on $U$ by the module calculation at order
$256$. That calculation required only the two
faithful four-dimensional modules. We know
$J_0$ is transitive on nonzero vectors in the
sense that $G$ acts transitively there.
If $U$ is the five-letter module, its restriction
to $V$ is regular, so the displayed sequence
splits by duality and summation over $G/V$.

Otherwise use coordinates on $J_0$ and $U$
in which the same $h_t\in V$ acts on both by
$(x,y)\mapsto(x+ty,y)$ for $t\in\mathbf F_4$,
as in the splitting calculation. Choose $e\in K_2$
mapping to one in the displayed quotient.
For $t\ne0$ its difference $(h_t-1)e$ lies in
the preimage of $U$ and is fixed by $h_t$.
It therefore lies in the two horizontal axes,
which are fixed pointwise by $V$. The difference
is consequently additive in $t$, including at
zero. On each axis its coordinate has the form
$at+bt^2$, since these expressions give all
sixteen additive maps of the field. Adding a
vector with second coordinate $a$ in that
summand removes the linear term. Thus we may
write
\[
       (h_t-1)e=((b t^2,0),(d t^2,0)).
\]

If $d\ne0$, the graph of $u\mapsto (b/d)u$
from $U$ to $J_0$ is $V$-stable and contains
all these differences. Adjoining $e$ to the
graph gives a $V$-stable subspace projecting
isomorphically onto $Q$: the graph maps
bijectively onto $U$ and $e$ maps outside it.
The inverse section, summed over the fifteen
cosets of $V$, would split $K_2\to Q$ over $G$,
already excluded. This argument needs no
$G$-equivariance of the scalar identification.
Hence $d=0$ and the image of $e$ in $Q$ is
$V$-fixed. Summing its fifteen translates gives
a $G$-fixed vector still mapping to one, proving
the claim.

Writing $T$ for this fixed line and $Y$ for
its preimage, we have reduced to
$K_2=Y\oplus U$ equivariantly. The extension
of $T$ by $J_0$ in $Y$ is nonsplit, since a
section together with the chosen copy of $U$
would split $K_2\to Q$.

\emph{Removing the irreducible summand.}
In this last decomposition specialize on $U$
at the character $\zeta(u)=\ell(\rho_u)$
of its quadratic lifts. Such lifts exist by
irreducibility and the square-of-lift map.
We verify that the proof for a trivial quotient
action applies to the resulting signs with
two-primary group $Y$ and quotient $T=Y/J_0$.

Choose representatives for $x_0(Y\oplus O)$
as in that proof and multiply them by $\rho_u$
to obtain the original representatives. For
each projected index its new relative coefficient
is the sum of the old ones in its fiber, since
$\ell(\rho_u)\zeta(u)=1$. The transport
discrepancies from $U$ lie in $D[2]$ and
disappear. Thus transport and orbit integrality
follow from the moving complement calculation,
and Fourier evaluation gives exactly
\[
    W_Y(\chi_Y\eta)=W(\chi_Y\zeta\eta),
       \qquad \chi_Y\in\widehat Y,\quad
                         \eta\in\widehat O .
\]
This preserves Parseval, the signs and the
constant row for $\chi_Y|_{J_0}=\sigma$.
Every coefficient on $X$ is unchanged: any
other member of such a fiber admits a normalized
square root outside $X$ and has zero coefficient.
More generally any pure projected index admitting
a normalized square root outside $X$ still has
zero coefficient by the same argument. In
particular the original nonsingleton terms on
$X$ survive, so no projected singleton can
occur by orbit integrality and Parseval.

For each involution the exact subgroup satisfies
\[
 L_h\cap K_2=(L_h\cap Y)\oplus U^h.
\]
Indeed its elements are fixed, and the entire
second summand belongs to it since
$U^h=(h-1)U$. On this summand $\beta_h=\zeta$
by ratios of quadratic lifts. Hence
\eqref{eq:quinttetinvolutionsigns} holds for
$W_Y$ with $L_h$ restricted to $Y\oplus O$,
the same $y_h$ and the original restriction of
$\beta_h$. In particular both the comparison of
two involutions and the three prescriptions
use actual lifts in the original group. The
comparison produces an invariant lift with
index in $x_0Y$ since the two eligible cosets
used there now lie in $x_0Y$. Recentring at
this lift commutes with specialization because
its ratio to the old lift has index in $Y$.
The image $R_V$ used for the prescriptions is
now the image of $L_h\cap Y$ in $T$.

The pure coefficient argument
on the single outer coset uses only the sum
zero from the constant row, orbit integrality
and Fourier signs. In particular the coefficients
after absorbing the lift factors are rational
there by Fourier inversion at elements of order
two. The same six-point character sum gives
a correction of zero or $\pm8/15$ to each
nontrivial mean. Thus the parity argument
excluding the $6,10$ action on $X$ and the
subsequent sign and hyperplane arguments for
the $1,15$ action apply unchanged. They use
the ambient characters of $Y$ and $O$ and
require no generation by the surviving
indices. The contradiction for trivial quotient
action follows.

Consequently in the elementary case of order
$512$ a remaining failure requires
$\operatorname{Hom}_G(Q,\mathbf F_2)=0$.
In particular every element of $K_2$ admits
a quadratic lift.

\emph{The fixed line in the remaining quotient.}
Each subgroup of order five fixes just one
nonzero vector of $Q$, by the irreducible
degree-four factor of the fifth cyclotomic
equation over $\mathbf F_2$ and faithfulness.
These six vectors coincide. Otherwise the map
from the binary permutation module on the six
subgroups sending each basis vector to the
corresponding vector has nontrivial action on
its image. Its rank is at least four by the
order-five criterion. Rank four gives a trivial
one-dimensional quotient of $Q$. In rank five
the kernel is a fixed line, necessarily the
constants by transitivity. The coordinate sum
vanishes there since six is even, and descends
to a nonzero invariant functional on $Q$, again
impossible.

Thus $Q^G=T$ has dimension one. The quotient
$B=Q/T$ is faithful, since otherwise $G$ would
act through the additive group of maps from
$B$ to $T$. It is irreducible and transitive
on nonzero vectors: the five-letter model
would split off by regularity over $V$, giving
a trivial quotient of $Q$. In particular
$Q$ is a nonsplit extension of $B$ by $T$.

Suppose $T$ lifts to a fixed line $Z$ in
$K_2$. This is equivalent to splitting
$K_2\to Q$. Indeed in $K_2/Z$ the extension
of $B$ by $J_0$ splits by the four-dimensional
module calculation. The preimage of the copy
of $B$ is a complement $R$ of $J_0$ in $K_2$
and projects isomorphically onto $Q$.
Conversely any section lifts $T$.

Let $z$ generate $Z$ and choose a quadratic
lift $\rho_z$. It is $G$-fixed by perfection,
so $z\in L_h$ for every involution. The
restriction sign $\epsilon_{\rho_z}(h)$ is
independent of $h$ by conjugacy. Under failure
it must be $-1$. Indeed
\[
 R^h=(h-1)R\oplus Z.
\]
The image of $h-1$ on $R$ has dimension at
most two by squaring the operator and at least
two by projection to $B$. It therefore maps
injectively to $B$, proving the formula.
If the restriction sign is positive, the
character given by $\ell$ on quadratic lifts
of $R$ agrees with $\beta_h$ on $Z$ and on
$(h-1)R$ by the conjugate ratio calculation.
Since $J_0^h=(h-1)J_0$, we have
$L_h\cap K_2=J_0^h\oplus R^h$.
Projection along $R$ at this character now
works exactly as for the moving complement
at order $256$: the pure coefficients on $X$
are unchanged, the orbit denominators persist,
and the displayed decomposition supplies the
exact restriction needed for the involution
average. This gives the same contradiction.
For negative restriction sign the projection
misses the required value at $z$.

\emph{Parity before splitting.}
Whether or not $T$ lifts, the affine action
on $X$ has a fixed point. Only the transitive
linear model needs verification, by the regular
module argument for the five-letter model.
Let $\sigma_2$ be the character of $K_2$ given
by $\ell$ on quadratic lifts. For a nontrivial
$\lambda$ killing $J_0^V$ and each $1\ne h\in V$
choose $\chi_h$ on $K_2$ restricting to
$\sigma\lambda$ on $J_0$ and to $\beta_h$ on
$L_h\cap K_2$. The restrictions agree on the
intersection. Put
\[
      F_h(\eta)=W(\chi_h\eta_0\eta),
             \qquad \eta\in\widehat O,
\]
using the common odd extension at $V$.
The quotient $\chi_h/\sigma_2$ kills
$(h-1)K_2$ by ratios of conjugate quadratic
lifts. Hence $F_h$ is $h$-invariant: in the
expansion with quadratic lifts the two-primary
factor is this quotient on the relative index,
and the displacement $hx_0/x_0$ lies in
$J_0^h$ since $X^h$ is nonempty. The odd
factor transports by invariance of $\ell_V$.
On the fixed locus the sign is
$\lambda(y_h/x_0)$ by
\eqref{eq:quinttetinvolutionsigns}. Pairing
the other arguments gives
\[
  \operatorname{mean}F_h\equiv\lambda(y_h/x_0)
                  \pmod4
\]
in the rationals with odd denominator. Yet
the mean is independent of $h$: every pure
two-primary supported index lies in $X$ since
all ratios admit quadratic lifts. Thus the
three signs coincide for every such $\lambda$.
As before the planes $X^h=y_hJ_0^V$ coincide,
and summing the fifteen translates of a common
point affinely gives a $G$-fixed point of $X$.

\emph{The fourth plane for a fixed lift.}
Assume $K_2=J_0\oplus R$ as above, with negative
restriction sign at $z$. Use the fixed point of
$X$ as origin, choosing its normalized lift
(which is invariant by perfection). After
division by its value in the group algebra,
write the signs in the translated coordinates
as
\[
 F(\lambda,\xi,\eta)
   =W(\sigma_2(\lambda\otimes\xi)\eta_0\eta),
 \quad \lambda\in\widehat J_0,\quad
 \xi\in\widehat R,\quad \eta\in\widehat O .
\]
Here $W$ denotes the recentered sign, with
constant trivial row as before. Under $V$
the three arguments transport linearly, since
the quadratic lift factors cancel and the odd
origin is invariant in the translated action.
Under the normalizer the first two still
transport linearly and the odd argument affinely.

Let $D_V=\widehat J_0^{\,V}$ and
$A=\{\xi:\xi(z)=-1\}$, an affine space under
$\widehat B$. For each $1\ne h\in V$ the fixed
set $A^h$ is a plane: its characters kill
$(h-1)R$, of dimension two and disjoint from
$Z$. These planes have the same direction
$\widehat B^{\,V}$ by the transitive model for
the dual. Two cannot meet, since a $V$-fixed
character would yield a $G$-fixed one by
taking the product over fifteen cosets, contrary
to the absence of an invariant functional on
$Q$. Denote the remaining parallel plane by
$P$. For $\lambda\in D_V$ and
$\eta\in\widehat O^{\,V}$ the sign is one
on each $A^h$. Indeed the exact prescription
on $R^h=(h-1)R\oplus Z$ is precisely the
fixed-character condition together with the
negative value at $z$ after division by
$\sigma_2$.

For each such $\eta$ there is a linear form
$f_\eta:D_V\to\mathbf F_2$ with
\[
      F(\lambda,\xi,\eta)=(-1)^{f_\eta(\lambda)}
                       \qquad(\xi\in P).
\]
Choose affine coordinates on $A$ with $P$
given by $y_1=y_2=0$. The negative indicator
vanishes outside $P$, so its unique multilinear
polynomial is $(1+y_1)(1+y_2)$ times its
restriction to $P$, in the remaining variables
including $\lambda$. The degree bound three
from the four-dimensional sign restrictions
makes this restriction affine linear. Vanishing
on the entire trivial row removes both its
constant term and its dependence on the point
of $P$.

Suppose $J_0$ is transitive. Fix all odd
arguments except the ternary one at a common
fixed point of the normalizer. Such a choice
exists by affine averaging since the remaining
odd orders are prime to twelve. As the ternary
argument varies over its $V$-fixed locus, either
$f_\eta$ vanishes identically or the three signs
for nonzero $\lambda\in D_V$ each have one
positive level on a common ternary coordinate,
with the three positive levels distinct.

Indeed the order-three complement permutes
the three frequencies cyclically and preserves
$P$. If the signs are constant they agree,
hence are positive since their product is one.
Otherwise all vary and each factors through
one ternary coordinate by the conditional
one-line bound restricted to the fixed locus.
Two independent coordinates would make the
product of those two signs negative on four
or five of the nine pairs of levels, whereas
the third sign has negative proportion $1/3$
or $2/3$. Thus the coordinate is common.
The complement acts on its levels by a
nontrivial translation: a trivial action would
again make the signs equal, and an affine
permutation of order dividing three has no
other possibility. The three cyclic translates
have product one, so each nonconstant sign
has exactly two negative levels, as asserted.

\emph{Recovering the full direction from the fixed locus.}
Assume the transitive model for $J_0$.
Fix the other primary arguments at any
$V$-fixed values and vary the ternary argument.
If there is variation on the fixed locus for
some $\lambda\in D_V$ and $\xi\in P$, all
such variations come from one and the same
line in the full ternary group, fixed pointwise
by $V$.

Indeed take any full line giving such variation.
It is nonconstant on the fixed dual and hence
all three levels occur there. On the binary
affine space $D_V\times A$ of size $64$ take
half the difference $H$ of the averages over
two levels with distinct values. The normalized
Fourier coefficients of $H$ belong to
$\tfrac18\mathbf Z$: restriction to this affine
space preserves the quarter-integrality for
fixed odd argument, averaging introduces only
odd denominators, and $H$ has values $0,\pm1$
by the one-line property, so its Fourier
denominators are powers of two. Inversion and
Parseval as in the seven-line bound give
\[
   1\le\sum_k|\widehat H(k)|
     \le 8\sum_k|\widehat H(k)|^2
     =8\,|\operatorname{supp}H|/64 .
\]
Every member of the support uses this line
and therefore varies on the fixed locus.
Only the twelve pairs in
$(D_V\setminus\{1\})\times P$ are available.
Two different lines would require disjoint
sets of at least eight pairs each. Uniqueness
now gives stability under $V$, and inversion
by any member would force trivial evaluation
on the fixed dual.

In the exceptional translation case at a
normalizer-fixed choice of the other arguments,
all twelve pairs therefore use this line.
Its stabilizer contains the normalizer $A_4$
by uniqueness. It is exactly $A_4$, since a
$G$-stable line would have trivial action on
its three levels by simplicity, contrary to
the translation. Thus the full orbit has size
five.

\emph{The opposite value on the fixed generator.}
At any fixed odd argument $\eta\in\widehat O^V$
put $A_+=\widehat B\subset\widehat R$ and
$D=\widehat B^{\,V}$ in this paragraph only.
For each $\lambda\in D_V$ the sign on $A_+$
is constant on each coset of $D$, and
\[
    \prod_{C\in A_+/D} F(\lambda,\xi_C,\eta)
                  =(-1)^{f_\eta(\lambda)}
                  \qquad(\xi_C\in C).
\]
To see this, the negative indicator for fixed
$\lambda$ has degree at most two in $\xi$,
since every monomial of the joint polynomial
of degree at most three contains a frequency
variable from $\lambda$ by the trivial row.
Translate $A_+$ to $A$ by a point of $P$.
The difference modulo two between the two
indicators on $A_+$ is affine linear, being a
first difference of that quadratic polynomial.
The translated indicator from $A$ is
$f_\eta(\lambda){\bf1}_D$, invariant under $V$.
The opposite indicator is itself invariant by
transport. Their affine difference is thus
constant along $D$, since $(h-1)\widehat B=D$
for $1\ne h\in V$. Its sum on the four-element
quotient is zero modulo two, proving the formula.

In particular in the exceptional case each
nonzero frequency must vary on the fixed
ternary locus on at least one entire coset
in $A_+$. Here the coset may depend on the
frequency. On the fixed locus the four factors
are functions of at most one coordinate each.
At least one must vary on the same restricted
direction as the product: sum their
negative indicators modulo two
by first summing over each fiber of that
direction. A function of an independent
coordinate has constant fiber sum, whereas
the product sign has nonconstant negative
indicator with unchanged fiber values modulo
two since the fibers have odd size.

\emph{The full line on the opposite half.}
Continue in the exceptional case and write $L$
for the full ternary line obtained above. Call
a ternary line visible if its evaluation on the
$V$-fixed dual is nonconstant. On
$D_V\times\widehat R$ the same half-difference
argument now requires at least $128/8=16$
pairs for each visible line that occurs. Any
such line other than $L$ must use pairs from
$D_V\times A_+$, with only $48$ available
after removing the trivial frequency.

First consider a line with the same restricted
direction as $L$. Its entire $A_4$-orbit has
that restriction, since the restricted direction
is stable. If it differs from $L$, its orbit
has size at least four. Indeed there is no
index-two subgroup, and in sizes one and three
the stabilizer contains $V$, which would fix
the line pointwise by visibility. Restriction
is injective on $V$-fixed vectors by averaging
on the dual, forcing equality with $L$.
Four lines would require $64$ pairs. Thus the
preceding product argument gives at least
twelve pairs using $L$ on the opposite half
itself, four for each nonzero frequency.
Only $36$ pairs remain, so every further
visible line occurring there must be
$A_4$-stable, since a nontrivial orbit would
require at least $48$ pairs.

\emph{Multiplicity of the four characters.}
Here retain $D=\widehat B^{\,V}$ and put
$E=A_+/D$. At each $V$-fixed odd argument
the four signs on $A_+$ as functions of
$\lambda\in D_V$ are characters. Write their
linear forms as $g_C\in D_V^*$ for $C\in E$.
To prove this, sum the negative indicator over
the four frequencies modulo two. The result
is affine in $\xi$, since summation extracts
the coefficient of the product of the two
frequency variables and the total degree is
at most three. It vanishes on $A$ by the
fourth-plane calculation, hence is constant
on $A_+$. At $\xi=1$ the sixteen signs over
$\widehat J_0$ have even negative count.
Outside $D_V$ they pair equally under any
one nonidentity involution of $V$, by transport
and the transitive model. The constant is
therefore zero. Together with the trivial
row this proves the character assertion.

Write $f=f_\eta$. The four forms $g_C$,
counted with multiplicity modulo two, give
exactly the pair $0,f$ (cancelling if $f=0$).
Indeed in $\widehat R$ choose a complement
of $D$, giving eight representatives. For
any form $v$ the proportion of these eight
whose frequency character has form $v$ is
a normalized Fourier coefficient on the
product of this complement with $D_V$, by
orthogonality in $\lambda$. Quarter-integrality
therefore gives an even count. The four
representatives in $A$ contribute three zeros
and one $f$, proving the claim.

In the exceptional case $f$ runs once through
the three nonzero forms on the three restricted
levels of $L$. At every argument the four
opposite forms thus include zero and $f$,
with the other two equal. Moreover each
individual column $C$ of three nontrivial
frequencies uses at most one restricted
direction, since its three signs have product
one and independent varying coordinates would
give the same four-or-five disagreement
contradiction as before. All visible lines
are $A_4$-stable, so the three nonzero columns
of $E$, cyclically permuted by the complement
of order three, share a direction if they vary.
Here $E$ has the nontrivial order-three action
by the diagonal description of the transitive
model.

If another visible line $M$ occurs, it must
therefore occur in these three columns, with
$L$ in column zero. Indeed $M$ alone in column
zero could not disappear from the product
over the four columns, by independence of its
restriction from that of $L$. In this alternative
$g_0=f$: the difference $g_0+f$ depends only
on the level of $L$ and equals the sum of the
other three forms, depending only on the level
of $M$.

This constant is invariant under the
order-three complement and thus zero. Removing
$g_0$ from the multiplicity calculation leaves
$0,v,v$ for the three nonzero columns at each
level of $M$. The complement must translate
those levels nontrivially, since otherwise at
each level the three entries would be cyclic
transforms of one another, forcing all three
to be zero. Thus $v$ is nonzero at every level
and cycles through the three nonzero forms,
while the position of the zero cycles through
the three columns. This describes the only
remaining possibility with a second visible
line.

\emph{The trivial complement character on the whole odd dual.}
Still in the split transitive case, we have
\[
       \prod_{1\ne\lambda\in D_V}
                 F(\lambda,1,\eta)=1
                     \qquad(\eta\in\widehat O).
\]
We give the separation argument because here
individual signs need not be positive even on
the common fixed locus.

Use the same trivial character of $R$ for all
fifteen nonzero frequencies. In the original
odd coordinates the negative indicators sum to
zero modulo two at every argument by the
four-dimensional parity result. Group them
by their five stabilizers $V$, and denote each
triple sum in characteristic two by $T_V$,
using the odd translation appropriate to that
$V$. As in the earlier separation argument,
Fourier inversion on the odd group is valid
after reduction at a prime above two. Undoing
each translation multiplies each coefficient
by a unit, so a nonzero coefficient of one
triple must occur at that index in another
triple. The individual translated signs are
$V$-invariant by transport, since $R$ is a
$G$-summand and its character here is trivial.

Consider a mixed index occurring in $T_V$.
In a contributing star the center is $V$-stable
and its kernel in $V$ stabilizes each leaf by
uniqueness at a varying level. For a single
edge both lines are stable. In a rectangle both
five-primary lines are stable by uniqueness of
the pure five-primary line, and setting the
five-primary levels to zero singles out one
ternary line and hence stabilizes both, as in
the earlier rectangle argument.

Thus each
endpoint stabilizer meets $V$ nontrivially.
Unless both endpoints are fixed pointwise by
$V$, one has line stabilizer exactly $V$.
Indeed in a star either the center has nontrivial
action or every leaf is stable, and any stable
line with nontrivial action has stabilizer
exactly $V$ by the subgroup orders and the
absence of a quotient of order two in $A_4$
or $G$. Such an index cannot occur in a
different triple since distinct Klein groups
intersect trivially. Consequently every mixed
index of $T_V$ is fixed pointwise by $V$.

The same holds for pure indices. Set the
opposite primary argument to zero. Each
individual restriction is constant or uses
one $V$-stable line. A pure coefficient at
a nonfixed index is unchanged by this
restriction since no mixed index above it
survives. Its line would therefore have
stabilizer exactly $V$. Repeating the restriction
in any other triple shows that the coefficient
cannot occur there, again impossible.

Thus the Fourier support of $T_V$ lies in
$O^V$, so every value is attained on the
fixed dual: average the argument over $V$
using the inverse of four on the odd group,
which preserves its evaluations on $O^V$.
There the character calculation for column
zero gives $T_V=0$. This proves the identity.

Each sign has mean $-1/15$ by the unchanged
pure row on $X$, hence negative proportion
$8/15$. Only zero or two signs can be negative.
The three proportions for the respective
negative pairs have pairwise sums $8/15$,
so each equals $4/15$, leaving $1/5$ for
simultaneous positivity. In particular, if the
two visible lines above occur, the slice where
$g_0=f$ contains no simultaneous positivity
even on the full ternary dual, since the three
individual signs there use $L$ with distinct
positive levels.

\emph{A single five-primary line for the triple.}
Suppose that at the normalizer-fixed five-primary
argument the column $g_0$ gives the three
distinct positive levels on $L$ as above.
Call this argument zero. At any fixed argument
on one side all varying members of the triple
use the same line on the other side. Indeed the
product of signs on independent coordinates of
prime order $p=3$ or $5$ has negative count
$p(a+b)-2ab$ on the $p^2$ pairs for individual
negative counts $0<a,b<p$. This is not divisible
by $p$, contrary to the one-line property of
the third sign.

The three individual signs are permuted by
the order-three complement. Each uses $L$,
and each uses some five-primary direction since
its mean is $-1/15$. If each uses just one
five-primary line, these three lines coincide:
any line in use is used by at least two signs
at a fixed ternary argument. If each uses
more than one, the simultaneous direction
restriction leaves two possibilities. Either
all use only $L$ on the ternary side or all
are rectangles.

Rectangles are impossible. In each rectangle
the ternary sign at any five-primary argument
is nonconstant and uses one of two lines,
according to agreement or disagreement of the
two nonconstant five-point signs $P,Q$ in the
rectangle formula. Thus all three rectangles
select $L$ on exactly the same set. The three
products $PQ$ agree up to sign. Their pure
nonconstant Fourier supports recover both
five-primary lines, since both means are
nonzero and each factor varies. On these same
two independent coordinates the factors are
then unique up to order and constant signs,
by fixing one coordinate at a time. Choose
levels reversing both factors from their
values at zero. This negates all three
rectangles, contradicting the product identity.

If only $L$ occurs on the ternary side, the
three rows indexed by its levels are cycled
by the complement. Each therefore has
simultaneous positivity on proportion $1/5$,
and uses one five-primary line. These lines
are $V$-stable and fixed pointwise: inversion
would pair the positive levels away from zero,
where simultaneous positivity is absent.
If they are distinct, each has stabilizer
exactly $V$ and fifteen conjugates.

We exclude this last alternative. For each
conjugate the common hyperplane argument
applies since a full ternary level is already
in use. Thus each of its associated characters uses it exactly
on that hyperplane. If $m$ is the common user
count, averaging gives $15m/3\le480$.
Equality would exhaust all nontrivial
restrictions at every ternary argument.
Fix $1\ne h\in V$ and a nontrivial
$\lambda\in D_V$. Take $\xi\in A^h$.
At a $V$-fixed ternary argument the sign
$F(\lambda,\xi,\cdot)$ is $h$-invariant and
positive on the $h$-fixed five-primary locus.
It cannot use a line of the orbit there:
such a line would be $h$-stable, hence have
stabilizer $V$ by uniqueness of the Klein
group containing $h$. Its levels are all
attained on the fixed locus by averaging.
Thus $m<96$.

The small support and parity arguments now
give a single coset of size $64$ for the characters using
each of the three original lines. For one
such line choose a character $(\lambda,1)$ from
the triple, and write the coset as this character
times a subgroup with annihilator $N$ of order
eight. This annihilator is $V$-stable. As in
the earlier coset argument, $N\cap J_0$ must
contain a vector outside $J_0^V$: otherwise
the character restricts trivially to this
intersection and can be matched on $N$ by
a character trivial on $J_0$, impossible.
Differences of that vector under $V$ fill
$J_0^V$ by the transitive model, so $N$
lies in $J_0$ by order. All extensions of
$\lambda$ therefore use the line on its
assigned level of $L$. This level meets the
$V$-fixed ternary locus since $L$ is visible,
contradicting the preceding argument that for
$\xi\in A^h$ no such sign uses a line of the orbit at a $V$-fixed ternary argument.

We conclude that a single five-primary line
serves the triple. It is $A_4$-stable, so the
normalizer acts trivially on its levels since
the origin is fixed and the multiplicative
group has order four. On each level the
three ternary signs are therefore cycled.
If constant, all are positive by the product.
Otherwise all vary on a common line. The
complement must translate its levels, since
fixing them would give three identical signs.
Thus the positive levels are distinct as at
zero. Precisely one of the five levels gives
three constant positive signs, by the total
proportion $1/5$. It is a nonzero level.

\emph{The coefficient at the fixed quadratic index.}
We now exclude the preceding pattern. In fact,
at every normalizer-fixed five-primary argument
the three signs with $\xi=1$ are positive on
the entire ternary dual. Indeed the product
identity holds there without any fixed-point
condition on the ternary argument. The
complement cycles the three signs. If constant,
they must therefore be positive. Otherwise
all vary on a common line by the disagreement
count. This line is normalizer-stable, hence
fixed pointwise on the linear side. Its levels
must be translated nontrivially by the complement
since otherwise the three signs would coincide.
Their positive levels are distinct by the product
identity. Thus the single five-primary line
argument applies, independently of the value
of $f$.

To compare the five triples use one common
odd coordinate system, undoing the individual
translations. Denote the resulting signs at
$\xi=1$ by $S_\lambda$. Their mean over the
sixteen quadratic frequencies is the Fourier
coefficient at the fixed quadratic index,
still regarded as a function of the odd argument.
The full orbit denominators hold for this
projection: specialization along $R$ uses
$\sigma_2|_R$, so every quadratic lift factor
on $R$ cancels. In each stabilizer orbit in
a fiber the projected weight is one and the
transport phase is common, exactly as in the
moving complement calculation. This calculation
does not require the involution prescription
at the specialized character.

For each of the five Klein groups let $H_i$
be the unique five-primary level giving
simultaneous positivity throughout its triple.
These affine hyperplanes are conjugate, since
the trivial complement character is preserved
after absorption of the quadratic lift factors.
Off $H_i$ the triple has exactly two negative
entries at every ternary argument. Including
the positive trivial frequency gives
\[
  \frac1{16}\sum_\lambda S_\lambda
        =-\frac14+\frac14\sum_{i=1}^5{\bf1}_{H_i}.
\]
The normal lines are either distinct or all
equal by transitivity and primality of five.
If distinct, take a generator of one normal
line. The Fourier coefficient there is a fifth
root of unity divided by $20$, since only
one hyperplane contributes. The generator
has orbit size five: its letter stabilizer
fixes it by the absence of a nontrivial map
$A_4\to\mathbf F_5^\times$. The quadratic
index is fixed, so orbit integrality would
make a root of unity divided by four integral,
impossible. If the lines coincide, the action
on their five levels is trivial by simplicity,
so the hyperplanes coincide as well. The same
coefficient is now a fifth root of unity
divided by four at an orbit of size one,
equally impossible. In both computations
changing odd lifts only changes the coefficient
by a root of unity.

This proves the positivity assertion. In
particular the alternative with a second
visible line in the opposite half is excluded,
since it required $g_0=f$ with $f$ nonzero.

\emph{Excluding the split transitive case.}
Apply the same coefficient argument once more.
Each of the three signs varies on the five-primary
side by its mean and the positivity just proved.
If each uses only one five-primary line, the
line is common by the product identity and
stable under $A_4$. Every level is then attained
at a normalizer-fixed argument by averaging,
contradicting positivity there. Thus each uses
at least two five-primary lines. No rectangle
is possible since at every five-primary argument
a rectangle varies on the ternary side. Each
sign therefore uses just one ternary line by
the simultaneous direction restriction. These
lines coincide: any one in use must be shared
by at least two of the three signs. In particular
the common line is $A_4$-stable and $V$ fixes
each of its levels.

At a fixed ternary level the triple is either
constant positive or uses a single five-primary
line, again by the product identity. At least
two distinct lines occur across the three
levels. Thus the order-three complement must
cycle the levels, since otherwise it would
preserve each line and the normalizer-fixed
argument contradiction would apply to each
row. All three rows consequently vary, and
their lines are distinct. Each has stabilizer
exactly $V$, since $V$ preserves the row and
the complement moves the line. Under transport
the fifteen rows of the five triples therefore
use fifteen distinct five-primary lines: the
stabilizer of a row is contained in its line
stabilizer and already contains its Klein group.

Choose one row, and let $I$ be the set of
its five-primary levels on which the triple
has two negative entries. This is nonempty
and proper by variation and positivity at
the normalizer-fixed argument. In the mean
over sixteen frequencies each such pair
subtracts $1/4$ from the constant one.
Averaging also over the ternary argument gives
the row weight $1/3$. Thus at a generator of
its five-primary line the pure Fourier
coefficient is
\[
              -\frac1{60}\sum_{s\in I}\zeta_5^s
\]
up to a root of unity, where $\zeta_5$ is a
primitive fifth root and levels are numbered
using the generator. No other row contributes.
The generator has orbit size fifteen or thirty,
since $V$ acts on its line by at most inversion.
Orbit integrality would force the sum to vanish
modulo a prime above two. This is impossible:
the reduced root has order five since the
cyclotomic polynomial takes the odd value
five at one, and its degree over $\mathbf F_2$
is four since two has order four modulo five.
The only nonempty vanishing subset is therefore
the full set. This excludes failure for split
$K_2\to Q$ with transitive $J_0$.

\emph{The five-letter module after projection.}
Suppose now that $J_0$ is the five-letter
module. The splitting over $V$ and summation
over its cosets give the complement $R$
automatically. Use the same specialization at
$\xi=1$ and the fixed origin on $X$. We verify
the exclusion without imposing an involution
bound on this specialization.

First there is no mixed edge. We list the
dependencies of the earlier mixed-fiber argument
in the case $1,5,10$. The signs, cancellation,
transport, orbit denominators and Parseval
averaged over embeddings hold by projection,
and the pure coefficients on $X$ are unchanged.
One may restrict the odd group to that generated
by the remaining support, since its characters
extend. The conditional one-line calculation
shows that only orders three and five occur as
nontrivial primary orders, without having to
force both primes in advance. If a mixed edge
occurs, both primes are present. The fiber
bounds, sign isolation, power and stabilizer
calculations apply with the same scaled upper bound
$60(1-C)$, where $C$ is the squared mass on
$X$. In particular the exclusions through the
eight-point case apply: at eight points the
five-letter contradiction uses the three
incident edges of a two-letter frequency and
proportional centered functions, before the
inverted leaf sum is needed.

For the missing-plane case the three-frequency
Klein calculation likewise excludes this case
by repeated pullback at a two-letter frequency
before using the involution inequality. The
alternating stabilizer is excluded because
neither four-point orbit is a plane, before
counting inverted ternary levels. The intervening
fiber sizes, order-six exclusion and final
small frequency arguments use the same
coefficient and incidence bounds. Thus the
closing mixed-edge argument applies: the
Klein stabilizer interchanges two frequencies
of two-letter type, giving three incident edges
at each such frequency with a globally fixed
center, contrary to the aligned pullback
calculation. This uses only the mixed-edge
part of that proof.

It remains necessary to allow a purely
one-prime configuration. Write $A,1-A$ for
the totals on the five and ten points of $X$.
In the sum-zero model the five vectors are
complements of single letters and the ten are
pairs. Pairing by the binary dot product gives
the respective means at single-letter and
two-letter frequencies
\[
       \frac{1-4A}{5},\qquad \frac{2A-1}{5},
                  \qquad A\in\{-1,0,1\}.
\]
Indeed the character sums on the two orbits
are $-3,2$ for a single letter and $1,-2$
for a pair. Without mixed terms each sign
is a sum of a ternary and a five-primary
function. Both cannot vary since the sum
of two nonconstant real functions of independent
arguments takes at least three values.
The one-line property and the means show
that every nonconstant sign uses a single
five-primary line.

Each such line must be globally stable. To
see this, each frequency orbit in use maps
equivariantly to its lines. Both letter and
pair stabilizers are maximal in $A_5$, so the
map is constant or injective. In the latter
case each line occurs just once, since the
other orbit cannot supply lines in an orbit
of that size. But the negative indicators
sum to zero modulo two by four-dimensional
parity. A line used just once is impossible:
summing over fibers of its evaluation leaves
its own nonconstant indicator unchanged modulo
two, while independent lines give constant
sums.

The action on the five levels of a globally
stable line is trivial by simplicity. Thus
within either frequency orbit the signs agree
as functions. The ten pair contributions cancel
in parity, so the five single-letter signs
are all positive. Hence $A=-1$ and the common
pair sign has mean $-3/5$, with one positive
level. At a generator of its line the coefficient
after averaging over all sixteen frequencies
is a fifth root of unity times
$(10/16)(2/5)=1/4$. Both this generator and
the quadratic origin are fixed, contradicting
orbit integrality. This finishes the five-letter
case.

Consequently a remaining elementary failure
at order $512$ requires the transitive $J_0$
and a nonsplit sequence
$0\to J_0\to K_2\to Q\to0$, with $Q$ itself
a nonsplit extension of the transitive
four-dimensional module by a fixed line.

\emph{Incompatibility of the two nonsplit extensions.}
Let $Y$ be the preimage of $T=Q^G$ in $K_2$.
The sequence $0\to J_0\to Y\to T\to0$ cannot
split, since a fixed lift of $T$ would split
$K_2\to Q$ by the fixed-line argument. We show
directly that this contradicts nonsplitting of
$0\to T\to Q\to B\to0$.

Use binary vector space coordinates
$(u,v,z,x,y)$ adapted to $J_0\subset Y\subset K_2$,
with $(u,v)\in\mathbf F_4^2$ on $J_0$,
$z\in\mathbf F_2$ on $T$, and
$(x,y)\in\mathbf F_4^2$ on $B$. Choose the
simultaneous coordinates for $V$ used in the
four-dimensional splitting calculation, so
$h_t$ acts by $U_t$ on both outer factors.
Write $N_t=h_t-1$. On $Y$, after adjusting
the lift of $z=1$ as in the matching of
extension classes, the first two coordinates
of $N_t$ are $(tv+bt^2z,0)$. Here $b\ne0$:
otherwise the lift would be $V$-fixed and
summing its fifteen translates would split
$Y\to T$.

On $Q$ write
$N_t(z,x,y)=(\ell_t(x,y),ty,0)$.
For $t\ne0$, the relation $N_t^2=0$ gives
$\ell_t(ty,0)=0$ for all $y$, so $\ell_t$
depends only on $y$. The group law now gives
additivity in $t$. By the nondegenerate trace
pairing it has the form
$\operatorname{Tr}((ct+dt^2)y)$, where the
trace is from $\mathbf F_4$ to $\mathbf F_2$.
Replacing $z$ by $z+\operatorname{Tr}(cx)$
removes $ct$ without changing coordinates
on $Y$. We must have $d\ne0$, since otherwise
$z$ would give a $V$-invariant retraction onto
$T$, and summing its conjugates over $G/V$
would give a $G$-invariant retraction.

Allowing every binary linear map between the
outer factors, we thus have
\[
 N_t(u,v,z,x,y)=
 \bigl(tv+bt^2z+P_t(x)+R_t(y),\,
       C_t(x)+S_t(y),\,
       \operatorname{Tr}(dt^2y),\,ty,\,0\bigr).
\]
The first coordinate of $N_t^2$ on the $x$-axis
is $tC_t(x)$, so $C_t=0$ for all $t$, including
zero since $N_0=0$. Now $N_tN_s$ has only a
first coordinate, depending only on $y$.
Consequently $N_{t+s}=N_t+N_s+N_tN_s$ makes
both $P_t$ and $S_t$ additive in $t$.
On the $y$-axis the square relation becomes
\[
        tS_t(y)+P_t(ty)+bt^2\operatorname{Tr}(dt^2y)=0.
\]
Let $p_t,s_t$ be the coefficients of the linear
term in the unique expressions of $P_t,S_t$
as linear combinations of $y,y^2$. Both are
additive functions of $t$. Comparing linear
terms gives $t(s_t+p_t)+bdt^4=0$. Since
$t^4=t$, the additive function $s_t+p_t$
takes the same nonzero value $bd$ at all
three nonzero elements. This is impossible
by adding two distinct nonzero elements.

\emph{Conclusion at order $512$.}
At a square $a$ in quadratic rank four, the
averaged condition suffices for induction whenever
$|K_2|\le512$. Indeed the earlier reductions
through order $256$ and the exclusion of the
non-elementary case at order $512$ leave just
the elementary group of rank nine. A trivial
one-dimensional quotient of $Q$ was excluded
by specialization. In its absence the split
transitive and five-letter cases were excluded
at the fixed quadratic index, and the remaining
extensions are incompatible by the calculation
above. Any failure in this rank therefore
requires $|K_2|\ge1024$.

\emph{A splitting criterion independent of the order.}
In the same rank-four problem at a square,
suppose $X$ has a fixed point and
$K_2=J_0\oplus R$ equivariantly. If $G$ fixes
$2R$ pointwise, the averaged condition suffices
for induction. In particular $R$ may be an
arbitrarily large elementary abelian group.

Suppose otherwise, using the fixed point as
origin. Let $H\subset R$ consist of elements
with quadratic lifts. For $r\in R$ choose a
lift $\rho$. Since $2r$ is fixed, the squares
$(\rho^g/\rho)^2$ lie in $D$ and form a
homomorphism in $g$, as $D$ is fixed.
Perfection forces them to be one. Thus
$gr-r\in H$. Choose one lift per coset of
$H$ (using the identity on the zero coset)
and multiply by quadratic lifts from $H$ to
obtain representatives $\rho_r$. Their
transport discrepancies lie in $D[2]$, since
their squares agree within each coset.

Specialize at every character $\xi$ of $R$
extending the character given by $\ell$ on
quadratic lifts of $H$. The weights
$\ell(\rho_r)\xi(r)$ are constant on each
coset, hence invariant. The fiber sum argument
for the moving complement applies with these
root-of-unity weights, preserving orbit
integrality and transport. Signs and the
constant trivial row persist by evaluation.
The average over the specializations retains
only $H$, with weight one. At the pure fixed
origin this gives zero: terms in that fiber
from nonzero elements of $H$ would be supported
normalized square roots outside $X$, and the
original singleton is absent. In each individual
specialization any supported singleton exhausts
Parseval by the integral norm bound. It must
then be the pure fixed origin with coefficient
one by the trivial row and uniqueness of the
fixed point in $X$. The zero average therefore
excludes singletons in every specialization.

Apply the rank-four table anew to any such
array. In the five-letter case the proof after
projection used only these conditions. In the
transitive case the pure row again gives mean
$-1/15$ at every nontrivial frequency. The
triple product proof also applies: on the
$V$-fixed odd locus the product is one by
four-dimensional parity, since the other
twelve frequencies pair under an involution.
The separation argument then applies on the
whole odd dual.

One step of the single-line
argument used the original order $512$ and
must be replaced. If at a normalizer-fixed
five-primary argument the triple varies, its
three positive ternary levels are distinct.
The rectangle exclusion still applies. In
the alternative with three distinct row lines
each row has simultaneous positivity on one
of its five levels, by cyclic symmetry and
the proportion $1/5$. Thus the fifteen-row
coefficient calculation applies immediately:
each line has stabilizer $V$, occurs in one
row, and the negative pair occupies a nonempty
proper subset of its levels. The sum of fifth
roots divided by $60$ again contradicts the
orbit denominator. This replaces the small
coset argument without any involution
prescription. A common five-primary line is
excluded by the five-hyperplane calculation,
and positivity at every normalizer-fixed
argument gives the final fifteen-row
contradiction as before. This proves the
criterion.

\emph{First restrictions at order $1024$.}
Under failure at this order $|Q|=64$ and
$|2Q|\le2$. Indeed the faithful module $Q/2Q$
has dimension at least four. In dimension
four it is irreducible, whereas doubling
would surject onto the nonzero module $2Q/4Q$
of dimension at most two. Thus the dimension
is five or six.

If $J_0\cap2K_2=0$, then $2K_2$ maps
isomorphically onto $2Q$ and is fixed pointwise.
A five-letter $J_0$ splits off $K_2/2K_2$
by regularity over $V$ and odd-index summation.
Composing the retraction with reduction splits
it off $K_2$ itself. Since the five-letter
affine action has a fixed point, the criterion
excludes this case. For transitive $J_0$ with
the same zero intersection, failure requires
either the $6,10$ affine action or a nonsplit
inclusion of $J_0$ in $K_2/2K_2$.

\emph{Forcing a fixed origin by comparing two restrictions.}
Suppose $K_2=J_0\oplus R$ equivariantly and
$2R$ is fixed pointwise. The fixed-point
hypothesis of the splitting criterion can be
dropped if $R$ contains a faithful irreducible
binary module $U$ of dimension four with
$R/U$ fixed pointwise. Indeed $U$ has quadratic
lifts, by the square-of-lift map.

Take distinct nonidentity $h,r\in V$ and an
element $c$ of the normalizer conjugating $h$
to $r$. For $k\in R\cap L_h\cap L_r$ choose
a lift $\delta$ inverted by $h$. Its transport
$\delta^c$ is inverted by $r$ and has the same
restriction sign there. The ratio
$\delta^c/\delta$ is quadratic by the
perfection argument for fixed doubles.
Its index $w=ck-k$ belongs to $U$. Both
$ck$ and $k$ are inverted by $r$ on indices,
so $w\in U^r=(r-1)U$, since $U$ has exponent
two. This does not require $k$ itself to
have order two. On $(r-1)U$ the prescription
is given by $\ell$ on quadratic lifts, hence
\[
 \beta_r(w)=\ell(\delta^c/\delta),\qquad
 \beta_r(ck)=\beta_h(k)/\ell(\delta^c/\delta).
\]
Dividing and using the square relation gives
$\beta_r(k)=\beta_h(k)$.

For each involution the two-primary part of
its exact subgroup splits as $J_0^h$ plus its
intersection with $R$ (using $r$ in place of
$h$ for the second subgroup). Indeed the
$J_0$-component of an inverted index is fixed
and $J_0^h$ already lies in $L_h$. The two
restrictions on $R$ thus extend simultaneously,
and on the odd part we have the common extension
from $V$. In the transitive case take any
$\lambda$ killing $J_0^V$, prescribing
$\sigma\lambda$ on $J_0$. Evaluating the two
involution identities at the same character
gives $\lambda(y_h/y_r)=1$ for all these
$\lambda$. Thus $X^h=X^r$ and a fixed origin
exists by the odd-index affine sum. The
five-letter case already has a fixed origin.
This proves the assertion.

\emph{The remaining split complement of order $64$.}
Under failure with $|K_2|=1024$ and an
equivariant splitting, the subgroup $H$ of
elements of $R$ admitting quadratic lifts must
have order $32$. It is a nonsplit extension
of the transitive four-dimensional module by
a fixed line.

Indeed $2R$ is fixed by the order bound for
$2Q$, and $R/H$ is fixed by the perfection
argument. The action on $H$ is faithful:
otherwise it would be trivial by simplicity,
and the action on $R$ would be through the
additive group of maps $R/H\to H$. Hence
$H$ has dimension at least four. If $H=R$,
parity before splitting applies without change:
all pure supported indices belong to $X$, and
each prescribed odd mean modulo four therefore
depends only on the restriction to $J_0$.

This gives a fixed origin, contrary to failure.
Dimension four is excluded by the comparison
just proved. In dimension five any faithful
four-dimensional submodule $U$ would also
suffice, since $R/U$ has order four and its
automorphism group has order at most six.
In particular $H$ has no trivial one-dimensional
quotient: its kernel would be faithful by the
same additive-map argument. The six Sylow
subgroups argument for the fixed line now
applies to $H$, giving exactly the claimed
nonsplit extension.

\emph{Exact signs on the common fixed space.}
Keep this split complement of order $64$ under
failure. Thus $X$ has type $6,10$, $J_0$ is
transitive, and $H$ has a fixed line generated
by $z$. In coordinates $(x,y,s)$ on $H$,
with $s$ the binary coordinate along $z$,
the differences on $H$ have the form
\[
 N_t(x,y,s)=(ty,0,\operatorname{Tr}(dt^2y)),
       \qquad N_t=h_t-1,\quad d\ne0 .
\]
This is the quotient calculation for the two
nonsplit extensions. We may take the complement
generator $c$ of order three to act by
$(\omega x,\omega^2y,s)$, sending $t$ to
$\omega^2t$. Indeed first choose a section
equivariant by odd summation. The form before
normalization is $\operatorname{Tr}((bt+dt^2)y)$,
and invariance under this simultaneous scaling
forces $b=0$.

Choose $e\in R\setminus H$ fixed by $c$, by
summing three translates. For $t\ne0$,
$N_te\in H$ is fixed by $h_t$, since
$N_t^2e=-2N_te=0$. Thus it belongs to
\[
        H^{h_t}=H^V=\{(x,0,s)\}.
\]
Consequently $N_te$ is additive in $t$.
The scaling by $c$ gives $N_te=(at^2,0,0)$
for some $a\in\mathbf F_4$ (the last coordinate
is constant on nonzero $t$ and additive).
The image $N_tH$ is the graph
$s=\operatorname{Tr}(dt x)$ in this fixed
space. If $\operatorname{Tr}(da)\ne0$ then
$N_tR=H^V$ for every $t\ne0$.

Let $\sigma_H$ denote evaluation of $\ell$
on quadratic lifts of $H$. On $N_tR$ the
prescription is $\sigma_H$, since conjugate
ratios are quadratic by fixed doubles and
restrict trivially to the intermediate field.
Also $z$ has a globally invariant quadratic
lift and belongs to every $L_{h_t}$. Since
$H^V=N_tH\oplus\langle z\rangle$, its whole
space lies in $L_{h_t}$. The restriction sign
of the lift of $z$ must be negative. Otherwise
$\beta_{h_t}=\sigma_H$ on $H^V$ for each $t$,
and the preceding comparison works again:
for a common inverted $k\in R$, the difference
$ck-k$ belongs to $H$ and is fixed by the
second involution, hence belongs to $H^V$.
This would give a fixed origin. In particular
$\operatorname{Tr}(da)=0$, and for $t\ne0$
\[
 N_tR=N_tH,\qquad
 (\beta_{h_t}/\sigma_H)(x,0,s)
              =(-1)^{s+\operatorname{Tr}(dt x)} .
\]
If $R$ has exponent four then $2R=\langle
z\rangle$, since $2R$ is fixed and lies in
$H$. An element outside $H$ has double $z$,
so inversion would require $z\in N_tR$,
contrary to the graph description. Thus in
this case $L_{h_t}\cap R=H^V$ exactly.

\emph{Paired means when the exact subgroup is minimal.}
Assume $L_{h_t}\cap R=H^V$ for all $t\ne0$.
Choose a $c$-fixed origin $x_0$ in $X$ by
affine averaging. It lies in the ten-point
orbit, since the six-point stabilizer has
order ten. The four points of $x_0J_0^V$
are precisely its $V$-orbit: the differences
are horizontal and additive as above, and
scaling makes their first coordinate $bt^2$
with $b\ne0$, since $V$ has no fixed point.
Write $A$ for the total on the six-point
orbit. The three nontrivial frequencies
$\lambda\in D_V$ have the same pure sum
$B$ on $X$ by cyclic symmetry. Orthogonality
gives $1+3B=16(1-A)/10$, hence $15B=3-8A$.

Fix $t\ne0$ and any character of $H$ extending
the indicated prescription on $H^V$. Its two
extensions to $R$ give two signs on the odd
dual at restriction $\sigma\lambda$ on $J_0$.
Their means have the form
\[
        \frac{3-8A\pm n}{15},\qquad
 n\equiv
 \begin{cases}
 0\pmod4&\lambda(y_{h_t}/x_0)=1,\\
 2\pmod4&\lambda(y_{h_t}/x_0)=-1.
 \end{cases}
\]
Indeed averaging the two extensions deletes
the outer coset, and all surviving pure terms
are on $X$ by quadratic lifting. Each mean
has denominator dividing fifteen by the
orbit bound sixty and odd averaging. Both
signs are $h_t$-invariant in the translated
odd coordinates: the transport ratios on
$R$ are quadratic and their evaluation cancels
against the prescription on $N_tR$, while the
origin displacement is killed by $\lambda$.
Both signs equal $\lambda(y_{h_t}/x_0)$ on
the fixed locus. Pairing the other arguments
therefore gives the displayed congruences.
The fixed plane $X^{h_t}$ differs from
$x_0J_0^V$, so exactly two of the three
frequencies require the second residue.

\emph{Transport of the two extensions and removal of minimality.}
In fact the same congruences hold for every
exact subgroup in this split case. Write
$\lambda_l(u,v)=(-1)^{\operatorname{Tr}(lv)}$
on $J_0$ for $l\ne0$, in the coordinates where
$N_t(u,v)=(tv,0)$. The equation for an affine
fixed point relative to $x_0$ is $tv=bt^2$.
For the restriction $\xi$ on $R$ write
\[
 (\xi/\sigma_H)(x,y,s)=
 (-1)^{s+\operatorname{Tr}(dt x+r y)}
 \quad\text{on }H,\qquad r\in\mathbf F_4 .
\]
Distinguish the two extensions by the sign in $\xi(e)=\pm q$,
where $q^2=\xi(2e)$ is chosen once, since
$2e$ is zero or $z$. Denote the corresponding
scaled means by $3-8A\pm n_t(l,r)$.

Indeed the averaging and denominator arguments
above still apply, and each scaled mean is
odd since it is fifteen times an average of
signs over an odd set. Their midpoint $3-8A$
is odd as $A$ is an integral orbit total.
Thus $n_t(l,r)$ is even and the two scaled
means agree modulo four. At least one extension
agrees with $\beta_{h_t}$ throughout
$L_{h_t}\cap R$, since its intersection with
$H$ is exactly $H^V$ and a character of the
sum of the two subgroups extends to $R$.
For that extension the preceding fixed-locus
argument applies. Consequently for both choices
we have
\[
      n_t(l,r)/2\equiv\operatorname{Tr}(lbt)\pmod2 .
\]

For $u\in V=\mathbf F_4$ transport by $h_u$
multiplies the character at $k\in R$ by
$(\xi/\sigma_H)(N_u k)$. Indeed the ratio of
transported and original lifts is quadratic,
with evaluation $\sigma_H(N_u k)$, and the
index contributes $\xi(N_u k)$. The horizontal
origin displacement contributes one at
$\lambda_l$, and transport permutes the odd
arguments. Thus $r$ changes by $d(tu+u^2)$
and the sign at $e$ acquires the factor
$(-1)^{\operatorname{Tr}(dt a u^2)}$.
Taking $u/t=\omega$ gives
\[
 n_t(l,r+dt^2)=
 \begin{cases}
 n_t(l,r)&a=0,\\
 -n_t(l,r)&a\ne0,
 \end{cases}
\]
since $da=1$ in the second case. In particular
for $a\ne0$ the sum over $r$ vanishes and
the only possibly nonzero Fourier coefficients
in $r$ occur at $y$ with
$\operatorname{Tr}(dt^2 y)=1$. For $a=0$
the support lies on the complementary line.
Both assertions follow by translating the
Fourier sum by $dt^2$.

\emph{What parity and symmetry alone permit.}
Keep $\xi(z)=-\sigma_H(z)$, and now vary
both frequencies freely. Use $(P,l)$ for
the character with exponent
$\operatorname{Tr}(Pu+lv)$ on $J_0$, and
$(p,r)$ for the quotient $\xi/\sigma_H$ on
$H$ with exponent
$s+\operatorname{Tr}(d(px+ry))$.
Thus the previous $r$ has been divided by $d$.
Let $n$ be half the difference of the two
scaled means, in the same order as above.
Then $n/2$ modulo two is an invariant binary
polynomial of degree at most three in the
eight binary coordinates. It vanishes for
$(P,l)=0$ by the trivial row.

Indeed the scaled means are odd integers as
before. Their midpoint is the scaled pure
sum on $X$, independent of $(p,r)$. This
is $15$ at the trivial frequency and
$\pm(3-8A)$ elsewhere by transitivity, the
sign allowing for the displacement of $x_0$.
Thus $n$ is even. Transport permutes the two
extensions as a pair, possibly interchanging
them, and multiplies both means by the same
origin sign. This proves invariance modulo two
after halving $n$.

To verify the degree, each normalized binary
Fourier coefficient of $n$ belongs to
$\frac14\mathbf Z$. Indeed in the pure sum
the half-difference retains precisely the
outer coset. Each retained term after scaling
by fifteen has four times its coefficient
algebraically integral by the orbit denominator
dividing sixty, with root-of-unity factors
harmless. Restriction to the given value at
$z$ only adds such terms with signs or phases.
The coefficients are rational by binary
inversion, proving the claim. In the expansion
of $n/2$ replace each binary character by
$\prod_{i\in I}(1-2X_i)$ in binary digits
$X_i$. The resulting multilinear coefficients
are integers by successive differences of
integer values at vertices. In degrees at
least four they are even since the denominators
before expansion divide eight.

In fact even degree two accommodates all the
prescribed residues on this slice. A solution is
\[
       f(P,l,p,r)=\operatorname{Tr}
          \bigl(b(lp+Pr)+b^2Pl\bigr).
\]
Under $h_u$ the changes in $l,r$ are $Pu$
and $pu+u^2$, with $P,p$ fixed. The change
in the trace is zero since
$\operatorname{Tr}(bPu^2)=
 \operatorname{Tr}(b^2P^2u)$.
The Weyl element interchanges the two entries
of each pair. Indeed in simultaneous natural
coordinates it swaps the axes on both linear
modules, and on the affine dual slice it fixes
the unique $c$-fixed origin since it normalizes
$\langle c\rangle$. This proves invariance
under the whole group, since upper and lower
elementary matrices generate by elimination.
At $P=0$, $p=t\ne0$ the result is exactly
$\operatorname{Tr}(lbt)$. An affine linear
solution vanishing on the trivial row would
be independent of $p,r$, which is impossible.
Thus two is the least degree for this parity
problem. Realization by integral orbit totals
and simultaneous signs remains a separate
requirement.

\emph{The outer fibers at order $1024$.}
We now exclude $a=0$ in the formula for $N_te$
and derive a necessary condition when $da=1$.

Use the lifts $\rho_k$ on $R$ chosen in the
splitting criterion, taking $\rho_{e+h}$ to
be $\rho_e$ times a quadratic lift of $h\in H$.
Write $C(Y,k)$ for the pure coefficient at
$(Y,k)\in X\times R$ relative to the product
of the normalized lift of $Y$ and $\rho_k$.
These coefficients are constant on simultaneous
orbits since the transport discrepancies are
in $D[2]$ and the evaluation point is a square.
The trivial row, inverted on $R$ after odd
averaging, gives $\sum_Y C(Y,k)=0$ for $k\ne0$,
since the remaining lift weight is common in
that fiber. Set
\[
 B_k=15\sum_{Y\in X}\lambda_l(Y/x_0)C(Y,k).
\]
With $\psi=\xi/\sigma_H$ on $H$, cancellation
of the quadratic lift weights gives
\[
 n_t(l,r)=q\ell(\rho_e)
       \sum_{h\in H}\psi(h) B_{e+h}.
\]
We work modulo four in the ring of algebraic
integers containing these quantities and the
lift phases. Divisibility there by four for a
rational integer implies ordinary divisibility
by four.

For $k=e+h$ and $S=G_k$ the orbit denominator
gives
\[
          [G:S]\,|S Y|\,C(Y,k)
                  \quad\text{algebraically integral}.
\]
It is convenient to group the two values
of $k$ above $w=(x,y)$, writing
\[
 C_w(Y)=C(Y,e+(x,y,0))-C(Y,e+(x,y,1)),
 \qquad B(w)=15\sum_Y\lambda_l(Y/x_0) C_w(Y).
\]
This uses $\psi(z)=-1$. Now take $S$ to be
the stabilizer of $w$ for the affine action
on $(e+H)/\langle z\rangle$. On the two
lifts of $w$ it acts through a permutation
character with values in $\{1,-1\}$, and
$C_w$ transforms by this character. For any
Sylow two-subgroup $U$ of $S$ we have
\[
          [G:S]_2 |U Y|\,15 C_w(Y)
              \quad\text{algebraically integral}.
\]
Indeed if an element fixing $Y$ swaps the
lifts, the difference vanishes. Otherwise
each lifted orbit has size $[G:S]|S Y|$,
whose odd part divides fifteen and whose
two-part divides $[G:S]_2|U Y|$ by the
stabilizer formula.

For $k=e+(x,y,0)$ the differences $N_u k$
are additive in $u$ with values in $H^V$.
In the sum for $n_t$ the contribution over
the $V$-orbit of $w$, apart from the common
phase, is therefore zero or
$|Vw|\psi(x,y,0)B(w)$ according as
$u\mapsto\psi(N_u k)$ is nontrivial or trivial.
Indeed the frequency on $X$ is unchanged and
any interchange of lifts is counted by the
sign on $z$. If a stabilizer interchanges
lifts then $B(w)=0$ by this same invariance.

Suppose $a=0$. The origin of the quotient
is fixed by $G$: it is fixed by $V$ and $c$,
and the Weyl element preserves the unique
$c$-fixed point. Thus every nonzero $w$ has
stabilizer a Klein four group $U$ acting
trivially on its two lifts, by conjugating
to a horizontal vector. For horizontal $w$
including zero take $U=V$. Then $B(w)$ is
even since $\sum_Y C_w(Y)=0$ allows us to
subtract one from the frequency, constant
on each $V$-orbit, and $[G:S]$ is odd.
For nonhorizontal $w$, $B(w)$ is integral.

Indeed on the affine $U$-space $X$ the
orbits are pairs and one plane of size four,
as seen by conjugating to the action with
displacements $bu^2$ and linear shear $uv$
at vertical coordinate $v$. The average
of a binary character on each such orbit is
integral. Hence these nonhorizontal vectors
contribute multiples of four since $|Vw|=4$.
On the horizontal vectors changing the signs
of even terms cannot change the residue
modulo four. This contradicts the variation
of $n_t(l,r)$ with $t$.

Finally let $da=1$. The horizontal vectors
form one orbit contributing zero since
$\operatorname{Tr}(dt a u^2)$ is nonconstant.
At height $y=av$ with $v\ne0$ the two orbits
on $x$ are the cosets of $\{0,av^2\}$.
Their stabilizer in $V$ is generated by $h_v$,
which fixes both lifts since
$\operatorname{Tr}(dv^2av)=0$. This is a
Sylow two-subgroup of $S$ since an involution
in $A_5$ belongs to a unique Klein four group.
Thus $[G:S]_2=2$. Subtract the constant
frequency value on $X^{h_v}$ from the
frequency in $B(w)$. Only pairs remain,
each with a factor zero or $\pm4$ after
summation, so $B(w)$ is integral.
At $u=\omega v$ the exponent of $\psi(N_u k)$
is $\operatorname{Tr}(tv^2)+1$, so precisely
the heights $v\ne t$ contribute. With
$D_v(l)=B(0,av)+B(\omega av^2,av)$, we obtain
\[
 q\ell(\rho_e)\sum_{v\ne0,t}D_v(l)
          \equiv\operatorname{Tr}(lbt)\pmod2 .
\]
Here $B(x,y)$ denotes $B((x,y))$. Thus the
two orbits at each height must collectively
supply the variation that was impossible for
a fixed quotient origin.

\emph{The diagonal orbits rule out the moving quotient origin.}
In fact every $B(w)$ at the two representatives
used in $D_v(l)$ is even. We prove this by
keeping the full stabilizer orbit in the
denominator.

Identify the two affine spaces $X$ and
$(e+H)/\langle z\rangle$ with the same
$\mathbf F_4^2$ by dividing their respective
coordinates by $b$ and $a$. In both spaces
the generators act by
\[
 h_t(i,j)=(i+tj+t^2,j),\qquad
 c(i,j)=(\omega i,\omega^2 j),\qquad
 W(i,j)=(j,i).
\]
Here $W$ denotes the Weyl element, which
fixes each origin by uniqueness under $c$.
By cyclic scaling take $v=1$, allowing the
frequency to be any $(-1)^{\operatorname{Tr}(Lj)}$
with $L\ne0$. The representatives are now
$(0,1)$ and $(\omega,1)$. The horizontal
four belong to the ten-point orbit, as does
$(0,1)$ by $W$. At each nonzero height there
are two points in this orbit by scaling,
so at height one these are $(0,1),(1,1)$
by the shear action.

The stabilizer $S$ thus has order six or ten.
It is dihedral of order $2m$ for $m=3$ or
$5$, since $A_5$ has no element of order
six or ten and the subgroup of order $m$
is normal by Sylow counting. All involutions
in $S$ are conjugate and generate $S$.
As $h_1$ fixes both lifts, $S$ fixes each.
Consequently $C_w$ is constant on each
$S$-orbit $E$ in $X$, and for $Y\in E$
\[
          T_E=[G:S]|E| C_w(Y)
\]
is an algebraic integer. Subtracting the
frequency value at height one as before,
the contribution to $B(w)$ is, up to sign,
\[
       \frac{30 N_E}{[G:S]|E|}\,T_E,
 \qquad N_E=\#\{(i,j)\in E:
              \operatorname{Tr}(L(j+1))=1\}.
\]
Every $N_E$ is even by pairing under $h_1$.
Thus for odd $|E|$ the contribution is even,
since $[G:S]|E|$ divides sixty and has
two-part two.

To locate the even orbits, $h_1$ fixes two
points in each of the orbits of sizes six
and ten, by the height count. Each odd
$S$-orbit contributes exactly one such point:
its size is one or $m$, and in the latter
case a reflection fixes one coset of its
order-two subgroup since that subgroup is
self-normalizing. Even orbits have odd
stabilizer and contribute none. For $m=5$
the six points therefore split as $1+5$
and the ten as $5+5$: no point of the ten
can have stabilizer containing $S$, and
there is only one fixed point in the six
since the order-five subgroup is normal
in a unique subgroup of order ten (its
normalizer, by counting the six Sylow
five-subgroups). For $m=3$ the six split
as $3+3$ since a point stabilizer there has
order ten.

For $m=3$ the ten contain the singleton
$(0,1)$ and the triple
\[
             (\omega,0),\quad(\omega^2,0),
                     \quad(1,1).
\]
Indeed $h_1$ preserves this triple and
$g=h_1 W$ sends $(0,1)$ to zero and the
triple to $(\omega^2,\omega),(\omega,\omega^2),
(1,1)$, cycled by $c$. Thus $h_1$ and
$g^{-1}cg$ generate $S$ and act transitively
on the triple. The remaining six form one
orbit: they have no reflection stabilizers,
and an orbit of size two would be fixed
pointwise by $g^{-1}cg$, which has just
one fixed point in the whole plane.
Their counts at heights $0,1,\omega,\omega^2$
are $2,0,2,2$. Exactly two of the three
heights other than one have
$\operatorname{Tr}(L(j+1))=1$. Thus $N_E=4$
on this last orbit and the multiplier is
$30\cdot4/60=2$.

This proves evenness throughout. The congruence
for $D_v(l)$ is now impossible on choosing
$\operatorname{Tr}(lbt)=1$. Hence in quadratic
rank four at a square the averaged condition suffices
for induction also at $|K_2|=1024$ whenever
$J_0$ splits off equivariantly. The argument
does not require an estimate for the remaining
Parseval mass. At this order any failure must
have $J_0\subseteq 2K_2$ or a nonsplit
inclusion in $K_2/2K_2$, by irreducibility
and the earlier retraction argument.

\emph{Nonzero doubles disjoint from the quadratic subgroup.}
Still at order $1024$, suppose
$J_0\cap2K_2=0$ and $2K_2\ne0$. We show
that failure forces a second nonsplit extension.
Under failure we already know that $2K_2$
is a fixed line, that $J_0$ is transitive
on nonzero vectors and that its inclusion
in $M=K_2/2K_2$ does not split. Put
$B=Q/2Q$, of dimension five. Doubling gives
a surjection $B\to 2Q$ with kernel $U$ of
dimension four. The action on $B$ is faithful:
otherwise the action on $Q$ would factor
through the additive group of maps $B\to2Q$.
The same argument with $U$ and $B/U$ shows
that $U$ is faithful, hence irreducible by
the order-five criterion.

Apply the graph argument for a trivial
one-dimensional quotient at order $512$ to
$M\to B$. Its module hypotheses hold since
the preimage of $U$ splits by the
four-dimensional splitting calculation.
Explicitly, for the five-letter $U$ the
quotient $B\to 2Q$ splits by regularity
over $V$ and odd-index summation. For the
transitive $U$ the two horizontal differences
of a lift of the generator can be reduced to
$b t^2,d t^2$ as there. If $d\ne0$ the graph
of multiplication by $b/d$ gives a section
over $V$ after adjoining this lift, hence
a section of $M\to B$ by summation. This
is impossible. Thus in either case
$B=U\oplus T$ with $T$ a fixed line mapping
isomorphically to $2Q$.

To lift the summand $U$ back to $K_2$, its
preimage in $M$ is precisely $K_2[2]/2K_2$:
doubling in $K_2$ is detected in $Q$ by
disjointness. Take a copy of $U$ there
complementary to $J_0$. Its inverse image
in $K_2[2]$ is an extension of $U$ by the
fixed line $2K_2$. This extension need not
split merely by dimension. However, the
inverse image $Y$ of $T$ in $K_2$ contains
$J_0$ and has cyclic quotient $Y/J_0$ of
order four, since a lift of the generator
has nonzero double. Its action on this
quotient is trivial. The only obstruction
to the direct sum $K_2=Y\oplus U$ at this
stage is the extension by $2K_2$ just described.

Suppose first that this extension splits.
The chosen $U$ then lifts to a summand as
claimed, by projection to $B$ and the order
count. Specialize along $U$ at evaluation
on quadratic lifts, which exist since the
square-of-lift map on $U$ is invariant and
$U$ has no trivial quotient. The removal
of the irreducible summand at order $512$
applies with one change: $Y/J_0$ is now
cyclic of order four. This
does not affect the argument, as follows.

The lifted terms from $U$ have weight one,
so the coefficients on $X$ survive unchanged
and the fiber sums preserve transport, orbit
integrality, signs and the constant row.
As before no supported singleton survives
by Parseval and the nonsingleton terms on
$X$. For an exactly inverted index its
$U$-component is fixed by $h$ since $U$
has exponent two, even if its $Y$-component
has order four. Thus
\[
       L_h\cap K_2=(L_h\cap Y)\oplus U^h
\]
since $U^h=(h-1)U$, with the required
prescription on this image by quadratic
ratios. The comparison of two involutions
therefore uses the original lifts in $Y$
and produces a fixed normalized index in
$x_0Y$. In fact this forces a fixed point
in $X$: the ratio to $x_0$ has order
dividing two, so its image in $Y/J_0$
is a double. Such a coset has a fixed
representative in $2K_2$, which can be
divided out at the level of indices.

Now the concentration argument for trivial
quotient action applies directly. In the
coset of order two there is a fixed point,
so its coefficients vanish by the zero
sum and absence of singletons. The two
order-four classes are excluded by comparing
the four character values on the cyclic
quotient as before: after absorbing lift
weights the orbit totals are Gaussian
integers by Fourier inversion on $Y$
of exponent four and orbit integrality.
Thus all nontrivial means are $-1/15$.
The image of $L_h\cap Y$ in $Y/J_0$ lies
in the doubles since inversion acts trivially
on that quotient. In the three prescriptions
the displacement on this image is zero
because its cosets have fixed representatives.
Hence the common extension in the conclusion
for trivial quotient action works directly,
with the same triple product and mixed
coefficient contradiction. This excludes
the split extension by $2K_2$.

Consequently in the remaining case $U$ is
transitive (regularity would split the
five-letter case), and its inverse image
above is a nonsplit module $H$ of order
$32$ with fixed line $2K_2=\langle z\rangle$.
It has no trivial quotient, since an invariant
functional would vanish on $z$ or split the
extension. Thus all of $H$ admits quadratic
lifts. We have
\[
 K_2[2]=J_0\oplus H,\qquad
 K_2=Y+H,\qquad Y\cap H=\langle z\rangle .
\]
For $e\in Y$ mapping to a generator of
$Y/J_0$, chosen $c$-fixed by odd summation,
$2e=z$ and $(h_t-1)e=(b' t^2,0)\in J_0$
by the horizontal difference argument and
scaling. Here $b'\ne0$, since otherwise
summing the fifteen translates of its
$V$-fixed image in $M$ would split off $T$
there and give a complement to $J_0$
together with the copy of $U$. No element
outside $K_2[2]$ can be inverted by $h_t$
for $t\ne0$: this would require $z$ in
$(h_t-1)K_2$, whereas the image in $H$
is the graph $s=\operatorname{Tr}(dt x)$
from the fixed-line calculation. Thus
$L_{h_t}\cap K_2=J_0^V\oplus H^V$,
using the image of $h_t-1$ on each summand
and the invariant quadratic lift of $z$.

\emph{A fixed point in the presence of the common double.}
In this remaining configuration $X$ has a
$G$-fixed point, for either restriction sign
at $z$. To see this, choose a $c$-fixed
origin $x_0$ in $X$ and write its $h_t$
displacements as $(bt^2,0)$ as before.
The outer affine space $X+e$ is $G$-stable
since $Y/J_0$ is fixed. Its displacements
relative to $x_0+e$ are $((b+b')t^2,0)$.
In particular cancellation of the two
displacements is allowed.

Fix a frequency $\lambda$ killing $J_0^V$.
For each $t\ne0$ prescribe $\sigma\lambda$
on $J_0$ and extend $\beta_{h_t}|_{H^V}$
to a character $\xi_t$ on $H$. Take the
same value $q$ at $e$ in all three cases:
$q^2=\beta_{h_t}(z)$ is independent of $t$
by conjugacy and the invariant lift of $z$.
These choices define a character $\chi_t$
on $K_2$ since the only additional relation
is $2e=z$. Write $\psi_t=\xi_t/\sigma_H$.
The odd sign at $\chi_t$ in translated
coordinates is $h_t$-invariant. Indeed the
difference of any two-primary index under
$h_t$ is in $J_0^V+(h_t-1)H$, where the
quadratic ratio factors cancel by the
prescription. This includes $e$: for a lift
$\rho_e$ its conjugate ratios are quadratic
by perfection since $2e$ is fixed. The
origin displacement is killed by $\lambda$.
The fixed-locus identity and pairing therefore
give for the odd mean $m_t$
\[
       m_t\equiv\lambda(y_{h_t}/x_0)\pmod4
\]
in the rationals with odd denominator.

We verify directly that $15m_t$ is independent
of $t$ modulo four. The terms from $K_2[2]$
are supported on $X$ since $H$ admits quadratic
lifts. For the others use the product of a
normalized lift at $P\in X$, $\rho_e$ and a
quadratic lift at $k\in H$. Denote the relative
pure coefficient by $C(P+e,k)$. It is constant
on simultaneous orbits in $(X+e)\times H$:
the quadratic ratio at $e$ is absorbed in
the new first index and discrepancies in
$D[2]$ disappear at the square. The trivial
row gives $\sum_P C(P+e,k)=0$ by inversion
on $K_2/J_0$. The outer contribution is
\[
 q\ell(\rho_e)\sum_{k\in H}\psi_t(k)B_k,
 \qquad B_k=15\sum_{P\in X}
          \lambda(P/x_0)C(P+e,k).
\]

For $k\in H^V$ its stabilizer $S$ contains
$V$. For every other $k$, $S$ is a conjugate
of $V$: its image modulo $z$ has such a
stabilizer, which fixes both lifts by
conjugating the image to a horizontal vector.
In both cases $[G:S]$ is odd. For a Sylow
two-subgroup $U$ of $S$ the orbit denominator
thus makes $15|U(P+e)|C(P+e,k)$ integral,
where the bars denote orbit size. Indeed
$[G:S]|S(P+e)|$ divides $15|U(P+e)|$.
Each $U$-orbit in $X+e$ is an affine subspace:
for $V$ at vertical coordinate $j$ the
horizontal increments are the image of the
additive map $u\mapsto uj+(b+b')u^2$, and
conjugation preserves affine subspaces.
Character averages on these orbits are
therefore integral, so $B_k$ is integral.
For $k\in H^V$ take $U=V$ and subtract one
from the frequency by the zero sum. Since
the frequency is constant on each orbit,
$B_k$ is then even.

The $B_k$ are constant on $V$-orbits. Outside
$H^V$ these have size four and the sum of
$\psi_t$ on each is zero or $\pm4$, since
$u\mapsto(h_u-1)k$ is additive. On $H^V$
changing the signs of the even terms changes
the sum by a multiple of four. This proves
the asserted independence in algebraic
integers after taking differences, hence in
the rationals localized at two. The three
fixed-locus signs must coincide for every
$\lambda$ killing $J_0^V$. Thus the three
fixed planes coincide by character duality,
and the affine sum over fifteen cosets gives
the required fixed point.

\emph{The common double must have negative restriction sign.}
Use the fixed origin in $X$ and suppose the
restriction sign at $z$ is positive. For each
nontrivial frequency $\lambda$ on $J_0$ use
the two characters
\[
 \chi_{\lambda,\pm}|_{J_0}=\sigma\lambda,
 \qquad \chi_{\lambda,\pm}|_H=\sigma_H,
 \qquad \chi_{\lambda,\pm}(e)=\pm q,
 \qquad q^2=\sigma_H(z).
\]
Keep the same $e,q$ for all fifteen frequencies.
For the stabilizer $V$ of $\lambda$, both
choices meet all three prescriptions. Indeed
on $H^V$ we have $(h-1)H$ together with the
line of $z$, and the positive sign is exactly
what is needed on that line. There are no
further two-primary conditions outside
$K_2[2]$. This applies also for the other
conjugates of the original Klein group:
$he-e\in J_0^h$ since $he-e\in J_0$ and
$h$ inverts that difference.

Consequently both translated odd signs are
$V$-invariant and positive on each involution
fixed locus, by the transport and fixed-locus
calculation above. Their means average to
$-1/15$: averaging over the two extensions kills the
outer coset, the remaining pure support is
on $X$, and its fifteen nonzero points have
equal weights summing to one since the fixed
singleton is absent. Each mean is at least
$-1/15$ separately. Indeed a constant sign
here is positive. Otherwise the fixed loci
force positive axes by the one-line argument,
and the star count for joint variation bounds
the negative proportion by $8/15$. That count
uses only positivity on the axes, the
conditional one-line bounds and integrality
after multiplication by sixty, all valid at
each individual evaluation. Hence both means
equal $-1/15$ and every sign has the equality
pattern. In particular the pure contribution
of the outer coset vanishes after specialization
at $\sigma_H$, without requiring a quadratic
lift of $e$.

The parity contradiction uses
just the plus sign. At each original odd
argument the sixteen characters including
$\lambda=1$ form an affine binary four-space
since the values on $H$ and $e$ are held fixed.
Thus the negative indicators sum to zero
modulo two by four-dimensional parity, and
the trivial row contributes zero. The argument
with one generator per line now applies:
a mixed Fourier index can be shared only
within one stabilizer triple, since the
center has stabilizer precisely $V$ and the
leaf is inverted by a nonidentity element
of $V$. After the common odd translation
the sum of the three mixed coefficients at
each such index is therefore zero in residue
characteristic two. Summing at one generator
per pair of lines gives instead three copies
of $1/15$, a contradiction. This proves the
asserted negative restriction sign.

\emph{Selecting extensions across the two values of the double.}
We now have negative restriction sign at $z$.
Write the restrictions of our characters on
$J_0,H$ as $\sigma\lambda,\sigma_H\xi$.
For each value of $\xi(z)$ choose one of
the two possible values at $e$, independently
for the two halves but uniformly in the other
variables. At each odd argument the resulting
sign on $\widehat J_0\times\widehat H$ still
has normalized Fourier coefficients in
$\tfrac14\mathbf Z$.

Indeed choose any vector space complement
$H'$ to the line of $z$ in $H$. Then
$K_2=J_0\oplus H'\oplus\langle e\rangle$
as groups. Take a normalized Fourier coefficient
in the binary variables $\lambda,\xi|_{H'}$,
leaving the value $q$ at $e$ free. It has
the form
\[
             A+Bq+Cq^2+\overline B q^{-1},
             \qquad q\in\{1,-1,i,-i\}.
\]
The expression is real by binary inversion.
Four times each coefficient is a Gaussian
integer, by inversion over the full two-group
and the orbit bound sixty, so $4A,4C$ are
ordinary integers. The values chosen at the
two halves consist of one real and one
imaginary root, in some order. Their sum
and difference are each in $\tfrac12\mathbf Z$,
since they are twice signed combinations of
$A$ or $C$ and the real and imaginary parts
of $B$. Dividing by two proves the assertion.
In particular the binary degree bound three
applies to the selected negative indicator.
Also switching the choice on just one half
changes the sign's Fourier coefficients on
that half by integers, since the change is
$\pm4\operatorname{Re}B$ or
$\pm4\operatorname{Im}B$. The change of
negative indicator modulo two is thus affine
linear by binary expansion, and linear in
$\lambda$ alone by the trivial row.

\emph{The four planes with the selected extensions.}
Fix $V$ and a translated odd argument fixed
by $V$. Put $D_V=\widehat J_0^V$,
$A_+=\{\xi:\xi(z)=1\}$,
$A_-=\{\xi:\xi(z)=-1\}$ and $D=A_+^V$.
On $D_V$ transport preserves the chosen value
at $e$ since the horizontal displacement
is killed by $\lambda$. The three fixed
planes in $A_-$ for the involutions therefore
give positive signs by the exact prescriptions.
On the remaining plane $P$ the sign has the
form $(-1)^{f(\lambda)}$ for a linear form
$f$ on $D_V$, independent even of the sign
at $e$. Indeed on $A_-$ with both signs
retained we have a binary affine space.
The negative indicator is divisible in
multilinear coordinates by the two factors
cutting out $P$, so the remaining degree
is at most one. The trivial row removes
every term independent of $\lambda$.

On $A_+$ the selected signs are constant on
cosets of $D$ for each $\lambda\in D_V$.
Indeed translate by a point of $P$ to compare
the two halves. At fixed $\lambda$ the
indicator has degree at most two by the
trivial row, so the difference is affine.
Both compared functions are $V$-invariant,
the translated one being $f(\lambda){\bf1}_D$.
Thus the difference is constant along
$(h-1)A_+=D$ for any nonidentity $h\in V$.

These four cosets again give four characters
of $D_V$. The sum of the indicators over
$D_V$ modulo two is affine in $\xi$ and zero
on $A_-$, hence constant on $A_+$. To evaluate
it at $\xi=1$, take the sixteen frequencies
with a common sign. Their total parity is
even. Transport by $h$ pairs the twelve
outside $D_V$, possibly switching the sign
when $\lambda(he-e)=-1$. The switch changes
the indicator by a linear form in $\lambda$
which is $h$-invariant: transport takes the
unordered pair of signs to the unordered
pair at $h\lambda$, so preserves the sum
of their indicators modulo two.

This linear
form therefore vanishes on
$(h-1)\widehat J_0=D_V$. The switch condition
is also constant on each coset of $D_V$.
Each nonzero coset consists of two pairs
with the same parity contribution, hence
contributes zero. This proves the assertion,
including independence of the chosen sign
on $D_V$ at $\xi=1$. By linearity of the
switch form in $\lambda$ alone this independence
holds on all of $A_+$ at the fixed odd argument.

Finally the four character forms on $A_+/D$
have multiplicities modulo two given by
$0,f$, cancelling when $f=0$. Indeed on a
complement of $D$ in $\widehat H$ there
are eight representatives. The fraction
giving any specified form is a Fourier
coefficient on the product of this complement
with $D_V$, hence a multiple of $1/4$ by
the selection calculation. The four negative
half representatives give three zeros and
one $f$, proving the claim.

\emph{Separation of the change of sign.}
At $\xi=1$ the two signs in fact give
identical signs on the whole odd dual.
This stronger assertion allows us to remove
the outer coset before comparing odd means.
In the original odd coordinates let
$\Delta_\lambda$ be the sum modulo two of
the two negative indicators at this $\xi$.
At each argument this is linear in $\lambda$
on all of $\widehat J_0$, by the selection
calculation. Take Fourier coefficients in a
residue field above two containing the reduced
odd roots. At each index the coefficient
is still an additive function of $\lambda$.
If nonzero it is nonzero at least eight times,
since its kernel is a proper binary subspace.
In particular occurrence in a single stabilizer
triple is impossible.

For $\lambda\ne1$ let $V$ be its stabilizer
and translate the odd coordinates as usual
for this $V$. Translation preserves Fourier
support. Each of the two signs is separately
$V$-invariant since $\xi=1$ and $he-e\in J_0^h$
for $1\ne h\in V$. Their difference of
indicators vanishes on the fixed dual by
the preceding character calculation.
Its Fourier support lies
in $O^V$, as follows.

At a mixed index of the difference at least
one sign uses both endpoint lines in its
mixed support. Each line stabilizer meets
$V$ nontrivially. Indeed in a star the center
is stable and the kernel of its action on
levels stabilizes each leaf. For a rectangle
both lines on each side are stable by the
pure five-primary direction and the ternary
direction at zero, as in the triple separation
argument. Unless both endpoints are fixed
pointwise by $V$, some stable line has
nontrivial action (if the star center is
fixed pointwise all leaves are stable).
That line has stabilizer exactly $V$, since
no larger subgroup containing $V$ acts
nontrivially on a line of order three or five.
It cannot meet a second Klein group
nontrivially, contradicting the multiplicity
just proved. Hence every mixed index of
the difference is fixed by $V$.

For a pure index not fixed by $V$, set the
other primary argument to zero. Its coefficient
is unchanged since the mixed coefficients
above it vanish. One of the two restricted
signs must therefore use its line, which
is stable by invariance and the conditional
one-line property. Its stabilizer is again
exactly $V$. At any other triple the index
is thus also nonfixed, so the same restriction
argument rules out occurrence there. This
proves the support assertion. Averaging an
odd argument over $V$ preserves its evaluations
on $O^V$, so Fourier inversion identifies
the difference with its value at a fixed
argument, namely zero. This proves equality
of the signs.

\emph{Conclusion for disjoint nonzero doubles.}
Write $S_\lambda$ for this common sign.
Averaging over the two extensions kills the entire outer
coset even with the odd argument retained.
On $K_2[2]=J_0\oplus H$ the evaluation on
$H$ cancels each quadratic lift factor.
Thus the array for $S_\lambda$ is obtained
by retaining this stable subgroup and summing
over $H$. It has the original transport law
on $X$ and the odd indices. In particular
the orbit denominators hold: for a projected
orbit of length $m$, a stabilizer orbit of
length $n$ in its fiber belongs to an original
orbit of length $mn$.

The stabilizer permutes
the fiber with a common phase since discrepancies
on $H$ lie in $D[2]$. If the projected sum
is nonzero every such phase is one. Thus
the $n$ coefficients coincide and $m$ times
their sum is integral. Summing over the fiber
orbits proves the assertion.
The pure row on $X$ is unchanged, since all
other retained two-primary terms admit
quadratic lifts relative to $X$. Thus the
trivial sign is one and all fifteen other
means are $-1/15$.

The remaining dependencies of the
fixed-index contradiction are as follows. Four-dimensional
parity holds by choosing a single sign.
Each stabilizer triple has product one on
its fixed dual by the four-character result.
On the whole odd dual the same follows by
the triple separation argument: the five
triple sums of indicators add to zero, so
any surviving Fourier index occurs in at
least two triples. The mixed and pure index
arguments just given apply to those sums,
forcing support on the respective fixed
groups. The product identity and the means
give simultaneous positivity on proportion
$1/5$ for each triple.

Consequently the single five-primary line
argument with its order-independent replacement
in the splitting criterion applies. Indeed
the signs now transport as a family with
no sign choice. Variation at a normalizer-fixed
five-primary argument forces the three distinct
positive ternary levels. Rectangles are
excluded by simultaneous reversal. Three
distinct row lines would give fifteen distinct
conjugate lines with one simultaneous positive
level per row, contradicting the coefficient
at a generator by the sum of fifth roots
divided by sixty. A common line instead gives
the five-hyperplane contradiction at the
fixed quadratic index. Thus there is positivity
at every normalizer-fixed five-primary argument,
and the final fifteen-row calculation excludes
this alternative too. These calculations use
only the projected orbit denominators, the
individual direction bounds, the means and
the triple identities verified above.

This excludes the last case with
$0\ne2K_2$ disjoint from $J_0$ at order
$1024$. A failure of the averaged induction
condition in quadratic rank four at a square at
this order therefore requires either an
elementary group with nonsplit inclusion
of $J_0$, or $J_0\subseteq2K_2$.

\emph{Two fixed directions in the elementary case.}
Suppose now that $K_2$ is elementary of order
$1024$ and $Q=K_2/J_0$ has no trivial
one-dimensional quotient. Under failure
$J_0$ is transitive by the preceding splitting
results. All indices of $K_2$ admit quadratic
lifts: the square-of-lift map factors through
$Q$ with trivial action on its binary target.
Thus the parity argument before splitting
applies. For each frequency killing $J_0^V$
the three prescribed odd means agree since
pure support lies on $X$, and pairing modulo
four gives a fixed origin in $X$.

We claim that $T=Q^G$ is a plane. For a
subgroup of order five the fixed space on
$Q$ has dimension two by the fifth cyclotomic
factor and faithfulness. Its normalizer fixes
a nonzero vector there since the residual
involution acts on a binary plane. Mapping
the six basis vectors of the permutation
module on the conjugate subgroups to the
corresponding translates gives a fixed vector
in $Q$ unless the image has dimension at
least four, by simplicity and the order-five
criterion. Dimensions four and five leave a
nonzero trivial quotient by the small order
of the linear groups in dimensions one and
two. Dimension six is impossible by the
augmentation map. Quotient by the resulting
fixed line.

This quotient still has no trivial
quotient, so the five-dimensional fixed-line
argument supplies a second fixed line modulo
the first. Its preimage is fixed pointwise
since $G$ has no nontrivial action on a binary
plane. This proves the claim. The remaining
four-dimensional quotient is faithful and
irreducible, and is transitive since a regular
restriction to $V$ would split it off.

Use the simultaneous natural coordinates on
$J_0$ and $Q/T$ as in the incompatibility
calculation at order $512$. Choose all
sections equivariantly for the order-three
element $c$ by odd summation. It scales
$(u,v,x,y)$ by $(\omega,\omega^2,\omega,\omega^2)$,
fixes $T$ and sends $t$ to $\omega^2t$.
Applying the
trace calculation to both coordinates of $T$,
the two differences on $T$ in the action on
$Q$ are $\operatorname{Tr}(d_i t^2y)$,
$i=1,2$, since the terms linear in $t$ multiplying
$y$ vanish by this scaling.
The $d_i$ are independent over $\mathbf F_2$:
otherwise a nonzero functional on $T$ would
extend invariantly over $V$, hence over $G$
by odd-index summation. Identify $T$ with
$\mathbf F_4$ by the inverse of the map
$w\mapsto(\operatorname{Tr}(d_i w))_i$.
For the chosen lifts of $T$ the horizontal
differences are additive in $t$ and scale
by $\omega$, so only the $t^2$ term occurs. Thus with binary
linear maps in the indicated variables,
\[
 N_t(u,v,z,x,y)=
 (tv+t^2 B(z)+P_t(x)+R_t(y),\,
     C_t(x)+S_t(y),\, t^2y,ty,0).
\]
Here $B\ne0$: otherwise the section on $T$
would be $V$-equivariant and could be summed
to a $G$-section. Dividing out its image
would leave an extension of the two faithful
four-dimensional modules, which splits.
Pulling back that complement would contradict
nonsplitting of $J_0$.

As before $N_t^2=0$ on the $x$-axis gives
$C_t=0$, and $N_tN_s$ has only first
coordinate, so $P_t,S_t$ are additive in $t$.
Now all of $S_t(y)$ can be removed. Indeed
a binary bilinear map of $t,y$ is a linear
combination over $\mathbf F_4$ of
$ty,t^2y,ty^2,t^2y^2$, by expanding twice
in the binary linear basis of field maps.
Under simultaneous scaling of $t,y$ by
$\omega^2$ only $t^2y^2$ has the required
weight $\omega^2$ of $v$. Write
$S_t(y)=s t^2y^2$. Replacing $v$ by
$v+s x^2$ kills this term and changes
$P_t(x)$ by $st x^2$, preserving additivity
and leaving $B$ unchanged. In these
coordinates the square identity becomes
\[
                 P_t(ty)=t^2 B(t^2y).
\]
Writing $B(z)=b_0 z+kz^2$ gives
$P_t(x)=b_0t^3 x+kt x^2$. Additivity
forces $b_0=0$, leaving $k\ne0$. In
particular the earlier one-dimensional
contradiction does not follow here.

For $t\ne0$ we have proved
\[
 \begin{split}
 K_2^{h_t}&=\{(u,k(tz^2+x^2),z,x,0)\},\\
 N_tK_2&=\{(u,0,tx,x,0)\}.
 \end{split}
\]
Indeed $y=0$ is necessary for a fixed point,
and the free coordinate $v$ supplies the entire
horizontal image. Every fixed index has a
quadratic lift, and inversion of that
quadratic lift requires it to be fixed. For a fixed
index the ratio of its transported quadratic
lift to itself lies in $D[2]$ and is independent
of the lift since $D$ is fixed. The resulting
homomorphism kills $N_tK_2$ by conjugate
ratios. Allowing a change of lift
by $\delta\in D$ multiplies the product
with its conjugate by $\delta^2$. Thus
$L_{h_t}\cap K_2$ is the kernel of this
ratio modulo $D^2$ on the fixed space,
a condition on the plane with coordinate $z+tx$
on $K_2^{h_t}/N_tK_2$.

\emph{Parity on the fixed characters of an involution.}
Use the fixed origin in $X$, divide the
two-primary character by evaluation on
quadratic lifts, and use the common translated
odd coordinates for $V$. The resulting
transport under $V$ is linear on both
arguments. Write $(A,l,Z,P,r)$ for a binary
character with exponent
$\operatorname{Tr}(Au+lv+Zz+Px+ry)$.
For $t\ne0$ it is $h_t$-fixed precisely when
$A=0$ and $P=tZ$, by the image formula above.
On $K_2^{h_t}$ its exponent then reduces to
\[
        \operatorname{Tr}(m w),\qquad
        w=z+tx,\qquad m=Z+(lkt)^2 .
\]
Indeed $v=ktw^2$ there. The variables $(l,r)$
at $m=0$ parametrize the image of $h_t-1$
on the dual, since this image is the
annihilator of $K_2^{h_t}$.

Let $E$ be the image of $L_{h_t}\cap K_2$
in the $w$-plane. On this subgroup divide
$\beta_{h_t}$ by evaluation on quadratic
lifts. The result factors through $E$ since
it is trivial on $N_tK_2$. Write the induced
character as $(-1)^{\operatorname{Tr}(m_*w)}$
for some $m_*$, using the nondegenerate
trace pairing. Both $E$ and this character
are independent of $t\ne0$: conjugation by
$c$ preserves $w$ since $(t,x)$ changes to
$(\omega^2t,\omega x)$, and transports the
restriction sign. More explicitly the quotient
character on an eligible index is the
restriction sign of an inverted lift divided
by the evaluation of its ratio to a quadratic
lift, a ratio in the fixed group $D$. Thus
the exact prescription is
\[
                  m\in m_*+E^\perp .
\]

Fix an odd argument $\eta$ fixed by $h_t$.
On the fixed binary characters the negative
indicator has the form
\[
                 F_t(m)(l),
       \qquad F_t:\mathbf F_4\longrightarrow
                        (\mathbf F_4)^*
                     \quad\text{affine over }\mathbf F_2,
\]
where the star denotes the binary linear dual.
In particular it is independent of $r$ and
$F_t$ vanishes throughout $m_*+E^\perp$.
We give a direct parity proof. Write $N$ for
$h_t-1$ on the dual. In any translate by a
fixed character of a plane spanned by
independent $a_1,a_2\in\operatorname{im}N$,
adjoin two directions $b_i$ with $Nb_i=a_i$.
The resulting affine four-space is stable
and its fixed part is exactly the original
plane. The negative count is even there
by four-dimensional parity and pairing off
the other points. Thus for each $m$ the
indicator is affine in $(l,r)$, since all
second differences vanish. The trivial row
removes the constant and the dependence on
$r$.

For any nonzero $l$ take the image vector
$a$ with coordinates $(l,0,0)$ in the order
$(l,r,m)$, a preimage $b$ under $N$, and
the two directions varying $m$ alone. This
again gives a stable four-space. Its fixed
part is the span of $a$ and the two $m$
directions. Pairing leaves an even count
there, so by the trivial row
$\sum_m F_t(m)(l)=0$ in $\mathbf F_2$.
On a binary plane this is precisely the
affine condition. Vanishing on the prescribed
coset follows from
\eqref{eq:quinttetinvolutionsigns}.

\emph{The common fixed locus and the full-plane exception.}
Suppose now that $\eta$ is $V$-fixed.
The characters fixed by $V$ have $A=Z=P=0$,
with $l,r$ free. On these characters the
three values
\[
                    F_t((lkt)^2)(l)
                  \qquad(t\ne0)
\]
coincide. If $E$ is proper or $m_*$ can be
chosen nonzero, they vanish. Indeed for
$l\ne0$ the three arguments run through
all nonzero elements, and one belongs to
the prescribed coset. The trivial row covers
$l=0$.

In the remaining case $E=\mathbf F_4$ and
$m_*=0$, each $F_t$ is linear, though it
may depend on $t$. The
common negative indicator on $l$ is then a
binary polynomial of degree at most two
with zero constant term, by substituting
$m=(lkt)^2$ into any one bilinear form.
The separate affine conditions do allow a
nonzero common value. For example
$F_t(m)(l)=\operatorname{Tr}(\alpha ltm)$
with $\operatorname{Tr}(\alpha k^2)=1$
gives one for every $l\ne0$ at the common
characters, since $l^3=t^3=1$. This example
concerns the fixed-space conditions only. Realizing
the signs on the full dual requires further
conditions.
 
\emph{Averaging over the quotient removes the full-plane exception.}
In fact at every $V$-fixed translated odd
argument all signs above $D_V$ are positive,
including those at extensions that are not
$V$-fixed. The following argument uses the
quarter-integrality of the full Fourier
coefficients in addition to parity.

Fix this odd argument and denote the sign
in the preceding binary coordinates by
$S(A,l,Z,P,r)$. Put
\[
       M(A,l)=4^{-3}\sum_{Z,P,r} S(A,l,Z,P,r).
\]
The function $M$ is $V$-invariant on
$\widehat J_0$, because transport permutes the
extensions of each restriction. In particular
for $A\ne0$ it is independent of $l$, since
$l$ changes by $At$ under $h_t$. For $v\ne0$
the normalized coefficient
\[
       c_v=\tfrac14\sum_l M(0,l)
                              (-1)^{\operatorname{Tr}(lv)}
\]
is therefore four times the full normalized
Fourier coefficient at $(0,v,0,0,0)$: all
terms with $A\ne0$ cancel by orthogonality.
Thus $c_v$ is an integer. The constant
coefficient is integral too, since
$\sum_v c_v=M(0,0)=1$ by the trivial row.
Parseval gives
\[
       \sum_v c_v^2=\tfrac14\sum_l M(0,l)^2\le1 .
\]
Exactly one coefficient is one and the rest
vanish. Consequently $M(0,l)$ is a sign
for every $l$, and every sign in its average
equals it.

For any $t\ne0$ and any $l$, choose
$Z=m_*+(lkt)^2$ and $P=tZ$. This gives a
prescribed extension, hence a positive sign
by the fixed origin and the fixed-locus
identity. It follows that $M(0,l)=1$
for every $l$. In particular the nonzero
example from the separate affine conditions cannot
extend to the actual signs.

This last averaging argument has a useful
independence from the module calculation.
Whenever $K_2$ is elementary, $J_0$ is
transitive, the origin is fixed and all
two-primary indices admit quadratic lifts,
one may use any binary section of the
restriction map on characters. The averaged
function on $\widehat J_0$ is still invariant
at a $V$-fixed translated odd argument, and
its normalized Fourier coefficients are
those of the full sign at indices of $J_0$.
Each $\lambda\in D_V$ has a prescribed
extension since $L_h\cap J_0=J_0^h$ and
$\beta_h$ there is evaluation on quadratic
lifts. Thus the same positivity on the
entire inverse image of $D_V$ holds without
choosing coordinates on the quotient.

\emph{A single involution and the two balanced fibers.}
Return to the six-dimensional quotient above
and fix a translated odd argument fixed by
$h_t$, $t\ne0$. Use $M,c_v$ as in the preceding
averaging calculation. For $v\ne0$ only
$A=0$ and $A=(tv)^{-1}$ can contribute to
the full coefficient at $(u,v,0,0,0)$:
translation of $l$ by $At$ forces
$\operatorname{Tr}(Atv)=0$. Choosing $u$
to give opposite signs on the second term
and adding the two coefficients gives $c_v/2$.
Thus $2c_v$ is integral, also for $v=0$
by the trivial row. Fourier inversion now
shows that each $M(0,l)$ differs from $1$
by an integer. Since a prescribed positive
extension exists, only zero and one occur.
Their sum is even since it equals $4c_0$.
Hence either all extensions over $D_V$ are
positive, or exactly two of the three
nontrivial frequencies have balanced fibers,
meaning equal numbers of each sign.

In the latter case take an $h_t$-stable
complement to $J_0$ in $K_2$. Use
the retraction
\[
 (u,v,z,x,y)\longmapsto
       (u,v+k(tz^2+x^2)+t^{-1}R_t(y)).
\]
The second coordinate is unchanged by $h_t$
since $t(t^2y)^2+(ty)^2=0$, and its multiple
by $t$ is exactly the increment of $u$.
Write $F,G$ for the two balanced signs in
the resulting variable $\theta\in\widehat Q$.
They agree at every $h_t$-fixed $\theta$:
in these coordinates the $m$ parameter on
fixed characters depends only on $\theta$,
since the retraction kills the representatives
$(0,ktw^2,w,0,0)$ of the fixed quotient plane.
The linear form $F_t(m)$ vanishes at the
third nonzero frequency and therefore takes
equal values on the other two.

In fact $F=G$ everywhere in these adapted
coordinates. The common sign is a signed nontrivial
character.

To prove this, restrict the full sign to
$A=0$. At any nonzero $q\in Q$ its coefficients
over this index are
$(\pm\widehat F(q)\pm\widehat G(q))/4$,
with all four choices of signs since the
two frequencies are independent. They belong
to $\tfrac14\mathbf Z$. Hence the two transforms
are half-integral with the same fractional
parts. Parseval and balance give either two
signed nontrivial characters or a common support
of size four with all nonzero coefficients
of magnitude $1/2$.

For the remaining claims put $m_{u,v,q}$
equal to four times the full normalized
Fourier coefficient in the adapted coordinates.
These numbers are integers. At any fixed
$q$ and $v\ne0$ the summands in
$\sum_u m_{u,v,q}$ pair equally under
$u\mapsto u+tv$. This sum, four times the
restricted coefficient, must therefore be
even. If the two character indices were
distinct, each would be fixed by invariance
and each would give four sums of magnitude
one, impossible. At a common index the signs
agree by evaluation at the trivial $\theta$.

In the four-index case each index gives two
sums of magnitude one at distinct $v$, so
none is fixed. The four indices therefore
form two pairs. For each sign the coefficients
are constant within a pair by invariance.
At the trivial $\theta$ their sum would
then belong to $\{-2,0,2\}$, impossible
for a sign. Thus this second possibility
is excluded as well.

Write $F(\theta)=G(\theta)=\epsilon\theta(q)$.
The index $q$ belongs to the image of
$L_{h_t}\cap K_2$ in $Q$. Indeed changing a
prescribed extension by any character
annihilating this image preserves positivity,
so that character kills $q$. Thus
$q=(z,x,0)$ with $z+tx\in E$.
The chosen retraction identifies its lift
in the complement with
$(0,kt(z+tx)^2,z,x,0)$, which is eligible.
Evaluating at a prescribed extension gives
$\epsilon=(-1)^{\operatorname{Tr}(m_*(z+tx))}$.

\emph{One restricted direction for each involution.}
Fix $p=3$ or $5$ and fix the other odd
arguments at $V$-fixed values in translated
coordinates. Vary the $p$-argument on
$B=\widehat O_p^{h_t}$. For each nonzero
$l$ all variation among the $64$ extensions
of $(0,l)$ uses at most one direction on $B$.
In fact this direction, when present, is
common to all varying $l$.

Indeed each negative indicator is zero at
the origin by common positivity. It is zero
or depends on a single nonzero linear form
on $B$ by the conditional one-line bound.
Choose one form per direction and let $n_L(s)$
count negatives among the characters using direction
$L$ at level $s$, so $n_L(0)=0$. At every
argument the sum of these counts is zero or
$32$ by the balanced-fiber calculation.
Sum modulo $32$ over a fiber of $L$, and
subtract the corresponding sum at level zero.
All other directions contribute equally by
independence. The fiber size is odd, so
$n_L(s)$ is divisible by $32$. A nonzero
count must therefore be $32$, and two
different active directions would realize
two such counts simultaneously.

To compare the three $l$, the indicators
of the events that their counts are $32$
sum to zero modulo two since exactly two
fibers are balanced whenever any is.
Summing over fibers of any direction as
above, now modulo two, excludes a direction
used just once. This proves the claim.
The common form vanishes on the $V$-fixed
subspace since otherwise every level would
occur there. Hence each other involution
acts by negation on its levels, by the
decomposition of $B$ into the two eigenspaces
of that involution.

\emph{Comparing conjugate levels.}
Suppose in addition that the other arguments
are fixed by the normalizer of $V$. Start
with a level giving a balanced pair at $h_t$
and transport it by $c$ and $c^2$. Write
$q_t=(z,x,0)$ for its character index above
and $w=z+tx$. The three transported indices
are
\[
            q_s=(z,tx/s,0),\qquad
                    s\in\mathbf F_4^*,
\]
since $c$ scales $x$ by $\omega$ and $t$
by $\omega^2$. This transport is intrinsic:
$q_t$ is recovered as the character of the
group of changes of extension, independently
of the retraction. We claim
\[
                      x=0\quad\text{or}\quad w=0 .
\]

Indeed assume $w\ne0$ and take $s\ne t$.
Choose an $l$ in both balanced pairs. On
the plane of extensions fixed by $h_t$
(with $r$ free), $P=tZ$. Negativity at the
first level is one affine equation in $Z$
with nonzero linear coefficient $w$ in
the trace pairing. At the second level the
coefficient is $z+(t/s)tx$, by evaluation
on $q_s$. The change from the adapted
retraction only changes the constant for
fixed $l$. These equations cannot hold
simultaneously. Otherwise the same full
$p$-sign would vary on both fixed subspaces.

It is $h_t$-invariant, so its unique full
line is stable under $h_t$ and fixed pointwise
since it is visible there. Visibility also
at $h_s$ would force a nonzero projection
onto the common fixed subspace: averaging
the line generator by $(1+h_s)/2$ preserves
$h_t$-invariance. This contradicts common
positivity. Thus the second coefficient
is zero or $w$, since independent equations
have a simultaneous solution. If $x\ne0$
it cannot equal $w$, so $z=(t/s)tx$ for
both choices of $s$, impossible.

In the case $x=0$ the two equations have
the same nonzero linear part and opposite
constants. They remain complementary on
all extensions since neither involves $P,r$.
In the case $w=0$, $q_t$ lies in the image
of $h_t-1$ on $Q$ and the sign factor is
positive. In the original coordinates the
three potential negative conditions, each
on its own balanced pair, are then
\[
               \operatorname{Tr}(z(Z+P/s))=1 .
\]
Indeed the correction $ks(z+tx)^2$
on the lifted index vanishes. This distinguishes
the two possibilities without assuming that
an extension fixed by one involution is fixed
by the others.

\emph{Three ternary lines at a normalizer-fixed argument.}
Take $p=3$ in the preceding comparison, still
with the other coordinates fixed by the
normalizer. On the $256$ extensions of $D_V$
there is either no ternary variation, or
exactly three full ternary lines occur, each
used by $64$ extensions. In the latter case
each of the $192$ extensions with $l\ne0$
uses one line and is negative precisely at
its two nonidentity levels.

To prove this, first note that the two
nonzero levels of the restricted direction
at $h_t$ have identical sets of negative
extensions. Indeed another involution in $V$
negates the levels and acts on $(0,l,Z,P,r)$
by changing only $r$. The negative set is
independent of $r$ by the balanced-character
formula since $q_t=(z,x,0)$ and the change
of retraction affects only the term in $l$.
Thus the set of extensions varying on the
$h_t$-fixed locus is precisely the set at
one nonzero level. It has size $64$ whenever
nonempty.

Every varying full line is visible on at
least one such locus. Its generator is a
sum of simultaneous eigenvectors for $V$
over $\mathbf F_3$, and every character of
$V$ has a nonidentity element in its kernel.
Thus some involution average of the generator
is nonzero. A nonzero component fixed by
all of $V$ is impossible by common positivity.

For a given varying full line, choose two
levels with distinct values for one such character.
On the $256$ extensions form half the
difference of the signs averaged separately
over the two level sets in the full ternary
dual. This function $H$ takes values $0,\pm1$
and is supported on characters using the line, by
independence of distinct directions. Its
normalized Fourier coefficients lie in
$\tfrac18\mathbf Z$ by the quarter bound,
odd averaging and binary inversion. Hence
\[
 1\le\sum_j|\widehat H(j)|
   \le8\sum_j|\widehat H(j)|^2
   =8|\operatorname{supp}H|/256.
\]
At least $32$ extensions must use that line.

Suppose now that $w=0$ in the conjugate
level comparison. For distinct $s,t$ the
balanced pairs share exactly one $l$ since
$c$ cycles the three nonzero frequencies.
On that fiber the equations
$\operatorname{Tr}(z(Z+P/s))=1$ and
$\operatorname{Tr}(z(Z+P/t))=1$
are independent since $z\ne0$.
Exactly $16$ extensions vary on both loci.
Pick any one of them. Its full line is
visible on both, so every character using that
line belongs to the same intersection,
contrary to the lower bound $32$.

Thus $x=0$ and $z\ne0$. The three sets of
$64$ extensions are pairwise disjoint by
complementarity on their shared frequencies.
They exhaust all nontrivial restrictions.
Each full line is therefore visible at just
one involution. Its generator belongs entirely
to the simultaneous eigenspace with kernel
that involution and the identity, since the
other components would be visible elsewhere.
On this eigenspace restriction to the fixed
dual is injective by averaging. The uniqueness
of the restricted direction now proves
uniqueness of the full line for each involution,
and the two-level assertion follows.

In particular, for a given nonzero $l$ the
two lines assigned to its two balanced pairs
each occur on half its extensions, separated
by the value of $\operatorname{Tr}(zZ)\in\mathbf F_2$.
If $I_s,I_t$ indicate nonidentity evaluation
on these two lines, then at the varying
ternary argument the mean over extensions is
\[
                       M(0,l)=1-I_s-I_t .
\]
This describes a remaining possibility at
one choice of the other primary arguments.
It does not assert simultaneous realizability
at their other values.

\emph{How often the three ternary lines can occur.}
Suppose that the three-line alternative occurs.
Use the given normalizer-fixed five-primary
argument as zero. Each of the three lines
$L$ has stabilizer precisely $V$, since $V$
acts nontrivially and no larger subgroup
containing it has a quotient of order two.
Thus there are fifteen conjugates. At a
fixed five-primary argument each active
ternary line needs at least $1024/8=128$
such characters by the same half-difference proof on
the full binary dual. Only $960$ such characters are
available by the trivial row, so at most
seven lines are active. Transport permutes
the full binary dual and acts by affine
bijections on the five-primary arguments.
Consequently the proportion of arguments at
which $L$ occurs anywhere is at most $7/15$.
In particular the specified argument cannot
be fixed by all of $G$, for otherwise all
fifteen lines would occur there.

Choose a $V$-fixed binary character using $L$ by
taking $Z=P=r=0$ and a suitable $l$. Such
a choice exists for each line since these
three frequencies are cycled by $c$ and
each uses exactly one line. Its sign has
mean $-1/15$ by the unchanged pure row and
is $V$-invariant. At five-primary zero its
ternary levels have signs $+,-,-$ in order
starting at zero. The following are necessary
conditions for this individual user.

\begin{itemize}
\item If $L$ is the only ternary line, it
is used on exactly one five-primary hyperplane
through zero. On its complement all three
ternary levels agree.

Indeed denote the three five-primary signs
by $f_0,f_+,f_-$. Write their positive
proportions as $a/5,b/5,b/5$, allowing
constant rows. The last two proportions
agree by inversion on $L$, and $a+2b=7$.
The possibilities are $(5,1),(3,2),(1,3)$.
The first gives disagreement of proportion
$4/5$ with $f_0$. In the other two cases
independent directions for $f_0,f_+$ give
disagreement $(5a+5b-2ab)/25$, respectively
$13/25$ and $14/25$, both too large.
The same applies to $f_-$. On the common
direction in case $(1,3)$ the positive sets
are disjoint since only $f_0$ is positive
at zero, giving disagreement $4/5$. In
case $(3,2)$ each disagreement count with
$f_0$ is odd and at most two, hence one.
It occurs at zero, as claimed.

\item If there is a single five-primary center
and more than one ternary line, $L$ occurs
on one or two of its five levels. If $V$
acts nontrivially on the center it occurs
only at zero. Indeed the center is stable
by uniqueness, and inversion pairs all other
levels while preserving $L$. If the center
is fixed pointwise, each of the five ternary
slices is positive at ternary zero by common
positivity. A varying slice must use a line
with nontrivial $V$-action by the same
positivity, hence has just one positive level.
Since the five positive counts sum to seven,
one slice is constant positive and four vary.

\item In a rectangle $L$ occurs on exactly
$11/25$ of the arguments. In the rectangle
formula the sign $P$ has mean $-1/5$.
Agreement and disagreement of $P,Q$ have
proportions $(1\pm\operatorname{mean}(P)
\operatorname{mean}(Q))/2$. Since the
absolute mean of $Q$ is $1/5$ or $3/5$,
the only possible proportion at most $7/15$
is $11/25$. In particular $P(0)=-1$ since
the selected ternary branch has mean $-1/3$.
The value $Q(0)$ is its minority value:
the less frequent branch selects agreement
when $Q$ has positive mean and disagreement
when it has negative mean.
\end{itemize}
The direction restriction exhausts the cases,
since a purely ternary sign cannot have mean
$-1/15$. In particular in each case the set
of use contains a five-primary hyperplane
through zero, except possibly in the rectangle
case where the two independent coordinates
enter the branch condition.

\emph{Excluding the rectangle by counting both branches.}
In fact no binary character using any of the fifteen
conjugate lines can be a rectangle. Every
such character has nontrivial restriction and
therefore mean $-1/15$, so the same branch
proportions apply even without $V$-invariance.
The branch using that line has proportion
$11/25$ by the upper bound $7/15$. Its other
ternary line is active on proportion at least
$14/25>7/15$, so lies outside the orbit of
fifteen. By transport each line in the orbit
has activity at least $11/25$. Counting just
these lines and the single additional line
gives an expected number of active ternary
lines at least
\[
              15\cdot\frac{11}{25}+\frac{14}{25}
                 =\frac{179}{25}>7 .
\]
This contradicts the pointwise bound and
uses no independence of the activity sets.
In particular each of the three original
lines is active throughout some five-primary
hyperplane through the specified argument.

\emph{Counting the five-primary hyperplanes excludes three lines.}
Let $\mathcal L$ be the orbit of fifteen
ternary lines. For $L\in\mathcal L$ let
$U_L$ be the set of five-primary arguments
at which some binary character uses $L$.
Write $\mathcal H_L$ for the set of all
affine hyperplanes contained in $U_L$.
It is nonempty by the preceding calculation
and transport. It has at most two members:
three distinct hyperplanes have union of
proportion at least $3/5-3/25=12/25$ by
pairwise intersection bounds, exceeding
$7/15$.

The stabilizer $V$ of the original $L$
preserves a member of $\mathcal H_L$.
Indeed use the $V$-fixed binary character.
In the single ternary direction case its
set of use is one hyperplane. In the case
of a five-primary center the level through
the chosen origin is stable since both the
center and the origin are stable. Hence
$V$ preserves every member, as there are
at most two. It follows that all hyperplanes
in all the $\mathcal H_L$ together form at
most two $G$-orbits.

Each such orbit has at most one hyperplane
of any given direction. To see this, let
$N$ be the five-primary line defining a
member $H$ and let $S$ be the stabilizer
of $N$. After conjugation $V\subseteq S$
and $V$ preserves $H$. If $S=V$ the claim
follows. Otherwise $S=A_4$ or $A_5$, so
its action on the five levels is trivial:
the linear part maps to $\mathbf F_5^\times$
and the remaining translation part maps to
$\mathbf F_5$, both trivially by the
abelianizations. Thus $S$ preserves $H$
in every case. This proves that at most
two parallel levels of any direction occur
in the entire collection. It also proves
that the translates of any one chosen
$H\in\mathcal H_L$ meet pairwise, since
parallel translates coincide.

Count a binary character once for each
$L\in\mathcal L$ it uses somewhere.
A character using two or more such lines
has just one five-primary direction by
the direction restriction and the rectangle
exclusion. Its sets of use of different
lines are therefore disjoint unions of
levels of this same direction. Each level
belongs to the corresponding $\mathcal H_L$,
so this character is counted at most twice.
The trivial row contributes nothing. On
the other hand every line has at least
$128$ such characters at any argument of $U_L$.
The bounds on total incidences coincide:
\[
                    15\cdot128=2\cdot960.
\]
Hence every nontrivial restriction uses
two lines, and every line has exactly $128$
such characters in total. At any argument of $U_L$
all these characters must therefore use $L$.

Choose one hyperplane for the original line
and transport it to each conjugate. These
chosen hyperplanes meet pairwise by the
orbit calculation. A character counted twice
would have to use both its lines at any
argument in the intersection of the two
chosen hyperplanes. This contradicts the
conditional one-line property.

We conclude that at every normalizer-fixed
five-primary argument all signs over $D_V$
are positive throughout the ternary dual.
Indeed the three-line alternative has just
been excluded, and in the constant case
positivity holds at the translated ternary
origin by common positivity. The conclusion
allows arbitrary binary extensions, including
those moved by $V$.

\emph{Two mutually exclusive configurations for fixed binary characters.}
Take a $V$-fixed binary character over a
nonzero $l$, thus $A=Z=P=0$, and allow
arbitrary $r$. Choose a normalizer-fixed
five-primary origin by affine averaging.
The sign is positive there for every ternary
argument and has negative proportion $8/15$.
It cannot be a rectangle since the ternary
slice of a rectangle always varies. If it
has only one five-primary line, that line
is $V$-stable by uniqueness. Its stabilizer
cannot contain the normalizer: in that case
the normalizer acts trivially on its levels,
and every level occurs at a normalizer-fixed
argument by averaging. So the line has
fifteen conjugates and can be active on at
most $7/15$ of the ternary arguments by the
seven-line bound with the primes interchanged.
Yet a constant row is positive and a varying
row is negative on at most four fifths,
requiring activity at least $2/3$.
A sign without a five-primary direction
would be identically positive.

Thus each sign has one ternary center and
at least two five-primary leaves. At each
of its three center levels let the count be
the number of negative five-primary levels,
zero for a constant row. These counts sum
to eight and each is at most four. We show
that all the fixed binary characters under
consideration have the same one of the
following two types.

\emph{Stable leaves.}
Suppose one leaf is $V$-stable. As above its
stabilizer is $V$ and its activity contains a
whole ternary hyperplane. The common hyperplane
argument applies with the unchanged bound
$7/15$: two distinct ternary hyperplanes
have union of proportion at least $5/9$,
and a disagreement on independent coordinates
of proportion $4/9$ also gives at least
$5/9$ in union with the given hyperplane.
Thus all characters using that leaf use it on exactly
this hyperplane. Its fifteen translates cannot
have distinct directions, since then they
would intersect pairwise, requiring disjoint
sets of characters of size at least $128$ each among
$960$ characters. As in the earlier orbit
calculation the center stabilizer is therefore
$A_4$, acting transitively on the three levels:
a trivial action of the direction stabilizer
would make parallel translates coincide,
so all fifteen would still meet pairwise.
In particular $V$ fixes every level.

All leaves of this sign are consequently
$V$-stable and distinct across occupied
levels. All belong to the same orbit since
each such orbit contributes five active
lines on average. Each leaf is inverted by
some member of $V$, since otherwise all of
its levels and all center levels could be
realized on the two $V$-fixed duals, contrary
to common positivity. The three possible
leaves are cycled by the normalizer and their
kernels on $V$ are the three distinct subgroups
of order two. Inversion makes the row counts
even, hence they are $4,4,0$ or $4,2,2$ up
to order. If $h_t$ prescribes positivity for
this binary character, it must invert every
occupied leaf, since the entire center is
fixed. Thus there can be at most one such
involution, and if there is one the counts
are $4,4,0$.

\emph{Exchanged leaves.}
If no leaf is $V$-stable, the center action
is nontrivial. Its zero row is constant
positive, and its two other rows use distinct
lines exchanged by $V$, each with count four.
The involution in the kernel of the center
action preserves each leaf. Its stabilizer
thus has even order but cannot be a Klein
group, since the unique such group containing
that involution is $V$. The orbit has size
at most $21$ by the one-third activity bound.
The subgroup possibilities are therefore
orders six, ten or twelve, or the full group.
Order twelve is impossible since an $A_4$
containing that involution contains $V$, and
the full group is excluded for the same reason.

Finally these two types cannot coexist.
A stable leaf orbit already contributes five
active lines on average. The exchanged orbit
must then have size six and each of its
lines must be active on a proportion exactly $1/3$ of
the arguments. Hence its entire activity is
the ternary hyperplane of the corresponding row.
The stabilizer of order ten preserves that
direction. So does $V$, since it preserves
the center. Together they generate $G$:
a subgroup containing both has order divisible
by twenty, and index three is impossible
by simplicity. But $G$ acts trivially on
any stable ternary line, contrary to inversion
on this center.

In particular the stable case requires either
$E=\mathbf F_4$ or a line $E$ with trivial
prescribed character. Indeed the prescribing
involutions at $A=Z=P=0$ are counted by
the nonzero elements of $m_*+E^\perp$,
since $t\mapsto(lkt)^2$ permutes the three
nonzero values. This count cannot exceed one
in the stable case.

\emph{Exclusion of exchanged leaves by reversing the count.}
In the exchanged case the ternary center
itself has stabilizer exactly $V$, since
$V$ acts on it by a nontrivial sign.
It has fifteen conjugates, so its activity
on the five-primary dual has proportion at
most $7/15$. But for the fixed binary
character the zero row is positive and each
of the two other rows is positive only at
the identity level of its leaf. The leaves
are distinct, so their two evaluations are
independent. The ternary sign therefore
varies except on proportion $1/25$, giving
$24/25>7/15$. This argument also excludes
the exchanged case directly without comparing
its orbit with any stable leaf orbit.

\emph{Exclusion of stable leaves by the size of the set of characters.}
Take a stable leaf $L$ at one of the fixed
binary characters over $l\ne0$. Let $h$ be
the nonidentity involution in the kernel of
the action of $V$ on $L$. Fix a $V$-fixed
ternary argument on the assigned hyperplane
of $L$. Such an argument exists by averaging
since $V$ fixes all levels of the center.
Precisely five lines in the orbit of $L$
are active there, one from each triple of
parallel hyperplanes. By the common hyperplane
property every character using any one of these lines
uses it throughout its assigned hyperplane.
Thus their sets of characters have the same cardinality
$m$ by transport, and $5m\le960$.

At the chosen argument there exists an
$h$-prescribed extension of the restriction
$(0,l)$, by compatibility on $J_0^h$.
This extension is $h$-fixed since after
quadratic normalization it kills $(h-1)K_2$.
If it used one of the five lines, that line
would be $h$-stable by uniqueness. Its Klein
four stabilizer would contain $h$, hence
would equal $V$. Among the five active lines
only $L$ has this stabilizer. But $h$ fixes
$L$ pointwise, so every level occurs on the
$h$-fixed five-primary dual by averaging.
The prescription gives positivity on that
dual, excluding variation. Consequently
$m<192$.

Every nonzero half-difference
$H$ of averages over two levels of $L$ on
this slice has support size $s\le m$. Its
normalized Fourier coefficients multiplied
by eight are integers of absolute value
at most $8s/1024<3/2$, hence zero or $\pm1$.
Parseval gives $n=s/16<12$ nonzero coefficients
after scaling. At each support point $\chi$
the $n$ signs $H(\chi)8\widehat H(j)\chi(j)$
for these indices sum to eight. Multiplying
three such lists coordinatewise gives a sum
at least $n-3(n-8)>0$, since a negative
product requires at least one negative factor.
By inversion the product of the three support
points belongs to the support. Thus it is a
coset, necessarily of size $128$ since
$8\le n<12$. Two distinct such cosets have
union of size at least $192$. The union of
the supports over pairs of levels is exactly
the set of characters, so this set is a single coset
$\chi_0 U$ of size $128$.

Its annihilator $N=U^\perp$ has order eight
and is $V$-stable since the slice and the
line are stable. Take the original fixed
binary character as $\chi_0$. Its restriction
to $N\cap J_0$ cannot be trivial: otherwise
its character on $N$ would extend trivially
across $J_0$ and then to $K_2$, giving a
character using $L$ on the constant trivial row. Thus
$N\cap J_0$ contains a vector outside
$J_0^V$, since $(0,l)$ kills the horizontal
plane. Its differences under $V$ fill that
plane, so $N\cap J_0$ already has dimension
at least three. Hence $N\subset J_0$.
Every extension of $(0,l)$ now agrees on
$N$ with the character and must use $L$.
This contradicts the prescribed extension
constructed above.

We have proved that at order $1024$ in the
elementary case, failure of the averaged
induction condition in quadratic rank four at a
square requires a nonzero invariant linear
functional on $Q$. The argument has used
no splitting of $J_0$ in this last case.

\emph{Removing an irreducible kernel without an invariant complement.}
Still in the elementary case of order $1024$,
let $d=\dim\operatorname{Hom}_G(Q,\mathbf F_2)$.
We show that failure requires $d=1$.
Indeed $d\ge1$ by the preceding result, and
the common kernel of the functionals must
be faithful: otherwise the action on $Q$
would factor through the additive group of
maps from the trivial quotient to the common
kernel. Hence $d\le2$ by the order-five criterion.

Suppose $d=2$. The common kernel has dimension
four and is irreducible. Its preimage splits
over $J_0$ by the four-dimensional module
calculation. Write $U\subset K_2$ for a
chosen copy, put $M=K_2/U$ and identify
$J_0$ with its image. Then $T=M/J_0$ is a
trivial plane. We do not assume that $U$
splits off $K_2$. It has quadratic lifts by
irreducibility and the square-of-lift map.
Specialize the signs at the character $\zeta$
of $U$ given by evaluation on these lifts.

Choose a binary section $s:T\to K_2$ and
use the decomposition $J_0\oplus U\oplus s(T)$.
Use representatives made from the normalized
lifts on $X$, quadratic lifts on $U$, fixed
choices of lifts of $s(t)$ and the usual odd
lifts. The $U$-weights cancel at $\zeta$,
so the projected relative coefficients are
sums over $U$. Transport of a section value
adds an element of $J_0\oplus U$. Its lift
ratio is quadratic since the squares of the
ratios lie in the fixed group $D$ and form
a homomorphism on the perfect group $G$.
Thus transport on these sums is exactly the
one for $M$: the added $U$-coordinate just
permutes the fiber and the discrepancies
in $D[2]$ disappear.

For a nonzero sum all
stabilizer phases are one since the phase
is common in the fiber. A stabilizer orbit
of length $n$ above an orbit of length $m$
then contributes $n$ equal terms of denominator
dividing $mn$ in algebraic integers. This
proves the projected orbit bound. Signs,
Parseval and the trivial row persist by
evaluation. The pure terms on $X$ are unchanged
since all other points in those fibers have
quadratic lift ratios and are outside $X$.
Thus the original nonsingleton support there
still excludes a projected singleton by
Parseval and the integral norm bound.

For an involution $h$ take the actual image
$P_h$ of $L_h\cap K_2$ in $M$. Its kernel
before projection is $U^h=(h-1)U$, with
prescription $\zeta$ there. Also
$P_h\cap J_0=J_0^h$ since the preimage of
$J_0$ is $J_0\oplus U$ and every eligible
index is fixed. Let $R$ be the image of
$P_h$ in $T$, independent of $h$ by conjugacy.
For $t\in R$ choose an eligible
$j+u+s(t)$ and put
\[
       \kappa(t)=
       \frac{\beta_h(j+u+s(t))}{\sigma(j)\zeta(u)} .
\]
This is independent of the choice by the
prescriptions on $J_0^h$ and $U^h$. It is
a character and is independent of $h$:
transport an inverted lift to the conjugate
involution. The restriction sign is unchanged
and the ratio of lifts is quadratic by the
same perfection argument. Its evaluation
is exactly the product of the two quadratic
signs on the change in $j,u$, cancelling in
the quotient. Hence at restriction
$\sigma\lambda$ on $J_0$, with $\lambda$
killing $J_0^h$, the condition on the character
$\xi$ of the section is precisely
\[
          \xi(t)=\kappa(t)\lambda(j)
                      \qquad(t\in R).
\]
The class of $j$ modulo $J_0^h$ describes
the full fixed plane in the projected coset
since it contains a fixed point. This proves
the three-prescription formula with the
projected subgroups, even if some other
fixed indices have no eligible lift.

We explain the application of the trivial
quotient argument to avoid any need to lift
a projected invariant index. The pure
concentration proof uses the zero fiber sums,
orbit integrality and Fourier inversion.
Here the section has exponent two, so after
absorbing its lift weights the pure totals
are rational algebraic integers. Thus the
same possible correction $0,\pm8/15$ applies.
At each involution a prescribed extension
exists by the displayed formula. Pairing
modulo four as in the exclusion of the
$6,10$ affine action forces a fixed point
on $X$ itself. This gives an original
normalized invariant lift by perfection.
In particular the preceding comparison of
two involutions via a possibly different
invariant index is unnecessary.

Finally one may choose the order-five sections
in $M$ and lift them linearly into $K_2$.
The formula for $\kappa$ applies anew for
each choice. A change by $U$ merely changes
the section character by the corresponding
$\zeta$ factor. In particular on the kernel
$R_0$ of the fixed-point obstruction in $R$,
where the projected sections coincide, the
condition of agreeing with $\kappa$ is
preserved. Thus the common fixed locus and
hyperplane separation arguments for trivial
quotient action apply to the projected signs:
the four-space parities are obtained with
$\zeta$ held fixed, the odd translations are
unchanged, and the three fixed-plane maps
are those of $M$. They exclude the extra
pure class and give the same three positive
fixed-locus prescriptions at a common
extension, contradicting the mixed-coefficient
sum as before. This rules out $d=2$.

\emph{The unique invariant functional at order $1024$.}
Suppose finally that $d=1$ and write $\bar H$
for the kernel in $Q$. It has no trivial
quotient. Indeed the kernel of such a quotient
would give a two-dimensional quotient of $Q$,
necessarily trivial by simplicity and the
order of $\mathrm{GL}_2(\mathbf F_2)$.
Also $\bar H$ is faithful by the same argument
as for the common kernel above.
The five-dimensional fixed-line calculation
therefore gives a nonsplit extension of the
natural module by a fixed line. Its preimage
in $K_2$ has the form $J_0\oplus H$ with
$H\simeq\bar H$. Indeed the fixed line must
lift to a fixed line by incompatibility of
the two nonsplit extensions, and then the
four-dimensional splitting argument applies
modulo the lifted line. All of $H$ admits
quadratic lifts by the square map.

Write $z$ for the fixed generator in $H$.
Use the coordinates for exact signs on the
common fixed space, so that
$N_t(x,y,s)=(ty,0,\operatorname{Tr}(\delta t^2 y))$
on $H$, with $\delta\ne0$.
Choose $e$ outside $J_0\oplus H$ fixed by
$c$ by summing three translates. Then
\[
     N_te=((b't^2,0),(at^2,0,0)).
\]
Indeed $N_te$ lies in the common fixed space
by $N_t^2=0$ for $t\ne0$, so the differences
are additive. Scaling $t$ by $\omega^2$ scales
both horizontal coordinates by $\omega$ and fixes
the binary coordinate, giving the formula.
If $a\ne0$, take the graph over $H$ of
$(x,y,s)\mapsto (b'/a)(x,y)$ into $J_0$
and adjoin $e$. This gives a $V$-stable
complement, so summing the associated
retractions over the fifteen cosets splits
the inclusion, already excluded.

Thus $a=0$. In $Q$ the image $\bar e$ is
fixed by $V$ and $c$. The Weyl element
interchanging the two natural coordinates
normalizes $\langle c\rangle$, so it changes
$\bar e$ by an element of $\bar H^c=\langle
\bar z\rangle$. It and $V$ generate $G$
by elementary row operations. Hence the
change on all of $G$ defines a homomorphism
into the fixed line, necessarily zero.
Consequently
\[
       K_2=Y\oplus H,\qquad Y=J_0+\langle e\rangle
\]
equivariantly, and $b'\ne0$ by nonsplitting.

We first force a fixed origin in $X$. Choose
a $c$-fixed origin $x_0$ with displacements
$(bt^2,0)$ and fix $\lambda$ killing $J_0^V$.
For each $t\ne0$ extend $\sigma\lambda$ to
a prescribed character for $h_t$. This is
possible by agreement on $J_0^{h_t}$. Write
$\xi_t$ for its restriction to $H$ and
$q_t$ for its value at $e$. We allow the
three $q_t$ to differ. The translated odd
sign is $h_t$-invariant since $N_te\in J_0^V$
and the prescriptions cancel the lift ratios
on $N_tH$ and $N_tJ_0$. In particular the
ratio at $e$ is quadratic since the square
of its lift belongs to the fixed group $D$.
Thus the odd mean $m_t$ satisfies
$m_t\equiv\lambda(y_{h_t}/x_0)\pmod4$
by the fixed-locus identity and pairing.

In the common-double calculation
replace the subgroup of elements killed by
two by $J_0\oplus H$. Its pure contribution
still comes only from $X$ by quadratic lifting.
The outer contribution to $15m_t$ is
\[
    q_t\ell(\rho_e)\sum_{k\in H}
       (\xi_t/\sigma_H)(k)B_k,\qquad
    B_k=15\sum_{P\in X}\lambda(P/x_0)C(P+e,k).
\]
The same integrality argument applies because
$X+e$ has displacements $((b+b')t^2,0)$,
the lift ratios at $e$ are quadratic and the
trivial row gives zero sum over $P$ for each
$k$. Thus $B_k$ is integral and constant on
$V$-orbits, and even on $H^V$. Outside $H^V$
each orbit contributes a multiple of four
by character summation. On $H^V$ changing
either $q_t$ or the character value changes
each even term by a multiple of four, since
$q_t=\pm1$. Hence the means agree modulo
four as before. The three affine fixed planes
coincide by duality, giving a $V$-fixed point
and then a $G$-fixed origin by odd summation.

At a translated $V$-fixed odd argument the
average over all extensions of $\sigma\lambda$
again gives positivity of every extension
for $\lambda\in D_V$. Indeed averaging retains
only indices in $J_0$ in the binary variables,
where transport is unchanged. Thus $M(A,l)$
is invariant, its coefficients are full
coefficients at $J_0$, and the trivial row
and quarter-integrality give the same Parseval
argument. A prescribed extension exists for
each such $\lambda$ and is positive. This
uses no quadratic lift of $e$.

Now hold the character on $H$ at $\sigma_H$.
The difference modulo two of the two negative
indicators for the choices at $e$ has degree
at most two in the four $\mathbf F_2$-coordinates of $\lambda$,
being a first difference of a polynomial
of degree at most three. Each odd Fourier
coefficient reduced above two has the same
degree bound and vanishes at the trivial
frequency $\lambda=1$. If nonzero it occurs
at least four times. Indeed a nonconstant
multilinear polynomial of degree at most
two has a nonzero first difference in some
coordinate, affine in the other three coordinates
and nonzero on at least four points. Each
such pair contributes at least one occurrence.
Thus no coefficient can be confined to one
stabilizer triple.

This is precisely the multiplicity needed
in the separation of the change of sign.
Both signs are separately invariant under
the stabilizing $V$ by $N_te\in J_0^V$ and
evaluation at $\sigma_H$, and agree on its
fixed odd dual by positivity. The mixed-line
and pure-line arguments there force support
of the difference in $O^V$, so it vanishes
everywhere. Averaging the two signs therefore
retains a sign and removes $e+J_0+H$.
Projection along $H$ in $J_0\oplus H$ now
gives exactly the fixed-index contradiction
from the conclusion for disjoint nonzero
doubles. Indeed the fiber phases agree by
quadratic lifting on $H$, the pure row on
$X$ is unchanged, four-space parity holds
at either sign and the triples are positive
on their fixed duals. This excludes the last
elementary case. At order $1024$ failure in
quadratic rank four at a square consequently
requires $J_0\subseteq 2K_2$.

\emph{When the doubles contain the quadratic module.}
At order $1024$ we now have $|2K_2|=16$ or
$32$ since $|2Q|\le2$. In either case $4K_2$
lies in $J_0$ and has order at most two by
doubling $2K_2$ with kernel containing $J_0$.
Hence $4K_2=0$ by irreducibility. The cyclic
decomposition gives respectively four factors
of order four and two of order two, or five
factors of order four.

The five-letter action is impossible in both
cases. Let $M$ be the sum-zero module on five
letters over $\mathbf Z/4$, identifying $2M$
equivariantly with $J_0$. Over $V$ it is
regular by deleting the fixed letter. Lift
the double of one regular basis vector to a
half in $K_2$ and translate over $V$ to get
a $V$-map $M\to K_2$ inducing the identification
on doubles. Sum its fifteen translates over
$G/V$. The resulting $G$-map still induces
that identification and is injective since
every nonzero kernel would meet $2M$.

There is a retraction onto this copy of $M$.
Indeed the images of its four basis vectors
are independent modulo $2K_2$, as doubling
any binary relation shows. Extend the four
coordinate functionals on $M$ to $K_2$ by
character extension with values in the fourth
roots of unity, identified with $\mathbf Z/4$
(the exponent bound ensures these values).
For the identity coordinate take such an
extension $f$. The map with coordinates
$f(v^{-1}k)$ indexed by $v\in V$ is a
$V$-retraction in the regular basis. Summing
its translates over $G/V$ and multiplying by
the inverse of fifteen modulo four gives a
$G$-retraction. The kernel has order four
and is fixed pointwise by simplicity since
its automorphism group has order at most six.
The exclusion for fixed factors beside the
order-four permutation module applies.

\emph{Inversion for five cyclic factors of order four.}
Suppose $|2K_2|=32$ with transitive action on
$J_0\setminus\{0\}$. Set
$P=\{k:2k\in J_0\}$, of order $512$.
Then $2P=J_0$ and $P[2]=2K_2$. The module
calculation for one additional binary factor
applies to $P$: both nonsplittings there
follow from the rank-four lifting obstruction
alone. Use its coordinates $(x,y,z)$ and
write $z_0=(0,0,1)$. Choose a half $e$ of
$z_0$ fixed by the normalizing element $c$
of order three by summing three translates.
Then $K_2=P+\langle e\rangle$ and
\[
       N_t e=(X_t,2u_t,r_t),\qquad
       \bar X_t=t^2,\qquad N_t=h_t-1,
\]
since $2N_te=N_tz_0$. The product $N_sN_te$
has only a first coordinate by the formula
on $P$. Hence $r_t$ is additive in $t$, and
it is constant for $t\ne0$ by conjugation,
so vanishes. Now $N_t^2 e=-2N_te$ gives
$tu_t=t^2$, whence $u_t=t$ for $t\ne0$.

The image $N_tP$ consists of
$(X,2\bar X^2,\operatorname{Tr}(t\bar X))$.
At $X=X_t$ the last coordinate is zero
because $\operatorname{Tr}(1)=0$.
Thus $N_te$ belongs to this image.
Consequently the image on the full group
still has order sixteen. To determine the
inverted group, write a general element
as $p+i e$ with $p=(x,y,z)$ and $i=0,1$.
The last coordinate of $(N_t+2)(p+i e)$
is $\operatorname{Tr}(t^2\bar y)+i$.
The reduction of the first coordinate
forces $\bar y=it$. Substitution gives
$i=0$, again by $\operatorname{Tr}(1)=0$.
Thus the inverted group is exactly the one
in $P$, namely
\[
    \{(x,2u,z):\bar x=tu+t^2z\}.
\]
It has order thirty-two. In particular the
three inverted groups need not coincide.
Their intersection is $J_0^V$, since the
polynomial $tu+t^2z-\bar x$ cannot have
three distinct roots unless identically zero.
The three images together generate the common
subgroup $[V,P]=[V,K_2]$ of order thirty-two
computed above. These statements concern
indices alone and leave the exact lift
prescriptions to be verified separately.

\emph{The odd mean for both extensions from $P$.}
In the five-factor case the affine parameter
$a$ again vanishes. We prove this without
assuming equality of the two signs off the
prescribed loci. Denote the order-three
generator by $C$ here, reserving $c$ for
the trace parameter. Construct $\theta$ and
$\chi_*$ on the full group as in the comparison
of restrictions on images. Since all inverted
indices belong to $P$, the exact subgroups
and prescriptions are precisely those computed
using the preimage of $P$ in $\Gamma$. In
particular both extensions of any prescribed
character of $P$ satisfy the prescription,
and both translated odd signs are invariant
under the prescribing involution.

Extend $q_t$ to $2K_2$ by the same lift
ratio formula. Then for $t\ne0$
\[
 q_t(z_0)=(-1)^{\operatorname{Tr}(c)}.
\]
Indeed $N_te=N_tp$ for some $p\in P$ with
$\bar y=t$ by the image calculation. Taking
the inverse square of $\theta$ on a conjugate
ratio computes $(\beta_{h_t}/\chi_*)(N_te)$
both as $q_t(2e)^{-1}$ and as $q_t(2p)^{-1}$,
giving the assertion. In particular all these
ratios on doubles are signs.

Use the notation $F(k)$ for the pure
coefficient after multiplication by $\chi_*$
(previously denoted by $P(k)$). Thus
$60F(k)\in\mathbf Z[i]$ by the orbit bound
and inversion of the rational odd means on
a group of exponent four. Also
$F(-k)=\overline{F(k)}$ by reality. Fix
$l\ne0$ and either extension $\chi_2$ of
a character of $P$ as in the earlier
prescription formulas. Put $\psi=\chi_2/\chi_*$
and for an outer class $q$ in $(e+P)/J_0$ set
\[
 B(q)=15\sum_{k\in q}F(k)\psi(k).
\]
The trivial row gives $\sum_{k\in q}F(k)=0$.
We claim that $B(q)\in\mathbf Z[i]$.

Write $k=e+(x,y,z)$ and $v=\bar y$.
Under $h_t$ the change of $\bar x$ is
$tv+t^2$, that of $z$ is
$\operatorname{Tr}(t^2v)$, and $v$ is
unchanged. If $v\ne0$ the stabilizer in $V$
is generated by $h_v$. This involution
changes the second coordinate by
$2(v^2v^2+v)=0$, so its affine displacement
at $k$ belongs to $J_0^V$. Moreover
$q_v(2k)=1$ by the displayed value at $z_0$
and the trace formula on $J_0$. Thus $F$
and $\psi$ are constant on each of its
affine orbits in $q$. On a singleton $30F$
is integral since the full orbit divides
thirty in size. On a pair the sum multiplied
by thirty is integral by the bound on $60F$.
Subtracting $\psi(k_0)$ for a fixed $k_0\in q$
from each weight now proves the claim, since
each difference is zero or twice a fourth
root of unity.

For $v=0$ each $V$-orbit contains a class
$e+z z_0+J_0$, fixed by $C$. On this class
write $k=e+z z_0+j$. By cancellation,
\[
 B(q)=-\frac{\psi(e+z z_0)}{2}
                 \sum_{\lambda(j)=-1}60F(k).
\]
The sum is even in $\mathbf Z[i]$. Indeed
$C$ preserves $F$ since it fixes the origin
and $\theta$. On each three-cycle the three
$j$ sum to zero since $J_0^C=0$, so either
zero or two terms occur. The sole fixed
$j=0$ contributes nothing.

To see transport for all the classes, the
ratio of transformed weights including
coefficients is
\[
       q_t(2k)\,\psi(N_tk),
\]
as the affine displacement of the origin
is killed by $\lambda$. This multiplier is
constant in the class since $N_tJ_0=J_0^V$
for $t\ne0$. It is a sign since $N_tk$ has
even second coordinate and $\psi$ kills
the doubled first coordinate. This completes
the integrality proof and shows that the
sum of $B$ on each $V$-orbit is even, as
its length is two or four. Negation exchanges
distinct orbits: it changes $z$ by one
without changing $\bar x,v$, whereas each
$t$ preserving $\bar x$ leaves $z$ unchanged.
The paired sums are complex conjugates, so
together they belong to $4\mathbf Z$.

The inner contribution from $P$ is unchanged
in the individual congruence calculation.
Indeed the affine orbits there are unchanged,
the trivial row still gives cancellation in
each nonzero class modulo $J_0$, and the
pure coefficients on $X$ still have total
one. Thus fifteen times the full odd mean
is $-1$ modulo four for either extension.
For every $l\ne0,t\ne0$ choose $r,d$ by
the earlier prescriptions, including the
condition $r+\operatorname{Tr}(lt)=\epsilon$ if necessary. Pairing the odd
arguments for $h_t$ gives
$15(-1)^{\operatorname{Tr}(lat)}\equiv-1
\pmod4$, hence $a=0$ by trace duality.
This supplies a fixed origin and agreement
on the prescribed odd loci, leaving open
the dependence on the extension elsewhere.

\emph{The eight means and their possible frequencies.}
First, $\operatorname{Tr}(c)=0$. Indeed the
lift ratio defining $q_s$ is multiplicative
in the index since $D$ is fixed. Factoring
the ratio for a product of involutions gives
\[
 q_{s+t}(z_0)=q_s(h_tz_0)q_t(z_0)
             =q_s(z_0)q_t(z_0),
\]
since $h_tz_0-z_0\in J_0^V$ and $q_s$ is
trivial there. For distinct nonzero $s,t$
all three values at $z_0$ are the same sign
by the calculation above, hence are one.
Thus $c\in\mathbf F_2$.

Keep $l\ne0,d,r$ fixed. Write $A=d+l^2$,
$b=r+c$ and $w=d^2/l$. Choose a base value
of $\psi(e)$ with square $(-1)^r$ and multiply
it by $\varepsilon=\pm1$. As before index
the four choices at $y$ by $j\in\mathbf F_4$,
writing $\tau_v(j)=(-1)^{\operatorname{Tr}(jv)}$.
Let $M(j,\varepsilon)$ be fifteen times the
odd mean. Then
\[
 \frac{M(j,\varepsilon)+1}{4}
   =H_r(w)+\sum_{v\in\mathcal V}N_v\tau_v(j)
      +\varepsilon\left(T_0+
                 \sum_{v\in\mathcal U}T_v\tau_v(j)\right),
\]
where all coefficients are integers and
\[
 \mathcal V=\{v\ne0:A=b^2v\},\qquad
 \mathcal U=\{v\ne0:\operatorname{Tr}(Av^2)
                              =\operatorname{Tr}(b\omega)\}.
\]
Here $\omega$ is the primitive element in
the coordinate formula for $N_t$ on $P$.
The inner quantities $H_r(w),N_v$ have
the same formulas as for four means. Indeed
averaging over the two extensions projects onto $P$.
The orbit calculation there uses only pure
coefficients, their transport and the trivial
row. The Weyl element used there acts on the
stable subgroup $P$ and fixes $z_0$, its
unique nonzero $C$-fixed element.

To compute the outer terms take the preceding
$B(q)$ at $j=0,\varepsilon=1$. Each term
gets the factor $\varepsilon\tau_v(j)$.
For $t\ne0$ the transport multiplier is
\[
 (-1)^{\operatorname{Tr}\left(
                 A(tv+t^2)+bt^2v+c\right)} .
\]
Indeed the doubled second-coordinate increment
has half $t^2v^2+t=(tv+t^2)^2$, accounting
for $l^2$ in $A$. The binary increment gives
the $r$ term and $q_t(2k)$ contributes
$\operatorname{Tr}(ct^2v+c)$ in the exponent.
For $v\ne0$ each two-point orbit is exchanged
by $h_{\omega v}$, giving exactly the condition
defining $\mathcal U$ for its sum to survive.
In that case $T_v$ is the sum of $\operatorname{Re}B(q)$
over representatives of the two pairs of
opposite orbits at $v$, one class per pair.
Indeed there are eight classes there and each
pair contributes four times this real part.

At $v=0$ put $B_*=B(e+J_0)$. The two orbits
are opposite. The multiplier sum on the
first is
\[
  1+(-1)^{\operatorname{Tr}(c)}
                  (4{\bf1}_{A=0}-1),
\]
by orthogonality on the $t$-plane. Hence
$T_0$ is half this integer times
$\operatorname{Re}B_*$. In particular it
vanishes if $\operatorname{Tr}(c)=0$ and
$A\ne0$. This proves the expansion.

The width bound for the inner four means
persists because their normalized values are
averages in $[-3,4]$ and their Fourier
coefficients remain integral. More precisely
put $I_j=H_r(w)+\sum_{\mathcal V}N_v\tau_v(j)$
and $E_j=T_0+\sum_{\mathcal U}T_v\tau_v(j)$.
The individual mean bounds are equivalent to
\[
      |E_j|\le\min(3+I_j,4-I_j)
      \qquad(j\in\mathbf F_4).
\]
In particular there is no sign variation at
either endpoint. Also $|E_j|\le3$, so
$T_0^2+\sum_{\mathcal U}T_v^2\le9$ by
orthogonality. When $A\ne0$ the set
$\mathcal U$ has one or two members by
trace duality. Thus in this case
\[
 |T_0|+\sum_{\mathcal U}|T_v|\le3,
\]
since two distinct nonzero frequencies allow
independent signs. When $A=0$ and $b=1$
both frequency sets are empty, but the
constant $T_0=2\operatorname{Re}B_*$ can
still enter the bounds. Hence each sign has
four identical means and the two normalized
values differ by zero or $\pm4$, since
$|T_0|\le3$ and $T_0$ is even. This does
not identify the odd signs.

\emph{Even outer coefficients from the two stabilizers.}
In fact at fixed $l,d,r$ at most one of the
outer coefficients $T_0,T_v$ is nonzero,
and any such coefficient is $\pm2$.

Consider the doubles in $z_0+J_0$. Their
affine action has parameter one, hence orbits
of sizes ten and six, with $z_0$ in the first
since $C$ fixes it. For each double $D'$ in
either orbit let $S$ be its stabilizer and
$m$ the orbit size. The halves of $D'$ form
two opposite classes modulo $J_0$. Indeed the
kernel of doubling is $J_0+\langle z_0\rangle$
and negation adds $D'$. Each class has an
$S$-fixed representative $k_*$.
To see this, $S$ has order six or ten and
contains a normal cyclic subgroup of order
three or five respectively by Sylow counting.
This subgroup preserves each class and acts
without nonzero fixed vectors on $J_0$.
Taking the affine sum of an odd orbit gives
a unique fixed representative in each class.
An involution in $S$ must preserve these two
representatives individually, since no
involution in $G$ inverts an outer element
by the computation for $P$ and conjugacy.
This proves the assertion.

On $k_*+J_0$ the pure coefficients $F$ are
constant on $S$-orbits. The transport factor
is evaluation by $\theta$ on the conjugate
ratio of a lift of $D'$, independent of the
choice of half. Use the square of a lift of
$k_*$. The ratios for that lift form a
homomorphism $S\to D$ since $k_*$ is fixed.
Its square is trivial because $S$ is generated
by involutions. Indeed the normal odd subgroup
is inverted by an involution, as centralizing
it would give an element of order six or ten
in $G$. For an $S$-orbit of length $n$ on
$J_0$ put $p=mnF(k_*+j)$ there. These are
Gaussian integers by the full orbit bound
and inversion, and their sum over the orbits
is zero by class cancellation. The class sum
divided by $\psi(k_*)$ is therefore
\[
   \frac {15}{m}\sum_{\text{orbits}}
               p\,\frac1n\sum_{j\text{ in orbit}}\lambda(j).
\]

For $m=6$ the nonzero vectors form three
orbits of length five. Indeed an involution
acts trivially on the three cyclic orbits:
its three nonzero fixed vectors must lie in
distinct ones, since inversion on a cyclic
orbit of odd length has just one fixed point
when the orbit is preserved. On each orbit
the character sum is $1$ or $-3$: the five
vectors sum to zero and span by irreducibility
for the cyclic subgroup. Exactly one sum is
$-3$ since the total is $-1$. Calling the
corresponding entry $p_i$ and the origin
entry $p_0$, the displayed expression is
$2(p_0-p_i)$.

For $m=10$ conjugate the double to $z_0$,
transporting the character as well. The
stabilizer is generated by $C$ and the Weyl
interchange, which fixes $z_0$ by normalization
of $\langle C\rangle$. Its nonzero orbits
are the six axis vectors and the three sets
$xy=u$ for $u\ne0$ in field coordinates.
Write the entries as $p_{\rm ax},p_u$ and
use $p_0$ for the origin. For a character
on just one coordinate the orbit sums are
$2$ on the axes and $-1$ on each triple.
Thus the expression is $2p_0+p_{\rm ax}$.
In particular
\[
        B_*=\psi(e)(2p_0+p_{\rm ax})
\]
using the entries at $e$ itself. Taking
$A=0$ and both values of $r$ shows that each
of the real and imaginary parts of
$2p_0+p_{\rm ax}$ has absolute value at most
one by $|T_0|\le3$.

For the terms with $v\ne0$ the transported
character necessarily involves both coordinates.
Indeed $h_v$ fixes the double and the character.
In the stabilizer of $z_0$ all involutions
exchange the two axes, so none fixes a
nontrivial one-coordinate character. The
axis sum is now $-2$. On each triple the sum
is $3$ or $-1$ since the three vectors sum
to zero. Exactly one triple has sum $3$ by
the total $-1$. For its entry $p_u$ the
expression becomes $2(p_0+p_u)$ by cancellation.

Hence every $B(q)$ with $v\ne0$ is divisible
by two in $\mathbf Z[i]$, as $\psi(k_*)$ is
a fourth root of unity. The formula for $T_v$
proves evenness, and $T_0$ is already even.
The bound on the sum of squares permits at
most two nonzero coefficients, each $\pm2$.
Two distinct terms can be made to agree in
sign by a choice of $j$, even when one is
constant, contradicting $|E_j|\le3$. This
proves the claim. In particular if any outer
term survives then every $I_j$ belongs to
$[-1,2]$, since $|E_j|=2$ for every $j$.

\emph{Comparing the two allowed values of $A$.}
Fix $l,r$ and $v\ne0$. The equation
$\operatorname{Tr}(Av^2)=b$ permits two
values of $A$, differing by $v$. Passing
between them multiplies each class sum by
$(-1)^{\operatorname{Tr}(v\bar x)}$, keeping
the same base choices at $y,e$. This sign
distinguishes the two pairs of opposite
orbits. Indeed the changes of $\bar x$ form
$\{0,v^2\}$, the kernel of this trace
functional, and negation interchanges the
two binary coordinates $z=0,1$ at fixed
$\bar x,v$. The two pairs come from different
double orbits. The four doubles with $v=0$
are the $V$-orbit of $z_0$ of size four.
The six remaining doubles of its ten-point
orbit divide equally among the three nonzero
$v$ by $C$, giving one pair at each $v$.

Consequently the two values of $T_v/2$ are
$u+u'$ and $u-u'$ up to signs, where $u,u'$
are the integral real parts of the respective
representative sums divided by two. Both
values have absolute value at most one.
Thus $|u|+|u'|\le1$. At most one orbit
contributes, and a nonzero term occurs at
both allowed values of $A$ or neither.

For fixed $l,b$ at most one nonzero $v$ can
contribute as $A$ varies. Indeed any two
distinct trace equations have a common
solution by independence, contradicting the
one-term bound if both frequencies occur.
For $b=0$ the two allowed values are $0,v$,
so a nonzero frequency also precludes a
constant term at zero. For $b=1$ both allowed
values are nonzero. Thus for fixed $l$ at
most five of the eight pairs $(A,b)$ have
any variation with the sign, at most two
for $b=0$ and three for $b=1$.

\emph{Classification of the outer pure coefficients.}
Put $\mathcal E=60\sum_{k\notin P}|F(k)|^2$,
with $k$ ranging in $K_2$. Then
\[
 \mathcal E\le
 60\cdot\frac{15}{16}\cdot\frac58
               \left(\frac8{15}\right)^2=10.
\]
Indeed projection onto the outer coset is
half the difference under sign change.
For the unscaled odd mean this has absolute
value $4|E_j|/15$, either zero or $8/15$.
The trivial restriction row contributes zero.
For each of the fifteen nontrivial restrictions
choose its stabilizing Klein group and the
corresponding coordinates. The restrictions
are parametrized relative to $\sigma$, so
each is represented by some $l\ne0$ in its
own coordinates. The eight pairs and their
eight extensions per pair have equal weight.
The bound follows by Parseval on the full
two-primary dual.

Use superscripts to distinguish the two
sets of orbit entries above. Counting both
opposite classes gives exactly
\[
\begin{aligned}
 \mathcal E={}&20|p_0^{(6)}|^2+
             4\sum_{i=1}^3|p_i^{(6)}|^2\\
       &+12|p_0^{(10)}|^2+
          2|p_{\rm ax}^{(10)}|^2+
             4\sum_{u\ne0}|p_u^{(10)}|^2 .
\end{aligned}
\]
In fact an orbit of size $mn$ contributes
$60|p|^2/(mn)$, with the same contribution
from its negative by conjugation. They are
distinct since a transporter between opposite
classes above the same double would belong
to $S$. Both origin entries must vanish.
The entries in each remaining list sum to
zero. A nonzero six-point list therefore
contributes at least eight and a nonzero ten-point
list at least six, so only one can occur.
In that list three nonzero entries contribute at
least ten. Equality would require three
Gaussian units summing to zero, impossible
modulo $1+i$. With two entries they are
opposite and both units by the bound.

Hence either all outer pure coefficients
vanish, or the entire list up to transport
and conjugation consists of a pair of opposite
units. In the latter case $\mathcal E=6$
if the axis entry occurs and $\mathcal E=8$
otherwise. This conclusion concerns the
odd means only. It leaves the coefficients
at nontrivial odd indices unrestricted by
this classification.

\emph{Sign changes at a fixed odd argument.}
Assume $\mathcal E>0$. For each nontrivial
restriction $\lambda$ and each $r$ the two
extensions give different values on a set of odd arguments
of proportion at least $8/15$, independent
of $d,j$. We give the pointwise argument
because averaging the signs over the two extensions
need not preserve their absolute values.

At a fixed odd argument expand the sign in
$\psi$ on the full two-primary dual with
coefficients $C(k)$ as in the simultaneous
restriction calculation. Again $4C(k)$ is
Gaussian integral since $\gcd(60,1024)=4$.
On the extensions of $\lambda$ the normalized
Fourier coefficient at $q\in K_2/J_0$ is
\[
 b_\lambda(q)=\psi_\lambda(k_q)
      \sum_{j'\in J_0}C(k_q+j')\lambda(j'),
\]
for a chosen extension $\psi_\lambda$ and
representative $k_q$. Subtracting the trivial
row gives $2b_\lambda(q)\in\mathbf Z[i]$
exactly as before. Outer classes come in
opposite pairs, with conjugate coefficients.
At fixed $r$ the half-difference of the signs
between the two signs has a Fourier expansion
on the binary $(d,j)$-space with integral
coefficients. Indeed each opposite pair gives
a coefficient $2\operatorname{Re}(\zeta b_\lambda(q))$
for a fourth root of unity $\zeta$,
multiplied by the binary character indexed by
$(\bar x,v)$. The two classes over this index
are precisely the opposite pair. Parseval and
the pointwise bound one imply that this
half-difference is zero everywhere or a single
signed character. Thus disagreement depends
only on the odd argument, $\lambda$ and $r$.

Write $\delta_r$ for its proportion at fixed
$\lambda$. Let $\|\cdot\|_{\rm F}$ denote the
sum of absolute values of normalized Fourier
coefficients on the $(d,j)$-space. Averaging
the signed characters gives
\[
             \|4E_j\|_{\rm F}\le15\delta_r,
\]
where the dependence on $d$ is understood.
For fixed $l,r$ the norm on the left is eight
for each occurring frequency $v$, counting
also zero, with contributions added. For zero
the coefficient as a function of $A$ is
$\pm8$ at zero only. For nonzero $v$ it is
$\pm8$ at the two allowed values and zero
elsewhere. The two signs are the restriction
of a signed binary character, so the normalized
transform in $A$ has two entries of modulus
four. Different $v$ give disjoint frequencies
in $j$. Consequently at most one frequency
occurs for each $r$, including the constant.

The number of pairs $(A,b)$
with variation is $\mathcal E/2$ for each
nontrivial restriction. Indeed the count is
independent of that restriction by transitivity:
transport permutes its extensions and preserves
the absolute difference of odd means. The
sign flip is multiplication by the unique
nontrivial character trivial on the stable
subgroup $P$, so transport respects the pairing.
The Parseval calculation for $\mathcal E$
then gives twice the count. Since the count
is three or four, and each $r$ supplies at
most two, both values of $r$ contribute.
This proves $\delta_r\ge8/15$ for each.
In particular the two disagreement sets
intersect in proportion at least $1/15$.

There is also a restriction on the common
part. At fixed $r$ the half-sum is zero
on disagreement and is a sign otherwise.
Its normalized Fourier coefficients on
$(d,j)$ belong to $\tfrac12\mathbf Z$ since
they combine the two inner classes differing
by $z_0$ with real weights $\pm1$ in extension
coordinates. Indeed inner classes have order
at most two in $K_2/J_0$. Parseval therefore
bounds its Fourier norm by two, since
$|x|\le2x^2$ for half-integers. Hence
\[
      \|-1+4I_j\|_{\rm F}\le30(1-\delta_r)\le14 .
\]
The constant coefficient is $-1-8(-1)^r\alpha$.
At each nonzero $d$-frequency with zero
$j$-frequency the coefficient is an integer
by the four-point transform of $4H_r(w)$.
These coefficients in fact have the stronger
pointwise contribution of one per unit of modulus:
for $q$ over such a frequency, $2k_q$ is a
nonzero horizontal vector of $J_0$ killed
by $\lambda$. The earlier real-part argument
on the opposite hyperplane applies to this
inner class unchanged, making $b_\lambda(q)$
integral. Thus the constant modulus plus
twice the sum of the three nonconstant
moduli at zero $j$-frequency is at most
fourteen. Indeed the pointwise coefficients
at these three positions satisfy $|x|\le x^2$,
so one can double their weights before
averaging.

\emph{Vanishing of all outer pure coefficients.}
In fact $\mathcal E=0$. The decisive bound
comes from taking absolute values before
averaging over the odd argument. Write
$C_\eta(k)$ for the pointwise coefficients
just used. At each $\eta$, Parseval gives
$\sum_k|C_\eta(k)|^2=1$. The trivial row gives
\[
       \sum_{j'\in J_0}C_\eta(j')=1
\]
by averaging over the characters annihilating
$J_0$. Hence at least $1/16$ of the squared
norm lies on $J_0$ by Cauchy--Schwarz.
Since $4C_\eta(k)$ is a Gaussian integer,
each nonzero term has modulus at least $1/4$.
Consequently
\[
 \sum_{k\notin P}|F(k)|
 \le \operatorname{Avg}_\eta
              \sum_{k\notin P}|C_\eta(k)|
 \le 4\operatorname{Avg}_\eta
              \sum_{k\notin P}|C_\eta(k)|^2
 \le \frac{15}{4}.
\]
The first inequality uses the same fixed
$\chi_*$ in the pointwise expansion and in
$F$, so averaging extracts precisely the
pure coefficients. Each nonzero orbit entry
$p$ in the classification contributes $|p|$
to the left side and its distinct negative
orbit contributes another $|p|$. A pair of
opposite units would therefore contribute
four, a contradiction. This excludes both
positive energies. In particular the two
signs have equal odd means for every
restriction and every choice of extension
on $P$.

There is a useful pointwise refinement.
For each pair of opposite outer classes
choose one representative $k_q$ and form
\[
 U_q(\lambda)=2\sum_{j'\in J_0}
                    C_\eta(k_q+j')\lambda(j').
\]
Each real and imaginary component takes
values in $\{0,1,-1\}$. Indeed the two
conjugate coefficients at $q,-q$ in the
restriction row have combined squared norm
$|U_q(\lambda)|^2/2\le1$, and both components
are integral by subtraction of the trivial
row. Modulo two these components are linear
in $\lambda$, since
\[
 U_q(\lambda)=-\sum_{\lambda(j')=-1}
                            4C_\eta(k_q+j').
\]
Thus any nonzero component is supported
on exactly eight restrictions. Summing
the squared norm bound over all fifteen
nontrivial restrictions gives at most
$\lfloor 30/8\rfloor=3$ nonzero components
in total. For each such component the
corresponding real or imaginary parts of
$C_\eta(k_q+j')$ have squared sum $1/8$
by binary Parseval. They are multiples of
$1/4$ and sum to zero, so exactly two are
nonzero, one $1/4$ and one $-1/4$. This
also improves the pointwise outer absolute
sum to at most three, counting the negative
classes. The vanishing of $F$ gives zero
average for each signed component separately.
It does not yet preclude cancellation between
different odd arguments.

\emph{A restriction on the remaining odd Fourier support.}
For $k\notin P$ put $f_k(\eta)=4C_\eta(k)$,
and let $a_k$ be the mean of
$|\operatorname{Re} f_k|+|\operatorname{Im} f_k|$.
The component count above gives
$\sum_{k\notin P}a_k\le12$. These numbers
are constant on orbits and under negation.
Indeed transport in the odd argument is a
permutation (including a possible translation)
and the two-primary factor is a sign by the
lift ratio formula on doubles. For this last
assertion each involution has the sign formula
in its own coordinates, or one can use
$4k=0$ directly: the ratio for a lift of
$4k$ is trivial since $D$ is fixed, so the
ratio evaluation on $2k$ has square one.
Negation conjugates the coefficients.

Write $u_t=15\widehat f_k(t)$ for the
normalized odd transform. These are algebraic
integers by the orbit bound sixty and $u_0=0$.
If the orbit of $(k,t)$ has length $L$, even
$(L/60)u_t$ is integral. We claim that
\[
       u_t\ne0\quad\Longrightarrow\quad
             15a_k\ge\frac{2}{\sqrt3}\frac{60}{L}.
\]
Use the root mean square over embeddings of
a cyclotomic field containing the odd roots
and $i$. A nonzero algebraic integer has
root mean square at least one by the norm.
For each of the real and imaginary components
of $f_k$, pair its positive entries with its
negative entries, possible since both have
zero mean and values in $\{0,1,-1\}$. Each
pair contributes a difference of odd roots
to the unnormalized transform, possibly
multiplied by $i$. Its root mean square is
at most $\sqrt3$. Indeed if the ratio has
order $n>1$ its average over embeddings is
$\mu(n)/\varphi(n)$ by inclusion-exclusion
on the primitive roots, at least $-1/2$
since $n$ is odd. The triangle inequality
gives the claim. In particular at most two
pairs of opposite outer orbits of size at
least thirty can occur, and a pair of size
sixty excludes any other of size at least
thirty, by the bound of twelve.

Suppose now that $k$ has orbit size sixty
and $f_k\ne0$. Its opposite orbit is distinct,
so $15a_k\le3/2$. Every conjugate of $u_t$
has modulus at most $3/2$ by the ordinary
triangle inequality. For $u_t\ne0$ set
$x=u_t\overline{u_t}$. Then $0<x\le9/4$
at every embedding. A root of
$Z^2-(x-2)Z+1$ is an algebraic integer with
all conjugates on the unit circle, hence a
root of unity: the monic polynomials formed
from the powers of all conjugates have bounded
integer coefficients and fixed degree, so
only finitely many powers occur. If its order
were $n\ge5$, the conjugate
$2+2\cos(2\pi/n)$ of $x$ would exceed $9/4$.
The remaining orders give only $x=1,2$ in
the stated interval. The root mean square
bound above gives $x\le3(3/2)^2/4<2$.
Thus every nonzero $u_t$ has modulus one
at every embedding.

Moreover each such coefficient comes entirely
from one component of $f_k$. Let $\tau$ fix
the odd roots and reverse $i$, possible by
the Chinese remainder theorem. Then
$(u_t-\tau u_t)/2$ is integral: it is integral
after multiplication by two and also after
multiplication by $|O|$ by the Fourier formula.
All its conjugates have modulus at most one.
If nonzero, equality holds throughout by
the norm, forcing $\tau u_t=-u_t$. Otherwise
$\tau u_t=u_t$. This proves the assertion.
If both components occurred, each would need
at least fifteen frequencies by inversion
at a point of modulus one for that component.
But the total number $N$ of nonzero coefficients
is $225\operatorname{Avg}|f_k|^2=225a_k\le
45/2$ by Parseval. Hence only one component
occurs. In particular $N$ is even since the
frequencies occur in opposite pairs, and
\[
                  N\in\{16,18,20,22\}.
\]
This restricts possible cancellation on a
free orbit without assuming the odd functions
are supported on a single cyclic subgroup.

\emph{The only possible free-orbit function.}
For a free outer orbit in the support,
$N=20$. More precisely, up to a common
Gaussian unit its function is
\[
                f_k=({\bf1}_X-{\bf1}_Y){\bf1}_Z ,
\]
where $X,Y$ are levels of independent ternary
coordinates and $Z$ is a level of a
five-primary coordinate.

Rotate the single component to be real.
By the conditional one-line bounds, the
indices have order dividing fifteen. Indeed
one can restrict each original sign to a
single primary variable before taking the
other Fourier transforms. For an odd prime
$p$, the normalized nonconstant coefficients
of such a restriction become integral on
multiplication by $\gcd(60,|O_p|)/2$ in
the sense that dividing the coefficient by
two and multiplying by the gcd gives an
algebraic integer. This follows by inversion
of the negative indicator and the orbit
bound, since two is prime to $|O_p|$.
Parseval averaged over embeddings therefore
permits at most $\gcd(60,|O_p|)^2/4$
nonconstant coefficients. Powering gives
the full generator set, excluding all but
orders three and five on their respective
primary parts.

For an index of order $n=3,5,15$ the unit
$15\widehat f_k(t)$ belongs to
$\mathbf Q(\zeta_n)$ by rationality and is
a root of unity by the power argument above.
It is thus a signed $n$-th root: adjoining
a primitive root of order $d$ already in the
field gives
$\varphi(\operatorname{lcm}(n,d))=\varphi(n)$,
forcing $d\mid 2n$. Powering now writes
$15f_k$ as a sum with signs of terms
\[
        3{\bf1}_X-1,\quad 5{\bf1}_Z-1,\quad
        (3{\bf1}_X-1)(5{\bf1}_Z-1),
\]
requiring respectively $2,4,8$ frequencies,
by summing each generator set. Each line or
mixed pair occurs at most once.

Reduce modulo five. On each ternary line
the signed pure level indicator minus the
sum of the incident signed mixed ternary
levels must be constant modulo five. Indeed
averaging over the kernel of that coordinate
kills variation in every other direction,
and division by powers of three is allowed.
The corresponding statement modulo three
holds on each five-primary line. With at
most two mixed terms these constants must
be zero: on a five-primary line at most
three levels are used, and on a ternary line
a nonzero constant would require three
distinct levels with equal signed weights.
The latter would require two mixed terms
sharing a ternary line, hence two distinct
five-primary neighbors. Each neighbor would
need a pure term by the modulo-three criterion,
exceeding the upper bound $22$.

Thus pure terms require incidence, and a
single edge requires matching pure terms at
both ends with the same levels and signs.
Their sum with the edge is up to sign
$15{\bf1}_X{\bf1}_Z-1$, impossible. Two
disjoint edges also exceed the upper bound.
The only remaining possibility is a common
five-primary line and two distinct ternary
lines. Matching the two ternary ends contributes
four further frequencies, leaving no room
for a pure five-primary term. The two mixed
five-primary levels must therefore agree
with opposite signs by reduction modulo
three. This gives the asserted formula.

\emph{Cancellation within the six axis entries.}
The free orbit lies over the ten-point
orbit of doubles, since only its axis
orbit has total length sixty. In each
class above these doubles all six axis
functions are real after the same rotation
by transport. The three shorter triples
are absent by the opposite-orbit bound.
The only other possible entry in this
class is the fixed representative, whose
function is the negative sum of the six
by the trivial row. We show it vanishes.

The two free orbits together use
$120\cdot20/225=32/3$ of the bound of twelve.
The fixed representative and its translates
and negatives comprise twenty points, so
its function has mean absolute value at
most $1/15$. It takes values $0,\pm1$
after rotation. At each fixed five-primary
argument it has ternary mean zero by the
displayed formula. Modulo three that slice
has degree at most two in ternary digits,
and modulo five each slice in the other
direction has degree at most four, since
a level indicator is $1-(L-a)^{p-1}$
over $\mathbf F_p$. Here one uses the
elementary quotients detected by the
coordinates of the six functions.

A nonzero polynomial function of degree
at most $p-1$ on a finite $\mathbf F_p$-space
has support proportion at least $1/p$.
Indeed for degree $d$ the zero proportion
is at most $d/p$ by induction: for degree
$r$ in the last variable the leading
coefficient vanishes on proportion at most
$(d-r)/p$, and elsewhere at most $r$ roots
are possible. Thus if the representative
function is nonzero, at least $1/5$ of
five-primary arguments have nonzero ternary
slice by fixing one such ternary point.
Each such slice has support strictly larger
than $1/3$, since its support size is even
by zero mean whereas one third of the
ternary space has odd size. This contradicts
the bound $1/15$.

The six axis functions therefore sum to zero
pointwise, and whenever any is nonzero exactly
two occur with opposite signs by the component
count. No other outer orbit can contribute:
outside the ten-point doubles only fixed
representatives could remain, and these
vanish by class cancellation.

\emph{Exclusion of the free orbit by five-primary levels.}
Take one of the two opposite free orbits.
It includes six axis entries in one class
above each of the ten doubles. Indeed the
stabilizer of a double preserves each class
and acts transitively on those six entries.
For each entry mark the level $Z$ in its
function $({\bf1}_X-{\bf1}_Y){\bf1}_Z$
up to a unit. The level is intrinsic as the
projection of the support onto the five-primary
dual. The sixty marks with multiplicities
therefore form one transitive family under
the affine transport of odd arguments.

For any five-primary argument let $B$ count
the marks containing it. Averaging the number
of nonzero entries over the ternary argument
gives $4B/9$. At most six entries are nonzero
at any argument by the bound of three
components and two entries per component,
counting just one of the opposite orbits.
Hence $B\le13$.

Within a class each mark occurs at least
twice. To prove this, its six marks are
transitive under the order-six stabilizer.
For a given direction, meaning the underlying
line of order five, the subgroup preserving
it acts transitively on the levels used in
that direction. Its image in the affine
group of order twenty has order dividing
both six and twenty, so at most two levels
are used. Fix a ternary argument and average
the class cancellation identity on each
level of this direction. Terms in other
directions have constant averages by
independence of distinct linear coordinates.
As some level is unused, this constant sum
is zero. On every used level the corresponding
ternary functions therefore sum to zero
identically. A solitary mark is impossible.

Let $R$ be the number of directions globally,
$n=60/R$ the order of a direction stabilizer,
$h$ the number of levels used per direction
and $m=n/h$ the multiplicity of each mark.
Conditioning the five-primary argument on
one marked level gives
\[
         13\ge \operatorname{Avg}(B\mid Z)
                    =m+(60-n)/5.
\]
Here $m\ge2$. If the direction stabilizer
has no translations in its affine image,
that image embeds in the cyclic group of
order four. It has order at most two since
$G$ has no element of order four. Then
$h\le2$, so $m\le1+hm/5$ gives $m\le5/3$,
impossible.

Thus the affine image contains a nontrivial
translation, and $h=5$. The stabilizer is
proper since $G$ has no nontrivial homomorphism
into a group of order twenty. Its index is
at least five by simplicity and the action
on cosets. Hence $10\le n=5m\le12$, forcing
$n=10$ and $m=2$. Each class must now consist
of three repeated pairs. Their directions
are distinct: the stabilizer of a direction
within the order-six group has order dividing
both six and ten, so each direction has at
most two entries in the class.

For each pair the two ternary functions are
opposite by the level cancellation just
proved. The three ternary supports must be
pairwise disjoint. Otherwise choose a common
ternary argument for two pairs and a
five-primary argument on both marked levels,
possible by independence of their directions.
This gives four nonzero entries in one class,
contrary to the two-entry bound there. But
the three supports have total proportion
$3\cdot4/9>1$. This contradiction excludes
all outer orbits of size sixty.

Consequently a nonzero outer coefficient
at any odd index requires a two-primary
orbit of size thirty somewhere in the
support: without one, only the fixed
representatives remain and each is zero
by class cancellation. There are at most
two such pairs of opposite size-thirty
orbits by the root mean square bound.

\emph{Small support for two pairs of thirty-element orbits.}
Suppose two such pairs occur. The smaller
of their two values of $a_k$ is at most
$1/10$ since the sum is at most $1/5$.
The free-orbit Fourier argument through the
classification at $N\le22$ used only this
local bound, integrality of $u_t$ and zero
mean. Thus the smaller value is $20/225$,
and the other is at most $1/9$.

The slight improvement needed at
$1/9$ is as follows. For either nonzero real or imaginary
component $g$ of $f_k$, $15\widehat g(t)$
is integral by taking the sum or difference
with the automorphism reversing $i$ and
clearing the factor two by the odd group
order. Thus $\operatorname{Avg}|g|\ge1/15$
by taking a nonzero coefficient and using
the norm. Only one component occurs. Rotate
it to be real. Now
\[
          225a_k=\sum_t|u_t|^2
\]
is a rational algebraic integer, and is even
since the number of nonzero values of the
real function is even by zero mean and
the denominator $|O|$ is odd. Consequently
$225a_k\le24$. All conjugates of $u_t$
have modulus at most $8/5$. The unit-circle
argument still excludes orders at least
five since $(8/5)^2<2+2\cos(2\pi/5)$,
and the mean square is at most
$3(8/5)^2/4<2$. Thus each nonzero $u_t$
is again a root of unity.

With total contribution at most twenty-four the generator
calculation permits just one more pattern.
Three mixed terms would leave no pure term,
so each incident line would need degree at
least two by the two reductions. A simple
bipartite graph with three edges cannot
have this property. With two mixed terms
sharing a ternary line, the two five-primary
ends require matching pure terms. This
exhausts the allowance and the ternary
levels must coincide with opposite signs.
With two mixed terms sharing a five-primary
line, both ternary ends need matching pure
terms, using twenty frequencies. At most one
further pure five-primary term fits, and it is
excluded as follows. After the rotation above, the values of $f_k$ lie in
$\{0,\pm1\}$, so $15f_k\equiv0\pmod5$ at every
argument. Fix the five-primary argument and
average over the ternary arguments, which is
allowed modulo five. Every pure ternary and every
mixed term has mean zero, since
$\operatorname{Avg}(3{\bf1}_X-1)=0$. A pure
five-primary term $\delta(5{\bf1}_Z-1)$ is
unchanged and is $\equiv-\delta\pmod5$. Hence
the signs $\delta$ of the pure five-primary terms
sum to zero modulo five, which excludes a single
such term. The other cases are
unchanged. Thus in addition to the earlier
pattern with $N=20$ we have only
\[
      f_k={\bf1}_X({\bf1}_Z-{\bf1}_{Z'})
                      \quad(N=24)
\]
up to a Gaussian unit, with independent
five-primary directions. The stabilizing
involution of $k$ preserves each of its three
levels in either pattern. Indeed the transport
factor is one by the stabilizer calculation
on the class. The common level is the
projection of the support, and the two
ordered levels of the difference are recovered
by Fourier projection on their distinct lines:
their centered indicators have opposite
orientations and a centered level indicator
cannot be the negative of another at an odd
prime. Each of these latter two lines is
inverted by the involution. Otherwise a
nonzero pure frequency on that line is fixed,
forcing $u_t/2$ integral by the orbit bound
at length thirty, impossible for a unit.

\emph{Absence of fixed representatives in the two-pair case.}
The two pairs consume at least
$120\cdot20/225$ of the bound of twelve,
leaving at most $4/3$. A fixed representative
above a ten-point double would therefore
have $a_k\le1/15$, contradicting the strict
lower bound $2/(15\sqrt3)$ for a nonzero
function. Above a six-point double one gets
$a_k\le1/9$, hence either of the two
patterns just classified. But its order-five
stabilizer subgroup fixes each of the two
directions of the difference, as it permutes
a set of two. On either line the action on
indices must be trivial since the automorphism
group has order two or four. Thus a nonzero
pure frequency there gives orbit length at
most twelve and $u_t$ divisible by five in
algebraic integers, again impossible.

In particular a twenty-frequency family
cannot be the only family over the six-point
doubles. Otherwise averaging the five
functions in one class over the five-primary
variable gives
\[
                \sum_{i=1}^5{\bf1}_{X_i}
                =\sum_{i=1}^5{\bf1}_{Y_i}
\]
by cancellation. Here the two ordered lists
are transported from one entry by the
dihedral stabilizer of order ten, with a
common unit. Within either list the directions
are all distinct or all identical by transitivity
of its cyclic subgroup of order five. In the
latter case the levels too are identical since
the affine group on three letters has order
six. Centering and projecting on each direction
therefore forces identical lists as multisets,
since distinct levels have distinct centered
indicators. Constant lists would contradict
independence. For distinct directions the
matching permutation of the five entries
commutes with the dihedral action. Commuting
with a five-cycle makes it a power of that
cycle, and commuting with a reflection then
makes it the identity. This again contradicts
independence at each entry.

\emph{Incompatibility of twenty and twenty-four frequencies.}
Suppose both sizes occur. Projecting class
cancellation onto the ternary variable alone
retains the twenty-frequency differences
and kills the twenty-four-frequency terms.
Thus the previous dihedral argument places
the twenty-frequency family over the ten-point
doubles. The reverse projection places the
twenty-four-frequency family over the six-point
doubles. Indeed over the ten-point doubles
the same argument would now use three entries
and five-primary levels, since an order-three
group cannot act nontrivially on five levels by
affine transformations and the centralizer
of the three-letter symmetric action is
trivial. Thus the two families cancel separately.

Write $p=3$ for the first family and $p=5$
for the second. The stabilizer acts on its
$p$ entries by the dihedral action of order
$2p$. Denote the ordered levels in the
difference by $X_i,Y_i$ and the remaining
level at the other prime by $Z_i$, for
$i=1,\ldots,p$. The functions have a common
unit by transport within the class. The lists
of ordered levels are equivariant since the
stabilizer of one entry preserves its ordered
levels. Averaging over the other prime gives
\[
          \sum_i{\bf1}_{X_i}=\sum_i{\bf1}_{Y_i}.
\]
Each direction list is constant or consists
of distinct directions, by the cyclic action.
The distinct case is impossible by projection
onto the centered functions in each direction:
one would need a matching direction on the
other side for each, and the matching would
commute with the dihedral group, hence be
the identity. If both direction lists are
constant their directions are independent
by the shape of an entry. Both sums must
then be constant, so each list uses each of
the $p$ levels exactly once.

At an argument selecting $X_i$ and
$Y_j$ with $i\ne j$, cancellation now gives
$\mathbf1_{Z_i}=\mathbf1_{Z_j}$ identically.
All such pairs can be selected, so the
other-prime level is common within the class.
Moreover the two level lists identify their
coordinates by an affine bijection. Indeed a
generator of the cyclic subgroup acts as a
nontrivial translation on each set of levels,
and the correspondence intertwines these
translations. Thus the event that the two
selected entries coincide is one affine
hyperplane, of proportion $1/p$.

Take one class per double, transporting it
from a chosen class in each family. This is
well defined by the fixed representatives.
On the five-primary dual let $B$ count the
ten common levels for the first family that
contain the argument. Let $D$ count the
six classes of the second family in which
the selected entries differ. Averaging the
number of active components over the ternary
argument gives
\[
                   \frac23 B+\frac13 D\le3 .
\]
Indeed distinct selections at an occupied
level give precisely one opposite pair of
entries in that class, and equal selections
give none. The upper bound is the pointwise
three-component bound.

The ten common levels have distinct directions.
Otherwise the stabilizer of one direction
strictly contains its order-six class
stabilizer. This subgroup is maximal. A
proper larger subgroup could only have
order twelve or thirty by divisibility,
and order thirty is impossible by simplicity.
In order twelve the order-six subgroup would
be normal and so would its characteristic
subgroup of order three, whose normalizer in
$G$ has order six by counting the ten cyclic
subgroups of order three. Thus the direction
would be globally fixed. The action on its
levels would be trivial by simplicity and
the order twenty of the affine group, giving
$B=10$ on a level, impossible.

Choose one of these ten directions different
from all six directions of the coincidence
hyperplanes for the second family. Conditional
on its marked level, independence of each
other direction gives
\[
 \operatorname{Avg}(2B+D\mid\text{marked level})
       =2(1+9/5)+6\cdot4/5=52/5>9.
\]
This contradiction leaves only two
twenty-frequency families in the two-pair
case. They must lie over the same orbit of
doubles, since a solitary such family above
the six-point doubles was excluded.

\emph{Exclusion of two twenty-frequency families.}
We prove that at most one pair of opposite
size-thirty orbits can occur. Suppose two
twenty-frequency families lie above the same
orbit of doubles. Choose one class over each
double equivariantly, using the fixed
representatives. In these classes mark the
sixty five-primary levels as before. The
count $B$ of marks containing a five-primary
argument again satisfies $B\le13$, since
each selected ternary difference has support
proportion $4/9$ and at most six entries can
be nonzero. If a direction occurs $n$ times
and a particular level in it occurs $m$ times,
conditioning on the level gives
\[
                         m+(60-n)/5\le13.
\]
A globally fixed direction is impossible:
its levels are fixed by simplicity and so a
whole family of thirty marks would coincide.

First take the ten-point doubles. Within
each class each family has three entries
permuted by the order-six stabilizer. The
directions are either all distinct or all
the same. In the latter case the levels too
are identical since the cyclic group of
order three has trivial image on that line's
levels. The direction stabilizer would then
be exactly the order-six group by maximality.
Thus $n\le6$ by transitivity in each family,
contradicting the displayed inequality with
$m\ge3$. With three distinct directions in
each family there are at most two entries
per direction in the class. Averaging on
parallel levels as in the free-orbit proof
forces each mark to occur twice with opposite
ternary functions. In particular both families
use the same real or imaginary component.
Three such pairs in distinct directions again
require disjoint ternary supports of total
proportion $4/3$, impossible.

It remains to consider the six-point doubles.
In each class there are five entries per
family. A family with constant direction in
that class has direction stabilizer of order
ten: any proper subgroup has index at least
five, and the order is a multiple of ten.
Hence $n\le10$ and the five levels cannot
all coincide by the displayed bound. They
must cycle through all levels under the
order-five subgroup. Alternatively all five
directions in a family are distinct. This
alternative is impossible if the other family
has constant direction, since at least four
directions would have solitary marks in the
class. If both have distinct directions,
the previous level cancellation gives five
opposite pairs in distinct directions and
the same disjointness contradiction. Thus
each family uses all five levels of a single
direction in each class. Within either family
these directions are distinct across the six
doubles, by the stabilizer order just proved.

For any five-primary argument each class now
has one selected entry from each family.
Whenever one is nonzero the other must be
its negative by cancellation. Thus both
families use the same component, real or
imaginary, and this choice is the same over
all six doubles by transport. For a double
$D$ with active entries denote their index
difference by $j_D\in J_0\setminus\{0\}$.
For any two simultaneously active doubles
$D,D'$ we claim
\[
                  D+D'\in\{j_D,j_{D'}\}.
\]
Indeed take any $\lambda$ negative on both
differences, and extend it to the group of
doubles $J_0+\langle z_0\rangle$ by choosing
the value at $z_0$. For each active class
the unrotated sum $U_q(\lambda)$ is then
$\pm1$ or $\pm i$ according to the common
component. In the half-difference on the
remaining binary extension variables its
coefficient is $\operatorname{Re}(\psi(k_q)U_q(\lambda))$
for a base extension $\psi$, since the opposite class
contributes the conjugate. Its modulus is
one exactly when the value on $D=2k_q$
is $+1$ for a real component or $-1$ for
an imaginary one. If $\lambda(D+D')=1$,
choosing the value at $z_0$ makes both
coefficients have modulus one. They are
at distinct binary frequencies since doubling
identifies $K_2/K_2[2]$ with $2K_2$.
This contradicts Parseval for a half-difference
bounded by one. Hence every $\lambda$ negative
on both differences is negative on $D+D'$.
By binary duality the latter lies in their
span and is an odd sum of them, as asserted.

If the two families use different directions
in a class, they do so in every class.
Every pair of selected entries in that class
can then be realized. Cancellation shows that
the ternary support is independent of the
choice, of proportion $4/9$. Some ternary
argument activates two doubles, since
$6\cdot4/9>1$. Keeping it fixed and varying
the five-primary argument, each double has
twenty-five equiprobable pairs of selections.
At most five have any specified difference,
since the first index determines the second
for that difference. Thus the probability
that either difference equals $D+D'$ is at
most $2/5$, contradicting the claim.

Finally suppose the two directions in each
class agree. The five levels pair the two
lists equivariantly, and the five differences
in that class are distinct: they are the
orbit of a nonzero vector of $J_0$ under
the order-five subgroup, which fixes no such
vector. For a fixed ternary argument let
$n_D$ count the levels giving a nonzero pair.
If $n_D,n_{D'}\ge2$, choose in each class
an active level whose difference is not
$D+D'$. These levels can be realized together
since the directions across doubles are
distinct.

This contradicts the claim. Hence
$\sum_D n_D\le5+5=10$, whereas its ternary
average is $30\cdot4/9=40/3$. This excludes
the last two-pair case. Any remaining outer
support requires exactly one pair of opposite
size-thirty orbits, possibly with fixed
representatives above the same doubles.
This leaves the single-pair case open. The
equality of odd means proved here concerns
the five cyclic factors of order four. It
does not prove equality at each odd argument
or settle the case of four cyclic factors
of order four and two of order two.

\emph{Finite-order twists at the exceptional point.}
Return to the exceptional case of \eqref{eq:quintcuberatio}.
There is an additional restriction when $m=1$.
For every finite-order Hecke character $\chi$ of
$F$, twist the four products by $\chi$, using norm
pullback for the Hecke factors over intermediate
fields and omitting also the ramified primes of
$\chi$. Denote the two resulting order differences
by $m_\chi,n_\chi$. Then
\begin{equation}\label{eq:quintcubetwist}
 n\in\{-1,0\},\qquad m_\chi\in\{-1,0,1\},
 \qquad n_\chi=n m_\chi .
\end{equation}
Indeed the Euler coefficients acquire the same
multiplier $\chi_v(\varpi_v)^k$ throughout. The
twisted derivatives are meromorphic by the same
standard and Hecke continuation, and removing more
good primes does not change the orders since their
roots have modulus one. Taking residues gives
$|m_\chi|\le m=1$, with integrality as before.
The bound for $n$ follows from the strict interval.
For each nonzero coefficient put
$M=2+a_{v,k}$ and $N=2a_{v,k}-1$. Both
$((\sqrt5-1)/2)M-N$ and
$N+((1+\sqrt5)/2)M$ are nonnegative by the two
possible values of $a_{v,k}$. Thus the absolute
value of either twisted residue is at most the
corresponding untwisted residue. If $m_\chi=0$,
the first bound for $n=0$ and the second for
$n=-1$ give $|n_\chi|\le(\sqrt5-1)/2<1$.
If $m_\chi=\pm1$, apply the coefficient bound
$|N|\le((1+\sqrt5)/2)M$ after multiplying by
$1-m_\chi\Re(\chi_v(\varpi_v)^k)\ge0$.
The resulting $M$-residue is $1-m_\chi^2=0$,
so $n-m_\chi n_\chi=0$. This proves
\eqref{eq:quintcubetwist}. These necessary conditions
leave the real-zero alternative open.

\emph{Testing nonabelian quotients at $m=1$.}
Let $L/F$ be finite Galois with group $G$, and
consider first a character $\theta$ induced from a
line on a subgroup reached by a chain of normal
inclusions of prime index. The twisted residues
$m_\theta,n_\theta$ are again integers, where the
multiplier at $(v,k)$ is $\theta(\Frob_v^k)$.
Indeed over the fixed field of that subgroup take
successive cyclic base changes of $R_1$ and the two
adjoints as in Section~\ref{sec:induceddescent},
\eqref{eq:inducedgood} and its proof, and twist by
the line.

The finite characters $y,u+u'$ restrict
there and can also be twisted by the line. Their
products are meromorphic directly, since the
permutation and induced characters restrict to
sums of inductions of lines by partitioning the
cosets into subgroup orbits, with subtraction of
the trivial line for $y$. At good primes a cycle
of length $f$ contributes only when $f\mid k$,
with logarithmic factor $f\log q_v$ and the line
evaluated on the $(k/f)$-th power of the upstairs
Frobenius. This proves the asserted multiplier by
the fixed-coset formula. Thus the residues are
differences of orders, also for integral combinations
of these characters. This argument requires a cyclic
tower to the inducing field, not just a solvable
normal closure.

Suppose now $G$ is dihedral of order $2d$ with
$d\ge3$ odd. Write $H$ for the rotations and
$\epsilon$ for the quotient sign. Besides $1,\epsilon$
the irreducibles are the inductions of nontrivial
characters of $H$ modulo inversion. Indeed they
restrict to two distinct inverse characters and
the reflections exchange the two lines. Their
squared degrees together with the two lines sum to
$2d$. All the preceding twists are therefore available.
We claim that
\begin{equation}\label{eq:quintdihedraltwist}
 m_\epsilon\ne1\quad\Longrightarrow\quad
 n_\theta=n m_\theta\quad
 \text{for every irreducible $\theta$ of $G$}.
\end{equation}

For a class function $f$ let $M(f),N(f)$ be the
limits of the tensor and signed sums weighted by
$f(\Frob_v^k)$ and multiplied by $s-\beta$ as
$s\downarrow\beta$. These limits exist by expansion
in the irreducibles. The functional $M$ is a
probability measure on classes, and with
$\phi=(1+\sqrt5)/2$ the coefficient bounds give
$-\phi M\le N\le(\phi-1)M$ on nonnegative functions.
By \eqref{eq:quintcubetwist},
\[
 M(\mathbf1_H)=(1+m_\epsilon)/2,\qquad
 N(\mathbf1_H)=n M(\mathbf1_H).
\]
An induced irreducible $\theta$ vanishes on reflections
and lies in $(-2,2]$ on rotations by oddness of $d$.
If $m_\epsilon=-1$ both residues vanish for this
$\theta$. If $m_\epsilon=0$, integrality gives
$-1<m_\theta\le1$, hence $m_\theta=0$ or $1$.
In the second case $2\mathbf1_H-\theta$ has zero
$M$-mass, hence zero $N$-mass as well. In the first
case both $2\mathbf1_H\pm\theta$ are nonnegative
with $M$-mass one and $N$-masses $n\pm n_\theta$.
If $n=0$ use the upper bound, and if $n=-1$ use
the lower bound, to get $|n_\theta|\le\phi-1<1$.
This proves \eqref{eq:quintdihedraltwist}.

For $m_\epsilon=1$ these constraints alone do not
suffice. On the classes of $S_3$ ordered as identity,
transpositions and three-cycles, assign masses
\[
 M=(1/3,0,2/3),\qquad N=(-1/3,0,1/3).
\]
They satisfy the two inequalities and have integral
moments on all irreducibles. Both lines have moments
$(1,0)$, whereas the standard trace $(2,0,-1)$
has moments $(0,-1)$. This is a model for the
residue inequalities only. In particular, no claim
is made that these masses arise from Euler products.
Nor does the order-five restriction alone exclude
these classes. Every solvable Galois extension is
disjoint from $P$ since $A_5$ is simple nonabelian,
so Chebotarev permits every class in such a quotient
alongside either order-five class in $A_5$.

\emph{Uniform rotations and a fivefold exception.}
Suppose $m_\epsilon=1$, so both measures are supported
on $H$. Distribute each class mass uniformly over its
elements and identify $H$ with $\Z/d\Z$. Put
$T=N-nM$. For $n=0$ set $U=T$, and for $n=-1$
set $U=-T$. In either case
\[
 U(H)=0,\qquad -\phi M\le U\le(\phi-1)M.
\]
Indeed in the second case the change is $U=-N-M$,
which interchanges the endpoints. For
$C_j(x)=\cos(2\pi jx/d)$ the induced traces on
rotations are $2C_j$. Thus the moments $U(2C_j)$
are integers.

If $M$ is uniform on $H$, then either $T=0$ or
$3\mid d$ and $U(\{x\})=-C_{d/3}(x)/d$.
To prove this write $f(x)=dU(\{x\})$. By inversion
symmetry and Fourier inversion,
\[
 f=\sum_{j=1}^{(d-1)/2} b_j C_j,\qquad
 b_j=U(2C_j)\in\Z .
\]
Since $f^2+f\le1$ throughout the allowed interval,
orthogonality gives
$\tfrac12\sum b_j^2=d^{-1}\sum_x f(x)^2\le1$.
The inequality is strict since $f(0)$ is an integer
and neither endpoint is rational. A nonzero $f$
is therefore a single cosine with sign minus by
evaluation at zero. If its frequency has order
$e=d/\gcd(j,d)$, its maximum is $\cos(\pi/e)$
by oddness. For $e\ge5$ this exceeds $\phi-1$,
leaving precisely $e=3$. Conversely this frequency
gives admissible masses and integral moments. In
particular uniform rotations force proportionality
whenever $3\nmid d$.

Uniformity cannot be dropped even at $d=5$.
For this prime take $n=0$ and the following masses
on individual rotations, zero on reflections:
\begin{equation}\label{eq:quintdihedralfive}
 M(\{x\})=\frac{1+C_1(x)}5,\qquad
 N(\{x\})=-\frac{C_2(x)}5 .
\end{equation}
The two lines have moments $(1,0)$ and the induced
traces $2C_1,2C_2$ have moments $(1,0),(0,-1)$
respectively. The ratios $N/M$ at $0,\pm1,\pm2$
are $-1/2,\phi-1,-\phi$, respectively, using
$C_1(1)=(\sqrt5-1)/4$ and
$C_1(2)=-(\sqrt5+1)/4$. Thus all the residue bounds
hold, yet $N\ne nM$.

This example survives every finite group surjection
onto this dihedral group at the level of the stated
inequalities and integral moments. Give all elements
above each group element equal shares of its two
masses. These measures remain conjugation invariant
and satisfy the same bounds. For any irreducible
representation upstairs the average of its character
over such a fibre is the trace on the subspace fixed
by the kernel, since averaging the kernel action is
projection onto that subspace. By normality this is
either zero or the entire representation, in which
case the character descends. All moments are thus
integral, and successive uniform lifts agree with
the direct lift by equal fibre sizes. This argument
concerns only characters of finite quotients. It supplies no zero of
an arithmetic function or set of exceptional primes.

\emph{Prime rotation order at least seven.}
In fact for $d=p$ prime, $p\ge7$, the conclusion
of \eqref{eq:quintdihedraltwist} holds even when
$m_\epsilon=1$, without uniformity. We prove that
$U=0$ in the preceding notation. Form the real
symmetric circulant matrices
\[
 G_{ij}=2M(C_{i-j}),\qquad B_{ij}=2U(C_{i-j})
 \qquad(i,j\in\Z/p\Z).
\]
They are integral with diagonals two and zero.
Fourier diagonalization gives eigenvalues
$2pM(\{x\})$ and $2pU(\{x\})$ respectively. Thus
\begin{equation}\label{eq:quintgram}
 G\ge0,\qquad -\phi G\le B\le(\phi-1)G,\qquad
 G^2-GB-B^2\ge0
\end{equation}
in the sense of quadratic forms. If an off-diagonal
entry of $G$ is two then $M$ is concentrated at
zero by primality and $U=0$. The value minus two is
impossible by oddness. All remaining off-diagonal
entries of both matrices belong to $\{-1,0,1\}$.
For $B$ apply the upper bound to the sum and
difference of two coordinate vectors, obtaining
$\pm B_{ij}\le(\phi-1)(2\pm G_{ij})<2$.

\emph{The seven rotations.}
We give a finite integer verification using only
the first and last tests in \eqref{eq:quintgram}.
Write $[t,a]$ for the row
$(t,a_1,a_2,a_3,a_3,a_2,a_1)$ and multiply rows by
cyclic convolution modulo seven. The first test
allows the following triples $a$ for $G$, up to
cyclic permutation:
\[
 (0,0,0),\quad(1,1,1),\quad(1,0,0),\quad
 (-1,0,0),\quad(-1,1,0).
\]
For each the last test allows only $b=(0,0,0)$
for $B$. For reproducibility the complete calculation
is given here. The test computes elementary symmetric
functions of the eigenvalues from their power sums
by Newton's identities (equivalently differentiate
$\prod_i(1+\lambda_i t)$ logarithmically and compare
coefficients). Their nonnegativity is sufficient
because $\prod_i(X+\lambda_i)$ then has no positive
root and all eigenvalues are real.
Precisely, for $u=(u_0,\dots,u_6)\in\Z^7$, with
indices in $\Z/7\Z$, put $u^{*0}=(1,0,0,0,0,0,0)$
and $u^{*i}=u^{*(i-1)}*u$ for $i\ge1$, where $*$
is cyclic convolution modulo seven. Put
\[
 t_i(u)=7\,(u^{*i})_0,\qquad c_0(u)=1,\qquad
 c_i(u)=\frac1i\sum_{j=1}^{i}(-1)^{j-1}c_{i-j}(u)\,t_j(u)
\]
for $1\le i\le7$, and call $u$ Newton-positive
if $c_i(u)\ge0$ for every $1\le i\le7$. The finite
verification determines the set
\[
 \Bigl\{(a,b)\in\{-1,0,1\}^3\times\{-1,0,1\}^3:\
 \begin{array}{l}
 g=[2,a]\ \text{is Newton-positive, and}\\
 g*g-g*[0,b]-[0,b]*[0,b]\ \text{is Newton-positive}
 \end{array}\Bigr\},
\]
and the statements immediately before and after the displayed list of triples
state that it consists of the pairs $(a,(0,0,0))$
with $a$ among the listed triples up to cyclic
permutation.

\emph{The possible Gram matrices for $p\ge11$.}
If $G=2I$ the uniform case applies. Otherwise take
vectors $v_i$ with Gram matrix $G$ in their real
span, and let $L$ be their integral span. This is
a lattice, since coordinates relative to a maximal
independent subset have a common denominator by
inversion of its integral Gram matrix. The cyclic
shift is an isometry of order $p$. Thus the rank
$l$ is $p-1$ or $p$: its rational characteristic
polynomial contains the cyclotomic polynomial of
degree $p-1$, irreducible by Eisenstein after
translation by one.

We give the short lattice argument needed here.
Call the vectors of squared length two roots.
They form a finite set stable under each reflection
$x\mapsto x-(x,r)r$ in a root $r$ by integrality.
Choose a linear functional nonzero on every root.
The positive roots which are not sums of two positive
roots generate all positive roots by successive
decomposition, since the positive values strictly
decrease. These simple roots have pairwise products
zero or minus one: product one would make their
difference a root by reflection, contradicting
simplicity of one of them. They are independent.
Otherwise separate a relation into two nonnegative
combinations with disjoint supports. Their common
vector has squared norm at most zero by the pairwise
products, contradicting positivity of the functional.
They are therefore a lattice basis.

Join simple roots of product minus one. The graph
is connected, since every root lies in one component
by evenness of squared lengths, and the $v_i$ span
and are connected by a nonzero off-diagonal step
modulo $p$. A cycle or a vertex of degree four
contradicts positive definiteness by assigning ones
around the cycle, or two at the vertex and ones on
four neighbors. Two branching vertices are impossible
by assigning twos on the joining path and ones on
the four adjacent off-path neighbors. Each assignment
has squared length at most zero. For a single branch
with arm lengths $a\le b\le c$, positivity requires
\[
       (a+1)^{-1}+(b+1)^{-1}+(c+1)^{-1}>1.
\]
Indeed fix central coefficient one and decrease
linearly along each arm to zero one step beyond its
end. The sum of squared successive differences on
the three arms minus one is the squared length.
Hence $a=1$ and either $b=1$ or $b=2,c\le4$.
The latter has rank at most eight.

Thus the basis is isometric either to the consecutive
differences $e_i-e_{i+1}$ in $l+1$ coordinates,
or to those in $l$ coordinates together with
$e_{l-1}+e_l$, as one verifies from the graph.
The shift is in the group generated by root
reflections. Indeed this finite group (it permutes
the spanning roots) is normal in the lattice isometry
group and acts transitively on choices of positive
systems. To see transitivity, move the vector defining
a second functional in its orbit to maximize its
inner product with the vector defining the first.
Reflection in any simple root of the first system
then shows that the moved functional is positive
on that root. The stabilizer of a positive system
permutes its basis by graph automorphisms, of order
at most two for these graphs. Thus the odd-order
shift belongs to the reflection group.

In the coordinate models the roots have two entries
$\pm1$ and the rest zero by integrality and length.
Their reflections are signed permutations. The
shift has a single $p$-cycle and at most one fixed
coordinate, and changing coordinate signs removes
all signs since its $p$-th power is one. Following
the orbit of $v_0$ and allowing a common sign and
a relabeling by a nonzero step modulo $p$, we get
just
\[
          v_i=e_i-e_{i+1},\qquad
          v_i=e_i+e_{i+1},\qquad
          v_i=e_i-e_* ,
\]
where $*$ is a fixed coordinate in the last case.

\emph{The second form.}
A symmetric circulant
zero-diagonal adjacency matrix of degree $k$ whose
eigenvalues on the sum-zero space lie in
$[-\phi,\phi-1]$ has $k=0$ or $p-1$.
Indeed summing $x^2+x\le1$ on these eigenvalues
gives $k(p-1-k)\le p-1$ by the traces of the
matrix and its square. Since $k$ is even, intermediate
values give at least $2(p-3)>p-1$.

For $v_i=e_i-e_*$, $G$ is the identity plus the
all-ones matrix. Applying \eqref{eq:quintgram}
to differences shows $B_{ij}\in\{0,1\}$ for
$i\ne j$. Thus the observation applies to $B$.
The complete graph is excluded by
$(p-1)/(p+1)>\phi-1$ on constants.

In the other two cases let $T_0$ be the symmetric
operator on the span with $(v_i,T_0v_j)=B_{ij}$.
It exists since the bounds force $B$ to kill the
kernel of $G$, and its spectrum lies in the same
interval. Extend by zero on the orthogonal complement
in the $p$ moving coordinates. It commutes with the
shift, so has constant diagonal $h$. Every integral
combination of the $v_i$ of squared length two has
$T_0$-value zero or minus two, by the even integral
form $B$ and the spectral bounds.

For consecutive differences this applies to every
$e_i-e_j$. Thus $(T_0)_{ij}-h$ is zero or one and
vanishes for consecutive indices. Subtracting $h$
times the all-ones matrix gives an adjacency matrix
unchanged on the sum-zero space, so it is zero by
the observation. Hence $B=0$.
For consecutive sums, alternating addition around
the odd cycle gives $2e_i$ in the lattice for every
$i$. Subtracting these doubles gives consecutive
differences and hence all $e_i\pm e_j$ for $i\ne j$.
Therefore $h\pm(T_0)_{ij}\in\{0,-1\}$.
The case $h=-1$ would force $T_0=-I$, contrary
to the zero diagonal of $B$. Either $T_0=0$ or
$h=-1/2$ and every entry has modulus $1/2$.
In the latter case the trace of $T_0^2+T_0$ is
$p^2/4-p/2>p$, impossible by the spectral bounds.
This completes the proof of proportionality for
all prime rotation orders at least seven.

\emph{Composite rotation orders.}
We can now prove \eqref{eq:quintdihedraltwist} for
every $d$ coprime to $30$, including $m_\epsilon=1$.
In fact for this last case it suffices to prove the
following matrix assertion. For symmetric integral
circulants $G,B$ of size $d$ with diagonals two and
zero satisfying \eqref{eq:quintgram}, one has $B=0$.
The prime argument applies to this formulation as
well: the simultaneous Fourier eigenvalues divided
by $2d$ give inversion-invariant measures $M,U$ with
the stated bounds and masses one and zero, and the
matrix entries give their integral cosine moments
with the factor two. The case $d=1$ is immediate.

Argue by induction and let $d$ be composite.
Restricting both matrices to any proper subgroup
of $\Z/d\Z$ preserves circulancy and the first two
bounds of \eqref{eq:quintgram}, hence also the last
by simultaneous diagonalization. Thus $B_{0j}=0$
whenever $j$ does not generate $\Z/d\Z$. Realize
$G$ by vectors $v_i$ as above. The second form on
their span with values $B_{ij}$ is well defined by
the bounds. If the shift has order $d'<d$, the
vectors and both matrices repeat with period $d'$.
Restricting to one period gives the smaller circulant
problem and proves the assertion. We may therefore
assume the $v_i$ are distinct.

Join indices whose distinct vectors have nonzero
inner product. If this graph is disconnected its
components are cosets of the subgroup generated by
the nonzero steps, of index at least seven. Suppose
$B_{0j}\ne0$. Then $j$ generates and the five
vectors indexed by $0,j,2j,3j,4j$ are mutually
orthogonal. On them $G=2I$ and the entries of $B$
off the diagonal belong to $\{-1,0,1\}$. Consecutive
entries have absolute value one. Change vector
signs successively to make those entries minus one.
Two edges of value minus one in a triple force
the third value to be minus one too. Otherwise the
vector with coefficients $1,-\sqrt2,1$ along
the path has Rayleigh quotient at least $\sqrt2$
for $B$, exceeding $2(\phi-1)$. Thus all ten entries
are minus one, giving quotient $-4$ on constants,
below $-2\phi$. This contradiction settles the
disconnected case.

In the connected case the rank is at least nine.
If a prime $q\ge11$ divides $d$, a power of the
shift has order $q$, requiring rank at least $q-1$.
Otherwise $49\mid d$ and a power has order $49$.
It has a primitive forty-ninth root as eigenvalue
and hence requires rank at least $42$: the polynomial
$\sum_{j=0}^6 X^{7j}$ becomes Eisenstein at seven
after translation by one, since modulo seven it is
$(X-1)^{42}$ and its value at one is seven.
The simple-root graph argument above therefore
applies unchanged, with connectedness now by
hypothesis. The odd-order shift is a signed
permutation, and signs can again be removed around
each coordinate cycle since the order is odd.

Only the cycles containing the two coordinates
of $v_0$ matter. If they are the same cycle,
its length is $d$ since the orbit has length $d$.
The distance between the two coordinates generates
$\Z/d\Z$, since otherwise all inner products
between different cosets of the generated subgroup
would vanish. Relabeling gives consecutive sums or
differences. The second-form argument above used
only oddness and size at least seven for these
models, so $B=0$.

If the coordinates are in different cycles of lengths
$s,t$, their least common multiple is $d$ and
$\gcd(s,t)=1$. Indeed a step giving a nonzero
inner product must be divisible by $s$ or $t$,
so connectedness forces the gcd condition. Changing
one cycle's signs if necessary, the orbit consists
of all $v_{ij}=e_i-f_j$ by the Chinese remainder
theorem. A singleton cycle gives the fixed-coordinate
case already proved by the adjacency bound.
Otherwise each row and column is a coset of a proper
subgroup, so the second form vanishes on each of
their spans by induction. Finally
\[
 v_{ij}+v_{kl}=v_{il}+v_{kj}.
\]
Pairing with $v_{ij}$ in the second form kills
every term except the pairing with $v_{kl}$.
This proves the matrix assertion and hence
proportionality for every $d$ coprime to $30$.
For odd rotation orders this range is sharp for
the moment constraints: when three or five divides
$d$, pull back the corresponding example above by
uniform lifting from the smaller dihedral quotient.

\emph{Characters over a quadratic extension.}
Retain $m=1$ and let $K/F$ be any quadratic
extension with character $\epsilon$. For a finite
order Hecke character $\psi$ of $K$ of order $d$,
put $\theta=\Ind_{G_K}^{G_F}\psi$ by reciprocity.
Then
\begin{equation}\label{eq:quintquadraticres}
 n_\theta=n m_\theta
 \quad\text{if}\quad m_\epsilon\ne1
             \quad\text{or}\quad \gcd(d,30)=1 .
\end{equation}
Conjugation by the nontrivial element of
$\Gal(K/F)$ need not invert $\psi$.

In fact let $K$ be the top of any tower of cyclic
extensions of prime degree and write
$\theta_j=\Ind_{G_K}^{G_F}\psi^j$. We work in a
common finite quotient by taking the normal core
of the kernel. Suppose
\[
 t=m_{\theta_0}\in\{0,1,2\},\qquad n_{\theta_0}=nt.
\]
The conclusion holds for all $\theta_j$ if $t\le1$,
and also for $t=2$ if $\gcd(d,30)=1$. In the
quadratic case these two initial conditions follow
from $\theta_0=1+\epsilon$ and
\eqref{eq:quintcubetwist}.

To prove this, construct measures $\mu,\nu$ on
the $d$-th roots of unity whose $j$-th moments
are $m_{\theta_j},n_{\theta_j}$ respectively.
At each contributing prime power take the cosets
fixed by that Frobenius power. For each fixed
coset put a mass at the value of $\psi$ on the
corresponding conjugate of the power in $G_K$.
Use respectively the two weights $M,N$ of
\eqref{eq:quintcubetwist}'s proof, multiplied by
$(s-\beta)(\log q_v)q_v^{-ks}$ for real $s>\beta$.
The sums converge by absolute domination, since
the number of cosets is bounded. By the induced
character formula the moments tend to the indicated
integral residues as $s\downarrow\beta$, by the
cyclic tower argument above. Finite Fourier inversion
gives the limits of the masses themselves. In
particular the two measures are inversion invariant
since their moments are real, and
\[
 \mu\ge0,\qquad -\phi\mu\le\nu\le(\phi-1)\mu .
\]

Mass zero is immediate. For $t=1$ every moment of
$\mu$ is an integer of modulus at most one. If
it is $\pm1$, the corresponding power is this
constant on the support, hence has $\nu$-moment
$\pm n$ with the same sign. For a zero moment
integrate $1\pm\Re(z^j)$ against both measures.
The $\mu$-integrals equal one. The upper bound
when $n=0$ and the lower bound when $n=-1$ force
$|n_{\theta_j}|\le\phi-1<1$, hence vanishing.
For $t=2$ take the two circulants with entries
\[
 G_{ij}=m_{\theta_{i-j}},\qquad
 B_{ij}=(-1)^{-n}(n_{\theta_{i-j}}-n m_{\theta_{i-j}}).
\]
They have diagonals two and zero. Their Fourier
eigenvalues are $d$ times the masses of $\mu$
and $(-1)^{-n}(\nu-n\mu)$ respectively, so
\eqref{eq:quintgram} holds. The matrix assertion
just proved gives $B=0$ when $\gcd(d,30)=1$.

Consequently in any finite Galois quotient with
abelian subgroup $H$ of index two, the relation
holds for every irreducible character if the sign
residue is not one or if $|H|$ is coprime to $30$.
Indeed a nonzero $H$-eigenvector and its translate
by an element outside $H$ span an invariant space,
since the square of that element belongs to $H$.
In an irreducible representation this is the whole
space. In dimension two the resulting basis gives
exactly the induction of the eigencharacter, while
lines are covered by \eqref{eq:quintcubetwist}.
For a longer tower one must still verify both
initial conditions on the permutation character.

\emph{The initial residues over abelian extensions.}
For $K/F$ abelian write $D_0=\Gal(K/F)$.
At $m=1$ put
$X=\{\chi\in\widehat D_0:|m_\chi|=1\}$.
Then $X$ is a subgroup, $\chi\mapsto m_\chi$
on $X$ is a sign character, and
\begin{equation}\label{eq:quintpermmass}
 m_{\theta_0}=
 \begin{cases}|X|&\text{if all these signs are positive},\\
 0&\text{otherwise},\end{cases}
 \qquad n_{\theta_0}=n m_{\theta_0}.
\end{equation}
Indeed the tensor residues are Fourier moments of a
probability on $D_0$ by the same limiting argument.
A moment of modulus one means the character is
constant on its support, giving both assertions
by multiplication. Summing over all characters
gives the regular trace, and the signed assertion
follows from \eqref{eq:quintcubetwist}. Equivalently
the probability is uniform on the coset cut out by
$\chi(x)=m_\chi$ for $\chi\in X$, by Fourier inversion.
For a cyclic cubic extension there are no negative
signs, so the initial mass is one or three.

\emph{Cubic conjugation at mass three.}
Suppose a finite quotient $G$ has an abelian normal
subgroup $H$ of odd order with quotient cyclic of
order three, and take $K$ fixed by $H$. At initial
mass three the class measures $M,N$ downstairs
are supported on $H$ since the permutation trace
is $3\mathbf1_H$. Here we distribute each class
mass equally over its elements. The measures exist
as before: an invariant character of $H$ extends
to $G$ by assigning to a lift $s$ of a generator
any cube root of the character value at $s^3$.
Every other character has orbit of size three
and induces irreducibly, since the distinct
eigenlines are permuted transitively. These give
all irreducibles, by counting three extensions
per fixed character and one degree-three
representation per remaining orbit and summing
squared degrees. Thus all necessary residues
are integral. In particular both measures are
invariant under inversion since all their character
moments are real.

If $M$ is uniform on $H$, then $N=nM$. To prove
this set $U=(-1)^{-n}(N-nM)$ and
$f(x)=3|H|U(\{x\})$ on $H$. Its normalized Fourier
coefficients at fixed characters vanish by the
extensions and \eqref{eq:quintcubetwist}. At any
other character the coefficient equals the integral
$U$-moment of the induction of its inverse, since
the conjugates have equal moments. These coefficients
are unchanged under conjugation and inversion.
A nontrivial character of odd order cannot have
its inverse in an orbit of length three: applying
the conjugation twice would already fix it.
Thus nonzero coefficients come in blocks of six.
But $-3\phi\le f\le3(\phi-1)$ and $f$ has mean
zero, so averaging $f^2+3f\le9$ and using Parseval
bounds the sum of their squares by nine. Only a
single block of six equal signs is possible if any
occur. That would give $f(1)=\pm6$, outside the
interval. This proves the claim.

For $G=C_7\rtimes C_3$ with the generator acting
by squaring on $H=C_7$, the nonuniform possibilities
can be computed exactly. Conjugation and inversion
are transitive on the six nonidentity rotations.
Write $a=M(\{1\})$, $b=U(\{1\})$. The moments of
either induced irreducible against $M,U$ are
\[
         k=(7a-1)/2,\qquad l=7b/2 ,
\]
since a nontrivial line averages $-1/6$ off the
identity. Hence $k\in\{0,1,2,3\}$ and
\[
 -\phi(2k+1)\le2l\le(\phi-1)(2k+1),\qquad
 -\phi(6-2k)\le-2l\le(\phi-1)(6-2k).
\]
Intersecting these intervals for each $k$ leaves
only $(1,-1)$ and $(2,1)$ with $l\ne0$.

The first possibility extends to every semidirect
product of a nontrivial finite abelian group $H$
by a cyclic group of order $d\ge3$ acting freely
on the nontrivial characters. With $u_H$ uniform
on $H$ and $\delta_1$ the identity mass, take
\[
 M=\frac{\delta_1+(d-1)u_H}{d},\qquad
 N=\frac{u_H-\delta_1}{d}.
\]
The ratio off the identity in $H$ is $1/(d-1)$
and at the identity it is
$-(|H|-1)/(|H|+d-1)$, both within the bounds.
The quotient lines have moments $(1,0)$ and
every orbit induction has moments $(1,-1)$ by
restriction to $H$. These exhaust the irreducibles
by the same dimension count. Consequently the
failure of proportionality at larger initial mass
is possible for the finite moment constraints even
with the conjugation symmetry imposed. These
examples do not establish such residues for the
arithmetic products.

\paragraph{The comparison can be confined to order five.}
Keep $P,D,\iota,u$ and $\mathcal I_1(D/F)$ as in
\eqref{eq:adjquint}. Assume the split second moment
condition \eqref{eq:twoindmass}, but do not use induction over the sextic field. We show that the
following conclusions hold without an adjoint comparison.
\begin{enumerate}
\item The quintic transfer has a finite match $T$ of
projective image $A_4$ and projective kernel $G_P$.
The normalized split second moment tends to four.
\item Outside finitely many places the eigenvalue ratio
of $\pi_v$ has order exactly $\ord(p(\Frob_v))$.
For orders other than five we have $e_v=0$.
At order five the only possibilities are $e_v=0$
and $|e_v|=\sqrt5$.
\end{enumerate}
Consequently in \eqref{eq:adjquint} one may sum only
over absolute degree-one primes of projective order five,
with the split moment condition retained. The latter
condition is necessary for a match of the specified
projectivization.

\emph{Excluding a pair.}
The argument for \eqref{eq:twoindmass} over $D$ alone
gives a finite $T$ on $H$ abelian on $N$, with
$G,H,N,p$ as above. Pass to a finite quotient by the
normal core of $\ker T\cap N$, retaining these letters
for the groups. Put $T|_N=\lambda_1\oplus\lambda_2$.
The unordered pair of characters is $G$-invariant.
Indeed the split-prime argument used for the scalar
character above gives equality of the conjugate traces
on all of $N$, hence equality of character multisets.
The action on this pair factors through $A_5$, which
has no quotient of order two. Each line character is
therefore invariant separately. If they are distinct,
their two eigenspaces are $H$-stable and $T$ is a
pair.

Suppose $T=\eta_1\oplus\eta_2$ on $H$. For an element
$a\in A_5$ fixing a letter, choose a coset representative
$x$ for that letter. For $p(g)=a$ put
\[
              X(g)=|\tr T(x^{-1}gx)|^2 .
\]
The value is independent of the fixed letter. Indeed
Chebotarev realizes the class of $g$ at good primes,
and all degree-one places over such a prime give the
same trace $b_v$. Conjugation permutes the fixed cosets.
Thus $X$ is a class function on these fibres, giving
$|b_v|^2$ there. If the restrictions to $N$ are distinct,
averaging over the fibre $gN$ gives two, since the cross
terms average a nontrivial character of $N$. There are
$1+15+20=36$ elements fixing a letter. Their contribution
alone to the second moment of $b_v$ is $72/60>1$,
contrary to Lemma~\ref{lem:means}.

If the restrictions agree, $\eta_1/\eta_2$ factors
through $A_4$, hence through $A_4/V_4$ since the three
involutions are conjugate and the product of two
distinct ones is the third. Thus $X(g)=4$ over the
identity and all fifteen involutions. Already
$64/60>1$, again impossible. This excludes a pair
and proves that $T|_N$ is scalar. The projective map
from $A_4$ is faithful: a nontrivial normal subgroup
contains $V_4$ (the conjugates of a three-cycle and
their inverses generate $A_4$), and a cyclic projective
image would make $T$ reducible by diagonalizing one
lift. The scalar restriction gives the asserted limit
four by Chebotarev.

\emph{Eliminating scalar values at order five.}
The representation $\pi$ has no solvable match.
Otherwise restriction of such a match to $H$ would
give $T$ by the power rule and Chebotarev over $D$.
Its projective kernel would contain $N$, so its
projective image would be a solvable quotient of
$A_5$, necessarily trivial, contrary to faithfulness
on $A_4$. Thus the first four symmetric powers are
cuspidal by the proof of Theorem~\ref{thm:interval}:
a quadratic self-twist gives a solvable match by
Corollary~\ref{cor:selftwist} since we have
\eqref{eq:infty}, and the cyclic cubic and quadratic
exceptions there likewise give solvable matches.

At orders one, two and three a fixed letter identifies
the ratio order from $T$. At order five the fifth
powers are scalar, so the ratio has order one or five.
All good roots are therefore unitary, since their
product has modulus one. Put $x_v=|b_v|^2$. The good
trace of $U=\Sym^4\pi\otimes\omega^{-2}$ is
$x_v^2-3x_v+1$, by the recurrence for
\eqref{eq:fourmom}. Let $V$ be the weak induction from
$D$ of a nontrivial character of $A_4/V_4$ read by
reciprocity. Its good trace on orders $1,2,3,5$ is
$5,1,-1,0$ by \eqref{eq:fiveandsix}, and all its good
roots have modulus one. Consequently
\begin{equation}\label{eq:quintscalar}
 b_v(U)-b_v(V)=5\,\mathbf1_{\{\ord(p(\Frob_v))=5,\ x_v=4\}} .
\end{equation}
Indeed for a primitive fifth root ratio the two possible
values of $x_v$ solve $x^2-3x+1=0$.

The trace of $U$ has mean zero by \eqref{eq:Catalan}
through $M_2$, since bounded roots make the higher
powers negligible. The trace of $V$ has mean zero
by Chebotarev, as $5+15-20=0$. Thus the right side
of \eqref{eq:quintscalar} has mean zero, and so does
its square. By the prime orthogonality calculation
of Proposition~\ref{prop:two}, the latter mean is the
sum of squares of the differences of cuspidal
multiplicities in $U$ and $V$. Hence the two sums
coincide and \eqref{eq:quintscalar} vanishes outside
a finite set. This proves the remaining assertions,
since the two roots of $x^2-3x+1$ differ by $\sqrt5$.

The two choices at order five have the same total
mass. In fact the first moment of $x_v$ leaves
$1-(4+20)/60=3/5$ for the two values together,
on a set of mass $24/60$. Their sum is three, so
each occurs on a set of mass $1/5$. These two
marginal frequencies do not decide whether the
choice follows the two Frobenius classes.

\paragraph{A virtual character tested only at order five.}
Retain the quintic weak induction and
\eqref{eq:twoindmass}. We need not prescribe which
of the two assignments is to hold. A match with
projective field $P$ exists if and only if there
are a finite Galois extension $M/F$ and an integral
virtual character $t$ of $\Gal(M/F)$ such that
\begin{equation}\label{eq:quintvirtualfive}
 \liminf_{\delta\downarrow0}\delta
 \sum_{\substack{f_v=1\\ \ord(p(\Frob_v))=5}}
 \big|\,|b_v|^2-1-t(\Frob_v)\big|
                    (\log q_v)q_v^{-1/2-\delta}<\infty .
\end{equation}
We omit the finitely many bad places as usual.
There is no dimension condition on $t$ and no
condition at split primes beyond the standing split
moment. Necessity follows by taking the adjoint
of a finite match.

For sufficiency inflate $t$ to $G=\Gal(MP/F)$,
with quotient map $p:G\to\Gal(P/F)$ and kernel $N$.
Write $\zeta$ for a primitive fifth root and set
$\alpha=1+\zeta+\zeta^{-1}$,
$\alpha'=1+\zeta^2+\zeta^{-2}$.
For every $g\in G$ projecting to order five,
$t(g)$ must be $\alpha$ or $\alpha'$. Otherwise
the preceding ratio calculation gives a fixed
positive discrepancy on its conjugacy class.
By Chebotarev \cite[Theorem~8.31, p.~147]{ANT}
this class has positive prime density, unchanged
by removing primes of higher absolute degree,
whose reciprocal norms are summable. Its reciprocal
norm sum diverges, contradicting convergence in
\eqref{eq:quintvirtualfive} at some $0<\delta<1/2$.

Fix $x$ of order five in the quotient. The average
of $t$ over $p^{-1}(x)$ is a virtual character
value at $x$: on each actual constituent, averaging
over $N$ projects onto the $N$-invariant subspace,
and the quotient acts on that subspace. If the
fraction taking value $\alpha$ is $q$, we obtain
\[
  1+q(\zeta+\zeta^4)+(1-q)(\zeta^2+\zeta^3)
                =\sum_{j=0}^4 m_j\zeta^j,
             \qquad m_j\in\mathbf Z ,
\]
where $m_j$ are the signed multiplicities on the
cyclic group generated by $x$. The only rational
relation among these five powers is generated by
their sum, since translating the fifth cyclotomic
polynomial by one gives an Eisenstein polynomial
at five. Comparing the constant and linear
coefficients gives $1-q=m_0-m_1$. Thus $q=0$ or
$1$, and the value is constant on the whole fiber.
Moreover the average at $x^2$ is obtained by
$\zeta\mapsto\zeta^2$, so it is the other value.
As squaring exchanges the two conjugacy classes
of order five, the assignment on all these fibers
is exactly $u$ or its conjugate $u'$.

The chosen character now satisfies \eqref{eq:adjquint}:
the order-five sum is the given one and at the
other orders the discrepancies vanish outside a
finite set. For $u'$ use the embedding obtained
by conjugation by an odd permutation as described
below. This proves sufficiency. Once the match
exists, the order-five comparison is exact outside
a finite set. The argument uses integrality only
after taking invariants. An arbitrary assignment
of the two values as a class function need not
satisfy that condition. Producing a virtual
character with \eqref{eq:quintvirtualfive} from
the split moment alone remains open here.

\paragraph{A single joint test on a compact group.}
There is a version of \eqref{eq:quintvirtualfive}
requiring only one condition on a nonnegative prime sum. Keep
the same arithmetic hypotheses. Suppose a compact
Hausdorff group $K$ has a continuous surjection
$p_K:K\to\Gal(P/F)$ and Frobenius elements $k_v$ at good
absolute degree-one primes of projective order
five, projecting to the indicated Frobenius classes.
Let $t$ be an integral virtual character of
finite-dimensional continuous unitary representations
of $K$. Require the bound \eqref{eq:quintvirtualfive}
with $t(k_v)$ in place of $t(\Frob_v)$.

Let $C_5$ be the union of the two classes of order
five. For an actual representation of dimension
three, $C_5$ may instead be either one of them
in the following condition only. Put
\[
       D(k)=\mathbf1_{C_5}(p_K(k))
                  |t(k)^2-t(k)-1|^2 .
\]
It suffices that, for Haar probability $\mu_K$,
\begin{equation}\label{eq:quintcompacttest}
 \int_K D\,d\mu_K\le
 \limsup_{s\downarrow1}\frac1{L_s}
       \sum_{\substack{f_v=1\\ \ord(p(\Frob_v))=5}}
                         D(k_v)q_v^{-s}.
\end{equation}
In particular, if the Frobenius elements in Hypothesis~\ref{hyp:lg}
also project under $p_K$ to the prescribed classes
at these primes, use $t=|\tr\rho|^2-1$, the
character on trace-zero endomorphisms. Then (L1)
makes the discrepancy zero, and (L2) gives
\eqref{eq:quintcompacttest} as follows. Applied to the indicator of
$p_K^{-1}(C_5)$, (L2) gives mean $|C_5|/60$
by invariance of Haar probability. The prescribed
degree-one primes in these classes already supply
that entire mean by Chebotarev
\cite[Theorem~8.31, p.~147]{ANT}, since higher-degree
primes have summable reciprocal norms. Thus all
additional Frobenius elements in this inverse image have mean
zero in the sense of their indicator. They do not
affect the mean of the bounded continuous class
function $D$, to which (L2) also applies.
Here the projection need only
be prescribed at order five. The projection itself
is not part of that hypothesis.

Indeed the right side of \eqref{eq:quintcompacttest}
vanishes. At these primes $|b_v|^2-1$ is one of
$\alpha,\alpha'$ outside finitely many exceptions,
and $t$ is bounded. Factoring the quadratic thus
bounds $D(k_v)$ by a fixed multiple of the absolute
discrepancy. The weighted hypothesis gives convergence
of its reciprocal norm sum as before. Since $D$
is continuous and nonnegative it vanishes everywhere:
any nonempty open subset has positive Haar measure
by a finite covering by translates. In the exact
comparison case it would likewise suffice that the
conjugates of the relevant Frobenius elements after finite
deletions be dense over $C_5$.

Fix $x\in C_5$, a lift $g$, and $N=\ker p_K$.
The function $n\mapsto t(gn)$ on $N$ takes only
the two stated values. Their Haar proportions
are rational. In fact continuity and compactness
give an identity neighborhood $U$ in $N$ such
that $t(gnu)=t(gn)$ for all $n\in N,u\in U$:
cover $N$ by finitely many neighborhoods on each
of which one such $U$ works, then intersect
the corresponding identity neighborhoods.
The subgroup generated by $U$ is open of finite
index, and the function is constant on its cosets.
Normalized Haar integration on $N$ therefore gives
rational proportions. Averaging each representing
matrix over $N$ projects onto its invariant vectors
by translation invariance, so the cyclic multiplicity
calculation of \eqref{eq:quintvirtualfive} applies
unchanged. It forces constancy of $t$ on each fiber $gN$.
If $C_5$ is the union of both classes,
squaring again gives the opposite value on the
second class.

For an actual representation of dimension three
the calculation gives more. If the constant is
$\alpha$, the five multiplicities on the invariant
subspace are $(1,1,0,0,1)$ plus a common integer.
For $\alpha'$ they are $(1,0,1,1,0)$ plus a common
integer. Nonnegativity and dimension at most three
force the integer to be zero. Hence all vectors
are $N$-invariant, and the representation factors
through $\Gal(P/F)$. Its value on the other class
is forced by squaring even when $C_5$ is
only one class. In either case the original bound
on both classes now gives \eqref{eq:adjquint} for
one assignment, proving the match. Conversely a
match with projective field $P$ supplies these
data on $\Gal(P/F)$ itself with its adjoint
representation. This does not construct the
required joint Frobenius elements from the split moment.

\paragraph{A numerical gap for the joint test.}
In \eqref{eq:quintcompacttest} one may allow an
additive error strictly less than $2/5$ on the
right when $C_5$ is the union of both classes. For
$t=|\tr\rho|^2-1$ with $\rho:K\to U(2)$ one
may instead take $C_5$ to be just one class with additive
error strictly less than $1/5$. These thresholds
are sharp for forcing vanishing of the Haar integral.

For the first assertion put $V=t^2-t-1$.
The function $V\overline V$ is an integral virtual
character by tensor products and duals. As before,
averaging over $N$ gives an integral virtual
character on $A_5$. Its two order-five values
$A,B$ are nonnegative, and are exchanged by
$\zeta\mapsto\zeta^2$. Since each element is
conjugate to its inverse, the multiplicities on
a cyclic subgroup agree in inverse pairs by
finite Fourier inversion. Thus $A,B$ have the
form $a+b\alpha,a+b\alpha'$ with integers $a,b$.
Their product $a^2+ab-b^2$ is an integer, and if
either vanishes both do. Otherwise $A+B\ge2$ by
the arithmetic-geometric mean inequality. Each
class has mass $1/5$, so the integral is zero or
at least $2/5$. The prime side is zero by the
weighted comparison.

For the adjoint assertion let $L$ be the projective
image of $\rho$, realized by conjugation on trace-zero
Hermitian matrices as a compact subgroup of $SO(3)$.
This action preserves the trace inner product, has
scalar kernel, and preserves orientation by path
connectedness of $U(2)$, seen by diagonalization.
The image $L_N$ of $N$ is closed and normal in $L$.
Since $L/L_N$ is a quotient of the simple group
$A_5$, either $L_N=L$ or $L/L_N\simeq A_5$.

In the former case every fiber projects with Haar
probability onto $L$. On $L$, $t$ is the rotation
trace and $V$ is the character of the action on
the trace-free symmetric square of the complexified
rotation space. Indeed at eigenvalues $1,z,z^{-1}$
the latter trace is $1+z+z^{-1}+z^2+z^{-2}=V$.
Hence $A=B=\int_L|V|^2\ge1$, since averaging the
action on its endomorphisms projects onto a space
containing the identity. In the latter case $L$
must be finite. To see this, if $L$ were infinite,
compactness would give nonidentity rotations tending
to the identity, with axes converging along a
subsequence. Taking powers with angles approaching
any prescribed angle gives the full circle of
rotations about the limiting axis.

This connected
circle lies in $L_N$ since the quotient is finite.
If $L$ preserves the axis as a line it is solvable,
as the subgroup preserving its orientation is
abelian of index at most two. Otherwise $L_N$
contains circles about two nonparallel axes and
also about a third axis independent of both, by
rotating the second around the first. Their product
contains a neighborhood of the identity by the
inverse function theorem: the three derivatives
are the independent skew matrices of cross product
with the axis vectors. Thus $L_N=SO(3)$ by
connectedness, since each rotation is joined to
the identity along its own circle. Both cases
contradict the quotient.

Lemma~\ref{lem:classification} now gives $L\simeq A_5$
and $L_N=1$. Both order-five traces then satisfy
the quadratic, so $A=B=0$. This proves the claimed
gap for either single class. For sharpness take
$K=A_5\times\widetilde A_5$ with projection to the
first factor and the two-dimensional representation
of the second, the inverse image in $SU(2)$ of
the icosahedral rotation group. Then $L_N=L$ and
the values of $V$ on orders $1,2,3,5$ are
$5,1,-1,0$, giving $(25+15+20)/60=1$ for both
fiber averages. The second coordinate of each
order-five rotation can even be chosen independently
to give either required adjoint value. Thus the
integral can equal the indicated threshold with
zero prime discrepancy. This example concerns
this criterion alone and makes no assertion of
nonexistence of a match.

\paragraph{One mixed trace and the information in products of rotations.}
Under the same quintic and split moment assumptions
there is a criterion using only rotations. Write $W$ for
the trace-free symmetric square of the rotation
representation, with character $w$, and $Z$ for
the five-dimensional representation of $A_5$ with
character $z$ above. For example take the permutation
action on the six subgroups of order five minus
the constants. Each involution fixes two such
subgroups by counting the five involutions in
each normalizer, a three-cycle fixes none, and
a five-cycle fixes one. Thus $z$ has the indicated
values and squared norm $(25+15+20)/60=1$.

At every good absolute degree-one prime, outside
a fixed finite set, pair each representative $g$
of its Frobenius class in $A_5$ with a rotation
$R_{v,g}$ of trace $|b_v|^2-1$. Such rotations
exist by the ratio calculation. Let $K$ be the
closed subgroup of $A_5\times SO(3)$ generated
by the pairs. Its first projection is onto by
Chebotarev. Write $p_1,p_2$ for the projections.
For every choice of rotations we have
\[
 w(R_{v,g})=z(g),\qquad
 \lim_{s\downarrow1}\frac1{L_s}
   \sum_{f_v=1}w(R_{v,g_v})\overline{z(g_v)}q_v^{-s}=1,
\]
where $g_v$ is any one representative per prime.
Indeed the first equality is \eqref{eq:quintscalar}
after finite deletion, and the second is the
character norm by Chebotarev.

The criterion for a match with projective field
$P$ is that one can choose the finite deletion and
the rotations so that
\begin{equation}\label{eq:quintmixedhaar}
            \int_K(w\circ p_2)\overline{(z\circ p_1)}
                          \,d\mu_K>0 .
\end{equation}
In fact this integral is zero or one. Averaging
on $\operatorname{Hom}(Z\circ p_1,W\circ p_2)$
projects onto the intertwining space, whose
dimension is the integral. Since $Z\circ p_1$
is irreducible and both dimensions are five, a
nonzero intertwiner is an isomorphism and is
unique up to scalar. The representation $W$ is
faithful: a rotation with eigenvalues $1,x,x^{-1}$
has $x$ among its five eigenvalues on $W$.
Consequently $\ker p_1\subseteq\ker p_2$ in the
nonzero case. Thus $K$ is the graph of a homomorphism
$A_5\to SO(3)$, necessarily injective since $Z$
is faithful. The rotation trace on the two classes
of order five then has the two opposite assignments
under squaring, giving \eqref{eq:adjquint} for one
choice of embedding. Conversely a match supplies
its projective rotation representation on $A_5$,
by unitarizing and acting on trace-zero Hermitian
matrices. Its graph gives the required choices
and integral one.

An explicit equivalent criterion for the chosen
rotations is as follows. For each $g$ fix a reference rotation $S_g$
from its rotations, with $S_1=1$ since trace three
forces the identity. Choose any generating set
$D$ of $A_5$. Require
\[
 w(R_{v,g}S_g^{-1})=5\quad\text{for all rotations},
 \qquad
 w(S_g S_d S_{gd}^{-1})=5\quad(g\in A_5,\ d\in D).
\]
A unitary matrix of size five with trace five is
the identity, so faithfulness of $W$ gives
$R_{v,g}=S_g$ and $S_{gd}=S_g S_d$. Every group
element is a positive word in the generators,
since their inverses are positive powers. Iterating
the second identity starting at $1$ and at $g$
therefore gives $S_{gh}=S_gS_h$ for every $h$.
This proves the graph property, and the converse
is immediate. The first condition still ranges over
all the retained primes.

The individual prime identities alone cannot
imply \eqref{eq:quintmixedhaar} for specified
rotations. Choose two primes in the same order-five
class and use the same representative $g$ at both.
Choose different rotation axes, retaining each
prescribed trace. Their quotient is nonidentity
over the identity of $A_5$. Thus the integral is
zero although the displayed prime mean is one.
One can repeat this on infinitely many disjoint
pairs so that no finite deletion repairs these
choices. The open issue is to obtain coherent
products of rotations from the arithmetic hypotheses.

\paragraph{Comparing one generator with its square.}
For existence we can dispense with the multiplication
table. Fix an element $g$ of order five and use
only the two classes represented by $g,g^2$.
Let $\mathcal P_1,\mathcal P_2$ be the corresponding
good degree-one primes, with the fixed finite
exceptions in the ratio calculation removed.
Their rotations have angles $2\pi/5$ or $4\pi/5$
in $[0,\pi]$. For $v\in\mathcal P_1$ and
$w'\in\mathcal P_2$ put
\[
   D(v,w')=\min_{R,S}\{5-w(R^2 S^{-1})\},
\]
where the rotation traces are prescribed by
$|b_v|^2-1,|b_{w'}|^2-1$, respectively.
Then $D(v,w')$ is zero for different angles and
exactly four for equal angles.

Indeed squaring interchanges the two angles, so
in the first case take $S=R^2$. In the other case
$R^2,S$ have different angles $a,b$. If $c$ is
the cosine of the angle of $R^2S^{-1}$ and $t$
the dot product of their oriented unit axes, then
\[
    (1+c)/2=
    (\cos(a/2)\cos(b/2)+t\sin(a/2)\sin(b/2))^2 .
\]
For example, write each rotation about $x$ as
$\cos a\,I+(1-\cos a)xx^{\mathsf T}+\sin a\,[x]_\times$
by resolving into the axis and its orthogonal plane,
where $[x]_\times y=x\times y$. In the trace of
the product the mixed symmetric and skew terms
vanish, the two projections give $t^2$ and the
two cross product matrices give $-2t$ by the
vector triple product. Substituting $-b$ for
the inverse gives the formula. Thus
$-1\le c\le\cos(2\pi/5)$, and $c=-1$ is attainable
since $a+b>\pi$. The character $4c^2+2c-1$ is
convex with endpoint values one and zero.
This proves the sharp gap. The minima even hold
simultaneously: fix rotations of the two angles
whose quotient has angle $\pi$. Use these as
the representatives for $S$ and for $R^2$ according
to their respective angles, recovering $R$ by
cubing $R^2$.

For $0<\delta<1/2$ put
$a_v=(\log q_v)q_v^{-1/2-\delta}$, and let
$A_i(X)=\sum_{v\in\mathcal P_i,\,q_v\le X}a_v$. Define
\[
 T_\delta(X)=
  \frac{\displaystyle\sum_{\substack{v\in\mathcal P_1,\ w'\in\mathcal P_2
                      \\ q_v,q_{w'}\le X}}
               a_v a_{w'}D(v,w')}
       {4\sqrt{A_1(X)A_2(X)}} .
\]
Under the standing assumptions a match with
projective field $P$ exists exactly when
\begin{equation}\label{eq:quintpairgap}
       \liminf_{\delta\downarrow0}\delta
                   \liminf_{X\to\infty}T_\delta(X)<\infty .
\end{equation}
The cutoffs precede the limit because each total
mass diverges.

In fact for each fixed $\delta$ we have
$A_1(X)/A_2(X)\to1$. By Chebotarev the two
classes have equal positive density, also among
degree-one primes, since at most $O_F(\sqrt X)$
higher-degree primes have norm at most $X$ and
degree-one primes above completely split rational
primes in a normal closure already dominate this
error by Chebotarev
\cite[Theorem~8.31, p.~147]{ANT} and the elementary
lower bound $\pi_{\mathbf Q}(X)\gg X/\log X$.
Indeed $4^n/(2n+1)\le\binom{2n}{n}
\le(2n)^{\pi_{\mathbf Q}(2n)}$, as each prime power
in the factorial valuation formula adds at most one
to the corresponding prime exponent.
Partial summation with the eventually decreasing
weight gives the ratio: beyond a fixed threshold
the two counting functions bound each other up
to a factor $1+\varepsilon$, and bounded initial
terms disappear by divergence of both weighted sums.

Let $p,q$ be the respective weighted proportions
of the smaller angle up to $X$. The quotient
$T_\delta(X)/\sqrt{A_1(X)A_2(X)}$ equals
$pq+(1-p)(1-q)$. Write $E_i(X)$ for the weighted
error in class $i$ for one of the two assignments,
so the error proportions are $1-p,q$ or $p,1-q$.
Then
\[
 T_\delta(X)=
 E_1(X)\sqrt{A_2(X)/A_1(X)}
 +E_2(X)\sqrt{A_1(X)/A_2(X)}
 -2E_1(X)E_2(X)/\sqrt{A_1(X)A_2(X)}.
\]
If either assignment has finite total error,
the limit is therefore that error. Conversely
on a sequence with bounded $T_\delta(X)$ take
a convergent subsequence of $(p,q)$. The limit
must be $(1,0)$ or $(0,1)$ by the nonnegative
formula above. For the corresponding assignment
both error proportions tend to zero, so the
subtracted term is $o(1)$ times the sum of the
first two terms. Monotonicity gives finite total
error for that assignment. This proves the limit
identity also when both errors are infinite.
Finally choose a sequence of $\delta$ realizing
the finite bound in \eqref{eq:quintpairgap} and
pass to a subsequence with the same assignment.
Multiplying the error by $\sqrt5$ gives exactly
the order-five contribution in \eqref{eq:adjquint}.
Conversely a match leaves only finitely many
errors for one assignment. This comparison
reformulates the needed arithmetic estimate and
does not prove it from the two marginal frequencies.

\paragraph{Pairs with norm ratio tending to one.}
The comparison can be localized. For a sufficiently
small fixed $c>0$ depending on $P/F$, put
\[
 \eta(x)=\exp(-c\sqrt{\log x}),\qquad
 B_v=\{w'\in\mathcal P_2: |q_{w'}/q_v-1|\le\eta(q_v)\}.
\]
Discard a fixed initial segment so that the
denominators below are positive. Under the same
hypotheses a match with projective field $P$
exists if and only if
\begin{equation}\label{eq:quintlocalpair}
 \liminf_{\delta\downarrow0}\delta
 \sum_{v\in\mathcal P_1}a_v
     \frac1{|B_v|}\sum_{w'\in B_v}\frac{D(v,w')}{4}
                                                   <\infty .
\end{equation}
In particular every fixed norm ratio bound greater
than one suffices to contain the required comparisons
after finite deletion.

Indeed for either class the number of primes in
$(x,x+b x\eta(x)]$ is asymptotic to
$b x\eta(x)/(5\log x)$ for each fixed $b>0$,
and likewise for the interval to the left.
Apply \cite[Theorem~1.3, pp.~4--5]{LO} to the
fixed Galois extension $P/F$. Its size condition
holds eventually. The possible fixed exceptional
zero contributes $O(x^{\beta_0})$ with $\beta_0<1$,
and the remaining error at either endpoint is
$O(x\exp(-c'\sqrt{\log x}))$ for some $c'>c$
by choosing $c$ sufficiently small. Both errors
and the $O_F(\sqrt x)$ higher-degree count are
negligible. The main term follows by integrating
$1/\log t$ over the interval, since the class
has size twelve. Endpoint conventions change
the count by at most a bounded amount.

Choose $X_1$ sufficiently large, and define
\[
 X_{j+1}=X_j(1+\eta(X_j)/4),\quad
 I_j=(X_j,X_{j+1}],\quad U_j=I_j\cup I_{j+1}.
\]
The sequence tends to infinity since a bounded
sequence would have increments bounded below.
On $U_j$, $x/X_j$ and $\eta(x)/\eta(X_j)$ tend
uniformly to one, by the defining formula.
The length of $U_j$ is asymptotic to
$X_j\eta(X_j)/2$. Thus every first-class prime
there is compared with every second-class prime there, and
the sizes of both class sets on each of the two
intervals and of each $B_v$ for $q_v\in U_j$
are comparable to $X_j\eta(X_j)/\log X_j$.

Write $p_j,q_j$ for the unweighted proportions
of the smaller angle in the respective classes
on $U_j$. Put $M_j=X_j^{1/2-\delta}\eta(X_j)$.
If $S_\delta$ denotes the sum in
\eqref{eq:quintlocalpair} before multiplication
by $\delta$, then
\[
 \sum_j M_j\big(p_jq_j+(1-p_j)(1-q_j)\big)
                                           \ll S_\delta .
\]
In fact each pair in the indicated intervals occurs
at most twice and $a_v\asymp(\log X_j)X_j^{-1/2-\delta}$
there, uniformly for $0<\delta<1/2$. The expression
in parentheses is the fraction of pairs with equal
angles. It is at least $(1-|p_j-q_j|)/2$, since
$2p_jq_j+2(1-p_j)(1-q_j)-1=(2p_j-1)(2q_j-1)$
or, directly, for $p_j\ge q_j$ the difference
after doubling is
$(1-p_j-q_j)^2+(p_j-q_j)(1-p_j+q_j)$,
and the other case is symmetric. The number
$1-|p_j-q_j|$ is the smaller sum of the two
class error proportions for the two assignments.

If $S_\delta$ is finite for even one fixed
$\delta<1/2$, then $M_j\to\infty$, so the
minimizing assignments have error proportions
tending to zero. They are eventually identical:
the common interval $I_{j+1}$ contains a fixed
positive fraction of each class in either interval,
and opposite assignments would count every prime
there as an error in one interval or the other.
Fix this eventual assignment. The choices were
unweighted and hence independent of $\delta$.
For every $0<\delta<1/2$ the weighted error on
each late interval is at most a constant times
$M_j(1-|p_j-q_j|)$. Summing bounds the total
error by $O(1+S_\delta)$ uniformly, including
the fixed initial intervals. Thus
\eqref{eq:quintlocalpair} implies \eqref{eq:adjquint}
for this assignment. Conversely a match gives
only finitely many errors, and each fixed prime
lies in only finitely many of the neighborhoods
$B_v$ since their lower endpoints tend to infinity.
Hence the displayed limit inferior is then zero.

\paragraph{At most twelve comparisons per prime.}
We may choose a set $\mathcal B$ of pairs
$(v,w')$ with $v\in\mathcal P_1$ and $w'\in B_v$,
using just the two prime sets and their norms,
such that each prime occurs at most twelve times.
Under the same assumptions the criterion becomes
\begin{equation}\label{eq:quintsparsepair}
        \liminf_{\delta\downarrow0}\delta
         \sum_{(v,w')\in\mathcal B}
                      a_v D(v,w')<\infty .
\end{equation}
The same choice works for every assignment of the
two possible angles at the primes.

We first prove the finite combinatorial assertion
needed here. For all sufficiently large $n$ there
are three perfect matchings between two sets of
size $n$ such that on either side any subset of
size $1\le k\le n/2$ has at least $1.01k$ distinct
neighbors in their union. Choose the matchings
independently and uniformly. With $l=\lfloor1.01k\rfloor$,
the probability on a given side that some $k$-set
has all its neighbors in some $l$-set is at most
\[
 \binom nk\binom nl
      \left(\frac{\binom lk}{\binom nk}\right)^3
 \le \left[(101e)^{0.03}(k/n)^{0.99}\right]^k .
\]
Indeed each image is a uniform $k$-set, and
$\binom nl/\binom nk\le(n/k)^{l-k}$ while
$\binom nk\ge(n/k)^k$ by the product formula.
For $d=l-k>0$, $\binom lk\le(el/d)^d$
by bounding the coefficient in $(1+d/l)^l$
and using $(1+d/l)^l\le e^d$. The function
$(1.01ek/d)^d$ increases up to $d=0.01k$ on
the range in question, giving
$\binom lk\le(101e)^{0.01k}$ also for $d=0$.
The bracket is at most
$(101e)^{0.03}2^{-0.99}<1$ and tends to zero
for fixed $k$. Summing over both sides and $k$
gives $o(1)$ by the geometric majorant, proving
existence. One may fix the first successful triple
in any ordering independent of the angles.

Color the vertices with two colors. If the minority
color has $k$ vertices on one side and $l$ on the
other, renaming sides so $k\le l$, then $k+l\le n$.
At least $(k+l)/500$ edges join unlike colors,
counting repeated edges. Indeed any one matching
gives at least $l-k$ such edges. If this is less
than $(k+l)/500$, the $k$ vertices have at least
$1.01k-l$ neighbors of the other color, which
exceeds $(k+l)/500$ since $k>(499/1000)(k+l)$.
The empty minority case is immediate.

In each sufficiently late $U_j$ use the two
classes as the two sides. Pad the smaller side
to the larger size by duplicating distinct
vertices once, possible since the size ratio
tends to one. Choose the three matchings just
proved, identify duplicates with their originals
and retain each resulting pair only once in
the union over all intervals. This defines
$\mathcal B$. Each prime occurs in at most two
intervals with at most two copies in each and
three incidences per copy, proving the degree
bound. Each retained pair represents at most
twelve original edges.

Fix either of the two global assignments as a
reference. Color each copy by whether its angle
agrees with that reference. An edge joins unlike
colors precisely when its two angles agree,
that is, when $D=4$. Choosing the better of the
reference and its opposite in the padded interval
leaves just the minority count of errors there.
Consequently the number of errors among the
original vertices for that choice is at most
$500$ times the number of unlike edges before
identification. Multiplying by
$(\log X_j)X_j^{-1/2-\delta}$ and summing gives
a bound for the total weighted interval errors
by a constant times the sum in
\eqref{eq:quintsparsepair}, uniformly in $\delta$,
by comparability of weights and bounded repetition.

For one fixed $\delta<1/2$ with finite sum this
forces both class error proportions to tend to
zero, since each class has weight comparable to
$M_j\to\infty$. The overlap argument of
\eqref{eq:quintlocalpair} fixes one eventual
assignment independently of $\delta$. The uniform
bound now gives \eqref{eq:adjquint}. Conversely,
if a match exists, every unlike edge for the
matching assignment touches one of finitely many
errors. The degree bound proves the criterion.

\paragraph{Three comparisons suffice.}
In \eqref{eq:quintsparsepair} we can arrange
that each prime occurs at most three times.
For every sufficiently late $I_j$ write $m_j$
for the smaller of its two prime counts. Form
$2\lfloor m_j/16\rfloor$ groups, distributing
each class as evenly as possible among them.
Since the two counts have ratio tending to one,
each group has eight or nine members of each
class for large $j$. Within each group join all
its primes by a path alternating between classes.
This is possible since the counts differ by at
most one. Every prime has at least one incidence
left before reaching degree three.

In $U_j$ the number of groups is even. Split them
into equal halves and use the three matchings
proved above, now between groups. Realize each
matching edge by a first-class prime of the group
in the first half and a second-class prime of
the group in the other half. Use a fresh prime
for each external incidence at a group. This is
possible even across all intervals: each group
belongs to at most two intervals and needs at most
six such primes, with at least eight available
in either class. All edges satisfy the norm
restriction by construction. The paths, the split
and the matchings can be chosen before any
angles are known.

To verify the error bound, color primes as above
and give each group the color of its first path
vertex. In one interval let $b$ count path edges
joining unlike colors and $e$ count external
edges joining unlike prime colors in that interval's
matchings. At most $b$ groups have both colors.
Thus at most $e+3b$ matching edges join unlike
group colors, since every such edge either joins
unlike prime colors or touches a group with both
colors. Choosing the majority group color leaves
at most
\[
                    18\big(500(e+3b)+b\big)
\]
prime errors in the interval. Indeed each minority
group or group with both colors contributes at most
eighteen vertices. Each path edge is charged in
at most two intervals and each external edge in
one. The uniform weighted bound and stabilization
proof of \eqref{eq:quintsparsepair} therefore
apply without change.

\paragraph{Why degree two fails for arbitrary angles.}
This degree is optimal for a comparison valid
for every assignment of the two angles with
the neighborhoods $B_v$ fixed as above. Given
any such graph of maximum degree two, we produce
angles satisfying \eqref{eq:quintsparsepair} while
both global assignments fail the weighted condition.
This is a statement about the combinatorial
implication only. It does not produce a cusp.

In the dyadic interval $[X,2X)$ with $X=2^j$
consider the vertices of norms in
$[5X/4,7X/4]$. There are $\gg X/\log X$ by
the same fixed-field prime estimate. Every
vertex within graph distance $j^4+1$ of these
vertices still has norm in $[X,2X)$ for large
$j$. Indeed from a vertex of norm in $[X,2X)$
a neighbor has comparable norm in either direction
of traversal, since the ratios tend to one
and the finitely many small vertices have finite
degree. Each step therefore changes the logarithm
of the norm by $O(\exp(-c\sqrt{\log X}))$, also
at a putative first exit. The accumulated change
is $o(1)$, less than the fixed margin at the ends.

Partition every path or cycle component of
the graph into consecutive pieces of lengths
between $j^4$ and $2j^4$ in vertices, leaving
components smaller than $j^4$ whole. For finite
components divide by $j^4$ and distribute the
remainder, and for infinite paths use consecutive
blocks of length $j^4$. Use the preceding distance
estimate with $2j^4+1$ in place of $j^4+1$,
which has the same proof. Thus each piece meeting
the middle interval lies with all its neighbors
in the dyadic interval. Select such pieces until
their total size first reaches $j\sqrt X$.
There are enough vertices, and the excess is
at most $2j^4$. For distinct large $j$ the
selections are disjoint even though the partitions
may differ. Reverse one fixed assignment precisely
on the selected vertices.

Each whole component contributes no boundary edges.
Every other selected piece contributes at most two,
so the number of disagreeing edges in this
interval is $O(j\sqrt X/j^4)$. Even at $\delta=0$
their total weighted contribution is $O(j^{-2})$, summable.
On the other hand the selected vertices contribute
$\gg j^2 2^{-j\delta}$ to the weighted error of
the original assignment. For the opposite choice
there are still $\gg X/\log X$ unselected vertices
in each interval. Both errors therefore fail
\eqref{eq:adjquint}, since even for the first
choice summing over $1/\delta\le j\le2/\delta$
and multiplying by $\delta$ gives a quantity
tending to infinity. This proves the asserted
optimality for angle data.

\paragraph{One extra induction distinguishing the two classes.}
Retain the quintic weak induction, which holds by
\cite[Theorem~1.1(2)]{CompBI}, and the split moment hypothesis of the preceding paragraph. Write $u'$ for
the character obtained from $u$ by interchanging the
two order-five classes. It comes from the embedding
obtained by precomposing $\iota$ with conjugation by
an odd permutation: on the five letters multiplication
by two modulo five is odd and squares the translation
generator under conjugation. Fix a subgroup $C$ of
order five and a character $\lambda$ of $C$ given by
one eigenvalue ratio of $\iota$ on a generator.
By \cite[Theorem~1.1(2)]{CompBI}, this one finite-order character of
$P^C$ has a weak unitary isobaric induction to $F$
of degree twelve. Then the match specified in
\eqref{eq:adjquint} exists if and only if
\begin{equation}\label{eq:quintpositive}
 \limsup_{\sigma\downarrow1}\frac{1}{L_\sigma}
 \sum_{\substack{\ord(p(\Frob_v))=5\\ e_v=0}}
                q_v^{-\sigma}>0 .
\end{equation}
If this fails, the opposite assignment $u'$ gives a
match. In fact either one of the two weak inductions
for $\lambda,\lambda^2$ implies the other. We also
record what can be deduced without exterior square
transfer. In that argument failure of the criterion
gives the opposite assignment outside a set of
Dirichlet density zero. Unless this gives a match,
at some real $1/2<\beta<1$ we have
\begin{equation}\label{eq:quintobstruction}
 \ord_\beta\zeta_D+\ord_\beta\zeta_{D_6}
       \ge 2\ord_\beta\zeta_F+1,\qquad
 \ord_\beta\zeta_P\ge 4+\ord_\beta\zeta_F .
\end{equation}
Here $D_6$ is again the fixed field of the normalizer
of $C$.

\emph{Extracting the degree-three constituent.}
Let $y$ be the permutation character on five letters
minus one, and $z$ the character of $V$ in
\eqref{eq:quintscalar}, viewed on $A_5$. Their values
on orders $1,2,3,5$ are respectively $(4,0,1,-1)$
and $(5,1,-1,0)$. We have
\begin{equation}\label{eq:quintdecomp}
          \Ind_C^{A_5}\lambda=u+y+z,\qquad uu'=y+z .
\end{equation}
For the first identity the induced character is twelve
at the identity and zero at orders two and three.
At a nonidentity element of $C$ the two fixed cosets
give $\lambda+\lambda^{-1}=u-1$ since the normalizer
acts by identity and inversion. The second identity
follows from the values above and $uu'=-1$ at order
five.

Subtract from the given induction the weak quintic
inductions of the trivial and the nontrivial cubic
character used above, and add the trivial character
over $F$. This virtual sum has good trace $u$ and
degree three. The good roots in each term have
modulus one. By Proposition~\ref{prop:two}'s
orthogonality calculation and Chebotarev, its integral
cuspidal multiplicities $m_\Pi$ satisfy
$\sum_\Pi m_\Pi^2=\|u\|^2=1$. Its degree
forces the unique surviving term to be a positive
degree-three cusp $B$. Cancellation also gives the
full good roots of $u$, since the finite character
identity holds on every power and power sums determine
the characteristic polynomial.

Put $A=\operatorname{Ad}\pi$, cuspidal as above.
At a good prime its trace $a_v=|b_v|^2-1$ equals
$u$ or $u'$ at Frobenius. In each case its roots
are determined by this trace since they have the
form $1,r,r^{-1}$. The squared trace difference
between $A$ and $B$ is five on the disagreement
set and zero elsewhere. If $A\simeq B$ then
\eqref{eq:adjquint} holds. Otherwise the mean square
difference is two by prime orthogonality. The
disagreement set thus has mass $2/5$, the whole
mass of the order-five primes. This proves
\eqref{eq:quintpositive} as a criterion and gives
the density assertion. Replacing $\lambda$ by
$\lambda^2$ exchanges $u$ and $u'$, so when both
inductions exist at least one criterion holds.

\emph{Recovering the other induction.}
For this step we need only the two quintic inductions
and one degree-twelve induction. In particular the
split moment plays no role. Subtract the trivial line
from the quintic permutation induction. The result
is a cusp $R$ of degree four by the same integral
multiplicity argument, since the squared norm of $y$
is $(16+20+24)/60=1$. Likewise $V$ is cuspidal
since $(25+15+20)/60=1$.

Apply H.~Kim's Theorem~A in the form stated in
\cite[\S1, p.~1]{ARext} to $R$ over the number field
$F$. We require only an isobaric transfer $W$ on
$\mathrm{GL}_6$ outside a finite set, which may include
all places over two and three. Its good roots are
pairwise products of distinct indexed roots of $R$,
hence have modulus one. Each cuspidal constituent is
unitary since its central character has modulus one
on good uniformizers, forcing its real norm exponent
to vanish. For every $g\in A_5$ we have
\begin{equation}\label{eq:quintexterior}
 \tfrac12\big(y(g)^2-y(g^2)\big)=u(g)+u'(g).
\end{equation}
Indeed both sides have values $6,-2,0,1$ in the
order used above. The left side sums the pairwise
products, so the equality also identifies the traces
of all powers at good primes.

Thus $W-B$ has character $u'$ at good primes.
Its squared norm is one by the class interchange.
As before the virtual difference is a single
positive cusp $B'$ of degree three. The isobaric sum
of $B',R,V$ realizes the induction of $\lambda^2$
by \eqref{eq:quintdecomp} with the two classes
interchanged. Starting with $\lambda^2$ gives the
reverse implication since $\lambda^4=\lambda^{-1}$
has the same induction as $\lambda$. This proves
the assertion about the opposite assignment by
the two positive-mass conditions.

Even without either degree-twelve induction, restore
the split moment and the assumptions giving $A$ above.
Then $A$ occurs once in $W$. Indeed its multiplicity
is the prime mean of $a_v\overline{b_v(W)}$ by
Proposition~\ref{prop:two}. Orders one, two and three
contribute $(18+30)/60$, and order five contributes
between $(2/5)(1-\sqrt5)/2$ and $(2/5)(1+\sqrt5)/2$.
The only integer in the resulting interval is one.
The squared norm of $W$ is $(36+60+24)/60=2$, so
the complement is a single degree-three cusp.
Its good roots realize the complementary choice
prime by prime by \eqref{eq:quintexterior}. This
decomposition alone does not identify a fixed choice
of character across primes. Conversely if either
fixed choice holds off a finite set, adding $R,V$
to the respective summands gives both inductions.

\emph{What the quintic permutation induction alone forces.}
For this deduction use only the weak unitary
isobaric induction of the trivial line from $D$, which holds by \cite[Theorem~1.1(2)]{CompBI}.
Construct $R$ and $W$ as above. We claim that there
are two cuspidal representations $\tau_1,\tau_2$ on
$\mathrm{GL}_2$ over $F$ with
\begin{equation}\label{eq:quinttensorpair}
 R=\tau_1\boxtimes\tau_2,\qquad
 \omega_{\tau_1}\omega_{\tau_2}=1,\qquad
 W=\operatorname{Ad}\tau_1\boxplus\operatorname{Ad}\tau_2 .
\end{equation}
The adjoints are distinct cusps. At each good prime
they give the unordered pair belonging to $u,u'$.

Indeed the squared norm calculation for $W$ uses only
\eqref{eq:quintexterior}, so $W$ has precisely two
distinct cuspidal constituents of multiplicity one.
Neither is a line. If a Hecke character $\chi$ occurs,
then $\chi^{30}=1$ by the good roots, since every
element of $A_5$ has order dividing thirty and good
values determine a Hecke character. By reciprocity
let $K$ be its cyclic field. Since $A_5$ is perfect,
$P\cap K=F$. By Chebotarev the prime inner product
of $W$ with $\chi$ is zero, since on the product
group the first factor has average
$(6-30+24)/60=0$. This contradicts multiplicity one.

Apply \cite[Theorem~1.1, p.~2]{ARext} to the cusp $R$
with noncuspidal exterior square. Case (ii)(c) would
give a line in $W$ by \cite[Proposition~3.3, p.~9]{ARext}.
In case (ii)(d), $R$ has trace zero at good inert
primes of the inducing quadratic extension, since the
induced matrix exchanges the two blocks. In case
(ii)(b) the same holds for $W$ by the induction
identity in the proof of \cite[Proposition~3.2, p.~9]{ARext}.
In either case Chebotarev supplies such primes split
in $P$, where the two traces are four and six.
Only the tensor product case (ii)(a) remains.

Write $\eta=\omega_{\tau_1}\omega_{\tau_2}$.
The determinant of the permutation complement is
trivial, so $\eta^2=1$. Dualizing each two-dimensional
factor gives $R^\vee=R\otimes\eta^{-1}$ at good places.
But $R$ is self-dual there, and any nontrivial
quadratic twist would again contradict the trace
four at split primes of $P$ inert in the quadratic
field. Thus $\eta=1$. The exterior square identity
of \cite[Proposition~3.1(a), p.~8]{ARext} gives
\eqref{eq:quinttensorpair}. Each adjoint contributes
at least one constituent, proving the cuspidality
and distinctness asserted above.

At a good prime remove one root $1$ from each
adjoint. The remaining roots in each must be a
reciprocal pair. At orders $1,2,3,5$ the
four remaining roots of $W$ are respectively
\[
 1,1,1,1;\qquad -1,-1,-1,-1;\qquad \omega,\omega^2,\omega,\omega^2;\qquad
 \zeta,\zeta^2,\zeta^3,\zeta^4,
\]
with $\omega$ a primitive cube root and $\zeta$ a primitive
fifth root of unity. The last list has a unique partition into reciprocal
pairs. This proves the unordered assertion. Under
the earlier split moment and cuspidality assumptions,
$A$ therefore equals one of the two adjoints globally.
The local tensor identities are invariant under
exchanging the factors at any subset of the order-five
primes. Such exchanges need not preserve automorphy.
We still need to identify one global adjoint with
one fixed finite character outside a finite set.

\emph{A split moment from the permutation induction alone.}
Continue with only the quintic permutation induction.
Each factor in \eqref{eq:quinttensorpair} recovers
the same cusp
\[
 V=\Sym^4\tau_i\otimes\omega_{\tau_i}^{-2}
 \qquad(i=1,2).
\]
Indeed we may first unitarize each factor by a norm
twist, which leaves the normalized power unchanged.
At good primes split in $P$ the roots of each factor
are equal by the adjoint description. Thus the traces
of the factor, its adjoint and its symmetric cube
are all nonzero there. None can have a nontrivial
self-twist. Such a twist has finite order by central
characters, and its cyclic field is disjoint from $P$,
so Chebotarev would force a zero trace at some such
prime. This excludes the monomial case (a quadratic
induction admits the corresponding quadratic twist)
and both other exceptions of
\cite[Theorem~3.3.7, p.~178]{KS4}. The different
central twist in that theorem preserves cuspidality.

For an eigenvalue ratio $r$ the normalized fourth
power has roots $r^j$ for $-2\le j\le 2$. The traces
at orders $1,2,3,5$ are therefore $5,1,-1,0$.
The ratio raised to any power has the order of the
corresponding Frobenius power, so the full good
polynomials agree with those of $z$ by power sums.
Strong multiplicity one identifies the two cusps.
This constructs the weak induction of either nontrivial
cubic character in \eqref{eq:quintscalar}, since
their induced characters are complex conjugate and
$z$ is real.

Now let $\pi$ be any unitary degree-two cusp with
cuspidal $A=\operatorname{Ad}\pi$. Then
\begin{equation}\label{eq:quintsplitexact}
 \lim_{\sigma\downarrow1}\frac{60}{L_\sigma}
 \sum_{v\ {\rm split\ completely\ in}\ P}
 |b_v|^2 q_v^{-\sigma}
 =1+3\sum_{i=1}^2
       \mathbf1_{\{A\simeq\operatorname{Ad}\tau_i\}} .
\end{equation}
In fact the regular character $1+4y+5z+3(u+u')$
gives $60$ times the split indicator. Its mean is
one. Pair it with $|b_v|^2-1=b_v(A)$ using the
good traces of $1,R,V,W$. Prime orthogonality as
in Proposition~\ref{prop:two} applies even before
we know temperedness for $\pi$. By
\cite[\S1, p.~178]{KS4} the good roots of $A$
are bounded by $q_v^{2/9}$, and the other side has
unit roots. Thus higher powers in the logarithms
are bounded in total by a constant times
$\sum_v q_v^{-14/9}$. Only the degree-three
constituents of $W$ can contribute, giving the formula.

Consequently \eqref{eq:twoindmass} alone under these
hypotheses forces the limit four and the ratio orders
and order-five alternatives following
\eqref{eq:quintscalar}. This proof requires neither
a transfer of $\pi$ to $D$ nor a prescribed infinite
type. The earlier construction of the finite match
$T$ over $D$ uses in addition the transfer of $\pi$ to $D$, which holds by \cite[Theorem~1.1(2)]{CompBI}.
The formula determines membership in the pair and
leaves the fixed character comparison open.

\emph{The alternative argument without exterior square transfer.}

Suppose $A\not\simeq B$ and let $\mathcal E$ consist
of the good order-five primes with $a_v=u(p(\Frob_v))$.
Choose a common finite exceptional set $S$ including
infinity. Put
\[
 Q=L^S(s,A\times\widetilde B),\qquad
 Y=\frac{\zeta_D^S(s)\zeta_{D_6}^S(s)}{\zeta_F^S(s)^2},
 \qquad \mathcal D L=-L'/L ,
\]
where omitted primes upstairs lie over $S$. The two
permutation characters are $1+y,1+z$, the second
by the fixed-coset count for \eqref{eq:fiveandsix}.
Thus $Y$ represents $uu'$. All of $u,u'$ are real,
and at each prime the chosen trace determines all its
powers as observed above. Consequently for $\Re s>1$,
writing $g_v=p(\Frob_v)$, we obtain
\[
 \mathcal D Q-\mathcal D Y
  =\sum_{v\in\mathcal E}\ \sum_{\substack{j\ge1\\5\nmid j}}
    \big(2+u(g_v^j)\big)(\log q_v)q_v^{-js}.
\]
Indeed $u^2-uu'=u+2$ at order five. Every displayed
coefficient before the logarithm is greater than one.
The calculation is the positive-series argument of
Theorem~\ref{thm:compdescent} with the adjoint traces.

If the series converges throughout $\Re s>1/2$, its
value at $1/2+\delta$ is $O(1/\delta)$ by meromorphy
of the logarithmic derivatives. The first powers
give \eqref{eq:adjquint} for $u'$, hence the opposite
match. Otherwise its abscissa $\beta$ is greater than
$1/2$ and is a pole by the positive-series argument of
Proposition~\ref{prop:realzeros}. It is less than one:
$Y$ is regular and nonzero at one by the simple zeta
poles, and $Q$ is regular and nonzero there since the
cusps differ. Also $Q$ is holomorphic on $(1/2,1)$
by \cite[p.~1 and Theorem~3.1, p.~6]{Thorner}.
Removed factors cause no problem at one by the local
exponent bounds. Positivity gives
$\ord_\beta Y-\ord_\beta Q\ge1$, proving the first
bound in \eqref{eq:quintobstruction}.

Finally $y$ and $z$ have squared norm one by their
listed values. The corresponding Artin products are
$\zeta_D^S/\zeta_F^S$ and $\zeta_{D_6}^S/\zeta_F^S$.
The first has a cuspidal realization by subtracting
the trivial line from the quintic permutation induction
and applying the same norm argument as for $B$.
The second is realized by $V$. Both products are
holomorphic at $\beta$. In the regular character
$1+4y+5z+3(u+u')$, the remaining $u+u'$ is the
induction of the nontrivial quadratic character of
the normalizer of $C$, by the computation at the end
of the proof of Theorem~\ref{thm:compdescent}.
Its product is holomorphic there by Hecke's theorem.
The regular character gives $\zeta_P^S$, and all
removed zeta factors are nonzero and regular at
$\beta$. This proves the second bound.

\paragraph{A single Euler product over the cyclic subgroup field.}
Retain the quintic induction and \eqref{eq:twoindmass},
but do not use either degree-twelve induction.
Put $E=P^C$ and use $\lambda$ as above. We give a
criterion with no automorphy assumption over $E$.
Take $S$ large enough that the order conclusions
following \eqref{eq:quintscalar} hold everywhere off
$S$, and omit all places above $S$ in every product.
For $A=\operatorname{Ad}\pi$ let $A_v$ denote its
good Satake matrix. For $\Re s>1$ put
\begin{align}
 H_i(s)&=L_E^S(s,\lambda^i),\qquad Z(s)=\zeta_E^S(s),
                 \notag\\
 J(s)&=\frac{1}{H_1(s)H_2(s)}
 \prod_{v\notin S}\ \prod_{w\mid v}
 \det\big(1-\lambda(\Frob_w)A_v^{f(w/v)}q_w^{-s}\big)^{-1}.
 \label{eq:quintoneproduct}
\end{align}
All roots have modulus one. The automorphism of $E/F$
induced by inversion in the normalizer permutes its
primes and inverts the character, so $H_i=H_{-i}$.
For the pure assignment $u$ the three characters on
$C$ after twisting are $1,\lambda,\lambda^2$.
For $u'$ they are $\lambda,\lambda^3,\lambda^{-1}$.
Thus the two reference values of $J$ are $Z$ and
$H_1$, respectively.

A match with one of these two projectivizations exists
if and only if $J$ continues meromorphically to a
neighbourhood of the real segment $[1/2,1]$ and
one of the following holds:
\begin{enumerate}
\item $J$ has a pole at one and $Z/J$ has no pole
on the open real interval $(1/2,1)$.
\item $J$ is regular at one and $J/H_1$ has no pole
on the open real interval $(1/2,1)$.
\end{enumerate}
The first case gives $u$ and the second $u'$.
These are conditions on the indicated quotients, so common
zeros are allowed. In the necessary direction one can
enlarge $S$ to remove the finitely many exceptions,
since any change by finitely many good Euler factors
is holomorphic and nonvanishing on $\Re s>0$.

\emph{Proof of the criterion.}
Let $\mathcal E_+$ and $\mathcal E_-$ partition the
order-five primes off $S$ according as the trace
of $A_v$ is $u(g_v)$ or $u'(g_v)$, respectively.
Then with $\mathcal D$ as above,
\begin{equation}\label{eq:quintpositivepair}
 \begin{aligned}
  \mathcal D(J/H_1)&=B_+(s),&\quad
  \mathcal D(Z/J)&=B_-(s),\\
 B_\pm(s)&=\sum_{v\in\mathcal E_\pm}
 \sum_{\substack{j\ge1\\5\nmid j}}
       (3-u(g_v^j))(\log q_v)q_v^{-js}.
 \end{aligned}
\end{equation}
Indeed the numerator product in \eqref{eq:quintoneproduct}
has logarithmic derivative coefficients, after dividing
out $\log q_v$, given by the power trace of $A_v$
times the induced character in \eqref{eq:quintdecomp}
at $g_v^j$. Each orbit of length $f\mid j$ contributes
$f$ fixed cosets, exactly the factor from
$\log q_w=f\log q_v$. At order five the difference
between the two reference coefficients is
$(u-u')(u-1)=3-u$, evaluated at that power.
At all other orders there is no difference. Since
$3-u>1$ at order five, both series have positive
weights.

Already meromorphy at one forces
$m=-\ord_1 J\in\{0,1\}$. Indeed the residues of
the two logarithmic derivatives at one are $m$ and
$1-m$, since $Z$ has a simple pole and $H_1$ is regular
and nonzero by \cite[p.~1 and \S3.1]{Thorner}.
Both residues are nonnegative by the series, and
both are integers. The series with zero residue is
bounded as $s\downarrow1$. In particular its primes
have convergent sum of $(\log q_v)/q_v$.
If $m=1$ these are the errors for $u$, and if $m=0$
they are the errors for $u'$.

For the corresponding quotient in the criterion the
series with zero residue has abscissa at most $1/2$.
Otherwise it has a real pole at its abscissa by the
positive-series argument of Proposition~\ref{prop:realzeros}.
The pole would have positive residue and so would
require a pole of the quotient there, excluded by
hypothesis. Meromorphy at $1/2$ now bounds the series
at $1/2+\delta$ by $O(1/\delta)$. The first powers
give \eqref{eq:adjquint} for the selected assignment,
proving sufficiency. Conversely any match gives the
corresponding reference product outside finitely many
places, as computed above.

In particular, if $J$ and $ZH_1/J$ both continue
meromorphically as above and are holomorphic on
$(1/2,1)$, failure of both matches forces a real zero
of $H_1$ there. Indeed the two quotients in these conditions
are obtained by dividing $ZH_1/J$ and $J$, respectively,
by $H_1$. Such a zero contributes at least twice to
$\zeta_P$, since the cyclic factorization over $E$ is
$\zeta_P^S=Z H_1^2 H_2^2$. This last identity follows
at each unramified prime by multiplying over the five
characters of $C$. No continuation of the new mixed
product beyond absolute convergence is asserted here.

\paragraph{What the untwisted adjoint products determine.}
Continue with the hypotheses of \eqref{eq:quintoneproduct}.
Write $L_A=L^S(s,A)$ and $L_u,L_{u'}$ for the good
Artin products of the two degree-three characters. Put
$Y=\zeta_D^S\zeta_{D_6}^S/(\zeta_F^S)^2$.
By \eqref{eq:quintdecomp} and its conjugate,
\[
          L_u=H_1/Y,\qquad L_{u'}=H_2/Y .
\]
Thus both products are meromorphic and regular and
nonzero at one, without invoking the automorphy of
either character. The same assertions hold for $L_A$
by cuspidality and \cite[p.~1 and \S3.1]{Thorner}.
Set
\[
 C_+=L_A/L_{u'},\qquad C_-=L_u/L_A,\qquad
 R_+=J/H_1,\qquad R_-=Z/J .
\]
The logarithmic derivatives $\mathcal D C_\pm$ have
the same supports as the series $B_\pm$ in
\eqref{eq:quintpositivepair}, with weights $2u(g_v^j)-1$
in place of $3-u(g_v^j)$. Indeed on either support
the difference of power traces is $u-u'$ at the
indicated power. These weights are $\pm\sqrt5$.
Adding twice the old weight gives exactly five.
Consequently for $\Re s>1$,
\begin{equation}\label{eq:quintinteger}
 F_\pm(s):=\prod_{v\in\mathcal E_\pm}
       \frac{1-q_v^{-5s}}{(1-q_v^{-s})^5}
     =R_\pm^2 C_\pm,\qquad
 F_+F_-=\frac{Z^2}{H_1H_2}.
\end{equation}
For the first equality the logarithmic derivative
on the left counts precisely the powers not divisible
by five, with weight five. All products tend to one
as $s$ tends to positive infinity. Each displayed
local quotient has nonnegative integer coefficients
by cancellation of one factor $1-q_v^{-s}$.

This separates two continuation questions. Continuation
of $J$ implies that of both $F_\pm$. Conversely, if
$F_+$ is meromorphic near $[1/2,1]$, then so is $F_-$,
and $J$ continues there if and only if every order
of $F_+/C_+$ on that segment is even. Indeed
$J^2=H_1^2F_+/C_+$. Shrink to a simply connected
neighbourhood avoiding all zeros and poles off the
segment, divide out the finitely many even powers
there, and exponentiate half a holomorphic logarithm
of the resulting nonvanishing function. The choice
of sign is fixed to the right of one. In particular
meromorphy of $F_\pm$ near one alone allows pole
orders $(2,0),(1,1),(0,2)$ there, since both
logarithmic derivatives have nonnegative coefficients
and the product has pole order two. The middle case
prevents meromorphy of $J$. The untwisted identities
give no separate continuation of $F_+$ by this argument.

\paragraph{A test on just one of the two order-five classes.}
Fix the proposed assignment $u$. Its error primes
are $\mathcal E_-$. Choose either one of the two
conjugacy classes $\mathcal C$ of order five.
A match of this assignment exists if and only if
both of the following conditions hold. We first prove this
equivalence directly. Corollary~\ref{cor:quintoneclass} below
then removes the first condition.
\begin{enumerate}
\item $\mathcal D F_-$ continues meromorphically near
$[1/2,1]$, with at most simple poles and rational
residues on the real segment.
\item On the chosen class alone,
\begin{equation}\label{eq:quintoneclass}
 \liminf_{\delta\downarrow0}\delta
 \sum_{\substack{v\in\mathcal E_-,\ f_v=1\\g_v\in\mathcal C}}
              (\log q_v)q_v^{-1/2-\delta}<\infty .
\end{equation}
\end{enumerate}
The first condition follows in particular from
meromorphy of $F_-$, without any parity condition.
A match gives both conditions since the errors are
then finite.

For sufficiency let $\epsilon\sqrt5$ be the value
of $2u-1$ on the other class, with $\epsilon=\pm1$.
In the half-plane of absolute convergence the difference
\[
      \mathcal D C_- -
         \frac{\epsilon}{\sqrt5}\mathcal D F_-
\]
has zero first coefficient on that other class.
It is holomorphic on $\Re s>1/2$ by its remaining
series. Indeed \eqref{eq:quintoneclass} gives convergence
of the indicated first powers at exponents arbitrarily
close to $1/2$. All higher powers and the primes of
absolute degree at least two converge absolutely there,
by comparison on each closed half-plane
$\Re s\ge\sigma_0>1/2$ with
$\sum_p(\log p)p^{-2\sigma_0}$ over rational primes.
Thus at any real $\beta\in(1/2,1]$ the integer residue
of $\mathcal D C_-$ equals $\epsilon/\sqrt5$ times
the rational residue of $\mathcal D F_-$. Both must
vanish. The positive series for $\mathcal D F_-$
therefore has abscissa at most $1/2$, by the same
real singularity argument as before. Its at most
simple pole at the endpoint gives the bound
$O(1/\delta)$ there from the right. Keeping the
first powers proves \eqref{eq:adjquint} on both
classes and gives the match.

More precisely, suppose only the first condition
holds and there is no such match. The positive series
then has a pole at its abscissa $\beta\in(1/2,1]$.
Write $r>0$ for its residue and $t$ for that of
$\mathcal D C_-$. The limits of
$(s-\beta)\sum(\log q_v)q_v^{-s}$ as $s\downarrow\beta$,
over the absolute degree-one error primes on the
classes $2u-1=\pm\sqrt5$, respectively, are
\[
              \frac12\left(\frac r5\ \pm\
                            \frac{t}{\sqrt5}\right).
\]
Indeed the two sums are obtained by taking the sum
and difference of the normalized logarithmic
derivatives after removing terms regular at $\beta$.
Both limits are nonnegative, and neither can vanish
by rationality of $r$ and integrality of $t$.
Thus an obstruction would require errors on both
classes at the same abscissa.

\paragraph{A real zero forced by a failed one-class test.}
Retain the quintic induction and \eqref{eq:twoindmass}.
Assume \eqref{eq:quintoneclass} alone, with no continuation
hypothesis on $F_-$ or $J$. If there is no match for $u$,
then for some $1/2<\beta<1$ and integer $n\ge1$,
\begin{equation}\label{eq:quintsignedzero}
 \operatorname*{Res}_{s=\beta}\mathcal D C_-=\epsilon n,
 \qquad \ord_\beta H_{(3+\epsilon)/2}\ge n,
 \qquad \ord_\beta\zeta_P\ge2n .
\end{equation}
Here $\epsilon$ is the sign on the \emph{untested} class
as above. In particular it suffices to exclude real zeros
in that interval for just the indicated Hecke function.

To see why the sign selects a particular character,
let $B_y$ be the degree-four cusp realizing $y$.
Its construction above uses only quintic induction:
subtract the trivial line from the induction of the
trivial character, then use the squared norm one of
$y$ and the positive degree as in Proposition~\ref{prop:two}.
Likewise $z$ is realized by the cubic character induction
$V$, so $Y$ is holomorphic on $(1/2,1)$.
We have two expressions
\[
 C_-=\frac{H_1}{Y L_A}
     =\frac{L^S(s,A\times B_y)}{H_2}.
\]
Indeed $uy=u'+y+z$ by the character values, including
$-u=u'-1$ at order five. At each power where the trace
of $A_v$ differs from $u$, the multiplier $y$ equals
$-1$. Thus the second quotient has power trace
difference $(\operatorname{tr}(A_v^j)-u(g_v^j))y(g_v^j)
=u(g_v^j)-\operatorname{tr}(A_v^j)$, as required.
The products agree first by absolute convergence.
The Rankin--Selberg numerator is holomorphic on the
interval since the cusps have different degrees
\cite[Theorem~3.1, p.~6]{Thorner}. Removing finite
factors multiplies by polynomials in $q_v^{-s}$.
Together with holomorphy of $L_A$ and the nontrivial
Hecke functions there, this shows that a pole of $C_-$ requires a zero of
$H_2$ of at least the same order, and a zero of $C_-$
requires one of $H_1$. The bound for $\zeta_P$ follows
from $Z H_1^2 H_2^2$.

It remains to produce the residue. Write $U(s),V_0(s)$
for the sums of $(\log q_v)q_v^{-s}$ over $\mathcal E_-$
on the untested and tested classes respectively, now
including all absolute degrees. The latter sum converges
for $\Re s>1/2$ and is $O(1/\delta)$ at $1/2+\delta$
along a sequence tending to the endpoint. Indeed
\eqref{eq:quintoneclass} gives this for degree one, and
the remaining sum is bounded there by
$[F:\mathbf Q]\,\mathcal D\zeta_{\mathbf Q}(1+2\delta)$
by grouping the places over each rational prime.

Put $W=\epsilon\sqrt5(U-V_0)$ and let $\chi_5$ be the
quadratic character modulo five. Raising an element
of order five to the power $j$ preserves its class for
$j\equiv\pm1$, exchanges classes for $j\equiv\pm2$,
and kills the discrepancy for $5\mid j$. Hence
\[
 \mathcal D C_-(s)=W(s)-W(2s)+
                \sum_{j\ge3}\chi_5(j)W(js)\qquad(\Re s>1).
\]
The weight is $\log q_v$ at every power. The tail
converges normally for $\Re s>1/3$ by the geometric
series bound. This first continues $W$ to $\Re s>1/2$,
with the same principal parts as $\mathcal D C_-$.
In particular $W$ is regular at one. Thus $W(2s)$
is regular at $1/2$ and the identity continues $W$
across that point with at most a simple pole.

If $U$ converges throughout $\Re s>1/2$, the identity
$U=V_0+\epsilon W/\sqrt5$ gives the same $O(1/\delta)$
bound along the chosen sequence. Since $|e_v|=\sqrt5$
on the errors and vanishes elsewhere off $S$, this
gives \eqref{eq:adjquint}, contrary to failure.
Otherwise $U$ has a singularity at its real abscissa
$\beta>1/2$ by the positive-series argument of
Proposition~\ref{prop:realzeros}. Regularity at one
gives $\beta<1$. The singularity is a simple pole
with positive residue, which must be $n/\sqrt5$
since $\mathcal D C_-$ has integral residues.
This gives the sign in \eqref{eq:quintsignedzero}.

\begin{singlecor}[Recognition on one class of five-cycles]\label{cor:quintoneclass}
Let $\pi$ be a unitary cusp of type \eqref{eq:infty} and $P/F$ an
$A_5$-extension. Fix $\iota$ and its adjoint character $u$ as in
\eqref{eq:adjquint}. Assume $\mathcal I_1(P^{A_4}/F)$ and the split
second moment condition \eqref{eq:twoindmass}. Choose either class
of five-cycles. Then $\pi$ has a match with the prescribed
projectivization if and only if \eqref{eq:quintoneclass} holds on
that class. No continuation hypothesis on $F_-$ or $J$ is needed.
\end{singlecor}
\begin{proof}
A match leaves at most finitely many errors. Conversely, failure
of the prescribed match under \eqref{eq:quintoneclass} would give
$\ord_\beta\zeta_P\ge 2n>0$ for $1/2<\beta<1$ by
\eqref{eq:quintsignedzero}. Applying \cite[Theorem~1.1, p.~8]{CompAH}
to $P$ rules this out. The same argument excludes the obstruction
in \eqref{eq:quintobstruction} when using the additional induction
there instead of exterior square transfer.
\end{proof}

By \cite[Theorem~1.1(2)]{CompBI}, $\mathcal I_1(P^{A_4}/F)$ holds for every
$A_5$-extension $P/F$. More generally \cite[Theorem~1.1(2)]{CompBI} gives every
permutation induction, so the arguments of this section under failure of a
permutation induction prove implications only; their hypotheses never hold.

We retain the following multiplicity calculations to describe
what follows from the order identities alone, before invoking the
result on Dedekind zeros.

\paragraph{Multiplicity and the sign of the untested class.}
At the same $\beta$ as in \eqref{eq:quintsignedzero}
one has the sharper bounds
\begin{equation}\label{eq:quintsignmult}
 \ord_\beta\zeta_P-\ord_\beta\zeta_F\ \ge\
 \begin{cases}
  2n+(n\bmod 2),&\epsilon=+1,\\
  3n,&\epsilon=-1 .
 \end{cases}
\end{equation}
In particular even a double zero of $\zeta_P$ cannot
account for a failure.

Write $l,m,t$ for the orders at $\beta$ of the good
products of $y,z,u+u'$, respectively. These are
nonnegative integers by the two quintic constructions
and the quadratic character induction used in
\eqref{eq:quintobstruction}. Put $w=l+m$, and write
$a,b,d,k$ for the orders of $L_u,L_{u'},L_A$ and
$L^S(s,A\times B_y)$, respectively. Only $a,b$ may
be negative. The regular character and the two
expressions for $C_-$ give
\[
 \begin{aligned}
 M&:=\ord_\beta\zeta_P-\ord_\beta\zeta_F
        =4w+m+3t,\qquad t=a+b,\\
 d-a&=b+w-k=\epsilon n,\qquad
 a+w=\ord_\beta H_1,\qquad b+w=\ord_\beta H_2 .
 \end{aligned}
\]
For positive sign, $t+2w=\ord_\beta(H_1H_2)\ge n$.
If equality holds, $t$ has the parity of $n$, so
$M=2n+t+m\ge2n+(n\bmod 2)$. Strict inequality
already gives $M\ge2n+2$. For negative sign,
$a=d+n$ gives $t+w=n+d+\ord_\beta H_2$ and hence
\[
 M=3n+3d+3\ord_\beta H_2+w+m .
\]
In particular equality for this sign forces $a=n$,
$b=0$ and $d=l=m=0$.

The order identities and nonnegativity constraints
alone cannot exclude either sign. For negative sign
the equality data just listed give $k=n$. For positive
sign put $w=l=\lfloor n/2\rfloor$, $m=0$, $a=-w$,
$b=d=n-w$ and $k=0$. Then $t=n-2w$, the two Hecke
orders are $0,n$, and the first bound is attained.
These are formal integer solutions only. They do
not assert simultaneous zeros of any of the functions.

\paragraph{Distribution of errors in abelian extensions.}
Suppose again that the one-class bound holds and the
match fails. Let $K/F$ be any finite abelian extension,
write $G=\operatorname{Gal}(K/F)$, and enlarge $S$ by
its ramified places. For $g\in G$ let $U_g$ denote
the part of $U$ with Frobenius $g$ in $K$. The limits
\[
 \mu(g)=\frac{\sqrt5}{n}\lim_{s\downarrow\beta}
                 (s-\beta)U_g(s)
\]
exist and form a probability measure. Every Fourier
coefficient $\sum_g\mu(g)\chi(g)$, for $\chi\in\widehat G$,
belongs to $\frac1n\mathbf Z$. If $r$ of these coefficients
are nonzero, then
\begin{equation}\label{eq:quintabelian}
 \ord_\beta\zeta_{PK}-\ord_\beta\zeta_K\ge3r .
\end{equation}
In particular for $n=1$ the limiting measure is
uniform on a single coset of a subgroup of index $r$,
and this coset is invariant under inversion. Thus
any failure of uniformity on $G$ in this case requires
excess multiplicity at least six.

Indeed $P\cap K=F$ since $A_5$ has trivial abelianization,
so the Galois group of $PK/F$ is $A_5\times G$.
For each $\chi$ twist all the power traces in the
two expressions for $C_-$ by $\chi(\Frob_v)^j$ at
the $j$th power, and call the resulting quotient
$C_{-,\chi}$. In particular the Hecke functions become
\[
 H_{i,\chi}=L_E^S(s,\lambda^i\cdot\chi|_{G_E}),
 \qquad G_E=\operatorname{Gal}(\overline F/E).
\]
Here we inflate $\chi$ to the absolute Galois group
and use reciprocity. Restricting the twist in an
induction follows directly from the fixed-coset
formula, since every conjugate has the same $\chi$
value. The new characters for $i=1,2$ are nontrivial
on $C\times\{1\}$. The quadratic character on the
normalizer giving $u+u'$ likewise stays nontrivial.
The cusps realizing $y,z$ and $A$ remain cuspidal
after twisting by $\chi\circ\det$, since the inverse
twist recovers the original space and the character
is trivial on unipotents. In the Rankin--Selberg
product twist only $A$. Thus all holomorphy assertions
used for the order calculation still hold.

Write
$r_\chi=\operatorname*{Res}_{s=\beta}
                  \mathcal D C_{-,\chi}(s)\in\mathbf Z$.
The tested class and powers $j\ge2$ contribute series
holomorphic near $\beta$, by absolute convergence.
The remaining first powers therefore give
\[
 \epsilon\sqrt5\sum_{g\in G}\chi(g)U_g(s)
     =\frac{r_\chi}{s-\beta}+O(1)
       \qquad(s\downarrow\beta).
\]
The equality up to a holomorphic term extends from
$\Re s>1$ by convergence of $U$ for $\Re s>\beta$.
Finite Fourier inversion now gives the limits,
nonnegative by definition and summing to one since
$r_1=\epsilon n$. The coefficients are
$\epsilon r_\chi/n$. For each $r_\chi\ne0$ this
forces a zero of $H_{2,\chi}$ for positive residue
or $H_{1,\chi}$ for negative residue of order at least
$|r_\chi|$, by the two quotient expressions.
The regular character of $A_5\times G$ is the sum
over $\chi$ of the regular character of $A_5$ tensored
with $\chi$. Removing the trivial $A_5$ summands
subtracts the order of $\zeta_K$. Each remaining
contribution is $4w+m+3t$ with the orders now twisted
by $\chi$, hence nonnegative. For $r_\chi\ne0$ the
calculation of \eqref{eq:quintsignmult} with
$\epsilon n$ replaced by $r_\chi$ gives at least
three. This proves \eqref{eq:quintabelian}.

Finally if $n=1$, the coefficients belong to
$\{0,1,-1\}$ by the triangle inequality. Equality
in modulus occurs precisely for characters constant
on the support. They form a subgroup $B$ of
$\widehat G$. For any support point $g_0$, Fourier
inversion gives
\[
 \mu(g)=|G|^{-1}\sum_{\chi\in B}\chi(g_0g^{-1}).
\]
This is $r/|G|$ on $g_0\bigcap_{\chi\in B}\ker\chi$
and zero elsewhere by character orthogonality.
Since $\chi(g_0)^2=1$ for every $\chi\in B$, inversion
preserves this coset. Moreover the sum over its
complement converges at some real exponent below
$\beta$: by Fourier inversion it continues across
$\beta$ with zero residue and at most a simple pole,
so the positive-series argument excludes abscissa
$\beta$. The case $r=1$ remains possible from these
constraints alone.

\paragraph{A vertical progression forced by a maximal residue.}
Keep the same $\beta,n$ and finite character $\chi$.
For real $\tau$ put
\[
 R(\chi,\tau)=\operatorname*{Res}_{s=\beta+i\tau}
                       \mathcal D C_{-,\chi}(s).
\]
This integer has absolute value at most $n$. If
$\tau\ne0$ and equality holds, then, writing $h$ for
the order of $\chi$, we have
\begin{equation}\label{eq:quintprogression}
 \ord_{\beta+2ihj\tau} H_{(3+\epsilon)/2}
       \ge n\qquad(j\in\mathbf Z).
\end{equation}
Here the imaginary unit in the subscript of the order
is denoted by $i$.
In particular when $n=1$ even one nonreal pole on
this line, for any finite abelian twist, forces
a full progression of zeros of the same untwisted
Hecke function.

For the proof assign to each untested error prime
probability $(\log q_v)q_v^{-s}/U(s)$ for real
$s>\beta$. Let $\mathbb E_s$ denote expectation and
put $X_v=\chi(\Frob_v)q_v^{-i\tau}$. Removing the
tested terms and higher powers as before, now at
$s+i\tau$, gives
\[
 \lim_{s\downarrow\beta}\mathbb E_s X
              =\epsilon R(\chi,\tau)/n .
\]
This proves the bound. If the limit is $c=\pm1$,
then $\mathbb E_s|X-c|^2\to0$ by expanding the square.
Since $|X^k-c^k|\le |k|\,|X-c|$ for every integer $k$,
Cauchy--Schwarz gives
$R(\chi^k,k\tau)=\epsilon n c^k$.
Take $k=2hj$. Both expressions for $C_-$ remain
valid in the open strip, with holomorphic numerators
and denominators there. Thus the same order argument
as at the real point proves \eqref{eq:quintprogression}.

Consequently a bound $o(T)$ for the number of zeros
of this one Hecke function with real part $\beta$
and imaginary part of modulus at most $T$ excludes
all these maximal nonreal residues. For example put
$d=[E:\mathbf Q]$. By
\cite[Theorem~1.1, p.~4, (1.12)]{TZdensity}, for
fixed $E$ and character the count is
$O(T^{81d(1-\beta)})$, with $81$ replaceable by $74$
when $\beta>1-10^{-3}$. Indeed use the ray class
group for the conductor of the finite character
$\lambda^{(3+\epsilon)/2}$ and retain its summand.
The count in that theorem uses a strict lower
cutoff on the real part.

Take $\sigma<\beta$ and
let $\sigma$ increase to $\beta$ at fixed $T$,
using the uniform implied constant. For the
improved exponent take $\sigma\ge1-10^{-3}$
throughout this limit. The lower threshold on $T$
is fixed, and the omitted Euler factors have no zeros
in the open strip. This excludes the progression
when $81d(1-\beta)<1$, or when $\beta>1-10^{-3}$
and $74d(1-\beta)<1$. The estimate does not give
the required sublinear count on the whole interval,
and the real pole itself supplies no nonzero spacing.

\paragraph{Counting the untested errors when $n=1$.}
Write $\mathcal U$ for the primes counted by $U$ and
$\mathcal U_g$ for those counted by $U_g$. There are
two alternatives, distinguished by the poles of $U$
on $\Re s=\beta$.

If the real pole is the only one, then for every
finite abelian $K/F$ as above,
\begin{equation}\label{eq:quintcount}
 \#\{v\in\mathcal U_g:q_v\le x\}
  =\left(\frac{\mu(g)}{\beta\sqrt5}+o(1)\right)
      \frac{x^\beta}{\log x}.
\end{equation}
Otherwise there exist $a>0$, $b\in\{0,a/2\}$ and
$\eta>0$ such that, putting $t_j=b+ja$, we have
\begin{equation}\label{eq:quintwindows}
 \#\{v\in\mathcal U:|\log q_v-t_j|\le e^{-\eta t_j}\}
     \sim\frac{a e^{\beta t_j}}{\sqrt5\,t_j}
                 \qquad(j\to+\infty).
\end{equation}
Outside the union of these intervals for $j\ge0$,
the number up to $x$ is $O(x^{\beta-\eta})$.
All statements remain valid upon restricting to
absolute degree one, decreasing $\eta$ if necessary.

Indeed the frequencies $\tau$ with $R(1,\tau)\ne0$
form an additive subgroup of $\mathbf R$. The phase
$q_v^{-i\tau}$ converges in mean square for the above
probabilities to $c_\tau=\epsilon R(1,\tau)=\pm1$,
and multiplication and conjugation preserve this
convergence for unit phases. Thus the signs multiply
under addition. These frequencies are exactly the
poles of $U(\beta+i\tau)$ in the sense of varying
$\tau$, with residues $c_\tau/\sqrt5$ in the $s$
variable. They are discrete by meromorphy. If there
is a positive frequency, the least such frequency
$\tau_0$ generates the group by division with remainder.
Take $a=2\pi/\tau_0$ and choose $b$ as above so that
$e^{-i\tau_0 b}=c_{\tau_0}$. If there is none,
no twist has a nonreal pole on the line, since raising
a corresponding phase to twice the character order
would produce a nonzero untwisted frequency.

We give the limiting argument for both cases. In the
first, use the measure $\nu$ on $[0,\infty)$ putting
mass $(\log q_v)q_v^{-\beta}$ at each $\log q_v$
for $v\in\mathcal U_g$, and compare with
$\nu_0=\mu(g)\,dt/\sqrt5$. In the second use all
$v\in\mathcal U$ and compare with
$\nu_0=(a/\sqrt5)\sum_{j\ge0}\delta_{t_j}$.
The Laplace transform $D(z)$ of $\nu-\nu_0$ continues
holomorphically across every point of the imaginary
axis. Indeed the first comparison cancels the sole
possible pole by finite Fourier inversion. In the
second the subtracted transform is
\[
       \frac{a}{\sqrt5}\frac{e^{-bz}}{1-e^{-az}},
\]
with exactly the required residues at $ik\tau_0$.
Both positive measures have mass $O(1+T)$ on $[0,T]$,
by evaluating their transforms at $1/T$ for $T\ge1$.

For a Schwartz function $\phi$ with smooth compactly
supported Fourier transform
$\widehat\phi(y)=\int\phi(t)e^{-iyt}\,dt$, inversion gives
\[
 \int\phi(t-T)\,d(\nu-\nu_0)(t)
   =\frac1{2\pi}\int\widehat\phi(y)D(-iy)e^{-iyT}\,dy
   \longrightarrow0 .
\]
Insert $e^{-\delta t}$ first, then let $\delta\downarrow0$
using the mass bound and compact support on the
transform side. Integration by parts gives the limit.
Choosing $\phi$ nonnegative and at least one on
$[-1,1]$ shows that $\nu$ has uniformly bounded mass
on unit intervals, since $\nu_0$ does. Such a $\phi$
is obtained by squaring the modulus of the inverse
transform of a smooth bump of nonzero integral and
rescaling. The limit therefore holds for every smooth
compactly supported $\phi$: cut off its transform
smoothly at radius $R$ and let $R\to\infty$.
The error times $1+t^2$ tends uniformly to zero by
the $L^1$ bounds for the discarded transform and its
second derivative, so the integrated error is uniform
in $T$ by summation over unit intervals.

In the first case the translated measures thus tend
locally to $\mu(g)\,dt/\sqrt5$. Integrate
$e^{\beta u}\mathbf1_{u\le0}$ in the translated
variable $u=t-T$. On a bounded interval smooth upper
and lower approximations suffice since the limiting
measure has no atoms. The left tail is uniformly
negligible by the geometric series over unit intervals.
Taking $T=\log x$ gives the weighted count with weight
$\log q_v$ equal to $(\mu(g)/(\beta\sqrt5)+o(1))x^\beta$.
Partial summation gives \eqref{eq:quintcount}, since
the integral correction is $O(x^\beta/\log^2 x)$.

In the second case take $T=t_j$. Smooth approximation
at the two endpoints gives mass $a/\sqrt5+o(1)$ in
$|t-t_j|\le a/2$, since the translated limiting atoms
are at the multiples of $a$. To shrink the interval,
consider
\[
 \sum_{v\in\mathcal U}|q_v^{-i\tau_0}-c_{\tau_0}|^2
                  (\log q_v)q_v^{-s}
 =2U(s)-c_{\tau_0}\big(U(s+i\tau_0)+U(s-i\tau_0)\big).
\]
The residues cancel at $\beta$. By positivity and
Proposition~\ref{prop:realzeros}'s singularity argument
the series converges at $\beta-4\eta$ for some small
$\eta>0$ with $\beta-4\eta>1/2$. In the cell
$|t-t_j|\le a/2$ the squared phase difference is
$4\sin^2(\pi(t-t_j)/a)$, bounded below outside the
shrinking interval by a positive constant times
$e^{-2\eta t}$. Thus off the intervals the series with
weight $(\log q_v)q_v^{-\beta+2\eta}$ converges,
ignoring finitely many small norms. This proves the
claimed saving and leaves the same limiting mass
inside each interval. There the weight is uniformly
$(1+o(1))t_j e^{-\beta t_j}$, proving
\eqref{eq:quintwindows}. Finally there are only
$O_F(\sqrt x)$ primes of higher absolute degree up
to $x$, by counting the underlying rational primes.

\paragraph{A second zero forced by the shrinking intervals.}
In the case of \eqref{eq:quintwindows}, suppose
$\beta>5/6$. Write $\alpha$ for the abscissa of the
squared phase series used to shrink the intervals.
Then
\begin{equation}\label{eq:quintsecondary}
 3\beta-2<\alpha<\beta,\qquad
 H_1(s)H_2(s)=0\quad\text{for some }
 s\in\{\alpha,\alpha+i\tau_0\}.
\end{equation}
Thus the new zero is strictly to the left of the
original progression, still in the right half of
the strip.

We first give the elementary sieve bound needed to
treat equality. An interval of length $L$ contains
$O(L/\log L)$ rational primes for large $L$, uniformly
in its position. Put $z=L^{1/8}$, let $\mu_{\rm M}$
be the M\"obius function and $\varphi$ Euler's totient.
Set
\[
 G_z=\sum_{r\le z}\frac{\mu_{\rm M}(r)^2}{\varphi(r)},
 \qquad y_r=\frac{\mu_{\rm M}(r)}{\varphi(r)G_z},
 \qquad \lambda_d=d\sum_{\substack{r\le z\\d\mid r}}
                         \mu_{\rm M}(r/d)y_r .
\]
Here $G_z\gg\log z$: writing each integer as a square
times a squarefree number bounds $\sum_{n\le z}1/n$
by $\zeta_{\mathbf Q}(2)G_z$. We have $\lambda_1=1$,
$|\lambda_d|\le z$ and
$\sum_{d\le z,\ r\mid d}\lambda_d/d=y_r$ by inversion.
Summing $(\sum_{d\le z,\ d\mid n}\lambda_d)^2$ over
integers in the interval majorizes the count of primes
above $z$. Counting multiples gives
\[
 L\sum_{d,e\le z}\frac{\lambda_d\lambda_e}
                         {\operatorname{lcm}(d,e)}
       +O(z^4)
   =L\sum_{r\le z}\varphi(r)y_r^2+O(z^4)
   =L/G_z+O(z^4),
\]
since $\gcd(d,e)=\sum_{r\mid d,\ r\mid e}\varphi(r)$.
Adding at most $z$ smaller primes proves the bound.

Let $X_j=e^{t_j}$. For a sufficiently small fixed
$\kappa>0$, at least a fixed positive proportion of
the degree-one primes counted by \eqref{eq:quintwindows}
satisfy $|q_v-X_j|\ge\kappa X_j^\beta$ for all large $j$.
Indeed inside this distance the sieve gives at most
$O_F(\kappa X_j^\beta/\log X_j)$ such places, since
each rational prime has at most $[F:\mathbf Q]$ lifts
and $\log(2\kappa X_j^\beta)\ge(\beta/2)\log X_j$
eventually. On the remaining part of the interval
$|\log q_v-t_j|\gg X_j^{\beta-1}$.

Put $c=c_{\tau_0}$. For any fixed positive integer $k$
let $D_k$ be the series obtained by replacing the
squared phase weight by $|q_v^{-ik\tau_0}-c^k|^2$.
It converges absolutely for $\Re s>\alpha$ since this
weight is at most $k^2$ times the original one.
On the indicated part of the interval the weight is
$\gg k^2 X_j^{2\beta-2}$, with constant independent
of $k$, once $j$ is large enough depending on $k$.
Indeed $k\tau_0|\log q_v-t_j|$ tends uniformly to
zero there. Thus for real $1/2<s<1$ each such interval
contributes at least
\[
             C k^2 e^{(3\beta-2-s)t_j}
\]
with a fixed $C>0$, by \eqref{eq:quintwindows}.
Taking $k=1$ gives $\alpha\ge3\beta-2$. We already
know $\alpha<\beta$.

If equality held, summing the geometric lower bound
would give
$\liminf_{s\downarrow\alpha}(s-\alpha)D_k(s)\ge Ck^2/a$.
Yet by continuation
\[
 D_k(s)=2U(s)-c^k\big(U(s+ik\tau_0)+U(s-ik\tau_0)\big).
\]
All poles here are at most simple since $\alpha>1/2$.
At each of these arguments the absolute residue of
$U$ is at most the sum of the zero multiplicities of
$H_1,H_2$ divided by $\sqrt5$, by the two expressions
for $C_-$ and regularity of the tested and higher
power terms. This sum is $O((1+k)^{3/2})$. Indeed
the completed nontrivial finite order Hecke functions
are entire of order one by \cite[\S3.1, p.~5]{Thorner},
and their gamma factors and the removed factors are
regular and nonzero here. For either completion $f$,
a zero of multiplicity $m$ at distance at most $R$
from $2$ gives
$2^m|f(2)|\le\max_{|s-2|=3R}|f(s)|$
by the maximum principle after division by the
corresponding linear factor to power $m$.
Use $f(2)\ne0$ and $R\asymp 1+k$ large enough.
This contradicts the quadratic lower bound.

Finally $D_1$ must be singular at $\alpha$ by
positivity. Thus one of the three terms in its
expression has a pole there. Conjugation pairs the
two shifted poles since $U$ has real coefficients.
The same residue bound now proves
\eqref{eq:quintsecondary}.

\paragraph{How many errors lie away from the centers?}
Still in the interval case, suppose only that $\alpha>1/2$.
There exist constants $B>1$ and $0<\rho<a/2$ such
that for all sufficiently large $x$,
\begin{equation}\label{eq:quintoutside}
 \#\{v\in\mathcal U:f_v=1,\ x<q_v\le Bx,\
       \operatorname{dist}(\log q_v,b+a\mathbf Z)\ge\rho\}
          \asymp \frac{x^\alpha}{\log x}.
\end{equation}
In particular, even deleting fixed neighborhoods of
the centers leaves errors at the secondary exponent.

To prove this, put $z_v=cq_v^{-i\tau_0}$ and
$w_v=|1-z_v|^2$. The series $D_1$ has weight $w_v$,
and the series $Q$ of weight $w_v^2$ equals $4D_1-D_2$
by expanding the squares. Both are taken over $\mathcal U$
with the factor $(\log q_v)q_v^{-s}$ as before.
Write $r$ and $r'$ for their residues at $\alpha$.
We have $r>0$ by positivity and the singularity at
the abscissa, and $0\le r'\le4r$. In fact $r'>0$.
For each positive integer $k$ and $|z|=1$,
\[
 0\le k^2|1-z|^2-|1-z^k|^2
   =|1-z|^2\sum_{0\le i<j<k}|z^i-z^j|^2
   \le k^4|1-z|^4 .
\]
The equality follows by expanding the squared modulus
of the sum of the first $k$ powers starting at $1$.
Thus if $r'=0$, multiplication by $s-\alpha$ and passage
to the limit from the right give residue $k^2r$ for
every $D_k$. This contradicts the $O((1+k)^{3/2})$
bound just proved, which used only $\alpha>1/2$.

For $p=1,2$ give the point $\log q_v$ mass
$w_v^p(\log q_v)q_v^{-\alpha}$, writing $\nu_p$ for
the resulting measure. Choose a nonnegative Schwartz
function $\phi$, at least one on $[-1,1]$, with smooth
Fourier transform supported sufficiently close to
zero that neither $D_1(\alpha+iy)$ nor $Q(\alpha+iy)$
has another pole there. Such a choice follows by the
squared bump construction above, dilating in the
original variable. Put $I=\int_{\mathbf R}\phi>0$.
The same inversion argument as for \eqref{eq:quintcount}
gives
\[
 \int\phi(t-T)\,d\nu_1(t)\longrightarrow rI,\qquad
 \int\phi(t-T)\,d\nu_2(t)\longrightarrow r'I .
\]
Indeed after subtracting the corresponding constant
measure on the positive half-line only regularity
on the support of the transform is required. The
linear mass bounds follow as before from the simple
poles. In particular both measures have bounded mass
on unit intervals, uniformly in their location.

On $w_v<r'/(2r)$ the second integrand with its mass
is bounded by $r'/(2r)$ times the first. Hence the
remaining points contribute at least $r'I/3$ to the
second integral for large $T$. Choose $L>0$ so large
that the portion with $|t-T|\ge L$ is at most $r'I/6$
uniformly in $T$, by rapid decay and the unit interval
bound. Since $\phi$ is bounded, the $\nu_2$-mass in
$|t-T|<L$ with $w_v\ge r'/(2r)$ is bounded below
by a positive constant. The latter phase condition
is exactly the distance condition in
\eqref{eq:quintoutside} for
$\rho=(a/\pi)\arcsin\sqrt{r'/(8r)}$.
Take $T=\log x+L$ and $B=e^{2L}$. Each such mass
is comparable to $(\log x)x^{-\alpha}$ and the total
mass on the closed interval is bounded above. This
proves both estimates, since the $O_F(\sqrt{Bx})$
places of higher absolute degree are negligible.

\paragraph{Which Hecke function vanishes at the secondary exponent?}
Continue to assume $\alpha>1/2$ in the interval case.
Either $H_1H_2$ has zeros at infinitely many of
$\alpha+ik\tau_0$, $k\in\mathbf Z$, or the same
Hecke function as in \eqref{eq:quintprogression}
has a real zero at $\alpha$. More precisely put
\[
 p_k=\sqrt5\,c^k\operatorname*{Res}_{s=\alpha+ik\tau_0}U(s)
     =\epsilon c^k\operatorname*{Res}_{s=\alpha+ik\tau_0}
                        \mathcal D C_-(s).
\]
These are integers with $p_{-k}=p_k$, since $U$ has
real coefficients. A nonzero $p_k$ requires a zero
of $H_1H_2$ there. Suppose just finitely many $p_k$
are nonzero. Then the Laurent polynomial
\begin{equation}\label{eq:quintsecondarypoly}
 P_*(z)=\sum_k p_k z^k
 \quad\text{satisfies}\quad
 P_*(z)\ge0\quad(|z|=1),\qquad
 \ord_\alpha H_{(3+\epsilon)/2}\ge p_0\ge1 .
\end{equation}

Indeed for any Laurent polynomial $J_*$, integrate
over the unit circle with normalized arc measure $dm$.
We have
\[
 \begin{aligned}
 &\int |J_*(z)|^2 |1-z|^2 P_*(z)\,dm(z)\\
 &\quad=\lim_{s\downarrow\alpha}\sqrt5(s-\alpha)
   \sum_{v\in\mathcal U}|J_*(z_v)|^2 w_v
                            (\log q_v)q_v^{-s}\ \ge0 .
 \end{aligned}
\]
To verify this identity, replace $|J_*|^2$ by a
monomial $z^k$ and extend by linearity. The sum
becomes $c^k D_1(s+ik\tau_0)$, first by absolute
convergence to the right of $\beta$ and then for
$\Re s>\alpha$ by the nonnegative majorant $D_1$.
Its scaled residue is $2p_k-p_{k-1}-p_{k+1}$,
exactly the integral by symmetry. For $J_*=1$ this
is strictly positive by the pole of $D_1$.
Taking $J_*(z)=N^{-1/2}\sum_{j=0}^{N-1}(z/z_0)^j$
for $|z_0|=1$ gives $|1-z_0|^2P_*(z_0)\ge0$
in the limit: each fixed Fourier mode acquires the
factor $\max(1-|k|/N,0)$ by expansion. Continuity
therefore gives nonnegativity even at $1$.
The constant coefficient is the positive integral
of $P_*$. Since the residue of $\mathcal D C_-$
at $\alpha$ is $\epsilon p_0$, the quotient argument
proves \eqref{eq:quintsecondarypoly}. The same
multiplicity bounds \eqref{eq:quintsignmult} hold at
$\alpha$ with $n$ replaced by $p_0$.

For $p_0=1$ we necessarily have $P_*=1$. For $p_0=2$
either $P_*=2$ or
\[
                 P_*(z)=2+\delta(z^m+z^{-m}),
                 \qquad \delta=\pm1,\quad m\ge1 .
\]
Indeed if $m$ is the largest positive index with
$p_m\ne0$, average the nonnegative polynomial over
the $m$ roots of $z^m=-\operatorname{sgn}(p_m)$.
This gives $p_0-2|p_m|\ge0$. For $p_0=2$ equality
forces vanishing at every such root. Each is a
double root at least, since the derivative along
the circle vanishes at a minimum. Thus $z^m P_*(z)$,
of degree $2m$, equals $p_m(z^m+p_m)^2$, as claimed.
These restrictions concern poles of $U$; common
zeros may cancel in its defining comparison.

\paragraph{Infinite support gives a full arithmetic progression.}
In the preceding notation, if infinitely many $p_k$
are nonzero, then for some $h\ge1$, integer $j_0$
and fixed $i\in\{1,2\}$ we have
\begin{equation}\label{eq:quintsecondaryAP}
 H_i\big(\alpha+\mathrm i(j_0+hj)\tau_0\big)=0
                        \qquad(j\in\mathbf Z).
\end{equation}
We give the finite range Fourier argument.

Put $d_k=2p_k-p_{k-1}-p_{k+1}$. Even without finite
support the monomial calculation above gives
\[
 d_k=\lim_{s\downarrow\alpha}\sqrt5(s-\alpha)
    \sum_{v\in\mathcal U} z_v^k w_v(\log q_v)q_v^{-s}.
\]
Thus $|d_k|\le d_0$ and these integers take only
finitely many values. Give the Laurent monomials
$e_j=z^j$ the inner products
$\langle e_j,e_l\rangle=d_{j-l}$, linear in the first
variable. The displayed limit proves positive
semidefiniteness. Quotient by vectors of norm zero
and complete to a Hilbert space.

We claim that $(d_k)_{k\ge0}$ is eventually periodic.
Otherwise for every $N$ there exist $m_N,n_N\ge N$
whose following $N$ entries agree but with
$d_{m_N}\ne d_{n_N}$. Indeed a fixed length of future
determining the preceding entry would give every
recurring block a unique recurring predecessor.
Each recurring block has a recurring successor, so
counting edges gives exactly one successor as well.
After discarding finitely many nonrecurring blocks
the sequence would be periodic. Pass to a
subsequence on which
$v_N=e_{m_N}-e_{n_N}$ converges weakly to $v$, with
$d_{m_N}-d_{n_N}$ constant and nonzero. For weak
convergence one can take a diagonal subsequence of
the coordinates in a countable orthonormal basis:
the limit coordinates have square sum at most $4d_0$
and finite linear combinations suffice by this bound.
Write $a_j=\langle v,e_j\rangle$. Then $a_0\ne0$
and $a_j=0$ for $j<0$ by agreement of the future.

We show that $a_k\to0$ as $k\to+\infty$.
For $M\ge1$ the analytic polynomials
\[
 F_M(z)=\sum_{k=0}^{M-1}(1-k/M)a_kz^k
       \quad\text{satisfy}\quad
             \int |F_M|\,dm\le2d_0 .
\]
Indeed replace $a_k$ by
$d_{m_N-k}-d_{n_N-k}$ and use the full sum over
$|k|<M$ with weights $1-|k|/M$. By the limit
formula for $d_k$ this is an average with total
weight tending to $d_0$ of
\[
 (z_v^{m_N}-z_v^{n_N})\,
       M^{-1}\left|\sum_{l=0}^{M-1}(z\overline{z_v})^l\right|^2
                   \qquad (|z|=1).
\]
The kernel is nonnegative of integral one. Pass
first to the limit in $s$ and then along the
subsequence in $N$ for fixed $M$. Negative powers
disappear since $a_j=0$ for $j<0$.

Factor $F_M=B_M G_M$ by removing each
zero $u$ in the open disk with multiplicity via the
factor $(z-u)/(1-\overline u z)$ in $B_M$.
Then $G_M$ is a polynomial without zeros in the open
disk, and $|B_M|=1$ on the circle. Take a holomorphic
square root $S_M$ of $G_M$ there in the open disk
by a holomorphic logarithm. The Taylor coefficients
of both $S_M$ and $B_M S_M$ have square sum at most
$2d_0$. Indeed integrate the squared moduli on circles
of radius increasing to one and use orthogonality:
the squared moduli are $|G_M|$ and $|B_M|^2|G_M|$,
both tending uniformly to $|F_M|$ on the boundary.
By diagonal extraction in $M$ the two coefficient
sequences have coordinatewise limits $b_l,b'_l$
with the same square sum bound. Comparing each fixed
coefficient in $F_M=S_M(B_M S_M)$ gives
\[
                   a_k=\sum_{l=0}^k b_l b'_{k-l}.
\]
This tends to zero: the tail in $l$ is uniformly
small by Cauchy--Schwarz and the finitely many
remaining terms tend to zero separately.
Consequently $\langle v,v_N\rangle=a_{m_N}-a_{n_N}$
tends to zero. Weak convergence now gives $v=0$,
contrary to $a_0\ne0$.

Now let $h_0$ be an eventual period for $d_k$.
The first differences of $p_k$ change by a fixed
constant after $h_0$ steps, by telescoping. Thus
$p_k$ is eventually polynomial of degree at most
two on each residue class. In fact each polynomial
is constant. The sum $\sum_{0\le k\le N}|p_k|$ is
$O((1+N)^{3/2})$ by the same order-one argument as
above: for the product of the two completions divide
out all the indicated zeros with multiplicities
$|p_k|$ inside a disk centered at $2$ of radius
$R\asymp1+N$, then compare at $2$ and radius $3R$.
A nonconstant polynomial on even one class would
give a sum at least of order $N^2$.

Finally the periodic tail is even when extended
periodically to all integers. To see this, for each
$h_0$th root $\xi$ the average
$N^{-1}\sum_{k=0}^{N-1}d_k\xi^k$ tends to a real
number. Indeed multiplication by $z$ gives a unitary
operator $T$ on the Hilbert space above, and the
averages of $(\xi T)^k$ converge strongly to projection
onto the fixed space. They are the identity there
and tend to zero by telescoping on the range of
$1-\xi T$, dense in the orthogonal complement since
the adjoint has the same fixed space. Take the inner
product against $e_0$ on both sides.

Hence the real
periodic extension of the tail of $d_k$ has real
Fourier coefficients and is even. Reflection of
the periodic extension of $p_k$ therefore has the
same second differences, so their difference is
constant by periodicity and zero at zero. Since
$p_{-k}=p_k$, the extension agrees with $p_k$ outside
a finite set on both sides. Choose a nonzero class
of values in this tail, refine the period to be even
and then take a further subprogression avoiding the
finite exceptional indices. On it $\epsilon c^k p_k$
has fixed nonzero sign. The two quotient expressions
for $C_-$ give \eqref{eq:quintsecondaryAP}, with $i=2$
for positive sign and $i=1$ otherwise.

\paragraph{The original boundary for arbitrary residue size.}
Return to \eqref{eq:quintsignedzero}, with any $n\ge1$.
Fix a finite character $\chi$ and $\tau\ne0$.
Along the powers of this twist and frequency put
\[
        u_k=\epsilon R(\chi^k,k\tau)
            =n\lim_{s\downarrow\beta}\mathbb E_s X^k,
                   \qquad k\in\mathbf Z ,
\]
with $X$ as in the proof of \eqref{eq:quintprogression}.
There are a nonnegative integer $b_*\le n$, a positive
integer $h$ divisible by the order of $\chi$, and a
nonnegative Laurent polynomial $P$ on the unit circle
with integer coefficients such that
\begin{equation}\label{eq:quintsplitmoments}
 u_k=\sum_{\xi^h=1}A_\xi\xi^k+\int z^k P(z)\,dm(z),
 \qquad A_\xi\ge0,\qquad
 \sum_{\xi^h=1}A_\xi=b_*,\qquad \int P\,dm=n-b_* .
\end{equation}
If infinitely many $u_k$ are nonzero then $b_*>0$,
and after increasing $h$ by a multiple if necessary,
\begin{equation}\label{eq:quintprimaryAP}
 \ord_{\beta+\mathrm i hj\tau} H_{(3+\epsilon)/2}
                    \ge b_* \qquad(j\in\mathbf Z).
\end{equation}
In particular it is the \emph{untwisted} Hecke function
selected by the real residue that has this progression,
even if the original nonreal residues have smaller
absolute value than $n$.

Indeed the $u_k$ are real integers bounded by $n$,
and are limits of moments of positive measures of
mass $n$. They satisfy exactly the hypotheses used
for $d_k$ in the finite range argument above.
Consequently they agree outside a finite set with
an even periodic sequence $v_k$. Choose a period $h$
divisible by the order of $\chi$. For $\xi^h=1$,
\[
 A_\xi=\frac1h\sum_{k=0}^{h-1}v_k\overline\xi^{\,k}
       =\lim_{N\to\infty}\frac1N
              \sum_{k=0}^{N-1}u_k\overline\xi^{\,k}\ge0 ,
\]
since the unitary averages above give the squared
norm of an orthogonal projection. Thus $v_k$ is
the indicated sum of moments by finite Fourier
inversion, and $v_0=b_*$ is an integer. Set
$P(z)=\sum_k(u_k-v_k)z^{-k}$, a finite sum.
For every Laurent polynomial $J$ the expression
\[
 \sum_{\xi^h=1} A_\xi |J(\xi)|^2+
                      \int |J(z)|^2 P(z)\,dm(z)
\]
is nonnegative, being $n\lim_{s\downarrow\beta}
\mathbb E_s|J(X)|^2$. Use $J=(1-z^h)J_*$ and the
normalized geometric sums from the proof of
\eqref{eq:quintsecondarypoly}. This gives
$|1-z^h|^2P(z)\ge0$ everywhere, hence $P\ge0$ by
continuity. Taking $k=0$ gives the mass identity.

Infinite support means $v$ is nonzero, so the
nonnegative $A_\xi$ have positive sum. Replace $h$
by a multiple exceeding the absolute values of all
exceptional indices. For $j\ne0$, $u_{hj}=v_0=b_*$
and $\chi^{hj}=1$, while $u_0=n$. The two quotient
expressions for $C_-$ prove \eqref{eq:quintprimaryAP}.

If $m>0$ is the largest positive index with
$u_m\ne v_m$, averaging $P$ over the $m$ roots
used in the preceding polynomial argument gives
$2|u_m-v_m|\le n-b_*$. In particular when $n=2$
and $b_*=0$, the only possibilities are $P=2$
and $P=2\pm(z^m+z^{-m})$. When $n=2$ and $b_*=1$,
$P=1$ and the periodic part is uniform on a coset
of a subgroup of the $h$th roots of unity. Indeed
its moments are integers of modulus at most one.
The characters giving modulus one are precisely
those constant on its support, so the coset assertion
follows by finite Fourier inversion as in
\eqref{eq:quintabelian}. When $b_*=2=n$ the entire
measure is supported on the $h$th roots. These
alternatives describe the limiting moments for the
chosen pair $(\chi,\tau)$.

\paragraph{One frequency for all twists when $n=2$.}
Suppose $n=2$ and the selected $H_{(3+\epsilon)/2}$
does not vanish at every point of any progression
$\beta+\mathrm i h\mathbf Z$ with $h>0$. If there
is a nonreal pole for some finite twist, take
$\chi_0$ and $\tau>0$ with $R(\chi_0,\tau)\ne0$,
conjugating if necessary. By \eqref{eq:quintprimaryAP}
the sequence along powers has finite support. Thus
$\delta=\epsilon R(\chi_0,\tau)=\pm1$ and the phase
$X_v=\chi_0(\Frob_v)q_v^{-\mathrm i\tau}$ has
limiting moments, scaled by two, for the density
\[
                P(z)=2+\delta(z+z^{-1}).
\]
Indeed the nonzero first moment forces $m=1$ in the
preceding classification. For \emph{all} finite
characters $\chi$ the only possible frequencies
with $R(\chi,t)\ne0$ are $0,\tau,-\tau$, and
\begin{equation}\label{eq:quintjointfreq}
 R(\chi,0)\in\{0,2,-2\},\qquad
 R(\chi,\pm\tau)=\frac{\delta}{2}
                         R(\chi\chi_0^{\mp1},0).
\end{equation}

For $Y_v=\chi(\Frob_v)q_v^{-\mathrm i t}$ put
$L(Z)=2\lim_{s\downarrow\beta}\mathbb E_s Z$ on
finite linear combinations of phases. Each
$L(YX^k)$ is an integer by the twisted residue
formula. Within each parity of $k$ the powers
$X^{-k}$ are mutually orthogonal for the inner
product $L(Z\overline W)$, since all moments of $X$
of absolute index at least two vanish. Passing to
the quotient by null vectors and projecting $Y$
onto any finite subfamily gives
$\sum_k |L(YX^k)|^2\le4$ within each parity, since
all squared norms are two. Thus
$Q(z)=\sum_k L(YX^k)z^{-k}$ is a Laurent polynomial.
For any Laurent polynomial $J$,
\[
 \left|\int |J|^2Q\,dm\right|
     =|L(Y|J(X)|^2)|
     \le L(|J(X)|^2)=\int |J|^2P\,dm .
\]
The normalized geometric sums used above show
$|Q|\le P$ pointwise. Consequently $Q$ vanishes
to order at least two at $-\delta$ unless identically
zero. Since $P=\delta z^{-1}(z+\delta)^2$, division
by the monic square after clearing negative powers
shows that $Q/P$ is an integral Laurent polynomial.
Its modulus is at most one. Integrating the squared
modulus bounds the sum of the squared coefficients
by one. Thus $Q=0$ or $Q=\pm z^jP$ for an integer $j$.

In the latter case $L(YX^{-j})=\pm2$. This requires
$t=j\tau$ by \eqref{eq:quintprogression} and the
assumption excluding progressions. The constant
coefficient of $Q$ now gives zero for $|j|>1$,
a signed two for $j=0$ and a signed $\delta$ for
$j=\pm1$. For $t=\pm\tau$ this is precisely
$L(Y)=(\delta/2)L(YX^{\mp1})$, also valid when
$Q=0$. This proves \eqref{eq:quintjointfreq}.

For any finite abelian extension $K/F$ through which
$\chi_0$ factors, the measure $\mu$ is uniform on a
coset by \eqref{eq:quintjointfreq} and the argument
following \eqref{eq:quintabelian}. Moreover
\begin{equation}\label{eq:quintoscillatory}
 \begin{aligned}
 \#\{v\in\mathcal U_g:q_v\le x\}
  &=\frac{2\mu(g)x^\beta}{\sqrt5\log x}
     \left(\frac1\beta+\delta\Re
          \frac{\overline{\chi_0(g)}x^{\mathrm i\tau}}
               {\beta+\mathrm i\tau}\right)
      +o\left(\frac{x^\beta}{\log x}\right).
 \end{aligned}
\end{equation}
Indeed by finite Fourier inversion the residues of
$U_g$ at $\beta$ and $\beta+\mathrm i\tau$ are
$2\mu(g)/\sqrt5$ and
$\delta\mu(g)\overline{\chi_0(g)}/\sqrt5$,
respectively, with conjugate residue at the lower
point. In the proof of \eqref{eq:quintcount} use
the comparison measure on the positive half-line
\[
 \frac{2\mu(g)}{\sqrt5}
   \left(1+\delta\Re(\overline{\chi_0(g)}
                           e^{\mathrm i\tau t})\right)dt .
\]
Its transform cancels precisely these principal parts.
Its density is uniformly bounded, so smooth upper
and lower approximations at the endpoints give
uniformly small errors even after translation.
Integrating against $e^{\beta(t-T)}$ up to $T=\log x$
and applying the same partial summation gives
\eqref{eq:quintoscillatory}. If instead all twists
have only real boundary poles, the same proof gives
just the constant term, without requiring $\mu$ to
be uniform on a coset.

\paragraph{The same test in the presence of progressions.}
Keep $n=2$ and suppose that for one pair
$(\chi_0,\tau)$ with $\tau>0$ the first residue is
nonzero and only finitely many residues along its
powers are nonzero. Allow arbitrary zero progressions
of the Hecke functions. Fix a finite abelian $K/F$
through which $\chi_0$ factors, and consider all
$\chi\in\widehat G$ for $G=\operatorname{Gal}(K/F)$.
Write $Y=(\chi,t)$ for the corresponding phase, with
multiplication adding the frequencies. Put
\[
 \mathcal M=\{Y:|L(Y)|=2\},\qquad
 \Lambda=\{t:(\chi,t)\in\mathcal M
                         \text{ for some }\chi\}.
\]
The support of $L$ on these phases is exactly
\begin{equation}\label{eq:quintthreecosets}
 \mathcal M\ \sqcup\ X\mathcal M\
             \sqcup\ X^{-1}\mathcal M .
\end{equation}
Its frequency projection consists of the disjoint
sets $\Lambda,\tau+\Lambda,-\tau+\Lambda$, where
$\Lambda$ is either zero or $h\mathbf Z$ with
$h>0$ and $\tau/h$ irrational.

Indeed $\mathcal M$ is a subgroup since its elements
converge in mean square to signs. Thus
$L(YZ)=L(Y)L(Z)/2$ for $Z\in\mathcal M$ by
Cauchy--Schwarz. The argument giving $Q/P$ above
still applies and puts every $Y$ with nonzero
$L(Y)$ in $X^j\mathcal M$ for $|j|\le1$.
The reverse inclusion follows from multiplication
by signs. The subgroup $\Lambda$ is locally finite
by meromorphy for the finitely many twists. No
nonzero integer multiple of $\tau$ belongs to it:
otherwise a positive power of $X$ would differ from
a member of $\mathcal M$ by a finite character.
Raising to twice its order would give a maximal
moment at an index at least two, impossible for $P$.
This proves all assertions about the projection.
In particular the real moments again show that
$\mu$ is uniform on a coset. For $\Lambda=0$
the proof of \eqref{eq:quintoscillatory} applies
over this $K$ without change.

For $\Lambda=h\mathbf Z$ choose $Z=(\psi,h)$ in
$\mathcal M$ and put $c_*=L(Z)/2$, $a_*=2\pi/h$.
For $g\in G$ choose $0\le b_g<a_*$ with
$e^{-\mathrm i h b_g}=c_*\overline{\psi(g)}$ and
write $T_j=b_g+ja_*$. For some $\gamma>0$ we have
as $j\to+\infty$
\begin{equation}\label{eq:quintmodulated}
 \begin{aligned}
 &T_j e^{-\beta T_j}
 \#\{v\in\mathcal U_g:|\log q_v-T_j|\le e^{-\gamma T_j}\}\\
 &\qquad=\frac{2a_*\mu(g)}{\sqrt5}
 \left(1+\delta\Re(\overline{\chi_0(g)}
                       e^{\mathrm i\tau T_j})\right)+o(1).
 \end{aligned}
\end{equation}
The error is additive since the displayed multiplier
need not be bounded away from zero. Outside these
intervals with $j\ge0$ the count in $\mathcal U_g$
up to $x$ is $O(x^{\beta-\gamma})$.

To verify this, put $d_0'=2$, $d_{1}'=d_{-1}'=\delta$.
For $k\in\mathbf Z$ and $l=0,\pm1$ the residue of
$U_g$ at $\beta+\mathrm i(kh+l\tau)$ is
\[
 \frac{\mu(g)}{\sqrt5}\,d_l'
  \big(c_*\overline{\psi(g)}\big)^k
                       \overline{\chi_0(g)}^{\,l}.
\]
Indeed remove $Z^kX^l$ from a phase at this frequency.
The remaining finite character contributes its mean
under $\mu$, since the moment is zero off
\eqref{eq:quintthreecosets} and maximal real characters
act by their signs. Finite Fourier inversion gives
the formula. There are no other boundary poles.
Use the comparison measure with atoms at $T_j$ for
$j\ge0$ of masses given by the main term on the
right of \eqref{eq:quintmodulated}. Its Laplace
transform is a sum of three geometric series with
exactly these residues after translation by $\beta$.
The bounded masses permit the same translated test-function
argument as in \eqref{eq:quintwindows}. Smooth
approximation at the endpoints of the cell
$|t-T_j|\le a_*/2$ gives the stated mass up to $o(1)$,
since the comparison atoms stay a fixed distance
from both endpoints.

Finally the series over $\mathcal U_g$ weighted by
$|q_v^{-\mathrm i h}-e^{-\mathrm i h b_g}|^2$
in addition to $(\log q_v)q_v^{-s}$ is regular at
$\beta$ by the three residues for $k=0,\pm1$, $l=0$.
Positivity gives convergence at $\beta-4\gamma>1/2$
for sufficiently small $\gamma$, common to the finite
set of $g$. The sine bound in the proof of
\eqref{eq:quintwindows} now gives the asserted saving
and permits the indicated shrinking of the cells.

\paragraph{Splitting a moment of atomic mass one.}
Let $n=2$ and suppose some pair in
\eqref{eq:quintsplitmoments} has $b_*=1$. Raise its
phase to the power $h$ there, inverting if needed.
The resulting phase $X=(1,\lambda)$ has $\lambda>0$
and $L(X^k)=1$ for every nonzero integer $k$, since
the continuous part has constant density one.
For any fixed finite abelian $K/F$ the moments on
$\widehat G\times\mathbf R$ then split as
\begin{equation}\label{eq:quinttwomasses}
 L(Y)=L_1(Y)+L_2(Y),\qquad
 L_i(Y)=
 \begin{cases}
   s_i(Y)&Y\in M_i,\\
   0&Y\notin M_i,
 \end{cases}
\end{equation}
where each $M_i$ is a subgroup and $s_i$ a character
on it taking values in $\{1,-1\}$. The frequency
projection of $M_1$ is $h_1\mathbf Z$ for $h_1>0$.
That of $M_2$ is either zero or $h_2\mathbf Z$ for
$h_2>0$ with $h_2/h_1$ irrational.

To prove this, complete the span of the phases in
the inner product $L(Y\overline Z)$ after dividing
by the null space. Multiplication by each phase
is unitary. Let $e$ be the constant vector $1$ and
$e_1$ its orthogonal projection on the fixed space
of multiplication by $X$. Put $e_2=e-e_1$.
The unitary averaging argument above gives
\[
 \|e_1\|^2=\lim_{N\to\infty}\frac1N
               \sum_{k=0}^{N-1}L(X^k)=1,\qquad
 \|e_2\|^2=1 .
\]
Every multiplier and its inverse preserve the fixed
space, so $L_i(Y)=\langle Ye_i,e_i\rangle$ give
the desired splitting. The vectors $X^k e_2$ are
orthonormal since their off-diagonal inner products
are $1-1=0$. Consequently
\[
 L(YX^k)=L_1(Y)+\langle X^k e_2,Y^{-1}e_2\rangle
             \longrightarrow L_1(Y)\qquad(k\to+\infty)
\]
by the square summability of the last coefficients.
The left side is integral, so both summands in
\eqref{eq:quinttwomasses} are integers of modulus
at most one. Equality holds precisely when
$Ye_i=\pm e_i$, giving the subgroup and sign assertions.

The first projection contains $\lambda$.
Let $\Lambda_0$ be the intersection
of the two projections. Raising to $2|G|$ gives
\[
 2|G|\Lambda_0\subset\{t:L(1,t)=2\}.
\]
The latter set is locally finite by meromorphy.
Outside $\Lambda_0$ every projected frequency occurs
in a nonzero moment, so both projections are locally
finite by the finiteness of $\widehat G$. Hence
the first is cyclic, and any nonzero intersection
would contain a nonzero multiple of $\lambda$.
After a further power the corresponding element of
$M_2$ would give $L_2(X^k)=1$ for some $k\ne0$,
contrary to orthogonality. This proves the assertion.

The resulting count is as follows. Let $\mu_i$ be the
probability on $G$ with character moments $L_i(\chi,0)$.
Explicitly it is uniform on the coset where
$\chi(g)=s_i(\chi,0)$ for all $(\chi,0)\in M_i$:
finite Fourier inversion gives zero off this coset
and the same positive value on it, with sum one.
For a nonzero projection choose $(\psi_i,h_i)\in M_i$,
set $a_i=2\pi/h_i$, and choose $0\le b_{i,g}<a_i$
by $e^{-\mathrm i h_i b_{i,g}}=
s_i(\psi_i,h_i)\overline{\psi_i(g)}$. On the positive
half-line including zero put
\[
 \sigma_{i,g}=\frac{\mu_i(g)}{\sqrt5}
 \begin{cases}
     dt &\text{for zero projection},\\
     a_i\displaystyle\sum_{j\ge0}\delta_{b_{i,g}+ja_i}
        &\text{otherwise}.
 \end{cases}
\]
For $T=\log x$ tending to infinity a fixed positive
distance from all atoms of these two measures,
\begin{equation}\label{eq:quinttwocount}
 \frac{\log x}{x^\beta}\#\{v\in\mathcal U_g:q_v\le x\}
 =\sum_{i=1}^2\int_{[0,T]}e^{\beta(t-T)}
                         \,d\sigma_{i,g}(t)+o(1).
\end{equation}
Indeed at frequency $kh_i$ the $i$th contribution
to the residue of $U_g$ is
$\mu_i(g)e^{-\mathrm i kh_i b_{i,g}}/\sqrt5$ by
removing $(\psi_i,h_i)^k$ and applying finite Fourier
inversion. For zero projection only the real residue
occurs. Thus the Laplace transforms of these measures
cancel all principal parts of $U_g(\beta+z)$ on
the imaginary axis. The translated test-function argument of
\eqref{eq:quintcount} applies. The exponential left
tail is uniformly negligible by the unit interval
bounds, and smooth approximation at the upper endpoint
is valid by the distance restriction and the bounded
continuous density. This proves the formula with
the count weighted by $\log q_v$ in place of $\log x$.
The weighted count is $O(x^\beta)$ for all $x$ by
the same unit interval bounds, so partial summation
gives \eqref{eq:quinttwocount}.

If both projections are nonzero, the count off the
union of the two families of shrinking intervals is
$O(x^{\beta-\gamma})$ for some $\gamma>0$, taking
logarithmic radius $e^{-\gamma t}$ at center $t$.
Indeed weight $U_g$ by the product over $i=1,2$ of
$|q_v^{-\mathrm i h_i}-e^{-\mathrm i h_i b_{i,g}}|^2$.
Expanding gives a finite sum of translates regular
in combination at $\beta$, since each comparison
measure is annihilated by one factor. Positivity gives
convergence at $\beta-6\gamma>1/2$ for small $\gamma$.
Off both families the product is bounded below by
a positive constant times $q_v^{-4\gamma}$ for large
norms by the earlier sine estimate. This proves the
saving without any separation assumption between
the two families.

\paragraph{Periodic weights and the remaining case for $n=2$.}
Fix $K/F$ as above. Suppose at least one phase
$Y=(\chi,t)$ with $t\ne0$ has $L(Y)\ne0$, and
every such phase has $b_*=2$. Then the logarithmic
centers for all $g\in G$ lie on a common grid and
their weights are periodic. We give the normalization
and the saving even for the grid points of zero weight.

Let $\Gamma=\{t:L(1,t)=2\}$. A pure norm phase at
such a frequency converges in mean square to one,
so $\Gamma$ is a group of periods of every
$t\mapsto L(\chi,t)$. It is locally finite by
meromorphy. For each phase in the assumption,
\eqref{eq:quintsplitmoments} has $P=0$, so a positive
power has moment two. Taking a further power to kill
$\chi$ shows that a positive multiple of $t$ lies in
$\Gamma$. Hence $\Gamma=H\mathbf Z$ for some $H>0$.
Only finitely many supported frequencies lie in
$[0,H)$, since $G$ is finite and the poles are
isolated. They are rational multiples of $H$.
Choose a common denominator $d\ge1$ and put
$\omega=H/d$, $a=2\pi/H$.
Thus all supported frequencies lie in $\omega\mathbf Z$.

With $\xi=e^{-2\pi\mathrm i/d}$ there are unique
nonnegative weights $m_{g,r}$, $0\le r<d$, satisfying
\begin{equation}\label{eq:quintgridweights}
 L(\chi,k\omega)=
       \sum_{g\in G}\sum_{r=0}^{d-1}m_{g,r}\chi(g)\xi^{kr},
 \qquad \sum_{r=0}^{d-1}m_{g,r}=2\mu(g).
\end{equation}
Indeed these moments are periodic in $k$ modulo $d$.
On $G\times\mathbf Z/d\mathbf Z$ define a functional
by assigning to each character the indicated moment
and extending linearly by finite Fourier inversion.
It is positive on squared moduli since each such
evaluation is the corresponding limiting squared
norm of a sum of phases, using periodicity for the
differences of indices. The values on point indicators
are therefore nonnegative and give the required
weights. Taking $k=0$ proves the marginal identity.

Write $T_j=ja$. For some $\gamma>0$ and $j\to+\infty$
with $j\equiv r\bmod d$ we have
\begin{equation}\label{eq:quintgridcount}
 T_j e^{-\beta T_j}
 \#\{v\in\mathcal U_g:|\log q_v-T_j|\le e^{-\gamma T_j}\}
          =\frac{da}{\sqrt5}\,m_{g,r}+o(1).
\end{equation}
Moreover the number up to $x$ outside the intervals
with $j\ge0$ and $m_{g,j\bmod d}>0$ is
$O(x^{\beta-\gamma})$.

In fact the residue of $U_g$ at $\beta+\mathrm i k\omega$
is $\sum_r m_{g,r}\xi^{kr}/\sqrt5$ by
\eqref{eq:quintgridweights}. The measure placing
mass $da\,m_{g,j\bmod d}/\sqrt5$ at $ja$ for
$j\ge0$ has precisely these residues in its Laplace
transform on the imaginary axis after shifting the
variable by $\beta$: each class gives a geometric
series of spacing $da$ and $\omega a=2\pi/d$.
The translated test-function argument for \eqref{eq:quintwindows}
gives the asserted mass first in cells of radius $a/2$.
For the shrinking, weight $U_g$ by
\[
           \prod_{\{r:m_{g,r}>0\}}
                     |q_v^{-\mathrm i\omega}-\xi^r|^2 .
\]
Expansion into finitely many translates cancels the
residue at $\beta$ by \eqref{eq:quintgridweights},
as the weight vanishes at every point of positive
mass. This holds also for the empty product when
all the residues vanish. Thus the positive series
converges at $\beta-(2d+2)\gamma>1/2$ for sufficiently
small $\gamma>0$, common to all $g$. Outside the
positive intervals each factor is bounded below for
large norms by a constant times $q_v^{-2\gamma}$
by the sine estimate with period $da$. This proves
the saving and justifies the shrinking, including
the zero-weight cells.

This exhausts the possibilities for $n=2$ at fixed
$K$ under the one-class bound and failure of the
match. If all nonreal residues vanish, use the
constant term of \eqref{eq:quintoscillatory}.
Otherwise choose a phase of nonzero frequency with
nonzero moment. If any such phase has $b_*=0$, use
\eqref{eq:quintthreecosets}. If any has $b_*=1$,
\eqref{eq:quinttwomasses} applies. The remaining
case is \eqref{eq:quintgridweights}. The descriptions
give necessary distributions of the errors and do
not establish their occurrence.

\begin{singlecor}[Choosing the tested class by abelian Frobenius]\label{cor:quintchoose}
Under the hypotheses of Corollary~\ref{cor:quintoneclass}, fix a
finite abelian extension $K/F$ and write $G=\Gal(K/F)$. For each
$g\in G$ choose one class of five-cycles to test. Let $V_g(s)$ and
$U_g(s)$ sum $(\log q_v)q_v^{-s}$ over the absolute degree-one
errors for $u$ with Frobenius $g$ in $K$, on the chosen and the
other class respectively. Omit ramified and bad places.
The prescribed match exists if and only if
\[
 \liminf_{\delta\downarrow0}\delta\sum_{g\in G}V_g(1/2+\delta)<\infty .
\]
The lower limit is taken after summation.
\end{singlecor}
\begin{proof}
A match leaves only finitely many errors. Conversely the bound
gives convergence of every $V_g$ for $\Re s>1/2$ by nonnegativity.
We use the twisted quotients constructed in the proof of
\eqref{eq:quintabelian}, independently of the failure hypothesis
there. For $\chi\in\widehat G$, both $C_{-,\chi}$ and its reciprocal
are holomorphic at every real point of $(1/2,1]$. Indeed their
denominators in the two expressions are respectively $H_{2,\chi}$
and $H_{1,\chi}$. The numerators are holomorphic by the distinct
cuspidal degrees in the Rankin--Selberg product and cuspidality
of the standard factors. The denominators are nonzero by applying
\cite[Theorem~1.1, p.~8]{CompAH} to the nontrivial finite characters
of $\Gal(PK/E)$ defining them, where $E=P^C$. Their gamma factors
are regular and nonzero here, as are the omitted local factors.

Average $\mathcal D C_{-,\chi}$ with weights
$\overline{\chi(g)}/|G|$. For $\Re s>1$, orthogonality gives
$\epsilon_g\sqrt5(U_g-V_g)$ plus the terms of higher power or
higher absolute degree, where $\epsilon_g$ is the sign of $2u-1$
on the untested class. Those terms converge normally for
$\Re s>1/2$ and are $O(1/\delta)$ at $1/2+\delta$: the power
traces are bounded and the geometric tails are dominated by a
constant times $\sum_p(\log p)p^{-1-2\delta}$, over rational primes.
The averaged logarithmic derivative is regular on $(1/2,1]$
and has at most a simple pole at $1/2$ by meromorphy.
Thus $U_g$ continues regularly across every real point above
$1/2$, so its nonnegative series converges there by the argument
of Proposition~\ref{prop:realzeros}. Consequently
$U_g(1/2+\delta)=V_g(1/2+\delta)+O(1/\delta)$.
Summing along the sequence in the hypothesis gives
\eqref{eq:adjquint}, since each error has magnitude $\sqrt5$ and
there are no other discrepancies outside a finite set.
\end{proof}

\paragraph{A solvable auxiliary extension.}
We now allow the choice in Corollary~\ref{cor:quintchoose}
to distinguish classes with the same image in the abelianization.
Let $\zeta=\exp(2\pi i/5)$. On the basis $(e_x)_{x\in\mathbf F_5}$ let
\[
 Xe_x=e_{x+1},\quad Qe_x=\zeta^{x^2}e_x,\quad
 Ze_x=\zeta^xe_x,\quad z=\zeta I,\quad ae_x=e_{-x}.
\]
Put $B=\langle X,Q,Z,z\rangle$ and $J=B\rtimes\langle a\rangle$.
The elements act by $e_x\mapsto\zeta^{jx^2+kx+l}e_{\pm x+b}$,
so $|B|=625$ and $|J|=1250$. Write $\kappa(g)=\zeta^j$
and $\eta(g)=\pm1$ for the two quotient characters. On the outer
coset $\eta=-1$, translation places the fixed index at zero and
conjugation by a power of $Z$ removes the linear phase. Thus the
representatives are $aQ^jz^l$, distinguished by $\kappa$ and trace.

\begin{singlecor}[Choosing the tested class in a solvable quotient]\label{cor:pentagon}
Retain the hypotheses and notation of Corollary~\ref{cor:quintoneclass}.
In particular $P/F$ is an $A_5$-extension, $\pi$ is a unitary
$\mathrm{GL}_2$ cusp of type \eqref{eq:infty}, and we require
$\mathcal I_1(P^{A_4}/F)$ and the split second moment \eqref{eq:twoindmass}.
Fix the prescribed adjoint $u$ and a Galois extension $K/F$ with
group $J$. Choose a five-cycle class to test for each conjugacy class
of $J$. Choices on $B$ and on $a z^l$ are arbitrary.
For each $j\ne0$, take $h\in\{1,2\}$ with $hj=\pm2$ in $\mathbf F_5$.
Require that the indices $hl$ selecting the first five-cycle class
on $aQ^jz^l$ form a cyclic interval modulo five, possibly empty or full.

Let $T(s)$ sum $(\log q_v)q_v^{-s}$ over good absolute degree-one
places where the Frobenius in $P$ lies in the class selected by
Frobenius in $K$ and $|b_v|^2-1\ne u(\mathrm{Frob}_v)$.
Then the prescribed match exists if and only if
$\liminf_{\delta\downarrow0}\delta T(1/2+\delta)<\infty$.
\end{singlecor}
There are $22$ choices per nonzero $j$: two constant choices and
five intervals of each length from one through four. The criterion
requires a single lower limit after summation. It supplies neither
the extension nor the prime estimate.

\emph{The two adjoints.}
Use arithmetic Frobenius, dualizing finite data when necessary,
and omit a common finite set of bad places. Write $\mathcal D L=-L'/L$.
At the $m$th power of a good prime the weight is
$(\log q_v)q_v^{-ms}$. All trace comparisons below are at such
powers. The argument excluding a solvable match in
the paragraph before \eqref{eq:quintscalar} gives cuspidality of
$A=\operatorname{Ad}\pi$ under the stated hypotheses. Applying
\eqref{eq:quinttensorpair} and \eqref{eq:quintsplitexact}, the normalized split
moment has limit
$1+3\sum_{i=1}^2\mathbf{1}_{\{A\simeq\operatorname{Ad}\tau_i\}}$.
By \eqref{eq:twoindmass} this exceeds one. The two adjoints are distinct,
so precisely one is $A$. Denote the other by $A'$.
Their unordered good parameters are those of the two
degree-three characters $u,u'$ of $A_5$. Thus $A+A'=u+u'$
on traces of every good power, without a fixed orientation.
The fields are disjoint since $J$ is solvable and $A_5$ simple.

\begin{iqlemma}\label{lem:pentagongap}
For $h=1,2$ let $V_h$ be the defining representation with $\zeta$
replaced by $\zeta^h$. There is a unitary cuspidal descent $\Pi_h$
of its match over $K^B$, with trivial determinant. On powers with
$\eta=1$ the parameters agree. On outer powers with $hj=0,\pm2$
the sum of the weights of mismatches converges for real $s>1/2$
and is $O(1/\delta)$ at $s=1/2+\delta$.
\end{iqlemma}
\begin{proof}
The restriction to $B$ is irreducible by the distinct $Z$-lines
and transitive shift. Applying \cite[Corollary~6.10, p.~50]{CompSA} to
the nilpotent image, we obtain a cusp. The cusp is invariant under the quadratic
action by extension of the representation and strong multiplicity
one. Applying \cite[Theorem~5.2, p.~41]{CompBI}, we obtain the descent. The descent is cuspidal
since its restriction is, and its central character is trivial
on norms since $\det V_h=1$ (verify this on the five generators).
Exactly one of the two quadratic choices has trivial determinant
since the degree is odd.

At a split power matching follows from restriction. At an outer
power the squared roots agree by quadratic restriction. The finite
roots, after division by $\zeta^{hl}$, are $1,\pm\zeta^r,\pm\zeta^{-r}$
with $r=hj$. Thus the descended normalized trace is
\[
 t=(-1)^{i+k}+(2-2i)\zeta^r+(2-2k)\zeta^{-r},\qquad 0\le i,k\le2,
\]
where $i,k$ count negative signs in the repeated square classes
and the determinant fixes the remaining sign. For $r=0$ the
possible traces are $5,1,-3$, and $1$ gives the true list.
For $r=\pm2$ the true list has $i=k=1$. Substitution gives
the other squared moduli, up to interchange,
$5,6+\sqrt5,11-2\sqrt5,4-\sqrt5,9+4\sqrt5$.
Hence $D=|\tr\Pi_h|^2-|\tr V_h|^2$ is at least $3-\sqrt5$
on these mismatches and zero on matches.

For $\chi=\kappa^b\eta^e$ put
\[
 R_\chi=L^S(s,(\Pi_h\otimes\chi)\times\Pi_h^\vee),\qquad
 H_\chi=L^S(s,\operatorname{End}(V_h)\otimes\chi).
\]
Then $R_\chi R_{\chi\eta}=H_\chi H_{\chi\eta}$ by split
matching and outer cancellation. Apply \cite[Theorem 1.1, p.~8]{CompAH}
including its Dedekind assertion. Both finite factors are nonzero
on $(1/2,1)$, so both holomorphic Rankin factors are nonzero there.
At one only the trivial twist gives a pole, simple on both sides.
Indeed $\eta$ changes determinant, and for $b\ne0$ restriction to
$B$ rules out a self-twist by the nonzero trace at $Q$,
$1+2(\zeta^h+\zeta^{-h})=\pm\sqrt5$, and Chebotarev.
Here and below use the Rankin pole and local bounds in
the proof of Lemma~\ref{lem:means} and
\cite[\S\S3.1--3.2, (3.2), (3.4)]{Thorner}. Deleting a finite
local factor multiplies by a polynomial in $q_v^{-s}$, nonzero
at one by the strict local bounds. Possible zeros of these
polynomials inside the interval are excluded for the products
above by their identity with the nonvanishing finite side.

Now $\mathcal D(R_\chi/H_\chi)$ has coefficients $\chi D$ before the
weight. Fourier inversion on the quotient of order ten restricts
$D$ to the indicated outer blocks. This nonnegative series is
regular along $(1/2,1]$, with at most a simple pole at half.
Landau's theorem gives convergence above half and the claimed
bound follows from the gap.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:pentagon}]
Choose a real class function $f$ with sign $(u-u')/\sqrt5$
on the \emph{untested} five-cycle class selected by each auxiliary
class. On $B$ take values $\pm1$. On $aQ^jz^l$ for $j\ne0$
use constants $\pm1$ or
\[
 \pm\big(2b\cos(2\pi(hl-m)/5)-1\big),\qquad b=\pm1,\quad m\in\mathbf F_5.
\]
The positive indices before the overall sign form a singleton
for $b=1$ and a neighboring pair for $b=-1$. Complements give
the remaining proper intervals. At $j=0$ expand the chosen signs
in all five frequencies of $l$. None of the weights vanishes.

We show that the series with coefficients $(A-u)f$, evaluated at
Frobenius powers, is holomorphic along $(1/2,1]$ and $O(1/\delta)$
at $1/2+\delta$. For a representation $V$ of $J$ with a unitary isobaric
match $Y$ having no degree-three constituent, this assertion with
$V$ in place of $f$ follows from
\[
 L^S(s,A\times Y)L^S(s,A'\times Y)
   =L^S(s,u\otimes V)L^S(s,u'\otimes V).
\]
Both left factors are holomorphic there by the degree condition.
The right factors are units by disjointness and
\cite[Theorem 1.1, p.~8]{CompAH}. Take the negative logarithmic
derivative of the first left factor divided by the first right
factor. At half it has at most a simple pole.

This covers the part supported on $B$: it is induced from
$f|_B/2$ by conjugation invariance. Decompose into irreducibles
over $B$ and apply \cite[Corollary~6.10 and Theorem~6.12,
pp.~50--51]{CompSA}. By \cite[Theorem~5.2, p.~41]{CompBI} each induction
of a cusp is either cuspidal of twice the inducing degree or the sum
of the two quadratic descents of the original degree. The degrees
over $B$ are powers of five. This argument also covers quotient
characters by class field theory.

On an outer block the indicator is
$(1-\eta)\sum_{b=0}^4\zeta^{-bj}\kappa^b/10$.
Multiply it by the constant and trace modes of $f$:
$\tr V_h=\zeta^{hl}$ and its conjugate supply the nonconstant
modes, using both $h$ at zero. For each quotient twist $\chi$,
the product of the four Rankin factors for $A,A'$ against
$\Pi_h\chi,\Pi_h\chi\eta$ equals the finite product for
$(u+u')\otimes V_h\otimes\chi(1+\eta)$, by split matching and outer
cancellation. As above each Rankin factor is nonzero on $(1/2,1]$.
At a good power write $t=\tr\Pi_h$, $v=\tr V_h$ and interpret
$A,u$ as traces. In the difference of negative logarithmic derivatives
for $A$ against $\Pi_h\chi$ and for $u\otimes V_h\chi$ the coefficient is
\[
             At\chi-uv\chi=(A-u)v\chi+A(t-v)\chi .
\]
The twist is the same on both sides, also for nonreal $\chi$.
For the conjugate mode replace $\Pi_h,V_h$ by their duals
\emph{before} twisting. Sum the twists in the indicator first.
The error is then supported on the selected block, where
Lemma~\ref{lem:pentagongap} and bounded traces give absolute convergence
above half and the required endpoint bound.

\noindent To remove higher powers and higher absolute degrees,
write $q_v=p^{f_v}$. In the projected series the trace coefficients
are bounded. For $\sigma=\Re s>1/2$, the unwanted terms over $p$
are bounded in absolute sum by a constant times
\[
  (\log p)\sum_{v\mid p} f_v \sum_{m:\,mf_v\ge2}p^{-mf_v\sigma}
  \ll_F (\log p)p^{-2\sigma},
\]
since $\sum_{v\mid p} f_v\le [F:\mathbf Q]$ and the geometric
denominator is at least $1-2^{-1/2}$. This gives normal convergence
above half and a bound $O(1/\delta)$ at $1/2+\delta$ by comparison
with $-\zeta'/\zeta(1+2\delta)$. No term over an omitted prime
is reinserted. On the remaining primes the series equals
$\sqrt5(T_f-U_f)$, with tested and untested errors weighted by
$|f|$. The hypothesized sequence gives convergence of $T_f$
above half by positivity. Hence $U_f$ continues regularly there
on the real axis and converges by Landau. Along the same sequence
both sums are $O(1/\delta)$. Since $\min |f|>0$, apply
\eqref{eq:adjquint}. Conversely a match leaves only
finitely many errors.
\end{proof}

\paragraph{Why the weights enlarge the range.}
For comparison, the induced linear characters in
\eqref{eq:quintcubicpart} are constant on the five indices of
each outer block. Indeed let $N=\langle X,Z,z\rangle$ and
$g=aQ^jz^l$. On $N/\langle z\rangle$ the action of $g$ is
minus a unipotent shear, so the commutators with $g$ generate
$N$ modulo the center and hence generate $N$ by $[Z,X]=z$.
Every allowed chain containing $g$ retains $N$: the successive
quotients are cyclic since three does not divide $|J|$.
The smallest member containing $g$ is therefore $\langle g,N\rangle$,
which is $J$ for $j\ne0$ and $\ker\kappa$ otherwise.
Its derived subgroup is $N$. Thus the part in \eqref{eq:quintcubicpart} is $gN$.

The interval restriction is sharp for the particular real span
used on a nonzero block. An affine function of the two coordinates
of $\zeta^{hl}$ selects a half-plane and hence consecutive vertices.
Using values only in $\{1,-1\}$ instead would force constancy:
the vanishing Fourier coefficient at the missing frequency gives
a rational polynomial of degree at most four vanishing at a primitive
fifth root, hence a multiple of $1+x+x^2+x^3+x^4$.
This does not exclude other analytic criteria.

\paragraph{Two invariant spaces in place of a full parameter.}
Return to the quintic induction $\mathcal I_1(D/F)$, which holds by \cite[Theorem~1.1(2)]{CompBI},
and split moment \eqref{eq:twoindmass}. The following
criterion uses no zero hypothesis. Put $G=\Gal(P/F)$.
A match with projective field $P$ exists if and only
if there are a group $K$ mapping onto $G$ by $p_K$,
a complex representation $W$ of $K$ of dimension
three and, at good absolute degree-one primes of
order five, lifts $x_v$ of $g_v$ such that
\begin{equation}\label{eq:quintfixedgap}
 \dim W^{\ker p_K}>\dim W^K,\qquad
 \liminf_{\delta\downarrow0}\delta
 \sum_{\substack{f_v=1,\ \ord(g_v)=5\\
  |\tr W(x_v)-(|b_v|^2-1)|\ge\sqrt5/2}}
       (\log q_v)q_v^{-1/2-\delta}<\infty .
\end{equation}
There is no requirement on the lifts at other primes.
For necessity take $K=G$ and the adjoint of the
matching projectivization, whose character has squared
norm one as computed before \eqref{eq:adjquint}.
Finitely many exceptions have no effect.

Conversely $W^{\ker p_K}$ is a representation of $G$
containing a nontrivial irreducible constituent by
the strict inequality and averaging over $G$.
The irreducible degrees of $G$ are $1,3,3,4,5$:
the characters $1,u,u',y,z$ above are distinct of
norm one and their squared degrees sum to $60$.
Hence this constituent already fills $W$. In
particular every lift gives the same character, either
$u$ throughout or $u'$ throughout. At order five the
only nonzero discrepancy is now $\sqrt5$, by the
order calculation following \eqref{eq:twoindmass}.
Elsewhere the discrepancy vanishes outside finitely
many places. Thus the second condition gives exactly
the required finiteness in \eqref{eq:adjquint} for
that character. This proves the criterion.
In particular the dimension gap forces an orientation
even before the prime comparison is used. Constructing
the lifts with the stated trace accuracy remains the
substantive arithmetic requirement.

For a compact $K$ and continuous maps, the dimension
gap is the strict inequality between the kernel and
group averages of $\tr W$, using probability Haar
measures. Indeed each averaged operator has invariant
image and fixes the invariant vectors. In particular,
suppose there are lifts at all good primes with
$\tr W(x_v)=|b_v|^2-1$. For the gap it suffices to
identify just two prime averages with Haar averages:
the ordinary average of this trace and the average
conditioned on complete splitting in $P$. The first
is zero by Lemma~\ref{lem:means}, the second three
by the split calculation above. This argument
requires neither equidistribution of every continuous
class function nor a prior finite image theorem.
It still requires the common representation and
the compatibility of the two averages.

\paragraph{Why density alone does not give the weighted comparison.}
Even with $K=G$, the two averages and the order
conditions by themselves do not control the error
sum in \eqref{eq:quintfixedgap}, as the following model
at the level of local data shows. Fix either order-five
class and choose $1/2<\theta<1$. For all sufficiently
large integers $j$ select $\lfloor 2^{j\theta}\rfloor$
absolute degree-one primes of that class with norm
in $[2^j,2^{j+1})$. There are enough by Chebotarev
in prime-counting form \cite[Theorem~1.1, p.~2]{TZ}
applied at both endpoints for the fixed extension
$P/F$. Any exceptional exponent is fixed and less
than one.

Thus the class count is asymptotic
to $2^j/(5j\log 2)$ and higher degrees contribute
$O_F(2^{j/2})$. At these primes replace $u(g_v)$
by $u'(g_v)$, keeping $u$ everywhere else. The
resulting local traces are realized by eigenvalue
ratios of the prescribed orders: use the second
embedding at the selected primes, including for all
their powers. One can give the two unitary roots any
prescribed unit determinant by a common scalar.

The altered set has convergent sum of reciprocal
norms by comparison with $\sum_j2^{-j(1-\theta)}$.
Thus even every bounded joint function of the adjoint
traces and Frobenius classes has unchanged Dirichlet
mean whenever the original mean exists. Yet for
$0<\delta<\theta-1/2$ the contribution of the
$j$th block to the error sum for $u$ is
$\gg j2^{j(\theta-1/2-\delta)}$. For $u'$ the
untouched order-five class already gives divergence.
This example asserts no automorphy. It separates
prime averages from the pointwise or weighted
comparison needed to pass from prime elements to a match.

\paragraph{Two simultaneous trace functions.}
Keep the quintic induction and \eqref{eq:twoindmass}.
One can dispense with a specified map from the
parameter group to $G=\Gal(P/F)$ entirely.
Write $b_C=\Ind_C^G\lambda$ as in
\eqref{eq:quintdecomp}. A match with projective field
$P$ exists if and only if there is a subgroup
$K\subseteq SO(3)\times U(12)$ with the following
property. For all but finitely many absolute degree-one
primes there are elements $(R_v,B_v)\in K$ with
\begin{equation}\label{eq:quintjointlabels}
       \tr R_v=|b_v|^2-1,\qquad
       \tr B_v=b_C(g_v),
\end{equation}
and the union of their $K$-conjugacy classes is dense
in $K$ even after deleting finitely many more primes.
There is no automorphic induction assumption in degree
twelve here. The second trace is prescribed by the
finite character itself.

Necessity follows by taking the image of $G$ under
the matching projective rotation representation and
the unitary induced representation. Indeed a finite
image can be unitarized by averaging, and the adjoint
action on trace-zero Hermitian matrices gives the
rotations as in Corollary~\ref{cor:icosdist}.
Chebotarev supplies every class even among the
absolute degree-one primes by the counting argument
above.

Conversely, discard the exceptions to the local order
calculation. By continuity, every pair $(R,B)\in K$
has a trace pair in the finite set occurring on the
prime elements. In particular the orders of rotations belong
to $\{1,2,3,5\}$, since a rotation of angle $\theta$
has trace $1+2\cos\theta$. Also
\[
                 R=1\quad\Longleftrightarrow\quad
                      \tr B=12\quad\Longleftrightarrow\quad B=1.
\]
Indeed $b_C$ is twelve at the identity, zero at
orders two and three and $u-1$ at order five.
A unitary matrix of trace its dimension is the
identity. Thus $B$ is a function of $R$, in fact a
representation of the rotation image $J$. This image
is finite: trace three is isolated among the allowed
values, hence the identity is isolated even in the
closure of $J$, which is a compact group.

Every Sylow five-subgroup of $J$ is cyclic of order
five. Such subgroups exist by Chebotarev and the
order calculation. A nontrivial finite five-group
has a nonidentity central element by the class
equation. In $SO(3)$ the centralizer of a rotation
of order five consists of rotations about the same
axis: reversing the axis would invert the rotation.
The subgroup thus lies in a circle and every element
has fifth power one. By Sylow conjugacy, any two
rotations in $J$ of order five and equal trace are
conjugate in $J$ up to inversion, since this holds
inside one cyclic subgroup.

The second trace is
real, so it is unchanged by inversion as well.
Consequently at order five $\tr B$ is a function
of $\tr R$. Both possible second traces occur by
Chebotarev, and there are only two possible first
traces. The function must be a bijection. Hence
$\tr R_v$ follows either $u$ throughout or $u'$
throughout at order five. At the other orders
both assignments agree. This gives
\eqref{eq:adjquint} for one assignment and finishes
the proof.

The permutation action on the five letters cannot
replace $b_C$ in this criterion without further hypotheses.
For the modified local data above take $K$ to be
the image of $G$ under the rotation representation
of character $u$ and the permutation representation.
At every modified prime use the image of the square
of $g_v$ as the pair of components. Squaring exchanges
the two order-five classes but leaves the permutation
cycle type unchanged. At unmodified primes use the
original pair. Every class still occurs infinitely
often, so even the density requirement holds.
The resulting first traces fail both weighted
comparisons. Thus agreement on permutation spectra
alone does not determine the simultaneous components.

\paragraph{Aligning degree-one primes over two fields.}
We give a sufficient construction of the joint traces
in \eqref{eq:quintjointlabels}. It suffices to specify the prime classes of
$F$ and $E=P^C$ separately on the same group. We
will deduce the map between their coset spaces.

For a field $D$ let $T_D$ be its idèle class group
modulo the finite local units and the positive real
scalars embedded diagonally at infinity. This is
compact Hausdorff: dividing by the scalar of the
same module identifies the quotient by the scalars
with the norm-one class group, compact by
\cite[Ch.~V, 4.4, pp.~171--172]{CFT}, and the finite
units have compact image. Write $[v]$ for the class
of a local uniformizer. For distinct degree-one
primes $v,v'$ above the same rational prime, no
positive powers with common exponent coincide in
$T_D$. Indeed an equality would make the quotient
of the two uniformizer powers a principal idèle
times finite units and a positive scalar. Its module
is one, forcing the scalar to be one. The principal
element then has every archimedean component one,
so is itself one, contradicting the finite valuations.
The norm $T_E\to T_F$ takes $[w]$ to $[v]$ for
$w\mid v$ of relative degree one.

The data and hypotheses are as follows. Let $Z$ be a topological
group with a continuous homomorphism $r:\mathbf R\to Z$
and elements $\theta_p$ for the rational primes.
For each $D=F,E$ let $S_D$ be a transitive finite
continuous $Z$-set of cardinality $[D:\mathbf Q]$.
For each $x\in S_D$ write $Z_x$ for its stabilizer
and give a continuous homomorphism $c_x:Z_x\to T_D$.
Require $c_{zx}(zuz^{-1})=c_x(u)$ for $u\in Z_x$.
Assume the following.
\begin{enumerate}
\item For every nonempty open $U\subset Z$ and
every cofinite set of rational primes, for all
sufficiently large integers $k$ there is a conjugate
$\theta$ of some $\theta_p$ in that set with
$\theta r(-k)\in U$.
\item For almost all $p$, the fixed points of
$\theta_p$ in $S_D$ correspond bijectively to the
absolute degree-one primes $v$ of $D$ over $p$,
with $c_x(\theta_p)=[v]$. Transport these primes
by conjugation. They are unambiguous by the
separation of prime classes above.
\item At one point $x_0\in S_F$ there is a continuous
homomorphism $R:Z_{x_0}\to SO(3)$ taking each such
conjugate fixing $x_0$, with prime $v$, to a rotation
of trace $|b_v|^2-1$. At one point of $S_E$ there is
a continuous unitary character taking the corresponding
values $\lambda(\Frob_w)$ for primes $w$. Both
requirements may omit finitely many rational primes.
\end{enumerate}
The last character is a separate hypothesis since a
ramified character need not factor through $T_E$.

First, in every open subgroup $H$ of $Z$ the indicated
conjugates lying in $H$ have dense image in the closure
of the image of any continuous homomorphism $f$ to a
compact group, even after finite deletions. Indeed
$r(\mathbf R)\subset H$ by connectedness. Arbitrarily
large positive powers of $f(r(1))$ approach the
identity in the sense of neighborhoods: cover the
compact group by finitely many translates of a small
neighborhood and take two powers with arbitrarily
large index difference in one translate. For an open
neighborhood of $f(z)$, $z\in H$, choose neighborhoods
of $f(z)$ and one whose product is contained in it.
Apply the first hypothesis to the inverse image in $H$
of the former and use a sufficiently large returning
power in the latter. This proves the density assertion.

Let $N$ be the kernel of the action on both sets.
It is normal, open and of finite index. Fix $y\in S_E$.
For every good conjugate $\theta\in N$ all points
are fixed, so the prime at $y$ lies above the prime
at some point $x\in S_F$. Thus
\[
 N=\bigcup_{x\in S_F}
   \{u\in N:\operatorname{Norm}_{E/F}c_y(u)=c_x(u)\}.
\]
Indeed apply the density assertion to the product
of all the indicated compact class maps and use
closedness of this finite union of equalities.
One of the kernels in the union has finite index.
For an elementary proof, the maps of which they
are kernels have abelian targets. If each image
were infinite, choose for each map $m>|S_F|$ elements
with distinct images under that map. Multiply one
independent uniform choice from each list. Conditioning
on the other choices bounds the probability of
belonging to each kernel by $1/m$, a contradiction.

Consequently for some $x=x(y)$ the two maps agree
on $N$ after raising to a common positive power.
This $x$ is unique: evaluate two proposed equalities
at a good conjugate in $N$, which exists by the
first hypothesis, and use separation of the prime classes.
Equivariance and normality now imply $x(zy)=zx(y)$.
Thus $S_E\to S_F$ is surjective with fibers of size
$[E:F]=12$. If a good conjugate fixes $y$, it fixes
$x(y)$, and raising it to $[Z:N]$ puts it in $N$.
The power equality and separation again show that
the prime at $y$ lies above the prime at $x(y)$.

Take $y_0$ above $x_0$ and transport the given
character by conjugation to $Z_{y_0}$. Induce it
to $Z_{x_0}$, obtaining a continuous unitary
representation $B$ of degree twelve since the
cosets are the points of the fiber. For a good
conjugate fixing $x_0$ with prime $v$, the diagonal
entries from fixed cosets give exactly
\[
    \tr B(\theta)=
       \sum_{\substack{w\mid v\\ f(w/v)=1}}\lambda(\Frob_w)
       =b_C(g_v).
\]
The last equality is the same fixed-coset calculation
in $G/C$: the unramified primes above $v$ correspond
to Frobenius orbits, with the fixed points giving
the transported character values. Here absolute
degree one of $v$ is needed to use the fixed
points upstairs. For each $v$ the conjugates fixing $x_0$
that correspond to $v$ form one $Z_{x_0}$-conjugacy
class, since they arise by moving the unique point
of $\theta_p$ indexed by $v$ to $x_0$. Applying the
density assertion to $(R,B)$ gives precisely
\eqref{eq:quintjointlabels}. This proves the
conditional construction. In particular the argument
does not construct the rotation representation from
the separate arithmetic data at primes.

\paragraph{Recovering the two order-five classes from the top field.}
One can omit the separate classes for $E$ and their
character if the classes for $P$ record a finite
congruence level. For a positive rational integer
$m$ let $T_D(m)$ be defined as $T_D$ above, replacing
the finite units by those congruent to one modulo
$m\mathcal O_D$ at the primes dividing $m$. This is
again compact Hausdorff by the same argument.
Choose $m$ so that reciprocity for $P/E$ factors
through $T_E(m)$. Indeed $P/E$ is cyclic of order
five. Its Artin map kills positive scalars and an
open subgroup of the finite units, hence the indicated
subgroup for sufficiently divisible $m$. It kills
idèle norms from $P$, and at unramified primes sends
a uniformizer to arithmetic Frobenius
\cite[Ch.~III, pp.~101--102, Proposition~1.9, and
Ch.~V, pp.~178--179, Proposition~5.2 and Theorem~5.3]{CFT}.

Use the preceding data and hypotheses for $Z,F$ and the rotation
representation. In place of $S_E$ take $S_P$ with
class maps into $T_P(m)$. Require the same fixed
point rule away from the exceptional primes and $m$.
Also require that if $y\in S_P$ lies in a cycle of
length $f$ of a good conjugate $\theta$ over $p$,
then $c_y(\theta^f)=[w]$ for a prime $w$ of $P$
of absolute degree $f$ over $p$. As usual we discard
primes ramified in the normal closure over $\mathbf Q$.
We prove that these data and hypotheses suffice for a match with
projective field $P$.

First apply the preceding alignment argument after
forgetting the congruence level to obtain the map
$x:S_P\to S_F$. Moreover $G=\Gal(P/F)$ acts on
$S_P$ over $S_F$, commuting with $Z$, and
\begin{equation}\label{eq:quintdeck}
     Z_{\sigma y}=Z_y,\qquad
     c_{\sigma y}(u)=\sigma c_y(u)\quad (u\in Z_y).
\end{equation}
We verify this. On the common action kernel
$N$, compare $\sigma c_y$ with all $c_{y'}$ after
forgetting the level. At each good conjugate in $N$
the transformed prime occurs exactly once. The same
finite union of kernels argument gives a unique
$y'=\sigma y$ whose map agrees up to a fixed common
power. At every such conjugate its prime is exactly
the transformed one by separation, so these maps give
a group action preserving the fibers. Uniqueness and
equivariance give commutation with $Z$ and equality
of stabilizers. On each fiber the action is simply
transitive: evaluate at one good conjugate in $N$,
where the fiber consists of the sixty primes over
a completely split prime. For any good conjugate
fixing $y$, raising it to $[Z:N]$ shows again that
the prime at $\sigma y$ is the transformed prime.
Hence the equality of class values holds at full
level there, since the classes are uniformizer classes
away from $m$. Density in the compact image of the
two maps on $Z_y$ proves \eqref{eq:quintdeck}.

Fix $y$ above $x_0$. Define $q:Z_{x_0}\to G$ by
$zy=q(z)^{-1}y$. This is a continuous surjective
homomorphism by commutation and transitivity on the
fiber. If a good conjugate $\theta$ fixing $x_0$
corresponds to $v$, put $f=\ord(q(\theta))$. Its cycle
at $y$ has length $f$, so $c_y(\theta^f)=[w]$ as
above. In fact $w\mid v$: the common power equality
for the norm and $c_{x_0}$ on $N$, applied to a
power of $\theta^f$, identifies positive powers of
$\operatorname{Norm}_{P/F}[w]$ and $[v]^f$.
The same valuation argument as before works also
for primes of different degrees, since the two
idèles being compared have the same module and
their finite supports must coincide. Thus $f$ is
the residue degree over $v$. Also $q(\theta)$ fixes
$w$ by equivariance and \eqref{eq:quintdeck} applied
to $\theta^f$, using separation of classes of equal
degree. It therefore generates the decomposition
group at $w$, which has order $f$.

It follows already that $R$ factors through $q$.
Indeed for good conjugates in $\ker q$ the prime
$v$ splits completely, so $\tr R(\theta)=3$ by the
quintic order calculation. Density in the compact
rotation image of this open kernel gives triviality
there. The resulting representation of $G$ is
nontrivial by the primes of order five. Its complex
character is $u$ or $u'$ by the degree calculation
in \eqref{eq:quintfixedgap}. It remains to compare
$q(\theta)$ with arithmetic Frobenius, since merely
generating the same cyclic group would not suffice.

Write $C=\langle\sigma\rangle$ and take
$t\in Z_{x_0}$ with $q(t)=\sigma$. On $Z_y=\ker q$
we have
\[
 c_y(tnt^{-1})=c_{t^{-1}y}(n)=\sigma c_y(n).
\]
Consequently, for $q(\theta)=\sigma^j$, $1\le j\le4$,
writing $\theta=nt^j$ gives
\begin{equation}\label{eq:quintnormpower}
 c_y(\theta^5)=c_y(t^5)^j\prod_{\gamma\in C}\gamma c_y(n).
\end{equation}
Indeed the five conjugations by $t^{ij}$,
$0\le i<5$, run through the actions of $C$.

The diagonal idèle inclusion induces an injection
$\iota_m:T_E(m)\to T_P(m)$. To determine the kernel,
suppose an included idèle is a principal idèle of
$P$ times a positive scalar and allowed finite units.
Its archimedean components force the principal
element to be fixed by $C$, since both the included
idèle and the scalar are fixed and the units have
trivial archimedean components. Thus this element
belongs to $E$, and the unit conditions descend
because valuations and the valuations of $m$ scale
by the same ramification index. This proves injectivity.
The product in \eqref{eq:quintnormpower} is the
inclusion of an idèle norm, as follows by multiplying
the conjugates at each place. Such norms are
well defined at this level since products of units
congruent to one remain congruent to one.

We may take $t$ itself to be a good conjugate with
$q(t)=\sigma$, by density for the finite quotient.
For any such $t$, its prime $w_0$ in $P$ is inert
over $w_0|_E$ in the sense that the latter has just
one prime above it of residue degree five. Thus
$c_y(t^5)=[w_0]=\iota_m([w_0|_E])$, since the prime
is unramified. Likewise for $\theta$ as in
\eqref{eq:quintnormpower}, its prime $w$ gives
$c_y(\theta^5)=\iota_m([w|_E])$. By injectivity
and reciprocity we get
\[
 \Frob_{w|_E}(P/E)=\Frob_{w_0|_E}(P/E)^j .
\]
Both primes downstairs in $E$ have degree one over
the corresponding primes of $F$, so these are also
the arithmetic Frobenius elements at the indicated
primes of $P$ over $F$. Writing the right-hand base
as $\sigma^l$ fixes one $l$ prime to five. Every
order-five $q(\theta)$ can be conjugated into $C$
by a lift in $Z_{x_0}$, preserving $v$. Hence
$g_v$ is conjugate to $q(\theta)^l$ at all these
primes. This single power either preserves both
classes or interchanges them throughout. By the
order calculation elsewhere, \eqref{eq:adjquint}
now gives the match. The extra level was used to
apply reciprocity on the quotient by norms. The
argument does not assert that the coarse cycle data
alone suffice for this.

\paragraph{Recovering the congruence level from finitely many lines.}
Keep the preceding hypotheses except that the class
maps for $P$ now take values in $T_P$ and the cycle
rule is imposed only there. The following finite
supplement suffices. Choose unitary Hecke characters
$\chi_1,\dots,\chi_s$ factoring through $T_P(m)$
whose restrictions generate the character group of
\[
                  D_m=\ker(T_P(m)\longrightarrow T_P).
\]
For each $i$ separately suppose that on the same $Z$
there is a transitive set with the coarse cycle data for
$P$ and a continuous unitary character of one point
stabilizer. Transport it to all points by conjugation,
which is well defined because a character is invariant
under inner conjugation. Require that for all but
finitely many rational primes, on a cycle of length
$f$ indexed by by $w$ the transported character at a
point of that cycle takes the value $\chi_i([w])$
on $\theta^f$. The exceptional sets may depend on $i$.

Such a finite list of arithmetic characters exists.
Indeed $D_m$ is a quotient of the finite group of
residue units modulo $m$. The separation argument
in Subsection~\ref{ssec:asaisym} applies at this
fixed level: the connected archimedean image modulo
positive scalars is a torus of finite index by the
logarithmic unit lattice \cite[Theorem~5.9, p.~88]{ANT}.
The positive units congruent to one have finite
index in the units, so the same lattice argument
applies with the congruence imposed. The finitely
many other components come from the ideal classes,
real signs and residue units. To extend a character
of $D_m$, first extend its restriction to the
intersection with this torus.

In coordinates
$(\mathbf R/\mathbf Z)^d$ that finite intersection
lies in the $N$-torsion for some $N$. Extend to
the $N$-torsion by adjoining generators, at each
step choosing an $l$th root of the prescribed value
on the $l$th power when the new coset has order $l$.
A character of the $N$-torsion is a product of
integer powers of the coordinate characters. Extend
by that product to the torus, combine with the given
character on $D_m$ by agreement on the intersection,
and again adjoin generators for the finite quotient.
Continuity follows since the torus is open. Thus one
may take just one extension per generator of the
dual of $D_m$.

To verify simultaneity, compare each additional set
with $S_P$ by the common kernel argument for equal
fields, with the identity in place of the norm.
It gives a $Z$-equivariant bijection since the sizes
are equal. This bijection preserves the prime of
every cycle, including cycles of length greater than
one. Indeed at corresponding points the cycle lengths
agree by equivariance. Raise $\theta^f$ to the index
of the common kernel, then use the common power
equality there. The resulting equality of powers of
prime classes of the same degree forces equality of
the primes. Consequently the transported characters
$\chi_{i,y}$ can all be read on the same stabilizer
$Z_y$ with the same cycle data.

The continuous homomorphism
\[
 \Phi:T_P(m)\longrightarrow T_P\times U(1)^s,\qquad
 a\longmapsto(\bar a,\chi_1(a),\ldots,\chi_s(a))
\]
is injective since characters of the finite abelian
kernel separate its points. It is a homeomorphism
onto a closed subgroup by compactness. At every good
conjugate fixing $y$, the tuple
$(c_y,\chi_{1,y},\ldots,\chi_{s,y})$ belongs to this
subgroup by the degree-one rule. Density on $Z_y$
in this compact target therefore puts the whole
image in the subgroup. Composing with $\Phi^{-1}$
gives continuous class maps to $T_P(m)$, equivariant
by construction. At $\theta^f$ their values are the
required full classes by the cycle rule on every
coordinate. This establishes the hypotheses used in
\eqref{eq:quintdeck} and \eqref{eq:quintnormpower}.

The distinction between finitely many characters
and characters of finite order matters at fixed
level. For example take $D=\mathbf Q(\sqrt2)$,
$m=3$ and the totally positive unit
$\varepsilon=(1+\sqrt2)^2$. The idèle with finite
part $\varepsilon$ and infinite part one gives a
nonidentity element in the kernel of
$T_D(3)\to T_D$. Indeed $\varepsilon-1=2+2\sqrt2$
has norm $-4$, so the congruence fails, and an
annulling principal element would have to be a
rational positive unit by the archimedean coordinates
and finite valuations. Yet the same class is
represented by the infinite component
$\varepsilon^{-1}$ alone. It lies in the connected
component of one and every continuous finite-order
character kills it. This example concerns the
separation step, independently of the particular
extension $P/F$.

\paragraph{One line suffices for the order-five comparison.}
Retain the coarse cycle data for $P$, the classes
for $F$, translated density and the rotation hypothesis.
For the match itself, only one additional unitary
Hecke character of $P$ needs to be realized. Write
$\lambda_E$ for the character of $T_E(m)$ obtained
by composing reciprocity for $P/E$ with the faithful
character $\lambda$ of $C$. Choose a continuous
unitary character $\xi$ of $T_P(m)$ satisfying
\begin{equation}\label{eq:quintsingleline}
                   \xi\circ\iota_m=\lambda_E .
\end{equation}
This is extension along the diagonal idèle inclusion.
Pullback by the idèle norm instead would give the
trivial character.

For existence, $\iota_m$ is injective by the
archimedean argument above and has compact image $H$.
Characters of $T_P(m)$ separate points by the torus
and finite quotient calculation above. For this
particular closed subgroup the extension argument is as follows.
Regard $\lambda_E$ as a character of $H$. Cover the
compact set where $\Re\lambda_E\le1/2$ by finitely
many sets where characters $\nu_j$ of $T_P(m)$
differ from one. Then
$B=\prod_j\frac{1+\Re\nu_j}{2}$ is one at the identity,
takes values in $[0,1]$, and is bounded by some
$\Delta<1$ on that compact set. For large $N$,
\[
        \Re\int_H B^N\overline{\lambda_E}\,d\mu_H>0 .
\]
Indeed a neighborhood with $B>(1+\Delta)/2$ has
positive Haar measure and contributes at least half
its measure times $((1+\Delta)/2)^N$, whereas the
negative part has magnitude at most $\Delta^N$.
Expanding the finite product and integrating characters
shows that some product of powers of the $\nu_j$
restricts to $\lambda_E$. This proves
\eqref{eq:quintsingleline}.

Suppose that on the common group the line $\xi$
is realized as in the preceding paragraph, requiring
its readings only on cycles of lengths one and five.
Use the equal-field alignment to put its character
$\xi_y$ on $Z_y$. All steps through the factorization
of $R$ by $q$ used only coarse cycle data: in particular
\eqref{eq:quintdeck} holds with values in $T_P$.
The same argument shows that if a good conjugate
$n$ fixes $y$ with prime $w$, its prime at $\gamma y$
is $\gamma w$ for every $\gamma\in C$. Hence
\[
 \prod_{\gamma\in C}\xi_{\gamma y}(n)
   =\xi\left(\prod_{\gamma\in C}[\gamma w]\right)
   =\lambda_E(\operatorname{Norm}_{P/E}[w])=1 .
\]
Here the middle product uses the actual arithmetic
classes in $T_P(m)$, without any assumed map from
$Z_y$ to that group. The left side is a continuous
character of $Z_y$ since all the stabilizers agree.
Density on this open subgroup therefore makes the
product identically one.

Take a good $t$ with $q(t)=\sigma$ as above. For a
good $\theta=nt^j$ with $n\in Z_y$ and $1\le j\le4$,
the fifth-power expansion now gives
\[
  \xi_y(\theta^5)=\xi_y(t^5)^j
       \prod_{i=0}^4\xi_{t^{-ij}y}(n)=\xi_y(t^5)^j .
\]
The five points run through the $C$-orbit since
$t^{-1}y=\sigma y$. By the length-five readings and
inertness over $E$, the two values at fifth powers
are $\lambda_E([w|_E])$ and $\lambda_E([w_0|_E])$,
respectively. These evaluations are independent of
the choice of extension $\xi$. Faithfulness of
$\lambda$ gives the same Frobenius power identity
as in \eqref{eq:quintnormpower}, and hence the match.
In particular there is no need to recover the full
congruence class maps for this deduction. The
existence of the arithmetic character and its
realization on the group carrying $R$ are distinct
steps.

\paragraph{A finite-order choice after enlarging the level.}
In fact one can take the single character in
\eqref{eq:quintsingleline} to have order a power of
five, if the modulus may increase. We prove this
for any cyclic extension $P/E$ of degree five
and its faithful reciprocity character $\lambda_E$.

For $D=E,P$ write $A_D(m)$ for the quotient of
$T_D(m)$ by the connected archimedean image.
It is the finite narrow ray class group: in idèle
terms we divide out principal idèles, the connected
archimedean group and the prescribed finite units.
The quotient is finite by the finite-index torus
calculation above.
A finite-order character kills that torus. Hence
at any fixed level through which $\lambda_E$ factors,
a finite-order extension exists exactly when
\begin{equation}\label{eq:quintraykernel}
 \lambda_E\big(\ker(A_E(m)\longrightarrow A_P(m))\big)
                          =\{1\}.
\end{equation}
Indeed this permits descent to the image and then
extension across a finite abelian group by adjoining
generators and taking roots. Restricting the resulting
character to the five-primary part and making it
trivial on the prime-to-five part preserves the
restriction to $A_E(m)$ since $\lambda_E$ has order
five.

We need the following elementary congruence fact.
Given $r\ge1$, there exists an integer $M>0$ such
that every unit of $P$ congruent to one modulo
$M\mathcal O_P$ is a $5^r$th power of a unit of $P$.
Put $n=5^r$. For a unit $u$ which is not an $n$th
power in $P$, some element of the Galois group of
the splitting field of $X^n-u$ fixes no root.
Indeed on numbering the roots by
$\alpha\zeta_n^j$ the action is by affine maps
$j\mapsto aj+b$ modulo $n$. A nonidentity translation
suffices. If there is none, projection to $a$ embeds
the group into the cyclic group
$(\mathbf Z/5^r\mathbf Z)^\times$. Here
$2$ generates this group: it has order four modulo
five, and the binomial expansion gives
$v_5(2^{4\cdot5^k}-1)=k+1$ by induction from
$2^4-1=15$. A generator of the Galois group cannot
fix a root, since that root would then belong to $P$.

Chebotarev \cite[Theorem~8.31, p.~147]{ANT} applied
to this finite Galois splitting field now gives a
prime of $P$ away from $5$ and the discriminant of
the polynomial where $u$ is not an $n$th power
in the residue field. Indeed reduction identifies
the distinct roots with the reduced roots, and a
root in the residue field would be fixed by Frobenius.
There are only finitely many unit classes modulo
$n$th powers by \cite[Theorem~5.9, p.~88]{ANT}
and finiteness of the roots of unity. A root in $P$
of an $n$th power equation for a unit is itself a
unit by valuations. Taking one detecting prime for
each nontrivial class and multiplying the underlying
rational primes gives $M$.

Now fix a modulus $m_0$ for $\lambda_E$.
Choose $r$ so large that $5^{r-1}$ kills the
five-primary parts of both the roots of unity of
$P$ and $(\mathcal O_P/m_0\mathcal O_P)^\times$.
Take $m$ divisible by $m_0$ and the corresponding
$M$. Let an idèle $a$ of $E$ represent an element
of the kernel in \eqref{eq:quintraykernel}. In $P$
its finite part is $x$ times allowed units at level
$m$, for some $x\in P^\times$. Thus for a generator
$\sigma$ of $\Gal(P/E)$,
\[
   \sigma(x)/x=v^{5^r},\qquad v\in\mathcal O_P^\times ,
\]
since the quotient is a unit congruent to one
modulo $m$. Put $b=v^{5^{r-1}}$. The norm of $v$
has $5^r$th power one, so $b$ has norm one. Set
\[
       w=\prod_{j=0}^4\sigma^j(b)^j .
\]
Then $\sigma(w)/w=b^5/\operatorname{Norm}_{P/E}(b)
=\sigma(x)/x$, and $x/w\in E^\times$.
The residue of $b$ modulo $m_0$ has order prime
to five, and so does that of $w$. Take a positive
integer $l$ prime to five killing the latter residue.
The finite components of $a^l/(x/w)^l$ are units
congruent to one at level $m_0$ after inclusion
in $P$, hence also in $E$ by the valuation argument
above. At infinity $\lambda_E$ is trivial, since
the archimedean component group has exponent two.
It follows that $\lambda_E(a)^l=1$, whence
$\lambda_E(a)=1$. This proves \eqref{eq:quintraykernel}
at the enlarged level and gives the asserted
five-power order choice. It does not require
injectivity on the full narrow ray class group.
The common realization of this one finite character
on the stabilizer is still required.

\paragraph{An extension of exact order five.}
There is a sharper construction independent of the
congruence argument. For every cyclic extension
$P/E$ of degree five, the faithful reciprocity
character $\lambda_E$ extends along the diagonal
idèle map to a Hecke character of $P$ of order
\emph{exactly} five. No bound on its conductor is
imposed. We use arithmetic Frobenius throughout
\cite[Ch.~III, pp.~101--102, Proposition~1.9, and
Ch.~V, pp.~178--179, Proposition~5.2 and
Theorems~5.3 and~5.5]{CFT}.

First suppose $E$ contains the fifth roots of unity,
which we identify with the complex fifth roots.
Let $\sigma$ generate $\Gal(P/E)$ and put
$\zeta=\lambda(\sigma)$. There exists $\alpha\ne0$
in $P$ with $\sigma\alpha=\zeta\alpha$:
apply $\sum_{i=0}^4\zeta^{-i}\sigma^i$ to a suitable
element. The operator is nonzero by linear independence
of distinct field automorphisms. Indeed from a shortest
relation evaluated at $xy$ subtract its value at $x$
times one of the automorphisms evaluated at $y$,
choosing $y$ to distinguish two terms. This would
give a shorter nonzero relation. Thus
\[
    a=\alpha^5\in E^\times,\qquad
    P=E(\alpha),\qquad
    \operatorname{Norm}_{P/E}\alpha=\zeta^{10}\alpha^5=a .
\]
For $b$ in a field $D$ containing these roots, denote
by $\kappa_{D,b}$ the Hecke character corresponding
to $g\mapsto g(\sqrt[5]{b})/\sqrt[5]{b}$ for
$b\in D^\times$. This is a character since the
roots of unity are fixed, and it is independent of
the chosen radical. In particular
$\kappa_{E,a}=\lambda_E$. We claim
\begin{equation}\label{eq:quintkummer}
 \kappa_{P,\alpha}|_{\mathbf A_E^\times}
   =\kappa_{E,\operatorname{Norm}_{P/E}\alpha}.
\end{equation}

At an unramified prime $v$ of $E$ away from five
and the zeros and poles of $a$, put $q=q_v$.
Reduction identifies the fifth roots of unity with
their images in the residue field, so $5\mid q-1$.
For $w\mid v$ of degree $f$, the value at a
uniformizer of $w$ reduces to
$\bar\alpha^{(q^f-1)/5}$: the Frobenius acts on a
reduced fifth root by its $q^f$th power. These
characters are unramified here since inertia fixes
the reduction and distinct fifth roots have distinct
reductions. The diagonal uniformizer at $v$ therefore
gives the product over $w\mid v$ of these values.
In the residue field each factor is
\[
 \left(\operatorname{Norm}_{k_w/k_v}
                \bar\alpha\right)^{(q-1)/5},
\]
where $k_v,k_w$ denote residue fields. The product of
the residue norms is the reduction of the field norm,
by reducing the determinant of multiplication on
the product of the unramified integer rings.
This proves equality at good primes. It proves
\eqref{eq:quintkummer} everywhere because the quotient
is a finite-order Hecke character, and a nontrivial
one has nontrivial Frobenius values at infinitely
many primes by class field theory and
\cite[Theorem~8.31, p.~147]{ANT}.

For arbitrary $E$ put $E'=E(\mu_5)$, $P'=PE'$ and
$d=[E':E]$. Since $d\mid4$, restriction identifies
$\Gal(P'/E')$ with $\Gal(P/E)$. Its corresponding
character over $E'$ is
$\lambda_E\circ\operatorname{Norm}_{E'/E}$:
at a good place of residue degree $f$ both sides
raise the value downstairs to the $f$th power,
so the same finite-character argument applies.
By the first case choose an extension $\xi'$ on $P'$
of order five. For an integer $e$ with $ed\equiv1$
modulo five, set
\[
        \xi=\left(\xi'|_{\mathbf A_P^\times}\right)^e .
\]
Indeed an idèle of $E$ embedded into $P'$ via $P$
is the same idèle as when embedded via $E'$, and
its norm from $E'$ to $E$ is its $d$th power.
Thus $\xi|_{\mathbf A_E^\times}=\lambda_E^{de}
=\lambda_E$. Its order divides five and cannot be
one. Enlarging the common rational modulus to include
its conductor gives \eqref{eq:quintsingleline}.
Consequently the one additional line needed in that
argument can be taken to correspond to a cyclic
degree-five extension of $P$. This assertion about
its order imposes no normality over $F$.

\paragraph{Conjugates of the line and its normal closure.}
For the preceding choice of $\xi$, put
$\xi^\sigma(x)=\xi(\sigma^{-1}x)$. Let $\Omega_D$
denote the character of $D$ obtained from the action
on $\mu_{25}$ by the character of
$(\mathbf Z/25\mathbf Z)^\times$ trivial on its
order-four subgroup and sending $1+5j$ to $\zeta^j$.
Here $\zeta=\lambda(\sigma)$ as above. Then
\begin{equation}\label{eq:quintorbit}
                  \xi^\sigma=\xi\,\Omega_P .
\end{equation}
Indeed extend $\sigma$ to $P'$ fixing $E'$. The
conjugate of $\kappa_{P',\alpha}$ is
$\kappa_{P',\sigma\alpha}$ by the residue formula
at good primes. The ratio is $\kappa_{P',\zeta}$,
which equals $\Omega_{P'}$: an automorphism acting
on a fifth root of $\zeta$ by exponent $1+5j$
gives ratio $\zeta^j$. Finally
$\Omega_{P'}=\Omega_P\circ\operatorname{Norm}_{P'/P}$
by the Frobenius power rule. Restricting diagonally
and raising to $e$ proves \eqref{eq:quintorbit}.

Let $L/P$ be the cyclic extension cut out by $\xi$,
and $M$ its normal closure over $E$. Since
$\Omega_P$ is invariant under $\sigma$, the characters
of the conjugate fields span $\langle\xi,\Omega_P\rangle$.
If $\Omega_P$ is nontrivial it is independent of
$\xi$, for otherwise $\xi$ would be invariant,
contradicting \eqref{eq:quintorbit}. The common
kernel thus gives $[M:P]=25$ in this case and
$[M:P]=5$ otherwise. Indeed the joint image of
two independent characters of order five is all
of $\mu_5^2$, since any proper subgroup satisfies
a nontrivial linear relation. Conjugating the
fields corresponds to conjugating their characters
by the Frobenius formula and Chebotarev.

In both cases a lift of $\sigma$ in $\Gal(M/E)$
has order twenty-five. To see this take a prime
of $E$ with Frobenius $\sigma$ in $P/E$ outside
all bad primes. It is inert in $P$, and the fifth
power of a Frobenius lift acts on $L$ by the
nontrivial value of $\xi$ at the prime above it,
by diagonal restriction. Since $\Gal(M/P)$ has
exponent five, the lift has order twenty-five.
Thus $\Gal(M/E)$ is cyclic of order twenty-five
when $\Omega_P=1$. Otherwise it is a nonabelian
semidirect product of a cyclic group of order
twenty-five by one of order five. Indeed the
subgroup generated by the lift has index five
and is normal: the action on its cosets has
transitive image of five-power order in $S_5$,
necessarily of order five. An element of
$\Gal(M/P)$ outside that subgroup supplies a
complement, and noncommutativity follows from
\eqref{eq:quintorbit}.

\paragraph{Only real parts on cycles of length five are needed.}
Retain the coarse cycle data, translated density and
rotation hypothesis as in \eqref{eq:quintsingleline}.
Take $x_0,y,q,C,\sigma$ as in the top field argument.
It suffices to have a continuous character
$\eta:Z_y\to U(1)$ with the following readings for
good rational Frobenius conjugates $\theta$ fixing
$x_0$ and satisfying $q(\theta)\in C\setminus\{1\}$:
\begin{equation}\label{eq:quintrealcycle}
             \Re\eta(\theta^5)=\Re\xi([w]),
\end{equation}
where $w$ is the prime at the cycle of $y$.
There is no prescribed value of $\eta$ on
degree-one primes. As before we allow finitely
many exceptional rational primes.

Fix a good lift $t$ of $\sigma$ and set
$H=q^{-1}(C)$, $N=Z_y=\ker q$. For $n\in N$ put
\[
 D(n)=\prod_{i=0}^4\eta(t^i n t^{-i}).
\]
This is a character of $N$, and for $1\le j\le4$
\[
                \eta((nt^j)^5)=D(n)\eta(t^5)^j .
\]
Indeed conjugation by $t^5\in N$ fixes the character,
so multiplication of the five indices by $j$ just
permutes the factors. For good $\theta$ over
$\sigma$, the value $\xi([w])$ equals
$\lambda_E([w|_E])$ and is a primitive fifth root,
by inertness. Two unit complex numbers with the
same real part agree up to inversion. Thus
$\eta(\theta^5)\in\mu_5\setminus\{1\}$.

The same containment holds for every element of
$Nt$ in place of $\theta$. Indeed apply the compact
density assertion on $H$ to the product of $q|_H$
and the unitary induction $\operatorname{Ind}_N^H\eta$.
The latter is continuous by its five-coset matrix
formula, and the diagonal entry at the identity coset
of the fifth power of its matrix on $Nt$ is exactly
$\eta((nt)^5)$. The condition on this entry is
closed and the fiber over $\sigma$ is open in the
image. Consequently the coset $D(N)\eta(t^5)$
is contained in $\mu_5\setminus\{1\}$. A nontrivial
subgroup of $\mu_5$ would give the entire group,
so $D=1$.

Write $\eta(t^5)=\lambda(\sigma)^l$ with $5\nmid l$.
Now \eqref{eq:quintrealcycle} at $nt^j$ implies
that the arithmetic Frobenius at $w$ over $F$ is
$\sigma^{lj}$ or $\sigma^{-lj}$. These are conjugate
in $G$ since the normalizer of $C$ acts by inversion.
Conjugating into $C$ as before gives a single choice
of the order-five assignment and hence the match.
The reduction uses actual length-five readings:
it does not derive them from degree-one averages.

\paragraph{The obstruction to the character on the stabilizer.}
The group here need not be locally compact.
Map $N$ by evaluation into the product of circles
indexed by all its continuous unitary characters,
and let $A$ be the closure of the image. Write
$[n]$ for the image of $n$. Conjugation by $t$
permutes the coordinates and induces an automorphism
$s$ of $A$ with $s^5=1$, since inner automorphisms
of $N$ act trivially. Put
\[
 B(a)=\prod_{i=0}^4s^i(a),\qquad
 b=[t^5],\qquad \delta=b B(A)\in A^s/B(A),
\]
where $A^s$ is the fixed subgroup. The image $B(A)$
is compact, $s(b)=b$, and $b^5=B(b)$. Replacing $t$
by $nt$ leaves $s$ unchanged and multiplies $b$ by
$B([n])$. Thus $\delta$ depends only on the chosen
generator of $C$ and has order one or five.

For any prescribed primitive fifth root $u$, one has
\begin{equation}\label{eq:quintnormclass}
 \delta\ne1\quad\Longleftrightarrow\quad
 \exists\ \eta:N\to U(1)\text{ a continuous character with }
 D=1,\quad \eta(t^5)=u .
\end{equation}
Indeed any such character is a coordinate of $A$,
trivial on $B(A)$ by density and nontrivial on $b$.
Conversely, if $b\notin B(A)$, finitely many coordinates
project $b$ to a point $z$ outside the projection $K$
of $B(A)$ in a torus $U(1)^r$. This follows by taking
a basic open neighborhood disjoint from the closed
subgroup. Some integral monomial trivial on $K$ is
nontrivial at $z$. We verify this directly.
For positive integers $m$ put
\[
 f_m(x)=\prod_{h=1}^r\left(\frac{1+\Re x_h}{2}\right)^m.
\]
On $zK$ this is at most $c^m$ for a fixed $c<1$
by compactness. All its Laurent coefficients are
nonnegative, and the constant coefficient is
$ (4^{-m}\binom{2m}{m})^r\ge (2m+1)^{-r}$
by maximality of the central binomial coefficient.
For each monomial in this finite expansion nontrivial
on $K$, select a point of $K$ where it differs from
one. Average $f_m$ over products of independent powers
of the selected points with exponents from $0$ to
$J-1$, first at one and then translated by $z$.
As $J\to\infty$ the geometric sums kill exactly the
monomials nontrivial on $K$. If all remaining monomials
were one at $z$, the two limits would agree, forcing
$(2m+1)^{-r}\le c^m$ for every $m$, a contradiction.
Pull the separating monomial back to $A$. Its value
on $b$ has order five, so a power gives the prescribed
$u$. Restricting to $N$ proves the assertion.

Consequently \eqref{eq:quintrealcycle} is equivalent,
under the retained assumptions, to $\delta\ne1$
together with a single arithmetic consistency condition.
For some $l\in(\mathbf Z/5\mathbf Z)^\times$,
each good element with $q(\theta)=\sigma^j$, $1\le j\le4$,
must have $\xi([w])\in\{\zeta^{lj},\zeta^{-lj}\}$,
up to the allowed finite exceptions. Necessity was
proved above. For sufficiency take $u=\zeta^l$ in
\eqref{eq:quintnormclass} and use the fifth-power
formula for $nt^j$. In particular the group obstruction
alone cannot select between the two assignments.
If $H\to C$ splits, an order-five lift gives
$\delta=1$, even though the arithmetic question
about the cycle data still makes sense.

\paragraph{Exactly what the coarse cycle data detect.}
There is a continuous surjection $A\to T_P$ induced by
$c_y$. Indeed the characters of $T_P$ separate points
by the torus argument above, hence embed this compact
group as a closed subgroup of a product of circles.
Each coordinate composed with $c_y$ occurs in the
definition of $A$, giving the map with image
$\overline{c_y(N)}$. This image contains $[w]$ for
every good absolute degree-one prime of $P$, by
transporting its fixed point to $y$. If the image
were proper, the finite-coordinate separation argument
in the proof of \eqref{eq:quintnormclass} would give a
nontrivial continuous character of $T_P$ trivial there.
Its pullback would be a nontrivial unitary Hecke
character of mean one, contradicting
Lemma~\ref{lem:means}. Indeed higher-degree primes
contribute a bounded sum as the real exponent decreases
to one, by comparison with $[P:\mathbf Q]\sum_p p^{-2}$.
This uses only the degree-one $L$-function calculation
of that lemma.

By \eqref{eq:quintdeck} and continuity the map
intertwines $s$ with $\sigma$. Write $\iota_1$ for
the diagonal inclusion at level one. Thus $B(A)$
maps onto $\iota_1(\operatorname{Norm}_{P/E}T_P)$,
and $b$ maps to $\iota_1([w_0|_E])$. Since $\iota_1$
is injective, the projected class of $b$ has the
order of $[w_0|_E]$ in
\begin{equation}\label{eq:quintcoarsenorm}
 T_E/\operatorname{Norm}_{P/E}T_P
 \simeq C/\operatorname{Art}_{P/E}
      \left(\prod_{v\nmid\infty}\mathcal O_{E_v}^{\times}\right).
\end{equation}
Indeed global reciprocity identifies the quotient of
the idèle class group by norms with $C$. Positive
scalars map trivially by connectedness, and passing
to $T_E$ divides out precisely the remaining image
of finite units. The local restrictions are the local
reciprocity maps \cite[Ch.~V, Proposition~5.2 and
Theorem~5.3(b), Ch.~I, Theorem~1.1 and~1.9]{CFT}.
At each finite place these kill the units exactly
when the extension is unramified there. If any one
place ramifies, its units therefore give all of $C$,
since $|C|=5$. Otherwise the full product maps
trivially by continuity, and the inert prime gives
a generator.

In the unramified case this proves $\delta\ne1$,
and \eqref{eq:quintnormpower} already gives the
consistent arithmetic assignment at level one.
No assertion about capitulation of ideal classes
is needed because the archimedean components were
retained. In the ramified case the projected class
vanishes. In particular no character factoring
continuously through $c_y$ can satisfy
\eqref{eq:quintrealcycle}, since it would kill
the image of $B(A)$ but take a primitive fifth
root at the image of $b$. This does not decide
whether $\delta$ itself vanishes.

\paragraph{The minimum refinement for diagonal restriction.}
Write $U_D=\prod_{v\nmid\infty}\mathcal O_{D_v}^\times$
and $J_D$ for the idèle class group modulo positive
diagonal scalars at infinity. For an open subgroup
$V\subset U_P$ consider $J_P/V\to T_P$. We ask only
that a continuous unitary character upstairs restrict
diagonally to $\lambda_E$ on $J_E$. We impose no
bound on the order of this character. The size to
minimize is the order of the kernel over $T_P$.
Assume some finite prime ramifies, and put
$\nu=\lambda_E|_{U_E}$, of order five.

The units embed in $J_D$: a principal element with
all archimedean components the same positive scalar
is a positive rational number, and if a unit everywhere
finite it is one. Thus the kernel has size $[U_P:V]$.
Moreover the diagonal image of $J_E$ meets $U_P$
precisely in $U_E$, by injectivity at level one.
Consequently the exact condition is
\[
                   \nu(V\cap U_E)=1 .
\]
Indeed the diagonal map on $J_E$ itself is injective
by the same two observations. The condition lets
$\lambda_E$ descend to the compact diagonal image in
$J_P/V$, and the character extension argument for
\eqref{eq:quintsingleline} applies since this group
is a quotient of some $T_P(m)$ whose characters
separate points. On passing to a quotient
by a closed subgroup, separation follows by applying
the finite-coordinate argument of
\eqref{eq:quintnormclass} to that subgroup.

Without a stability requirement the minimum is five:
the diagonal units force divisibility by five, and
one may take the kernel on $U_P$ of the order-five
character constructed in \eqref{eq:quintkummer} and
its descent. If $V$ must be $C$-stable, put
$\partial x=\sigma(x)/x$. The minimum is
\begin{equation}\label{eq:quintstableminimum}
 \begin{cases}
 5 & \text{if }\nu\text{ kills }U_E\cap\partial U_P,\\
 25 & \text{otherwise}.
 \end{cases}
\end{equation}
Indeed intersecting the kernels on units of the
conjugate characters gives index at most twenty-five
by \eqref{eq:quintorbit}. If the index is less than
twenty-five, the five-primary part of $U_P/V$ has
order five, so $C$ acts trivially there since the
automorphism group has order four. A character of
this part, extended trivially on the other parts,
can be chosen to induce $\nu$ on $U_E$: the image
of $U_E$ has a quotient of order five and its
five-primary part is the entire one of $U_P/V$.
Thus $\nu$ must kill $U_E\cap\partial U_P$.

Conversely suppose it does. Then it also kills
$U_E\cap (\partial U_P)U_P^5$. Indeed if
$u=(\partial x)y^5$ lies in $U_E$, then
$u/\operatorname{Norm}_{P/E}y\in\partial U_P$,
since each $\sigma^i(y)/y$ is a product of
successive conjugates of $\partial y$. This ratio
belongs to $U_E$, and reciprocity kills the norm.
The compact subgroup $(\partial U_P)U_P^5$ therefore
gives a quotient of exponent five on which the image
of $U_E$ carries the descended character. To extend
it, choose an open subgroup of $U_P$ whose product
with $(\partial U_P)U_P^5$ misses the compact set
$\{u\in U_E:\nu(u)\ne1\}$. Such a subgroup exists
by compactness and the open subgroup basis at one.
In the resulting finite vector space over
$\mathbf F_5$, extend the linear functional by
completing a basis, identifying $\mu_5$ with
$\mathbf F_5$ via $\zeta$. Its pullback is invariant
and its kernel gives the required index five.

This criterion is local. At each ramified $v$ there is
one place $w$ above it, with trivial residue extension.
A unit $z=\sigma(x)/x$ in $E_v$ for a unit $x$ of
$P_w$ satisfies $z^5=1$ by telescoping, and reduces
to one. Away from five this forces $z=1$, since
$1+z+\cdots+z^4$ reduces to five. At a place above
five only a primitive fifth root in $E_v$ can give
an obstruction, and only if it has nontrivial local
reciprocity value and occurs as such a ratio.
These conditions suffice by supporting the units at
that place alone. The unramified places contribute
nothing by local reciprocity. In particular tame
ramification always permits a stable kernel of
index five. These minima concern arithmetic
quotients. The argument with one line does not
require stability, and the construction of a
quotient does not realize its cycle data on $Z$.

\paragraph{Sharpness in a totally real $A_5$ tower.}
The value twenty-five in \eqref{eq:quintstableminimum}
occurs even for $P/F$ totally real with group $A_5$,
allowing the base field to vary. We first construct
the required local extension. Put
$K=\mathbf Q(\zeta)$, $L=K(\alpha)$ with $\alpha^5=2$.
There is one prime above two in $K$, with residue
field of order sixteen: the primitive fifth roots
in characteristic two have Frobenius orbit of length
four since two has order four modulo five. Hence
the reduction of the fifth cyclotomic polynomial is
irreducible, forcing residue degree four. At this
prime $X^5-2$ is Eisenstein, so $L/K$ is cyclic of
degree five and totally ramified there. Explicitly,
the valuation of $\alpha$ is $1/5$ when that of two
is one, and all five roots lie in $L$.

The local Artin value of $\zeta$ at two is nontrivial.
Indeed a preimage under the norm would have to be a
unit, and its norm would reduce to a fifth power
since the residue action is trivial. Every fifth
power in the multiplicative residue group has order
dividing three, whereas $\zeta$ reduces to order five.
Here we use the local norm kernel of
\cite[Ch.~I, Theorem~1.1(b)]{CFT}.
Away from two and five the extension is unramified:
inertia fixes the reduction of $\alpha$, and its
five conjugates have distinct reductions. There is
only one prime above five in $K$, since
$((1+X)^5-1)/X$ is Eisenstein there over
$\mathbf Q_5$. Global reciprocity on the principal
idèle $\zeta$ now forces the local Artin value at
five to be nontrivial, by
\cite[Ch.~V, Proposition~5.2 and Theorem~5.3]{CFT},
as the infinite places are complex. Thus the local
extension at five has degree five and is totally
ramified. With $\sigma(\alpha)=\zeta\alpha$ the unit
$\alpha$ at five gives exactly the forbidden ratio
$\zeta=\sigma(\alpha)/\alpha$.

Write $M=\mathbf Q_5(\zeta,\alpha)$, the local
splitting field. To retain this field while changing
the global group choose a monic quintic $h$ over
$\mathbf Q$ with five distinct real roots satisfying
\[
 h\equiv X^5-2\pmod{125},\qquad
 h\equiv X(X-1)(X-2)(X^2+1)\pmod 7 .
\]
Indeed for each nonleading coefficient take a
rational number with large positive denominator
congruent to one modulo $875$, and numerator in
the required residue class modulo $875$. These
approximate arbitrary real coefficients with error
at most $875$ divided by the denominator. Approximate
a fixed monic polynomial with five distinct real
roots closely enough to preserve opposite signs at
the endpoints of five disjoint intervals around them.

At five normalize the valuation by $v(5)=1$.
At each root $a$ of $X^5-2$ one has $v(h(a))\ge3$
and $v(h'(a))=1$. Newton's lemma
\cite[Theorem~7.32]{ANT} gives a root in $M$
with $v(x-a)\ge2$. These five balls are disjoint
because distinct centers differ by an element of
valuation $1/4$, by the shifted cyclotomic polynomial.
The five roots therefore correspond equivariantly
to the centers under $\Gal(M/\mathbf Q_5)$. The
action on the centers is faithful, so the local
splitting field of $h$ is $M$. At seven the three
simple linear roots lift by the same lemma. The
remaining monic quadratic reduces to $X^2+1$,
irreducible modulo seven, so the local group acts
by a transposition.

Let $P$ be the splitting field of $h$ over
$\mathbf Q$. Each local group embeds by restriction
in the global permutation group since the roots
generate the local splitting field over the local
base. The group contains a five-cycle from $M$ and
a transposition from seven. Conjugating the latter
by powers of the cycle gives edges joining residues
modulo five at a fixed nonzero difference. This graph
is connected, and edge transpositions generate all
transpositions by successive conjugation along paths.
Thus the group is $S_5$. Take $F=P^{A_5}$ and
$E=P^C$ with $C$ generated by the image of $\sigma$
at five. All fields are totally real. At the chosen
place the completion of $P$ is $M$, and that of
$E$ is $M^C=\mathbf Q_5(\zeta)$: it is contained
in $M^C$ and the local degree over it is at most
$[P:E]=5$. The local obstruction therefore persists
and proves sharpness. This constructs a field tower
only, without an automorphic realization.

\paragraph{What degree-one readings determine about fifth powers.}
Return to the common group and the character $\xi$
of \eqref{eq:quintorbit}. Suppose a continuous
character $\eta$ on $N=Z_y$ reads $\xi([w])$ at
the good conjugates fixing $y$, with $w$ their
degree-one prime. Suppose also that a continuous
character $\omega$ on $Z_{x_0}$ reads the order-five
part of the rational cyclotomic character modulo
twenty-five there and at all good conjugates fixing
$x_0$, evaluated at the underlying rational prime.
For $q(t)=\sigma$ one then has
\[
 \eta^5=1,\qquad
 \eta(tnt^{-1})=\eta(n)\omega(n)^{-1}\quad(n\in N).
\]
Indeed for a good conjugate $n$ fixing $y$, the
prime at $y$ for $tnt^{-1}$ is $\sigma w$ by
\eqref{eq:quintdeck} and separation of prime
classes. Thus the second formula uses
$\xi^{\sigma^{-1}}=\xi\Omega_P^{-1}$, with
$\Omega_P([w])=\omega(n)$ since $w$ has degree one.
Compact density on $N$ gives both identities and
$\omega^5|_N=1$. In particular $D(n)=1$, since
$0+1+2+3+4=10$. Consequently a single
$a\in\mathbf F_5$ controls all the readings:
\begin{equation}\label{eq:quintliftvalue}
 \eta((nt^j)^5)=\zeta^{aj}\quad (1\le j\le4),
 \qquad \eta(t^5)=\zeta^a .
\end{equation}
This determines $a$ independently of the lift once
$\eta$ and the group are given. For
\eqref{eq:quintrealcycle} one still needs $a\ne0$
and the arithmetic values at the corresponding
cycles to be $\zeta^{\pm aj}$.

The ambiguity in using just the finite character
relations can be seen even with the full $A_5$
action. Let $\Gamma$ be the Galois group over $F$
of the compositum of the conjugates over $F$ of
the cyclic field cut out over $P$ by $\xi$, together
with the field of $\Omega_F$. It is an extension of
$G=A_5$ by an elementary abelian five-group $V$:
restriction embeds the kernel into a product of
groups of order dividing five. Write $V$ additively.
The character $\Omega_F$ has the same image on $V$
as on $\Gamma$, since the quotient of these images
is an abelian quotient of $A_5$. Hence a section
$r:G\to\Gamma$ can be chosen in its kernel, with
$r(1)=1$. Write
$f(g,h)=r(g)r(h)r(gh)^{-1}\in V$.

On $V\times G$ use for each $c\in\mathbf F_5$
the multiplication
\[
 (v,g)(w,h)=(v+gw+c f(g,h),gh),
\]
where $g$ acts by conjugation by $r(g)$. This action
is independent of the lift since $V$ is abelian.
Associativity follows by multiplying by $c$ the
identity
$f(g,h)+f(gh,k)=g f(h,k)+f(g,hk)$ from $\Gamma$.
The section is normalized, so $(0,1)$ is the
identity and both left and right multiplication
are bijective by the formula. These groups have
identical kernel, quotient, conjugation action and
character $(v,g)\mapsto\Omega_F(v)$, since
$\Omega_F$ kills $f(g,h)$ and is invariant on $V$.
All character values of $\xi$ and its conjugates
on $V$ are unchanged. In particular the original
Frobenius elements over primes splitting in $P/F$
can be kept in $V$ with all their conjugate readings.

In the original group take a Frobenius lift of
$\sigma$ at an unramified inert prime of $P/E$
outside the exceptions. Its fifth power has
$\xi$-value $\zeta$ by diagonal restriction.
This is true for every lift, since on $V$ the
same orbit product is trivial by
\eqref{eq:quintorbit}. Thus $r(\sigma)^5$ has this
value. In the modified group the fifth power of
$(0,\sigma)$ has first coordinate
$c\sum_{i=1}^4 f(\sigma^i,\sigma)$, which is
$c$ times the original coordinate. Its $\xi$-value
is therefore $\zeta^c$. All five possibilities
occur in these finite groups. This calculation
concerns the relations on the kernel and the
cyclotomic character. It does not furnish alternative
systems satisfying the full topological and arithmetic
local hypotheses, which also constrain powers
outside the kernel.

\paragraph{Preserving finite unramified quotients.}
Suppose $P/E$ ramifies at a finite place. In the
preceding construction one may simultaneously
preserve any prescribed finite family of characters
of $T_P$ of five-power order, including the quotient
extension over $G$ that they define. To see this,
adjoin to the field defining $\Gamma$ the fields cut
out by these characters and their $G$-conjugates.
Here we use reciprocity and existence
\cite[Ch.~V, Theorems~5.3 and~5.5]{CFT}.
The new kernel $V$ is a finite abelian five-group.
Write $W$ for its quotient detected by the added
characters and their conjugates, and $B$ for the
corresponding quotient of $\Gamma$, so
$1\to W\to B\to G\to1$. This extension splits.

First it splits over $C$. Indeed the extension
corresponding to $W$ over $P$ is unramified at
every finite place, since the characters kill finite
units. Above a ramified place of $P/E$ the inertia
group in the extension corresponding to $B$ over
$E$ maps isomorphically onto $C$. Its kernel is
trivial by unramifiedness over $P$. The inertia
group itself is nontrivial because the local
extension contains the ramified extension from
$P/E$, by \cite[Theorem~7.58(a)]{ANT} applied
to the completions with finite residue fields.
Thus its image is all of the prime-order group $C$.

We transfer a splitting
$d:C\to B$ directly to $G$. For $x\in G/C$ choose
representatives $a_x$ and lifts $b_x\in B$.
For $g\in G$ set
\[
 L(g,x)=b_{gx}d(a_{gx}^{-1}ga_x)b_x^{-1}.
\]
These lie over $g$ and satisfy
$L(g,hx)L(h,x)=L(gh,x)$. Fix any section $p$
with $p(1)=1$ and write $L(g,x)=u(g,x)p(g)$
with $u(g,x)\in W$, written additively. Put
$k(g,h)=p(g)p(h)p(gh)^{-1}$. Then
\[
 u(gh,x)=u(g,hx)+g u(h,x)+k(g,h).
\]
Multiplication by $[G:C]=12$ is invertible on $W$.
Averaging in $x$ therefore gives
$\bar u(gh)=\bar u(g)+g\bar u(h)+k(g,h)$, so
$g\mapsto\bar u(g)p(g)$ is a homomorphic section.

Choose $r$ in $\Gamma$ lifting this section.
It can also be chosen in the kernel of $\Omega_F$.
Indeed modulo $\Omega_F(\ker(\Gamma\to B))$
the character descends to $B$ and is trivial on
the section by perfection of $G$. Correct each lift
by an element of that kernel and keep $r(1)=1$.
The resulting factor set takes values in
$\ker(V\to W)\cap\ker\Omega_F$. Scaling it by
integers $c=0,1,2,3,4$ therefore leaves the projection
to the same group $B$ and the cyclotomic character
unchanged. The calculation of $\zeta^c$ still holds:
$\xi$ and its conjugates have order five even on
the enlarged kernel. Thus the ambiguity of the
finite extension calculation survives every such
finite family.

More generally for a $G$-stable quotient $W$ of
$V$, a section with factor set zero in $W$ exists
exactly when, for a lift $b_0$ of $\sigma$ in the
quotient extension, one has
\begin{equation}\label{eq:quinttransfer}
 b_0^5\in (1+\sigma+\sigma^2+\sigma^3+\sigma^4)W .
\end{equation}
Indeed changing the lift by $w\in W$ adds the
displayed operator applied to $w$ to its fifth
power. A lift with fifth power one splits the
extension over $C$, and averaging applies as above.
In particular a quotient retaining $\xi$ fails
\eqref{eq:quinttransfer}, since $\xi$ kills the displayed image
and evaluates to $\zeta$ on $b_0^5$. The distinction
is between retaining a character on the kernel and
retaining the extension in which its fifth-power
values are taken. This argument does not treat the
connected part of $T_P$ or construct the common
group with its classes at primes.

\paragraph{Transfer with the entire coarse idèle group.}
Assume the common data of \eqref{eq:quintliftvalue}
and finite ramification in $P/E$. At the level of
$Z_{x_0}$ one can preserve even the connected
part of $T_P$ while replacing $a$ by any multiple
of $a$. We specify which prime classes are preserved.

Map $N$ into the product of $T_P$ and finitely
many circles by $c_y$, $\omega|_N$, and all
conjugates of $\eta$ by $Z_{x_0}$. There are at
most sixty conjugates since $N$ acts trivially on
characters. Write $V$ for the compact closure, in
additive notation, and $\pi:V\to T_P$ for projection.
This is onto by the argument for
\eqref{eq:quintcoarsenorm}. The $G$-action on $V$
is continuous by the deck formula and permutation
of the character coordinates.

Choose a normalized
section of $q$ killed by $\omega$, possible by
perfection as above. Its factor set maps to a
factor set $f$ in $V$, defining a compact group
on $V\times G$ with a continuous dense homomorphism
from $Z_{x_0}$: send an element written as a kernel
element times a section value to its kernel coordinates
and its image in $G$. Continuity holds on each open
coset. The character $\omega$ is a coordinate on $V$
trivial on $f$. Also $c_{x_0}$ on $N$ equals
$\operatorname{Norm}_{P/F}c_y$ by the degree-one
readings and compact density on $N$. Hence $c_{x_0}$
extends to the group defined by $\pi f$ on
$T_P\times G$, using the norm on the first factor
and the original section values on the second.
Multiplicativity follows on the dense image and
then everywhere by continuity. The rotation already
factors through $G$.

The extension with factor set $\pi f$ splits over
$C$: by \eqref{eq:quintcoarsenorm} the fifth power
of a good lift over $\sigma$ is an orbit norm, so
one can correct the lift as in \eqref{eq:quinttransfer}.
Use the formula for $L(g,x)$ above with the section
$p(g)=(0,g)$ of this extension. Summing without
dividing gives, for $U(g)=\sum_x u(g,x)$,
\[
 U(gh)=U(g)+gU(h)+12\pi f(g,h).
\]
Lift $U$ to a normalized function $D:G\to V$
killed by $\omega$. Indeed modulo $\omega(\ker\pi)$
the character on $V$ descends to an invariant
character of $T_P$ killing $\pi f$. Its composition
with $U$ is a homomorphism by the displayed identity,
hence trivial by perfection. This allows each lift
to be corrected in $\ker\pi$.

For any integer $m$ form the factor set
\begin{equation}\label{eq:quintcompacttransfer}
 f_m(g,h)=(1+12m)f(g,h)
       +m\big(D(g)+gD(h)-D(gh)\big).
\end{equation}
The added term satisfies the factor identity by
cancellation. Thus $\pi f_m=\pi f$ and $\omega$
still kills $f_m$. The identity on the underlying
space preserves projection to the entire coarse
extension, hence all coarse readings of powers,
as well as $\omega$ and the rotation. The new
exponent is $(1+12m)a$: the first term scales
the fifth power of $(0,\sigma)$ in $V$ by $1+12m$,
and the second contributes $m\sum_{i=0}^4\sigma^iD(\sigma)$
by telescoping, killed by $\eta$ since its orbit
product is trivial on the dense image of $N$.
All other lifts give the same exponent. In
particular one can always arrange exponent zero.

In this compact model one may
retain one conjugacy class for each good absolute
degree-one prime $v$ of $F$, with density after
every finite deletion. Before changing multiplication
the images of the good conjugates fixing $x_0$
have this density by compact density on $Z_{x_0}$.
The underlying space has a countable base, since
$T_P$ is a finite union of translates of a torus.
List the nonempty basic opens with infinite repetition.
For each choose an original image in it with a
previously unused underlying rational prime, and
assign that point to its prime $v$.

For all unassigned
$v$ choose any original image with that prime.
Use the new conjugacy classes of these representatives.
Their coarse readings remain valid under conjugation
by projection to the unchanged coarse extension and
the deck action. For $q=1$ the action on $V$ itself
is unchanged, so the degree-one character readings
are preserved too. Density holds by construction
even after finite deletions, hence also on translating
by any fixed group element for each integer $k$.
The original one-parameter subgroup maps into $V$
by connectedness and is still a homomorphism there.

For $F=\mathbf Q$ there is only one $v$ per prime,
so this gives the rational prime representatives
themselves, with the original regular $G$-set over
$x_0$ and its transported coarse maps. Thus in that
case, given the stipulated data, the modified data
can fail \eqref{eq:quintrealcycle} for this particular
character even with the coarse cycle rules. For
general $F$ the construction does not synchronize
different $v$ over one rational prime inside a
larger group. In neither case does changing the
exponent change the arithmetic orientation of the
coarse cycle data or disprove a match.

\paragraph{Simultaneous failure for every comparison character.}
Take $m=2$ in \eqref{eq:quintcompacttransfer}.
Write $B_C=1+\sigma+\cdots+\sigma^4$ on $V$.
If $b$ is the original fifth power of $(0,\sigma)$,
then $\sigma b=b$, so the new fifth power is
\[
 25b+2B_C D(\sigma)=B_C(5b+2D(\sigma)).
\]
Subtracting $5b+2D(\sigma)$ from the lift coordinate
gives a lift of order five. No continuous character
on $V$ can now satisfy \eqref{eq:quintrealcycle}.
Indeed the retained representatives over $\sigma$
are dense in that open fiber after any finite
deletion. Their fifth powers would have character
values in the closed set $\mu_5\setminus\{1\}$,
which is impossible at the order-five lift.

One can even start with just the coarse data,
without $\eta$ or $\omega$, and impose the degree-one
readings of $\xi$ in this construction. We give the
details because the fifth powers and the degree-one
readings concern different fibers. Use the same
compactification with kernel $W=T_P$ alone and
write $k$ for its factor set. If $\omega$ is supplied
and is to be preserved, use instead the closure $W$
of $(c_y,\omega|_N)$ and choose a section killed by
$\omega$. In this latter case the extension by $W$
still splits over $C$. Indeed in the quotient by
$\ker(W\to T_P)$ choose a lift of $\sigma$ of order
five, then lift it further. Its fifth power is in
that kernel and is killed by $\omega$, which is
injective there. Thus the fifth power is trivial.

Let $V$ now be the image of $J_P$ under the joint
map to $T_P$, the $G$-conjugates of $\xi$, and,
if used, $\Omega_P$. This is compact since the
map factors through some $T_P(m')$. Projection
onto the coarse coordinates, including $\Omega_P$
when used, gives exactly $W$. In fact the joint
degree-one prime values are dense in $V$ even after
finite deletions. To verify this, take a neighborhood
of a point $z\in V$. By character separation and
compactness a finite product
\[
 B(x)=\prod_i \frac{1+\Re\chi_i(xz^{-1})}{2}
\]
is one at $z$
and at most $d<1$ off the neighborhood. For every
positive integer $h$ the prime mean of $B^h$ equals
its Haar integral by expansion and the Hecke part
of Lemma~\ref{lem:means}, since nontrivial characters
pull back to nontrivial Hecke characters. Omitting
higher-degree primes leaves this mean unchanged.
For $d<d'<1$ the integral is at least
$(d')^h$ times the positive measure of $B>d'$,
which exceeds $d^h$ for large $h$. This forces a
prime in the neighborhood. The projected prime
values are exactly the prescribed good degree-one
values up to finite deletions, by the fixed point
rule and transitivity. Compact density on $N$ now
identifies their closure with $W$.

Write $\pi:V\to W$ for this projection. Its kernel
has exponent dividing five, so
$J(w)=25\tilde w$ for any lift $\tilde w$ gives a
well-defined $G$-equivariant homomorphism $W\to V$.
It is continuous since the compact surjection $\pi$
is a quotient map. Sum the transfer over twelve
cosets for $k$ as before, obtaining
$U(gh)=U(g)+gU(h)+12k(g,h)$. Take normalized lifts
$D(g)$ of $U(g)$ in $V$. When $\omega$ is used,
$U$ is killed by it since $\omega k=1$ in
multiplicative notation and $G$ is perfect.
Use the factor set
\begin{equation}\label{eq:quintkill}
 K(g,h)=J(k(g,h))+2\big(D(g)+gD(h)-D(gh)\big).
\end{equation}
Its projection is $(25-24)k=k$, and it splits
over $C$: applying $J$ to the coordinates of a
splitting for $k$ gives one for $Jk$, and subtracting
$2D$ from these coordinates gives one for $K$.
The optional character is preserved by projection.

For the split primes $v$ of absolute degree one
take the actual joint prime values in $V$, one
choice of $w\mid v$ per prime, using all conjugates.
These give density in $V$ by the preceding argument,
since all degree-one $w$ outside the exceptions
lie over such $v$ and $G$ acts transitively above
each. For other $v$ lift the old representatives
arbitrarily, choosing them densely off the kernel
by the countable base procedure above. This works
because projection is open: the inverse image of
the projection of an open set is a union of kernel
translates.

Thus all retained coarse power readings
persist, as do the degree-one readings of $\xi$
by the corresponding coordinate. One may take the
one-parameter subgroup trivial for the translated
density condition. The split lift still excludes
every character in \eqref{eq:quintrealcycle}.
The same restriction to the stabilizer model for
general $F$ applies here. These conclusions require
the initial coarse realization and concern the
necessity of extra data for this character
criterion, independently of whether the match holds.

\paragraph{Simultaneous readings with unbounded conductors and five-power orders.}
The obstruction persists when one prescribes on
degree-one primes every finite-order Hecke character
of $P$ of five-power order. More precisely, allow
all continuous unitary characters on $J_P$ whose
restriction to $U_P$ has five-power order, without
restricting the archimedean type. The residue
characteristics in the conductors need not be five.

Retain $W$ and $k$ from the construction of
\eqref{eq:quintkill}. Replace $V$ by $J_P/U'$,
where $U'$ is the intersection in $U_P$ of the
kernels of the indicated characters. This closed
subgroup is $G$-stable. The map to $W$ remains
onto, since the optional $\Omega_P$ is among the
characters. Its kernel $M$ is a closed subgroup
of $U_P/U'$, which embeds as a closed subgroup
of a product of finite abelian five-groups by
evaluation. In particular multiplication by twelve
is an automorphism on $M$. Indeed on any finite
set of coordinates its inverse is multiplication
by an integer inverse modulo their common exponent.
Thus the coordinatewise inverse carries $M$ into
its closure, which is $M$ itself. This inverse
commutes with the $G$-action by uniqueness.

The compact group $V$ has a countable base. In
fact the kernels of $J_P\to T_P(n!)$ shrink to one,
since they are the images of the finite units
congruent to one modulo $n!$ and these shrink to
one in $U_P$. Thus $J_P$ embeds by compactness
in the countable product of these compact groups
with countable bases, and the quotient map to $V$
is open. Characters separate points on $V$ by the
same finite-coordinate separation argument as
above, applied to $U'$ in $J_P$.

Choose arbitrary normalized lifts $L(g,h)$ of
$k(g,h)$ and $D(g)$ of the sum $U(g)$ in $V$.
Write $dD(g,h)=D(g)+gD(h)-D(gh)$. The transfer
identity gives $12L+dD\in M$ pointwise. Set
\begin{equation}\label{eq:quintprolift}
       K=L-[12]_M^{-1}(12L+dD).
\end{equation}
Then $K$ projects to $k$ and $12K=-dD$. In the
factor identity for $K$ the difference of the two
sides projects to zero, and multiplying it by
twelve gives zero by cancellation for $dD$. Hence
the difference vanishes in $M$. This proves that
$K$ is a factor set. In the corresponding extension
let $b$ denote the fifth power of $(0,\sigma)$.
Then $5b=B_C b$, and summing $12K=-dD$ on
$(\sigma^i,\sigma)$ for $0\le i<5$ gives
$12b=-B_C D(\sigma)$. Since five and twelve are
coprime, $b\in B_C V$. Thus the extension again
splits over $C$, without any division by twelve
on the torus.

For a good absolute degree-one prime $w$ above
$p$, take in $V$ the class of the idèle equal to
$p$ at $w$ and one elsewhere. Since $p$ is
unramified this is a uniformizer there. The choice
commutes with the deck action and simultaneously
gives the required values for every character
unramified at $w$. These classes are dense after
every finite deletion by the same peak argument:
each product $B^h$ involves only finitely many
characters. Each is trivial on an open subgroup
of finite units since the circle has a neighborhood
of one containing no nontrivial subgroup and the
units have an open subgroup basis.

Thus only
finitely many primes need be omitted for this
particular product. There is no deletion of the
union of the exceptional sets for all conductors.
The choice of representatives outside the kernel
now proceeds as for \eqref{eq:quintkill}. This
preserves the same coarse readings and optional
cyclotomic character and still excludes every
comparison character on the modified stabilizer.
No claim is made here for characters with arbitrary
prime-to-five order on finite units.

\paragraph{Reduction of the remaining lift to a four-group.}
In fact all odd orders on finite units can be
included without a new hypothesis. To include
arbitrary orders it suffices to solve a single
restriction problem at two. We continue with
the ramified coarse model $W,k$, including the
optional cyclotomic character if supplied. Write
$M=\ker(J_P\to W)$, a closed subgroup of $U_P$.
It is the product of its primary parts by the
finite abelian decomposition in each finite
congruence quotient.

Indeed the primary projections
commute with the transition maps, and compatible
tuples lift by compactness since the congruence
kernels shrink to one. Write $M_2,M_3,M_*$ for
the parts at two, at three, and at all other primes
combined. Put $V_i=J_P/\prod_{j\ne i}M_j$ for
$i=2,3,*$. Then $J_P$ identifies with the fiber
product of the three $V_i$ over $W$: after choosing
one lift of a common value, the three differences
specify independent coordinates of $M$. The same
holds for the projections to any subset of factors,
with the omitted parts divided out.

For a nonsplit
restriction the transfer is as follows. Suppose $V_i\to W$ has kernel on
which multiplication by $r=[G:H]$ is invertible,
and $k|_{H\times H}$ admits a normalized factor
set lift $l$ to $V_i$. Use $x\in G/H$ and the
representatives and lifts in the transfer proof
above, now taking $d$ to be the restriction of
the given section $p$ for $k$. Write
$h(g,x)=a_{gx}^{-1}ga_x$. Then
\begin{equation}\label{eq:quintsyllift}
 T(g,g')=\sum_{x\in G/H} a_{gg'x}\,
 l\big(h(g,g'x),h(g',x)\big)
\end{equation}
is a factor set in $V_i$. Indeed
$h(gg',x)=h(g,g'x)h(g',x)$. In the identity
$T(g,g')+T(gg',g'')=gT(g',g'')+T(g,g'g'')$,
reindex the first sum by replacing $x$ by $g''x$.
After factoring out $a_{gg'g''x}$, the identity
is that for $l$ on the three successive elements
$h(g,g'g''x),h(g',g''x),h(g'',x)$, since
$g a_{g'g''x}=a_{gg'g''x}h(g,g'g''x)$.

Downstairs the product $L(g,g'x)L(g',x)$ now
differs from $L(gg',x)$ on the left by precisely
the projection of the summand in
\eqref{eq:quintsyllift}, by multiplying the two
section values inside $b_{gg'x}$ and $b_x^{-1}$.
Thus $T$ projects to $rk+dU$ where
$U(g)=\sum_x u(g,x)$. For arbitrary normalized
lifts $L_0,D$ of $k,U$, respectively, put
\[
 K_i=L_0-[r]_{M_i}^{-1}(rL_0+dD-T).
\]
As in \eqref{eq:quintprolift}, this projects to $k$
and satisfies the factor identity since $rK_i=T-dD$
and multiplication by $r$ is injective on $M_i$.

For $i=*$ use $H=C$ and a section downstairs
splitting over $C$, so that $l=0$ there. Equivalently
use \eqref{eq:quintprolift} directly, since twelve
is invertible on $M_*$. This latter formula works
for the original section and ensures splitting
over $C$. For $i=3$ take $H$ cyclic of order
three, of index twenty. Choose a good lift of a
generator by compact density. Its cube in $W$ has
coarse coordinate $[w]$ for a degree-three prime
fixed by $H$. This coordinate lifts to an invariant
idèle class by taking the underlying rational prime
as uniformizer at $w$ and one elsewhere. The
optional cyclotomic coordinate also agrees: the
cube reads the third power of the rational value,
which is exactly the value at $w$ of residue degree
three. Thus the cube lifts to an invariant element
$z$ of $V_3$. With the section of consecutive powers
of this lift downstairs, the restricted factor set
has lift
\[
           l(\tau^j,\tau^k)=
           \left\lfloor (j+k)/3\right\rfloor z,
           \qquad 0\le j,k<3 ,
\]
where $\tau$ generates $H$. Invariance of $z$ and
the equality of total carries in either grouping
of three exponents give the factor identity.
Changing back to the original section adds a
coboundary, lifted by lifting its defining function
pointwise. This proves the required assertion at
three. The same calculation with two in place of
three works on every subgroup of order two.

For $i=2$ take the four-group of double
transpositions fixing one letter, of index fifteen.
Consequently a lift of $k$ to $J_P$ exists if and
only if its restriction to this four-group lifts
to $V_2$. Necessity follows by projection, and
sufficiency follows by combining the three lifts.
The combined lift can always be taken split over
$C$: choose a splitting in the $*$ factor. Over
its projection to $W$ any lift of the generator
in each other factor has fifth power fixed in
$M_i$, removable by subtracting one fifth of that
power since five acts invertibly there.

Even without the four-group lift the factors
$3,*$ give the construction with $J_P/M_2$.
All characters of odd order on finite units kill
$M_2$. With the four-group lift every character
of $J_P$ is available. In both cases the density
and choice of prime representatives are as for
\eqref{eq:quintprolift}, with the same scope for
general $F$. The cyclic calculations alone do
not provide compatible lifts for the products
of distinct involutions in the four-group.

\paragraph{Compatibility on the four-group.}
The lift at two always exists in this setting.
Write $H$ for the four-group and lift the restricted
factor set to any normalized two-cochain $l$ on $H$
with values in $V_2$. Its defect
\[
 z(g,h,j)=g l(h,j)-l(gh,j)+l(g,hj)-l(g,h)
\]
lies in $M_2$ and is a three-cocycle by cancellation.
Changing lifts changes it by a coboundary. A zero
class in $H^3(H,M_2)$ suffices, since subtracting a
two-cochain with differential $z$ gives the required
factor set. It may be normalized: any factor set
$b$ has $b(1,g)=b(1,1)$ and $b(g,1)=g b(1,1)$,
so subtract the coboundary of a function supported
at one with value $b(1,1)\in M_2$. By the cyclic
lift calculation the class restricts to zero on
every subgroup of order two.

The optional character has order dividing five.
Hence $M_2$ is the full two-primary direct factor
of $U_P$. It suffices to prove vanishing after
inclusion into $U_P$, since the primary projection
is an $H$-equivariant retraction. Group the finite
places of $P$ into $H$-orbits. On each orbit the
product of the unit groups is induced from
$U_L=\mathcal O_L^\times$ at one place $w$, where
$L=P_w$ and $D\subset H$ is the stabilizer.
Indeed a tuple $u$ corresponds to the function
$g\mapsto g(u_{g^{-1}w})$ with values in $U_L$,
equivariant on the left under $D$, with $H$
acting by right translation. By
\cite[Ch.~II, Proposition~1.11 and Example~1.27(a)]{CFT}
the cohomology is identified with $H^3(D,U_L)$ by
restriction and evaluation at $w$. Products cause
no issue since cochains and their differentials
are coordinatewise, and primitives can be chosen
on each orbit separately. It remains to verify
detection by order-two subgroups when $D=H$.

Put $K=L^D$. The extension $L/K$ is a finite
Galois extension of nonarchimedean local fields.
We use \cite[Ch.~III, Lemma~2.7, (31), and
Theorem~3.1]{CFT}. In degrees one and zero on the
integral Tate cohomology side these give
\[
 H^3(D,L^\times)=0,\qquad
 H^2(D,L^\times)=\langle u_{L/K}\rangle
                    \simeq\mathbf Z/4\mathbf Z .
\]
Indeed $H^1(D,\mathbf Z)=0$ and the degree-zero
Tate group is $\mathbf Z/|D|\mathbf Z$. The
fundamental class restricts to the fundamental
class for each subgroup.

The normalized valuation gives
\begin{equation}\label{eq:quintunitdefect}
 H^3(D,U_L)\simeq
 \operatorname{Hom}(D,\mathbf Q/\mathbf Z)/
              v_{L*}H^2(D,L^\times).
\end{equation}
In fact a unit three-cocycle is the differential
of an $L^\times$-valued two-cochain by the vanishing
just proved. Its valuation is an integral two-cocycle,
well defined modulo valuations of two-cocycles and
integral coboundaries. Conversely lift an integral
two-cocycle pointwise by powers of a uniformizer
and take its differential. These operations are
inverse on the indicated quotients and commute
with restriction. For the identification of
$H^2(D,\mathbf Z)$ with characters, an integral
two-cocycle $a$ is the coboundary of the rational
function $g\mapsto |D|^{-1}\sum_h a(g,h)$ by the
cocycle identity. This primitive is unique since
$D$ has no nonzero homomorphism to $\mathbf Q$.
Reduction modulo $\mathbf Z$ gives the character,
and lifting a character to rational values and
taking the coboundary gives the inverse.

The denominator in \eqref{eq:quintunitdefect}
is exactly the characters trivial on inertia $I$.
Indeed for $S=\langle s\rangle$ of order two,
a normalized two-cocycle on $S$ is specified by
its value at $(s,s)$, an invariant, modulo norms
from changing the section. Thus the valuation map
to $H^2(S,\mathbf Z)$ reads that valuation modulo
two. For $s\in I$ every invariant has even valuation
because $L/L^S$ is totally ramified.

For $s\notin I$
that quadratic extension is unramified and a
uniformizer of $L^S$ has valuation one in $L$.
Here the inertia group is $I\cap S$ by the residue
action, as in \cite[Theorem~7.58(a)]{ANT}.
In the second case the restricted fundamental
class therefore maps to the nonzero character,
since it generates and the valuation map is onto.
As $D/I$ is cyclic and $D$ has exponent two,
these restrictions prove the assertion also when
$I=D$. Consequently any class vanishing on all
order-two subgroups is zero: a representing
character vanishes on each element of inertia
and hence belongs to the denominator.

This proves compatibility and completes the lift
to $J_P$. Thus under the ramified coarse hypotheses
one can impose all degree-one unitary readings on
$J_P$ in the stabilizer construction while excluding
every character in \eqref{eq:quintrealcycle}.
The claim still concerns the modified multiplication
and does not assert simultaneous rational prime
representatives across the different stabilizers
when $F\ne\mathbf Q$.

\paragraph{All five lift classes with the same coarse data.}
In the ramified situation the split choice is
one of five possibilities for the cyclic lift
class. First, with $B_C=1+\sigma+\cdots+\sigma^4$
in additive notation, we have
\begin{equation}\label{eq:quintrestore}
 J_P^C/B_C J_P\simeq J_E/\operatorname{Norm}_{P/E}J_P
                     \xrightarrow{\ \lambda_E\ }\mu_5 .
\end{equation}
Indeed the diagonal inclusion identifies $J_E$
with $J_P^C$. Injectivity was verified in the
minimum refinement argument. To see surjectivity,
represent a fixed class by an idèle $x$.
The quotient $\sigma(x)/x$ is principal times
a positive scalar, which must be one by the
module. The principal element $b$ has norm one.
There is a nonzero $d\in P$ with $b\sigma(d)=d$:
apply the sum of the first five powers, starting
at power zero, of the operator $b\sigma$ to a
suitable element. The fifth power is the identity
and the sum is nonzero by independence of the
automorphisms. Then $dx$ is invariant. The invariant
idèles are diagonal, since on each orbit of places
the component at one place is fixed by its
decomposition group and determines all the others.
The orbit product is the diagonal norm, giving
the first isomorphism. The second follows from
reciprocity \cite[Ch.~V, Theorem~5.3(b)]{CFT},
since positive scalars map trivially.
In particular $\xi$ reads this entire quotient
by \eqref{eq:quintsingleline}.

Choose a finite unit of $E$ supported at a ramified
place with $\lambda_E$-value $\zeta$, possible by
the argument for \eqref{eq:quintcoarsenorm}. Write
$u\in J_P^C$ for its diagonal image. It belongs
to $M=\ker(J_P\to W)$ even with the optional
character, since $\Omega_P$ kills $J_P^C$ by
\eqref{eq:quintorbit}. In the transfer formula
\eqref{eq:quintsyllift} take $H=C$ and the
$M$-valued factor set
\[
 l(\sigma^i,\sigma^j)=
       \left\lfloor(i+j)/5\right\rfloor u,
       \qquad 0\le i,j<5 .
\]
The same carry calculation gives the factor
identity. Let $T$ denote its transfer to $G$.

To compute the change of fifth power, the action
of $C$ on $G/C$ has two fixed points represented
by $1$ and an element $r$ inverting $\sigma$,
since the normalizer has order ten. On each
free orbit take representatives $\sigma^i a$ in
cyclic order. There $h(\sigma,x)=1$, so there is
no contribution to $T(\sigma^i,\sigma)$. At the
two fixed points the corresponding arguments
of $l$ are $(\sigma^i,\sigma)$ and
$(\sigma^{-i},\sigma^{-1})$, respectively. The
first gives one carry in total and the second
gives four. Consequently
\[
      \sum_{i=0}^4 T(\sigma^i,\sigma)=u+4ru,
      \qquad \xi(u+4ru)=\zeta^2 .
\]
Indeed $r$ acts on $E$ and inverts its character
$\lambda_E$: on good unramified primes this is
conjugation of Frobenius by $r$, and equality
extends to the characters by the Hecke mean in
Lemma~\ref{lem:means}. Thus $\xi(ru)=\zeta^{-1}$.

Add $jT$, $0\le j<5$, to the split-over-$C$
factor set with kernel $J_P$ just constructed.
Its projection to $W$ is unchanged. For any lift
of $\sigma$ the fifth power now has $\xi$-value
$\zeta^{2j}$, since changing a lift adds an orbit
norm. This runs through \eqref{eq:quintrestore}
exactly once. The same prime representatives work:
the underlying spaces, projection to the coarse
extension and conjugation on the kernel are
unchanged, and density off the kernel was imposed
on the representatives themselves. Thus even
retaining all degree-one readings leaves all five
classes available in this stabilizer model. The
freedom to choose a nonzero exponent does not
ensure that a single exponent fits the arithmetic
primes on every cycle of length five.

\paragraph{Changing an individual order-five assignment.}
We now drop the requirement that the rotation trace
be the prescribed $|b_v|^2-1$. In the ramified
stabilizer model this allows a change at an individual
prime while preserving every coarse cycle type,
the optional cyclotomic value and all the degree-one
readings on $P$. We use multiplicative notation.

Conjugate a good representative $t$ into the fiber
$q(t)=\sigma$, taking $\sigma$ to be any generator
of $C$ as needed. Let $w$ be its cycle prime at $y$,
$e=w|_E$ and $v=w|_F$. Denote by $a_e$ the class
in $J_E$ of the idèle equal to the rational prime
$p$ at $e$ and one elsewhere, and similarly for
$a_v,a_w$. Thus $a_e$ maps diagonally to $a_w$
by inertness, and its norm to $F$ is $a_v$ by
residue degree one.

There is a finite unit $d$ of $E$ with
\[
 \lambda_E(d)=\lambda_E(a_e),\qquad
 \operatorname{Norm}_{E/F}d=1 .
\]
Indeed take $d=u/r(u)$ for the normalizer element
$r$ above. Its norm is one because $r$ acts over
$F$, and its character value is $\lambda_E(u)^2$.
Every fifth root is available by ramification and
invertibility of two modulo five. By reciprocity
as in \eqref{eq:quintrestore}, choose $n\in J_P$
with
\begin{equation}\label{eq:quintswitch}
 \operatorname{Norm}_{P/E}n=d/a_e,\qquad
 \operatorname{Norm}_{P/F}n=a_v^{-1}.
\end{equation}
The second equality follows by transitivity.

Replace $t$ by $t'=nt^2$. Its image is $\sigma^2$,
so the orbit partition on the fiber is unchanged.
At $x_0$ the new value is $[v]^{-1}[v]^2=[v]$.
At $y$ the fifth power projects to
\[
 c_y((t')^5)=\iota_1([d/a_e])\,[w]^2=[w],
\]
where the brackets discard finite units. This uses
the five conjugates of $n$ in the power formula,
and the deck action gives the same preservation
at every point above $x_0$. Also
$\Omega_P(n)=\Omega_F(a_v)^{-1}$ by the norm
identity for the cyclotomic character, so the
optional $\omega(t')$ still equals $\omega(t)$.
There is no fixed point above $x_0$ at which a
degree-one reading on $P$ would change. Conjugate
back to the original coordinates. Squaring switches
the two order-five classes, since only inversion
and the identity occur in their normalizer action.
For the fixed rotation representation through $G$
the trace therefore changes by exactly $\sqrt5$
in absolute value. This is where a prescribed
automorphic trace would forbid the operation.

One can retain density during infinitely many
such choices. Before making changes set aside
representatives whose conjugacy classes meet
successive members of a countable base, repeated
infinitely often, choosing at each stage a strictly
later dyadic interval of norms by density after
finite deletions. At most one prime per interval
is reserved. On all other degree-one primes of
order five either assignment can now be chosen
independently. For example arrange the trace to
equal $u(g_v)$ except on the reserved primes and
on $\lfloor 2^{j\theta}\rfloor$ unreserved primes
of one specified order-five class per sufficiently
large interval $[2^j,2^{j+1})$, where
$1/2<\theta<1$.

On the latter primes impose
$u'(g_v)$. The prime count used after
\eqref{eq:quintfixedgap} still suffices after
reserving one prime. The reserved set contributes
at most $\sum_j 2^{-j}$ to the reciprocal norm
sum. Thus the same bounded joint trace and class
means as for $u$ coexist with divergence of the
weighted error for both choices: for $u$ the
specified primes contribute
$\gg j2^{j(\theta-1/2-\delta)}$ per block for
$0<\delta<\theta-1/2$, and for $u'$ the other
class suffices. This realizes the earlier numerical
discrepancy inside a model with coarse cycle data conditional
on its initial existence. It gives no automorphic
form with those altered traces.

\paragraph{Two comparisons with analytic control at the critical line.}
The preceding combinatorial obstruction at
\eqref{eq:quintsparsepair} has a different outcome
for automorphic traces if we impose two further
bounds. Keep the quintic induction and split moment
hypotheses. There is a graph of maximum degree two
between $\mathcal P_1$ and $\mathcal P_2$, independent
of the angles, with norm ratios tending to one,
for which the following conditions together are
equivalent to a match with projective field $P$:
\begin{enumerate}
\item For some assignment the number of degree-one
errors up to $X$ is $O(\sqrt X(\log X)^B)$ for some
fixed $B\ge0$.
\item For the edges of this graph,
\begin{equation}\label{eq:quintanalyticpaths}
     \sum_{(v,w')}\frac{\log q_v}{\sqrt{q_v}}D(v,w')
                                                         <\infty .
\end{equation}
\end{enumerate}
Here $v$ is the endpoint in the first class.
The intervals used below shrink more slowly than
those of \eqref{eq:quintlocalpair}. The second
condition requires convergence at the endpoint.
A match gives both conditions since finitely many
errors meet only finitely many edges.

\emph{Construction.}
Exhaust the quadratic extensions of $F$ by an
increasing sequence of finite multiquadratic
composita $K_i$, possible by countability.
Each is disjoint from $P$ by simplicity and
noncommutativity of $A_5$. For $X=2^j$ put
$L=\lceil\exp((\log X)^{1/3})\rceil$. Divide
$(X,2X]$ into $L$ equal intervals. For each
fixed $i$ and every sufficiently large $j$,
within each interval and each prescribed
Frobenius element in $\Gal(K_i/F)$ the two class
counts differ by at most $1/(4L)$ times the
smaller count, which exceeds $2L$.

Indeed apply
\cite[Theorem~1.3, pp.~4--5]{LO} to $PK_i/F$.
The main terms agree and have size
$\asymp_i X/(L\log X)$. The errors at the endpoints
are $O_i(X\exp(-c_i\sqrt{\log X}))$ for some
$c_i>0$, including any fixed exceptional zero
and the higher-degree terms, hence
$o_i(X/(L^2\log X))$. Take the starting indices
strictly increasing and large enough also to avoid
all ramification for that level in later blocks.
In each block use the last level reached. Thus
every fixed quadratic character is eventually
constant on each of the resulting cells, with
the constant allowed to depend on the cell.

In a cell with equal counts take one alternating
path through all vertices. If the counts differ
by $d>0$, distribute the minority evenly among
$d$ paths and on each use one more majority
vertex than minority vertices, alternating.
Each path has at least $L$ vertices. This constructs
the graph, omitting finitely many initial blocks.
Choices within the cells need no eigenvalue data.

\emph{Cancellation on a path.}
Use the assignment in the first condition, naming
its character $u$. Color a vertex by its error
indicator. Changes of color contribute $D=4$. In each
path partition the error vertices into maximal
runs and pair consecutive vertices within each
run. Every pair has opposite discrepancy signs.
Each run leaves at most one unpaired vertex.
Unless the whole path is a run, charge that vertex
to an incident change at an end of the run.
Different runs use different changes, and weights
$(\log q)/\sqrt q$ are comparable in the block.
Whole error paths number at most
$O(\sqrt X(\log X)^B/L)$. Hence the unpaired
vertices have summable weights by
\eqref{eq:quintanalyticpaths} and convergence of
$\sum_{j\ge1}(1+j)^{B+1}\exp(-(j\log 2)^{1/3})$.

For every quadratic or trivial Hecke character
$\eta$ the signed first-power sum
\[
 \sum_{v\text{ an error},\ f_v=1}
       (2u(g_v)-1)\eta(v)(\log q_v)q_v^{-s}
\]
therefore extends continuously from $\Re s>1/2$
to the closed half-plane, locally uniformly
when grouped in the indicated pairs. Indeed
$\eta$ agrees at the two vertices in every late
pair, and $2u(g_v)-1=\pm\sqrt5$ with opposite
signs. The variation of $(\log x)x^{-s}$ across
one interval is $O_{\mathcal K}(X^{-1/2}\log X/L)$
on a compact subset $\mathcal K$ of the closed
half-plane, by differentiation. Multiplying by
the error count gives a summable bound. Absolute
convergence before grouping holds in the open
half-plane by the first condition.

\emph{Reflection and separation.}
Write $A=\operatorname{Ad}\pi$ and take the full
finite logarithmic derivative difference $B_\eta$
for $u\otimes\eta$ minus $A\otimes\eta$.
For the former use the expression $H_1/Y$ with
norm twists and all finite factors, and for the
latter the standard product, equivalently the
product with the trivial line. These choices give
the prescribed coefficients at all good powers
by \eqref{eq:quintdecomp}. For any rational quadratic
character trivial at infinity let $\xi$ be its
norm pullback to $F$.

In $B_\eta-B_{\eta\xi}$
all good terms of even absolute degree times
power exponent cancel, as in \eqref{eq:quadshift}.
Those of total degree at least three are absolutely
summable at $1/2$ by bounded good roots and
$\sum_p(\log p)p^{-3/2}<\infty$. The finitely
many bad factors have logarithmic derivatives
regular on this closed half-plane by
\cite[(3.2), (3.4), pp.~5--6]{Thorner}, with
exponent zero for the trivial line. The remaining
terms are the difference of the two signed sums
just treated. Thus there is no pole on or to the
right of the critical line.

On completion the difference changes only by a
constant, since the infinite components within
each twist pair agree. The Hecke and cuspidal
functional equations
\cite[\S3.1 and Theorem~3.1, pp.~5--6]{Thorner}
give equal orders at reflected points within
each completion, so the completed difference
has no poles anywhere. For the last
step, the completions have order at most one
after clearing poles by polynomial factors.
Hadamard factorization \cite[Theorem~22]{Tao}
then makes their logarithmic derivative combination
constant: the signed orders cancel at every point,
including the polynomial corrections and the
origin, leaving only derivatives of linear
exponents. The finite difference tends to zero
on the positive real axis, so $B_\eta=B_{\eta\xi}$.

For any sufficiently large good odd rational prime
$p$ take the rational quadratic field obtained by
adjoining the square root of a positive integer
nonsquare modulo $p$. Its character is even and
has value $-1$ at $p$. At every place above $p$
choose independently a square or nonsquare unit
residue and lift them simultaneously to one
element of $\mathcal O_F$ by the Chinese remainder
theorem. Its square root gives a quadratic or
trivial character $\eta$ unramified there with
the chosen signs, by the splitting of the quadratic
polynomial modulo each odd prime. The coefficient
at $p^{-s}$ in the vanishing difference gives
\[
        2\log p\sum_{v\mid p,\ f_v=1}
              \eta(v)\big(u(g_v)-(|b_v|^2-1)\big)=0 .
\]
Varying one sign at a time kills every discrepancy.
This proves \eqref{eq:adjquint} for the proposed
assignment and completes the argument. In particular
the dyadic reversal example for this graph cannot
come from such a cusp, even though its edge contribution
is summable and its count is within the first bound.

\paragraph{A weaker edge condition.}
On exactly the same paths one can replace
\eqref{eq:quintanalyticpaths} by
\begin{equation}\label{eq:quintpathedge}
   \liminf_{\delta\downarrow0}\delta
     \sum_{(v,w')} (\log q_v)q_v^{-1/2-\delta}
                                      D(v,w')<\infty .
\end{equation}
At the same time, in place of the count in the
first condition, it suffices for one assignment
that its degree-one error set $\mathcal E$ satisfy
\begin{equation}\label{eq:quintpathloss}
 \sum_{v\in\mathcal E}
  \frac{\log q_v}{\sqrt{q_v}}\exp(-(\log q_v)^{1/3})
                                                       <\infty .
\end{equation}
Indeed in the dyadic block this last exponential
is comparable to $1/L$. Thus the sufficient
condition includes the earlier count, by summing
over the blocks. Necessity of both bounds for a
match is again immediate after choosing its
assignment.

We verify the changes needed in the proof of
Lemma~\ref{lem:boundary}, since the edge bound
does not directly control the absolute values of
all coefficients. Fix $\eta,\xi$ as above and put
$B=B_\eta-B_{\eta\xi}=\sum a_n n^{-s}$, using
the full finite products. Its coefficients are
real combinations of the individual logarithmic
derivative coefficients. The gamma factors cancel
in pairs. The completion and local bounds used
in that lemma hold also here for the degree-three
cuspidal terms by
\cite[\S3.1 and Theorem~3.1, pp.~5--6]{Thorner},
using the product with the trivial line as above.

First, the full series converges absolutely on
$\Re s>1/2$: for every fixed $\lambda>0$,
$q^{-\lambda}\ll_\lambda\exp(-(\log q)^{1/3})$,
and the terms other than degree-one first powers
were treated above. In particular the two square
sums in \eqref{eq:weightedL2} hold. Explicitly,
$|a_n|\ll n^\vartheta\log n$ for some
$0\le\vartheta<1/2$ by bounded good roots and the
strict bounds at the fixed bad places. For
$0<2a<1/2-\vartheta$ multiply the absolute sum
at $1/2+\lambda$ by the bounded factors
$|a_n|n^{-1/2+2a+\lambda}$ for sufficiently small
$\lambda>0$. This gives the first square sum.
The reflected coefficients are $\overline{a_n}$
because the multipliers are real, giving the
second. Reflection confines any poles to the
critical line.

Next, the paired first powers still give a
continuous boundary contribution by
\eqref{eq:quintpathloss} and the variation estimate
on each pair. The same holds for the unpaired
vertices on whole error paths: there is at most
one per path of length at least $L$, counting
vertices, so their critical weights are summable
by \eqref{eq:quintpathloss}. Retain only the
unpaired vertices charged to changes of color.
Write $c_n$ for their grouped first-power
coefficients in $B$, with the twist multipliers
included. Each multiplier has modulus at most
$2\sqrt5$ before the logarithm, and each change
is used at most once. The weights at either end
are comparable uniformly for $0<\delta<1/2$.
Consequently on a sequence $\delta\downarrow0$
realizing \eqref{eq:quintpathedge} we have
\[
     \sum_n\delta|c_n|n^{-1/2-\delta}\ll1,\qquad
     r_\tau=\lim_{\delta\downarrow0}
             \sum_n\delta c_n n^{-1/2-\delta-i\tau}.
\]
Here $r_\tau$ is the residue of the completed
combination at $1/2+i\tau$. All omitted terms
are continuous there, so the residue identity
holds at every fixed $\tau$ along the same
sequence. No convergence uniform in $\tau$ is
required.

In the proof of \eqref{eq:bigres} we may therefore
use $\delta c_n n^{-1/2-\delta}$ as the bounded
mass sequence defining the positive form and the
residue functional. All residues are integers, so
\eqref{eq:bigres} with threshold $1/2$ gives
$N(T)=O(1+T)$. From \eqref{eq:diskdiff} onward
use the original full coefficients $a_n$:
the disk calculation uses only the completions,
\eqref{eq:poisson} uses the functional equations
and gamma cancellation, and \eqref{eq:shortenergy}
and \eqref{eq:peak} use the full square sums
verified above. Thus a nonzero coefficient would
force $N(2T)\gg T\log T$ by the final rank
inequality of Lemma~\ref{lem:boundary}. This proves
$B=0$. The same separation by unramified quadratic
signs gives the match. In particular no functional
equation for the unpaired terms alone is needed.

\paragraph{A single partner for each prime.}
In fact in \eqref{eq:quintpathedge} we may take
the edges of one bijection
$\nu:\mathcal P_1\to\mathcal P_2$, keeping
\eqref{eq:quintpathloss}. The bijection is
independent of the angles and has both properties
\begin{align}
 |q_{\nu(v)}/q_v-1|&\ll\exp(-(\log q_v)^{1/3}),
                                      \label{eq:quintonepartner}\\
 \eta(\nu(v))&=\eta(v)\quad\text{outside a finite set
 depending on the quadratic character }\eta .
                                         \notag
\end{align}
The construction uses no uniform Chebotarev estimate
over growing fields.

Write $K_0=F$ and use the tower $K_i$ above.
At a fixed level $i$ the counts $N_{a,g}(x)$
on sides $a=1,2$ with prescribed unramified
Frobenius $g$ in $K_i/F$ satisfy
\[
 N_{a,g}(x)=\frac{\operatorname{Li}(x)}{5[K_i:F]}
            +O_i(x\exp(-c_i\sqrt{\log x}))
\]
for some $c_i>0$, by the same application of
\cite[Theorem~1.3, pp.~4--5]{LO}. After any
fixed finite deletions, matching by increasing
norm within each cell therefore gives relative
norm errors $O(\exp(-d\sqrt{\log x}))$ for some
$d>0$, where $x$ is the smaller norm. To verify
this, take $0<d<c_i$. Above a sufficiently large
$x$ the count on either side at
$x(1+\exp(-d\sqrt{\log x}))$ exceeds the other
count at $x$, by integrating the main term on
this interval. Thus the partner of any rank
ending at $x$ is within that upper bound,
regardless of how ties are ordered.

Start with the ordered matching at level zero.
Suppose a bijection has been made at the previous
level, with a finite set of pairs already fixed
permanently and with the last exponential estimate
on its tail. At a new cutoff $X$ fix permanently
every pair having at least one norm at most $X$.
Take $X$ above both ends of all previously fixed
pairs and above the ramification at level $i$.
All the additional endpoints beyond $X$ then lie
in
\[
            (X,X+O(X\exp(-d\sqrt{\log X}))].
\]
Indeed $x\exp(-d\sqrt{\log x})$ is eventually
increasing, and finitely many earlier pairs have
both ends below a sufficiently large cutoff.
There are $O(X\exp(-d\sqrt{\log X}))$ such endpoints
since a given integral norm accounts for at most
$[F:\mathbf Q]$ prime ideals.

Rematch all remaining vertices in order within
the new cells at level $i$. For $x\ge X$ their
counts are
\[
 N_{a,g}(x)-N_{a,g}(X)
                  +O(X\exp(-d\sqrt{\log X})).
\]
The error constant depends on the old bijection
and is independent of the chosen large cutoff.
For $0<d_i<\min(d,c_i)$ the same comparison of
counts at $x$ and $x(1+\exp(-d_i\sqrt{\log x}))$
holds for \emph{every} $x\ge X$ once $X$ is
large enough. Indeed the equal main terms at $X$
cancel, and the main term
$\gg_i x\exp(-d_i\sqrt{\log x})/\log x$ dominates
all errors uniformly by the same monotonicity.
Every new pair thus satisfies the bound with
$d_i$. Increase $X$ before making the change so
that also $d_i\sqrt{\log x}\ge(\log x)^{1/3}$
for $x\ge X$. This last choice prevents deterioration
in the final bound when the constants $d_i$ shrink.

Take the cutoffs increasing to infinity. Every
vertex on either side eventually has its partner
fixed, so the permanent pairs form a bijection.
Except for finitely many initial pairs the bound
in terms of the smaller norm holds with coefficient
one in the exponential of \eqref{eq:quintonepartner}.
Replacing that norm by $q_v$ contributes at most a
bounded factor since the ratio tends to one.
After any fixed level all subsequent matches
respect its Frobenius cells. This proves both
properties.

Finally, for the assignment of \eqref{eq:quintpathloss}
pair the errors whenever both ends are errors.
Their twists agree eventually for each fixed
quadratic character, and their signs are opposite.
On compact subsets of $\Re s\ge1/2$ their paired
first powers contribute
$O((\log q_v)q_v^{-1/2}\exp(-(\log q_v)^{1/3}))$
by differentiation, hence are summable. Every
remaining error has a correct partner, so its
edge contributes four. The argument of
\eqref{eq:quintpathedge} now applies with no
whole-path remainder and gives the match.
Conversely a match still gives both conditions.
The sparsity bound \eqref{eq:quintpathloss}
is retained throughout this reduction.

\paragraph{Charging only the actual displacements.}
There is a criterion without a separate global
count or the bound \eqref{eq:quintpathloss}.
Choose one assignment and consider just its
degree-one errors. For every fixed rational even
quadratic twist with pullback $\xi$ and every
quadratic or trivial $\eta$ of $F$, allow a
partial pairing of these errors between opposite
classes. Require $1/2\le q_{w'}/q_v\le2$ for each pair $(v,w')$
and agreement of both $\eta$ and
$\xi$ on each pair, omitting finitely many bad
places. Put $a_v(\delta)=(\log q_v)q_v^{-1/2-\delta}$.
For each such choice of twists it suffices that
there be a fixed pairing and a sequence
$\delta\downarrow0$ along which
\begin{equation}\label{eq:quintdisplace}
 \delta\sum_{v\ {\rm unpaired}}a_v(\delta)=O(1),
 \qquad
 \delta\sum_{(v,w')\ {\rm paired}}
       a_v(\delta)|\log(q_{w'}/q_v)|=o(1).
\end{equation}
The assignment is common to all twists. In
particular for the single bijection in
\eqref{eq:quintonepartner} one can keep just the
pairs of two errors. The first bound then follows
from the scaled edge bound along the given
sequence, and the second need only hold along
that same sequence. A match gives the criterion
by leaving its finitely many errors unpaired.

Here the distinction between the full and grouped
series is needed. On a compact subset of
$1/2\le\Re s\le2$, with $\lambda=\Re s-1/2$,
a paired first-power contribution to
$B=B_\eta-B_{\eta\xi}$ has modulus at most
\[
     C a_v(\lambda)|\log(q_{w'}/q_v)|.
\]
Indeed the twist factors agree, the signs are
opposite and one differentiates $x e^{-sx}$ in
$x=\log q$ over an interval of bounded length.
The constant may depend on the compact set.
The two positive series in \eqref{eq:quintdisplace}
converge for every positive parameter by comparison
with a smaller member of the sequence. Hence the
grouped series is locally uniformly convergent for
$\Re s>1/2$, agreeing with $B$ by absolute
convergence on $\Re s>1$ and continuation.
The higher powers and bad factors are dealt with
exactly as in \eqref{eq:quintanalyticpaths}.
At every fixed boundary height the paired part
multiplied by $\delta$ tends to zero along the
sequence, even though the part itself need not
have a boundary value. Thus only the unpaired
terms enter the bounded mass argument for
\eqref{eq:bigres}. Reflection again confines
poles to the critical line and the integral
residues imply $N(T)=O(1+T)$.

We no longer have the first absolute coefficient
estimate used to prove \eqref{eq:weightedL2}.
Instead use the distinct pole bound
\eqref{eq:ampdiv} for the full combination.
Its proof applies here to the
additional degree-three functions. They have
the order-one completions, reflection law and
absolute convergence on the right used in the
disk calculation, by the same degree-three
result as in \eqref{eq:quintpathedge}. The finite
roots have a common bound $q_v^\vartheta$ with
$\vartheta<1/2$, and the gamma shifts have real
part greater than $-1/2$. Thus the local divisor
estimate at heights in a unit interval follows
by the difference formula at $2+iy,-1+iy$ as in
Theorem~\ref{thm:ampdiv}. Here the combination
is already real in its multipliers and the gamma
factors cancel in pairs, so its total absolute
degree with multiplicities is zero.

If $B\ne0$,
fix one nonzero coefficient as the distinguished
position and omit the preliminary translation
in that proof. The contour calculation of
\eqref{eq:ampkernel} uses only the absolute
series at $2$, reflection, and the stated growth
and gamma bounds. Its coefficients satisfy
$|b_{\pm k\log p}|\ll(\log p)p^{-k(1/2-\vartheta)}$
by the same bounded number of local terms,
including at the fixed bad primes. These are
precisely the coefficient bounds used from the
choice of positions through the fourth moment
and matrix rank inequality. The later removal
of higher powers in the prime-coefficient part
of that theorem is unnecessary. Consequently
$N(T)\gg T\log T$ by taking the interval $(0,T)$,
a contradiction. Separation of the twists now
proves the match as before. This argument makes
no estimate for the displacement sum solely
from the existence of the pairing.

\paragraph{Signed counts without a pairing.}
Keep the same hypotheses and a common assignment.
For fixed $\eta,\xi$ write the degree-one error
part of the first powers of $B$ as
$\sum_v d_v x_v e^{-s x_v}$, where $x_v=\log q_v$.
Thus $d_v$ is the signed trace difference including
$\eta(v)(1-\xi(v))$, with the sign convention of
$B$, and $|d_v|\le 2\sqrt5$. For each
$\delta$ on a sequence decreasing to zero choose
a locally finite partition of $[\log 2,\infty)$
into intervals $I=[a,b)$ of length at most one.
Set
\[
 C_I(t)=\sum_{a\le x_v<t}d_v,\qquad
 W_\delta(b)=b e^{-(1/2+\delta)b}.
\]
The partitions and sequence may depend on the
twists. A sufficient condition for the match is
\begin{equation}\label{eq:quintprefix}
 \delta\sum_I W_\delta(b)|C_I(b)|=O(1),
 \qquad
 \delta\sum_I W_\delta(b)\int_a^b|C_I(t)|\,dt=o(1)
\end{equation}
for every such pair of twists. A match again
satisfies this condition for its assignment.

Indeed, writing $f_s(t)=t e^{-st}$, the exact
contribution of $I$ is
\[
 C_I(b)f_s(b)-\int_a^b C_I(t)f_s'(t)\,dt .
\]
This follows by integrating from each $x_v$ to
$b$, including an atom at $a$ and excluding one
at $b$. On compact sets with
$\Re s\ge1/2+\delta$, both $|f_s(b)|$ and
$|f_s'(t)|$ for $a\le t\le b$ are
$\ll (1+|s|) W_\delta(b)$ uniformly for
$0<\delta<1/2$, since $b-t\le1$ and $b\ge\log 2$.
Thus each partition yields a locally uniformly
convergent expression on that closed half-plane.
In its interior it agrees by continuation with
the meromorphic difference after restoring the
other terms, since it agrees far to the right.
These interiors cover $\Re s>1/2$, so continuity
also identifies the value on each bounding line.
In particular at $s=1/2+\delta+i\tau$ the
integrals multiplied by $\delta$ tend to zero for
fixed $\tau$. The residues are therefore limits
of the Fourier transforms at $\tau$ of the
measures with masses $\delta W_\delta(b)C_I(b)$
at $b$. Their total variations are bounded.
The proof of \eqref{eq:bigres} works verbatim
with $e^{-i\tau b}$ in place of $e^{-i\tau\log n}$:
it uses only products and conjugates of these
characters and the common bound on total
variation. Hence the same pole contradiction
as for \eqref{eq:quintdisplace} applies.

In fact \eqref{eq:quintdisplace} implies
\eqref{eq:quintprefix} even with translated
uniform grids clipped at $\log 2$. Denote the
two left sides of \eqref{eq:quintdisplace} by
$U$ and $D$ respectively. Take mesh
$h=\sqrt D+\delta$, eventually below one, and
translate uniformly modulo $h$. A pair crosses
a grid boundary with probability at most
$|x_v-x_{w'}|/h$. The weights at either member
and at the right ends of their intervals are
comparable by the norm ratio bound. Thus the
expected scaled weight of all endpoints of
crossing pairs is $O(D/h)$ by summation of
nonnegative terms. Fix a translate with at most
twice this expectation. Pairs within one interval
cancel in its total and contribute to its prefix
only between their two positions. Each remaining
atom contributes for length at most $h$. The
two left sides of \eqref{eq:quintprefix} are
therefore $O(U+D/h)$ and $O(D+hU)$ respectively,
as required. This implication needs no control
of the number of errors near prescribed grid
boundaries.

\paragraph{A single sliding length.}
In the setting of \eqref{eq:quintprefix} put
$c=\log 2$ and extend the signed counting measure
by zero below $c$. Write
\[
 S_r(t)=\sum_{t-r<x_v\le t}d_v,\qquad
 A_\delta(r)=\delta\int_c^\infty
                     W_\delta(t)|S_r(t)|\,dt .
\]
For each fixed twist pair it suffices to find
$\delta\downarrow0$ and $h=h(\delta)\to0^+$ with
\begin{equation}\label{eq:quintslide}
                     A_\delta(h)\ll h .
\end{equation}
Again a match gives this for its assignment.
In particular the averaged condition
$\int_h^{2h}A_\delta(r)\,dr\ll h^2$ suffices,
by selecting a length in that range.

To see why no shorter lengths are needed, define
\[
 K_h(s)=h^{-1}\int_0^h e^{-su}\,du,\qquad
 J_h(s)=h^{-1}\int_c^\infty S_h(t)e^{-st}\,dt .
\]
Each atom contributes on $[x_v,x_v+h)$, even at
the initial cutoff. Hence in $\Re s>1$ absolute
convergence gives
$J_h(s)=K_h(s)\sum_v d_v e^{-s x_v}$.
Since $K_h(s)=(1-e^{-sh})/(sh)$ has no zeros
in $\Re s>0$, the first-power error series in
$B$ continues as
\[
 -\left(\frac{J_h}{K_h}\right)'(s)
 =\frac{1}{hK_h(s)}\int_c^\infty
             t S_h(t)e^{-st}\,dt
     +\frac{K_h'(s)}{K_h(s)^2}J_h(s).
\]
Indeed \eqref{eq:quintslide} gives absolute
convergence of both integrals up to
$\Re s=1/2+\delta$, with holomorphy in the
interior. As before, the interiors cover the
open right half of the critical strip and
continuation identifies the boundary values
for each positive $\delta$ in the sequence.
For $s=1/2+\delta+i\tau$ with $\tau$ fixed,
$K_h(s)=1+O_\tau(h)$ and $K_h'(s)=O(h)$,
while $\delta |J_h(s)|\le A_\delta(h)/(ch)$.
Consequently the residue is the limit at
frequency $\tau$ of the Fourier transforms of
\[
        \frac{\delta}{h}W_\delta(t)S_h(t)\,dt
                   \qquad(t\ge c).
\]
These measures have bounded total variation,
so the argument of \eqref{eq:quintprefix}
applies with integrals in the positive form.
The limit is taken separately at each height
before counting the poles.

For comparison let $U,P$ be the two left sides
of \eqref{eq:quintprefix}. For every $0<r\le1$,
\[
               A_\delta(r)\ll rU+P .
\]
In fact move each interval's signed total to
its right endpoint. Its contribution to the
integral is bounded by its absolute mass times
$r$ times a comparable weight. The cumulative
difference of the original and moved measures
is $C_I(t)$ almost everywhere on $I$, since
all preceding totals cancel. The sliding count
of this difference is the cumulative difference
at $t$ minus that at $t-r$. Both integrals of
its absolute cumulative difference with these
arguments contribute $O(P)$ after scaling, by a change
of variable and comparability of $W_\delta$ at
points above $c$ within distance two. Below $c$
the difference vanishes. Taking
$h=\sqrt P+\delta$ gives even the averaged
condition. Thus passing to a single length
preserves the preceding sufficient conditions.

\paragraph{Fixed smooth test functions and the uniformity required.}
There is also a criterion in which the length stays
fixed throughout each limiting process. Choose
any nonnegative $\psi\in C_c^\infty((0,1))$ of
integral one, set $\psi_h(u)=h^{-1}\psi(u/h)$
and put
\[
 Z_h(t)=\sum_v d_v x_v e^{-x_v/2}\psi_h(t-x_v).
\]
With the same hypotheses and assignment, require
for each twist pair only
\begin{equation}\label{eq:quintfixedwindow}
 \liminf_{h\downarrow0}\ \liminf_{\delta\downarrow0}
       \delta\int_0^\infty e^{-\delta t}|Z_h(t)|\,dt
       <\infty .
\end{equation}
This suffices for the match, and a match gives
zero for the inner limit at every fixed $h$.

Indeed choose $h_j\to0$ with the inner lower
limits uniformly bounded. For each $j$ choose
$0<\delta_j<1/j$ with the displayed averages
bounded by a common constant. The Laplace
transform of $Z_{h_j}$ at $z$ is
\[
  \left(\int_0^1\psi(u)e^{-h_jzu}\,du\right)
     \sum_v d_v x_v e^{-(1/2+z)x_v}
\]
initially for $\Re z>1/2$. It is continuous
on $\Re z\ge\delta_j$ and holomorphic inside.
The multiplier tends to one uniformly on
each compact set. Thus any pole with $\Re z>0$
is excluded by taking $j$ large enough at that
point, since the remaining terms of $B$ are
regular there. At $z=\delta_j+i\tau$ divide by
the multiplier for sufficiently large $j$.
The residue at $1/2+i\tau$ is the limit of the
Fourier transforms of
$\delta_j e^{-\delta_j t}Z_{h_j}(t)\,dt$
on $t\ge0$, by the same bounded mass argument
as in \eqref{eq:quintslide}. This proves the
assertion without a zero-free condition on
the smooth transform.

There is a precise obstruction to dropping
uniformity. Suppose just that the inner lower
limits are finite along some $h_j\to0$.
The preceding continuation argument still
excludes poles off the line, by reflection.
For every fixed $h>0$ and $t>h$ one then has
\begin{equation}\label{eq:quintfixedspectrum}
 Z_h(t)=\sum_\tau r_\tau\widehat\psi(h\tau)
                            e^{i\tau t}+o_h(1)
                   \qquad(t\to\infty),
\end{equation}
where $r_\tau$ refers to the completed difference
and $\widehat\psi(y)=\int\psi(u)e^{-iyu}\,du$.
To verify this, integrate $\widehat B(s)$ against
\[
 e^{(s-1/2)t}\int\psi_h(u)e^{-(s-1/2)u}\,du
\]
on $\Re s=2$ with measure $ds/(2\pi i)$ and
shift to $-1$. The transform decays faster than
every inverse power of the height on this strip
by integration by parts at fixed $h,t$. The
horizontal sides disappear along the heights
used for \eqref{eq:ampkernel}, and the unit
interval divisor bound there gives absolute
uniform convergence of the residue series in
$t$. By Fourier inversion the right integral
gives the full finite sum over coefficients
$a_n n^{-1/2}\psi_h(t-\log n)$ of $B$.
The completion constant contributes a multiple
of $\psi_h(t)=0$. Reflection on the left gives
only the same constant type and terms supported
where $t+\log n\in(0,h)$, all zero. The terms
outside $Z_h$ tend to zero since their critical
absolute weights are summable by the even-power
cancellation and bad-place bounds used above.

In particular the inner limit in
\eqref{eq:quintfixedwindow} now exists and is
finite for every fixed $h$. Indeed the absolute
value of the uniformly convergent series can be
uniformly approximated by trigonometric sums:
truncate and approximate the square root on the
bounded range of the squared modulus by
polynomials. Each exponential has Abel mean
zero except for the constant, and a locally
bounded remainder tending to zero has zero
absolute Abel mean. Thus fixed-length finiteness
alone concerns only the confinement of the poles.
For example, if $B\ne0$ in this situation,
the mean square satisfies
\[
 \lim_{\delta\downarrow0}\delta\int_0^\infty
       e^{-\delta t}|Z_h(t)|^2\,dt
 =\sum_\tau |r_\tau\widehat\psi(h\tau)|^2
 \gg h^{-1}\log(1/h)
\]
for small $h$. The identity follows by the
same averaging of the absolutely convergent
double series. The bound follows from
$|\widehat\psi(y)|\ge1/2$ near zero, integrality
and the distinct pole estimate used after
\eqref{eq:quintdisplace}. This square mean
does not give the required uniform first
absolute mean. Nor does the counting estimate
in \eqref{eq:quintcriticalbalance} below supply
it: that estimate weights primes by
$q_v^{-\theta}$ with $\theta>1/2$, losing a
factor $e^{(\theta-1/2)t}$ on returning to
the scale of $Z_h$ at fixed $h$.

\paragraph{Letting the counting exponent approach the line.}
We give the exact dependence on the starting
point of a moving interval. Retain the hypotheses
and twists of \eqref{eq:quintfixedwindow} and put
\[
 Y_{h,\epsilon}(t)=e^{-(1/2+\epsilon)t}
    \sum_v d_v x_v e^{(t-x_v)/2}\psi_h(t-x_v)
     =e^{-\epsilon t}Z_h(t).
\]
The condition on the unnormalized signed logarithmic
count here is fixed as $\epsilon$ varies. Suppose
for a sequence $h\to0^+$ that for each such $h$
and every $\epsilon>0$,
$Y_{h,\epsilon}(t)=O_{h,\epsilon}(1)$ as
$t\to\infty$. This initial condition follows, for
example, from an unsigned error count
$N(X)\ll_\alpha X^{1/2+\alpha}$ for every
$\alpha>0$, by taking $\alpha=\epsilon/2$
and absorbing $t$ into $e^{\epsilon t/2}$.
Only the signed condition is needed. It makes
the Laplace transform of $Z_h$ holomorphic on
$\Re z>0$ by choosing $\epsilon$ smaller than
the minimum real part on each compact set.
The multiplier argument for
\eqref{eq:quintfixedwindow} therefore gives pole
confinement and \eqref{eq:quintfixedspectrum}.

Let $M_h$ be the inner Abel limit in
\eqref{eq:quintfixedwindow}. For each fixed $h$,
as $\epsilon\downarrow0$ and $L\to\infty$,
uniformly in $T\ge0$,
\begin{equation}\label{eq:quintmoving}
 \frac{\epsilon e^{\epsilon T}}{1-e^{-\epsilon L}}
    \int_T^{T+L}|Y_{h,\epsilon}(t)|\,dt
                       =M_h+o_h(1).
\end{equation}
Indeed the left side averages $|Z_h|$ with a
probability density on $[T,T+L]$ of maximum
$\epsilon/(1-e^{-\epsilon L})\le\epsilon+1/L$,
using $e^x\ge1+x$. Thus a bounded remainder
tending to zero has vanishing contribution
uniformly in $T$, by first discarding a fixed
initial segment with an error tending to zero.
For each frequency $b\ne0$ the average of
$e^{ibt}$ has modulus at most
$2(\epsilon+1/L)/|b|$ by direct integration.
The uniform trigonometric approximation used
after \eqref{eq:quintfixedspectrum} gives the
formula, since constants have the same averages
here and in the Abel limit.

Consequently it suffices, for each such fixed
$h$ along the sequence, to have intervals with
$L\to\infty$, $\epsilon\downarrow0$ and
\[
 \frac1L\int_T^{T+L}|Y_{h,\epsilon}(t)|\,dt
 \le C e^{-\epsilon T}
           \frac{1-e^{-\epsilon L}}{\epsilon L}
\]
with $C$ independent of $h$ for the given twist
pair. The intervals may depend on $h$. For
example if an estimate by a common constant
starts at $T=T_h(\epsilon)$ and continues
thereafter, take $L=1/\epsilon$. A uniform
bound on $\epsilon T_h(\epsilon)$ along the
chosen sequences suffices. This allows discarding
an initial segment without controlling its Abel
mass. In contrast, if $\epsilon T\to\infty$
then even a vanishing uncorrected average for
fixed $h$ is automatic from boundedness of
$Z_h$. In fact $Y_{h,\epsilon}(t)\to0$ for
every fixed $\epsilon>0$ under the initial
signed condition alone, by using $\epsilon/2$.
Thus taking a separate upper limit in $t$ at
each exponent loses exactly the uniformity
needed here. No bound for the starting point
is supplied by \eqref{eq:quintcriticalbalance}.

\paragraph{Arbitrarily sparse long intervals.}
The separate signed growth assumption can be
removed for intervals whose length is comparable
to or larger than their starting point. In the
setting of \eqref{eq:quintfixedwindow}, for
each twist pair suppose that along some sequence
$h\to0^+$ there are, for each fixed $h$,
intervals $[T,T+L]$ with $L\to\infty$,
$0\le T\le A_h L$ for a fixed finite $A_h$, and
\begin{equation}\label{eq:quintsparsewindows}
             \int_T^{T+L}|Z_h(t)|\,dt\le C L ,
\end{equation}
where $C$ is independent of $h$. Then the
assignment gives a match. In particular one
may take $T=0$ with no restriction on successive
ratios or gaps between the selected lengths.
A match satisfies this condition since finitely
many errors give compact support at fixed $h$.

We prove the missing confinement directly.
Before any confinement, the contour proof of
\eqref{eq:quintfixedspectrum} gives for $t>h$
\[
 Z_h(t)=\sum_z c_z e^{zt}+E_h(t),\qquad
 c_z=\operatorname{Res}_{s=1/2+z}\widehat B(s)
              \int\psi_h(u)e^{-zu}\,du ,
\]
where $E_h(t)\to0$ and $z$ runs over the shifted
poles. Indeed absolute convergence on the right
and reflection give $|\Re z|\le1/2$, and the
same divisor bound and rapid transform decay
give $\sum_z|c_z|<\infty$. This yields uniform
convergence on bounded intervals, sufficient
for each integration below. The error is again
the contribution from the summable omitted
coefficients, with no estimate on the first
powers required.

If there is a pole at $1/2+z_0$ with
$\beta=\Re z_0>0$, fix a selected $h$ small
enough that $c_{z_0}\ne0$. Write
$\gamma=\Im z_0$ and
\[
 m(z)=\int_0^1 e^{(z-i\gamma)u}\,du .
\]
Then $m(z_0)>1$ and $m(z)\to0$ uniformly as
$|\Im z|\to\infty$ in the indicated strip,
by evaluating the integral. Choose $H>|\gamma|$
so that $|m(z)|\le e^{-3(A_h+2)}$ for
$|\Im z|>H$. The finitely many other frequencies
$z$ with $|\Im z|\le H$ can be killed exactly.
Choose $a>0$ sufficiently small that
$e^{az}\ne e^{az_0}$ for all of them, possible
since the frequencies are distinct. Form the
polynomial
\[
 P(X)=\prod_{z\ne z_0,\ |\Im z|\le H}
           \frac{X-e^{az}}{e^{az_0}-e^{az}}
        =\sum_{k=0}^d p_k X^k .
\]
Set $S=T+h+1$, $n=\lfloor L/2\rfloor$ and let
$w_n$ be the $n$-fold convolution of the
indicator of $[0,1]$. This probability density
is supported in $[0,n]$ and bounded by one
by induction. For large $L$ all arguments in
\[
 \sum_{k=0}^d p_k\int_0^n
       w_n(u)e^{-i\gamma u}Z_h(S+ka+u)\,du
\]
belong to $[T,T+L]$, so the expression is
$O_h(L)$ with the pole and filter fixed.
The bounded error contributes $O_h(1)$.
Each exponential contributes
$c_z e^{zS}P(e^{az})m(z)^n$ by convolution.
The entire tail above $H$ is
$O_h(e^{S/2-3(A_h+2)n})=o(1)$ since $P$ is
bounded on $|X|\le e^{a/2}$. The only remaining
term has modulus
$|c_{z_0}| e^{\beta S}m(z_0)^n$, growing
exponentially in $L$. This is impossible.

Reflection now gives confinement. For fixed
$h$, the average of $|Z_h|$ on the selected
intervals tends to $M_h$ by
\eqref{eq:quintmoving} with $\epsilon=L^{-2}$
(the normalized density is uniformly
$(1+o(1))/L$ there). Hence $M_h\le C$ and
\eqref{eq:quintfixedwindow} applies. In the
confinement step alone even $e^{o_h(L)}$ in
place of $CL$ would suffice. The uniform bound
on the means is used only after confinement.

\paragraph{Intervals shorter than the starting point.}
In \eqref{eq:quintsparsewindows} we can in fact
replace $T\le A_h L$ by
\begin{equation}\label{eq:quintshortwindows}
                \log(2+T)=o(L).
\end{equation}
This includes lengths proportional to
$\log^2(2+T)$ as $T\to\infty$. We
allow the sum of absolute values of the shift
coefficients to grow, while keeping its logarithm
small compared with the location of the test.

Retain the hypothetical pole $z_0$ in shifted
coordinates and the fixed $h$ detecting it. Put
$R=T+L$, $H=256R/L$ and $a=1/H$. Thus
$H\log(2H)=o(R)$ since $\log(2+R)=o(L)$.
Use the polynomial $P$ above with the product
now over all $z\ne z_0$ satisfying
$|\Im z-\gamma|\le H$. By the unit interval
divisor estimate in the proof of
Theorem~\ref{thm:ampdiv} and integral nonzero
residues, there are $O_{z_0}(\log(2H))$ such
poles in each unit interval. Consequently
\[
 da\ll_{z_0}\log(2H)=o(L),\qquad
 \sum_k|p_k|\le\exp\big(O_{z_0}(H\log(2H))\big)
                     =e^{o(R)}.
\]
For the second bound the denominator of each
factor has modulus $\gg a|z-z_0|$ since
$(e^w-1)/w$ is bounded away from zero on
$|\Re w|,|\Im w|\le1$ after filling in zero.
The numerator has coefficient sum at most three.
There are only finitely many competitors at
ordinate distance below one, each a fixed
positive distance from $z_0$ in the plane.
They contribute $O_{z_0}(\log(2H))$ in the logarithm.
For the others multiply the coefficient bounds
and use
\[
 \log(2H)\sum_{j=1}^{\lfloor H\rfloor}
             \log(C_0 H/j)\ll H\log(2H)
\]
with a sufficiently large absolute $C_0$, by
integrating the decreasing logarithm from zero.
No separation between two competing poles is
required.

Use $S=T+L/4$, $n=\lceil2R\rceil$ and take
$w_n$ to be the $n$-fold convolution of the
uniform probability density on $[0,b]$ with
$b=16/H$. Thus $nb\le3L/16$ for $R\ge1$
and $\|w_n\|_\infty\le1/b$. Apply the preceding
integral with upper endpoint $nb$ in place of
$n$. All shifts remain inside the selected
interval, so its modulus is at most
$CL b^{-1}e^{o(R)}=e^{o(R)}$ and the error
also contributes at most $e^{o(R)}$. For
$|\Im z-\gamma|>H$ the new multiplier satisfies
\[
 \left|b^{-1}\int_0^b e^{(z-i\gamma)u}\,du\right|
     \le\frac{1+e^{b/2}}{bH}<\frac14 .
\]
Since $|P(e^{az})|\le e^{da/2}\sum_k|p_k|$,
the tail is $O_h(e^{R/2+o(R)}4^{-n})=o(1)$.
At $z_0$ the multiplier is at least one,
so the surviving term has modulus at least
$|c_{z_0}|e^{\beta R/4}$. This contradiction
proves confinement. The passage to $M_h$ is
unchanged since \eqref{eq:quintmoving} is uniform
in the starting point. All estimates here are
taken for fixed $h$ before passing to smaller
intervals.

\paragraph{A fixed multiple of the logarithm.}
For the given twist pair take $D\ge1$ such that
the number of distinct shifted poles with
ordinate in $[y,y+1]$ is at most
$D\log(2+|y|)$ for every real $y$, as supplied
by the same divisor estimate. In place of
\eqref{eq:quintshortwindows} it suffices that
\begin{equation}\label{eq:quintlogwindows}
                  L\ge100D\log(2+T),\qquad L\to\infty .
\end{equation}
In particular the constant does not depend on
the distance of a hypothetical pole from the
line. We prove this by completing the set of
roots of the polynomial with auxiliary points.

Fix $z_0,h$ as before, put $H=256R$, $a=1/H$,
$M=\lceil2\pi H\rceil$ and $X_0=e^{az_0}$.
Divide the circle into $M$ equal arcs starting
at angle $a\gamma-\pi$, with one endpoint assigned
to each arc. Assign to these arcs by argument
all the points $e^{az}$ for $z\ne z_0$ with
$-\pi H\le\Im z-\gamma<\pi H$. Each arc
corresponds to an ordinate interval of length
at most one. With
\[
 K=\left\lceil D\log(3+|\gamma|+\pi H)\right\rceil
\]
there are at most $K$ points per arc. Write
$u_j$ for the point at the central angle of
arc $j$ with radius $e^{-2/H}$. Fill each arc
to exactly $K$ points with copies of $u_j$.
Let $Q$ be the monic polynomial on this multiset
of roots and $P(X)=Q(X)/Q(X_0)$. No actual
competitor maps to $X_0$ by the choice of the
ordinate range, and the auxiliary radii differ
from $|X_0|$. For large $R$ the degree $d=MK$
satisfies
\[
 da\le21D\log(2+R)\le L/2 .
\]
Indeed $M/H<7$ and $K\le3D\log(2+R)$ eventually
for fixed $\gamma$. If $L\le T$ use
$\log(2+R)\le2\log(2+T)$, and otherwise use
$R<2L$.

To bound the coefficients, compare with
$Q_*(X)=\prod_j(X-u_j)^K=(X^M-u_1^M)^K$,
indexing from one. For each $|X|=1$ and every
root $v$ in arc $j$ we have
\[
 |X-v|\le |X-u_j|+O(1/H),\qquad
 |X-u_j|\gg(1+\ell_j)/H ,
\]
where $\ell_j$ is the smaller cyclic distance
in arc indices from the arc of $X$ to $j$.
The second estimate uses the radial gap for
the nearest arcs and the chord length for the
others. Multiplying the resulting ratios contributes
at most $\exp(O(K\log(2M)))$, since at most two
arcs have any given distance. At $X_0$ the
reverse comparison holds with a constant
depending on $z_0$. Indeed
$|X_0-u_j|\le|X_0-v|+O(1/H)$, and
$|X_0-v|\gg_{z_0}(1+\ell_j)/H$ with distance
now measured from the arc of $X_0$. For the
nearest arcs this follows for the auxiliary
points by radius, and for actual competitors
by discreteness in the fixed strip
$|\Im z-\gamma|\le3$ and
$|e^{az}-e^{az_0}|\gg |z-z_0|/H$ there for
large $H$. For the other arcs the angular
separation again suffices.

Now $|Q_*(X)|\le2^K$ on the unit circle and
$|Q_*(X_0)|\ge(1-e^{-2M/H})^K$. Hence by
integrating on the circle to extract each
coefficient,
\[
 \sum_k|p_k|\le(d+1)\max_{|X|=1}|P(X)|
       \le\exp\big(O_{z_0,D}(\log^2(2+R))\big)
       =e^{o(R)} .
\]
Use $n=\lceil2R\rceil$, $b=16/H$ and $S=T+L/4$
as above. The convolution occupies length
$nb\le3/16$, so together with the shifts it
still fits. Every surviving competitor has
ordinate distance at least $\pi H$ and hence
multiplier of modulus below $1/4$. The tail
estimate remains valid because
$da=O_D(\log(2+R))$. The contradiction with
$|c_{z_0}|e^{\beta R/4}$ and the deduction of
the match are therefore unchanged.

\paragraph{Counting only poles separated from the line.}
There is a conditional improvement for intervals
of arbitrary diverging length. For each twist
pair let
\[
 N_\sigma(U)=\#\{z:\ 1/2+z\text{ is a pole of }
       \widehat B,\ \Re z\ge\sigma,\ |\Im z|\le U\}
\]
count distinct points. Keep
\eqref{eq:quintsparsewindows} with $T\ge0$,
$L\to\infty$, and put $R=T+L$, $H=256R/L$.
In place of any further length condition it
suffices that for each selected $h$ and every
fixed $\sigma>0$, along the selected intervals,
\begin{equation}\label{eq:quintoffdensity}
 \liminf\frac1R\int_1^{4H} N_\sigma(u)\frac{du}{u}=0 .
\end{equation}
In particular the additional hypothesis
$N_\sigma(U)\ll_\sigma U$ for $U\ge1$ would
suffice since $H/R=256/L$. This is an estimate
on the surviving poles of the combination.
The unit interval bound alone yields only
$O(H\log(2H))$ for the integral. Nor does the
exponent in \eqref{eq:dsdensity} below guarantee
linear growth for every distance from the
critical line.

To prove the assertion, fix the hypothetical
$z_0$ and a detecting $h$ as before. Take
$\sigma=\beta/2$ and pass to a subsequence
realizing \eqref{eq:quintoffdensity}. If $H$
has a bounded subsequence then the original
argument for \eqref{eq:quintsparsewindows}
already excludes this pole on that subsequence.
Otherwise $H\to\infty$. Use $a=1/H$ and the
unpadded polynomial with factors only for
$z\ne z_0$ satisfying $\Re z\ge\sigma$ and
$|\Im z-\gamma|\le H$. Its degree is at most
$N_\sigma(2H)=o(R)$ by integration over
$[2H,4H]$. Thus $da=o(L)$. Moreover
\[
 \log\sum_k|p_k|\ll_{z_0}
     \log(2H)+N_\sigma(2H)
            +\int_1^{2H} N_\sigma(u)\frac{du}{u}
       =o(R).
\]
Indeed the finitely many competitors at
$|\Im z|\le2|\gamma|+2$ contribute $O_{z_0}(\log(2H))$
by discreteness. At the remaining points
$|z-z_0|\ge|\Im z|/2$, so the coefficient
error per factor is at most $C H/|\Im z|$ by
the denominator bound after
\eqref{eq:quintshortwindows}. Sum its logarithm
using $\log(2H/|\Im z|)=
\int_{|\Im z|}^{2H}du/u$.

Start at $S=T+3L/4$ with $n=\lceil2R\rceil$
and $b=16/H$. Since $nb\le3L/16$ there is
room for the shifts. The terms at ordinate
distance greater than $H$ again contribute
$o(1)$. For the remaining competitors with
$\Re z<\beta/2$ use the original integral
directly: all its arguments are at most $R$,
so absolute summability of $c_z$ bounds their
combined contribution by
$O_h(e^{\beta R/2+o(R)})$. All other competitors
are killed. The target has modulus at least
$|c_{z_0}|e^{3\beta R/4}$, while the integral
itself and the error are $e^{o(R)}$ in upper
bound. This proves confinement, and the
uniform moving mean gives the match as before.
In particular, in the presence of such a pole,
even a subexponential bound $e^{o(R)}$ on the
selected integrals for a detecting $h$ forces
a strictly positive lower limit in
\eqref{eq:quintoffdensity} at $\sigma=\beta/2$.

\paragraph{A test on the individual finite factors.}
For a fixed twist pair let $L_j$ run over the
finite Hecke and degree-three cuspidal functions
in the expansion of $B$, including denominators.
For $0<\sigma\le1/2$ put $a=1/2+\sigma/2$ and
$g(t)=\sum_j\log^+|L_j(a+it)|$. We claim
\begin{equation}\label{eq:quintlogmean}
 N_\sigma(U)\ll_\sigma U+
                     \int_{-4U}^{4U}g(t)\,dt
                         \qquad(U\ge1),
\end{equation}
with dependence also on the fixed functions.
This criterion can overcount zeros common to several
factors.

We justify the half-plane
estimate. Replace $L_j$ by
$F(s)=L_j(s)(s-1)/(s+3)$ if it has a pole at
one, and otherwise take $F=L_j$. In $\Re s\ge a$
this removes all poles and does not increase the
boundary modulus. Also $|F(2+iy)|\gg1$ by
absolute convergence of the Euler logarithm.
There is polynomial growth throughout this
half-plane. Indeed on $\Re s=2,-1$ use absolute
convergence and reflection with Stirling's
estimate \cite[\S5.11(i)--(ii)]{DLMF} at large
heights. In the intervening strip divide by a
sufficient power of $s+3$, multiply by
$e^{\epsilon s^2}$ and apply the maximum principle
on expanding rectangles. The order-one bound on
the completion after removal of poles and the
at most exponential growth of reciprocal gamma
factors give horizontal decay for each fixed
$\epsilon>0$. Let $\epsilon\downarrow0$.

For fixed $y$ take all zeros $\rho$ of $F$ with
$\Re\rho\ge1/2+\sigma$ and $|\Im\rho-y|\le1$,
repeated with multiplicity. Divide $F$ by the
finite product of
$(s-\rho)/(s-2a+\bar\rho)$ over these zeros.
These factors have boundary modulus one. At
$s=2+iy$ their squared moduli are
\[
 1-\frac{4(2-a)(\Re\rho-a)}
             {|2+iy-2a+\bar\rho|^2}
                \le 1-c_\sigma
\]
for some $c_\sigma>0$, since $\Re\rho\le1$.
The quotient is holomorphic and still has
polynomial growth. Divide it further by
$(1+\epsilon(s-a))^m$ with $m$ larger than
the growth exponent. For fixed $\epsilon>0$
the result tends to zero at infinity in the
closed half-plane. Pull back by
$s=a+iy+(2-a)(1+w)/(1-w)$ on the unit disk.
The logarithm of its modulus at zero is at most
the boundary mean of its positive logarithm:
apply the submean inequality on concentric
circles and use continuity of the positive
logarithm up to the circle, including $w=1$.
On the boundary the extra divisor has modulus
at least one. Changing variables there gives
density $(2-a)/(\pi((2-a)^2+(t-y)^2))$.
Letting $\epsilon\downarrow0$ at the center
therefore bounds the number of selected zeros by
\[
       O_\sigma\left(1+
           \int_\R\frac{g(t)}{1+(t-y)^2}\,dt\right).
\]
The completed factors have no gamma poles here.
Allowing also the possible pole at one, sum
over the fixed list and integrate over
$|y|\le U+1$. Each relevant ordinate is covered
for length two. The inner kernel has bounded
integral there and contributes $O(U/t^2)$ when
$|t|>4U$. Since $g(t)\ll\log(2+|t|)$ this
tail is $O(\log(2+U))$, proving the claim.

In particular \eqref{eq:quintoffdensity} follows
if along the selected intervals for each $\sigma$
\[
 \liminf\frac1R\int_{-16H}^{16H}
     g(t)\log\frac{16H}{\max(4,|t|)}\,dt=0 .
\]
This follows by integrating
\eqref{eq:quintlogmean} with $dU/U$ up to $4H$
and interchanging nonnegative integrals, since
$H/R\to0$. A bounded mean of $|L_j(a+it)|^p$
on all symmetric intervals of radius at least
one, for some $p>0$ for each factor and line,
would suffice by $\log^+ x\le x^p/p$.
Polynomial growth alone gives a logarithmic
loss in the mean. The square sums in
\eqref{eq:weightedL2} concern coefficients of
logarithmic derivatives under extra hypotheses
and give no such moment estimate here.

\paragraph{Retaining the negative logarithms.}
Take $G=\prod_j L_j$ with every factor in the
numerator, even those occurring inversely in
the comparison. Let $m_\rho$ denote its signed
orders, positive for zeros. For $a=1/2+\sigma/2$
as above and $V\ge2$ put
$w_V(t)=\log^+(V/\max(1,|t|))$. Then
\begin{equation}\label{eq:quintsignedlog}
 \int_{-V}^V w_V(t)\log|G(a+it)|\,dt
 =2\pi\sum_{\Re\rho>a}m_\rho(\Re\rho-a)
                 w_V(\Im\rho)+O(\log^2(2V)).
\end{equation}
Only points of height at most $V$ need be
included. In particular it suffices that for
each $\sigma$ the lower limit of the left side
divided by $R$ be zero at $V=4H$ along the
selected intervals. Indeed away from one
every pole counted in \eqref{eq:quintoffdensity}
comes from a zero of $G$ of multiplicity at
least one and horizontal distance at least
$\sigma/2$. The contribution at one is
$O(\log V)$ including any cancellation there.
The weighted count is exactly the integral of
$N_\sigma(u)$ with $du/u$ from one to $V$.
Since $V\le1024R$, the error divided by $R$
tends to zero. The condition uses just one
product on one line for the fixed twist pair
and distance. It can still charge common zeros
that cancel in $\widehat B$.

We prove the identity on a rectangle.
Take $U\ge1$ with no zero on the two horizontal
segments at heights $\pm U$ from $a$ to $2$.
Let $A_\pm(x)$ be continuous arguments there
starting from the Euler logarithm at $2\pm iU$.
They satisfy
\[
       \sup_{a\le x\le2}|A_\pm(x)|\ll\log(2+U).
\]
For large $U$ and $y=\pm U$, choose $|\lambda|=1$
making $\lambda G(2+iy)$ positive. The function
\[
 f(w)=\tfrac12\big(\lambda G(2+iy+w)
       +\overline{\lambda G(2+iy+\bar w)}\big)
\]
is holomorphic on $|w|\le2$, polynomially bounded
in $U$ there by the strip argument above, and
$f(0)\gg1$. It has $O(\log(2+U))$ zeros in
$|w|\le3/2$: divide out for each such zero $v$
the factor $2(w-v)/(4-\bar v w)$ of modulus one
on the outer circle and modulus at most $3/4$
at zero, then apply the maximum principle.
These zeros include every crossing of the
imaginary axis by $\lambda G(x+iy)$. Between
crossings the argument varies by at most $\pi$,
and the initial argument of $G$ is bounded.
For bounded $U$ factor out the finitely many
zeros and poles in a slightly enlarged compact
rectangle. Each linear factor contributes at
most $\pi$ in variation and the remaining
logarithmic derivative is bounded there.

For almost every $x\in[a,2]$ the argument
principle on $[x,2]\times[-U,U]$ gives
\[
 2\pi\sum_{\Re\rho>x,\ |\Im\rho|<U}m_\rho
 = A_+(x)-A_-(x)
   -\int_{-U}^U \partial_x\log|G(x+it)|\,dt .
\]
Indeed the right edge joins the two Euler
arguments, and the downward left edge gives
the negative integral by the Cauchy--Riemann
equations. Integrate in $x$ from $a$ to $2$.
Interchange of integrals is valid since near
a zero or pole the derivative is
$O(1/|s-\rho|)$, locally integrable in area.
Boundary logarithms are integrable even at
zeros. The integral of $\log|G(2+it)|$ over
$[-U,U]$ is $O(1)$ by termwise integration of
the absolutely convergent Euler logarithm,
whose frequencies have modulus at least
$\log 2$. Thus the unweighted integral at $a$
equals the signed sum with weights
$2\pi(\Re\rho-a)$ up to $O(\log(2+U))$.
Integrating with $dU/U$ from one to $V$ proves
\eqref{eq:quintsignedlog}, since the excluded
heights form a null set. This identity alone
does not bound the signed mean by $o(R)$.

\paragraph{An area integral after all cancellations.}
Work directly with $B=B_\eta-B_{\eta\xi}$,
the finite logarithmic derivative of the actual
quotient. Its poles are simple regardless of
the size of the surviving order, and coincide
with those of $\widehat B$ since the completion
adds a constant. Fix a smooth $0\le\chi\le1$
supported in $(1/2+\sigma/2,2)$ and equal to
one on $[1/2+\sigma,1]$. For $V\ge2$ let
$W_V=w_V*\kappa$, with $\kappa$ a fixed smooth
nonnegative probability density supported in
$[-1/2,1/2]$. Set $\Phi(s)=\chi(\Re s)W_V(\Im s)$.
Then for any $M\ge\log(2V)$,
\begin{equation}\label{eq:quintarea}
 \frac1\pi\int_{\C}\Phi(s)
       \frac{M^2|B'(s)|^2}{(M^2+|B(s)|^2)^2}\,dA(s)
 =\sum_{\rho}\chi(\Re\rho)w_V(\Im\rho)+O_\chi(V),
\end{equation}
where $dA$ denotes ordinary area and the sum
counts distinct surviving poles once each.
At $V=4H$ the error is $o(R)$. Thus a lower
limit of zero for the normalized area integral
after division by $R$ suffices for
\eqref{eq:quintoffdensity}. Conversely the
condition there at $\sigma/2$ gives this zero
lower limit. Requiring these conditions for every
distance therefore retains the cancellations
and does not require multiplicity bounds on
individual poles beyond the local divisor
estimate.

For the proof write $u=\tfrac12\log(1+|B|^2/M^2)$
and use the Euclidean Laplacian. Direct
differentiation away from the poles gives
$\Delta u=2M^2|B'|^2/(M^2+|B|^2)^2$.
At each pole $u=-\log|s-\rho|$ plus a smooth
function, by factoring out the simple pole.
Integrating by parts outside shrinking disks
therefore gives the exact formula
\[
 \frac1\pi\int_{\C}\Phi
       \frac{M^2|B'|^2}{(M^2+|B|^2)^2}\,dA
   =\sum_\rho\Phi(\rho)+
               \frac1{2\pi}\int_{\C}u\Delta\Phi\,dA .
\]
Indeed the outward normal derivative of $u$
on a deleted circle of radius $r$ is
$1/r+O(1)$ and the term involving the derivative
of $\Phi$ contributes $O(r|\log r|)$. The density
extends continuously across the pole, as is
also seen by replacing $B/M$ by its reciprocal.

To estimate the last integral, on
$1/2\le\Re s\le2$, $|\Im s-y|\le1$, subtract
the value at $2+iy$ using the all-pole version
of \eqref{eq:diskdiff}. The latter value is
bounded by absolute convergence. Terms with
$|\Im\rho-y|>3$ contribute in total
$O(\log(2+|y|))$ by summing the unit interval
residue bound against inverse squared distance.
For the others the subtracted fractions have
bounded denominators away from zero at $2+iy$,
and the area integral of $|s-\rho|^{-1}$ on
the rectangle is uniformly bounded by integration
in polar coordinates. Thus the integral of
$|B|$ there is $O(\log(2+|y|))$.

Since
$u\le|B|/M$, its integral on each such rectangle
meeting the support is $O(1)$. The sum over
unit height intervals of the suprema of
$W_V+|W_V''|$ is $O(V)$ by convolution with
$\kappa,\kappa''$ and $\int w_V=2(V-1)$.
This gives the stated error for the Laplacian
term. Finally $|W_V(t)-w_V(t)|\ll(1+|t|)^{-1}$
by the derivative bound on each smooth piece,
and both vanish for $|t|>V+1$. Summing the
local pole count gives a further
$O(\log^2(2V))$, proving \eqref{eq:quintarea}.
The identity converts the needed estimate to
one on $B$ and $B'$ without proving the required
smallness.

\paragraph{One annulus and typical levels.}
With the same notation let $P_V$ denote the
weighted pole sum on the right of
\eqref{eq:quintarea}, and put
\[
 n_V(w)=\sum_{B(s)=w}\operatorname{ord}_s(B-w)\Phi(s).
\]
Only solutions on the compact support matter.
For $M\ge\log(2V)$ give $M<|w|<2M$ normalized
area measure. Alternatively, take uniform
angular measure on any one circle of radius
between $M$ and $2M$. In either case there are
constants $c,C>0$, independent of $M,V$, with
\begin{equation}\label{eq:quintlevels}
 \Pr\{|n_V(w)-P_V|>uV\}\le C e^{-cu}
                         \qquad(u\ge0).
\end{equation}
In particular
\begin{equation}\label{eq:quintannulus}
 \frac1{3\pi M^2}\int_{M<|B(s)|<2M}
         \Phi(s)|B'(s)|^2\,dA(s)=P_V+O(V).
\end{equation}
These statements are immediate for constant
$B$, which must be zero by decay on the real
axis. Otherwise the critical values from the
support form a finite set by isolation of zeros
of the meromorphic derivative, so almost every
level counts simple solutions.

Indeed, applying the same integration by parts
to $\log|1-B/w|$ gives
\[
 n_V(w)-\sum_\rho\Phi(\rho)
   =\frac1{2\pi}\int_{\C}\log|1-B(s)/w|\,
                                   \Delta\Phi(s)\,dA(s).
\]
A zero of order $m$ now contributes $m$ with
the opposite sign to a simple pole. The positive
logarithm is at most $|B|/M$, so its contribution
is uniformly $O(V)$ by the box estimate above.
For the negative part $f_w(s)=\log^+(1/|1-B(s)/w|)$,
we have uniformly in finite $z$
\[
       \Pr\{|1-z/w|<r\}\ll r\qquad(0<r<1).
\]
The event is contained in the disk of radius
$2Mr$ about $z$. Its relative area is $O(r^2)$.
On a circle any two points of the event are
within chordal distance $4Mr$, giving the
asserted angular bound by the chord formula
for $r<1/4$ and trivially otherwise.
Thus $\mathbb E_w\exp(f_w(s)/2)\ll1$ at every
regular point of $B$, by summing over
$j\le f_w(s)<j+1$ for integers $j\ge0$.

Normalize $|\Delta\Phi|\,dA$ to a probability
measure $d\nu$, its original mass being $O(V)$.
By convexity and nonnegative integration,
\[
 \mathbb E_w\exp\left(\tfrac12\int f_w\,d\nu\right)
     \le\int\mathbb E_w e^{f_w/2}\,d\nu\ll1 .
\]
The exponential tail follows by Markov's
inequality and the $O(\log^2(2V))$ smoothing
error. Integrating the tail gives
$\mathbb E_w|n_V(w)-P_V|\ll V$. For area measure
the mean of $n_V$ equals the left side of
\eqref{eq:quintannulus}: off poles and critical
points cover the domain by countably many open
sets of injectivity, subtract the earlier sets
from each, and change variables on each piece
with Jacobian $|B'|^2$. The omitted points and
their images have area zero.

Consequently at $V=4H$ one may verify the lower
limit after division by $R$ using the annulus
integral or any median of the level counts
on a single such circle. Each differs from
$P_V$ by $O(V)=o(R)$. More precisely the
probability of discrepancy exceeding
$\epsilon R$ is at most
$C\exp(-c\epsilon L/1024)$ since $V=1024R/L$.
This gives no bound at a prescribed exceptional
angle and no smallness of the median itself.

\paragraph{Prescribed levels at larger radii.}
Put $J=\log(2V)$ and $K=\log(2+J)$. There is
a constant $C_0$ depending only on the fixed
comparison such that for every complex $w$ with
$|w|\ge C_0 JK$,
\begin{equation}\label{eq:quintprescribed}
 |n_V(w)-P_V|\ll_\chi
           \frac{VJ^2K}{|w|}+J^2 .
\end{equation}
In particular $|w|\ge C_0 J^2K$ gives an
$O_\chi(V)$ error at every angle. Multiplicities
in $n_V(w)$ must still be retained. We prove the
estimate by matching solutions to poles in small
rectangles without requiring separated poles.

First fix $0<r\le1/10$. On the box
$0\le\Re s\le3$, $|\Im s-y|\le1$ with
$|y|\le V+4$, the same subtraction as for
\eqref{eq:quintarea} gives
\[
 |B(s)|\ll J+\sum_{|\Im\rho-y|\le3}
                       \frac{|r_\rho|}{|s-\rho|}.
\]
Here $r_\rho$ is the residue, and the sum of
the absolute residues and the number $m$ of
points are both $O(J)$ by integrality. Given
any interval of length $r$ on either coordinate
axis, we can choose a coordinate in it so that
on the corresponding line within the box
$|B|\le C_1 JK/r$. Indeed, writing $b_\rho$
for the same coordinate of $\rho$, remove the
intervals of radius $r/(4(m+1))$ about these
coordinates. At least half the length remains.
On this remainder the integral of
$|x-b_\rho|^{-1}$ is at most
$2\log(1+4(m+1))$, by integrating separately
on the two sides starting at the excluded
distance. Average the weighted sum and use
$|s-\rho|\ge|x-b_\rho|$. This proves the
claim with a common $C_1$.

Take $r=2C_1 JK/|w|$ and $C_0\ge20C_1$.
Choose horizontal cuts in the intervals
$[2jr,2jr+r]$ for consecutive integers $j$
extending just beyond $[-V-1,V+1]$, using
the midpoint of each interval as $y$. Between
each two cuts, choose vertical cuts independently
in $[2kr,2kr+r]$ for $k=0,1,\ldots,\lceil1/r\rceil$,
using the midheight of the strip as $y$. All
rectangles lie in the boxes used above, their
union covers the support of $\Phi$, and their
diameters are at most $5r$. The horizontal
bounds apply across the full width, so different
vertical subdivisions in adjacent strips cause
no difficulty. On every boundary $|B|\le|w|/2$
and there is no pole. The curve $B-w$ there
has winding number zero about zero. The argument
principle therefore pairs the solutions inside,
with multiplicities, with the distinct poles
inside, since those poles are simple.

Extend $\Phi$ by zero outside its support and
use these pairs also in cells crossing the edge
of the support. For poles of height in $[j,j+1]$
the total change in weight is at most a constant
times
\[
 rJ\sup_{[j-1,j+2]}(W_V+|W_V'|),
\]
by the local count and the mean value inequality.
The sum of the suprema is $O(V)$ by the same
convolution argument as for \eqref{eq:quintarea}.
This gives $O_\chi(rJV)$ in total. Replacing
$W_V$ by $w_V$ in the pole sum introduces an error of $O(J^2)$,
proving \eqref{eq:quintprescribed}. Thus the
criterion may use, for example, the single positive
real level $C_0 J^2K$ at each height parameter.
Controlling its solution count is a separate
requirement.

\paragraph{An interior estimate for prescribed levels.}
One can lower the radius further. For $M=|w|\ge C_2 J$
with a sufficiently large fixed $C_2$,
\begin{equation}\label{eq:quintinterior}
 \left|n_V(w)-\sum_\rho\Phi(\rho)\right|
       \ll_\chi V\left(\frac{J}{M}+\frac{J^3}{M^2}\right).
\end{equation}
Consequently $M\ge C_2 J^{3/2}$ gives an
$O_\chi(V)$ discrepancy from $P_V$ uniformly in
the angle. We use one point with controlled
value in each small square. This avoids the
loss from controlling its entire boundary.

Set $d=A J/M$ with $A$ a sufficiently large
constant, then choose $C_2$ so that $d\le1/20$.
Tile the plane by squares of side $d$.
For each integer $j$ consider those squares $Q$
meeting $[1/2,2]\times[j,j+1]$ and the support
of $\Phi$. Write $I_Q=\int_Q|B|\,dA$. The
local expansion used for
\eqref{eq:quintprescribed} gives $I_Q\ll Jd$:
the integral of each inverse distance is $O(d)$,
by integrating out to distance $2d$ and bounding
the integrand on the rest by $1/(2d)$. Choose
a regular point $p\in Q$ with
$|B(p)|\le2I_Q/d^2\le M/2$ by averaging and
the choice of $A$. The disk $D_p$ of radius
$2d$ about $p$ covers $Q$.

Write $f=1-B/w$. For each pole $\rho$ inside
$D_p$ multiply $f$ by $(s-\rho)/(4d)$, obtaining
a holomorphic function $F$ there. Its factors
have modulus at most one on the disk. The
submean inequality for $\log|F|$ on concentric
circles, integrated in the radius, gives
\[
 \int_{D_p}\log|f|\,dA
 \ge |D_p|\log|f(p)|
    -\sum_{\rho\in D_p}\int_{D_p}
                   \log\frac{|s-\rho|}{|p-\rho|}\,dA .
\]
The individual integrals on the right need
not be uniformly $O(d^2)$ when $p$ approaches
a pole. We therefore specify the point choice
more precisely. Let $Q^*$ be the concentric
square of side $7d$, and let $m_Q$ count the
poles in $Q^*$. For $p\in Q$ the average of
\[
             \sum_{\rho\in Q^*}
                     \log^+\frac{4d}{|p-\rho|}
\]
is $O(m_Q)$ by integrating each summand in
polar coordinates to radius $4d$. Take $p$
with this sum at most four times its average
and with $|B(p)|\le2I_Q/d^2$. The excluded
fractions sum to at most $3/4$, and every pole
in $D_p$ belongs to $Q^*$. Since
$\log|f(p)|\ge-2|B(p)|/M$, the displayed
lower bound is at least
$-O(I_Q/M+d^2m_Q)$. All logarithms here are
locally integrable, including at any boundary
zeros or poles.

Now $\log^+|f|\le |B|/M$. Subtracting the lower
bound from the integral of the positive part
bounds the negative part on $D_p$ and yields
\[
 \int_Q\big|\log|f|\big|\,dA
       \ll M^{-1}\int_{Q^*}|B|\,dA+d^2m_Q .
\]
The enlarged squares have bounded overlap and
stay in $[0,3]\times[j-1,j+2]$. Thus summing
for this $j$ introduces an error of $O(J/M+d^2J)$ by the box
integral and local pole count. Multiply by the
supremum of $|\Delta\Phi|$ in the original strip
and sum in $j$. The exact level formula in the
proof of \eqref{eq:quintlevels} now gives
\eqref{eq:quintinterior}. The improvement
still leaves the arithmetic estimate for
$n_V(w)$ open.

\paragraph{A logarithmic radius with a wider strip.}
For the sufficient direction one can prescribe
$|w|=C_\sigma J$ at any angle. Write $n_V^+(w)$
for the same solution count with a smooth
horizontal cutoff supported in $(1/2+\sigma/4,2)$
and equal to one on $[1/2+\sigma/2,3/2]$, taking
values in $[0,1]$. For all $|w|\ge C_\sigma J$
with a sufficiently large constant depending
also on the fixed functions,
\begin{equation}\label{eq:quintcapacity}
 \int_1^V N_\sigma(u)\frac{du}{u}
                  \le n_V^+(w)+O(J^2).
\end{equation}
Thus at $V=4H$ a zero lower limit for
$n_V^+(w)/R$ gives \eqref{eq:quintoffdensity}.

We use Tolsa's estimate in the form recorded in
\cite[Theorem~2.1(3), (2.7), p.~10, with (1.1)--(1.2)
and \S2.1]{ConwayYang}. For a compactly supported
finite complex measure $\nu$ in the plane,
\[
 \gamma\left(\left\{s:\sup_{r>0}
 \left|\int_{|z-s|>r}\frac{d\nu(z)}{z-s}\right|
                   \ge t\right\}\right)
                  \ll \|\nu\|/t \qquad(t>0).
\]
Here analytic capacity $\gamma$ is the supremum
over compact subsets of the largest possible
absolute coefficient of $1/s$ at infinity of a
function holomorphic off the compact set,
including at infinity, and bounded by one.

A compact connected set $E$ of
diameter $D>0$ has $\gamma(E)\gg D$. Choose
$a,b\in E$ at distance $D$. On the unbounded
complementary component choose
$g(s)=\sqrt{(s-a)/(s-b)}$ tending to one at
infinity. This branch exists since any closed
curve there has identical winding numbers about
$a,b$ by connectedness, so the logarithmic
derivative has zero periods. The function
$(g-1)/(g+1)$ has coefficient $(b-a)/4$
at infinity. When $|s-b|>2D$ the branch has
positive real part, and otherwise its quotient
has modulus at most
\[
 \frac{|s-b|}{D}
       \left(1+\sqrt{1+D/|s-b|}\right)^2\le 12
\]
by rationalizing the denominator. Extend by
zero on the other components and divide by
twelve to obtain the bound.

Fix a pole $\rho_0$ counted on the left of
\eqref{eq:quintcapacity} and put $y=\Im\rho_0$.
On the disk of radius $\sigma/4$ about it the
subtraction used for \eqref{eq:quintarea} gives
\[
 B(s)=\sum_{|\Im\rho-y|\le3}\frac{r_\rho}{s-\rho}
                                                  +O(J).
\]
The measure with atoms $-r_\rho$ at these
finitely many poles has variation $O(J)$.
At every nonpole in this disk its maximal
transform dominates the modulus of the sum
by taking the truncation sufficiently small.
Let $M=|w|$ and choose a regular level
$M/2<q<3M/4$ of $|B|$ in the compact region
under consideration, avoiding the finitely
many critical values there. The constant case
has no poles and needs no argument.

The component of $\{|B|>q\}$ containing
$\rho_0$, with poles included, cannot reach
the boundary of the disk. Otherwise a path
inside this open component from the pole to
the boundary, stopped at its first exit, can
be chosen to avoid all poles after leaving
$\rho_0$, by small detours about isolated points.
A compact subpath starting within $\sigma/8$
of $\rho_0$ and ending on the boundary has
diameter at least $\sigma/8$. Throughout it the
maximal transform exceeds $M/4$ for large
$C_\sigma$. The two capacity bounds would give
$\sigma\ll J/M$, impossible for our choice of
constant. The same argument bounds excursions
even to radius $\sigma/8$ by starting within
$\sigma/16$, so the closure stays inside the disk.

Each such component has compact regular boundary
consisting of finitely many smooth curves by
the implicit function theorem and compactness.
On the boundary $|B|=q<M$, so the argument
principle pairs all its distinct poles with
the solutions of $B=w$ counted with multiplicity.
Use each component just once. Every solution
paired to a counted pole lies in the plateau
of the wider cutoff and differs in height by
at most one. For $|t-t'|\le1$ we have
$|w_V(t)-W_V(t')|\ll(1+|t|)^{-1}$ by the
piecewise derivative bound and convolution.
Summing over the counted poles contributes $O(J^2)$
by the unit interval bound. This proves
\eqref{eq:quintcapacity} without controlling
individual solutions at the edges of the
original strip.

\paragraph{One meromorphic function for every height.}
For each twist pair a single function can
serve all the distances $\sigma$ as well.
On $\Re s>0$ take the principal logarithm and
put
\[
 \ell(s)=\log(4+s),\qquad
 W(s)=e^{i\alpha}\ell(s)\log(2+\ell(s)),\qquad
 F(s)=1-B(s)/W(s)
\]
with any fixed real $\alpha$. Both logarithms
are holomorphic there with strictly positive
real parts, so $W$ has no zeros. Let $Z_\sigma(U)$
count zeros of $F$ with multiplicity in
$1/2+\sigma\le\Re s\le2$, $|\Im s|\le U$.
Then for $0<\sigma\le1/2$ and $U\ge1$,
\begin{equation}\label{eq:quintfixedtarget}
 \begin{aligned}
 N_\sigma(U)&\le Z_{\sigma/2}(U)+O_\sigma(\log(2+U)),\\
 Z_\sigma(U)&\le N_{\sigma/2}(U)+O_\sigma(\log(2+U)).
 \end{aligned}
\end{equation}
The same assertions for one specified distance
hold with $W(s)=C_\sigma e^{i\alpha}\ell(s)$
for a sufficiently large constant. In particular
\eqref{eq:quintoffdensity} for every distance
is equivalent to its version with $Z$ for the
first choice of $W$: integration contributes only
$O_\sigma(\log^2(2V))$ at $V=4H$. A linear
bound on these zero counts would suffice for
the criterion with arbitrary diverging lengths.

To prove this, set $G=B/W$. If $G$ is constant
then it is zero by decay on the positive real
axis and the assertion follows. Otherwise choose
one $q\in(1/2,3/4)$ avoiding the moduli of all
finite critical values of $G$. This excludes at
most countably many choices by discreteness of
the zeros of $G'$. Work with the components of
$|G|>q$ in $\Re s>0$, including the poles.
For any point $s_0$ of such a component with
$1/2+\sigma\le\Re s_0\le2$ put $y=\Im s_0$,
$J_y=\log(2+|y|)$. In the disk of radius
$\sigma/4$ about $s_0$ the local expansion above
holds with $O(J_y)$ and total variation $O(J_y)$,
since the subtraction at $2+iy$ is local.
On this disk $|\ell(s)|\asymp J_y$ and
$|\log(2+\ell(s))|\asymp\log(2+J_y)$ by the
real parts of the logarithms and bounded
arguments. Hence $|G|>q$ forces
$|B|\gg J_y\log(2+J_y)$ for the first target,
or $|B|\gg C_\sigma J_y$ for the second.

The same connected subpath argument as in
\eqref{eq:quintcapacity} bounds the diameter
of any compact subpath in this disk avoiding
the poles by $O(1/\log(2+J_y))$ or
$O(1/C_\sigma)$ respectively, once the lower
bound dominates the local error. Thus for
$|y|$ sufficiently large in the first case,
or $C_\sigma$ sufficiently large in the second,
the component stays within $\sigma/8$ of $s_0$.
This argument starts equally well at a solution
or at a pole, by omitting an arbitrarily short
initial portion of the path. On the compact
regular boundary $|G|=q<1$, so $1-G$ has
winding number zero. Its poles remain simple
and its zeros are counted with their actual
multiplicities, including any tangencies to the
moving target. No differentiation of a constant
level in place of $W$ is involved.

Pair once in each such component. A counted
pole pairs to a zero to the right of
$1/2+\sigma/2$ and left of $2$ since the pole
has real part at most one. A counted zero
similarly pairs to a pole to the right of
$1/2+\sigma/2$. In either direction the height
changes by less than one. The omitted bounded
region contains only finitely many points.
For the first inequality any pairs crossing
the height cutoff start at poles in the two
end strips of width one. For the second they
end at poles in the adjacent outer strips of
width one. The local pole bound controls both
losses, proving \eqref{eq:quintfixedtarget}.

\paragraph{Comparing at the same distance.}
Take instead $W_p(s)=e^{i\alpha}\ell(s)^p$,
$p>1$ fixed, using the principal power. Write
$Z_{\sigma,p}$ for the count of zeros of
$1-B/W_p$ in the same rectangle. For $U\ge2$
one has
\begin{equation}\label{eq:quintdistance}
 \int_0^{1/2}|Z_{\sigma,p}(U)-N_\sigma(U)|\,d\sigma
             \ll_p U(\log(2+U))^{2-p}.
\end{equation}
For $p>3$, for almost every $\sigma\in(0,1/2)$,
\begin{equation}\label{eq:quintdistanceae}
              Z_{\sigma,p}(U)-N_\sigma(U)=o(U)
                             \qquad(U\to\infty).
\end{equation}
This last estimate holds simultaneously for
all the twist pairs at fixed $p,\alpha$.

Indeed in the preceding argument use disks of
fixed radius $1/8$ about starting points with
$1/2\le\Re s_0\le2$. They stay in the domain
of the target. Now $|W_p|\asymp_p J_y^p$ on
the disk. The same capacity estimate bounds
the diameter of each compact subpath avoiding
poles by $O_p(J_y^{1-p})$. This tends to zero,
so the component cannot exit the disk at large
heights. Taking endpoints arbitrarily close
to poles gives the same diameter bound on the
whole component. Pair as before, once and
independently of $\sigma$, on all components
meeting this strip at sufficiently large heights.
Every pair with pole $\rho$ and zero $\zeta$
then satisfies
\[
            |\rho-\zeta|\ll_p
                      (\log(2+|\Im\rho|))^{1-p}.
\]
The heights are comparable up to a bounded
additive error. The same argument for the
original $W$ gives a shrinking margin
$O(1/\log(2+J_y))$. In particular none of the
paired points at large heights can cross the
right edge at two, since $\Re\rho\le1$.

Let $D_X(\sigma)$ count the pairs with pole
height in absolute value at most $X$ for which
the two real parts straddle $1/2+\sigma$,
including equality at either end. For every
$U\ge2$ we have
\[
 |Z_{\sigma,p}(U)-N_\sigma(U)|
   \le D_{U+1}(\sigma)+O_p(\log(2+U)).
\]
This accounts for unmatched bounded heights and
pairs straddling the height cutoff by the unit
interval pole count. Each pair contributes at
most $|\Re\rho-\Re\zeta|$ to the integral of
$D_X$. Thus by the same local count
\[
 \int_0^{1/2}D_X(\sigma)\,d\sigma
 \ll_p 1+\sum_{1\le j\le X+1}(\log(2+j))^{2-p}
 \ll_p X(\log(2+X))^{2-p}\qquad(X\ge2),
\]
where splitting at $\sqrt X$ proves the last
bound. This proves \eqref{eq:quintdistance}.
When $p>3$ the integrals of
$2^{-k}D_{2^k+1}$ are summable over $k\ge1$.
Hence the functions tend to zero almost
everywhere, and monotonicity of $D_X$ covers
all intermediate heights. The quadratic twists
form a countable set since number fields are
countable and quadratic extensions are obtained
by adjoining square roots. Taking the countable
union of exceptional sets proves the simultaneous
assertion.

In fact \eqref{eq:quintdistanceae} alone also
follows without the capacity estimate. For
each sufficiently large integer $|j|$ repeat
the grid construction of
\eqref{eq:quintprescribed} near height $j$, with
$r_j=A J_j^{1-p}\log(2+J_j)$ and $A$ large.
Choose a horizontal cut in $[j,j+r_j]$ and
subdivide up to the next such cut by horizontal
cuts with gaps $O(r_j)$: place the interior
cuts in intervals of length $r_j$ starting at
$j+2kr_j$, $k\ge1$, stopping before $j+1$.
Use vertical subdivisions as there in each
strip. Adjacent scales have ratio tending to
one. On the boundaries the bound is
$O(J_j^p/A)<|W_p|/2$ by taking $A$ large,
so the winding argument for $1-B/W_p$ gives
pairs at distance $O(r_j)$. The extra factor
$\log(2+J_j)$ changes the dyadic summability
condition to $\sum_{k\ge1} k^{2-p}\log(2+k)<\infty$,
still valid for $p>3$.

For each distance in the full measure set,
integrating \eqref{eq:quintdistanceae} with
$dU/U$ gives an $o(V)$ difference up to $V$
as $V\to\infty$. For bounded $V$ the difference
is bounded. Hence the lower limit in
\eqref{eq:quintoffdensity} can be verified at
the same distance for $Z_{\sigma,p}$. A sequence
of such distances tending to zero suffices
for all positive distances by monotonicity.
These discrepancy estimates give no upper
bound of order $U$ on either count separately.

\paragraph{Smooth weights and a shrinking transition.}
There is a saving from retaining the signs of
the changes in a horizontal weight. Write
$f_p=1-B/W_p$, $J_U=\log(2+U)$ and
$E_p(U)=J_U^{1-p}+J_U^{3-2p}$. For a real
$C^2$ function $b$ compactly supported in
$(1/2,2)$ put $D_b=\|b\|_\infty+\|b''\|_\infty$.
For $U\ge2$ we have
\begin{equation}\label{eq:quintsmoothdistance}
 \left|
 \sum_{|\Im\zeta|\le U} b(\Re\zeta)
   -\sum_{|\Im\rho|\le U} b(\Re\rho)
 \right|\ll_p D_b U E_p(U),
\end{equation}
where the first sum counts zeros of $f_p$ with
multiplicity and the second counts distinct
poles of $B$. Constants may depend on the fixed
comparison and phase, but are independent of
the location of the support within the strip.

To see this, for each integer $j$ we claim
\[
 \int_{j}^{j+1}\int_{1/2}^{2}
       \big|\log|f_p(x+it)|\big|\,dx\,dt
              \ll_p E_p(|j|).
\]
For large $|j|$ the enlarged boxes of the
proof of \eqref{eq:quintinterior} have
$|W_p|\ge M_j=c_p J_{|j|}^p$ with $c_p>0$.
Use side $d=A J_{|j|}/M_j$ there. At the
selected center $s_0$ we have
$|B(s_0)|\le M_j/2$ and hence
$\log|f_p(s_0)|\ge-2|B(s_0)|/M_j$.
The poles are unchanged, and the positive
logarithm is bounded by $|B|/M_j$ throughout.
Thus the disk argument applies without
differentiating $W_p$. The contribute is
$O_p(J_{|j|}/M_j+d^2 J_{|j|})$, as claimed.
The finitely many remaining boxes have integrable
logarithms since $f_p$ tends to one on the
positive real axis and is meromorphic.

Multiply $b(x)$ by a smooth cutoff of $t$ equal
to one on $[-U,U]$, vanishing outside
$[-U-1,U+1]$, with uniformly bounded first two
derivatives. The Laplacian of this product is
bounded by a constant times $D_b$. Integration
by parts as for \eqref{eq:quintlevels} bounds
the smoothed difference by
$O_p(D_b U E_p(U))$, since the box bounds sum
to this order by splitting at $\sqrt U$.
Each end strip contains $O_p(J_U)$ relevant
zeros by the pairing above, as their poles
are within one unit at large heights. The
same bound for poles follows directly. Thus
sharpening the height cutoff contributes only
$O_p(\|b\|_\infty J_U)$, absorbed in
\eqref{eq:quintsmoothdistance}.

The estimate is $O_b(U)$ at $p=3/2$ and
$o_b(U)$ for $p>3/2$. More explicitly let
$0<r<\sigma\le1/2$ and take a smooth horizontal
weight in $[0,1]$ rising from zero to one on
$[1/2+\sigma-r,1/2+\sigma]$, equal to one up
to $3/2$, then falling to zero before $2$.
Rescaling a fixed transition gives $D_b\ll r^{-2}$.
Since $B$ is bounded for $3/2\le\Re s\le2$
by absolute convergence and $|W_p|$ grows
there, only boundedly many zeros in that region
are lost. Thus
\[
 N_\sigma(U)\le Z_{\sigma-r,p}(U)+O_p(r^{-2}U E_p(U)),
 \quad
 Z_{\sigma,p}(U)\le N_{\sigma-r}(U)+O_p(r^{-2}U E_p(U)).
\]
For a fixed terminal height $V=4H$ use the same
$r$ up to $V$. Integration with $dU/U$ contributes
$O_p(r^{-2}V E_p(V))$, including the bounded
initial range. For fixed $\sigma$ and $p\ge3/2$
one may take $r=L^{-1/4}$ eventually, giving
$o(R)$ since $V=1024R/L$. At $p>3/2$ one may
also take $r=E_p(V)^{1/4}$ as $V\to\infty$
to obtain $o(V)$. These bounds control signed
differences of smooth counts and do not imply
a bound on either unsmoothed count by itself.

\paragraph{The linear correction and opposite phases.}
Write $S_\alpha(U;b)$ for the first sum minus
the second in \eqref{eq:quintsmoothdistance},
without absolute values. For fixed $p>1$,
\begin{equation}\label{eq:quintlinear}
 S_\alpha(U;b)=
 \Re\sum_{|\Im\rho|\le U}
     \frac{r_\rho}{W_p(\rho)}b'(\Re\rho)
               +O_p(D_b U J_U^{3-2p}),
\end{equation}
where only poles in the horizontal support
matter. Hence averaging $S_\alpha$ and
$S_{\alpha+\pi}$ removes the entire displayed
sum. This improves the order in
\eqref{eq:quintsmoothdistance} when $p>2$.
The residues are real, so even the single
phase $\alpha=\pi/2$ reduces the correction to
$O_p(D_b U J_U^{-p})$: at large height $y$,
$\ell(\rho)$ has bounded imaginary part and
real part comparable to $J_y$, giving
$|\Im(\ell(\rho)^{-p})|\ll_p J_y^{-p-1}$
by integration along a vertical segment.
Use the unit interval bound on the absolute
residues and $\|b'\|_\infty\ll D_b$, the
latter by integrating $b''$ from outside the
support.

For the proof put $G=B/W_p$. On the unit box
of height $j$ used above we have
\[
 \int\big|\log|1-G|+\Re G\big|\,dA
                    \ll_p J_{|j|}^{3-2p}.
\]
To verify this let $J=J_{|j|}$ and take $|j|$
large. Use the same squares of side
$d=A J/M_j$ as before, increasing $A$ by
a fixed factor if necessary. Mark every square
meeting a disk of radius $d$ about one of the
$O(J)$ poles with $|\Im\rho-j|\le3$. There
are $O(J)$ marked squares, since each disk
meets boundedly many. On each the integral
of $|G|$ is $O(Jd/M_j)=O(d^2)$ by the inverse
distance estimate. The last square bound in
the proof of \eqref{eq:quintinterior} similarly
bounds the integral of $|\log|1-G||$ there
by $O(d^2(1+m_Q))$. Bounded overlap gives
$\sum m_Q=O(J)$, so these squares contribute
$O(Jd^2)$ in total. Off them the local expansion
gives $|G|\ll (J+J/d)/M_j\le1/2$ for large
$A$ and then large $|j|$. The integrand is
$O(|G|^2)$ by the logarithmic series. Applying
Cauchy--Schwarz with weights $|r_\rho|$ to the
local fractions gives a total at most
\[
 \ll M_j^{-2}\left(J^2+
      J\sum_{|\Im\rho-j|\le3}|r_\rho|
                       \int_d^6\frac{dr}{r}\right)
 \ll_p J^{2-2p}\log(2+J)\ll_p J^{3-2p}.
\]
Here the radial integral bounds the area
integral of each inverse squared distance
up to an absolute constant. Bounded boxes
again present only integrable singularities.

For any real compactly supported $C^2$ test
$\varphi$ in the right half-plane,
\[
 -\frac1{2\pi}\int\Re G\,\Delta\varphi\,dA
   =\Re\sum_\rho \frac{r_\rho}{W_p(\rho)}
                     (\varphi_x-i\varphi_y)(\rho).
\]
Indeed the real part of $c/(s-\rho)$ is the
directional derivative of $\log|s-\rho|$ in
the direction $(\Re c,\Im c)$. Integrating
by parts and using
$\Delta\log|s-\rho|=2\pi\delta_\rho$ gives
the indicated sign, first for smooth tests
and then by smooth approximation in $C^2$.
After subtracting these principal parts near
the support the remaining real part is harmonic.
In particular a single term $c/(s-\rho)$
predicts displacement $+c$, as it must since
$1-c/(s-\rho)$ vanishes at $\rho+c$.
Apply the identity with the product cutoff
used in \eqref{eq:quintsmoothdistance} and
use the box estimate for the remainder in the
logarithmic integral. The end strips contribute
$O_p(D_b J_U)$ on sharpening both the counts
and the correction, absorbed by the error
in \eqref{eq:quintlinear}. The two phases
have exactly opposite principal parts. This
cancellation concerns the discrepancy and
does not bound the common pole count.

\paragraph{Averaging the phase at the logarithmic scale.}
Allow $p\ge1$, write $G=B/\ell^p$, and let
$\mathbb E$ denote normalized integration over
$0\le\alpha<2\pi$. With $S_\alpha$ as above set
\[
 S^{(m)}_\alpha=\frac1m\sum_{k=0}^{m-1}
                  S_{\alpha+2\pi k/m}(U;b),
 \qquad A_U=J_U^{1-p}.
\]
Then
\begin{equation}\label{eq:quintphaseaverage}
 \begin{aligned}
 |\mathbb E S_\alpha(U;b)|+
      \mathbb E|S^{(3)}_\alpha|
    &\ll_p D_b U A_U^2,\\
 \mathbb E|S^{(2)}_\alpha|
    &\ll_p D_b U A_U^2\log(2/A_U).
 \end{aligned}
\end{equation}
In particular the first estimate is $O(D_b U)$
at $p=1$. The triple uses a common random
rotation, with no assertion at every prescribed
rotation.

For a smooth compactly supported real test
$\varphi$ in $\Re s>0$ use the zero sum minus
the distinct pole sum with weight $\varphi$.
As in \eqref{eq:quintlevels}, its average over
the $m$ rotations is
\[
 \frac1{2\pi}\int
   \frac1m\log|1-e^{-im\alpha}G(s)^m|
                      \,\Delta\varphi(s)\,dA(s),
\]
by factoring $1-X^m$. The mean of the logarithm
divided by $m$ over $\alpha$ is $\log^+|G|$.
Indeed the power series gives zero for modulus
below one, and above one factor out $G^m$.
At modulus one take radial limits, using
$|1-r e^{it}|^2=(1-r)^2+4r\sin^2(t/2)$
for $1/2\le r\le1$ to dominate the negative
part by an integrable logarithm.
The same calculation gives, for $v=|G|$ and
$m=1,2,3$,
\[
 \mathbb E\left|m^{-1}\log|1-e^{-im\alpha}G^m|\right|
 \ll \begin{cases}v^m,&v<1/2,\\
                   1+\log^+v,&v\ge1/2.
     \end{cases}
\]
For the second range use the positive part
bound $m^{-1}\log(1+v^m)$ and the nonnegative
mean. These bounds justify the interchange of
integrals since the logarithms of pole distances
are locally integrable. Smooth weighted counts
are measurable by this integral formula. Sharp
height cutoffs follow by bounded pointwise smooth
approximation on a common compact set, since
each phase has only finitely many relevant zeros.
No factor is identically zero by decay at
positive real infinity.

On a unit box of height $j$ as in
\eqref{eq:quintsmoothdistance}, for any
measurable subset $E$ of area $a$ one has
\[
         \int_E |G|\,dA\ll_p A_{|j|}\sqrt a .
\]
In fact each inverse distance integrates to
$O(\sqrt a)$ by splitting at radius $\sqrt a$.
Apply the local expansion and absolute residue
bound, using $|\ell|\gg J_{|j|}$ on the box.
Thus the area where $v>t$ is
$O_p(\min(1,A_{|j|}^2/t^2))$. Integrating
this bound with $dt/t$ above one controls
$\int\log^+v$ by $O_p(A_{|j|}^2)$, and the
same bound holds for the area where $v\ge1/2$.
Below $1/2$ integrate the area bound against
$mt^{m-1}\,dt$ from zero to $1/2$. For $m=3$
this gives $O_p(A_{|j|}^2)$, and for $m=2$
it introduces an additional factor of $\log(2/A_{|j|})$ when
$A_{|j|}\le1$. The finitely many boxes with
$A_{|j|}>1$ are handled by a constant depending
on $p$.

Apply these estimates to the product cutoff
used for \eqref{eq:quintsmoothdistance} and
sum over the boxes, again splitting at
$\sqrt U$. To justify sharpening the cutoff
even at $p=1$, use a nonnegative smooth test
equal to one on each relevant end strip,
supported within one further unit in height
and $1/4<\Re s<5/2$, with uniformly bounded
second derivatives. The same local estimates
hold on this enlarged fixed width by the
subtraction at $2+iy$. The mean zero count
there with this test is the weighted pole
count plus $O_p(1)$ by the formula with
$\log^+|G|$, hence is $O_p(J_U)$. By positivity
this controls the mean absolute change on
sharpening, also after finitely many rotations.
It is absorbed by the right sides of
\eqref{eq:quintphaseaverage}. This proves the
bounds without a component size hypothesis
at $p=1$.

\paragraph{A fixed rotation for all heights.}
Fix $p\ge1$. For almost every $\alpha$, for all
$U\ge2$ and all the horizontal tests $b$ above,
\begin{equation}\label{eq:quintrotation}
 \begin{aligned}
 |S_\alpha(U;b)|&\ll_{p,\alpha}D_b U
       \big(A_U+A_U^2\log(2+J_U)\big),\\
 |S^{(3)}_\alpha|&\ll_{p,\alpha}D_b U
                           A_U^2\log(2+J_U).
 \end{aligned}
\end{equation}
In particular for $p>1$ the first bound is
$O_{p,\alpha}(D_b U A_U)$. The exceptional
set may be taken common to all twist pairs,
with constants allowed to depend on the pair.

We use a uniform majorant which also treats
the endpoint $p=1$. For $m=1,3$ write
$P_m=m^{-1}\log|1-e^{-im\alpha}G^m|$ and put
\[
 Q_m(X)=J_X+\int_{1/4\le\Re s\le5/2,\ |\Im s|\le X+3}
                                        |P_m|\,dA .
\]
This is nondecreasing in $X\ge1$. For all
$1\le U\le X$, the smoothed count formula
and the nonnegative end tests above give
$|S^{(m)}_\alpha|\ll D_b Q_m(X)$, with
$S^{(1)}_\alpha=S_\alpha(U;b)$. Indeed the
averaged number of zeros at the two ends is
at most the corresponding smooth pole count
$O(J_X)$ plus a constant times the integral
in $Q_m$, without any phase integration.
This proves the majorization simultaneously
for all $b$.

In the domain of integration the set
$E=\{1/2\le|G|\le2\}$ has area
$O_p(X A_X^2)$ by the unit box bound.
On its complement the integral contributes
$O_p(X A_X)$ for $m=1$ and $O_p(X A_X^2)$ for
$m=3$, uniformly in $\alpha$, by the small
modulus series and the large modulus logarithm.
On $E$ the positive part is bounded, and for
each point the probability of
$|1-e^{-im\alpha}G^m|<r$ is $O(r)$ for
$0<r<1$, by the chord estimate on the unit
circle after rotating and using $|G|^m\ge1/8$.

Thus $\mathbb E\exp(|P_m|/2)\ll1$ there.
Averaging with normalized area on $E$ and
using convexity as for \eqref{eq:quintlevels}
shows that, except on a set of probability
$O(e^{-u/2})$, its integral of $|P_m|$ is at
most $u$ times its area. The zero area case
is immediate. Take $X=2^k$ and $u=6\log(k+2)$.
The sum of exceptional probabilities converges,
so almost every phase violates only finitely
many of these bounds. Taking $U\le X<2U$ proves
\eqref{eq:quintrotation}, absorbing finitely
many initial integrals by local integrability.
Countability handles all twist pairs.

At $p=1$ there is also a subsequence statement
without the iterated logarithm. Fix in advance
any sequence of selected intervals with
$L\to\infty$ and $V=1024R/L$. Choose a subsequence
with $L_k\ge k^4$. Along it, for almost every
fixed phase and for $m=1,3$,
\begin{equation}\label{eq:quintrotationsub}
 \frac1{R_k}\int_1^{V_k}|S^{(m)}_\alpha(U;b_k)|
                 \frac{dU}{U}=o(1)
\end{equation}
simultaneously for all tests with $D_{b_k}\le k$.
Indeed $\mathbb E Q_m(U)\ll U$ by the preceding
integrals. The expectations of the majorants
$Ck R_k^{-1}\int_1^{V_k}Q_m(U)\,dU/U$ sum to
$O(\sum_k k/L_k)<\infty$, hence the majorants
tend to zero almost surely. This permits, for
example, transitions of width $k^{-1/3}$ for
large $k$. The subsequence can be extracted
from a sequence already realizing a desired
lower limit provided that sequence was chosen
independently of the phase. The assertion does
not permit first selecting favorable intervals
in response to the sampled phase.

\paragraph{Allowing the intervals to depend on the phase.}
For the single target
\[
 W_*(s)=e^{i\alpha}\ell(s)\sqrt{\log(2+\ell(s))}
\]
with the principal square root, write $S_{*,\alpha}$
for the same weighted discrepancy using zeros
of $1-B/W_*$. For almost every fixed phase,
simultaneously for every twist pair, $U\ge2$
and $b$ as in \eqref{eq:quintsmoothdistance},
\begin{equation}\label{eq:quintadaptive}
           |S_{*,\alpha}(U;b)|\ll_\alpha D_b U .
\end{equation}
Constants may depend on the pair. In particular
for this phase one may choose arbitrary intervals
afterwards, even in dependence on the phase.
Indeed for $V=1024R/L$,
\[
 \frac1R\int_1^V |S_{*,\alpha}(U;b)|\frac{dU}{U}
                  \ll_\alpha D_b/L .
\]
This tends to zero for $D_b=o(L)$, including
the transitions of width $L^{-1/4}$. No
subsequence is needed.

To verify the estimate put $K_X=\log(2+J_X)$.
The square root is holomorphic and nonzero
since its argument has positive real part.
On the enlarged box at height $j$ its modulus
is comparable to $\sqrt{K_{|j|}}$. Thus the
weak area estimate in the proof of
\eqref{eq:quintphaseaverage} holds for
$G=e^{i\alpha}B/W_*$ with $A_{|j|}$ replaced
by $K_{|j|}^{-1/2}$. In the majorant $Q_1(X)$
the intermediate region now has area
$O(X/K_X)$, while its complement contributes
$O(X/\sqrt{K_X})$, by splitting at $\sqrt X$.
For $X=2^k$ the same exponential estimate
bounds the intermediate integral almost surely
by $O_\alpha(X\log(k+2)/K_X)=O_\alpha(X)$
for every $k$, since $K_{2^k}\asymp\log(k+2)$.
The majorant gives \eqref{eq:quintadaptive},
including a bounded initial range by local
integrability. The exceptional set was chosen
only using these dyadic heights and the countable
list of twists.

\paragraph{What the comparison alone permits.}
The local estimates used in this last argument
allow both counts to have order $U\log U$.
A meromorphic example isolates the
issue. For $n\ge2$ put $m_n=\lceil\log n\rceil$,
$t_{nk}=n+k/(2m_n)$ for $0\le k<m_n$, and
$h_n=1/(4m_n)$. Form the sum of
\[
 \frac1{s-a-i\epsilon t_{nk}}
       -\frac1{s-a-i\epsilon(t_{nk}+h_n)}
\]
over these indices, $a\in\{1/4,3/4\}$ and
$\epsilon\in\{-1,1\}$. On compact subsets off
the indicated poles it converges locally
uniformly, since the large $n$ terms in a block
contribute $O(m_n h_n/n^2)$. All poles are distinct
with residues $\pm1$ and the orders agree at
reflected points. There are $O(\log(2+|y|))$
poles per unit height interval. At $2+iy$ the
sum is bounded uniformly: each block for fixed
$a,\epsilon$ contributes $O((1+|y-\epsilon n|^2)^{-1})$
by subtraction. The same estimate holds on the
enlarged box for $|y-\epsilon n|>3$, and the
remaining blocks have total absolute residue
$O(\log(2+|y|))$. The sum also tends to zero
on the positive real axis, by summing
$O((s^2+n^2)^{-1})$ for real $s\ge2$.

Consequently the entire proof of
\eqref{eq:quintadaptive} applies to this sum
in place of $B$. Take $0\le b\le1$ with
$b(3/4)=1$ supported in $(2/3,5/6)$. Its pole
sum is of order $U\log U$ by summing $m_n$,
so for almost every phase its weighted zero
sum is also of that order. For $\sigma=1/6$
the integrated pole count up to $V$ is
$\gg V\log V$ for large $V$. For instance with
$L=\sqrt{\log R}$ and $T=R-L$ this divided
by $R$ tends to infinity. Thus the comparison
error can be negligible on the scale $R$ even
when \eqref{eq:quintoffdensity} fails. No Euler
product or automorphic realization is asserted
for this example. An argument controlling the
common size must use more than these local
meromorphic estimates.

\paragraph{The first gap imposed by the Euler product.}
The preceding model fails an exact condition
on the signed orders. For the actual comparison
write $B(s)=\sum_{n\ge2}a_n n^{-s}$ on the
right. For every $f\in C_c^\infty((0,\infty))$,
\begin{equation}\label{eq:quinteulergap}
 \mathcal T(f):=\sum_\rho r_\rho
        \int f(x)e^{(\rho-1/2)x}\,dx
    =\sum_{n\ge2}\frac{a_n}{\sqrt n}f(\log n).
\end{equation}
Indeed insert the integral on the left as a
function of $s$ in place of $\rho$ in the
contour argument for \eqref{eq:quintfixedspectrum}
before restricting any poles to the line.
Integration by parts gives rapid decay uniformly
for $-1\le\Re s\le2$, so the residue series
converges absolutely by the unit interval bound.
On the right vertical line Fourier inversion
at $\log n$ gives the stated factor $n^{-1/2}$.
Reflection on the left gives evaluations at
$-\log n$, and the completion constants give
evaluations at zero, all vanishing. In particular
$\mathcal T(f)=0$ for support in $(0,\log 2)$,
and more generally away from positive logarithms
of rational prime powers.

Fix a smooth $\phi$ supported in $(1,2)$ with
integral one, and take
$f_\delta(x)=\delta^{-1}\phi(x/\delta)$.
For the model let $\mathcal T_0$ be the same
signed sum over its poles. We claim
\begin{equation}\label{eq:quintgapmodel}
              \mathcal T_0(f_\delta)=1+O_\phi(\delta)
                   \qquad(\delta\downarrow0).
\end{equation}
Put $E=\bigcup_{n,k}[t_{nk},t_{nk}+h_n]$.
Its indicator has mean $1/4$ on every unit
interval $[n,n+1]$ with integer $n\ge2$, so
$\int_0^Y(1_E(t)-1/4)\,dt=O(1)$ uniformly.
Summing over the two real parts and two signs
of the ordinate gives the factor
$4\cosh(x/4)\cos(t x)$ at ordinate magnitude
$t$ before differencing. The difference of
the cosines at the two endpoints is the
integral of $x\sin(tx)$ between them. Thus
\[
 \mathcal T_0(f_\delta)=
   4\int_0^\infty 1_E(t)\delta K_\delta(\delta t)\,dt,
 \qquad
 K_\delta(v)=\int u\phi(u)\cosh(\delta u/4)
                                      \sin(vu)\,du .
\]
One may first sum finitely many intervals and
then pass to the limit: $K_\delta$ and its
first derivative are rapidly decreasing with
uniform bounds for $0<\delta\le1$ by integration
by parts. Replacing $1_E$ by $1/4$ introduces an error of
$O(\delta\|K_\delta'\|_1)$ by the bounded
primitive. Finally
\[
 \int_0^\infty K_\delta(v)\,dv
       =\int\phi(u)\cosh(\delta u/4)\,du
       =1+O_\phi(\delta^2),
\]
by integrating first up to a finite endpoint
and letting the resulting cosine integral tend
to zero. This proves \eqref{eq:quintgapmodel},
whereas the actual transform vanishes whenever
$2\delta<\log 2$.

More generally the same calculation excludes
any such paired configuration with bounded
overlap and $\int_0^Y 1_E(t)\,dt=cY+o(Y)$
for $c>0$, counting overlaps with multiplicity
and retaining the same four symmetries and
orientation. Here we assume the same local
order bound to define the transform. Indeed
the primitive of the centered multiplicity
is bounded by $C_\epsilon+\epsilon Y$ for each
$\epsilon>0$, so the replacement introduces an error of
$O_\phi(C_\epsilon\delta+\epsilon)$ and the limit
is $4c$. This measures net oriented displacement.
Reversing some pairs can cancel that displacement,
and the argument gives no upper bound on the
number of pairs from the vanishing limit alone.

\paragraph{A positive test inside the gap.}
In fact no positive mean displacement is needed
for a consistently oriented pairing. Fold the
signed orders $r_\rho$ onto the coordinates
$(\beta,t)=(|\Re\rho-1/2|,|\Im\rho|)$, adding
orders at coincident coordinates. Suppose this
measure, up to an overall sign, is a sum of
\[
         c_j(\delta_{(\beta_j,a_j)}
                      -\delta_{(\beta_j,b_j)}),
 \qquad c_j>0,\quad 0\le a_j<b_j,\quad
                 0\le\beta_j\le1/2 .
\]
Assume the total endpoint mass before subtraction
on $t\in[n,n+1]$ is $O(\log(2+n))$ and
\begin{equation}\label{eq:quintoverlap}
 \int_0^Y m(t)\,dt=o(Y^2),\qquad
 m(t)=\sum_j c_j 1_{[a_j,b_j]}(t).
\end{equation}
Bounded overlap suffices. Then the sum must
be empty. The horizontal distances may vary
freely between pairs.

First put $C=\widehat B-B$, real because the
multipliers are real and the gamma factors
cancel. For real even $f$ supported smoothly
in $(-\log 2,\log 2)$ the same contour gives
\[
 \sum_\rho r_\rho\int_\R f(x)
     \cosh(\beta x)\cos(tx)\,dx=2C f(0).
\]
Indeed take real parts in the contour formula.
The constant contributes $C f(0)$ on the right
and $-C f(0)$ on the left before subtraction
by reflection. Both finite series contribute
zero. To see that $C=0$, replace $f(x)$ by
$f(x/\delta)$ with $f(0)=1$ and $0<\delta<1$.
For each pair take the difference of cosines
by integrating $x\sin(tx)$ between its endpoints.
The resulting kernel is bounded by
$O_f(\delta^2(1+\delta t)^{-4})$, by scaling
and integration by parts uniformly in $\beta$.
Its integral against $m(t)$ is $o(1)$: bound
the primitive in \eqref{eq:quintoverlap} by
$C_\epsilon+\epsilon Y^2$ and integrate by parts
against the decreasing majorant to obtain
$O_f(C_\epsilon\delta^2+\epsilon)$. The endpoint
bound justifies grouping the rapidly decreasing
transforms. This proves the claimed vanishing.

Now take a nonzero real smooth function $h$
compactly supported in
$(-\tfrac12\log 2,\tfrac12\log 2)$ and set
$g(x)=\int h(y)h(y-x)\,dy$. The test
\[
                   f(x)=-\frac{g'(x)}{x\cosh x}
\]
is smooth and even, including at zero by
oddness of $g'$, and has the required support.
For every $0\le\beta\le1/2$ we claim
\begin{equation}\label{eq:quintpositivegap}
 \int_\R -g'(x)\frac{\cosh(\beta x)}{\cosh x}
                      \sin(tx)\,dx>0\qquad(t>0).
\end{equation}
For the Fourier convention of
\eqref{eq:quintfixedspectrum} the transform of
$\cosh(\beta x)/\cosh x$ is
\[
 k_\beta(v)=\pi\,
 \frac{\cos(\pi\beta/2)\cosh(\pi v/2)}
      {\sinh^2(\pi v/2)+\cos^2(\pi\beta/2)}.
\]
Indeed integrate $e^{-izx}/\cosh x$ around the
rectangle with vertices $-R,R,R+i\pi,-R+i\pi$.
For $|\Im z|<1$ the vertical edges vanish in
the limit, and the residue at $i\pi/2$ gives
$(1+e^{\pi z})\widehat{(1/\cosh)}(z)
=2\pi e^{\pi z/2}$. Average at $z=v\pm i\beta$
to obtain the formula. It is even and strictly
decreasing for $v>0$, since $u/(u^2-c^2)$
decreases for $u\ge1$ and $0\le c<1$, with
$u=\cosh(\pi v/2)$ and $c=\sin(\pi\beta/2)$.
As $\widehat g=|\widehat h|^2$, Fourier inversion
and oddness give the left side of
\eqref{eq:quintpositivegap} as
\[
 \frac1{2\pi}\int_0^\infty
      v|\widehat h(v)|^2
         \big(k_\beta(t-v)-k_\beta(t+v)\big)\,dv .
\]
The bracket is strictly positive for $t,v>0$
and the squared transform is nonzero on some
positive interval. This proves the claim.
Integrating over each nondegenerate pair now
gives the same strict sign, contradicting
$C=0$ unless there are no pairs. The argument
does not give the required orientation for
the actual signed orders.

\paragraph{Removing the overlap condition by choice of twists.}
Under the quintic induction and split moment
hypotheses, fix one assignment $u$. For each
quadratic or trivial $\eta$ of $F$ take a finite
set $S_\eta$ of rational primes including two,
the primes ramified in $P/\Q$ (using a normal
closure), and those below ramification of
$A=\operatorname{Ad}\pi$, $\eta$ or the Hecke
characters used in $H_1/Y$. Use only even
rational quadratic characters locally trivial
at $S_\eta$, with pullback $\xi$ to $F$.
For such pairs the constant $C$ above is zero.

Indeed a new ramified rational prime $l$ is
odd and the character there has conductor
exponent one: it is nontrivial on units but
trivial on principal units since those are
squares. At an unramified extension the norm
on residue fields is onto by cyclicity of the
multiplicative groups, so the exponent remains
one at every place above $l$. In a Hecke factor
over $K=E,D,D_6,F$ the change in the logarithm
of the conductor norm is $[K:\Q]\log l$, since
the original character is unramified there and
the residue degrees sum to $[K:\Q]$. For the
full virtual product
$H_1/Y=H_1\zeta_F^2/(\zeta_D\zeta_{D_6})$,
with all factors twisted by the appropriate
norm pullbacks, this gives
\[
             (12+2-5-6)[F:\Q]\log l
                         =3[F:\Q]\log l .
\]
For $A\otimes\eta$ the local component is
irreducible admissible of degree three and
conductor exponent zero there. Hence twisting
by the conductor-one character gives exponent
three by \cite[(2), p.~1, and (5), p.~3]{Corbett},
since the twisting exponent strictly exceeds
the original one. This gives the same change
in log norm. At $S_\eta$ the local components
are unchanged and elsewhere outside the new
ramification all components remain unramified.
The discriminants are fixed within each twist
pair and infinity is unchanged. Thus the
conductor increments cancel in
$B=B_\eta-B_{\eta\xi}$, independently of the
initial conductor ratio.

For each folded horizontal coordinate $\beta$
write
\[
 M_\beta(T)=\sum_{|\Re\rho-1/2|=\beta,\ |\Im\rho|\le T}
                                                        r_\rho .
\]
A sufficient condition for the match is that
for each of the restricted twist pairs there
exist a sign $e\in\{1,-1\}$, common to all
$\beta,T$ for that pair, such that
\begin{equation}\label{eq:quintcumulative}
                   eM_\beta(T)\ge0\qquad(T\ge0).
\end{equation}
In fact apply the even test of
\eqref{eq:quintpositivegap} and put
$F_\beta(t)=\int f(x)\cosh(\beta x)\cos(tx)\,dx$.
Then $-F_\beta'(t)>0$ for $t>0$ and all these
functions and their derivatives decay rapidly
uniformly in $\beta$. The gap formula gives
\[
 0=\sum_\beta\int_0^\infty
              eM_\beta(t)(-F_\beta'(t))\,dt .
\]
Indeed insert $F_\beta(t)=\int_t^\infty
(-F_\beta'(v))\,dv$ at every atom, including
any at zero. Absolute interchange follows from
$\sum_\beta|M_\beta(t)|\ll(1+t)\log(2+t)$
even with absolute residues inside the sums.
A nonzero cumulative value persists on a
right interval by local finiteness. Hence
every folded order vanishes.

To recover the coefficients without assuming
anything about the original bad factors, take
real parts in \eqref{eq:quinteulergap} for
real tests. Reflection gives identical residues
at $\rho$ and $1-\bar\rho$, so averaging these
two evaluations replaces the real exponential
kernel by $\cosh(\beta x)\cos(tx)$. The folded
vanishing therefore gives $\Re a_p=0$ by a
test isolating $\log p$. Given a sufficiently
large good odd $p$, first choose $\eta$ with
arbitrary unramified signs above $p$ as before,
taking $S_\eta$ to omit $p$. Choose a positive
integer nonsquare modulo $p$ and congruent to
one modulo eight and modulo every odd prime
in $S_\eta$ by the Chinese remainder theorem.
It is a local square at the prescribed primes
by square lifting, and defines a real quadratic
field whose character has value $-1$ at $p$.
Here square lifting at two follows by starting
with an odd root modulo eight and adding
$2^{k-1}$ if needed, which changes its square by $2^k$
modulo $2^{k+1}$ for $k\ge3$.
Thus this character is allowed. The coefficient
$a_p$ is real and equals
\[
 2\log p\sum_{v\mid p,\ f_v=1}
      \eta(v)\big(u(g_v)-(|b_v|^2-1)\big).
\]
Independent signs give equality at every
such place, hence \eqref{eq:adjquint}. This
removes the overlap hypothesis without proving
the cumulative sign condition.

\paragraph{One signed average over all horizontal distances.}
For a restricted twist pair as above define
\[
 D(v)=\frac1{2\pi}\sum_\beta\int_0^\infty M_\beta(t)
             \big(k_\beta(t-v)-k_\beta(t+v)\big)\,dt .
\]
Here $k_\beta$ is the transform in the proof of
\eqref{eq:quintpositivegap}. This continuous odd
function is well defined: the kernels decay
exponentially uniformly for $0\le\beta\le1/2$,
and the absolute cumulative bound above gives
local domination and at most polynomial growth.
The bracket is positive for $t,v>0$. Thus
\eqref{eq:quintcumulative} implies $eD(v)\ge0$
for $v>0$. In fact the exact expansion is
\begin{equation}\label{eq:quintoddsum}
 D(v)=\sum_{n\ge2}d_n\sin(v\log n),\qquad
 d_n=\frac{2\Re a_n}{\pi\sqrt n\,(\log n)\cosh(\log n)} .
\end{equation}
The series converges absolutely and uniformly
by absolute convergence of the finite logarithmic
derivatives at $3/2$.

To prove the formula take any odd real
$\psi\in C_c^\infty(\R)$ and use the even test
$f(x)=\psi(x)/(x\cosh x)$, filled in smoothly
at zero. Write $S\psi(v)=\int_\R\psi(x)\sin(vx)\,dx$.
For this $f$, Fourier inversion gives
\[
 -F_\beta'(t)=\frac1{2\pi}\int_0^\infty S\psi(v)
       \big(k_\beta(t-v)-k_\beta(t+v)\big)\,dv .
\]
Indeed insert the sine inversion formula for
$\psi$ and multiply the two sines. Summing
against $M_\beta$ as above gives
\[
 \int_0^\infty D(v)S\psi(v)\,dv
   =2\sum_{n\ge2}\frac{\Re a_n}{\sqrt n}
                         \frac{\psi(\log n)}
                              {(\log n)\cosh(\log n)} .
\]
The interchange is absolute by rapid decay of
$S\psi$ and the uniform kernel bounds. On the
right we used the full even contour formula:
the two vertical lines give the coefficients
and their conjugates at opposite arguments,
and the constant is zero for the chosen twists.
By sine inversion the proposed series has the
same pairing since
$\int_0^\infty S\psi(v)\sin(vx)\,dv=\pi\psi(x)$.
These equalities extend to all odd Schwartz
tests by multiplying by expanding even smooth
cutoffs, which converge in the Schwartz topology
after multiplication by the test. The sine
transform maps this odd space onto itself by
inversion. Hence the two continuous odd functions
agree, proving \eqref{eq:quintoddsum}.

It now suffices for each restricted pair to
have intervals $I$ in the positive half-line
of lengths tending to infinity such that
\begin{equation}\label{eq:quintoddmean}
 \min_{e=\pm1}\frac1{|I|}\int_I\max(0,-eD(v))\,dv
                                                    \longrightarrow0 .
\end{equation}
The signs may vary with the intervals. Indeed
write $\langle\cdot\rangle_I$ for the interval
mean and $M=\sum_n|d_n|$. For each fixed $k\ge2$
we have
\[
 |\langle D\rangle_I|\ll M/|I|,\qquad
 \langle D(v)\sin(v\log k)\rangle_I
       =d_k/2+O(k M/|I|).
\]
For the first estimate every frequency is at
least $\log 2$. For the second multiply the
sines and use $|\log(n/k)|\ge1/(k+1)$ for
$n\ne k$, by integrating $1/x$ between adjacent
integers. Each nonconstant exponential of
frequency $b$ has mean of modulus at most
$2/(|b||I|)$. Absolute convergence therefore
gives both estimates uniformly in the starting
point. The minimum in \eqref{eq:quintoddmean}
equals
\[
 \tfrac12\big(\langle|D|\rangle_I-
                  |\langle D\rangle_I|\big)
        \ge |d_k|/4-O(kM/|I|),
\]
since $|\sin(v\log k)|\le1$.
Thus all real coefficients
vanish under \eqref{eq:quintoddmean}, and the
preceding choice of signs at the primes gives
the match. This calculation also shows that
the averaged sign requirement for one pair is
equivalent to the vanishing of every $\Re a_n$
for that pair. Positivity of the kernel alone
cannot supply it.

\paragraph{An analytic restriction on two-sided switches.}
Restore the quintic induction, which holds by
\cite[Theorem~1.1(2)]{CompBI}, and \eqref{eq:twoindmass}. No one-class
bound or continuation of $F_-$ is needed here.
For the proposed assignment $u$ let $\mathcal S_+$,
$\mathcal S_-$ be its absolute degree-one error
primes with $2u(g_v)-1=\sqrt5,-\sqrt5$, respectively.
Suppose the total number up to $x$ is $O(x^\theta)$
for some $1/2<\theta<1$. Fix a finite abelian
extension $K/F$ and $g\in\Gal(K/F)$, omitting the
ramified primes. Write $s_v=1,-1$ on the respective
sets and restrict all sums below to their union with
$\Frob_v(K/F)=g$. Then for every continuous compactly
supported function $h$ on $(0,\infty)$,
\begin{equation}\label{eq:quintswitchbalance}
          \sum_v s_v h(q_v/X)=o(X^\theta).
\end{equation}
Thus even the local distributions of the two signs
must balance at this scale within each abelian
Frobenius class.

Indeed
$D_g(s)=\sum_v s_v(\log q_v)q_v^{-s}$ converges
absolutely for $\Re s>\theta$ by the count.
It continues meromorphically to $\Re s>1/2$
with at most simple poles. To see this, take
the twists $C_{-,\chi}$ used for
\eqref{eq:quintabelian}. Their construction as
meromorphic quotients precedes use of the one-class
bound. For $\Re s>1$, average their logarithmic
derivatives with weights
$\overline{\chi(g)}/(\sqrt5[K:F])$. The first
power on an error prime before twisting is
$u(g_v)-u'(g_v)=s_v\sqrt5$. Orthogonality leaves
$D_g$ after removing higher powers and higher
absolute degrees, whose sums are holomorphic for
$\Re s>1/2$ by the bounded power traces. This
proves the continuation. In particular the
one-sided switches above cannot be automorphic:
in the untwisted sum at $s=\theta+\delta$ their
fixed-sign contribution has magnitude
$\gg\sum_{j\gg1}j2^{-j\delta}\gg\delta^{-2}$
as $\delta\downarrow0$, while the reserved primes
contribute $O(1)$ and a simple pole permits only
$O(\delta^{-1})$.

To prove the local statement put
$\nu=\sum_v s_v q_v^{-\theta}\delta_{\log q_v}$,
where $\delta_t$ denotes point mass. Its total
variation on every unit interval is uniformly
bounded by the count. For a Schwartz function
$\phi$ with smooth compactly supported Fourier
transform we have
\[
          \int t\phi(t-T)\,d\nu(t)=O_\phi(1)
                    \qquad(T\to\infty).
\]
In fact the Laplace transform of $t\,d\nu$ is
$D_g(\theta+z)$. In a compact interval containing
the reflected Fourier support in its interior
there are only finitely many poles $i\tau$ on the
imaginary axis. Subtract from $t\,d\nu$ on the
positive half-line the finite sum of
$r_\tau e^{i\tau t}\,dt$, where $r_\tau$ are their
residues. The transformed difference is holomorphic
near that segment. Fourier inversion with damping
$e^{-\delta t}$ as in \eqref{eq:quintwindows} now
gives a translated integral tending to zero by
integration by parts. The damping can be removed
by the unit interval bound and Schwartz decay,
and on the transform side by uniform convergence
on the support after subtraction. Each subtracted
term contributes at most $|r_\tau|\|\phi\|_1$.

The integral with $t$ replaced by $t-T$ is also
bounded, directly by total variation. Subtracting
shows that $\int\phi(t-T)\,d\nu(t)=O_\phi(1/T)$.
Cutting off the Fourier transform of a smooth
compactly supported test as in \eqref{eq:quintwindows}
therefore gives convergence to zero for that test,
since the approximation error is uniformly small
in the norm $\sup_x(1+x^2)|\cdot|$. Continuous
compactly supported tests follow by uniform smooth
approximation on a common compact support.
Apply this to $\phi(x)=e^{\theta x}h(e^x)$ and
$T=\log X$ to obtain \eqref{eq:quintswitchbalance}.
This gives no bound for the unsigned count below
the assumed scale when the two signs cancel.

\paragraph{The critical counting scale.}
Keep the two-sided setting and write $N(x)$ for
the total count in both signs before restricting
the abelian Frobenius. Suppose
\[
 B=\limsup_{x\to\infty}x^{-\theta}(\log x)N(x)<\infty .
\]
Write $A=\Gal(K/F)$, $a_v=\Frob_v(K/F)$, and put
$r_\chi(\tau)=\operatorname{Res}_{s=\theta+i\tau}
 \mathcal D C_{-,\chi}(s)$, zero at regular points.
These are integers. For the same Fourier convention
as in \eqref{eq:quintwindows} and a Schwartz test
with smooth compactly supported transform,
\begin{align}
 &\sum_{a_v=g}s_v(\log q_v)q_v^{-\theta}
                    \phi(\log q_v-T)\notag\\
 &\quad=\frac1{\sqrt5|A|}\sum_{\chi\in\widehat A}
   \overline{\chi(g)}\sum_\tau r_\chi(\tau)
       e^{i\tau T}\widehat\phi(-\tau)+o(1).
 \label{eq:quintcriticalbalance}
\end{align}
Only finitely many terms contribute for each test.
This is the pole subtraction above, retaining the
integrals of the exponentials and extending them
to the full line with a vanishing tail.

The residue bound and its endpoint are
\begin{equation}\label{eq:quintcriticalbound}
 |r_\chi(\tau)|\le\sqrt5\,\theta B,\qquad
 B\le\frac1{\sqrt5\,\theta}\ \Longrightarrow\
 r_\chi(\tau)=0\quad(\tau\ne0).
\end{equation}
To prove this let $t_v=\log q_v$ and place mass
$\delta t_v e^{-(\theta+\delta)t_v}$ at each error
prime, without signs, writing $m_\delta$ for the
resulting measure on the primes. Set
$L(t)=e^{-\theta t}\sum_{t_v\le t}t_v$ for $t\ge0$.
This is bounded and $\limsup L\le B$.
Partial summation gives, for real $b$,
\[
 \int e^{-ibt_v}\,dm_\delta
  =(\theta+\delta+ib)\delta\int_0^\infty
         L(t)e^{-(\delta+ib)t}\,dt .
\]
Thus the upper limit of the mass is at most
$\theta B$. On the other hand the integral of
$s_v\chi(a_v)e^{-i\tau t_v}$ tends to
$r_\chi(\tau)/\sqrt5$ by the first-power identity,
which proves the inequality.

If $B\le1/(\sqrt5\,\theta)$ and a residue is
nonzero it equals $\epsilon=\pm1$ and the mass
tends to $\theta B=1/\sqrt5$. Necessarily
$\delta\int_0^\infty |L(t)-B|e^{-\delta t}\,dt\to0$:
the positive part of $L-B$ has vanishing average
by the upper limit, and the signed average tends
to zero. Hence the displayed integral of
$e^{-ibt_v}$ tends to zero for every fixed $b\ne0$,
by replacing $L$ by $B$. Yet
$s_v\chi(a_v)e^{-i\tau t_v}$ tends to $\epsilon$
in mean square for $m_\delta$, by expanding the
square. Raising to $2|A|$ preserves convergence
by the unit-circle power inequality. This forces
the integral at $b=2|A|\tau$ to tend to $1/\sqrt5$,
so $\tau=0$.

In particular if $B\le1/(\sqrt5\,\theta)$ then
for every continuous compactly supported $h$ on
$(0,\infty)$,
\[
 \frac{\log X}{X^\theta}\sum_{a_v=g}s_v h(q_v/X)
 \longrightarrow
 \frac{\sum_\chi\overline{\chi(g)}r_\chi(0)}
      {\sqrt5|A|}
        \int_0^\infty h(y)y^{\theta-1}\,dy .
\]
Indeed the unsigned measure with masses
$t_v e^{-\theta t_v}$ has uniformly bounded mass
on unit intervals by the count. Hence the test
approximation in \eqref{eq:quintswitchbalance}
applies to \eqref{eq:quintcriticalbalance} itself.
Use $\phi(x)=e^{\theta x}h(e^x)$ and replace
$t_v$ by $\log X$ on the support at relative error
$O_h(1/\log X)$ in the weights. Under strict
inequality the limit vanishes by integrality.
At equality a nonzero real-axis residue for a twist
forces $s_v=\epsilon\overline{\chi(a_v)}$ except
on a set of $m_\delta$-mass tending to zero, since
the phases now range over a finite set. No assumption
of positivity of the signed logarithmic derivative
enters this conclusion.

\paragraph{Ordinary counts at a nonzero endpoint residue.}
Suppose $B=1/(\sqrt5\,\theta)$ and
$r_{\chi_0}(0)=\epsilon\in\{1,-1\}$ for some
$\chi_0\in\widehat A$. There is an inversion-stable
coset $g_0H$ in $A$ on which $\chi_0$ takes values
in $\{1,-1\}$. For $g\in A$ and $s\in\{1,-1\}$
one has
\begin{equation}\label{eq:quintcriticalcount}
 \frac{\log X}{X^\theta}
 \#\{v:q_v\le X,\ a_v=g,\ s_v=s\}
 \longrightarrow
 \begin{cases}
 B/|H|&g\in g_0H,\quad s=\epsilon\overline{\chi_0(g)},\\
 0&\text{otherwise}.
 \end{cases}
\end{equation}
In particular the upper limit defining $B$ is
a limit. Either one sign has negligible count
or the two have equal leading counts. Here
negligible means $o(X^\theta/\log X)$, which
need not give the one-class bound at exponent
$1/2$.

To see the passage from smooth tests to ordinary
counts, put $c_X=(\log X)/X^\theta$ and
$z_v=\epsilon s_v\chi_0(a_v)$. Take any continuous
$0\le h\le1$ compactly supported in $(0,1)$.
The signed test limit above, multiplied by
$\epsilon\chi_0(g)$ and summed over $g$, gives
\[
 c_X\sum_v z_v h(q_v/X)\longrightarrow
         \frac1{\sqrt5}\int_0^1 h(y)y^{\theta-1}\,dy
         =:b_h .
\]
The supremum of $b_h$ is $B$ by approximation
from within $(0,1)$. Since $|z_v|=1$, this first
gives $c_X N(X)\to B$. Moreover
\[
 \limsup_{X\to\infty} c_X\sum_{q_v\le X}
       \big(1-h(q_v/X)\big)\le B-b_h .
\]
Thus replacing the smooth weight by the sharp
cutoff in any signed test with coefficients of
modulus at most one contributes at most $B-b_h$ in
upper limit. In particular
$c_X\sum_{q_v\le X}(1-\Re z_v)\to0$. Since the
phases form a finite set, all but a negligible
number have $z_v=1$.

For any $\psi\in\widehat A$, the same cutoff
argument with $z_v\psi(a_v)$ gives
\[
 \lim_{X\to\infty}\frac1{N(X)}
       \sum_{q_v\le X}\psi(a_v)
       =\epsilon r_{\chi_0\psi}(0).
\]
Indeed omitting $z_v$ affects a negligible number
of terms. Fourier inversion now gives a probability
measure on $A$ with these Fourier coefficients.
They lie in $\{0,1,-1\}$ by integrality. As in
the proof of \eqref{eq:quintabelian}, those of
modulus one correspond exactly to the characters
constant on the support. They form a subgroup
$D\subset\widehat A$. Taking $g_0$ in the support
and $H=\bigcap_{\psi\in D}\ker\psi$, the measure
at $g$ is
$|A|^{-1}\sum_{\psi\in D}\psi(g_0g^{-1})$,
uniform on $g_0H$. Also $g_0^2\in H$ since all
these character values square to one. The condition
$z_v=1$ off a negligible set proves
\eqref{eq:quintcriticalcount}. On $H$ the restriction
of $\chi_0$ is either trivial or has kernel of
index two, giving the stated alternatives for signs.

The nonzero residues occur precisely on the
character coset $\chi_0D$. Thus
\[
       \ord_\theta\zeta_{PK}-\ord_\theta\zeta_K
                         \ge 3[A:H].
\]
Indeed $|D|=[A:H]$ by the mass formula, and
the twisted order calculation in
\eqref{eq:quintabelian} uses only the two
meromorphic expressions for each $C_{-,\chi}$
and the nonnegative orders of the auxiliary
products. It gives a contribution of at least
three for either sign of a unit residue and
a nonnegative contribution otherwise, without
a one-class estimate. None of these endpoint
conclusions requires a pole of the untwisted
signed sum.

\paragraph{A quantitative gap for nonreal poles.}
Let $M=\sqrt5\,\theta B$ and suppose
$r_\chi(\tau)\ne0$ with $\tau\ne0$. Write
$d=\operatorname{lcm}(2,\ord\chi)$ and
$P_0=2\pi/(d|\tau|)$. Then
\begin{equation}\label{eq:quintcriticalgap}
 M\ \ge\ \min\left\{\frac{1+\sqrt{65}}8,\,
            \frac{\theta P_0}{1-e^{-\theta P_0}}\right\}>1 .
\end{equation}
In fact below the first threshold every odd harmonic
is forced:
\[
 r_{\chi^{2j+1}}((2j+1)\tau)=r_\chi(\tau)
                       \qquad(j\in\mathbf Z).
\]
Here, unlike the maximal-residue argument above,
the total unsigned mass need not equal the modulus
of the residue.

Suppose $M<(1+\sqrt{65})/8$. Then
$\epsilon=r_\chi(\tau)=\pm1$. Put
$z_v=\epsilon s_v\chi(a_v)e^{-i\tau t_v}$ and
$\rho_\delta=\sqrt5\,m_\delta$. Its mass has upper
limit at most $M$, and $\int z_v\,d\rho_\delta\to1$.
For every odd integer $k$ the integral of $z_v^k$
tends to $b_k=\epsilon r_{\chi^k}(k\tau)$, an
integer, since $s_v^k=s_v$. On the unit circle
$|z^{k+2}-2z^k+z^{k-2}|=4(1-(\Re z)^2)$.
Cauchy--Schwarz applied to $\Re z_v$ therefore gives
\[
 |b_{k+2}-2b_k+b_{k-2}|\le4(M-1/M)<1 .
\]
Indeed for mass $m$ the integrated right side is
at most $4(m-(\int\Re z_v\,d\rho_\delta)^2/m)$,
increasing in $m$. All second differences vanish.
The bounded progression is constant and $b_1=1$.

To quantify the resulting concentration, fix
$0<h<P_0/2$. Outside the intervals
$|t_v-jP_0|\le h$, $j\ge0$, the distance
$|1-z_v^2|$ is bounded below by a positive
constant depending on $h,d,\tau$. Indeed
$z_v^d=e^{-id\tau t_v}$ and $d$ is even.
The average $J^{-1}\sum_{j=0}^{J-1}z_v^{2j+1}$
is thus $O_h(1/J)$ outside the intervals and has
modulus at most one everywhere. Its integral tends
to one for each fixed $J$. Letting $J$ increase
after taking the lower limit in $\delta$ shows
that the intervals together have lower limiting
$\rho_\delta$-mass at least one.

Put $S(t)=\sum_{t_v\le t}t_v$ and
$T_j=jP_0+h$, with $S(t)=0$ for $t<0$. The mass
in the $j$th interval is at most
\[
 \sqrt5\,\delta e^{2(\theta+\delta)h}
 e^{-(\theta+\delta)T_j}\big(S(T_j)-S(T_{j-1})\big).
\]
Summing for $j\ge0$ introduces the factor
$1-e^{-(\theta+\delta)P_0}$ in front of the
corresponding weighted sum of $S(T_j)$.
Since $S(t)\le(B+o(1))e^{\theta t}$ and
$\delta\sum_{j\ge0}e^{-\delta T_j}\to1/P_0$,
we obtain
\[
 1\le\sqrt5\,B e^{2\theta h}
           (1-e^{-\theta P_0})/P_0 .
\]
Letting $h\downarrow0$ proves
\eqref{eq:quintcriticalgap}. The second threshold
approaches one as $d|\tau|$ increases, so the
bound alone gives no uniform exclusion at high
frequency.

\paragraph{Joint frequencies for signed errors.}
Suppose $M<(1+\sqrt{65})/8$. Write
$X=\widehat A\times\mathbf R$ additively, so
addition multiplies the character coordinates.
Put $r(x)=r_\chi(\tau)$ for $x=(\chi,\tau)$ and
$S=\{x:r(x)\ne0\}$. If $S$ is nonempty then
\begin{equation}\label{eq:quintsignedcoset}
 S=x_0+D,\qquad
 r(x_0+d)=r(x_0)\lambda(d)\quad(d\in D)
\end{equation}
for a subgroup $D$ of $X$ and a homomorphism
$\lambda:D\to\{1,-1\}$. In particular one may
use a single progression to describe the frequencies
of all twists, including those with zero residue
at the real point.

Indeed for $x=(\chi,\tau)$ put
$Z_x(v)=s_v\chi(a_v)e^{-i\tau t_v}$.
For $y,z\in S$ the two phases $Y=r(y)Z_y$ and
$Z=r(z)Z_z$ have integrals tending to one for
$\rho_\delta$. By $|Y-Z|^2+|Y+Z|^2=4$ and
Cauchy--Schwarz applied to $Y+Z$,
\[
 \limsup_{\delta\downarrow0}\int |Y-Z|^2\,d\rho_\delta
                 \le4(M-1/M)<1 .
\]
For any $x\in X$ the limits of the integrals of
$Z_x(Y\overline Z)^j$ are the integers
$(r(y)r(z))^j r(x+j(y-z))$. Their second differences
are bounded in modulus by the displayed upper
limit, since $|1-Y\overline Z|^2=|Y-Z|^2$.
Thus this bounded sequence is constant. Translation
by $y-z$ multiplies the entire residue function by
$r(y)r(z)$. Take $D$ generated by these differences.
The signs multiply consistently, since any relation
acts trivially on a nonzero value. This proves
\eqref{eq:quintsignedcoset}. Also $r(-x)=r(x)$
by complex conjugation of the phase integrals, so
$2x_0\in D$ and $\lambda(2x_0)=1$.

The corresponding distribution in the
logarithm of the norm is as follows. Let
$D_0=\{\chi:(\chi,0)\in D\}$ and
$H=\bigcap_{\chi\in D_0}\ker\chi$. Put
\[
 Q=\{g\in A:\chi(g)=\lambda(\chi,0)
                         \text{ for all }\chi\in D_0\}.
\]
The sum $\sum_{\chi\in D_0}\lambda(\chi,0)
\overline{\chi(g)}$ equals $|D_0|$ on $Q$ and
zero elsewhere by orthogonality. Summing over $g$
shows $|Q|=|A|/|D_0|$, and $Q$ is an inversion-stable
coset of $H$.

For each $g$ put
$\nu_g=\sum_{a_v=g}s_v t_v e^{-\theta t_v}\delta_{t_v}$.
There are measures $\mu_g$ on the full line such
that for every continuous compactly supported $\phi$,
\[
       \int\phi(t-T)\,d(\nu_g-\mu_g)(t)\longrightarrow0 .
\]
They vanish off $Q$. If the projection of $D$ to
$\mathbf R$ is zero, write $x_0=(\chi_0,0)$, as
$2x_0\in D$. For $g\in Q$ take
$\mu_g=r(x_0)\overline{\chi_0(g)}\,dt/(\sqrt5|H|)$.
Otherwise the projection is $\omega\mathbf Z$
for some $\omega>0$: it is a subgroup locally
finite by meromorphy, finiteness of $A$, and
\eqref{eq:quintsignedcoset}. Choose $(\psi,\omega)\in D$,
write $x_0=(\chi_0,\tau_0)$ and put $a=2\pi/\omega$.
For $g\in Q$ choose $b_g$ modulo $a$ by
$e^{i\omega b_g}=\lambda(\psi,\omega)\psi(g)$.
Then
\begin{equation}\label{eq:quintsignedgrid}
 \mu_g=\frac{a\,r(x_0)\overline{\chi_0(g)}}{\sqrt5|H|}
     \sum_{j\in\mathbf Z} e^{i\tau_0(b_g+ja)}
                                \delta_{b_g+ja}.
\end{equation}
The phases after multiplication by
$\overline{\chi_0(g)}$ are signs. Indeed at each
listed point $t$ one has
$\overline{\chi(g)}e^{i\tau t}=\lambda(\chi,\tau)$
for the generators of $D$, hence for $2x_0$.

To verify the limit, first use the tests in
\eqref{eq:quintcriticalbalance}. Summing over $D_0$
gives the factor just computed. In the discrete
case the remaining sum is the Fourier expansion
of the periodization of $f(t)=e^{i\tau_0 t}\phi(t-T)$:
\[
 a\sum_j f(b_g+ja)
     =\sum_k e^{-ik\omega b_g}\widehat f(-k\omega).
\]
Indeed integration over one period gives these
coefficients by unfolding the absolutely convergent
sum, and the smooth periodic function equals its
Fourier series. This gives precisely the integral
against \eqref{eq:quintsignedgrid}. In the zero
projection case only the integral of the test
remains. All these measures have uniformly bounded
variation on unit intervals, so the approximation
used after \eqref{eq:quintcriticalbound} gives
the stated limit. This describes signed mass only:
opposite errors within the same class can cancel.

\paragraph{The unsigned count at the discrete threshold.}
In the discrete case of \eqref{eq:quintsignedgrid}
let $d=|\psi(H)|$ and $p=a/d$. The shifts $b_g$
modulo $a$ form one translate of the subgroup of
step $p$, each shift occurring $|H|/d$ times.
Indeed the values of $\psi$ on $Q$ run uniformly
through a translate of $\psi(H)$. Thus for some
$b\in[0,p)$, writing $T_j=b+jp$, we have
\[
 \sum_{g\in A}|\mu_g|
      =\frac p{\sqrt5}\sum_{j\in\mathbf Z}\delta_{T_j}.
\]
Here the absolute values denote total variation
before summing over the classes. We claim
\begin{equation}\label{eq:quintgridminimum}
 B\ge B_*:=\frac{p}{\sqrt5(1-e^{-\theta p})}.
\end{equation}
At equality, for every fixed $0<h<p/2$, $g\in A$
and $s=\pm1$, one has
\begin{equation}\label{eq:quintgridordinary}
 T_j e^{-\theta T_j}
 \#\{v: |t_v-T_j|\le h,\ a_v=g,\ s_v=s\}
     =\max\{s\mu_g(\{T_j\}),0\}+o(1)
\end{equation}
as $j\to\infty$. Even the entire cell
$I_j=(T_j-p/2,T_j+p/2]$ has the same formula.
In particular there is no additional mass of
opposite signs at this scale.

To prove the lower bound for each interval, take a
continuous function $0\le f\le1$ supported in
$(-h,h)$ with $f(0)=1$. Apply the translated
limit to $e^{\theta x}f(x)$, then replace $t_v$
in the weight by $T_j$ with error $o(1)$ by the
uniform variation bound. This gives
\[
 T_j e^{-\theta T_j}\sum_{a_v=g}s_v f(t_v-T_j)
                      =\mu_g(\{T_j\})+o(1).
\]
Multiplying by $s$ and discarding the terms of
opposite sign gives the lower estimate in
\eqref{eq:quintgridordinary}. Summing gives at
least $p/\sqrt5+o(1)$ in each normalized interval.
Count the intervals centered at $T_j,T_{j-1},\ldots,
T_{j-L}$ up to $e^{T_j+h}$. For fixed $L$,
$T_j/T_{j-k}\to1$ for $0\le k\le L$, so
\[
 B e^{\theta h}\ge\frac p{\sqrt5}
                      \sum_{k=0}^L e^{-k\theta p}.
\]
First let $L\to\infty$, then $h\downarrow0$.

Now let $B=B_*$ and denote the total count in
$I_j$ by $n_j$. Count this entire cell up to
$e^{T_{j+1}+h}$ together with the disjoint intervals
at $T_{j+1}$ and $T_{j-k}$ for $1\le k\le L$.
The same argument gives
\[
 \limsup_{j\to\infty} T_j e^{-\theta T_j}n_j
 \le B_* e^{\theta(p+h)}
   -\frac p{\sqrt5}\left(e^{\theta p}
                       +\sum_{k=1}^L e^{-k\theta p}\right).
\]
The right side tends to $p/\sqrt5$ in the same
successive limits. Since the separate interval
lower bounds sum to this value and there are only
finitely many classes and signs, every lower
bound is attained up to $o(1)$, both for each
fixed interval and for the full cell. This proves
\eqref{eq:quintgridordinary}. One may also take
some radii tending to zero by a diagonal choice,
without a rate of shrinking.

For every fixed $0<u<p$ the cumulative count satisfies
\[
 (T_j+u)e^{-\theta(T_j+u)}N(e^{T_j+u})
                    \longrightarrow B_*e^{-\theta u}.
\]
Indeed choose $h<\min(u,p-u,p/2)$. The cutoff
includes the last interval at $T_j$ and excludes
the next. Contributions from partial cells outside
these intervals are negligible by the full-cell
formula. Summing the last $L+1$ intervals gives
the truncated geometric sum times $e^{-\theta u}$,
and the earlier cells contribute $O(e^{-\theta Lp})$
in upper limit by the definition of $B$. This
conclusion is conditional on equality in
\eqref{eq:quintgridminimum}. The signed distribution
alone gives no corresponding upper estimate when
that inequality is strict.

\paragraph{Compatibility over all finite abelian extensions.}
Fix one finite abelian extension $K_0/F$ in the
discrete case with $M<(1+\sqrt{65})/8$, and fix
$x_0=(\chi_0,\tau_0)$ in its nonempty residue
support. Let $K$ run through the finite abelian
extensions containing $K_0$, a cofinal family by
taking composita. Use subscripts $K$ on $A,D,\lambda$
when needed. Under inflation the residue functions
agree on the smaller domain, since the prime
coefficients agree outside finitely many places
and the discarded first powers are entire.
In particular $x_0$ still belongs to the support.
Subtracting $x_0$ from each support in
\eqref{eq:quintsignedcoset} gives for $K\subset K'$
\[
 D_K=D_{K'}\cap(\widehat A_K\times\mathbf R),
 \qquad \lambda_K=\lambda_{K'}|_{D_K}.
\]
Thus the subgroup of pure frequencies
$\{t:(1,t)\in D_K\}$ and its signs are independent
of $K$.

In the notation preceding \eqref{eq:quintgridminimum}
this subgroup is $d\omega\mathbf Z$. Indeed a
frequency $k\omega$ occurs paired with the trivial
character precisely when $\psi^k\in D_0$, or
equivalently when $\psi^k$ kills $H$. The equivalence
follows by orthogonality since $|D_0|=[A:H]$.
Hence the spacing $p=2\pi/(d\omega)$ is independent
of the extension, and so is the shift $b$ determined by
$e^{2\pi i b/p}=\lambda_K(1,2\pi/p)$. In particular
$b$ is zero or $p/2$. This argument allows the
individual class spacing $a$ to change.

Put $\mathcal A=\Gal(F^{\mathrm{ab}}/F)$ and
$D_\infty=\bigcup_K D_K$, with the compatible
sign character $\lambda$. There are $z,h\in\mathcal A$
such that for every $(\chi,t)\in D_\infty$
\[
       \chi(z)=\lambda(\chi,t)e^{itb},\qquad
       \chi(h)=e^{itp}.
\]
Indeed the conditions on $z$ at any finite level
are exactly those defining the nonempty set of
classes with an atom at $b$, by
\eqref{eq:quintsignedgrid}. Dividing a solution
at $b+p$ by one at $b$ gives the conditions on $h$.
Every finite list is covered by a single compositum,
so compactness gives the two elements. Define
\[
 \mathcal H=\bigcap_{(\chi,t)\in D_\infty}\ker\chi .
\]
At $T_j=b+jp$ the contributing classes at level
$K$ are precisely the projection of
$z h^j\mathcal H$. To verify surjectivity onto
all the predicted classes, write $L_K$ for the
projection of $D_K$ onto the character coordinate.
Then $L_{K'}\cap\widehat A_K=L_K$ by the intersection
identity above. Thus the annihilator of $L_{K'}$
maps onto the annihilator of $L_K$: the characters
trivial on its image are exactly $L_K$, and
finite character orthogonality recovers a subgroup
from its annihilator. Compactness with a fixed
coordinate at level $K$ gives the assertion for
$\mathcal H$. Each projected coset has size $|H|/d$,
since $L_K$ is generated by $D_0$ and $\psi$.

Write $m_j$ for Haar probability on this translated
coset, meaning the translate of Haar probability
on $\mathcal H$, and put
$\epsilon_j(g)=r(x_0)\overline{\chi_0(g)}e^{i\tau_0 T_j}$.
It is a sign on the coset. The signed atom at $T_j$
in every finite quotient is the projection of
$(p/\sqrt5)\epsilon_j m_j$, by its mass in
\eqref{eq:quintsignedgrid} and the uniformity of
Haar probability on finite images. If
$B=B_*$, this gives ordinary counts on the whole
group. For each prime choose a lift $g_v^*$ of
arithmetic Frobenius in its decomposition group
and map it to $\mathcal A$. For every continuous
$f$ on $\mathcal A\times\{1,-1\}$,
\begin{equation}\label{eq:quintabelianlimit}
 T_j e^{-\theta T_j}\sum_{t_v\in I_j} f(g_v^*,s_v)
   -\frac p{\sqrt5}\int f(g,\epsilon_j(g))\,dm_j(g)
          \longrightarrow0 .
\end{equation}
For a function factoring through a finite quotient
this is \eqref{eq:quintgridordinary}, since the
finitely many ramified primes eventually leave
the cell. Such functions approximate every continuous
test uniformly by compactness and the open subgroup
basis. The scaled cell counts are bounded, so the
approximation is uniform in $j$. This also proves
independence of the choices at ramified primes in
the limit. Without equality the compatibility
assertion concerns the signed measures alone.

\paragraph{Including the archimedean components.}
Under the same discrete hypothesis at $K_0$,
\eqref{eq:quintabelianlimit} extends to the compact
idèle class quotient $J_F$ in place of $\mathcal A$.
Take $g_v^*$ now to be the class of a uniformizer
idèle at $v$, chosen once for each prime. The
subgroup and the translating elements will be
chosen in $J_F$. The spacing $p$ and shift $b$
are unchanged.

First let $\chi$ be any continuous character of
$J_F$, viewed as a unitary Hecke character. For a
field $L$ over $F$ write $\chi_L$ for its composition
with the idèle norm. To continue the twisted
logarithmic derivative it suffices to use the
quotient
\[
 \frac{L_E^S(s,\lambda_E\chi_E)L_F^S(s,\chi)^2}
 {L_D^S(s,\chi_D)L_{D_6}^S(s,\chi_{D_6})
       L_F^S(s,(\operatorname{Ad}\pi)\otimes\chi)} .
\]
Here $D,D_6$ are the quintic and sextic fields
in the formula for $Y$, and the omitted places
include all ramification. This is the twist of
$C_-$ by \eqref{eq:quintdecomp}: at a prime of
residue degree $f$ over $v$ the norm twist
multiplies the parameter by $\chi(g_v^*)^f$,
so each cycle contributes the required twist.
All factors are meromorphic by
\cite[\S3.1, p.~5]{Thorner}: the Hecke characters
kill positive diagonal scalars, as do their norm
pullbacks and the central character of the twisted
adjoint. Twisting the cuspidal adjoint by a unitary
determinant character preserves cuspidality.
Removing finitely many factors preserves meromorphy.
No automorphic realization of $u$ is used.
The first-power argument for
\eqref{eq:quintswitchbalance} therefore gives the
same integral residues for each twist, in the sense
that they are integers, and the same translated
formula with $s_v\chi(g_v^*)$ as weight and
$r_\chi(\tau)/\sqrt5$ as Fourier coefficients.

The argument of \eqref{eq:quintsignedcoset} uses
only finitely many twists in each second difference,
so it applies on $\widehat{J_F}\times\mathbf R$.
Denote the resulting difference subgroup by
$D'$ and its signs by $\lambda'$. Its intersection
with the pure frequency axis is still generated
by $(1,2\pi/p)$, by restriction to the original
finite level containing $x_0$. Let $L'$ be its
projection onto $\widehat{J_F}$. The two prescriptions
\[
 \chi(z)=\lambda'(\chi,t)e^{itb},\qquad
 \chi(h)=e^{itp}\qquad ((\chi,t)\in D')
\]
are well-defined homomorphisms on $L'$ by the
pure frequency identity. They are realized by
points $z,h\in J_F$. Indeed for finitely many
characters the image of $J_F$ in the product
of their circles is compact. A prescribed tuple
outside the image would be separated by an
integral monomial trivial on the image, by the
argument for \eqref{eq:quintnormclass}. This
contradicts preservation of the corresponding
character relation. Compactness gives simultaneous
realization.

Put $H'=\bigcap_{\chi\in L'}\ker\chi$ and let
$m'_j$ be Haar probability on $zh^jH'$.
Its character integrals vanish outside $L'$.
Indeed a character outside $L'$ admits a nontrivial
value compatible with prescribing one on $L'$:
if its order modulo $L'$ is finite choose a
primitive root of that order, otherwise choose
any nonidentity value. Apply the preceding
realization argument on the enlarged subgroup.
Translation by the resulting point of $H'$ forces
the integral to vanish.

For $\chi=\chi_0\alpha$, $(\alpha,t)\in D'$,
the frequencies of this twist are exactly
$\tau_0+t+2\pi\mathbf Z/p$. Periodizing as in
\eqref{eq:quintsignedgrid} gives its signed mass
at $T_j$ as
\[
 \frac p{\sqrt5}r(x_0)\lambda'(\alpha,t)
                  e^{i(\tau_0+t)T_j}
 =\frac p{\sqrt5}\int\chi(g)\epsilon_j(g)\,dm'_j(g).
\]
For $\chi\notin\chi_0L'$ both sides vanish,
interpreting the left as zero mass. The sign
property follows from $2x_0\in D'$ as before.
Thus the signed translated formula holds for
every character. It holds also for continuous
tests in the group coordinate by uniform
approximation. Explicitly, for a neighborhood
of one take a product of character peaks as in
the proof of \eqref{eq:quintkill}, centered at one.
Large powers divided by their Haar integrals have
arbitrarily small mass outside the neighborhood,
by the same exponential comparison. Convolution
with such a normalized power is a finite character
sum and approximates a continuous function uniformly
by uniform continuity.

At $B=B_*$ the unsigned cell mass outside every
fixed smaller interval is negligible by
\eqref{eq:quintgridordinary}. Testing first with a
continuous cutoff supported inside the cell and
equal to one on such an interval therefore gives the
signed full-cell result, replacing the logarithmic
weights by the ordinary normalization as in the
interval proof with the factor $e^{\theta(t-T_j)}$.
For unsigned tests multiply the signed test by
$\epsilon_j(g)$. This is valid uniformly since
$\epsilon_j$ is a scalar of modulus one times
a fixed character, and the signs agree with
$\epsilon_j(g_v^*)$ off a negligible set by the
finite-level formula at $K_0$. Splitting a test
of both variables into its even and odd parts in
the sign proves \eqref{eq:quintabelianlimit} with
$J_F,m'_j$. This is a limit for each fixed test,
without a growing conductor or archimedean parameter.

\paragraph{When no finite-order twist detects a residue.}
In fact no initial finite abelian level is required.
Retain $M<(1+\sqrt{65})/8$ and assume just that
the full Hecke residue support is nonempty.
Choose any $x_0=(\chi_0,\tau_0)$ in it. The proof
of \eqref{eq:quintsignedcoset} and the meromorphic
quotient above still give $D',\lambda',L',H'$.
The group of $t$ with $(1,t)\in D'$ is locally
finite, since translating by $x_0$ embeds it in
the poles of a single logarithmic derivative.
It is therefore either $(2\pi/p)\mathbf Z$ for
some $p>0$, or zero.

In the first case define $b$ modulo $p$ by
$e^{2\pi i b/p}=\lambda'(1,2\pi/p)$. The construction
of $z,h,m'_j$ and the signed atom formula above
use only this identity. In the second case $D'$
is the graph of an additive map $\ell:L'\to\mathbf R$.
For each real $t$ there is a unique coset $Q_t$
of $H'$ specified by
\[
 \alpha(g)=\lambda'(\alpha,\ell(\alpha))
                 e^{i\ell(\alpha)t}
 \qquad(g\in Q_t,\ \alpha\in L').
\]
Existence follows by the finite monomial argument,
and uniqueness by the definition of $H'$. The
map $t\mapsto Q_t Q_0^{-1}$ is a continuous
homomorphism into $J_F/H'$: evaluation on $L'$
embeds this compact quotient homeomorphically
into a product of circles, and every coordinate
has that property of continuity and multiplicativity.
Let $m_t$ denote Haar probability on $Q_t$.
In the discrete case set $m_{T_j}=m'_j$. Put
\[
 d\gamma(t)=
 \begin{cases}
     p\sum_j\delta_{T_j}&\text{in the discrete case},\\
     dt&\text{in the graph case},
 \end{cases}
 \qquad
 e_t(g)=r(x_0)\overline{\chi_0(g)}e^{i\tau_0t}.
\]
On the support of $m_t$ this last value is a sign
by $2x_0\in D'$ and $\lambda'(2x_0)=1$. It can
vary within a coset.

For every continuous $f$ on $J_F$ and continuous
compactly supported $\phi$ on $\mathbf R$ we have
\begin{align}
 &\sum_v s_v t_v e^{-\theta t_v}
         \phi(t_v-T) f(g_v^*)\notag\\
 &\qquad-\frac1{\sqrt5}\int \phi(t-T)
          \int f(g)e_t(g)\,dm_t(g)\,d\gamma(t)
                      \longrightarrow0 .
 \label{eq:quintfullflow}
\end{align}
Indeed in the graph case a character
$\chi=\chi_0\alpha$ with $\alpha\in L'$ contributes
only frequency $\tau_0+\ell(\alpha)$ and residue
$r(x_0)\lambda'(\alpha,\ell(\alpha))$. This is
exactly the exponential given by the inner
integral. Characters outside $\chi_0 L'$ give
zero on both sides in the limit. The argument
first applies to tests with smooth compact Fourier
support by pole subtraction, then to the displayed
tests by the same two uniform approximations as
before. The discrete case follows by periodization.
Neither argument needs the projection of $D'$ onto
the frequency coordinate to be discrete.

The unsigned conclusions with this more
general choice of $x_0$ are as follows. Write
$w_v=s_v\overline{e_{t_v}(g_v^*)}$. Multiplying
the test by $\overline{e_t(g)}$ in
\eqref{eq:quintfullflow} is legitimate: this only
changes the fixed character and multiplies the
translated test by a fixed exponential and a scalar
of modulus one depending on $T$. Thus with $w_v$
in place of $s_v$ the limiting expression uses
$m_t$ without the sign.

In the discrete case take real parts with the
interval tests used for \eqref{eq:quintgridminimum}.
Since $\Re w_v\le1$, each normalized interval still
has lower limit at least $p/\sqrt5$. The same cell
subtraction proves $B\ge B_*$ and at equality the
normalized total in each cell tends to $p/\sqrt5$.
A cutoff equal to one near its center then gives
\[
 T_j e^{-\theta T_j}\sum_{t_v\in I_j}|1-w_v|^2
                         \longrightarrow0
\]
by $|1-w_v|^2=2(1-\Re w_v)$ and negligible mass
outside the cutoff. Hence one can remove $w_v$
from bounded tests by Cauchy--Schwarz, obtaining
the ordinary formula \eqref{eq:quintabelianlimit}
on $J_F$ by the even and odd decomposition.

In the graph case assume $M=1$. For continuous
$0\le h\le1$ supported compactly in $(0,1)$,
put $X=e^T$ and use $\phi(x)=e^{\theta x}h(e^x)$.
Replacing $t_v$ by $T$ in the resulting prime
weights introduces an error of $o(1)$ by the count. The normalized
sum with weights $w_v h(q_v/X)$ therefore tends
to $b_h$ in the proof of \eqref{eq:quintcriticalcount}.
As there, the supremum of $b_h$ is $B$, so
$c_X N(X)\to B$ and
$c_X\sum_{q_v\le X}|1-w_v|^2\to0$, with
$c_X=(\log X)X^{-\theta}$. For every continuous
$f$ on $J_F\times\{1,-1\}$ we obtain
\begin{equation}\label{eq:quintflowcount}
 c_X\sum_{q_v\le X} f(g_v^*,s_v)
 -\frac1{\sqrt5}\int_{-\infty}^0 e^{\theta x}
    \int f(g,e_{T+x}(g))\,dm_{T+x}(g)\,dx
                       \longrightarrow0 .
\end{equation}
Indeed use the rotated formula for the even part,
removing $w_v$ by Cauchy--Schwarz, and the signed
formula for the odd part. Removing the cutoff introduces an error of
at most $\|f\|_\infty(B-b_h)$ in upper limit on
each side for each part. Let $b_h$ increase to $B$.
These arguments allow an infinite-order detecting
character. If all Hecke residues vanish, the signed
limit in \eqref{eq:quintfullflow} is zero with the
integral omitted, and no unsigned conclusion follows
from this saturation argument.

\paragraph{Exactly when a finite-order twist detects a residue.}
Continue under the small mass hypothesis with
nonempty full Hecke support. Let $J^0$ be the
identity component of $J_F$, and write $R$ for
restriction of characters to $J^0$. Then
\begin{equation}\label{eq:quintfinitedetect}
 \begin{aligned}
 &r_\chi(\tau)\ne0\text{ for some finite-order }\chi
                    \text{ and some }\tau\\
 &\quad\Longleftrightarrow\quad
 R(\chi_0)\in R(L')
 \quad\Longleftrightarrow\quad
 \chi_0|_{H'\cap J^0}=1 .
 \end{aligned}
\end{equation}
Thus the archimedean obstruction is the class of
$R(\chi_0)$ modulo $R(L')$, independent of the
chosen support point. Its square is trivial since
$2x_0\in D'$. In particular, over $\mathbf Q$
a nonempty support always has a finite-order
detecting twist.

Here $J^0$ is the closure of the image of
$F_\infty^{\times,0}$. Indeed this closure is
connected and its quotient in $J_F$ is profinite:
the images of the finite units congruent to one
modulo $n!$ are a shrinking family of compact
subgroups, and after dividing out the connected
archimedean image each gives a finite quotient
by the narrow ray group calculation preceding
\eqref{eq:quintraykernel}. Their images form a
neighborhood basis at one since they shrink to
one already in $J_F$. This proves the assertion
about $J^0$, and for $\mathbf Q$ the archimedean
image is trivial by the scalar quotient. Continuous
characters trivial on $J^0$ have finite order by
the open subgroup basis and the circle neighborhood
containing no nontrivial subgroup. Conversely
finite-order characters kill $J^0$. Since the
character projection of the support is
$\chi_0L'$, this proves the first equivalence
and the forward direction of the second.

For the converse put $Q=J_F/J^0$ and let $U$ be
the image of $H'$ there. The last condition in
\eqref{eq:quintfinitedetect} lets $\chi_0|_{H'}$
descend to a continuous character $\eta$ of $U$,
since the map of compact groups onto $U$ is a
quotient map. We have $\eta^2=1$. Choose an open
subgroup $V$ of $Q$ missing the compact set
$\eta^{-1}(-1)$. The character descends to the
image of $U$ in $Q/V$ and extends across this
finite abelian group. Indeed when adjoining one
element of order $n$ modulo the current subgroup,
choose an $n$th root of the value on its $n$th
power. The resulting pullback $\chi$ agrees with
$\chi_0$ on $H'$, so $\chi/\chi_0\in L'$ by the
annihilator argument above. This proves detection.
The odd-order component of $\chi$ is trivial on
$H'$ and can be discarded.

More precisely, for $m\ge0$ a detecting character
of order dividing $2^m$ exists exactly when
\[
                  \eta(U\cap Q^{2^m})=\{1\}.
\]
Necessity follows by restriction. For sufficiency
choose $V$ so $VQ^{2^m}$ misses $\eta^{-1}(-1)$,
possible by compactness and the stated condition.
Apply the extension argument to $Q/(VQ^{2^m})$,
whose exponent divides $2^m$. This criterion
concerns detection at some frequency, which
may be nonzero.

If detection fails there is $u\in H'\cap J^0$
with $\chi_0(u)=-1$. Translation by $u$ preserves
each $m_t$ and reverses $e_t$ while fixing every
finite quotient of $J_F$. Thus each signed limiting
measure projects to zero there. At the respective
equalities of \eqref{eq:quintabelianlimit} and
\eqref{eq:quintflowcount}, the two signs contribute
equally to leading order in each finite class.
Indeed for a finite quotient map $\pi$, each
$m_t$ projects uniformly onto the corresponding
coset of $\pi(H')$, with half the mass of each
point in either sign. In the graph case that
projected coset is constant by continuity in $t$.
In the discrete case it can vary with the cell.
The equality assumptions are needed here for
passing from signed tests to ordinary counts.

\paragraph{Finite detection on the real axis.}
Suppose \eqref{eq:quintfinitedetect} holds. In the
graph case any finite-order detecting twist already
detects at frequency zero. Indeed if $(\chi,t)$
lies in the support, $(\chi^2,2t)$ belongs to
$D'$. Taking the order of $\chi^2$ as multiplier
forces $t=0$ since there is no nonzero pure frequency.

In the discrete case choose a detecting pair
$(\chi_*,\tau_*)$ with $\chi_*$ of two-power order,
and write $\bar h$ for the image of the step $h$
in $Q=J_F/J^0$. Retain $U$ and $\eta$ from
\eqref{eq:quintfinitedetect}. Put
\[
       c=e^{-i\tau_*p},\qquad
       \rho=\chi_*(\bar h)c .
\]
Here $\chi_*$ is viewed on $Q$. The relation
$(\chi_*^2,2\tau_*)\in D'$ implies
$\chi_*^2(\bar h)=e^{2i\tau_*p}$, so $\rho=\pm1$
and $c$ has two-power order. A finite character
$\chi$ detects on the real axis exactly when
\begin{equation}\label{eq:quintrealtest}
           \chi|_U=\eta,\qquad \chi(\bar h)=\rho .
\end{equation}
Indeed the first condition is equivalent to
$\alpha=\chi/\chi_*\in L'$. For $(\alpha,t)\in D'$
we have $\alpha(\bar h)=e^{itp}$, and the frequencies
of $\chi$ are $\tau_*+t+2\pi\mathbf Z/p$.
This proves the criterion and also shows that
$\rho$ is independent of the chosen pair.
Equivalently the sign at a point of a contributing
coset is multiplied by $\rho$ when the point is
translated by $h$ and the cell advanced by one,
using $(\chi_*,\tau_*)$ in the sign formula.

For each $m\ge0$ the exact criterion for a solution
of order dividing $2^m$ is
\[
  u\bar h^j\in Q^{2^m}
       \quad\Longrightarrow\quad \eta(u)\rho^j=1
       \qquad(u\in U,\ j\in\mathbf Z).
\]
Indeed this is necessary, and it defines the
desired character on the image of $U\langle\bar h\rangle$
in $Q/Q^{2^m}$. This image is a finite union
of translates of the compact image of $U$, since
the step there has order dividing $2^m$. The
character is continuous on each translate by
compact descent and therefore on their union.
It extends by the open subgroup and finite
extension argument above. Again odd components
can be discarded since both prescribed values
have order dividing two.

There is also a criterion without an exponent bound.
Let $n$ be the supremum of the two-parts of the
orders of $\bar h U$ in finite quotients of $Q/U$,
allowing $n=\infty$. Then a real detecting character exists
if and only if $\ord(c)\le n$. In fact a character
trivial on $U$ must take value $c$ on $\bar h$ to
correct $\chi_*$. This requires the indicated order
in a finite quotient, and conversely one may define
that character first on the cyclic subgroup generated
by the step in such a quotient and then extend it.
Since $c^2=\chi_*^{-2}(\bar h)$ and $\chi_*^2$
kills $U$, failure forces $n<\infty$ and
$\ord(c)=2n$. A step of infinite order alone need
not have unbounded two-part.

Finally let $2^m$ be the least possible order of
a real detecting character $\chi$ and let $K/F$ be the cyclic
extension it cuts out by reciprocity
\cite[Ch.~V, Theorems~5.3 and~5.5]{CFT}.
Then
\[
 \ord_\theta\zeta_{PK}-\ord_\theta\zeta_K
                     \ge 3\max(1,2^{m-1}).
\]
For $m>0$ every odd power of $\chi$ has the
same prescribed values and every even power has
smaller order, hence precisely the odd powers
detect at zero. In the graph case the same
conclusion follows from the restriction to $U$
alone. For $m=0$ there is one character.
Apply the twisted order calculation following
\eqref{eq:quintcriticalcount} to each nonzero
residue, using only its unit magnitude and the
meromorphic quotients, independently of whether
the unsigned count saturates its bound.

\paragraph{Multiplicity along the nonreal progression.}
Assume finite detection but no finite detection
at zero. Choose $\chi_*$ of least order $2^m$
among finite-order detecting characters at any frequency and let
$K/F$ be its cyclic field. Keep $n,c,p$ from
the discrete case above, so $\ord(c)=2n$.
For every odd integer $j$ put
$z_j=\theta+i j\pi/(np)$. Then
\begin{equation}\label{eq:quintnonrealorder}
 \ord_{z_j}\zeta_{PK}-\ord_{z_j}\zeta_K
                    \ \ge\ 3\max\{1,2^m/(2n)\}.
\end{equation}

Indeed for $m>0$ the character $\eta$ is nontrivial
by minimality, so among the powers of $\chi_*$
precisely the odd powers detect. For an odd $k$
the pair $(\chi_*^k,k\tau_*)$ belongs to the
support since twice the initial pair belongs to
$D'$. Its full frequency set is obtained by
adding $2\pi\mathbf Z/p$. Also
$\ord(c)\mid 2^m$ since $c=\rho/\chi_*(\bar h)$.
Thus at the height of $z_j$ exactly $2^m/(2n)$
characters detect: the equation
$c^k=e^{-ij\pi/n}$ selects one odd residue class
modulo $2n$. For $m=0$ we have $c=-1$, $n=1$,
and the trivial twist detects at every listed
height.

The twisted order identities used after
\eqref{eq:quintcriticalcount} apply at these
complex points as well. The two induced Hecke
products and the twisted auxiliary products of
$y,z,u+u'$ are holomorphic in the open strip,
as are the twisted adjoint and its product with
$B_y$ by \cite[\S3.1 and Theorem~3.1, pp.~5--6]{Thorner}.
Here the Rankin--Selberg degrees are three and
four, so the representations cannot be dual twists,
and removed factors multiply by polynomials.
Consequently the same nonnegative order calculation
contributes at least three for each detecting
character and at least zero otherwise. Summing the
regular character identity gives
\eqref{eq:quintnonrealorder}. There is no need for
a one-class error bound in this calculation.

In fact for any finite-order detecting character in the discrete
case, even if real detection is possible, one
fixed twisted Hecke function has a progression
of zeros. Along $\tau_*+4\pi\mathbf Z/p$ the
residue of that twist is constant, since the
sign character on the pure step squares to one.
The two expressions for $C_{-,\chi_*}$ therefore
force zeros of $H_{2,\chi_*}$ for positive sign
or $H_{1,\chi_*}$ for negative sign throughout
this progression. These are finite-order Hecke
functions on $E$, nontrivial by disjointness of
$P$ and the cyclic field over $F$. Their fixed
conductors permit precisely the estimate following
\eqref{eq:quintprogression}. With $d=[E:\mathbf Q]$,
the progression is impossible if
$81d(1-\theta)<1$, or if $\theta>1-10^{-3}$
and $74d(1-\theta)<1$, since it supplies
$\gg_p T$ distinct zeros up to height $T$.
This argument does not exclude progressions
throughout $1/2<\theta<1$ or handle an
infinite-order detecting character alone.

\paragraph{Direct exclusion by averaging on the progression.}
For these exact progressions one can do better,
including for an infinite-order twist. Let $L(s,\xi)$
be the finite Hecke product of a fixed nontrivial
unitary character of a number field of degree $d$
over $\mathbf Q$, trivial on positive diagonal
scalars at infinity. If $b\in\mathbf R$, $a>0$ and
\begin{equation}\label{eq:quintverticalaverage}
                 \frac d{d+2}<\sigma<1 ,
\end{equation}
then $L(\sigma+i(b+ja),\xi)$ cannot vanish for
all sufficiently large positive integers $j$.
The argument uses a first moment and allows
exact resonances with the spacing.

Delete the Euler factors over rational primes
at most $Y\ge2$, fixed for now, and write
$L_Y(s)=\sum_n c_Y(n)n^{-s}$ on $\Re s>1$.
Then $c_Y(1)=1$, $c_Y(n)=0$ for $1<n\le Y$,
and $|c_Y(n)|\ll_{d,\varepsilon}n^\varepsilon$
uniformly in $Y$. Indeed each rational prime
contributes at most $d$ geometric factors of
residue degrees at least one, giving the majorant
$\binom{k+d-1}{d-1}$ at its $k$th power by
coefficientwise comparison with $(1-X)^{-d}$.
This is at most $d^k$ for large primes to compare
with $p^{k\varepsilon}$, and polynomial growth
absorbs the finitely many remaining primes with
a fixed constant.

For $0<\eta<1/2$ we have
\[
 |L_Y(-\eta+it)|\ll_{Y,\xi,\eta}
                         (1+|t|)^{d(1/2+\eta)} .
\]
Use the Hecke functional equation
\cite[Theorem~5.22, p.~38, and pp.~21--24]{Poonen}
in the normalization recalled in
\cite[\S3.1, p.~5]{Thorner}. The character is
not a norm power by the scalar condition and
nontriviality, so the completion is entire of
order one. At the reflected point the dual
series converges absolutely. The conductor is
fixed, and Stirling's formula \cite[(5.11.1)]{DLMF}
gives a factor $O((1+|t|)^{1/2+\eta})$ per real
gamma factor in the ratio, with each complex
place counting twice. Indeed the paired imaginary
arguments are opposite, and the real arguments
of the ordinary gamma factors differ by
$(1+2\eta)/2$ for a real factor. The deleted
polynomials are bounded on this line for fixed
$Y$. On bounded intervals use continuity.

Choose $A$ with $d/(2\sigma)<A<1/(1-\sigma)$,
possible by \eqref{eq:quintverticalaverage}.
Fix $\eta,\varepsilon>0$ sufficiently small that
\[
 d(1/2+\eta)<A(\sigma+\eta),\quad
 A(1-\sigma+\varepsilon)<1,\quad
 \varepsilon<\sigma .
\]
For a large integer $J$ put $X=J^A$ and
$V(x)=(2\pi i)^{-1}\int_{(2)}e^{w^2}x^{-w}\,dw/w$.
Moving the contour to $-1$ gives $V(x)=1+O(x)$
for $x\le1$, and moving right gives
$V(x)\ll_R x^{-R}$ for $x\ge1$ and any fixed
$R>2$. For $s=\sigma+i(b+ja)$, $J<j\le2J$,
\[
 \sum_n c_Y(n)n^{-s} V(n/X)
   = L_Y(s)+O_{Y,\xi,a,b,\eta}
          \big(X^{-\sigma-\eta}J^{d(1/2+\eta)}\big).
\]
Indeed insert $L_Y(s+w)X^w$ in the Gaussian
integral in place of $x^{-w}$ and shift to
$\Re w=-\sigma-\eta$. Only $w=0$ contributes.
The horizontal integrals vanish by Gaussian decay,
since order one of the completion and Stirling
for the reciprocal gamma factors give growth
at most $\exp(O_{s,Y}(|\Im w|^{3/2}))$ in this
fixed strip. The new line uses the displayed
reflected estimate integrated against the Gaussian.
The error tends to zero uniformly in the block
for each fixed $Y$.

On averaging over the block the contribution of
$n=1$ tends to one. For $N<n\le2N$ the geometric
average of $n^{-ija}$ is bounded by
$\min(1,2/(J|1-e^{-ia\log n}|))$, with value one
at resonance. The sum of these bounds is
$O_a(1+N\log(2N)/J)$. Indeed partition by the
nearest multiple of $2\pi$ to $a\log n$. There
are $O_a(1)$ parts and consecutive phases are
separated by $\gg_a 1/N$. On each side of the
multiple allow one term of size one and sum the
harmonic bound for the rest. Thus the absolute
value of the averaged tail is at most a constant
independent of $Y$ times
\[
 \sum_{N=2^kY,\ k\ge0} N^{-\sigma+\varepsilon}
       (1+N\log(2N)/J)\min(1,(X/N)^R)
 \ll Y^{-\sigma+\varepsilon}
       +J^{-1}X^{1-\sigma+\varepsilon}\log(2X).
\]
The second term tends to zero. Choose $Y$ large
first so that the first contribution is less
than $1/2$, then let $J$ grow. The mean of
$L_Y(s)$ cannot tend to zero, proving the claim
since deletion preserves zeros in the open strip.

Apply this to the discrete Hecke spectrum above.
For any detecting pair the same twist has constant
nonzero residue along $\tau_*+4\pi\mathbf Z/p$.
The quotient expressions used for
\eqref{eq:quintprogression} remain valid for a
unitary twist of $J_F$ by the norm calculation
above and twisting the adjoint in the
Rankin--Selberg product. Thus a fixed
$L_E(s,\lambda_E^i\chi_E)$, $i=1$ or $2$, must
vanish along this progression. Its character is
nontrivial: the normalizer inversion fixes the
norm pullback $\chi_E$ and inverts $\lambda_E$.
It kills positive scalars, and the finitely many
omitted factors have no zeros in the open strip.
Consequently the discrete case is impossible for
$\theta>d/(d+2)$, $d=[E:\mathbf Q]=12[F:\mathbf Q]$.
The same argument excludes \eqref{eq:quintprogression}
for $\beta>d/(d+2)$. It gives no exclusion at
equality or for a lone real zero.

\paragraph{Cancellation on the reflected line.}
In fact the exclusion in \eqref{eq:quintverticalaverage}
holds throughout
\begin{equation}\label{eq:quintverticalimproved}
                 \frac{d-1}{d+1}<\sigma<1 .
\end{equation}
We average the shifted integral before bounding it.
Write $D=d(1/2+\eta)$. Uniformly for $|v|\le aJ/2$
and fixed $Y$ we claim
\[
 \frac1J\sum_{J<j\le2J} L_Y(-\eta+i(b+aj+v))
                              \ll J^{D-1/2}.
\]
All implicit constants here may depend on the
fixed field, character, progression, $Y$ and $\eta$.

To prove the claim, write $t=b+aj+v\asymp J$.
On this line the functional equation writes
$L_Y(-\eta+it)$ as the product of the deleted
Euler polynomials, the absolutely convergent dual
series at $1+\eta-it$, and a conductor and gamma
factor. The first two together have an absolutely
convergent expansion in $e^{i\lambda t}$ for real
$\lambda$ with sum of absolute coefficients
independent of $J,v$. The last factor has the form
\[
 C t^D\exp\big(i(-dt\log t+c_1t+c_2\log t)\big)
                  (1+O(1/t))
\]
with fixed real $c_1,c_2$ and complex $C$. Indeed
each ordinary gamma ratio, apart from constants
and linear phases, is
$\Gamma(A-iy)/\Gamma(B+iy)$ with fixed real
$A,B$ and $y=\kappa t+\gamma$ for real $\gamma$.
Here $\kappa=1/2$ at real places and $1$ at
complex places, and $A-B=\kappa(1+2\eta)$.
By \cite[(5.11.1)]{DLMF}, since both arguments
stay away from the negative real axis, the ratio
is a constant times
$y^{A-B}\exp(-2i(y\log y-y))(1+O(1/y))$.
Expanding $y\log y$ through its constant term
gives the asserted formula since $2\sum\kappa=d$.
Only the leading phase will be differentiated.

For fixed $\lambda$ set
$F(x)=-dt\log t+(c_1+\lambda)t+c_2\log t$
with $t=b+ax+v$. Then
$F''(x)=-a^2(d/t+c_2/t^2)$ is negative and
has size comparable to $1/J$ throughout the
block, independently of $\lambda$. On every
subinterval the sum of $e^{iF(j)}$ is $O(\sqrt J)$.
Uniformity holds even at
a resonance, as follows. The successive increments
$u_j=F(j+1)-F(j)$ decrease, with successive gaps
comparable to $1/J$ by integrating $-F''$ twice.
Their range has bounded length. Those within
$J^{-1/2}$ of $2\pi\mathbf Z$ account for
$O(\sqrt J)$ indices. On each of the boundedly
many remaining runs use
\[
 e^{iF(j)}=\frac{e^{iF(j+1)}-e^{iF(j)}}{e^{iu_j}-1}.
\]
The multiplier has size and total variation
$O(\sqrt J)$ there, since its real part is
$-1/2$ and its imaginary part is
$-\tfrac12\cot(u_j/2)$, monotone on the run.
Telescoping proves the estimate, allowing an
extra endpoint. Partial summation with $t^D$
therefore gives $O(J^{D+1/2})$ before division
by $J$. The relative Stirling error contributes
$O(J^{D-1})$ after averaging. Summing over the
absolutely summable coefficients proves the claim.

On the shifted line $w=-\sigma-\eta+iv$ the
remaining weight $e^{w^2}X^w/w$ is independent
of $j$ and bounded by a constant times
$X^{-\sigma-\eta}e^{-v^2}$. For $|v|>aJ/2$
the earlier absolute estimate gives at most
polynomial growth in $J+|v|$, absorbed by the
Gaussian. Thus the averaged contour error is
$O(X^{-\sigma-\eta}J^{d(1/2+\eta)-1/2})$.
Choose
\[
       \frac{d-1}{2\sigma}<A<\frac1{1-\sigma},
       \qquad X=J^A .
\]
The interval is nonempty by
\eqref{eq:quintverticalimproved}. Small positive
$\eta,\varepsilon$ give
$d(1/2+\eta)-1/2<A(\sigma+\eta)$ and
$A(1-\sigma+\varepsilon)<1$. The reflected error
tends to zero, and the original geometric average
is unchanged. Taking $Y$ large before $J$ gives
the same contradiction. Thus the discrete case
is excluded for $\theta>(d-1)/(d+1)$, and
\eqref{eq:quintprogression} for
$\beta>(d-1)/(d+1)$. For $F=\mathbf Q$ this
threshold is $11/13$. The proof needs a progression
and does not exclude an isolated pole of the
signed logarithmic derivative.

\paragraph{A progression cannot be covered by the smaller fields.}
We improve the threshold once more, to
\begin{equation}\label{eq:quintsmallfields}
                   1-\frac1{6[F:\mathbf Q]} .
\end{equation}
In particular it becomes $5/6$ over $\mathbf Q$.
The reason is that the zeros may be divided between
several Hecke functions if one uses a second moment.

We first prove that for a fixed unitary Hecke
character of a number field of degree $d$, trivial
on positive diagonal scalars, and any fixed $a>0,b$, one has
$\#\{J<j\le2J:L(\sigma+i(b+aj),\xi)=0\}=o(J)$ provided
\[
                \max(1/2,1-1/d)<\sigma<1 .
\]
We allow the trivial character. Use the notation
of \eqref{eq:quintverticalaverage}, this time with
$X=J^{d/2}$, and write $\|\cdot\|_2$ for the
root mean square over the indicated integers.
For coefficients on $N<n\le2N$ we have
\begin{equation}\label{eq:quintblockmean}
 \left\|\sum_n b_n n^{iaj}\right\|_2
 \ll_a (1+N\log(2N)/J)^{1/2}
                  \left(\sum_n|b_n|^2\right)^{1/2}.
\end{equation}
Indeed split into $O_a(1)$ intervals on which
$a\log n$ varies by at most $\pi$. On each,
expansion of the square bounds an off-diagonal
geometric average by $O_a(N/(J|n-m|))$.
Use $2|b_nb_m|\le |b_n|^2+|b_m|^2$ and sum over
the distance. The triangle inequality combines
the intervals. The estimate is unchanged for
the negative phase or coefficients multiplied
by $n^{iv}$ for any real $v$.

In the smoothed sum the terms $n>Y$ have norm
bounded by a constant independent of $Y$ times
\[
 \sum_{N=2^kY,\ k\ge0}
 N^{1/2-\sigma+\varepsilon}
 (1+N\log(2N)/J)^{1/2}\min(1,(X/N)^R)
 \ll Y^{1/2-\sigma+\varepsilon}
    +J^{-1/2}X^{1-\sigma+\varepsilon}\sqrt{\log(2X)} .
\]
This follows from \eqref{eq:quintblockmean} and
the coefficient and weight bounds already proved,
summing two geometric series. Choose
$\varepsilon>0$ with $\varepsilon<\sigma-1/2$
and $d(1-\sigma+\varepsilon)<1$.

It remains to show that the shifted integral has
norm $o_Y(1)$ for fixed $Y$. If the character is
trivial, crossing the pole at one in the original
shift contributes $O_Y(X^{1-\sigma}e^{-(b+aj)^2})$
for large $J$, which is negligible. On the shifted
line put $s=\sigma+i(b+aj)$, $z=s+w=u+i(b+aj+v)$,
initially $u=-\eta$ with $\varepsilon<\eta<1/2$.
Expand the dual series on that line by the functional
equation, grouping it in dyadic blocks with $N$
a power of two, including the singleton $n=1$
separately with the bound for $N=1$. The block is
a sum of $\overline{c(n)}n^{z-1}$ with $c(n)$
the original coefficients before deletion. The
deleted polynomials remain on the original side
of the functional equation as multipliers at $z$.

For $N\le X$ move the block integral to $u=1/2$.
This is a shift of a finite sum. The numerator
gamma factors at $1-z$ are regular throughout
because their arguments have positive real part
for a unitary Hecke character, the reciprocal
gamma factors are entire, and $w=0$ stays to
the right. Gaussian decay justifies the shift.
For $N>X$ keep $u=-\eta$. On either line the
conductor and gamma ratio has size
$O((1+|b+aj+v|)^{d(1/2-u)})$ by the same Stirling
estimate, with the deleted polynomials bounded
for fixed $Y$. The Gaussian kernel is bounded
by a constant times $X^{u-\sigma}e^{-v^2}$.
Using the triangle inequality for integration
and \eqref{eq:quintblockmean} at each $v$ bounds
the block norm by
\[
 \ll_Y X^{u-\sigma}J^{d(1/2-u)}
      N^{u-1/2+\varepsilon}
       (1+N\log(2N)/J)^{1/2}.
\]
Here the extra factor $(1+|v|)^{d(1/2-u)}$
is integrable against the Gaussian. For $N\le X$
the bound sums to
\[
 \ll_Y X^{1/2-\sigma+\varepsilon}
        +J^{-1/2}X^{1-\sigma+\varepsilon}\sqrt{\log(2X)} .
\]
For $N>X$ it gives the same bound, since
$J^{d(1/2+\eta)}=X^{1+2\eta}$ and the two powers
of $N$ to sum are $-\eta-1/2+\varepsilon$ and
$-\eta+\varepsilon$, both negative. Both terms
tend to zero. Consequently
\[
 \limsup_{J\to\infty}\|L_Y(s)-1\|_2
                         \ll Y^{1/2-\sigma+\varepsilon}.
\]
Each sampled zero contributes one to the unnormalized
square sum. Letting $Y\to\infty$ proves the assertion.

To apply it let $\kappa$ denote the quadratic
character of $D_6=P^{N_G(C)}$ for $E/D_6$.
For any fixed twist $\chi$ of $J_F$ we have
\begin{equation}\label{eq:quintsmallerproduct}
 H_{1,\chi}H_{2,\chi}=
 L_{D_6}^S(s,\kappa\chi_{D_6})
 \left(\frac{L_D^S(s,\chi_D)L_{D_6}^S(s,\chi_{D_6})}
 {L_F^S(s,\chi)^2}\right)^2 .
\end{equation}
Indeed add the two identities for the induced
characters in \eqref{eq:quintdecomp}, use the
normalizer induction for $u+u'$ and the two
permutation characters minus one for $y,z$.
The norm twists give this equality at all good
powers, hence meromorphically. If either factor
on the left vanishes in the open strip, so does
at least one of the three numerator functions
on the right, since the denominator has no pole
there. All three have degree at most $6[F:\mathbf Q]$
over $\mathbf Q$ and deletion does not introduce
zeros there. Above \eqref{eq:quintsmallfields}
each accounts for only $o(J)$ members of a fixed
progression in a block. Their union cannot account
for the whole block. This excludes both the
discrete case for $\theta$ and the progression
\eqref{eq:quintprogression} for $\beta$ strictly
above \eqref{eq:quintsmallfields}. The endpoint
is not covered by this estimate.

\paragraph{A sharper bound for positive residues.}
Suppose that on a progression of the preceding kind
one fixed twist has strictly positive residue at
every point (a subprogression suffices). Then its
real part satisfies
\begin{equation}\label{eq:quintpositiveline}
                 \sigma\le 1-\frac1{5[F:\mathbf Q]} .
\end{equation}
In fact, in the order notation of
\eqref{eq:quintsignmult}, applied pointwise with
the twist, we have
\[
             0<d-a\le d+l+m
\]
since $a+l+m$ is the order of $H_{1,\chi}$.
Thus at each point at least one of the twisted
standard products for $A,B_y,V$ vanishes. These
are unitary cusps of ranks three, four and five
under the standing assumptions. Outside a fixed
finite set their roots have modulus one by the
ratio calculation preceding \eqref{eq:quintscalar}
and the finite permutation and induction descriptions.
A unitary twist preserves this property. We need
no assertion of temperedness at the exceptional
places.

We extend the sampled zero estimate
to each such cusp $\Pi$ of rank $r$, now with
$D'=r[F:\mathbf Q]$ in place of the analytic degree
$d$ of the estimate. We may absorb a norm twist by
translating $b$, so the central character is trivial
on positive diagonal scalars. Use the completion for
$\Pi\times\mathbf1$ in
\cite[Theorem~3.1 and (3.4), p.~6, with (3.2), p.~5]{Thorner}.
It agrees at all good places with the required
product. The ranks differ, so the completion is
entire of order one with the stated reflection to
the contragredient.

Since the trivial rank-one
factor has exponent zero, there is a fixed
$\delta<1/2$ bounding the real parts of the
negative gamma shifts from above and the local
root moduli by $q_v^\delta$. In particular the
finite deletion polynomials are nonzero for
$\Re s>1/2$. Throughout $-\eta\le\Re z\le1/2$
the reflected gamma arguments have positive
real parts before rescaling, at least
$1/2-\delta$. Conjugacy of the shifts therefore
gives the same Stirling bound with degree $D'$,
and the contour shifts are justified as before.

Write $c(n)$ for the full finite
coefficients, including the exceptional places.
Take $Y$ above all exceptional rational primes.
The direct sum with deletions still has the
uniform divisor bound. For the dual sum we claim
\[
                  \sum_{n\le T}|c(n)|^2\ll_\varepsilon
                                  T^{1+2\varepsilon}.
\]
Indeed write $n=qh$ with $q$ supported on the
fixed exceptional rational primes and $h$ coprime
to them. Then $c(n)=c(q)c(h)$, with
$|c(h)|\ll_\varepsilon h^\varepsilon$. At each
exceptional prime $p$ the geometric expansions give
$|c(p^k)|\le\binom{k+D'-1}{D'-1}p^{k\delta}$.
Thus $\sum_q|c(q)|^2/q$ converges by a finite
product of convergent series. Summing first over
$h\le T/q$ gives the claim, also for conjugate
coefficients. Consequently the coefficient norm
on a dual block after multiplication by $n^{z-1}$
is $O_\varepsilon(N^{u-1/2+\varepsilon})$, exactly
what \eqref{eq:quintblockmean} requires. With
$X=J^{D'/2}$ both error sums tend to zero for
$D'(1-\sigma+\varepsilon)<1$ and
$\varepsilon<\sigma-1/2$. Above
\eqref{eq:quintpositiveline} all three zero counts
are therefore $o(J)$, a contradiction. The negative
sign allows $d=l=m=0$ as seen after
\eqref{eq:quintsignmult}, so this argument alone
does not give the sharper bound for that sign.

\paragraph{The remaining sign and the exact multiplicities.}
In the discrete case of \eqref{eq:quintfullflow}
suppose
\[
       1-\frac1{5[F:\mathbf Q]}<\theta
                  \le 1-\frac1{6[F:\mathbf Q]} .
\]
Every detecting pair now has residue $-1$.
Indeed any positive one repeats on adding
$(1,4\pi/p)$ arbitrarily often, contradicting
\eqref{eq:quintpositiveline}, and nonzero residues
have absolute value one under the smallness
assumption there. Thus $\lambda'$ is trivial on
all of $D'$ by \eqref{eq:quintsignedcoset}.
In particular the cells have $b=0$ modulo $p$,
and the coset supporting $m_{jp}$ is $h^jH'$:
the identity solves all the character conditions
for the initial cell. This conclusion concerns
the residues. The pointwise sign $e_{jp}(g)$
can still vary on that coset.

Fix a detecting pair $(\chi_*,\tau_*)$ and set
$s_j=\theta+i(\tau_*+2\pi j/p)$. For any fixed
finite list of twists, outside $o(J)$ indices
$J<j\le2J$ the following identities hold
simultaneously for the whole list. For each
twist $\chi$ let $e_\chi$ be one if
$(\chi,\tau_*)$ detects and zero otherwise.
Write $q_{\chi,j}=\ord_{s_j} H_{2,\chi}$. Then
\begin{equation}\label{eq:quintnegprofile}
 \begin{aligned}
 d=l=m&=0, & a=\ord_{s_j}H_{1,\chi}&=e_\chi,\\
 b&=q_{\chi,j}\ge0, & t=k&=e_\chi+q_{\chi,j}.
 \end{aligned}
\end{equation}
Here the letters in the display denote twisted
orders, in particular $b$ there is an order.
Indeed the three zero estimates just proved give
the first vanishing simultaneously by a finite
union. Translation by the pure step preserves
membership in the support. Hence
$d-a=b+l+m-k=-e_\chi$ and $t=a+b$ give all the
claims. Thus the first induced function has a
simple zero at almost every sample for a detecting
twist. Every excess over one in the quadratic
induction order then occurs also in the second
induced function and increases the order of the
Rankin--Selberg numerator by exactly that excess.

For example, take the list to be all characters of
a fixed finite abelian extension $K/F$. Then outside
$o(J)$ indices,
\[
 \ord_{s_j}\zeta_{PK}
       =3\sum_{\chi\in\widehat{\Gal(K/F)}}
                        (e_\chi+q_{\chi,j}) .
\]
Indeed the Hecke estimate over $F$ applied to
each character also gives $\ord_{s_j}\zeta_K=0$
outside $o(J)$ indices by abelian factorization.
The regular character calculation following
\eqref{eq:quintabelian} now contributes exactly
$3t$ per character. In particular these orders
are multiples of three, even when the initial
pair has infinite order. No uniformity in $K$
or bound on the excess orders is asserted.

\paragraph{A quantitative exceptional set and a better threshold.}
Write $f=[F:\mathbf Q]$ and let $u_f$ be the smaller
root of
\[
             2-(11f+2)u+10fu^2=0 .
\]
Then neither the discrete case at $\theta$ nor
\eqref{eq:quintprogression} at $\beta$ is possible
when the respective real part $\sigma$ satisfies
\begin{equation}\label{eq:quintmixedthreshold}
                 1-u_f<\sigma<1 .
\end{equation}
For $F=\mathbf Q$ the threshold is
$(7+\sqrt{89})/20$, approximately $0.8217$.
The polynomial equals
$(1-2u)(1-5fu)-(6fu-1)$, so its smaller root
lies strictly between $1/(6f)$ and $1/(5f)$.

We first quantify the zero estimate for the three
cuspidal products in the proof of
\eqref{eq:quintpositiveline}. Put $u=1-\sigma$
and assume $0<u<1/(5f)$. For each product of
degree $D'=rf$ with $3\le r\le5$, let $L_0$
denote the finite function after deletion of the
fixed exceptional rational primes and all primes
below a fixed cutoff. Use $s_j=\sigma+i(b+aj)$,
$a>0$, with the same block norm as before. Put
\[
        X=J^{D'/2},\qquad \mu=1-5fu,\qquad M=J^\mu .
\]
Write $c_0(n)$ for the coefficients of $L_0$ and
$h(n)$ for those of its reciprocal in $\Re s>1$.
Both are $O_\varepsilon(n^\varepsilon)$ by the
same local majorant, since for the reciprocal
each linear polynomial is majorized coefficientwise
in absolute value by the corresponding geometric
series. Put $P(s)=\sum_{m\le M}h(m)m^{-s}$.
We claim that for every $\varepsilon>0$,
\begin{equation}\label{eq:quintshortinverse}
       \|P(s_j)L_0(s_j)-1\|_2
           \ll_\varepsilon J^{-\mu(1/2-u)+\varepsilon}.
\end{equation}

Indeed the reflected integral in the preceding
block proof has norm
\[
 \ll_\varepsilon J^\varepsilon
       (X^{1/2-\sigma}+J^{-1/2}X^u).
\]
Here and below one may take the auxiliary exponent
in each coefficient estimate arbitrarily small
and absorb the logarithms in $J^\varepsilon$.
Multiplication by $P$ introduces a factor of at most
$O_\varepsilon(M^{u+\varepsilon})$ pointwise.
Since $X\ge J$ the second term dominates, and
\[
             J^{-1/2}X^u M^u
                 \le J^{-\mu/2+\mu u}.
\]
For the direct sum the coefficient at $n$ after
multiplication, before the factor $n^{-s_j}$, is
\[
 B(n)=\sum_{m\mid n,\ m\le M}
             h(m)c_0(n/m)V(n/(mX)).
\]
The same divisor bound, or the local majorant
with twice the degree, gives
$B(n)\ll_{R,\varepsilon} n^\varepsilon
\min(1,(MX/n)^R)$ for any fixed $R>2$.
For $n\le M$ replacing $V$ by one gives exactly
$\mathbf1_{n=1}$, with error
$O_\varepsilon(n^{1+\varepsilon}/X)$ by the
small-argument estimate. The resulting total
error is $O_\varepsilon(M^{1+u+\varepsilon}/X)$,
admissible since $M^{3/2}\le X$.
For $n>M$ the dyadic summation of
\eqref{eq:quintblockmean} gives
\[
 \ll_\varepsilon J^\varepsilon
        (M^{1/2-\sigma}+J^{-1/2}(MX)^u),
\]
as in the direct sum with cutoff $Y$, now with
length $MX$. This proves \eqref{eq:quintshortinverse}.
Hence the proportion of indices where any of the
three products vanishes is
$O_\varepsilon(J^{-\mu(1-2u)+\varepsilon})$,
since each zero contributes one to the square
and fixed deletions preserve zeros here.

Now use a progression of constant nonzero residue
for a fixed twist as above. Outside this exceptional
set $d=l=m=0$ in the order calculation, so
$d-a$ is negative and $t=a+b\ge1$ since both
induced orders $a,b$ are then nonnegative.
Thus the Hecke function for $u+u'$ (here $u,u'$
denote the two characters), namely the first
factor on the right of \eqref{eq:quintsmallerproduct},
vanishes there. Write $G_Y$ for this degree-$6f$
function with all factors over rational primes
up to a sufficiently large fixed $Y$ deleted.
The block proof with $X=J^{3f}$, retaining the
error terms even when they do not decay, gives
\[
      \|G_Y(s_j)\|_2
       \ll_{Y,\varepsilon} J^\varepsilon
                    (1+J^{(6fu-1)/2}).
\]
On the other hand its average has modulus at
least $1/2$ for large $J$ by the proof of
\eqref{eq:quintverticalimproved}: indeed
$u<1/(5f)<2/(6f+1)$, and one chooses $Y$
first to make the direct tail smaller than
$1/4$ in the limit. Even for a trivial character
the extra pole term is exponentially small as
in the second moment proof. Cauchy--Schwarz
on the exceptional set therefore gives
\[
 \frac12\ll_{Y,\varepsilon}
 J^{-\mu(1-2u)/2+\varepsilon}
                  (1+J^{(6fu-1)/2}).
\]
This is impossible for sufficiently small
$\varepsilon$ under \eqref{eq:quintmixedthreshold}.
The endpoint is left open.

\paragraph{Discarding large values of the inverse.}
Both exclusions in \eqref{eq:quintmixedthreshold}
in fact hold for
\begin{equation}\label{eq:quintinverseimproved}
                    1-\frac{2}{11f}<\sigma<1 .
\end{equation}
This gives $9/11$ over $\mathbf Q$. By
\eqref{eq:quintsmallfields} it suffices to treat
$1/(6f)\le u<2/(11f)$. Retain $\mu=1-5fu$,
so $0<\mu\le1/6$, and put $\gamma=\sigma-1/2>\mu$.

Take $R=J^{1/2}$ and form the two polynomials
\[
  P_R(s)=\sum_{n\le R} h(n)n^{-s},\qquad
  Q_R(s)=\sum_{n\le R} c_0(n)n^{-s}.
\]
For every $\varepsilon>0$ we have
\begin{align*}
 \|P_R(s_j)Q_R(s_j)-1\|_2
       &\ll_\varepsilon J^{-\gamma/2+\varepsilon},\\
 \|L_0(s_j)-Q_R(s_j)\|_2
       &\ll_\varepsilon J^{-\mu/2+\varepsilon}.
\end{align*}
Indeed the first difference is supported on
$R<n\le J$ with coefficients $O_\varepsilon(n^\varepsilon)$
before the factor $n^{-s_j}$. Apply
\eqref{eq:quintblockmean} and sum dyadically.
For the second difference the direct smoothed
terms up to $R$ contribute $O_\varepsilon(R^{1+u+\varepsilon}/X)$
after subtraction, and the tail contributes
$O_\varepsilon(J^\varepsilon(R^{-\gamma}+J^{-1/2}X^u))$
by the same block estimate. The reflected integral
contributes $O_\varepsilon(J^{-1/2+\varepsilon}X^u)$ as
above. Now $J^{3/2}\le X\le J^{5f/2}$ gives
the assertion.

For every fixed $0<\nu<1/4$ the proportion of
indices where $|P_R(s_j)|>J^\nu$ is
$O_{\nu,\varepsilon}(J^{-\gamma+\varepsilon})$.
To see this, discard the initial terms up to
$J^\nu$, whose absolute sum is
$O_\nu(J^{\nu(u+1/4)})=o(J^\nu)$.
Divide the rest into blocks $N<n\le2N$ starting
with $N=J^\nu$ and ending with a possibly truncated
block. For each block $B(s)$ take
$k=\lfloor\log J/\log N\rfloor$. Then
$k\le1/\nu$ and $J^{1/2}\le N^k\le J$,
since $N\le J^{1/2}$. The coefficients of
$B(s)^k$ before $n^{-s}$ are
$O_{\nu,\varepsilon}(n^\varepsilon)$ by the local
majorant with $k$ times the degree, and are
supported on $N^k<n\le2^k N^k$. Splitting into
at most $k$ dyadic intervals and using
\eqref{eq:quintblockmean} gives
\[
     \|B(s_j)^k\|_2^2
         \ll_{\nu,\varepsilon}J^\varepsilon
                   (N^k)^{-2\gamma}
         \le J^{-\gamma+\varepsilon}
\]
with an implicit constant in the last bound.
This bounds the proportion where $|B(s_j)|>1$.
Off the union of these exceptional sets all the
blocks together contribute $O(\log J)$, proving
the assertion after absorbing the logarithm.

At a zero of $L_0$ outside this union we have
\[
  1\le |P_R Q_R-1|+J^\nu |Q_R-L_0|
\]
at the sampled point for large $J$. Squaring and
averaging, then including the exceptional indices,
bounds the zero proportion by
$O_{\nu,\varepsilon}(J^{-\gamma+\varepsilon}
+J^{-\mu+2\nu+2\varepsilon})$. Thus for every
$\delta>0$ the three products together account for
a proportion $O_\delta(J^{-\mu+\delta})$ by choosing
$\nu,\varepsilon$ sufficiently small. Applying the
same first moment and Cauchy--Schwarz argument to
$G_Y$ now gives a contradiction whenever
$\mu>6fu-1$, precisely the strict inequality in
\eqref{eq:quintinverseimproved} in the remaining
range. At equality the two powers balance.

\paragraph{Including the endpoint by a short product.}
We now exclude equality in \eqref{eq:quintinverseimproved}
for both progressions. Fix $u=2/(11f)$ throughout.
We distinguish the absolute traces
of $z$ and of the sum of the two three-dimensional
characters, denoted here by $T$ to avoid confusion
with $u$. Their averages on $A_5$ are
\[
     \rho_z=(5+15+20)/60=2/3,\qquad
     \rho_T=(6+30+24)/60=1 .
\]

For either function take the corresponding twisted
finite coefficients $c(n)$, with or without fixed
deletions, including also the dual case. We claim
that for $N$ large, $H=N/J\ge\sqrt N$, on every
interval $I\subset[N,2N]$ of length at most $H$,
\begin{equation}\label{eq:quintlocalmass}
            \sum_{n\in I}|c(n)|\ll H(\log N)^{\rho-1}.
\end{equation}
First omit all exceptional rational primes and
write $c_0$ for these good coefficients. We have
\[
        \sum_{p\le x}|c_0(p)|/p\le\rho\log\log x+O(1).
\]
Indeed the prime coefficient is a sum over
degree-one places, bounded in modulus by the sum
of the absolute traces there. For real $s>1$
the sum of these absolute traces over all good
places with weight $q_v^{-s}$ is
$\rho\log(1/(s-1))+O(1)$ as $s\downarrow1$.
To see this, expand the absolute class function in
$1,y,z,T$, an orthogonal basis of functions constant
on each element order, with constant coefficient
$\rho$. The three nonconstant products are two
zeta quotients and a nontrivial quadratic Hecke
function, regular and nonzero at one as above.
For the last assertion one can equally use
$\zeta_E/\zeta_{D_6}$ at good places. Taking real
logarithms of absolute values introduces a bounded
higher-power sum. To pass to the cutoff take
$s=1+1/\log x$. The change of weights below $x$
introduces an error of $O(1)$ since
$\sum_{p\le x}(\log p)/p\ll\log x$: the latter
follows by counting prime factors of $\lfloor x\rfloor!$
with $\lfloor x/p\rfloor\ge x/(2p)$.
Also $\sum_{p\le x}1/p\ge\log\log x-O(1)$
by bounding the harmonic sum by the partial
Euler product.

Thus Shiu's inequality in
\cite[Lemma~3.2]{MangerelShort} gives the claim for
$c_0$, even for lengths at least $N^{1/3}$.
Indeed $|c_0|$ is multiplicative and bounded by the
ordinary divisor function of order $6f$.
For an interval ending at $Y\asymp N$ use the
lemma with upper parameter $Y$ and exponent $1/4$,
enlarging shorter intervals to the desired length.
Its product is at most
$\exp(\sum_{p\le Y}(|c_0(p)|-1)/p)$.

For the full coefficients write $n=qh$ with $q$
supported on the exceptional primes and $h$ prime
to them. As in the proof of \eqref{eq:quintpositiveline}
we have $|c(q)|\ll q^{\delta'}$ for some
$0<\delta'<1/2$, absorbing the local polynomial
factors. For $q\le N^{1/10}$ apply the preceding
estimate at scale $N/q$ and length $H/q$, then
sum using $\sum_q q^{\delta'-1}<\infty$ on this
support. For larger $q\le2N$ use the bound
$O_\varepsilon(N^\varepsilon q^{\delta'}(H/q+1))$
per $q$. There are only $O((1+\log N)^C)$ such
integers for a fixed $C$, by counting the possible
exponents. Since $H\ge\sqrt N$, sufficiently small
$\varepsilon$ yields a power saving. This proves
\eqref{eq:quintlocalmass}.

For $N\ge J^2$ and any coefficients
$|b_n|\le |c(n)|$ on $N<n\le2N$, we deduce
\[
       \left\|\sum b_n n^{iaj}\right\|_2
          \ll J^{-1/2} N(\log N)^{\rho-1}.
\]
Indeed majorize the sampled square by a constant
times the average over sums of two independent
uniform integers in $[0,2J]$. Each index of the
original block has probability $\gg1/J$ there.
After expansion the kernel in absolute value is
$\ll(1+J\operatorname{dist}(a\log(n/m),2\pi\mathbf Z))^{-2}$
by geometric summation. For fixed $m$ group distances
in intervals $[k/J,(k+1)/J)$. Each group lies in
$O_a(1)$ intervals of length $N/J$ by differentiation
and the bounded phase range. Apply
\eqref{eq:quintlocalmass} and sum $(1+k)^{-2}$,
then sum over $m$ using the same estimate on $O(J)$
intervals. This proves the bound for either phase.

Put $R=J^{1/5}$, let $Q_R$ be the polynomial of
the preceding paragraph for the twisted $z$ product
$L_0$, and keep $G_Y$ for the twisted $T$ function.
For fixed sufficiently large deletions we get
\begin{equation}\label{eq:quintendnorm}
 \|L_0-Q_R\|_2\ll J^{-1/22}(\log J)^{-1/3},
 \qquad \|G_Y\|_2\ll J^{1/22}.
\end{equation}
For degree
$D'=5f,6f$ respectively set $X=J^{D'/2}$.
In the direct sum the blocks $N\ge J^2$ contribute
at most
\[
 J^{-1/2}(\log J)^{\rho-1}
       \sum_N N^u\min(1,(X/N)^3)
      \ll J^{-1/2}X^u(\log J)^{\rho-1}.
\]
In the reflected calculation leading to
\eqref{eq:quintsmallerproduct}, on the line
$\Re z=v$ the corresponding block estimate is
\[
 \ll X^{v-\sigma}J^{D'(1/2-v)}
       J^{-1/2} N^v(\log J)^{\rho-1}.
\]
Use $v=1/2$ up to $X$ and $v=-\eta$ thereafter.
The geometric sums give the same bound as on the
direct side. The shorter reflected blocks contribute
$O_\varepsilon(X^{1/2-\sigma}J^{1/2+\varepsilon})$
by \eqref{eq:quintblockmean}. The shorter direct
blocks above $R$ contribute
$O_\varepsilon(J^\varepsilon(R^{1/2-\sigma}
+J^{-1/2+2u}))$, and smoothing up to $R$ contributes
$O_\varepsilon(R^{1+u+\varepsilon}/X)$.
For $G_Y$ include also the unsmoothed sum up to
$R$, of bounded norm by \eqref{eq:quintblockmean}
summed dyadically since $\sigma>1/2$.
These estimates give \eqref{eq:quintendnorm}
since $(\sigma-1/2)/5>1/22$.

Finally the average of $G_Y Q_R$ has modulus at
least $1/2$ for all large $J$ if both deletions
include the rational primes up to a sufficiently
large fixed $Y$. Indeed repeat the first moment
proof of \eqref{eq:quintverticalimproved} for $G_Y$
with smoothing length $W=J^{3f+1/2}$.
The polynomial contributes $O_\varepsilon(R^{u+\varepsilon})$
in the reflected bound since each term only adds
a linear phase to the oscillatory sum, uniformly
in its frequency. Thus the error tends to zero:
$(3f+1/2)\sigma>3f-1/2+u/5$, leaving room for
small $\eta,\varepsilon$. The direct convolution
has constant term $V(1/W)$ and no terms from two
through $Y$. Its coefficients satisfy the same
divisor estimate as for \eqref{eq:quintshortinverse}
with length $WR$ in the weight. The geometric
average therefore contributes, apart from the constant,
\[
 \ll Y^{-\sigma+\varepsilon}
      +J^{-1}(WR)^{u+\varepsilon}\log(2WR).
\]
The implied constant is independent of $Y$ and
$(3f+7/10)u<1$, proving the assertion.

On the progression $G_Y$ vanishes except possibly
at zeros of the products for $A,B_y,z$. For $A,B_y$
the large inverse proof works with $\mu=1-4fu=3/11$
since $\sigma-1/2>3/11$ and $X\le J^{2f}$.
Their exceptional proportion is thus
$O_\varepsilon(J^{-3/11+\varepsilon})$.
By Cauchy--Schwarz their contribution to the
absolute average of $G_Y Q_R$ is
$O_\varepsilon(J^{1/22-3/22+u/5+\varepsilon})=o(1)$.
On all remaining samples $G_Y Q_R=G_Y(Q_R-L_0)$,
whose absolute average is $O((\log J)^{-1/3})$
by \eqref{eq:quintendnorm}. This contradicts the
lower bound and proves the endpoint assertion.

\paragraph{How many samples must be missing.}
Keep the same order identities for one fixed twist,
and fix $a>0$ and $b\in\mathbf R$. We allow the real
part of $s_j=\sigma+i(b+aj)$ to vary with the block,
but keep it constant within each block. Write
$u_0=2/(11f)$ and fix $0<c<2/(33f)$. Uniformly for
\[
  |u-u_0|\le c\frac{\log\log J}{\log J},
                       \qquad u=1-\sigma ,
\]
there is a constant $C>0$ such that, for large $J$,
\begin{equation}\label{eq:quintmissing}
 \#\{J<j\le2J:\operatorname{Res}_{s=s_j}
             \mathcal D C_{-,\chi}(s)=0\}
 \ \ge\ J^{10/11}\exp(-C\sqrt{\log J\log\log J}).
\end{equation}
In particular a nonzero residue need not be
prescribed in sign or size to obtain this obstruction.

Indeed the estimates of \eqref{eq:quintendnorm}
become
\[
 \|L_0-Q_R\|_2\ll J^{(5fu-1)/2}(\log J)^{-1/3},
 \qquad \|G_Y\|_2\ll J^{(6fu-1)/2}.
\]
These are the long-block bounds before substituting
$u_0$. The short-block errors, the two first moment
inequalities for $W$, and the inequalities for
discarding the zeros of $A,B_y$ all have strict
power margins at $u_0$. They persist on a fixed
small closed neighborhood, using $1-4fu$ in
place of $3/11$ in the exceptional proportion.
All geometric series exponents stay away from
zero, the contour distances from the kernel pole
stay positive, and the first moment cutoff $Y$
can be chosen using the smallest $\sigma$ there.
Thus the same first moment lower bound holds.
The product of the two displayed norms is now
$O((\log J)^{11fc/2-1/3})=o(1)$.

Let $\mathcal E$ denote the indices counted in
\eqref{eq:quintmissing}. At any other index outside
the zeros of $A,B_y,z$, the order calculation
$d=l=m=0$ forces $t\ge1$ as before, without using
constancy of the residue. Hence the preceding
argument gives
\[
       J^{-1}\sum_{j\in\mathcal E}|G_Y(s_j)Q_R(s_j)|
                                              \ge 1/3
\]
for large $J$. To exploit this, put $L=\log J$ and
$U=\exp(B\sqrt{L\log L})$ for a sufficiently large
fixed $B$. We show that $|Q_R|\le U$ except on
a proportion $O(J^{-1/4})$ of samples.

The part up to $U$ is $o(U)$ in absolute value
by the divisor bound, since $u<1/4$ for large $J$.
For each remaining dyadic block $N<n\le2N$,
possibly cut short at $R=J^{1/5}$, take
$k=\lfloor L/\log N\rfloor$. Then
$J^{4/5}\le N^k\le J$ and
$k\le B^{-1}\sqrt{L/\log L}$. The coefficients of
the $k$th power of this block before $n^{-s}$
are bounded by $d_{5fk}(n)$, where $d_m$ counts
ordered factorizations into $m$ positive factors.
For an integer $m\ge1$ we have $d_m(n)^2\le d_{m^2}(n)$:
at each prime a pair of exponent lists with equal
total is realized as row and column sums of a
nonnegative integer matrix by pairing the units
of the two lists. Thus for $Z=2^kN^k$,
\[
 \sum_{n\le Z}d_{5fk}(n)^2
       \le Z(1+\log Z)^{(5fk)^2}
\]
by summing over all but the last factor.
Apply \eqref{eq:quintblockmean} on the $k$ dyadic
intervals from $N^k$ to $Z$ and use Cauchy--Schwarz
to combine them. The mean square of the power is
at most
\[
 \ll_a k(1+2^k\log(2Z))\,2^k
     (N^k)^{1-2\sigma}(1+\log Z)^{(5fk)^2}.
\]
The last factor is at most $J^{50f^2/B^2}$ for
large $J$. Since $2\sigma-1>1/2$, choosing
$50f^2/B^2<1/10$ gives $O(J^{-3/10})$, including
the factors $J^{o(1)}$ by the strict margin.
This bounds the proportion where the block exceeds
one in modulus. Summing over $O(\log J)$ blocks
proves the claim.

The discarded samples contribute at most
$O_\varepsilon(J^{(6fu-1)/2-1/8+u/5+\varepsilon})=o(1)$
to the absolute average by Cauchy--Schwarz and
$|Q_R|\ll_\varepsilon R^{u+\varepsilon}$.
On the rest Cauchy--Schwarz gives
\[
       1\ll U J^{(6fu-1)/2}(|\mathcal E|/J)^{1/2}.
\]
This yields \eqref{eq:quintmissing}, since
$J^{6f(u-u_0)}$ introduces a factor of at most a fixed power
of $\log J$. The twist and the progression
parameters remain fixed throughout.

\paragraph{Zero-free discs at the missing samples.}
In the same range as \eqref{eq:quintmissing} put
$H=J^{(6fu-1)/2}$. There exists a fixed $\kappa>0$
such that at least
$J^{10/11}\exp(-C\sqrt{\log J\log\log J})$
of the closed discs
\begin{equation}\label{eq:quintmissingdiscs}
             |s-s_j|\le r,\qquad
             r=\frac{\kappa}{H\log J},
\end{equation}
with $C$ enlarged if necessary, contain no zero
of any of the four twisted products for
$A,B_y,z,T$. In particular the logarithmic
derivative in \eqref{eq:quintmissing} is regular
throughout these discs. Indeed at each point there
$d=l=m=t=0$, so the two induced orders $a,b$ are
nonnegative with sum zero, giving $d-a=0$. This
allows arbitrary independent complex displacements
of the samples within the stated radii.

To prove this, for a function $F_1$ holomorphic
on the discs of radius $h=1/\log J$ about the
samples, put
\[
       M(F_1)=\sup_{|w|=h}\|F_1(s_j+w)\|_2 .
\]
Cauchy's formula and the triangle inequality for
the block norm give
\[
 \left\|\sup_{|v|\le r}|F_1(s_j+v)-F_1(s_j)|\right\|_2
                       \le \frac{r}{h-r}M(F_1).
\]
Indeed the difference of the two Cauchy kernels
times $h$ has modulus at most $r/(h-r)$ on the
circle. In particular the norm of the supremum of
$|F_1|$ over the smaller discs is at most $2M(F_1)$
for large $J$, since $H\to\infty$.
The estimates above hold on every such translated
progression: the intercept changes by at most $h$,
so the large-height comparisons are uniform, and
a shift of the real part by $h$ changes every
fixed power $J^{c_1u}$ by a bounded factor.
One may enlarge $c$ slightly within its strict
range to cover these circles.

First discard all discs meeting zeros of $A$ or
$B_y$. For either product use
\eqref{eq:quintshortinverse} with $\mu_4=1-4fu$
in place of $\mu$, taking the same inverse length
$J^{\mu_4}$ throughout the circle. The proof applies
since $X\le J^{2f}$, $J^{3\mu_4/2}\le X$, and
the change of real part introduces only a constant.
For the corresponding deleted product $L$ we get
\[
       M(PL-1)\ll_\varepsilon
                   J^{-\mu_4(1/2-u)+\varepsilon}.
\]
A zero anywhere in a smaller disc makes the
supremum of $|PL-1|$ at least one. Thus the
discarded proportion is
$O_\varepsilon(J^{-\mu_4(1-2u)+\varepsilon})$.
Its contribution to the average of $|G_Y Q_R|$
at the centers is $o(1)$ by Cauchy--Schwarz,
since $\mu_4(1-2u)>6fu-1+2u/5$ with a fixed
margin for large $J$. At $u_0$ the left side is
at least $21/121$ and the right side at most $9/55$.

Next $M(G_Y)\ll H$ and $M(Q_R)\ll1$, the latter
by dyadic summation of \eqref{eq:quintblockmean}.
On discs meeting zeros of $G_Y$ the restricted
norm of its center values (putting zero elsewhere)
is therefore $O(\kappa)$ by the difference bound.
They contribute $O(\kappa)$ to the same average.
On discs meeting zeros of $L_0$ the restricted
norm of the center values of $Q_R$ is at most
\[
       2M(Q_R-L_0)+O(\kappa/H)
       \ll J^{(5fu-1)/2}(\log J)^{-1/3}+\kappa/H .
\]
Indeed evaluate the difference at a zero and
bound the variation of $Q_R$ back to the center.
These discs contribute $o(1)+O(\kappa)$ by the
norm product estimate. All constants here can be
taken independent of $0<\kappa\le1$.

Choose $\kappa$ sufficiently small. The first moment
lower bound at the centers leaves an absolute
average at least $1/4$ on the remaining indices,
with normalization still by $J$. The large-value
argument for $Q_R$ and the final Cauchy--Schwarz
estimate in the proof of \eqref{eq:quintmissing}
now give the asserted count. All fixed deletions
are harmless since the discs lie in $\Re s>1/2$
for large $J$.

\paragraph{A simultaneous bound for clusters.}
Keep $h=1/\log J$ and $H$ as above. For at least
$J^{10/11}\exp(-C\sqrt{\log J\log\log J})$
indices the products for $A,B_y$ have no zeros
on $|s-s_j|\le h$, and
\begin{equation}\label{eq:quintcluster}
  \sum_{|w|<h}
   \left|\operatorname{Res}_{s=s_j+w}
             \mathcal D C_{-,\chi}(s)\right|
              \log\frac h{|w|}
      <\log(KH)
\end{equation}
for a fixed $K>1$. The sum includes only nonzero
residues and there is none at the center.
Consequently for every integer $n\ge1$ the closed
disc of radius $h(KH)^{-1/n}$ about such a center
has total absolute residue at most $n-1$.
The weight counts the orders of zeros and poles
of $C_{-,\chi}$, since its logarithmic derivative
has only simple poles. The same indices work for
all $n$.

Indeed the preceding exclusion of zeros of $A,B_y$
contributes $o(1)$ in the average of $|G_Y Q_R|$ even
for discs of radius $h$: apply the supremum
estimate on circles of radius $2h$, which changes
the power bounds only by fixed factors. Set
$F_1=G_Y L_0$. On the original circles
Cauchy--Schwarz gives
\[
 \frac1J\sum_{J<j\le2J}
   \int_0^{2\pi}|F_1(s_j+he^{it})|\frac{dt}{2\pi}
       \le M(G_Y)M(L_0)\ll H ,
\]
since $M(L_0)\le M(Q_R)+M(L_0-Q_R)\ll1$.
At the centers the average of
$|F_1-G_Y Q_R|$ is $o(1)$ by the norm product
bound. This permits us to count the two sets
of zeros together.

Discard a center if $F_1(s_j)=0$ or if
\[
     \sum_{0<|w|<h}\ord_{s_j+w}(F_1)
                      \log(h/|w|)\ge\log(KH),
\]
where only zeros are included. On these indices
the center modulus is at most $(KH)^{-1}$ times
the circle average. To verify this when the center
is nonzero, divide $F_1(s_j+v)$ for each interior
zero $w$, repeated with multiplicity, by
\[
                   \frac{h(v-w)}{h^2-\overline w v}.
\]
The quotient extends holomorphically across the
zeros, has unchanged boundary modulus, and at
zero its modulus increases by the product of
$h/|w|$. Cauchy's formula gives the asserted
inequality. Thus the discarded contribution to
the average of $|G_Y Q_R|$ is $O(1/K)+o(1)$.
Taking $K$ large leaves at least $1/4$ in that
average, so the same large-value and counting
argument as for \eqref{eq:quintmissingdiscs}
gives the stated number of indices.

At any interior point of a retained disc we have
$d=l=0$, $a+b=t$ and $a+m,b+m\ge0$ in the
twisted order identities. Thus $-m\le a\le t+m$,
so $|d-a|\le t+m=\ord(F_1)$ there. This proves
\eqref{eq:quintcluster}. Each unit of absolute
residue within the stated radius contributes at
least $\log(KH)/n$ to its left side, proving the
simultaneous assertion.

\paragraph{Larger neighborhoods for the positive sign.}
Two refinements are possible in the range of
\eqref{eq:quintmissing}. First, for each fixed
$0<r_0<1/(55f)$ all but $O(J^{1-\delta})$
of the centers, for some $\delta>0$, have
\emph{no positive residue} anywhere on
$|s-s_j|\le r_0$. Second, for any fixed integer
$N_0\ge1$ we can select the indices in
\eqref{eq:quintcluster} so that, simultaneously for
$1\le n\le N_0$,
\begin{equation}\label{eq:quintpositivecluster}
 \sum_{|w|\le (K_1 H)^{-1/n}}
 \max\left(0,\operatorname{Res}_{s=s_j+w}
                   \mathcal D C_{-,\chi}(s)\right)
                 \le n-1
\end{equation}
with a fixed $K_1$ depending also on $N_0$.
Only nonzero residues are summed. The second
assertion removes the factor $1/\log J$ in the
radius for these positive clusters. The first
assertion alone would not ensure that the two
sets of indices overlap in the required number.

For the first assertion choose $r_0<r_1<1/(55f)$
and $u_0+r_1<u_*<1/(5f)$. On all circles of
radius $r_1$ about the centers, $1-\Re s\le u_*$
for large $J$. Indeed $1/(5f)-u_0=1/(55f)$.
For each of $A,B_y,z$ apply the proof of
\eqref{eq:quintshortinverse} with a single inverse
length $J^{\mu_*}$, $\mu_*=1-5fu_*$. Its bound
on every translated progression on these circles
is $O_\varepsilon(J^{-\mu_*(1/2-u_*)+\varepsilon})$:
all powers involving $1-\Re s$ in the direct
and reflected estimates are bounded by using
$u_*$, and the real parts lie in a fixed compact
subinterval of $(1/2,1)$. As in the proof of
\eqref{eq:quintmissingdiscs}, Cauchy's formula
bounds the norm of the supremum of $|PL-1|$
on the smaller discs by this estimate times
$r_1/(r_1-r_0)$. A zero of a deleted product
$L$ forces this supremum to be at least one.
Thus any $0<\delta<\mu_*(1-2u_*)$ works by
squaring and summing over the three functions.
The order inequality $d-a\le d+l+m$ proves the
first assertion.

For the second assertion retain the exclusions
of $A,B_y$ on the discs of radius $h$.
There $d-a\le m$, so it suffices to bound
the number of zeros of $L_0$ with multiplicities.
Here we use two different circles to estimate
the two parts of $L_0=Q_R+(L_0-Q_R)$.
Fix $n\le N_0$, write $r=(K_1H)^{-1/n}$ and
suppose $L_0$ has at least $n$ zeros on one of
the closed discs of radius $r$. For large $J$
we have $r<h/2$. Choose $n$ zeros with repetition
according to multiplicity, write $w_i$ for their
offsets from $s_j$, and set $D(v)=\prod_i(v-w_i)$.
For a holomorphic function $B$ put
\[
 I_t(B)=\frac{1}{2\pi i}\int_{|v|=t}
       B(s_j+v)\frac{D(0)}{D(v)}\frac{dv}{v}
       \qquad(t>r).
\]
Since $L_0(s_j+v)/D(v)$ is holomorphic on the
disc of radius $h$, $I_h(L_0)=L_0(s_j)$,
also when $D(0)=0$. Moreover $I_h(Q_R)=I_{t_0}(Q_R)$
for any fixed small $t_0>h$ by contour deformation,
as $Q_R$ is entire. Consequently
\[
 Q_R(s_j)= I_{t_0}(Q_R)+I_h(L_0-Q_R)
                          -(L_0-Q_R)(s_j).
\]
This formula requires no lower bound on the
distances between the zeros.

On either circle $|D(0)/D(v)|\le(r/(t-r))^n$.
Choose $t_0$ so small that $\sigma-t_0$ stays
strictly above $1/2$ by a fixed amount.
On this fixed circle the block norm of $Q_R$
is bounded uniformly by \eqref{eq:quintblockmean}
and geometric summation, since $R=J^{1/5}$.
Taking norms on the indicated indices, with
values set to zero elsewhere, therefore gives
\[
 \|\mathbf1_{\{\text{at least } n\text{ zeros}\}}
                          Q_R(s_j)\|_2
     \ll_{N_0,t_0} (K_1H)^{-1}+M(L_0-Q_R).
\]
Indeed the outer kernel contributes at most
$(2/t_0)^n r^n$ and the inner kernel at most one.
Multiplying by $\|G_Y\|_2\ll H$ shows that the
discarded contribution to the absolute average
of $G_Y Q_R$ is $O_{N_0,t_0}(1/K_1)+o(1)$ even
after summing over $n\le N_0$. Choose $K_1$
large enough to leave at least $1/8$ of absolute
average on the retained indices of the cluster
argument. Its counting step now proves
\eqref{eq:quintpositivecluster} on the same set
as \eqref{eq:quintcluster}, with the stated
lower bound on its size.

\paragraph{All positive cluster sizes at once.}
Fix $\alpha>0$ so small that
$11fc/2+5f\alpha<1/3$, and put
\[
                 r_J=\alpha\frac{\log\log J}{\log J}.
\]
There are constants $\tau>0$ and $K_2>1$ independent
of the cluster size such that the indices of
\eqref{eq:quintcluster} can be chosen to satisfy
\begin{equation}\label{eq:quintpositivebudget}
 \sum_{0<|w|\le r_J}
  \max\left(0,\operatorname{Res}_{s=s_j+w}
                  \mathcal D C_{-,\chi}(s)\right)
       \log\frac{\tau}{|w|}<\log(K_2H).
\end{equation}
Again we sum only over poles, and the center is
regular. Thus for every integer $n\ge1$ the total
positive residue in the closed disc of radius
\[
              \min\{r_J,\tau(K_2H)^{-1/n}\}
\]
is at most $n-1$. On the full disc of radius $r_J$
the total is at most
$(1/22+o(1))\log J/\log\log J$, by dividing by
$\log(\tau/r_J)$ and using
$\log H=(1/22+o(1))\log J$.
For each fixed $N_0$ this also gives
\eqref{eq:quintpositivecluster} by increasing $K_1$.

To prove the claim first exclude zeros of $A,B_y$
up to radius $r_J$ on the retained discs. Use
the short inverse on the circle of radius $2r_J$
with $u+2r_J$ as worst exponent. The strict power
margin in the proof of \eqref{eq:quintmissingdiscs}
persists since $r_J=o(1)$, so the error in the
absolute average is still $o(1)$. On this same
circle the long-block estimate gives
\[
 \sup_{|v|=2r_J}\|(L_0-Q_R)(s_j+v)\|_2
 \ll J^{(5fu-1)/2}(\log J)^{-1/3+5f\alpha}
       =o(1/H).
\]
Indeed replacing $u$ by $u+2r_J$ introduces a factor of at most
$J^{5fr_J}=(\log J)^{5f\alpha}$, with all
short-block margins fixed as before. It is the
product with the norm of $G_Y$ at the centers
that requires the displayed restriction on $\alpha$.

Take $\tau=t_0/2$ with $t_0$ as in the two-circle
argument. At each index where the weighted sum
of the zeros of $L_0$ within radius $r_J$, counted
with multiplicity and weight $\log(\tau/|w|)$,
is at least $\log(K_2H)$, form $D$ from the
entire list of these zeros. A center zero counts
as infinite weight. The list is finite since
$L_0$ is holomorphic nearby and not identically
zero by its Dirichlet series. On $|v|=2r_J$
each factor $|w|/|v-w|$ is at most one. On
$|v|=t_0$ the product is at most
\[
                \prod_w |w|/\tau\le(K_2H)^{-1}.
\]
Thus the same integral identity with inner radius
$2r_J$ bounds the restricted norm of $Q_R$ by
$O((K_2H)^{-1})+o(1/H)$ on all these indices
together. The kernels may depend on the index,
since the bounds hold pointwise before taking
the block norm. There is no summation over list
lengths. The loss in the absolute average is
$O(1/K_2)+o(1)$, so a sufficiently large fixed
$K_2$ leaves a positive lower bound and hence
the same count of indices as before. On the
remaining discs $d=l=0$, so the positive part
of $d-a$ is at most $m$ at every point. This
proves \eqref{eq:quintpositivebudget}.

\paragraph{A fixed radius for both signs.}
The growth of the degree-six function on a
translated progression can be compensated by an
entire factor. For any fixed
$0<r_0<1/(66f)$ the same number of indices as in
\eqref{eq:quintmissing} can be chosen so that
\begin{equation}\label{eq:quintfixedcluster}
 \sum_{0<|w|<r_0}
  \left|\operatorname{Res}_{s=s_j+w}
            \mathcal D C_{-,\chi}(s)\right|
                 \log\frac{r_0}{|w|}<\log(K_3H)
\end{equation}
for a fixed $K_3>1$, with no pole at the center.
As before only poles enter the sum. Consequently,
simultaneously for every $n\ge1$, the total absolute
residue up to radius $r_0(K_3 H)^{-1/n}$ is at most
$n-1$. In particular the zero-free radius for the
four products in \eqref{eq:quintmissingdiscs} can
be taken to be $r_0/(K_3H)$.

First remove the centers with a zero of $A$ or
$B_y$ within $r_0$. We estimate the error explicitly
because the exponent margin with the pointwise
bound on $Q_R$ need not persist on the larger
circle. Choose $r_1$ strictly between $r_0$ and
$1/(66f)$. Use the short inverse on the circle
of radius $r_1$ with $u_*=1/(5f)$ and length
$J^{1-4fu_*}=J^{1/5}$ for these two ranks.
Indeed $u+r_1<u_*$ for large $J$ and
$X\le J^{2f}$. By the same supremum estimate as
for \eqref{eq:quintpositivecluster} the removed
proportion is
\[
   O_\varepsilon(J^{-(1-2u_*)/5+\varepsilon}),
              \qquad (1-2u_*)/5\ge3/25>1/11 .
\]
The indices with $|Q_R|>U$ already contribute
$o(1)$ to the absolute average of $G_Y Q_R$
by the proof of \eqref{eq:quintmissing}. On the
rest the removed contribution is at most
$O_\varepsilon(HU J^{-3/50+\varepsilon})=o(1)$
for sufficiently small $\varepsilon$, since
$H=J^{1/22+o(1)}$ and $U=J^{o(1)}$.

Now write $u_v=u-\Re v$ for $|v|=r_0$. All these
values lie in a fixed compact subinterval of
$(1/(6f),1/(5f))$ for large $J$, since
$u_0-1/(66f)=1/(6f)$ and $u_0+1/(66f)<1/(5f)$.
Uniformly on this circle we have
\[
  \|G_Y(s_j+v)\|_2\ll J^{(6fu_v-1)/2},
             \qquad \|L_0(s_j+v)\|_2\ll1 .
\]
In fact the long blocks in the calculation of
\eqref{eq:quintendnorm} contribute
$O(J^{(D'u_v-1)/2})$ for either degree, dropping
the logarithmic saving for $L_0$. The shorter
direct blocks are bounded by geometric summation
since $2u_v<1/2$, and the shorter reflected blocks
are bounded since
$(5f/2)(1/2-u_v)>1/2$. The bounded change in
intercept does not affect any of these estimates.

Apply the circle argument of \eqref{eq:quintcluster}
to the functions of $v$
\[
        J^{3fv}G_Y(s_j+v)L_0(s_j+v),
        \qquad J^{3fv}=\exp(3fv\log J).
\]
The new factor has no zeros and equals one at
the center. Its modulus on the circle cancels
the variation of the first norm exactly, since
$3f\Re v+(6fu_v-1)/2=(6fu-1)/2$.
Thus the mean of the boundary absolute averages
is $O(H)$ by Cauchy--Schwarz. The center values
still differ from $G_Y Q_R$ by $o(1)$ in absolute
average. Dividing out interior zeros as before
therefore discards with error $O(1/K_3)+o(1)$ all
centers where the weighted zero sum of $G_Y L_0$
is at least $\log(K_3H)$, including all center
zeros. Taking $K_3$ sufficiently large leaves a
positive lower bound for the absolute average
and hence the asserted count. The local estimate
$|d-a|\le t+m$ now holds throughout these discs,
giving \eqref{eq:quintfixedcluster}. The bound on
the zero sum itself proves the final assertion
about all four products.

\paragraph{The limiting circle and its outward variation.}
In \eqref{eq:quintfixedcluster} one can take
\begin{equation}\label{eq:quintlimitingcircle}
              r_0=\frac1{66f}+B(\log J)^{-2/3}
\end{equation}
for any fixed $B\ge0$, allowing $K_3$ to depend on
$B$. The boundary norm need only be controlled in
geometric mean. This matters near the rightmost
point of the circle.

More generally put $d_0=u-1/(6f)$, so
$H=J^{3fd_0}$, and let $r$ range over a fixed
compact subinterval of $(0,1/(55f))$. Define
\[
   E(r)=3f\log J\int_{-\pi}^{\pi}
                   (r\cos t-d_0)_+\frac{dt}{2\pi},
        \qquad x_+=\max(x,0).
\]
For any such $r$, possibly depending on $J$, the
bound \eqref{eq:quintfixedcluster} holds at radius
$r$ with right side $\log(K_3 H)+E(r)$.
The constants are uniform over the interval, while
the selected indices may depend on the radius.

Indeed choose the auxiliary $r_1$ above the interval
and below $1/(55f)$. The exclusion of zeros of
$A,B_y$ still applies since $u+r_1<1/(5f)$ for
large $J$. On the circle $v=r e^{it}$, the same
block calculation with the bounded short sum
retained gives
\[
 \|G_Y(s_j+v)\|_2\ll1+J^{3f(d_0-r\cos t)},\qquad
 \|L_0(s_j+v)\|_2\ll1.
\]
Here $u-\Re v$ stays in a compact subinterval of
$(0,1/(5f))$. Write $F_j(v)=G_Y(s_j+v)L_0(s_j+v)$
and $W(t)=J^{3f(d_0-r\cos t)_+}$. Cauchy--Schwarz
bounds the block average of $|F_j(v)|/W(t)$
uniformly. Also
\[
       \int_{-\pi}^{\pi}\log W(t)\frac{dt}{2\pi}
                            =\log H+E(r).
\]

First avoid zeros on the circle. At a nonzero
center let $S_j=\sum_w\log(r/|w|)$, summed over the
interior zeros $w$ of $F_j$ with multiplicity. Divide
by the disc factors of the proof of
\eqref{eq:quintcluster} at radius $r$. The logarithm
of the modulus of the resulting function is harmonic
on a neighborhood of the closed disc. Its value at
zero is $\log|F_j(0)|+S_j$ and its boundary values
are $\log|F_j(v)|$. The mean value property and
the geometric-arithmetic mean inequality give
\[
 |F_j(0)|e^{S_j}
  \le H e^{E(r)}\int_{-\pi}^{\pi}
                  \frac{|F_j(re^{it})|}{W(t)}\frac{dt}{2\pi}.
\]
The inequality extends to boundary zeros by taking
radii decreasing to $r$ avoiding the finitely many
zero radii nearby. The integrals converge by
continuity, and any boundary zeros contribute
limiting weight zero. Thus centers with
$S_j\ge\log(K_3H)+E(r)$, together with center
zeros, contribute $O(1/K_3)$ in absolute average
of $F_j(0)$. The center replacement and counting
argument of \eqref{eq:quintfixedcluster} is unchanged.

Finally $1-\cos t\ge2t^2/\pi^2$ on $[-\pi,\pi]$.
Hence the positive integrand defining $E(r)$ is
at most $(r-d_0)_+$ and is supported on an arc
of length $O(\sqrt{(r-d_0)_+})$. For
\eqref{eq:quintlimitingcircle} we have
$d_0=1/(66f)+O(\log\log J/\log J)$, so
$E(r_0)\ll (\log J)(r_0-d_0)_+^{3/2}=O_B(1)$.
Absorbing this bounded term into $\log K_3$
proves the assertion.

\paragraph{A weighted estimate on the full vertical strip.}
Put
\[
 x_-=1-1/(5f),\qquad x_+=1-1/(6f),\qquad
 W=x_+-x_-,\qquad \mathcal S=\{s:x_-<\Re s<x_+\}.
\]
For $s_j$ as in \eqref{eq:quintmissing}, write
$z_0=\exp(i\pi(\sigma-x_-)/W)$ and define
\[
 Z(v)=z_0\exp(i\pi v/W),\qquad
 \phi(v)=\frac{Z(v)-z_0}{Z(v)-\overline{z_0}}.
\]
For at least the number of indices in
\eqref{eq:quintmissing}, with $C$ enlarged if needed,
the center is regular and
\begin{equation}\label{eq:quintstripbudget}
 \sum_{s\in\mathcal S}
  \left|\operatorname{Res}_{z=s}\mathcal D C_{-,\chi}(z)\right|
          \log\frac1{|\phi(s-s_j)|}<\log(K_4H)
\end{equation}
for a fixed $K_4$. Here the sum runs over poles
in the whole strip. It gives a bound on every
bounded range of heights at once, with a loss for
poles close to the strip edges or far from the
height of the center.

Indeed $Z$ maps the translated strip bijectively
onto the upper half-plane by polar coordinates.
The fractional linear map then sends it bijectively
to the unit disc, with $\phi(0)=0$. Its inverse
$v=\psi(\zeta)$ satisfies
\[
        Z(v)=\frac{z_0-\zeta\overline{z_0}}{1-\zeta}.
\]
Thus $|\zeta|\le R_J=1-J^{-10}$ implies
$|\Im v|\le(W/\pi)\log(2J^{10})$, by bounding
the modulus of this quotient above and below.
The estimates for translated progressions used
in \eqref{eq:quintfixedcluster} are uniform for
these imaginary shifts: the sampled heights remain
comparable to $J$, and the intercept enters the
polynomial sums only through unit phases.

We first exclude zeros of $A,B_y$ throughout the
part of the strip with these imaginary offsets.
Cover the corresponding closed rectangle by
$O(\log J)$ discs of a sufficiently small fixed
radius $r$, centered in the rectangle. On circles
of radius $2r$ about their centers take
$u_*=1/(5f)+2r$ in the inverse argument for ranks
three and four. Choose $r$ so that these circles
remain in $1/2<\Re s<1$ and
$(1-4fu_*)(1-2u_*)>1/11$, possible by the strict
margin at $r=0$. The covering can be taken identical
in offset coordinates for all indices of the block.
The resulting exceptional proportion is
$O_\varepsilon((\log J)J^{-(1-4fu_*)(1-2u_*)+\varepsilon})$.
Thus the loss in absolute average is $o(1)$ by
the same large-value truncation at $U$.

On $|\zeta|=R_J$ apply the disc argument to
\[
     J^{3f\psi(\zeta)}
     G_Y(s_j+\psi(\zeta))L_0(s_j+\psi(\zeta)).
\]
The boundary absolute averages have block mean
$O(H)$. In fact $u_v=u-\Re v$ now ranges in
$[1/(6f),1/(5f)]$. The long-block estimates in
\eqref{eq:quintendnorm} still give
$O(J^{(6fu_v-1)/2})$ for $G_Y$ and $O(1)$ for
$L_0$, inclusive of both endpoints. The geometric
sums use $u_v>0$ bounded away from zero and
the shorter blocks are uniformly bounded there.
The exponential factor cancels the variation as
before. It follows that on the same number of
selected indices as above the weighted absolute
residue sum for $|\phi|<R_J$ with weights
$\log(R_J/|\phi|)$ is less than $\log(KH)$,
for some fixed $K$. Here we used $|d-a|\le t+m$
inside the rectangle and preservation of orders
by the conformal map.

To pass to the full strip, at every point we have
$|d-a|\le d+t+l+m$, since $a,b\ge-l-m$ and
$a+b=t$. The sum of these four nonnegative orders
in $\mathcal S$ up to absolute height $T$ is
$O((2+T)^2)$. Indeed all are bounded by the zero
counts of the corresponding entire completions
of order one used above, with the pole factors
included for a trivial Hecke character. Removed
factors and archimedean factors are regular and
nonzero here by the bounds at the exceptional
places. For each completion count zeros in a disc
about $2$ of radius $T+3$ by dividing out their
disc factors on the circle of twice that radius.
Each contributes at least $\log 2$ to the logarithm
of the ratio of the maximum there to the nonzero
center modulus, which is $O((2+T)^2)$ by order one.

For $|\Im(s-s_j)|\le J$ the missing weight per
unit of order is at most $-\log R_J=O(J^{-10})$,
also for points outside the smaller disc. This
contributes $O(J^{-8})$ in total. For larger offsets use
\[
  1-|\phi(v)|^2=
   \frac{4\Im Z(v)\Im z_0}{|Z(v)-\overline{z_0}|^2}.
\]
As $|Z(v)|=\exp(-\pi\Im v/W)$, the full weight
is $O(\exp(-\pi|\Im v|/W))$ there. Summing on unit
intervals with the polynomial count gives $o(1)$.
This proves \eqref{eq:quintstripbudget} after a
fixed enlargement of $K$. In particular on every
closed substrip away from both edges this same
identity and $-\log x\ge(1-x^2)/2$ for $0<x\le1$
bound the weight below by a positive constant
times $\exp(-\pi|\Im v|/W)$, since the arguments
of $Z(v)$ and $z_0$ stay away from $0$ and $\pi$.

\paragraph{A sufficient comparison over a sextic field.}
Let $E_0\subset P_0$ be fixed by the normalizer of a
subgroup of order five. This normalizer has order ten,
as seen by taking the even affine permutations of
$\mathbf Z/5$, so $P_0/E_0$ is solvable Galois.
Suppose there is a unitary cusp $\Pi$ over $E_0$ of
type \eqref{eq:infty} for which
\[
 \limsup_{\sigma\downarrow1}
 \frac{10}{L_\sigma}
 \sum_{v\ {\rm split\ in}\ P_0}
 \sum_{u\mid v\ {\rm in}\ E_0}
 \mathbf1_{\{b_u(\Pi)=b_v\}}q_v^{-\sigma}>\frac12 .
\]
Each equality contributes squared modulus four.
All these $u$ split completely in $P_0/E_0$, so
$C_{P_0}(\Pi)>2$. Proposition~\ref{prop:split2}
over $E_0$ gives value four and a match scalar on
$G_{P_0}$. Call its scalar character $\chi$.
At the ten places $w$ over any such $u$, the
Frobenius value of $\chi$ is $b_u(\Pi)/2$ away from
finitely many exceptions. Thus the displayed upper
limit equals $D(\chi)$ and proves descent. The
existence of this sextic cusp with the required
agreement remains an additional hypothesis.

\paragraph{Why the quadratic zero argument does not supply this test.}
Put $B=F_\omega$. No finite extension of $B$ containing
$BP_0$ satisfies \eqref{eq:indmove} over $B$, as required
of the overfield in Theorem~\ref{thm:overfield}.
Indeed $B/F$ is cyclic, so $B\cap P_0=F$ by simplicity
and $\Gal(BP_0/B)=A_5$. Let $G'$ be the group of the
normal closure of such an extension over $B$, and
$H'$ its fixing subgroup. The permutation space on
$G'/H'$ contains the regular representation of $A_5$
by pullback along $G'/H'\to A_5$.

In particular it
contains a nontrivial irreducible constituent inflated
from $A_5$, necessarily of dimension greater than one.
Every inducing subgroup in \eqref{eq:indmove} maps onto
$A_5$, since descending a chain of normal prime-index
steps preserves surjectivity by simplicity. The
constituent therefore stays irreducible on each such
subgroup. It cannot occur in a representation induced
from a character there. Indeed projecting an equivariant
map to the coordinate at the identity coset would give
a map to that character, necessarily zero, and translating
shows every coordinate zero. This contradiction rules
out the required decomposition. It leaves open other
uses of zero estimates over smaller fields.

Take $a=1/2$, $b=1/10$, so $a-b=l$. For $u=a,b$
and $S\subseteq\Gamma$ write
\[
       m_u(S)=u\mu(S),\qquad c_u(S)=(e^u-1)\mu(S).
\]
These are the integrals of $1$ and $e^t$ over
$S\times(0,u)$ with measure $d\mu\,dt$. Suppose
given nonnegative functions $R_u$ on subsets of
$\Gamma$ with
\begin{equation}\label{eq:latsub}
     R_u(S\cap T)+R_u(S\cup T)\le R_u(S)+R_u(T),
\end{equation}
and, for the fibres $D_g$ of $\Gamma\to G$,
\begin{equation}\label{eq:latfibre}
   R_u(H)\ll1,\qquad
   R_u(D_g)\ll\frac{1+\log d_M/[M:\Q]}{|G|}.
\end{equation}

All constants are uniform in the sequence.
For instance one can use nonnegative quantities
$\mathcal E_u$ for which
$\mathcal E_u(S)-m_u(S)c_u(S)$ is submodular
and \eqref{eq:latfibre} holds for $\mathcal E_u$.
Adding $u(e^u-1)\mu(S)$ to this difference gives
nonnegative submodular $R_u\ge\mathcal E_u$ still
satisfying \eqref{eq:latfibre}. We will only need
\begin{equation}\label{eq:latcost}
       R_u(C)\ll_F 1+\log(2d H(f)).
\end{equation}
Indeed the inverse image of the stabilizer is
a union of $|G|/d$ fibres. By submodularity and
nonnegativity its value is at most the sum of their
values. Intersecting with $H$ loses at most another
$R_u(H)$. Apply \eqref{eq:latrd}. Thus one could
assume \eqref{eq:latcost} alone.

\paragraph{The geometric condition.}
For an $F$-subspace $U\subseteq F^D$ let
\[
   L(U)=U\cap\OO_F^D,\qquad
   h(U)=\log\operatorname{covol}L(U)
\]
in its own real span in the archimedean embedding,
using the Euclidean norm from the sum of squared
absolute values over all embeddings. This is a
full lattice by taking an integral basis of $F$
times an $F$-basis of $U$ with denominators cleared,
and using the lattice embedding of the integer
ring \cite[Proposition 4.26, pp.~79--80]{ANT}.
Counting both embeddings of a complex pair
rescales those real coordinates by $\sqrt2$.
Denote
the image of $L(U)$ in $(\OO_F/v)^D$ by $U(v)$.
It has dimension $\dim_F U$. Indeed take basis
columns for $U$ and a nonzero maximal minor with
largest $v$-absolute value. Make its rows an
identity matrix by column operations. All entries
are now integral at $v$ by the ratios of minors.
Clear the remaining denominators by one integer
of $F$ outside $v$. The reductions are independent,
and the vanishing of all larger minors gives the
other bound.

Write $m_u=m_u(C)$ and $c_u=c_u(C)$.
Put $t=X^{-1/2}$ and $Y=Xe^l$. At each index, with
limits taken for that fixed index, we require the
following. Suppose that for arbitrarily
large scaling parameters $B$ one has two
$F$-subspaces $U,V$ of a common $F^D$ with
$U\cap V=0$ and, along a sequence $B\to\infty$,
\begin{align}
      \dim_F U/B&\longrightarrow m_a,
             &\dim_F V/B&\longrightarrow t m_b ,
                                   \label{eq:latrank}\\
   \liminf_B\frac{\dim(U(v)\cap V(v))}B
          &\ge t m_b\theta_v
     &&\text{for good reductions in }\mathcal J .
                                   \label{eq:latcross}
\end{align}
Allow $D$ to vary. Require also
\begin{equation}\label{eq:latcap}
\begin{split}
   \limsup_B\frac{h(U)+h(V)-h(U+V)}B
          \le{}& m_a\,tY c_b+t m_b c_a\\
                &+ R_a(C)+t^2Y R_b(C).
\end{split}
\end{equation}
Translation of the second interval
to $(\log Y,\log Y+b)$ and multiplication of its
indicator by $t$ change $(m_b,c_b)$ to
$(tm_b,tYc_b)$. The first two terms on the right are
the cross terms of the product of the two sums
of the corresponding integrals. The last term uses
quadratic scaling in the indicator and the same
translation factor $Y$ as in $c_b$. These formulas
specify the required bound, independently of how
the spaces are constructed.

\begin{lemma}\label{lem:latopt}
Fix a finite set $\mathcal S$ of primes, numbers
$0\le\theta_v\le1$ on it and $0<\eta\le\lambda$.
Consider sequences as in \eqref{eq:latrank} with
limits $\lambda,\eta$ respectively, with $U\cap V=0$,
and require
$\liminf_B\dim(U(v)\cap V(v))/B\ge\eta\theta_v$
for every $v\in\mathcal S$. Write $D_*$ for the infimum over
such sequences of
\[
    \limsup_B\frac{h(U)+h(V)-h(U+V)}{B\eta}.
\]
Then the infimum is attained by an explicit
sequence, and
\[
           D_*=\sum_{v\in\mathcal S}\theta_v\log q_v .
\]
\end{lemma}

\begin{proof}
Let $L=L(U+V)$ and $L_0=L(U)+L(V)$. This last
sum is direct and $[L:L_0]$ is finite. For any
finite set $\mathcal S$ of primes we have
\begin{equation}\label{eq:latineq}
  \sum_{v\in\mathcal S}\dim(U(v)\cap V(v))\log q_v
    \le\log[L:L_0]\le h(U)+h(V)-h(U+V).
\end{equation}
For the first inequality reduce $L$ modulo all
these primes and then take the quotient at $v$
by $U(v)+V(v)$ in $(U+V)(v)$. The resulting map
onto the product is surjective by multiplying
individual lifts by coefficients for the Chinese
remainder theorem and adding. Its kernel contains
$L_0$. The dimension of each quotient is precisely
the intersection dimension, by preservation of
dimension proved above. For the second inequality
take the union of lattice bases. Its volume is
the product of the first volume and the volume
of the orthogonal projection of the second basis
off the span of the first. The latter volume is
at most the original one, since orthogonal
projection does not increase lengths on any
exterior power, as is seen in an adapted
orthonormal basis.
Dividing \eqref{eq:latineq} by $B\eta$ gives the
lower bound, since $\mathcal S$ is finite.

For $r=\lfloor B\lambda\rfloor$ and
$s'=\lfloor B\eta\rfloor$ put
\[
       \mathfrak a_i=\prod_{\substack{v\in\mathcal S\\
                                  i\le s'\theta_v}} v
                               \qquad(1\le i\le s').
\]
Choose $z_i\in F$ with denominator ideal exactly
$\mathfrak a_i$, that is,
\[
         \OO_F+z_i\OO_F=\mathfrak a_i^{-1}.
\]
For this choose $0\ne b_i\in\mathfrak a_i$.
The integral ideal $(b_i)\mathfrak a_i^{-1}$
contains $(b_i)$, so it equals $(b_i)+(a_i)$
for some $a_i\in\OO_F$. Use $z_i=a_i/b_i$,
taking zero when $\mathfrak a_i=\OO_F$.
Here we used \cite[Corollary~3.15, Theorems~3.20
and~3.29]{ANT} for the integral closure of $\Z$
in the finite separable extension $F/\Q$. In
particular $y\in\OO_F$ has $yz_i$ integral precisely
when $y\in\mathfrak a_i$. Make one choice for each
subset of $\mathcal S$, so there are only finitely
many possible $z_i$ as $B$ varies.

Take $D=r+2s'$ with coordinate basis $e_i$ and
a positive integer $n$ tending to infinity with $B$.
Define
\[
   q_i'=e_{r+i}+n e_{r+s'+i},\qquad
   U=\langle e_1,\ldots,e_r\rangle_F,\qquad
   V=\langle z_i e_i+q_i':1\le i\le s'\rangle_F .
\]
The spaces are disjoint. The lattice of $U+V$ has
integer-ring basis $e_1,\ldots,e_r,q_1',\ldots,q_{s'}'$
by reading the first $r+s'$ coordinates. The lattice of
$V$ consists of the indicated generators with
coefficients in $\mathfrak a_i$ respectively.
Locally at $v\mid\mathfrak a_i$ a generator of the
localized ideal has valuation one and $z_i$ has
valuation minus one. The resulting reduced line
is therefore spanned by $e_i$. At the other primes
the coefficient of $e_{r+i}$ can be a unit. Thus
$\dim(U(v)\cap V(v))=\lfloor s'\theta_v\rfloor$
for each $v\in\mathcal S$.

The extra coordinates containing $n$ change no
denominator. They make the two spaces approach
orthogonality. More explicitly, the covolume of
$\mathfrak a_i$ is $N\mathfrak a_i$ times that of
$\OO_F$ by the index, and in the height difference
all factors for $\OO_F$ cancel. Comparing the lengths
of $z_i e_i+q_i'$ and $q_i'$ separately at every
embedding gives
\[
 h(U)+h(V)-h(U+V)
   =\sum_{i=1}^{s'}\left(\log N\mathfrak a_i+
      \frac12\sum_\sigma\log\left(1+
                   \frac{|\sigma z_i|^2}{1+n^2}\right)\right).
\]
Both embeddings of a complex pair are counted,
since scaling a complex line scales areas by the
square of the length multiplier. The second term
in parentheses is $o(1)$ uniformly in $i$ for
this fixed $\mathcal S$. Now
$\sum_i\log N\mathfrak a_i=
\sum_{v\in\mathcal S}\lfloor s'\theta_v\rfloor\log q_v$
by the Chinese remainder theorem. Division by
$B\eta$ proves attainment.
\end{proof}

In particular take $\mathcal S$ to be the good
reductions in $\mathcal J$, $\lambda=m_a$,
$\eta=tm_b$. For the very same bounds the geometric
condition is equivalent to the single inequality
\begin{equation}\label{eq:latweighted}
     \sum_{v\in\mathcal S}\theta_v\log q_v
       \le m_aY c_b/m_b+c_a+
                   \frac{R_a(C)+t^2Y R_b(C)}{tm_b}.
\end{equation}
Indeed divide \eqref{eq:latcap} by $tm_b$ and
use both directions of Lemma~\ref{lem:latopt},
including attainment at equality.

\begin{theorem}\label{thm:latmix}
With the fixed compact data and assumptions on
$\pi$ at the start of this subsection, $\pi$ has
a match if and only if there is a sequence satisfying
\eqref{eq:latheight} and \eqref{eq:latmany} with
subspaces satisfying \eqref{eq:latrank}--\eqref{eq:latcap}
and bounds as in \eqref{eq:latcost}. The implication
to a match also holds with the more structured
bounds \eqref{eq:latsub}--\eqref{eq:latfibre},
and in the converse one may use those bounds.
Moreover every sequence satisfying this criterion
satisfies $j=d$ eventually. For every sufficiently
late index each field $F(x)$ generated by a root
of $f$ contains the field cut out by the match.
\end{theorem}

\begin{proof}
By \eqref{eq:latweighted} and \eqref{eq:latcost},
\[
    \sum_{v\in\mathcal S}\theta_v\log q_v
       \le C_0\frac Xj+O\left(\frac1j+
                          j\sqrt X\log(2dH(f))\right),
       \qquad C_0=a e^l\frac{e^b-1}b<4/5 .
\]
Here $e^{2/5}<3/2$ and $e^{1/10}-1<0.106$ by
bounding the exponential tails starting at degree
two by geometric sums. By \eqref{eq:latindex}
and \eqref{eq:latheight}, multiplication by $d/X$
now gives
\[
     X^{-1}\sum_{v\in\mathcal S\cap A}r_f(v)\log q_v
              \le C_0 d/j+o(1).
\]
On the other hand Lemma~\ref{lem:fixedinterval},
\eqref{eq:latbad} and \eqref{eq:latmany} give a
lower bound $e^l-1-o(1)$. This exceeds $2/5$ for
large indices. But $j/d$ is a positive integer,
the index of $C$ in the stabilizer of $x$.
Thus $j=d$ eventually, forcing $\rho(\ker p)=1$
by \eqref{eq:latindex}. The desired match $r$
follows by the factorization in
Subsection~\ref{ssec:overlap}. For each of these
indices the entire stabilizer belongs to $H$.
Its inverse image in $K$ is $p^{-1}(G_{F(x)})$,
so surjectivity of $p$ gives $G_{F(x)}\subseteq\ker r$.
All other root fields enjoy the same containment
of the fixed field of $\ker r$, by normality.

Conversely a match gives $N=p^{-1}(G_M)$ with
$M/F$ Galois of degree $m$, as in the proof of
Theorem~\ref{thm:overlap}. Use the minimal
polynomial of one fixed integral primitive element.
Then $j=m$, and the two polynomial conditions hold
for all sufficiently large $P$. For these good
reductions $\theta_v=\mathbf1_A(v)$. The left
side of \eqref{eq:latweighted} is therefore
$(e^l-1+o(1))X/m$ by Lemma~\ref{lem:fixedinterval}.
Since $e^l-1<1/2<C_0$, this gives
\eqref{eq:latweighted} with both bounds zero.
Now apply Lemma~\ref{lem:latopt}.
\end{proof}

The graph construction exhibits the arithmetic
content of the geometric condition. It leaves open
the simultaneous control of the reductions and
heights in \eqref{eq:latcross}--\eqref{eq:latcap}
from a general eigenform. In particular, estimating
only the fibres of the Galois quotient does not give
the required comparison at their intersections
with $H$.

\subsection{Two partitions and reductions to prescribed depths}
\label{ssec:twopart}
\sectionopening{In this subsection, we separate two partitions in the lattice criterion. Theorem~\ref{thm:twopart} uses the field bound $dL_E=o(\sqrt X)$ in \eqref{eq:cellfield}.}

We sharpen the preceding estimate in two ways. We
compare reductions on the two families of cosets
separately, and allow prime powers and real average
depths. An index of lattices measures any extra
intersections formed on reduction. We also obtain
a bound involving the discriminant of a field
generated by one root, without passing to the
discriminant of its normal closure.

\paragraph{A determinant inequality.}
Use the height $h$ and saturated lattice $L$ above.
Write $U[v^n]$ for the image of $L(U)$ modulo
$v^n$ in the ambient free module. Use the zero
module for $n=0$. Put $\ell_v(A)=\log|A|/\log q_v$
for a finite module killed by a power of $v$.
For every $n$,
\[
             \ell_v(U[v^n])=n\dim_F U.
\]
Indeed the basis with an identity minor used above
identifies the local lattice with a free direct
summand. Localization does not change the reduction,
since each denominator outside $v$ is invertible
modulo $v^n$.

For arbitrary subspaces $U,V$ and integers $n_v\ge0$
at finitely many $v$ we have
\begin{equation}\label{eq:powerloss}
 \begin{split}
 &\sum_v \big(\ell_v(U[v^{n_v}]\cap V[v^{n_v}])
                   -n_v\dim_F(U\cap V)\big)\log q_v\\
 &\hspace{18mm}\le h(U)+h(V)-h(U+V)-h(U\cap V).
 \end{split}
\end{equation}
Each summand is nonnegative since the intersection
of the reductions contains the reduction of the intersection.
The calculation of the quotient of $(U+V)[v^{n_v}]$
by the sum of the two reductions follows by additivity
of $\ell_v$ and gives the indicated difference.
As in \eqref{eq:latineq}, the Chinese remainder theorem
bounds the weighted sum by the log index of
$L(U)+L(V)$ in $L(U+V)$. For the volume calculation
take a lattice basis of $L(U\cap V)$ and extend it
to bases of $L(U)$ and $L(V)$ over $\Z$. The
extensions exist since the quotients are finitely
generated torsion-free abelian groups. Use the common
basis just once in the basis of the sum and project
the remaining vectors orthogonally off the common
span. Bounding the volume of the two projected
lists together by the product of their volumes
proves \eqref{eq:powerloss}. Put $h(0)=0$.

Take two partitions $\mathcal R,\mathcal D$ of a
finite set, with $m$ rows and $d$ columns. Write
$\mathcal C$ for the $j$ nonempty intersections
or cells. Choose subspaces $U_i,V_i$ for $i\in\mathcal C$
whose total sum is direct over $F$. For any union
$A$ of cells take the sums $U_A,V_A$ over its cells,
writing $U,V$ for the full sums. For either partition put
\[
    \Delta_{\mathcal P}=
        \sum_{A\in\mathcal P}\big(h(U_A)+h(V_A)\big)-h(U)-h(V).
\]
These are nonnegative by \eqref{eq:powerloss}. Define
\begin{equation}\label{eq:twopartcost}
 \begin{split}
 \mathcal B={}&h(U)+h(V)-\sum_{i\in\mathcal C}h(U_i+V_i)\\
    &+\min\{\Delta_{\mathcal R}+m\Delta_{\mathcal D},
                 \Delta_{\mathcal D}+d\Delta_{\mathcal R}\}.
 \end{split}
\end{equation}

At each of finitely many primes $v$ choose a
permutation $\sigma_v$ preserving both partitions
as families. Require, for each row or column $A$
fixed as a set by $\sigma_v$,
\begin{equation}\label{eq:twopartred}
                   V_A[v^{n_v}]\subseteq U_A[v^{n_v}].
\end{equation}
We impose no condition directly on the cells.

\begin{proposition}\label{prop:twopart}
Under \eqref{eq:twopartred},
\begin{equation}\label{eq:twopartineq}
       \sum_v n_v \log q_v
                  \sum_{\sigma_v i=i}\dim_F V_i
                                 \le \mathcal B.
\end{equation}
For any fixed positive integers $r\ge s$ this lower
bound is the exact infimum of $\mathcal B$ when
$\dim U_i=r$, $\dim V_i=s$ at each cell, allowing
arbitrary ambient dimension.
\end{proposition}

\begin{proof}
Fix a row $R$ and adjoin all columns $D$ one at a time.
At each step the sum $W$ of $U_R$ and the previously
adjoined $U$-spaces of columns intersects $U_D$ in
exactly $U_{R\cap D}$ by directness. Apply
\eqref{eq:powerloss} to $W,U_D$. On reduction the
intersection contains $U_R[v^{n_v}]\cap U_D[v^{n_v}]$.
For nonempty $i=R\cap D$ put
\[
        e_{v,i}=\ell_v(U_R[v^{n_v}]\cap U_D[v^{n_v}])
                                        -n_v\dim_F U_i .
\]
Dropping the bounds of empty intersections, summing
over successive columns and then over the rows gives
\[
 \begin{split}
  \sum_{v,i} e_{v,i}\log q_v
    \le{}&\sum_R h(U_R)
            +m\left(\sum_D h(U_D)-h(U)\right)
                      -\sum_i h(U_i).
 \end{split}
\]
Indeed the heights of the intermediate sums telescope,
ending at $h(U)$ in every row. Use the same inequality
for $V$ with zero left hand side.

When $\sigma_v i=i$, both its row and its column
are fixed. Therefore $V_i[v^{n_v}]$ lies in the
intersection defining $e_{v,i}$. Its image modulo
$U_i[v^{n_v}]$ has length at most $e_{v,i}$.
It follows that
\[
       n_v\dim_F V_i\le e_{v,i}
             +\ell_v(U_i[v^{n_v}]\cap V_i[v^{n_v}]).
\]
Apply \eqref{eq:powerloss} to each pair $U_i,V_i$.
Addition cancels the individual heights of the cells
and gives \eqref{eq:twopartineq} with the first choice
in the minimum. Interchanging the partitions gives
the other choice.

For the infimum, give each cell $i$ a block of $r$
distinct coordinate vectors $e_{i,k}$ spanning
$U_i$, and two further disjoint blocks of size $s$
with vectors $e'_{i,k},e''_{i,k}$. All blocks are
disjoint across cells as well. For each pair of
cells $h,i$ choose $z_{hi}\in F$ with exact
denominator ideal
\[
                  \prod_{\sigma_v i=h} v^{n_v}
\]
as in Lemma~\ref{lem:latopt}. For an integer $N$
tending to infinity let $V_i$ be spanned by
\[
             e'_{i,k}+N e''_{i,k}
                 +\sum_h z_{hi} e_{h,k}
                       \qquad(1\le k\le s).
\]
Both the directness and the dimensions follow from
the primed coordinates.

Put $\mathfrak a=\prod_v v^{n_v}$. At each prime
of positive depth the entries of the matrix
$(z_{hi})$ of valuation $-n_v$ form a permutation
matrix in their positions, with all other entries
integral locally. The primed coordinates force
integral coefficients for a vector of $L(V_A)$.
The leading entries then force each coefficient
to be in $\mathfrak a$, since no other summand in
the same row can contribute a denominator there.
Conversely this suffices. Locally multiply the
displayed basis by a uniformizer to power $n_v$.
Its reduction modulo $v^{n_v}$ consists of unit
multiples of $e_{\sigma_v i,k}$. Thus
\eqref{eq:twopartred} holds. For $L(U_i+V_i)$,
subtract $z_{ii} e_{i,k}$ from each displayed
basis vector first. The coefficient ideal of
the modified vectors is now
$\mathfrak a_i=\prod_{\sigma_v i\ne i} v^{n_v}$,
with free integral coordinates in $U_i$.

Write $c_F=\log\operatorname{covol}\OO_F$ in the
same Euclidean convention and
$L_N=[F:\Q]\log(1+N^2)/2$. For a union $A$ of
$n$ cells,
\[
 \begin{split}
 h(U_A)&=nr c_F,\\
 h(V_A)&=ns\big(c_F+L_N+\log\mathrm N\mathfrak a\big)+o(1),\\
 h(U_i+V_i)&=r c_F+s\big(c_F+L_N+
                              \log\mathrm N\mathfrak a_i\big)+o(1).
 \end{split}
\]
In fact dividing the displayed graph vectors by
$\sqrt{1+N^2}$ gives lists converging at every
embedding to orthonormal coordinate vectors.
Their volume ratios tend to one, and the ideal
restrictions multiply volumes by the indicated
norms. Hence both $\Delta$ terms tend to zero
and the remaining difference tends to
$s\sum_i\log\mathrm N(\mathfrak a\mathfrak a_i^{-1})$,
the left hand side of \eqref{eq:twopartineq}.
\end{proof}

\paragraph{Real depths.}
At a fixed set of primes take any numbers $w_v\ge0$
and choose $0<\eta\le\lambda$. Use finite lists
of the preceding systems, indexed by $k$, allowing
the depths $n_{v,k}$ to vary with $k$ and holding
the permutations fixed. Write $\mathcal B_{\rm tot}$
for the sum of \eqref{eq:twopartcost} over the list.
For $B\to\infty$ require at every cell $i$
\begin{equation}\label{eq:cellranks}
 \begin{split}
  B^{-1}\sum_k\dim U_{i,k}&\longrightarrow\lambda/j,\qquad
  B^{-1}\sum_k\dim V_{i,k}\longrightarrow\eta/j,\\
  B^{-1}\sum_k n_{v,k}\dim V_{i,k}
                               &\longrightarrow w_v\eta/j .
 \end{split}
\end{equation}
Then for $\theta_v=j^{-1}\#\{i:\sigma_v i=i\}$
\begin{equation}\label{eq:cellopt}
   \inf\limsup_{B\to\infty}\frac{\mathcal B_{\rm tot}}B
                   =\eta\sum_v w_v\theta_v\log q_v .
\end{equation}
The lower bound follows from \eqref{eq:twopartineq}.
For the other direction use $\lfloor B\eta/j\rfloor$
systems of rank one for $V_i$, distributing the
$\lfloor B\lambda/j\rfloor$ dimensions for $U_i$
among them in positive integers for large $B$.
Take $n_{v,k}$ equal to $\lfloor w_v\rfloor$ or
$\lceil w_v\rceil$ in proportions giving limiting
average $w_v$, independently at each prime. Use
the construction just given in every system, with
total error less than one for each $B$. This
also proves attainment in \eqref{eq:cellopt}.

\paragraph{The field and the two partitions.}
Return to $\Gamma,H,C$ of \eqref{eq:latindex}.
Write $J$ for the inverse image in $\Gamma$ of
the stabilizer of the root $x$, so $[\Gamma:J]=d$
and $C=H\cap J$. Take rows $Hg$ and columns $Jg$
in $\Gamma$. Their nonempty intersections are
the right cosets $Cg$. For each good reduction
in $\mathcal J$ use as $\sigma_v$ right multiplication
by the inverse of the Frobenius element in $\Gamma$. Its fixed
cells have proportion $\theta_v$ by \eqref{eq:latindex}.
Indeed $Cg$ is fixed precisely when conjugation by
$g$ sends the Frobenius element into $C$. This argument allows
any choice of conjugate of the Frobenius element.

Write $E=F(x)$, $L_E=1+\log\operatorname{rd}(E)$,
$\operatorname{rd}(E)=d_E^{1/[E:\Q]}$ for the
absolute root discriminant. Retain $a,b,l,t,X,Y$
from the preceding subsection. Use all good reductions
in $\mathcal J$, and put
\[
     w_v=\frac{19Y}{20q_v},\qquad
     \lambda=a,\quad \eta=t b,\quad
     A_0=e^a-1,\quad D_0=tY(e^b-1).
\]

\begin{theorem}\label{thm:twopart}
Under the fixed hypotheses on $\pi$ and the compact
data of Theorem~\ref{thm:latmix}, a match exists
if and only if there is a sequence of irreducible
polynomials as there satisfying \eqref{eq:latmany},
with $o(\#\mathcal J)$ bad reductions in $\mathcal J$,
\begin{equation}\label{eq:cellfield}
                    d L_E=o(\sqrt X),
\end{equation}
and with systems satisfying \eqref{eq:twopartred},
\eqref{eq:cellranks} and
\begin{equation}\label{eq:cellcap}
  \limsup_{B\to\infty}\mathcal B_{\rm tot}/B
            \le (\lambda D_0+\eta A_0)/j + O(L_E).
\end{equation}
The $O$-constant is uniform along the sequence.
For any such sequence, $j=d$ eventually and every
sufficiently late root field contains the field
cut out by the match. The two conditions on bad
reduction and discriminant follow from
$d\log(2dH(f))=o(\sqrt X)$.
\end{theorem}

\begin{proof}
By \eqref{eq:cellopt} and \eqref{eq:cellcap},
\begin{equation}\label{eq:cellweight}
 \sum_{v\in\mathcal S}\theta_v\frac{\log q_v}{q_v}
   \le \frac{20a(e^b-1)}{19b j}
                      +O\left(\frac{L_E}{\sqrt X}\right)
   \le \frac{3}{5j}+O\left(\frac{L_E}{\sqrt X}\right).
\end{equation}
Here $\mathcal S$ is the set of good reductions,
and $e^{1/10}-1<0.106$. On multiplying by $d$,
the left hand side becomes the weighted sum of
$r_f(v)$ over $A\cap\mathcal S$. Its lower limit
is at least $2/5$. In fact Lemma~\ref{lem:fixedinterval}
gives density $1/m$ for $A$ on every fixed
subinterval in the logarithmic variable. For
$[\log X+c,\log X+c']$ the ordinary count is
$(e^{c'}-e^c+o(1))X/\log X$ by the prime ideal
asymptotic used there. Summing upper and lower
step approximations to $e^{-c}$ gives total weight
$l/m+o(1)$ on $A\cap\mathcal J$. The two omitted
sets have weight $o(1)$ and all retained counts on
$A$ are at least $m$ after those omissions.
By \eqref{eq:cellfield} the multiplied error tends
to zero. If $j/d\ge2$ the upper bound would be at
most $3/10+o(1)$, a contradiction. The conclusion
follows as in Theorem~\ref{thm:latmix}.

Conversely choose the same fixed polynomial from a
match as in that theorem. Then $j=d=m$ and the
weighted sum on the left of \eqref{eq:cellweight}
is $(2/5+o(1))/j$. Since $20a(e^b-1)/(19b)>1/2$,
the first bound of \eqref{eq:cellweight} has
a positive margin even without its error term. Apply the
attainment in \eqref{eq:cellopt} to get the required
systems and \eqref{eq:cellcap}.

Finally the basis of integral elements of
$F(x)$ over $F$ constructed before \eqref{eq:smallsubdisc}
gives $L_E\ll_F\log(2dH(f))$ by the determinant
estimate there, using just this one field. For
bad reductions apply the resultant bound in
\eqref{eq:latbad}.
\end{proof}

\paragraph{Sufficient height estimates.}
The following control of the two separate
partitions suffices. Sum heights over the systems
at index $B$ and divide by $B$, writing
$\mathfrak h(W)$ for this quantity with $W$ any
one of the indicated spaces. Fix a common $w\ge1$.
Suppose that, up to errors tending to zero as
$B\to\infty$ at the fixed polynomial,
\begin{align}
 \mathfrak h(U)+\mathfrak h(V)
         &\ge (w-\lambda)A_0+(w-\eta)D_0,\label{eq:cellbase}\\
 \sum_{i\in\mathcal C}\mathfrak h(U_i+V_i)
         &\ge \left(w-\frac{\lambda+\eta}{j}\right)(A_0+D_0).
                                                \label{eq:celljoint}
\end{align}
For $\mathcal P=\mathcal R,\mathcal D$ respectively,
write $n=m,d$ and $L_{\mathcal P}=1,L_E$. Require
the upper estimates
\begin{equation}\label{eq:cellmarg}
 \sum_{Q\in\mathcal P}
       \big(\mathfrak h(U_Q)+\mathfrak h(V_Q)\big)
     \le (w-\lambda/n)A_0+(w-\eta/n)D_0+O(L_{\mathcal P}).
\end{equation}
Then \eqref{eq:cellcap} follows. Indeed
$\lambda A_0+\eta D_0=O(1)$ since $t^2Y=e^l$.
Thus \eqref{eq:cellbase} and \eqref{eq:cellmarg}
bound the normalized sums of $\Delta_{\mathcal P}$
by $O(L_{\mathcal P})$. Use \eqref{eq:cellmarg}
for the rows to bound $\mathfrak h(U)+\mathfrak h(V)$
above, since their defect is nonnegative.
Subtract \eqref{eq:celljoint}. All terms with $w$
cancel and the result is at most
$(\lambda D_0+\eta A_0)/j+O(1)$, as required
since $m$ is fixed. No choice of normalization
adding a fixed multiple of the dimension to $h$
changes \eqref{eq:twopartcost}.

This formulation isolates a remaining estimate.
The individual upper bounds concern only the rows
and the columns. The lower bound
\eqref{eq:celljoint} for the sums of two spaces at
each cell is still a joint hypothesis. It is not
a consequence here of the two separate upper bounds.
The use of the row and column reductions also
requires these spaces to belong to the same direct
sum before reduction.

\paragraph{Counting in rectangles.}
In the present coset setting the loss
$m\Delta_{\mathcal D}$ in \eqref{eq:twopartcost}
can be reduced. Let $\mathcal T$ be the partition
into right cosets of $HJ$, a subgroup since $H$ is
normal. Inside each block there are $j/d$ rows and
$j/m$ columns, and every such row meets every such
column. Indeed one has $HJ=JH$ and
$[HJ:H]=[J:C]$, $[HJ:J]=[H:C]$. One may use the
following expression in place of the minimum
in \eqref{eq:twopartcost}:
\[
   \min\left\{\Delta_{\mathcal R}
          +\tfrac jd(\Delta_{\mathcal D}-\Delta_{\mathcal T}),
     \ \Delta_{\mathcal D}
          +\tfrac jm(\Delta_{\mathcal R}-\Delta_{\mathcal T})\right\}.
\]
To prove the first bound apply the row-first
inequality separately to each block. Summing
the full-space terms of the blocks adds
$\Delta_{\mathcal T}$ to $h(U)+h(V)$. The row and
column defects within the blocks add to the original
defects minus $\Delta_{\mathcal T}$, giving the
stated formula. The second bound follows by reversal.
The infimum stays unchanged since all these defects
tend to zero in the graph construction.

\paragraph{Calibrating the separate heights.}
In fact the graphs realize the two separate estimates
\eqref{eq:cellbase} and \eqref{eq:cellmarg} for
\emph{every} collection of the permutations in
the prime interval. We give the calculation to see
the precision needed for \eqref{eq:celljoint}.
Use normalized heights
$\bar h(W)=h(W)-(\dim_F W)c_F$ and use $\mathfrak h$
with this convention. Take $w=1$. In each rank-one
system for $V$ in the proof of \eqref{eq:cellopt},
suppress the system index and put
\[
                  M_0=\sum_v n_v\log q_v,\qquad
           Z_0=(A_0+D_0)/\eta .
\]
Since $n_v\le2$, the prime ideal asymptotic gives
$M_0\le(2(e^l-1)+o(1))X$. On the other hand
$Z_0\ge Y(e^b-1)/b>Y$, and $2(e^l-1)<1$.
Choose
\[
      N=\left\lceil\exp((Z_0-M_0)/[F:\Q])\right\rceil .
\]
This is at least $\exp(cX)$ for a fixed $c>0$ and
$L_N=Z_0-M_0+O(e^{-cX})$, with $L_N$ as in the
proof of Proposition~\ref{prop:twopart}. By subtracting
an element of $\OO_F$ from each $z_{hi}$ we can
bound all its conjugates by a constant depending
only on $F$, using a bounded fundamental domain
of the integer lattice. This preserves the exact
denominator condition.

For any two collections of cells $P,Q$ we have
\begin{equation}\label{eq:graphflags}
 \begin{split}
    \bar h(U_P+V_Q)
       ={}&|Q|L_N+\sum_v n_v\log q_v\,
                   \#\{i\in Q:\sigma_v i\notin P\}\\
          &+O_F(j |Q|/N^2).
 \end{split}
\end{equation}
Indeed remove the $U_P$-coordinates from the graph
vectors. At $v$ the remaining entries of negative
valuation still have distinct row positions. This
gives exactly the displayed index contribution.
At an embedding, let $Z$ be the remaining matrix
of their graph coordinates. After extracting the
factor $\sqrt{1+N^2}$ from each vector the Gram
matrix is $1+Z^*Z/(1+N^2)$. Its log determinant
lies between zero and $\tr(Z^*Z)/(1+N^2)$ by
diagonalization and $\log(1+t)\le t$ for $t\ge0$.
This proves the error estimate.

For $P=\varnothing$ the result is
$|Q|Z_0+O_F(j|Q|e^{-cX})$. All normalized $U$-heights
are zero. Consequently for the whole space and
for either partition, after summing and dividing
by $B$, the separate heights tend to
$A_0+D_0+O_F(e^{-c'X})$ for some $c'>0$. Here
$j\le md$ grows at most polynomially in $X$
by \eqref{eq:cellfield}. Limits exist if the
proportions of the depth patterns converge,
which we may ensure by using the product of the
specified probabilities on the finite set of
patterns and rounding their counts. Thus
\eqref{eq:cellbase} and \eqref{eq:cellmarg} hold
for all large indices since $\lambda A_0>0$
is fixed and $\eta D_0$ is bounded. In contrast,
by \eqref{eq:graphflags} the sum of the joint
heights has limit
\begin{equation}\label{eq:graphmixed}
            A_0+D_0-\eta\sum_v w_v\theta_v\log q_v
                                           +O_F(e^{-c'X}).
\end{equation}
In particular, up to an allowed $O(L_E)$ loss
in \eqref{eq:celljoint}, the missing lower bound
on these graphs is equivalent to the first
inequality of \eqref{eq:cellweight}. Indeed
$\lambda A_0+\eta D_0=O(1)$ and
$\eta Y\asymp\sqrt X$. This calculation also
shows that a choice of different scalar heights
alone cannot supply the missing prime estimate.

There is an obstruction even among sequences of group elements
which are equidistributed on every fixed quotient.
Use the example of Theorem~\ref{thm:blocks} below,
with a slowly growing height bound, and take
the degree-$120$ polynomial from the regular action
on an interval contained in each successive block.
Here $m=d=120$, but $j=120^2$, since the fixed
compact group is a direct product and the polynomial
uses the Galois projection. All primes of the interval
have good reduction for the polynomial. At primes
of $A$ every cell is fixed, and at the others none
is fixed. Natural equidistribution in that example
gives weighted sum $(l+o(1))/120$ on the left of
\eqref{eq:cellweight}.

For instance take the height
bound at block index $n$ to be $n+2$, so that
\eqref{eq:cellfield} holds. The right hand side
would be at most $3/(5\cdot120^2)+o(1)$.
Thus the separate heights and all the reductions,
even with all permutations prescribed, do not imply
\eqref{eq:celljoint} for these data. This example
makes no assertion of automorphy.

\paragraph{What can still be imposed on the example.}
One may even require a height lower bound for
every pair of sets read from the separate
projections. To see this, use fresh disjoint
coordinates to replace $e_{i,k}$ everywhere,
including in the graph vectors, by
$e_{i,k}+r_0 e'''_{i,k}$ for a fixed positive integer
$r_0$. Choose $r_0$ with
\[
          L_{r_0}=[F:\Q]\log(1+r_0^2)/2>A_0/\lambda .
\]
The first coordinate still enforces the denominator
conditions, and all modular inclusions are preserved.
The right hand side of \eqref{eq:graphflags} acquires
the summand $\dim U_P\,L_{r_0}$, since the tilted
vectors are mutually orthogonal and the remaining
matrix norm bound changes by only a fixed factor.
All upper estimates \eqref{eq:cellmarg} persist with
an extra $O(1)$, and the joint criterion still fails.

Choose $P,Q$ each independently a union of rows
or a union of columns. Put $p=|P|/j$, $q=|Q|/j$
in terms of cell counts. In the example, identify
the cells with the direct product of the two
regular sets of order $120$. We have
\begin{equation}\label{eq:graphsep}
 \sum_{v\in\mathcal S}\frac{\log q_v}{q_v}
       \frac{\#\{i\in Q:\sigma_v i\in P\}}j
                         =l p q+o(1)
\end{equation}
if representatives of each Frobenius element are chosen so
that both individual permutations use equidistributed
group elements. We make this choice as follows.
The two Frobenius readings have the same conjugacy
class in the two copies of the binary group.
They can be conjugated independently in the direct
product. On an interval, within each class, distribute
the representatives cyclically among the elements
of that class in order of increasing prime norm.
The difference between their weighted totals is
$O(P_0 e^{-P_0})$ by monotonicity of $(\log x)/x$,
where $P_0=\log X$. The weighted total of the class
is $l$ times its uniform proportion plus $o(1)$,
as follows from the natural averages in
Theorem~\ref{thm:blocks}. Thus for sets from the
same projection \eqref{eq:graphsep} follows by
transitivity of the regular action. For sets from
different projections the fraction is exactly
$p q$ at every prime by the direct product.
The error is uniform since there are only finitely
many choices after these identifications.

Consequently all such pairs satisfy, in the limit
in $B$ and for sufficiently late intervals,
\begin{equation}\label{eq:graphallmarg}
        \mathfrak h(U_P+V_Q)\ \ge\
              (1-\lambda p-\eta q)(pA_0+qD_0).
\end{equation}
Indeed their limiting height is
\[
    \lambda pL_{r_0}+q(A_0+D_0)
                  -\eta(19Y/20)(l p q+o(1))+O(e^{-c'X}).
\]
For $p q>0$ the loss is strictly smaller than
$\lambda p q D_0$ for large $X$, because
$19l/20<\lambda(e^b-1)/b$. For $p q=0$ the loss
vanishes exactly, and the separate heights give
the assertion, also for the two empty sets.
In particular \eqref{eq:graphallmarg} includes
the two separate lower estimates for pure spaces.
It does not extend to all single cells, since
summing it for $P=Q=\{i\}$ would give
\eqref{eq:celljoint}.

\subsection{An inequality for all subspaces in each separate partition}
\label{ssec:margslope}
\sectionopening{In this subsection, we examine which inequalities survive if we consider only unions of rows or only unions of columns. Proposition~\ref{prop:margslope} treats all subspaces in each separate partition.}

The preceding obstruction persists if a lower
bound is imposed on the height of \emph{every}
rational subspace of each of the kernels involved.
We give a different deterministic construction,
still for the block example just used. Here and
only here $F=\Q$, $n=120$, $j=n^2$, and the cells
are the full rectangle of $n$ rows and $n$ columns.
Keep the equidistributed representatives chosen
for \eqref{eq:graphsep}.
Write $P,Q$ for sets of cells and $p_0=|P|/j$,
$q=|Q|/j$. The letter $p$ denotes a rational prime.

\begin{proposition}\label{prop:margslope}
On all sufficiently late intervals of this example
there are systems as in \eqref{eq:cellranks}
with the prescribed permutations and average
depths $w_p$, satisfying \eqref{eq:cellbase} and
\eqref{eq:cellmarg} for $w=1$. For every set $P$
and every $Q$ that is a union of rows or a union
of columns they satisfy, in each individual system,
\begin{equation}\label{eq:margslope}
             h(W)\ge(p_0A_0+qD_0)\dim W
        \qquad\big(W\subseteq(U_P+V_Q)^\perp\big)
\end{equation}
for all rational subspaces $W$. For all $P,Q$,
all primes $p$ in the interval and all integers
$a\ge0$ the exact reduction lengths are
\begin{equation}\label{eq:margred}
   \ell_p(U_P[p^a]\cap V_Q[p^a])
                =\min(a,n_p)\#\{i\in Q:\sigma_p i\in P\}.
\end{equation}
Nevertheless the systems fail \eqref{eq:celljoint}.
In fact \eqref{eq:margslope} fails for the full
complement when $P=Q=\{i\}$ for any cell $i$.
\end{proposition}

\begin{proof}
We keep $\eta=t b$ with $t=X^{-1/2}$ as in
Subsection~\ref{ssec:twopart}, so that
$D_0=t Y(e^b-1)$. We use only constants independent
of the interval. They may depend on the fixed $j$.

\smallskip
\noindent\emph{Choosing dimensions and depths.}
At each cell take $\dim V_i=1$, $\dim U_i=r$.
Use the floor and ceiling of $1/(2\eta)$ with
proportions giving that average for $r$. Use
ambient dimension $2N$, $N=jr$.
For the integer depths, group the primes by the
permutation $\sigma_p$. Within each group list
the primes in increasing order. If $S_k$ denotes
the partial sums of $w_p$ and $S_0=0$, take
\[
                 n_{p_k}=\lfloor S_k+v\rfloor
                              -\lfloor S_{k-1}+v\rfloor
\]
with the proportions obtained by taking $v$
uniformly in $[0,1)$. There are only finitely
many patterns on a given interval. In each pattern
$0\le n_p\le2$ and every prefix discrepancy
between the integer and real depths has absolute
value at most one. Thus replacing $w_p$ by $n_p$
in a sum with weight $\log p$ over a permutation
class changes the result by at most $2\log Y$,
by summation by parts. The mean of $n_p$ is $w_p$
since $\int_0^1\lfloor S+v\rfloor\,dv=S$.

At index $B$ take $\lfloor B\eta/j\rfloor$ such
systems, rounding the frequencies of the finitely
many patterns and the two ranks in their product
proportions, with count errors bounded independently
of $B$ at the fixed interval. This gives
\eqref{eq:cellranks} and also
\begin{equation}\label{eq:margdim}
                      \frac1B\sum 2N\longrightarrow1 .
\end{equation}
All the estimates below hold for each choice
of ranks and depths in this procedure.

\smallskip
\noindent\emph{Coordinates.}
In each of $r$ mutually orthogonal coordinate
blocks of length $2j$, take the $j$ vectors
\[
                 u_{h,k}=(1,R_h,\ldots,R_h^{\,2j-1}),
       \qquad R_h=h+3,\quad 1\le h\le j ,
\]
where $k$ indexes the block.
Complete each block by the last $j$ standard
coordinate vectors and enumerate these extra
vectors over all blocks as $w_0,\ldots,w_{N-1}$.
The determinant per block is a fixed nonzero
Vandermonde determinant, hence a unit at every
prime in sufficiently late intervals. Use the map
\[
             A x=\big((x\cdot u_{h,k})_{h,k},
                                (x\cdot w_\ell)_{0\le\ell<N}\big).
\]
It is invertible over $\Q$, integral, and has
operator norm at most a fixed $C\ge1$ by the
orthogonal block decomposition. Put
\[
              D_*=D_0+n(A_0+\log C),\qquad
              U_h=\operatorname{span}\{u_{h,k}:1\le k\le r\}.
\]

\smallskip
\noindent\emph{Balancing the denominators.}
For each $h,i$ distribute all prime powers
$p^{n_p}$ of positive depth with $\sigma_p i=h$
among the $r$ slots $k$, always assigning the
next factor to the slot whose product has smallest
logarithm. Let $a_{hki}$ be the logarithms of the
resulting products. Their spread over $k$ is at
most $2\log Y$, by induction since this bounds
the logarithm of any one factor.

For fixed $h,k$, summing over $i$ in a single
row or column $L$ gives
\begin{equation}\label{eq:margloads}
 \begin{split}
        \sum_{i\in L}a_{hki}
         &=\frac1r\sum_p n_p(\log p)
                         \mathbf1_{\{\sigma_p^{-1}h\in L\}}
                                             +O_j(\log Y)\\
         &=\left(\frac{19l}{20}+o(1)\right)\frac{Y}{nr}.
 \end{split}
\end{equation}
Indeed replace $n_p$ by $w_p=19Y/(20p)$ using
the prefix estimate. The weighted frequency of
$\sigma_p^{-1}h\in L$ with weights $(\log p)/p$
is $l/n+o(1)$ by the equidistributed choice of
representatives for \eqref{eq:graphsep}.
Here $Y/r\asymp\sqrt X$. Moreover
\[
                rD_*/Y\longrightarrow
                    \frac{e^b-1}{2b}>\frac{19l}{20}.
\]
All row and column sums in \eqref{eq:margloads}
therefore fall below $D_*/n$ by a positive
proportion for large $X$.

Still for fixed $h,k$, denote their deficits from
$D_*/n$ by $s_R$ for rows and $t_L$ for columns.
They have a common total $S$. To the product at
cell $i=(R,L)$ append a fresh auxiliary prime with
logarithm in
$[s_R t_L/S,s_R t_L/S+1]$. These targets are
$\asymp_j\sqrt X$ uniformly by \eqref{eq:margloads},
so each interval has more available primes than
the total $O_j(\sqrt X)$ choices needed, by the
prime number theorem over $\Q$. They are outside
the given interval. Use distinct primes across
all choices. Write $m_{hki}$ for the final products.
For each $h,k$ we have, for any row or column $L$,
\begin{equation}\label{eq:margbalanced}
        D_*/n\ \le\ \sum_{i\in L}\log m_{hki}
                                  \ \le\ D_*/n+n .
\end{equation}
This follows by summing the assigned target
logarithms along that row or column. Also for
each $i$ these integers are pairwise coprime as
$h,k$ vary. For each fixed $h,k$ they are pairwise
coprime as $i$ varies, since $\sigma_p$ is a
permutation.

\smallskip
\noindent\emph{The second family and the exact reductions.}
Use
\[
 \begin{split}
       T_i&=\lceil e^{D_*/j}\rceil+i+1,\qquad
                 M_i=\prod_{h,k}m_{hki},\\
       v_i&=\sum_{h,k}\frac{u_{h,k}}{m_{hki}}
                          +\sum_{\ell=0}^{N-1}T_i^\ell w_\ell,
                     \qquad V_i=\Q v_i .
 \end{split}
\]
The first $j$ of the $w_\ell$ coordinates have
Vandermonde determinant with differences $i-i'$.
It is nonzero over $\Q$ and a unit at every late
prime in the interval. This proves directness of all the
spaces. The vectors $M_iv_i$ are integral. If
$n_p>0$, then $M_i$ has valuation $n_p$, and
$M_i v_i$ has a single unit coordinate on the
$u$-vectors, at $h=\sigma_p i$ and its assigned
slot. Every other coordinate is divisible by
$p^{n_p}$. The unit coordinates are distinct,
so these vectors span the full local lattice
in $V$ by a unit minor. The same is true at
depth zero by the Vandermonde determinant.
Both statements apply also to every $V_Q$.

For an intersection modulo $p^a$ the $w$-coordinates
of $\sum_{i\in Q}c_iM_iv_i$ must vanish. The
Vandermonde minor forces $p^a\mid M_i c_i$ for
all $i\in Q$. Thus every nontarget coordinate
vanishes modulo $p^a$, and the independent unit
coordinates with $\sigma_p i\in P$ give one
copy each of
$p^{\max(a-n_p,0)}\Z_p/p^a\Z_p$. The others
must vanish as well if their target is outside
$P$. This proves \eqref{eq:margred}, and hence
\eqref{eq:twopartred}.

\smallskip
\noindent\emph{Lower bounds for subspaces.}
We will use the following elementary fact about
coefficient vectors. For $|T|\ge1$ and every polynomial $g$,
$\|(t-T)g\|\ge(|T|-1)\|g\|$ for the Euclidean length, by the triangle inequality
and the length-preserving coefficient shift.
Multiplication by $t-T$ therefore expands every $s$-dimensional volume
by at least $(|T|-1)^s$. Indeed on an orthonormal
basis of the subspace the Gram matrix of the
image has all eigenvalues at least $(|T|-1)^2$.
An integral coefficient lattice of rank $s$ has
volume at least one by a nonzero minor.

Let $W\subseteq(U_P+V_Q)^\perp$ and suppose
$q>0$. For $x\in L(W)$, the equation $x\cdot v_i=0$
for $i\in Q$ implies
\[
                  m_{hki}\mid x\cdot u_{h,k}
                         \qquad\text{for every }h,k
\]
by multiplying by $M_i$ and using coprimality.
For each $h,k$ multiply these divisors over $i\in Q$,
again by coprimality. Their product is at least
$e^{qD_*}$ by \eqref{eq:margbalanced}, since $Q$
is a union of whole rows or of whole columns.
Consequently the projection of $A L(W)$ to the first
$N$ coordinates has volume at least $e^{s qD_*}$
if it has rank $s$. A nonzero maximal minor
contains one such divisor in each chosen coordinate.

In the kernel of this projection the integral
polynomial
$\sum_{\ell=0}^{N-1}(x\cdot w_\ell)t^\ell$ vanishes
at every $T_i$ with $i\in Q$, hence is divisible
over $\Z$ by $\prod_{i\in Q}(t-T_i)$ by successive
monic divisions at distinct roots. The resulting
quotients form an integral lattice of rank
$\dim W-s$. Since
\[
                   \prod_{i\in Q}(T_i-1)\ge e^{qD_*},
\]
the volume in the kernel is at least
$e^{(\dim W-s)qD_*}$. The total volume is at
least the product of these two volumes. In fact
extend a basis of the kernel lattice by lifts of
a basis of the projected lattice. Projecting these
lifts to the first $N$ coordinates contracts volume
at least as much as projecting orthogonally off
the span of the kernel.

Undoing $A$ now gives
\[
       h(W)\ge(qD_*-\log C)\dim W
                    \ge(p_0A_0+qD_0)\dim W,
\]
because $q\ge1/n$. When $Q$ is empty and $P$
nonempty, choose any $h\in P$. In each of the
original coordinate blocks the polynomial of
coordinates of $x\in L(W)$ vanishes at $R_h$.
Divide in all blocks by $t-R_h$. Multiplication
back expands lengths by at least $R_h-1\ge3$
in the full orthogonal sum, giving the lower
bound $\log3>A_0$ per dimension. For both sets
empty the integral volume bound suffices. This
proves \eqref{eq:margslope}.

\smallskip
\noindent\emph{Height estimates.}
For a rational subspace $S\subseteq\Q^{2N}$ we
have $h(S)=h(S^\perp)$. Indeed the exterior product
of a basis of the saturated lattice is a primitive
integral vector, since the basis extends to a
basis of the ambient integral lattice. Its
complementary vector, obtained by permuting the
coordinates indexed by complementary minors with
the signs of the corresponding permutations, is
primitive of the same length and spans the top
exterior line of $S^\perp$. This last assertion
follows by taking an orthonormal basis adapted
to $S$ in the defining volume pairing. The two
primitive vectors on that line agree up to sign.
Taking the full complement in \eqref{eq:margslope}
and using \eqref{eq:margdim} therefore gives
\eqref{eq:graphallmarg}, in particular
\eqref{eq:cellbase}.

For the upper bounds the integral generators of
the $U_i$ have bounded length. Also
\[
           \log\|v_i\|\le rD_*+O_j(1),\qquad
           \sum_i\log M_i\le jrD_*+O_j(r).
\]
Indeed the $u$-part has length $O_j(\sqrt r)$
by blocks and the remaining length is at most
$2T_i^{N-1}$ by geometric summation. Here
$N\log T_i=rD_*+O_j(1)$ since
$N e^{-D_*/j}\to0$.
The second estimate follows by summing
\eqref{eq:margbalanced}. Bounding each lattice
volume by the product of the lengths of the
displayed integral generators, using $M_iv_i$
for $V_i$, gives at most
$2jrD_*+O_j(r)$ for the sum of the separate
heights in either partition. Summing over systems
and dividing by $B$ gives an upper limit
$D_*+O_j(1)=D_0+O_j(1)$. This proves
\eqref{eq:cellmarg} since $\eta D_0$ is bounded.
In fact the slope fails by order $Y$ in every
single cell. Put $\xi=19l/20$. By \eqref{eq:margloads}
the deficits $s_R,t_L$ are
$(D_*-\xi Y/r)/n+o(Y/r)$, uniformly in $h,k$.
Thus each auxiliary prime has logarithm
$(D_*-\xi Y/r)/j+o(Y/r)$. For each $i$, the
original factors in $M_i$ contain each prime
power from the interval exactly once. Their total
logarithm is $(\xi+o(1))Y$ by the prefix estimate
and prime asymptotic. Including the $jr$
auxiliary factors gives
$\log M_i=rD_*+o(Y)$. The factors with $h=i$
already have total logarithm at least
$(\xi/n+o(1))Y$, since precisely the identity
elements fix $i$ in this example.

Inside $U_i+V_i$ subtract the terms with $h=i$
from $v_i$. Clear only the remaining denominators.
The same integral-generator estimate, including
$O_j(r)=o(Y)$ for the $U_i$ generators, gives
\[
                 h(U_i+V_i)
                  \le 2rD_*-(\xi/n+o(1))Y.
\]
On the other hand \eqref{eq:margslope} at $P=Q=\{i\}$
for the whole complement would require at least
\[
       \frac{2jr-r-1}{j}(A_0+D_0)
          =2rD_*-\left(\frac{e^b-1}{2bj}+o(1)\right)Y .
\]
We have $\xi/n>(e^b-1)/(2bj)$ since
$n=120$, $j=n^2$. The strict gap proves the
failure in each system, hence also after averaging
and summing over the cells in \eqref{eq:celljoint}
by \eqref{eq:margdim} and \eqref{eq:cellranks}.
\end{proof}

The restriction on $Q$ is needed here. The
construction covers all subspaces for the stated
pairs of sets on two strips. It does not provide
the lower estimate for a single-cell kernel or a
compatible construction for arbitrary functions
on a group.

\subsection{Estimating the two strip sums}
\label{ssec:stripcost}
\sectionopening{In this subsection, we estimate the two strip sums using weights in place of the subspaces of Theorem~\ref{thm:twopart}. Proposition~\ref{prop:costmix} gives sufficient conditions for a match.}

Here we prove the relevant size estimates in two
common models. The first uses only ordinary number
fields. The second uses nonnegative spectral
multiplicities and requires just one comparison to
the zeros of a Dedekind zeta function. We continue
to allow a nonnormal field $E=F(x)$.

\begin{lemma}\label{lem:subcost}
On the finite group $\Gamma$ suppose $R$ is
nonnegative, submodular as in \eqref{eq:latsub},
and invariant under right translations. Then
\[
                R(C)\le \frac m j R(H)+R(J).
\]
Consequently bounds $R(H)\ll1$ and
$R(J)\ll L_E/d$ give $R(C)\ll L_E/j$.
With these bounds for both $R_u$, the implication
to a match in Theorem~\ref{thm:latmix} holds with
\eqref{eq:latheight} replaced by \eqref{eq:cellfield}
and $o(\#\mathcal J)$ bad reductions.
\end{lemma}
\begin{proof}
Starting with $H$, adjoin the distinct cosets
$Jh$, $h\in H$, one by one. Each meets the set
already formed in $Ch$. Submodularity telescopes
to
\[
       R(JH)+(j/m)R(C)\le R(H)+(j/m)R(J),
\]
since $[H:C]=j/m$. This proves the bound since
$j/d\le m$ and $m$ is fixed. In \eqref{eq:latweighted}
the term becomes $O(L_E\sqrt X)$, so that
multiplication by $d/X$ gives an error tending to
zero by \eqref{eq:cellfield}. The rest of the proof
is unchanged.
\end{proof}

\paragraph{A bound from discriminants.}
Let $L$ be the fixed field of $p(N)$ from
Subsection~\ref{ssec:overlap}. It is finite Galois,
since $p(N)$ is closed normal of finite index.
The image of $H$ in $G=\Gal(M/F)$ is
$\Gal(M/M\cap L)$. We claim that there are
nonnegative weights $a(g)$ on $G$ such that, for
every intermediate field $F\subseteq D\subseteq M$,
\begin{equation}\label{eq:rdweights}
 \sum_{g|_D\ne1}a(g)=
                  \log\operatorname{rd}(D)-\log\operatorname{rd}(F).
\end{equation}
Here $g|_D\ne1$ means that $g$ does not fix $D$ pointwise.
To prove this take a finite Galois closure $M'/\Q$
containing $M$. By \cite[(3-2), (3-5)--(3-7),
pp.~613--614]{JR}, for each rational prime its
contribution to $\log\operatorname{rd}(D)$ is
a nonnegative linear combination of proportions
of embeddings of $D$ moved by elements of
$\Gal(M'/\Q)$. The coefficients are independent
of $D$. Indeed each inertia group at an upper
break contributes the difference of the degree
and its orbit count, times the increment in the
shifted upper numbering, multiplied by the log
prime and divided by the degree. The orbit
count is the subgroup average of the number of
fixed embeddings. Only ramified primes contribute.

For an element $z$ in this sum choose the embedding
by uniform $y\in\Gal(M'/\Q)$ restricted to $D$.
Subtract the corresponding proportion for $F$.
This leaves exactly those $y$ for which $y^{-1}zy$
fixes $F$ but does not fix $D$ pointwise. Each
such conjugate fixing $F$ restricts to an element
$g$ of $G$. Assign the corresponding weights for
all conjugates fixing $F$ to their restrictions,
including the uniform factor in $y$. This proves
\eqref{eq:rdweights}.

Choose a lift $\tilde g\in\Gamma$ of $g$, in $H$
whenever possible, with $\tilde1=1$. Take
\[
             R(S)=\mu(S)+\sum_g a(g)\mu(S\setminus\tilde g S).
\]
This is right invariant. Each term in the last sum
is submodular since it is a sum over directed edges
of the indicator that the initial point belongs to
$S$ and the endpoint does not. In fact the difference in
\eqref{eq:latsub} counts edges running between
$S\setminus T$ and $T\setminus S$ in either direction.
For $S=J$ the summand is $\mu(J)$ if $g$ moves $x$
and zero otherwise. For $S=H$ it is $\mu(H)$
precisely for $g$ acting nontrivially on $M\cap L$.
Thus
\[
 \begin{aligned}
 dR(J)&=1+\log\operatorname{rd}(E)-\log\operatorname{rd}(F),\\
 mR(H)&=1+\log\operatorname{rd}(M\cap L)-\log\operatorname{rd}(F).
 \end{aligned}
\]
The second expression is bounded because $L$ is fixed.
The same calculation gives
$|G|R(D_g)=1+\log\operatorname{rd}(M)-\log\operatorname{rd}(F)$
on every fibre in \eqref{eq:latfibre}. This proves
both kinds of separate bounds. It does not
show that these estimates control the actual heights in
\eqref{eq:latcap}.

\paragraph{A bound from zeros.}
For each irreducible unitary representation $\xi$
of $\Gamma$, suppose given nonnegative weights
$n_\xi(y)$ on a countable set of real numbers $y$.
For $u=a,b$ put
\[
  W_u(y)=\int_0^u e^{(1/2+iy)x}\,dx,\qquad
  Z_u(S)=\sum_{\xi,y}n_\xi(y)|W_u(y)|^2
       \left\|\int_S\xi(g)\,d\mu(g)\right\|_{\rm HS}^2 ,
\]
where $\|(a_{ij})\|_{\rm HS}^2=\sum_{i,j}|a_{ij}|^2$. Assume these sums are
finite, and $Z_u(H)\ll1$. For the column group
$J$ suppose only that
\begin{equation}\label{eq:columnzeros}
    \sum_\xi n_\xi(y)\dim \xi^J
                       \le \ord_{1/2+iy}\zeta_E
                         \qquad\text{for every }y .
\end{equation}
This one comparison implies
\begin{equation}\label{eq:columncost}
                             Z_u(J)\ll_F L_E/d.
\end{equation}
Indeed the integral over $J$ is $1/d$ times
the orthogonal projection onto the invariant
vectors, by averaging. Equivalently $\dim\xi^J$
is the multiplicity of $\xi$ in the coset action,
since its character inner product is the average
of $\overline{\tr\xi}$ over $J$ by summing over
fixed cosets. In particular there is no additional
factor $\dim\xi$ unless supplied by this multiplicity.

One has $|W_u(y)|^2\ll(1+y^2)^{-1}$ by evaluation.
All nontrivial zeros of $\zeta_E$ counted with
multiplicities satisfy
\[
         \sum_\rho\frac1{1+(\Im\rho)^2}
                  \ll \log d_E+[E:\Q].
\]
Use the Hadamard real-part identity
as in \eqref{eq:movder} at $s=2$ on the completion
of $\zeta_E$ multiplied by $s(s-1)$, with gamma
factors $\Gamma_\R$ shifted by zero or one. This
is the trivial character case of \cite[\S3.1,
p.~5]{Thorner}. Each
$\Re(2-\rho)^{-1}\ge(4+(\Im\rho)^2)^{-1}$.
The discriminant term is $\tfrac12\log d_E$,
the gamma terms contribute $O([E:\Q])$, and
$\zeta_E'/\zeta_E(2)\le0$. This proves the bound
without assuming the Riemann hypothesis for $\zeta_E$.
Applying \eqref{eq:columnzeros} and dividing by $d^2$
proves \eqref{eq:columncost}.

Right translation leaves $Z_u$ unchanged by unitarity.
If $Z_u(S)-2m_u(S)c_u(S)$ is submodular, adding
$2u(e^u-1)\mu(S)$ gives a majorant $R_u$ to which
Lemma~\ref{lem:subcost} applies. There is also a
weaker sufficient condition for $Z_u(C)\ll L_E/j$.
Define the real kernel
\[
        k_u(g)=\sum_{\xi,y}n_\xi(y)|W_u(y)|^2
                                        \Re\tr\xi(g).
\]
The sum is absolutely convergent by $Z_u(\{1\})<\infty$.
It suffices that
\begin{equation}\label{eq:outsidestrip}
       \int_{\Gamma\setminus(H\cup J)} k_u(g)\,d\mu(g)
                                                      \le c L_E
\end{equation}
for a uniform constant $c$. In fact for a subgroup $B$
the projection calculation gives
$[\Gamma:B] Z_u(B)=\int_B k_u\,d\mu$. Therefore
\[
       j Z_u(C)=m Z_u(H)+d Z_u(J)-Z_u(\Gamma)
                          +\int_{\Gamma\setminus(H\cup J)} k_u\,d\mu .
\]
The third term is nonpositive. The asserted bound
follows. Submodularity of $Z_u-2m_uc_u$ implies the
pointwise bound $k_u(g)\le 2u(e^u-1)$ for $g\ne1$,
by applying it to $\{1\},\{g\}$ and expanding the
squared norm. Hence it implies the one-sided version
of \eqref{eq:outsidestrip}.

\paragraph{The separated prime identity needed here.}
We describe a way to use the last calculation without
postulating any spaces. It will also specify how little
of a mixed explicit formula one needs. Define
\[
 \begin{split}
     N_C(y)&=\sum_\xi n_\xi(y)\dim\xi^C,\qquad s=\log Y,\\
     k(x)&=\int_0^a \mathbf1_{(s,s+b)}(z+x)e^{z+x/2}\,dz,\\
     \widehat k(y)&=\int_\R k(x)e^{iyx}\,dx
              =Y^{1/2+iy}\overline{W_a(y)}W_b(y).
 \end{split}
\]
The formula for the transform follows by setting
$w=z+x$. Assume the one-sided estimate
\begin{equation}\label{eq:costmix}
 \begin{split}
   \sum_y N_C(y)\Re\widehat k(y)
       \le{}&\int_\R k(x)(e^{x/2}+e^{-x/2})\,dx\\
       &-\sum_{v\in\mathcal S}j\theta_v
             \frac{\log q_v}{\sqrt{q_v}}k(\log q_v)
                                        +O(j L_E).
 \end{split}
\end{equation}

\begin{proposition}\label{prop:costmix}
Retain the hypotheses of Theorem~\ref{thm:twopart}
on the compact data, the form, the polynomials, the
bad reductions and \eqref{eq:cellfield}. Instead of
systems of subspaces suppose there are weights as
above satisfying $Z_u(H)\ll1$ for $u=a,b$,
\eqref{eq:columnzeros}, \eqref{eq:outsidestrip}
and \eqref{eq:costmix}. Then a match exists. In fact
\begin{equation}\label{eq:costmixed}
    \sum_{v\in\mathcal S}\theta_v\frac{\log q_v}{q_v}
                \le \frac a j+O(L_E/\sqrt X).
\end{equation}
Here one may weaken \eqref{eq:latmany} to
\[
   \limsup_P
          \sum_{v\in\mathcal S\cap A}r_f(v)\frac{\log q_v}{q_v}
                                                         >a/2 .
\]
\end{proposition}
\begin{proof}
The absolute sum on the left of \eqref{eq:costmix}
is bounded by
\[
        \sqrt Y\,j^2\sqrt{Z_a(C)Z_b(C)}
                               \ll j\sqrt Y L_E
\]
by the projection formula for $C$ and
Cauchy--Schwarz with weights $N_C(y)\ge0$.
For $P\le x\le P+l$ the full interval
$(s-x,s+b-x)$ lies in $(0,a)$ up to endpoints.
Thus $e^{-x/2}k(x)=Y e^{-x}(e^b-1)$ there.
Also direct integration gives
\[
       \int_\R k(x)(e^{x/2}+e^{-x/2})\,dx
                       =aY(e^b-1)+b(e^a-1).
\]
Substitute these identities and divide by
$jY(e^b-1)$ to obtain \eqref{eq:costmixed}.
Multiplication by $d$ and \eqref{eq:cellfield}
force $j=d$ on a subsequence by the stated
lower bound, and eventually under \eqref{eq:latmany}.
One such equality suffices for the factorization.
\end{proof}

\subsection{A direct argument with a positive measure}
\label{ssec:directmeasure}
\sectionopening{In this subsection, we derive \eqref{eq:costmixed} from the positive measure assumptions \eqref{eq:premcost}--\eqref{eq:premcross}. Proposition~\ref{prop:prem} specifies the additional conditions for a match.}

We next give a sufficient condition for
\eqref{eq:costmixed} which avoids locating zeros
or identifying the spectrum of the joint quotient.
It suffices to put lower bounds on the contributions
of primes to one measure. This method also specifies
which simultaneous positivity is needed in addition
to the two individual bounds.

Use $\R\times\Gamma$ with measure $dz\,d\mu(h)$.
For a bounded nonnegative function $U$ of compact
support write
\[
             M(U)=\int U(z,h)\,dz\,d\mu(h),\qquad
             D(U)=\int e^z U(z,h)\,dz\,d\mu(h).
\]
Start with some such functions, including zero
and the strips $U_{u,S}(z,h)=
\mathbf1_{(0,u)}(z)\mathbf1_S(h)$ for $u=a,b$.
For each polynomial suppose there is a nonnegative
energy $\mathcal E$ on these functions, homogeneous
of degree two, satisfying
\[
   \mathcal E\big(U(z-r,hg^{-1})\big)=e^r\mathcal E(U).
\]
We assume its domain is stable under such shifts,
addition and nonnegative scalar multiplication.
Write $\mathcal E_u(S)=\mathcal E(U_{u,S})$.
We require
\begin{equation}\label{eq:premcost}
   \mathcal E_u(H)\ll1,\qquad
   \mathcal E_u(J)\ll L_E/d,\qquad
   \mathcal E_u-m_uc_u\ \text{is submodular}.
\end{equation}

For the measure suppose $\kappa$ is nonnegative
on the half-space $x>0$ of $\R\times\Gamma$,
finite on compact subsets. For a good Frobenius element let
$\nu_v$ be the uniform probability on its conjugacy
class in $\Gamma$. Require
\begin{equation}\label{eq:premprime}
  \kappa\ \ge\
  \sum_{v\in\mathcal S}(1-c/q_v)(\log q_v)
                    \,\delta_{\log q_v}\otimes\nu_v
\end{equation}
for a fixed $c\ge0$ and sufficiently late intervals.
The terms at any common norm are added, including
when their conjugacy classes agree. No upper bound
on prime masses is assumed.

The coupling required is the following inequality
for $U,V$ in the domain, with the $z$-support of
$V$ strictly to the right of that of $U$. We assume
\begin{equation}\label{eq:premcross}
 \begin{aligned}
 &\int\!\!\left(\int e^z U(z,h)V(z+x,hg)\,dz\,d\mu(h)\right)
                                                d\kappa(x,g)\\
 &\qquad \le M(U)D(V)+D(U)M(V)
                 +\mathcal E(U)+\mathcal E(V)-\mathcal E(U+V).
 \end{aligned}
\end{equation}
We need only the pairs
\[
        U=U_{a,C},\qquad
        V(z,h)=t U_{b,C}(z-s,h),\qquad
                 s=\log Y,\quad t=Y^{-1/2}.
\]
The $t$ used here merely balances the energies.

\begin{proposition}\label{prop:prem}
Under \eqref{eq:premcost}--\eqref{eq:premcross}
we have \eqref{eq:costmixed}. With the compact data
and form of Theorem~\ref{thm:twopart},
\eqref{eq:cellfield} and \eqref{eq:permmin}
this implies a match. For this last conclusion
it suffices to require \eqref{eq:premprime} only
at places of absolute degree one, even omitting
the rational primes dividing $d_E$.
\end{proposition}
\begin{proof}
Apply Lemma~\ref{lem:subcost} to
\[
  R_u=\mathcal E_u-m_uc_u+u(e^u-1)\mu
\]
to obtain $\mathcal E_u(C)\ll L_E/j$.
In the inner integral of \eqref{eq:premcross}
the average in $h$ of
$\mathbf1_C(h)\mathbf1_C(hg)$ equals
$\mathbf1_C(g)/j$ since $C$ is a subgroup.
Consequently the integral is
$(t/j)\mathbf1_C(g)e^{-x/2}k(x)$ with
$k$ as in \eqref{eq:costmix}.
Use $\nu_v(C)=\theta_v$ and
\eqref{eq:premprime}, discard the subtracted
nonnegative energy, and multiply by $j/t$. This
gives
\[
 \begin{aligned}
   &(1-c/X)Y(e^b-1)
                 \sum_{v\in\mathcal S}\theta_v\frac{\log q_v}{q_v}\\
   &\qquad\le \frac{aY(e^b-1)+b(e^a-1)}{j}
        + j\sqrt Y\big(\mathcal E_a(C)+\mathcal E_b(C)\big).
 \end{aligned}
\]
Division proves the first assertion. The deduction
of a match is as in Proposition~\ref{prop:costmix}.

For the allowed omissions the total weight
$\sum(\log q_v)/q_v$ of places in the interval
of higher degree is $O_F(X^{-1/2})$. Indeed the
underlying primes are at most $\sqrt Y$ and
$\sum_{p\le\sqrt Y}\log p\ll\sqrt Y$, by the
prime asymptotic over $\Q$. At primes dividing
$d_E$ it is $O_F(X^{-1}\log d_E)$. Since
$\log d_E\ll_F dL_E$, multiplying these two
errors by $d$ still gives $o(1)$ by
\eqref{eq:cellfield}. This proves the last assertion.
\end{proof}

\paragraph{Continuous test functions suffice.}
Suppose \eqref{eq:premcross} is known only
for continuous functions in the domain.
Assume $\sqrt{\mathcal E}$ is subadditive, and
that a sequence dominated by a fixed bounded
function of compact support and with energies
at most $M$ has its continuous $L^1$ limit,
if any, in the domain with energy at most $M$.
Then Proposition~\ref{prop:prem} still holds.
Average real translates of each strip by shifts
uniformly distributed in $[-\delta,\delta]$.
These functions are continuous and have energy
at most $e^\delta$ times the original energy.

Indeed finite probability averages have this
bound by subadditivity and the shift rule, and
the Riemann sums converge in $L^1$ since
$|I\,\triangle\,(I+r)|\le2|r|$ for an interval $I$.
Apply the inequality to the two smoothed strips
with $0<\delta$ small compared to their separation.
Discard $\mathcal E(U+V)$ with its sign before
taking the limit. The inner integrals converge
uniformly as $\delta\to0$ by the $L^1$ convergence
of both factors, their uniform bounds, and the
fixed compact range of $z$. They have common compact
support in $x>0$ for fixed $P$. Thus one can pass
to the limit against $\kappa$ and obtain exactly
the bound used in the proof.

\paragraph{The normalization of the zero sum.}
For comparison suppose, on these strips and their
sums, that
\[
  2\mathcal E(U)=\sum_{\xi,y} n_\xi(y)
      \left\|\int e^{(1/2+iy)z}U(z,h)\xi(h)\,dz\,d\mu(h)
                                                        \right\|_{\rm HS}^2.
\]
Then $2\mathcal E_u=Z_u$, which accounts for the
coefficient two in the submodularity condition
for $Z_u$ above. Expanding the square for the
two separated strips gives
\[
       \mathcal E(U+V)-\mathcal E(U)-\mathcal E(V)
                =\frac{t}{j^2}\sum_y N_C(y)\Re\widehat k(y).
\]
This follows by taking the same orthogonal
projection at $C$ in both integrals. Consequently
\eqref{eq:premcross} and \eqref{eq:premprime}
give precisely \eqref{eq:costmix} up to an
$O(j)$ error. Indeed removing $c/q_v$ from the
prime term there contributes
$\ll j\sum_{v\in\mathcal S}(\log q_v)/q_v\ll_F j$.
This verifies the sign of the required term
without prescribing an identity for the remaining
mass. None of these arguments constructs the
energy and measure from the form.

\subsection{Recovering the column bound from first powers}
\label{ssec:columnprime}
\sectionopening{In this subsection, we recover a bound for the columns from first powers. The conclusion on the zeros in Proposition~\ref{prop:colrecover} also assumes that $\zeta_F$ has no real zero in $(1/2,1)$.}

Here is a conditional comparison for the energy of
a Galois coset strip. We show why one may lose
the individual identifications in \eqref{eq:columnzeros}
and still obtain \eqref{eq:columncost}. The argument
uses positivity twice, first for a measure and then
for a finite trigonometric polynomial. This also
reveals a strong consequence of the comparison
hypotheses themselves.

For this subsection work with a \emph{fixed} $E/F$
and the groups $\Gamma,J$ as above. Let $B=\Gamma,J$
in turn and write
\[
    D_\Gamma=F,\qquad D_J=E,\qquad
    d_B=[\Gamma:B],\qquad
    T_B(g)=\#\{Bh:Bhg=Bh\}.
\]
Both actions factor through $G=\Gal(M/F)$, and at
an unramified place $v$ we may use the Frobenius
$g_v\in G$ in $T_B$. For a nonnegative locally
finite measure $\kappa$ on $(0,\infty)\times\Gamma$
write $\kappa_B$ for the measure in the first
coordinate obtained by weighting by $T_B$.
Suppose there are nonnegative symmetric weights
$N_B(y)=N_B(-y)$ on countable subsets of $\R$,
with $\sum_y N_B(y)/(1+y^2)<\infty$. No integrality
is required. We assume the following two conditions.
\begin{enumerate}
\item For every smooth $\varphi$ with compact
support sufficiently far to the right,
\begin{equation}\label{eq:colform}
   \int\varphi\,d\kappa_B
      = \int \varphi(x)(e^x+1)\,dx
          -\sum_y N_B(y)\int \varphi(x)e^{(1/2+iy)x}\,dx.
\end{equation}
Here one fixed lower cutoff works for all test functions
for each field.
\item At every place of $F$ outside a finite set,
the measure at $\log q_v$ has at least
$(1-c/q_v)\log q_v$ in mass on elements projecting
to the class of $g_v$. At equal norms these lower
bounds are to be added on each class. The constant
$c\ge0$ and the finite set may depend on the field.
\end{enumerate}

For instance, \eqref{eq:colform} follows if
$\kappa$ is conjugation invariant and we have
equality in \eqref{eq:premcross} for separated
smooth nonnegative functions, with the spectral
expression for $2\mathcal E$ on these smooth
functions and their sums,
$N_B(y)=\sum_\xi n_\xi(y)\dim\xi^B$, and symmetric
multiplicities after combining conjugate terms.
Take $U=f(z)\mathbf1_B(h)$ with $f$ a nonnegative
smooth approximate identity supported about zero,
and $V=\varphi(z)\mathbf1_B(h)$ for $\varphi\ge0$.
Average $\mathbf1_B(g)$ over conjugates to get
$T_B(g)/d_B$. The integral over $h$ introduces
the further factor $1/d_B$. Multiply both sides
by $d_B^2$ and pass to the limit. This is valid
for the measure by uniform convergence of the
inner correlations on a fixed compact set, and
for the sum by rapid decay of the transform of
$\varphi$, since the transforms of $f$ are uniformly
bounded. This gives \eqref{eq:colform} by the
projection calculation above. Differences and
complex linearity give the general formula.

\begin{proposition}\label{prop:colrecover}
In addition suppose $\zeta_F$ has no real zero in
$(1/2,1)$. Then every nontrivial zero of both
$\zeta_F$ and $\zeta_E$ is on the critical line.
For $u=a,b$ one has
\begin{equation}\label{eq:colexcess}
  \sum_y N_J(y)|W_u(y)|^2
       \le \sum_{\rho\ {\rm of}\ \zeta_E}|W_u(\Im\rho)|^2
                          +\frac d2|W_u(0)|^2.
\end{equation}
The zero sum here is over nontrivial zeros with
multiplicity. In particular \eqref{eq:columncost}
holds for the spectral energy. For $F=\Q$ the
real zero hypothesis is automatic.

If $\zeta_F(1/2)\ne0$ as well, and the second
condition holds for all powers with mass
$(1-c/q_v^n)\log q_v$ at $n\log q_v$ on the
class of $g_v^n$ as a lower bound, adding all
contributions at each norm including those from
different exponents, then
$N_J(y)=\ord_{1/2+iy}\zeta_E$ for all $y$.
\end{proposition}

\begin{proof}
For $\Q$, $(1-2^{1-s})\zeta(s)$ equals the
alternating Dirichlet series for real $s>0$,
$s\ne1$. This follows for $\Re s>0$ by pairing
consecutive terms for local uniform convergence
and continuing from $\Re s>1$. That series is
strictly positive for real $s>0$ by pairing.
This verifies both real hypotheses.

Let $\psi$ be smooth nondecreasing from zero to
one, vanishing up to a sufficiently large point,
equal to one from some point on, so that
\eqref{eq:colform} applies on its support.
Take a fixed finite exceptional set including
the ramified primes, the excluded primes and all
$q_v\le c$. Define a nonnegative measure
\[
 {\cal R}_B=\psi\left(\kappa_B-
   \sum_v^* (1-c/q_v)(\log q_v)
                      T_B(g_v)\delta_{\log q_v}\right),
\]
where the star excludes this set. Since
$0\le T_B\le d_B$, subtracting the prescribed
measures \emph{before} weighting gives
\begin{equation}\label{eq:coldom}
                        0\le{\cal R}_J\le d{\cal R}_\Gamma .
\end{equation}
Indeed one can remove the required masses class
by class and norm by norm from $\kappa$. The
function $T_B$ is constant on each such projected
class. There is no requirement to distinguish the
individual places in that class.

Put
\[
  H(z)=\int\psi(x)e^{-zx}\,dx
   =\frac1z\int\psi'(x)e^{-zx}\,dx\qquad(\Re z>0).
\]
The last expression extends meromorphically,
with a simple pole of residue one at zero and
rapid decay on bounded vertical strips for large
imaginary part. For $\Re z>1$ we have
\begin{align}
 L_B(z):={}&\int e^{-zx}\,d{\cal R}_B(x) \notag\\
  ={}&H(z-1)+H(z)-\sum_y N_B(y)H(z-1/2-iy)
          +\frac{\zeta_{D_B}'}{\zeta_{D_B}}(z)
          +P_{2,B}(z)+R_B(z),\label{eq:collap}\\
 P_{2,B}(z)={}&\sum_v^* T_B(g_v^2)(\log q_v)q_v^{-2z},\notag
\end{align}
where $R_B$ is holomorphic for $\Re z>1/3$.
In fact \eqref{eq:colform} with translates of
a fixed bump majorizing $\mathbf1_{[0,1]}$ gives
$\kappa_B([n,n+1])=O_B(e^n)$, since the transform
term is $O_B(e^{n/2})$ by two integrations by parts.
Thus we may use $\varphi=\psi(x)e^{-zx}$ by smooth
truncation. Two integrations by parts give summable
bounds uniform in the truncation point for each
$\Re z>1$. For the prime term we used that the
cycles of $g_v$ have lengths $f(w/v)$ for $w$
over $v$ in $D_B$. A cycle of length $f$ contributes
$f$ to $T_B(g_v^n)$ precisely when $f\mid n$.
Expanding $-\zeta_{D_B}'/\zeta_{D_B}$ hence leaves
the square term, powers of exponent at least three,
the $c/q_v$ correction and finitely many local
corrections. The last three are regular on the
stated half-plane.

On $\Re z=1/2$ the only possible singularity of
$P_{2,B}$ is at $z=1/2$, with residue
\[
              \tfrac12 b_B,\qquad
              b_B=\frac1{|G|}\sum_{g\in G}T_B(g^2)\le d_B .
\]
To see this, the function $T_B(g^2)$ is constant
on generators of conjugate cyclic subgroups.
The permutation characters of $G$ on cosets of
one representative of each cyclic subgroup up
to conjugacy span these functions. In fact,
evaluated on the corresponding generators and
ordered by group size, their matrix is triangular
with positive diagonal. A generator fixes a coset
precisely when its cyclic group lies in a conjugate
of the subgroup. Each character has average one,
so the coefficients in this expansion sum to
$b_B$. As above, for such a permutation character
the prime sum equals $-(\zeta_D'/\zeta_D)(2z)$ up
to a function holomorphic for $\Re z>1/4$, with
$D$ the corresponding fixed field. Here we mean
evaluation of the logarithmic derivative at $2z$.
Use the simple pole and nonvanishing on the rest of
$\Re s=1$ from \cite[\S3.1 and p.~1]{Thorner}.
This proves the assertion, including the factor
$1/2$.

The spectral sum in \eqref{eq:collap} is holomorphic
on $\Re z>1/2$ by locally uniform convergence.
The pole at one cancels. Thus $L_\Gamma$ has
a holomorphic continuation about every real
point to the right of $1/2$ by the hypothesis
on $\zeta_F$. The \emph{integral} then converges
throughout this half-plane by nonnegativity.
Indeed if its real abscissa of convergence were
$\sigma_0>1/2$, choose a real centre just to its
right such that the disk of holomorphy extends
to the left of $\sigma_0$. Taylor expansion in
the negative real direction has nonnegative
terms by differentiation inside the integral.
Monotone convergence sums these terms to the
integral strictly beyond the abscissa, a
contradiction.
By \eqref{eq:coldom} the same is true for $L_J$.
Consequently \eqref{eq:collap} excludes zeros
of either zeta function on $\Re z>1/2$. Reflection
gives the assertion on all nontrivial zeros.

For $y\in\R$ take Abel limits in \eqref{eq:collap}.
The result is
\begin{equation}\label{eq:colabel}
 \lim_{\epsilon\downarrow0}\epsilon L_B(1/2+\epsilon+iy)
    =\ord_{1/2+iy}\zeta_{D_B}
           +\tfrac12 b_B\mathbf1_{\{0\}}(y)-N_B(y).
\end{equation}
Indeed $\epsilon H(\epsilon+it)$ is uniformly
bounded for $0<\epsilon<1$, is $O((1+t^2)^{-1})$
for large $|t|$, and tends to the indicator of
zero. Thus dominated convergence applies even for
a nondiscrete set of frequencies.

The right side of \eqref{eq:colabel} need not be
treated term by term. Fix any finite set of
frequencies. They all lie in the integer span of
some rationally independent $\alpha_1,\ldots,\alpha_r$,
by choosing a rational basis and clearing denominators.
Use the nonnegative polynomial
\[
   \prod_{i=1}^r
     \frac1n\left|\sum_{k=0}^{n-1}e^{-ik\alpha_i x}\right|^2
                         = \sum_y c_n(y)e^{-iyx}.
\]
The coefficients are in $[0,1]$ and tend to one
on our finite set by independence and the elementary
triangular coefficient formula. Multiplying each
coefficient by $|W_u(y)|^2$ preserves nonnegativity
of the polynomial, since it amounts to averaging
its translates by $t-t'$ with positive weight
$e^{(t+t')/2}\,dt\,dt'$ over $[0,u]^2$.

Integrate this last polynomial against
$\epsilon e^{-(1/2+\epsilon)x}\,d{\cal R}_J(x)$
and use \eqref{eq:colabel} for its finitely many
terms. The result bounds
$\sum_y c_n(y)N_J(y)|W_u(y)|^2$ by the right
side of \eqref{eq:colexcess}. Retain the chosen
finite set and let $n\to\infty$. Taking the
supremum over the finite sets proves
\eqref{eq:colexcess}. Its right side is
$O_F(dL_E)$ as in \eqref{eq:columncost}, which
gives the claimed energy bound after division
by $d^2$.

Finally if all powers are included in the lower
measure, subtract all those masses. The same
argument now has no $P_{2,B}$ term and thus
no $b_B$ term. At $y=0$ the right side of
\eqref{eq:colabel} for $B=\Gamma$ is then
$-N_\Gamma(0)$ under the additional nonvanishing.
It must be zero by positivity. The absolute value
of the left side for $J$ at any $y$ is bounded
by $d$ times that limit by \eqref{eq:coldom},
so it too is zero. This gives the individual
multiplicities.
\end{proof}

Thus eventual data on primes at each fixed
field can suffice for the separate bound. The
data on primes in \eqref{eq:premprime} are
required on the actual moving interval. An
exceptional set depending on its polynomial can
contain that entire interval.

\paragraph{When the data come from the rational field.}
There is a useful way to verify the real hypothesis
without assuming it for a general base. Suppose
the absolute comparison data of
Proposition~\ref{prop:colrecover} over $\Q$ are
available for the single field $F$. Then the first
conclusion gives the required zero exclusion for
$\zeta_F$. Only eventual absolute comparison data at
that fixed column are needed.

Alternatively take the absolute comparison data
for $E$ itself. To make restriction precise suppose
there is a finite group $\Delta$, a subgroup
$U$ of index $h=[F:\Q]$, and a surjection
$q:U\to\Gamma$. Write $B^\sharp=q^{-1}(B)$.
Suppose the two absolute coset actions for $U$
and $J^\sharp$ are the actions on embeddings of
$F$ and $E$ respectively, via an absolute Galois
quotient. Assume a conjugation-invariant absolute
measure $\widetilde\kappa$ with
\[
     \kappa=h(\mathrm{id},q)_*
           \big(\widetilde\kappa|_{(0,\infty)\times U}\big).
\]
Then $\kappa_B=\widetilde\kappa_{B^\sharp}$.
Indeed on $U$ the relative character is the
coset character of $B^\sharp$ in $U$. Inducing
it to $\Delta$ gives the coset character of
$B^\sharp$ there, by grouping the cosets into
fibres over the cosets of $U$. Integrating the
induced character against the invariant measure
gives $h$ times the integral of the original
character on $U$ by changing variables separately
on each fixed coset of $U$. This proves the identity.
For a function on $\R\times\Gamma$ pull it back
to $\R\times U$ and extend by zero to
$\R\times\Delta$. Each mass then has the additional
factor $1/h$ in the absolute model, and the
crossing integral has the factor $1/h^2$ since
both group variables must belong to $U$. Thus the
relative energy compatible with \eqref{eq:premcross}
is $h^2$ times the absolute energy of this extension.

Use the absolute weights for the same projected
measure. If both versions of \eqref{eq:colform}
are given, their weights necessarily agree. Indeed
subtract the two formulas and apply the cutoff
transform in \eqref{eq:collap} and the limit in
\eqref{eq:colabel} to the spectral sums alone.
The integral difference is zero for $\Re z>1$
and the spectral difference continues to $\Re z>1/2$,
so each difference of weights vanishes. Applying
Proposition~\ref{prop:colrecover} over $\Q$
now replaces $d/2$ by $hd/2$ in
\eqref{eq:colexcess}, still giving
\eqref{eq:columncost}. With all powers it also
gives the individual multiplicities regardless of
possible central vanishing for $\zeta_F$. These
are applications under additional absolute data.

\section{Zero density estimates and sharp prime intervals}\label{sec:density}
\sectionopening{In this section, we give a sufficient analytic condition with one mixed series per polynomial (Theorem~\ref{thm:permonce}), a sieve for logarithmic coefficients with a density bound (Theorem~\ref{thm:dsdensity}) and simultaneous zero estimates for families of Hecke functions (Theorem~\ref{thm:dsfamily}, Corollaries~\ref{cor:dshecke} and~\ref{cor:dsperm}).
\par
As applications without conjectural assumptions we prove prime estimates on sharp intervals with growing field degree (Theorem~\ref{thm:sharpinterval}, Corollaries~\ref{cor:sharpfield} and~\ref{cor:sharpind}), relative errors for all classes of a moving Galois group (Theorem~\ref{thm:sharpclass}) and estimates for individual abelian classes at the conductor scale (Theorem~\ref{thm:absharp}), retaining the effect of a possible real zero.}
\subsection{A single mixed series and its nonreal zeros}
\label{ssec:onepermutation}
\sectionopening{In this subsection, we bound a weighted prime sum by the nonreal zeros of one mixed series to the right of the critical line. Theorem~\ref{thm:permonce} gives the precise error in \eqref{eq:permzeros}.}

There is a sufficient analytic condition involving
just one function per polynomial. No decomposition
of its zeros between the representations of
$\Gamma$ will be needed. In this subsection $j,C$
retain their group-theoretic definitions. In particular
we do not identify $j$ with the degree of any field.

For each polynomial suppose that a function $D$
on $\Re z>1$ is given by
\begin{equation}\label{eq:permlog}
       \log D(z)=\sum_v\sum_{n\ge1}
                  \frac{c(v,n)}{nq_v^{nz}},\qquad
       0\le c(v,n)\le j,\qquad
       c(v,1)\ge j\theta_v\quad(v\in\mathcal S).
\end{equation}
We sum over the finite places of $F$.
For instance the fixed-point counts of Frobenius element
powers on the cosets of $C$ at the good primes
have the required signs and bounds. Assume that
\begin{equation}\label{eq:permcomp}
       \Xi(z)=z(z-1)Q_0^{z/2}D(z)
                       \prod_{\nu=1}^{h}\Gamma_\R(z+\mu_\nu)
\end{equation}
extends to an entire function of order at most one,
nonzero at $0$ and $1$, and satisfies
$\Xi(z)=\varepsilon\overline{\Xi(1-\bar z)}$
with $|\varepsilon|=1$. Here $Q_0\ge1$,
$\Re\mu_\nu\ge0$. Put
\[
                  B=1+\log Q_0+\sum_{\nu=1}^{h}
                                      \log(3+|\mu_\nu|) .
\]
The zeros $\rho=\beta+i\gamma$ of $\Xi$, always
counted with multiplicity, lie in the closed
critical strip by reflection and \eqref{eq:permlog}.
They occur in conjugate pairs, since $D$ is real
on the real axis to the right of one and the
gamma factors have no poles at $\Re z>0$. On $\Re z=0$ use reflection.

\begin{theorem}\label{thm:permonce}
Use the compact data, form, and polynomial
notation of Proposition~\ref{prop:costmix}.
Suppose \eqref{eq:permlog}--\eqref{eq:permcomp}
hold. Then
\begin{equation}\label{eq:permzeros}
  \sum_{v\in\mathcal S}\theta_v\frac{\log q_v}{q_v}
  \ \le\ \frac1j\left(a+
    O\left(\frac{B}{\sqrt X}+
       \sum_{\substack{\gamma\ne0\\ \beta>1/2}}
                 \frac{X^{\beta-1}}{1+\gamma^2}\right)\right).
\end{equation}
In particular, suppose
\begin{equation}\label{eq:permmin}
   \limsup_P\sum_{v\in A\cap\mathcal S}
                  r_f(v)\frac{\log q_v}{q_v}>a/2 ,
\end{equation}
with the prime set $A$ of Subsection~\ref{ssec:overlap}.
A match follows
under any one of the conditions below.
\begin{enumerate}
\item $B=o(\sqrt X)$ and the sum over nonreal
zeros on the right of \eqref{eq:permzeros} tends
to zero. In particular this holds for $B\ll j L_E$
under \eqref{eq:cellfield} if all nonreal zeros
are on the line.
\item $B\log(2B)=o(P)$, with no hypothesis on
the zeros.
\end{enumerate}
No bound on the number or location of real zeros
beyond the analytic condition is needed in either case.
\end{theorem}

\begin{proof}
For $1<\sigma\le 2$, the same Hadamard argument
as in \eqref{eq:movder} gives
\begin{equation}\label{eq:permd1}
 \sum_\rho\Re\frac{1}{\sigma+it-\rho}
 \le \Re\left(\frac{1}{\sigma+it-1}
                +\frac{D'}{D}(\sigma+it)\right)
                + C_1 B\log(3+|t|) .
\end{equation}
Indeed $\log(3+|t|+|\mu_\nu|)$ bounds each
gamma term up to an absolute constant, by
\cite[(5.11.2)]{DLMF}. At $t=0$, $\sigma=2$
the logarithmic derivative is nonpositive.
It follows that
\begin{equation}\label{eq:permcount}
                     \sum_\rho (1+\gamma^2)^{-1}\ll B.
\end{equation}

For $k$ as in \eqref{eq:costmix}, set
$V(z)=\int_\R k(x)e^{(z-1/2)x}\,dx$. Directly,
\[
         V(z)=Y^z\int_0^a e^{(1-z)t}\,dt
                           \int_0^b e^{zu}\,du .
\]
In particular $V(\beta)\ge0$ for real $\beta$
and $|V(\rho)|\ll X^\beta/(1+\gamma^2)$.
The explicit formula here reads
\begin{equation}\label{eq:permform}
 \begin{split}
 \sum_{v,n} c(v,n)\frac{\log q_v}{q_v^{n/2}}k(n\log q_v)
   ={}&V(1)+V(0)-\sum_\rho V(\rho)\\
      &-\sum_{\nu=1}^h\sum_{r\ge0} V(-\mu_\nu-2r).
 \end{split}
\end{equation}
To justify the use of this particular function,
smooth $k(x)e^{-x/2}$ by convolution with a
nonnegative smooth probability density supported on
$[-\delta,\delta]$, $\delta\downarrow0$. It is
continuous, piecewise smooth, with support in
$[P-b,P+a]$. For large $P$ and $0<\delta<1$
the smoothed function has positive support away
from zero. Apply the proof of \eqref{eq:movformula}
to its translate, since \eqref{eq:permcount}
already bounds the number of zeros up to height
$T\ge1$ by $O(B T^2)$. Its bilateral Laplace
transform is $V(z)$ times a multiplier tending
to one and bounded by $e^{\delta|\Re z|}$.
Thus the sum over zeros tends absolutely to the
one displayed, by \eqref{eq:permcount}. The
gamma series is dominated by
$\ll\sum_{\nu,r}\exp(-(\Re\mu_\nu+2r)(P-b-1))$
by integration on the support, hence contributes
$O(B)$ also in the limit. Only finitely many prime
powers occur, giving \eqref{eq:permform} by continuity.

Take real parts. Discard all real zeros with their
favourable sign, and on the left keep only the
indicated first powers. The zeros with
$\beta\le 1/2$ contribute at most $O(B\sqrt X)$.
Use the same evaluations of $k$ and $V(1)+V(0)$
as in Proposition~\ref{prop:costmix}, and divide
by $jY(e^b-1)$. This proves \eqref{eq:permzeros}.
The first assertion about a match follows as in
that proposition since $j/d$ is a positive integer.

For the second assertion we prove
\begin{equation}\label{eq:permregion}
       1-\beta\ge\frac{c}{B\log(3+|\gamma|)}
                          \qquad(\gamma\ne0)
\end{equation}
with an absolute $c>0$. Fix $\gamma\ne0$, write
$R=B\log(3+|\gamma|)$ and choose a small absolute
$c_2>0$. If $|\gamma|<c_2/(10R)$ use
\eqref{eq:permd1} at $t=0$, $u=\sigma-1=c_2/R$.
Should $1-\beta<u/10$, the pair of zeros with
ordinates $\pm\gamma$ contributes more than
$1.6/u$, whereas the right side is at most
$(1+C_1 c_2)/u$. Otherwise, for
$|\gamma|\ge c_2/(10R)$, put $u=c_2/(1000R)$.
Combine \eqref{eq:permd1} at $0,\gamma,2\gamma$
with weights $3,4,1$. The contribution from $D'/D$
is nonpositive by $3+4\cos x+\cos(2x)\ge0$ and
\eqref{eq:permlog}. The right side is at most
\[
              (3+5(u/\gamma)^2+16 C_1 u R)/u.
\]
A zero with $1-\beta<u/10$ contributes at least
$4/(1.1u)$ by the middle term alone, a contradiction.
This proves \eqref{eq:permregion}.

\smallskip\noindent\emph{An upper bound on the interval.}
In using \eqref{eq:permregion}, increasing the
height to a power of $B$ can introduce a second logarithm.
Instead choose a real nonnegative rapidly decreasing
smooth function $w$ with $w\ge1$ on $[0,l]$, whose
transform
$\widehat w(t)=\int_\R w(x)e^{-itx}\,dx$
is smooth with support in $[-T,T]$, $T\ge1$ fixed.
Its integral can be made arbitrarily close to $l$.
Indeed take a nonzero real even smooth function
with compact support. Square its inverse Fourier
transform and normalize to have integral one,
obtaining $\phi$. The Fourier transform of the square
is a constant times a convolution, so is smooth
with compact support. The convolution of
$\mathbf1_{[-\delta,l+\delta]}$ with
$R\phi(Rx)$ has value at least
$\int_{-R\delta}^{R\delta}\phi$ on $[0,l]$.
Divide by that lower bound and take first $\delta$
small, then $R$ large. This gives the assertions
by Fourier inversion and integration by parts.

For $1<\sigma\le2$ use the exact real-part identity
behind \eqref{eq:permd1}. Put $x_{v,n}=n\log q_v$.
Fourier inversion of the absolute series gives
\begin{equation}\label{eq:permband}
 \begin{split}
   &\sum_{v,n}c(v,n)(\log q_v)q_v^{-n\sigma}
            \big(w(x_{v,n}-P)+w(-x_{v,n}-P)\big)\\
   &\qquad=\frac{1}{\pi}\int_\R\widehat w(t)e^{-iPt}
                         \Re\frac{-D'}{D}(\sigma+it)\,dt\\
   &\qquad=I_\sigma(1)+I_\sigma(0)
                   -\sum_\rho I_\sigma(\rho)+O_w(B/P^2),
 \end{split}
\end{equation}
where for $z=\beta+i\gamma$, $\beta\le1$,
\[
 \begin{split}
 I_\sigma(z)
   &=\frac1\pi\int_\R\widehat w(t)e^{-iPt}
                      \frac{\sigma-\beta}
                      {(\sigma-\beta)^2+(t-\gamma)^2}\,dt\\
   &=\int_\R w(x-P)e^{-(\sigma-\beta)|x|}e^{-i\gamma x}\,dx.
 \end{split}
\]
The last equality follows by integrating the two
exponentials on the half-lines. The gamma and
conductor terms in \eqref{eq:permband} contribute
$O_w(B/P^2)$ by integrating twice by parts,
since the values of the gamma derivatives are
bounded as in \eqref{eq:permd1}, and their next
two derivatives are bounded uniformly per factor
by differentiating \cite[(5.7.6)]{DLMF} on
$\Re(\sigma+it+\mu_\nu)\ge1$.
For $|\gamma|>2T$ the integrand without the
phase $e^{-iPt}$ in the first integral for
$I_\sigma$ and its first two derivatives are
$O_w((1+\gamma^2)^{-1})$. This justifies the
interchange with the zero sum by \eqref{eq:permcount}
and bounds these high zeros in total by $O_w(B/P^2)$,
again by two integrations by parts.

The real zeros enter with nonpositive sign. For
the $O_w(B)$ remaining zeros with $0<|\gamma|\le2T$
use the second integral above, splitting at $x=P/2$.
For each of them \eqref{eq:permregion} gives
\[
        |I_\sigma(\rho)|\ll_w P^{-2}+\exp(-c_w P/B)
\]
for some $c_w>0$. Also $I_\sigma(0)\ll_w P^{-2}$
and $I_\sigma(1)\le\int_\R w$. Take real parts
in \eqref{eq:permband}, retain just the first
powers in $\mathcal S$ on the left by nonnegativity
and let $\sigma\downarrow1$ in this finite sum.
It follows that
\[
  j\sum_{v\in\mathcal S}\theta_v\frac{\log q_v}{q_v}
       \le \int_\R w + O_w(B/P^2+B\exp(-c_wP/B)).
\]
For fixed $w$ the error tends to zero by the
second size hypothesis. Taking upper limits and
then taking the infimum over $w$ proves the sharper
bound
\begin{equation}\label{eq:perml}
 \limsup_P j \sum_{v\in\mathcal S}
                     \theta_v\frac{\log q_v}{q_v}\le l .
\end{equation}
We can therefore even replace $a/2$ in
\eqref{eq:permmin} by $l/2$ in this case.
\end{proof}

There is no need for the local counts away from
$\mathcal S$ to come from $\Gamma$. On the other
hand the simple pole and the domination on
$\mathcal S$ must be achieved at the same time.
For example, taking $D=\zeta_E$ would give
$c(v,1)=r_f(v)$ at the good reductions, whereas
\eqref{eq:permlog} requires at least $(j/d)r_f(v)$
on $A\cap\mathcal S$. Raising this zeta function
to the power $j/d$ would multiply the pole order
by the very index we want to estimate.

\subsection{A sieve for logarithmic coefficients and a density bound}
\label{ssec:logsieve}
\sectionopening{In this subsection, we use positivity to prove the estimate \eqref{eq:dssieve} on intervals of length $1/T$. Theorem~\ref{thm:dsdensity} then bounds zeros under a majorization hypothesis on logarithmic coefficients.}

We can remove the factor $\log(2B)$ in the
second part of Theorem~\ref{thm:permonce}. We
give the details because an extra factor depending
on the degree, even outside the exponential in
a zero count, could lose this improvement. The
proof uses a sieve on products of the terms in
the logarithm of a Dirichlet series. Repeated
occurrences of the same term are included with
factorial denominators. We then apply the power
sum method of locating zeros, as in
\cite[\S5, in particular Theorem~5.2]{TZsieve}.
We give all the estimates, including a short
proof of the power sum bound we need. We allow
complex coefficients in the function whose zeros
are counted.

\paragraph{Analytic assumptions.}
Fix $0<\epsilon_0\le1$. Use the following
notation on $\Re s>1$.
\begin{equation}\label{eq:dscomp}
 \begin{aligned}
  L(s)&=L^\circ(s)
            \prod_{(\alpha,q)\in\mathcal B}(1-\alpha q^{-s})^{-1},
       &\log L^\circ(1+z)&=\sum_i a_i e^{-zx_i},\\
  \Xi_L(s)&=(s(s-1))^r Q^{s/2}
                   \prod_{\nu=1}^{h_L}\Gamma_\R(s+\mu_\nu)L(s),
       &r&=0\ \text{or }1 .
 \end{aligned}
\end{equation}
Here $x_i\ge\log 2$ form a locally finite list
with repetitions allowed and the series converges
absolutely on $\Re z>0$. The exceptional list
$\mathcal B$ is finite, $q\ge2$,
$|\alpha|\le q^{1-\epsilon_0}$. We require
$\Re\mu_\nu\ge-1+\epsilon_0$, $Q\ge1$,
and $\Xi_L$ entire of order at most one with
no zero at zero or one and with
$\Xi_L(s)=\varepsilon_L\overline{\Xi_L(1-\bar s)}$,
$|\varepsilon_L|=1$.
Zeros of $\Xi_L$ are denoted by $\rho=\beta+i\gamma$
with multiplicity. As before $0\le\beta\le1$.
For all the functions used together, choose common
upper bounds
\begin{equation}\label{eq:dsheight}
 \begin{split}
  B&\ge1+\log Q+\sum_{\nu}\log(3+|\mu_\nu|)
                     +\sum_{(\alpha,q)\in\mathcal B}\log q,\qquad
  h\ge h_L,\\
  {\cal L}&=B+(h+1)\log(3+T),\qquad T\ge1 .
 \end{split}
\end{equation}
In this subsection implied constants may depend on
$\epsilon_0$ alone. Call such a function $D$ positive
if $r=1$ and all coefficients in $\log D^\circ$
are nonnegative real. Its omitted factors need not
have positive coefficients.

\begin{theorem}\label{thm:dsdensity}
For a positive $D$ with coefficients $a_i$ there
is a constant $C_0$ depending only on $\epsilon_0$
such that
\begin{equation}\label{eq:dssieve}
       \sum_{y\le x_i\le y+1/T} x_i a_i\ll 1/T
                            \qquad(y\ge C_0{\cal L}).
\end{equation}
Suppose the coefficients of $L^\circ$ in the
logarithmic expansion in \eqref{eq:dscomp} are
bounded in absolute value by the sum of the
corresponding coefficients of one or two positive
functions, using a common list of $x_i$ and zeros
for absent entries. Then for $0<u\le1$,
\begin{equation}\label{eq:dsdensity}
       \#\{\rho:\beta\ge1-u,\ |\gamma|\le T\}
                                 \ll \exp(C_1 u{\cal L})
\end{equation}
with $C_1$ depending only on $\epsilon_0$.
This applies to $D$ itself.
\end{theorem}

\begin{proof}
First consider a positive $D$. The real-part
identity used in \eqref{eq:permd1}, at $1+v$
for $0<v\le1$, gives
\begin{equation}\label{eq:dspositive}
   \sum_i x_i a_i e^{-v x_i}
                =-\frac{(D^\circ)'}{D^\circ}(1+v)
                                     \le v^{-1}+O(B).
\end{equation}
Indeed every zero term is nonnegative. The
gamma arguments before division by two have
real part at least $\epsilon_0$, and the
exceptional factors contribute
$\ll\sum_{\mathcal B}(\log q)q^{-\epsilon_0}
(1-q^{-\epsilon_0})^{-1}\ll B$.
In particular $1\le D^\circ(3/2)\le e^{O(B)}$
since $x_i\ge\log2$. The residue
$\kappa=\operatorname{Res}_{s=1}D^\circ(s)$
is positive since the pole is simple. By integrating
\eqref{eq:dspositive} from $0$ to $v$ after removing
$v^{-1}$ we obtain
\begin{equation}\label{eq:dsres}
                   \kappa\le v e^{O(Bv)}D^\circ(1+v).
\end{equation}

\smallskip
\noindent\emph{An estimate for products of the terms.}
Use finite-support multi-indices $n=(n_i)$ of
nonnegative integers and set
\[
   X_n=\sum_i n_ix_i,\quad A_n=\prod_i a_i^{n_i}/n_i!,
   \quad G(y)=\sum_{X_n\le y} A_n .
\]
Zero powers have value one, and $G(y)=0$ for $y<0$.
Absolute convergence gives
\[
                   D^\circ(1+s)=\sum_n A_n e^{-sX_n}
                         \qquad(\Re s>0).
\]
For $Y$ sufficiently large compared to $B$,
\begin{equation}\label{eq:dssum}
           \kappa/G(Y)\ll 1/Y,\qquad
           G(Y)\le e^{Y+O(B)} .
\end{equation}
For the first bound put $v=4/Y$. Give $n$
probability $A_n e^{-v X_n}/D^\circ(1+v)$.
The expected $X_n$ is the left side of
\eqref{eq:dspositive} by differentiation, hence
at most $Y/2$. At least half the mass has $X_n\le Y$,
so $G(Y)\ge D^\circ(1+v)/2$. Use \eqref{eq:dsres}.
The other bound follows from $G(Y)\le e^Y D^\circ(2)$.

Let
\[
 w(x)=e^{-x^2/(4B)}\operatorname{sinc}^2(Tx),\qquad
 W(s)=\int_\R w(x)e^{sx}\,dx ,
\]
with $\operatorname{sinc}(t)=\sin(t)/t$ continued
at zero. Then $w\gg1$ on $[0,1/T]$, $W(0)\ll1/T$,
and
\begin{equation}\label{eq:dsgauss}
    |W(\sigma+it)|\ll \sqrt B
          \exp\big(B\sigma^2-B(|t|-2T)_+^2\big).
\end{equation}
Indeed each sinc is the average of $e^{itx}$
for $-T\le t\le T$. The Gaussian transform
$2\sqrt{\pi B}\,e^{Bs^2}$ follows by completing
the square for real $s$ and continuing, and the
two averages shift the imaginary argument by
at most $2T$.

We claim uniformly for $y\ge0$ that
\begin{equation}\label{eq:dsh}
 H(y):=\sum_n A_n w(X_n-y)
        =\kappa W(0)+O\left(\exp(C_2{\cal L}-y)\right).
\end{equation}
For this, Fourier inversion on a vertical line
gives the integral of $D^\circ(1+s)e^{sy}W(s)$
on $\Re s=1$, divided by $2\pi i$. Shift to
$\Re s=-3/2$. The only possible poles of $D^\circ$
are at $1$ and $0$ by \eqref{eq:dscomp}, since
the reciprocal gamma factors and the polynomials
removing exceptional factors are entire.
The first pole gives the stated main term. The
second, if present, gives $O(e^{O(B)-y})$.
To see the uniformity, $\kappa\le e^{O(B)}$
by \eqref{eq:dsres} at $v=1/2$. Reinstating
exceptional factors at one contributes $e^{O(B)}$.
In passing by reflection to zero, the absolute
gamma ratios are
\[
    \left|\frac{\Gamma_\R(1+\mu_\nu)}
                     {\Gamma_\R(\mu_\nu)}\right|
                    \ll (3+|\mu_\nu|)^{1/2}
\]
by \cite[(5.11.1)]{DLMF} for large shifts and by
continuity for bounded shifts, including a zero
of the reciprocal at $\mu_\nu=0$. The conductor
power and the factors removing exceptional primes
at zero also contribute at most $e^{O(B)}$. This proves
the claimed residue bound using \eqref{eq:dsgauss}.

On $\Re z=-1/2$ the functional equation gives
\[
              |D^\circ(z)|\le
                      e^{O(B)}(3+|\Im z|)^{h_L},
\]
where $h_L$ here denotes the gamma count for $D$.
Indeed $\Re(1-\bar z)=3/2$ and $\smash{1-\bar z=z+2}$
on that line. Hence each absolute gamma ratio
is $|z+\mu_\nu|/(2\pi)$ by \cite[(5.5.1)]{DLMF},
with the limiting interpretation at zero.
The bound for $D^\circ(3/2)$ applies in modulus
on the whole line by positivity of its logarithmic
coefficients, and the removed and restored factors
again contribute at most $e^{O(B)}$. Thus the new line
contributes at most $\exp(O({\cal L})-3y/2)$ by
\eqref{eq:dsgauss}. Indeed with $v=(|t|-2T)_+$
one can use $3+|t|\le(3+2T)(1+v)$ and
$h_L\le B$, absorbing $(1+v)^{h_L}$ into
$e^{O(B)+Bv^2/2}$. On the horizontal sides it is
enough to work with each function fixed. Order at
most one bounds $\Xi_D$ by $e^{O_D(1+|t|^{3/2})}$
on this strip and Stirling's estimate bounds the
reciprocal gamma factors by $e^{O_D(1+|t|)}$.
Thus these integrals vanish, proving \eqref{eq:dsh}.

\smallskip
\noindent\emph{The sieve.}
Take $y\ge C_0{\cal L}$, $Y=y/10$, and write
$|r|=\sum_i r_i$. Define real weights
\[
        \lambda_r=(-1)^{|r|}G(Y-X_r)/G(Y),\qquad
        P(n)=\sum_{r\le n}\binom nr\lambda_r,
\]
where order and binomial coefficients are
coordinatewise, with product for the latter.
In particular $\lambda_0=1$, $|\lambda_r|\le1$,
and $P(n)=1$ if $n$ is a single occurrence of
an index $i$ with $x_i>Y$.
Expanding the square gives
\begin{equation}\label{eq:dssquare}
 \begin{split}
   &\sum_n A_n w(X_n-y)P(n)^2\\
   &\qquad=
   \sum_{r,d,e} A_r A_d A_e \lambda_{r+d}\lambda_{r+e}
                    H(y-X_r-X_d-X_e).
 \end{split}
\end{equation}
In each coordinate choose the two subsets counted
by the two binomial factors. Let $r_i$ count
their intersection, $d_i,e_i$ their respective
differences, and $m_i$ the unused elements.
The multinomial coefficient cancels $n_i!$ to
leave the four factorial denominators. Summing
over $m$ gives $H$ as stated. All choices of
$r,d,e$ are restricted to finite lists by the
weights, so the expansion is absolutely convergent.
Also
\[
       \sum_d A_d\lambda_{r+d}
                   =\frac{(-1)^{|r|}}{G(Y)}
                              \mathbf1_{\{X_r\le Y\}} .
\]
Indeed on expanding $G(Y-X_r-X_d)$, the terms
with $d+m=n$ give $A_n\sum_{d\le n}(-1)^{|d|}\binom nd$,
zero unless $n=0$.

Use \eqref{eq:dsh} in \eqref{eq:dssquare}.
The main term is therefore $\kappa W(0)/G(Y)$,
which is $O(1/(Ty))$ by \eqref{eq:dssum}.
Since $X_r+X_d+X_e\le2Y$ on the support, the error is
\[
   \ll G(Y)^3\exp(C_2{\cal L}-y+2Y)
           \le \exp(C_3{\cal L}-y/2)
           \ll 1/(Ty)
\]
by choosing $C_0$ large enough, since $\log T\le{\cal L}$.
In the nonnegative left side retain only the
single occurrences for $y\le x_i\le y+1/T$.
Multiplying by $y+1$ proves \eqref{eq:dssieve}.

\smallskip
\noindent\emph{A power sum bound.}
If $z_1,\ldots,z_N$ are complex numbers, $N\ge1$,
and $M=\max|z_i|>0$, then for each integer $K\ge1$
there is $K\le k<K+N$ with
\begin{equation}\label{eq:dspowers}
   \left|\sum_{i=1}^N z_i^{k+1}\right|
       \ge M^{k+1}(2/3)^K e^{-C_4N}
\end{equation}
for an absolute $C_4$. Here is a proof adapted
to $K$ large compared with $N$. Divide by a node
of maximum modulus, giving numbers $w_i$ in the
closed unit disk including one. Put
\[
 F(x)=\sum_i\frac{w_i^{K+1}}{1-w_i x},
       \qquad P(x)=\prod_i(1-w_i x).
\]
If $S$ is the largest of the first $N$ absolute
Taylor coefficients of $F$ at zero, then the
polynomial $PF$ of degree below $N$ has every
coefficient bounded by $2^N S$, since the sum of
the absolute coefficients of $P$ is at most $2^N$.

There is a circle $|x-1|=r$ with $1/4<r<1/2$
on which $|P(x)|\ge e^{-O(N)}$ everywhere.
For $|w_i|\le1/2$ each factor has modulus at
least $1/4$. For the others use
$\tfrac12|r-|1/w_i-1||$. The logarithm of this
last lower bound has mean bounded below absolutely
over the indicated interval, since the negative
part of $\log|v|$ is integrable on $\R$. Sum the
means and choose $r$. On this circle $|F|\le S e^{O(N)}$.
The integral of $x^KF(x)$ divided by $2\pi i$
around it has absolute value at least one, because
each enclosed pole contributes $-1$ per occurrence,
including the one at $x=1$. The upper bound from
the circle is $(3/2)^K S e^{O(N)}$. Rescale to
obtain \eqref{eq:dspowers}.

\smallskip
\noindent\emph{Locating zeros.}
Return to $L$ with the stated majorants, writing
$a_i$ for its own coefficients, possibly complex.
At $s=1+u+it$, $0<u\le1$, $|t|\le T+1$, put
$z_\rho=u/(s-\rho)$. We have
\begin{equation}\label{eq:dsresolvent}
     \sum_\rho |z_\rho|^2
        \le u\sum_\rho \Re\frac1{s-\rho}
        \ll 1+u{\cal L}=:M_0 .
\end{equation}
The first inequality uses $1+u-\beta\ge u$.
For the second apply the real-part identity
to $L$. The absolute logarithmic derivative of
its good part contributes $O(1/u+B)$ by
\eqref{eq:dspositive} for the majorants. The
exceptional, conductor and gamma terms contribute
$O({\cal L})$ as above with the additional
$\log(3+T)$ per gamma factor. The same proof
at $u=1$, $t=0$ gives
\begin{equation}\label{eq:dsglobal}
                   \sum_\rho(1+\gamma^2)^{-1}\ll B.
\end{equation}

It suffices to treat $0<u\le u_0$ for a small
constant $u_0$ depending only on $\epsilon_0$,
since \eqref{eq:dsglobal} gives a bound
$O(B(1+T^2))$ for the remaining range.
Suppose there is a zero with
$\beta\ge1-u$, $7u\le|\gamma|\le T$.
For every $t$ with $|t-\gamma|\le u$,
the corresponding $|z_\rho|$ is at least
$1/\sqrt5$. Retain all terms $|z_\rho|\ge1/100$
in \eqref{eq:dsresolvent}. Their number $N$
is at most $C_5 M_0$, and all have modulus at
most one. Put $K=\lceil A M_0\rceil$, with $A$
a sufficiently large constant depending only on
$\epsilon_0$.
By \eqref{eq:dspowers} some $K\le k<K+N\le2K$
has
\[
    \left|\sum_{\rm retained} z_\rho^{k+1}\right|
                           \ge 4^{-K}.
\]
Indeed the lower bound is at least
$(2/(3\sqrt5))^K e^{-O(N)}$ and $2/(3\sqrt5)>1/4$.
The other terms in the power sum contribute
$O(M_0\,100^{1-k})$ by \eqref{eq:dsresolvent}.

Differentiate the Hadamard logarithmic derivative
identity $k$ times and multiply by $(-1)^k u^{k+1}/k!$.
This gives
\begin{equation}\label{eq:dsderivative}
 \begin{split}
   &u\sum_i x_i a_i e^{-(u+it)x_i}\frac{(u x_i)^k}{k!}\\
   &\quad=r\left((u/s)^{k+1}+(u/(s-1))^{k+1}\right)
         -\sum_\rho z_\rho^{k+1}
         +O\left(u{\cal L}(2u/\epsilon_0)^k\right).
 \end{split}
\end{equation}
The error follows by Cauchy's estimate on a circle
of radius $\epsilon_0/2$ around $s$ for the gamma
and exceptional logarithmic derivatives. Their
sum is $O({\cal L})$ there as the corresponding
distances from the pole lines are at least
$\epsilon_0/2$. The differentiated Hadamard
sum is absolutely convergent by \eqref{eq:dsglobal}.
Since $|t|\ge6u$, the second pole term has modulus
at most $6^{-k-1}$. Take $2u_0/\epsilon_0\le1/100$.
Increasing $A$ makes the combined error from the
omitted zeros, the poles and the last term in
\eqref{eq:dsderivative} at most $4^{-K}/4$.

Write $Y_0=C_0{\cal L}$ and let $U_k(t)$ denote
the sum on the left of \eqref{eq:dsderivative}
restricted to $x_i\ge Y_0$. By \eqref{eq:dspositive}
with $v=1/Y_0$ we have
$\sum_{x_i<Y_0}x_i|a_i|\ll Y_0$, taking $C_0\ge1$.
The dropped terms hence contribute
\[
           \ll uY_0(euY_0/k)^k
\]
using $\log k!\ge\int_1^k\log v\,dv$.
Since $uY_0/k\le C_0/A$, we can fix $A$ large
enough to make this at most $4^{-K}/4$ as well.
For every $t$ in the indicated interval around
a zero we have proved
\begin{equation}\label{eq:dsdetect}
              \max_{K\le k<2K}|U_k(t)|\ge4^{-K}/2 .
\end{equation}

\smallskip
\noindent\emph{Counting by the mean square.}
The sum of the absolute coefficient masses of
$U_k(t)$ in each successive interval of length
$1/T$ starting at $Y_0$ is
\[
        \ll T^{-1}\sup_{x\ {\rm in\ interval}}
                  \left(u e^{-ux}\frac{(u x)^k}{k!}\right)
        \ll u/T
\]
by \eqref{eq:dssieve} for the majorants and
the exponential series. Their sum over all
intervals is $O(1)$. In fact the function inside
the supremum is unimodal of integral one over
$x>0$ by $k$ integrations by parts. Its total
variation is at most $2u$, which bounds the
upper-sum error by $2u/T$. Consequently
\begin{equation}\label{eq:dsmeansquare}
            \int_{-T-1}^{T+1}|U_k(t)|^2\,dt\ll u .
\end{equation}
Indeed insert $e^4 e^{-t^2/T^2}$ as a majorant
of the interval indicator. On expanding the
square, the integral kernel at $x_i,x_j$ has
modulus $\ll T\exp(-T^2(x_i-x_j)^2/4)$.
For each $x_i$ summing first against the $j$-masses
gives $O(u)$ by the interval bound and the
summable Gaussian tail. The bound on total mass
proves \eqref{eq:dsmeansquare}.

It follows from \eqref{eq:dsdetect} and
\eqref{eq:dsmeansquare} that the union of the
intervals under consideration has length $\ll K16^K u$.
At any given $t$ at most $O(M_0)$ of those
intervals contain $t$ by \eqref{eq:dsresolvent}
and the lower bound $1/\sqrt5$. Each has length
$2u$, so the count of those zeros is
$O(M_0K16^K)$. Finally the zeros with
$\beta\ge1-u$, $|\gamma|<7u$ are $O(M_0)$ in
number by \eqref{eq:dsresolvent} at $t=0$, since
each contributes at least $1/53$. This proves
\eqref{eq:dsdensity}.
\end{proof}

\subsection{Simultaneous zero estimates}
\label{ssec:dsfamily}
\sectionopening{In this subsection, we estimate zeros simultaneously for a finite family. Theorem~\ref{thm:dsfamily} permits different exceptional lists while keeping the parameters and the sequence $x_i$ fixed across the family.}

We need to count a zero repeatedly when it occurs
in many different Hecke functions. The following
version of the preceding argument allows the
characters and their conductors to vary. For the
Hecke case compare the log-free density estimate
of Thorner and Zaman \cite[Theorem~1.1, p.~4]{TZdensity}
for characters in a congruence class group, with
explicit exponents and a lower bound on the height
of the rectangle. Here we will need the rectangle
of height one even for fields with small root
discriminant. We prove the estimate with absolute
unspecified constants. We include a version for
products with a fixed cuspidal factor.

\begin{theorem}\label{thm:dsfamily}
Let $\mathcal V$ be a finite index set with
$\log(2+|\mathcal V|)\le B$. Use \eqref{eq:dscomp}
and \eqref{eq:dsheight} with common parameters and
list $x_i$, allowing the exceptional lists to vary.
Suppose a positive function $D_*$, functions
$D_{\nu\lambda}$ and targets $L_\nu$ have respective
coefficients in their logarithmic series
\[
       |b_i|^2,\qquad c_{\nu i}\overline{c_{\lambda i}},
                   \qquad c_{\nu i}\overline{b_i}
                              \quad(\nu,\lambda\in\mathcal V).
\]
Assume the pole indicator of $D_{\nu\lambda}$ is
$\mathbf1_{\nu=\lambda}$, and at most one target
has pole indicator one. Then uniformly for
$0<u\le1$ and $T\ge1$,
\begin{equation}\label{eq:dsfamily}
  \sum_{\nu\in\mathcal V}
     \#\{\rho\text{ of }L_\nu:\ \beta\ge1-u,\ |\gamma|\le T\}
                          \ll \exp(C u\mathcal L)
\end{equation}
with multiplicities, where the constants depend
only on $\epsilon_0$.
\end{theorem}

\begin{proof}
All targets satisfy the domination required in
Theorem~\ref{thm:dsdensity} by the arithmetic and
geometric mean inequality with $D_*,D_{\nu\nu}$.
We first prove an estimate for the whole family,
including the possible polar target.

\paragraph{A large sieve inequality on one interval.}
For $y\ge C_0\mathcal L$ and $I=[y,y+1/T)$
we claim
\begin{equation}\label{eq:dsbessel}
     \sum_\nu\left|\sum_{x_i\in I}c_{\nu i}v_i\right|^2
                    \ll\frac{1}{yT}\sum_{x_i\in I}|v_i|^2 .
\end{equation}
Here $C_0$ may be increased. In the construction
of \eqref{eq:dssquare} with $D=D_{\nu\nu}$ use
its own weights $\lambda_{\nu,r}$ and polynomial
$P_\nu(n)$ for each $\nu$. Write
\[
    C_\nu(n)=\prod_i c_{\nu i}^{n_i}/\sqrt{n_i!},
                        \qquad Y=y/10 .
\]
For complex coefficients $z_\nu$ consider
\[
      \sum_n w(X_n-y)
           \left|\sum_\nu z_\nu C_\nu(n)P_\nu(n)\right|^2.
\]
By the singleton terms this majorizes a fixed
positive constant times
$\sum_{x_i\in I}|\sum_\nu z_\nu c_{\nu i}|^2$.
The diagonal in the expanded expression contributes
$\ll (yT)^{-1}\sum_\nu|z_\nu|^2$ by precisely
\eqref{eq:dssquare} and its evaluation.

For $\nu\ne\lambda$ put
$A_{\nu\lambda}(n)=C_\nu(n)\overline{C_\lambda(n)}$.
These coefficients expand $D_{\nu\lambda}^\circ$
by exponentiation. In particular the analogue
of $H(v)$ in \eqref{eq:dsh} is
\[
       H_{\nu\lambda}(v)
       =\sum_n A_{\nu\lambda}(n) w(X_n-v)
                   \ll \exp(C_2\mathcal L-v)\qquad(v\ge0).
\]
Indeed use the same contour with no poles.
On the reflected line the estimate at real part
$3/2$ follows by absolute domination of the
logarithm by those of the two diagonals, and
all remaining estimates are unchanged.
Expanding $P_\nu(n)P_\lambda(n)$ as in
\eqref{eq:dssquare}, the cross coefficient of
$z_\nu\overline{z_\lambda}$ is
\[
 \sum_{r,d,e} A_{\nu\lambda}(r)A_{\nu\lambda}(d)
                 A_{\nu\lambda}(e)
     \lambda_{\nu,r+d}\lambda_{\lambda,r+e}
                    H_{\nu\lambda}(y-X_r-X_d-X_e).
\]
Only $X_r+X_d+X_e\le 2Y$ occurs. Cauchy--Schwarz
and \eqref{eq:dssum} give
\[
          \sum_{X_n\le Y}|A_{\nu\lambda}(n)|
                           \le e^{Y+O(B)}.
\]
Thus each cross coefficient is at most
$\exp(C_3\mathcal L-y+5Y)$ in absolute value.
Since $|\mathcal V|\le e^B$, the sum of cross
terms contributes $\ll(yT)^{-1}\sum_\nu |z_\nu|^2$
by taking $C_0$ sufficiently large. This proves
the dual of \eqref{eq:dsbessel}. The displayed
form follows by taking the supremum of the
corresponding bilinear pairing over
$\sum_\nu |z_\nu|^2\le1$.

\paragraph{The family mean square.}
Use Theorem~\ref{thm:dsdensity} for the possible target with
a pole and remove it from the family. For
$u>u_0$ the result follows from \eqref{eq:dsglobal}
times the cardinality bound, so suppose
$0<u\le u_0$.
Use $Y_0=C_0\mathcal L$, $K=\lceil A(1+u\mathcal L)\rceil$
with $A$ sufficiently large in terms of $C_0$.
For $K\le k<2K$ write
\[
       f_k(x)=u e^{-ux}(u x)^k/k!,\qquad
       U_{k,\nu}(t)=\sum_{x_i\ge Y_0}
                 x_i c_{\nu i}\overline{b_i} f_k(x_i)e^{-itx_i}.
\]
By \eqref{eq:dsderivative} and the proof of
\eqref{eq:dsdetect}, each target zero counted
in \eqref{eq:dsfamily} gives
\[
        \max_{K\le k<2K}|U_{k,\nu}(t)|\ge4^{-K}/2
                             \quad (|t-\gamma|\le u).
\]
This includes $\gamma=0$ since the two pole
terms are now absent.

We claim that
\begin{equation}\label{eq:dsfamilysquare}
      \sum_\nu\int_{-T-1}^{T+1}|U_{k,\nu}(t)|^2\,dt
                              \ll u.
\end{equation}
Use \eqref{eq:dsbessel} on each interval
$[y,y+1/T)$ with
$v_i=x_i\overline{b_i} f_k(x_i)\mathbf1_{\{x_i\ge Y_0\}}$.
We can use a cutoff $Y_0$ twice the lower threshold
in \eqref{eq:dsbessel}, increasing $A$ as needed.
Integrating in $y$ on the whole line bounds the
integral of the left hand side of \eqref{eq:dsbessel}
by
\[
       \ll T^{-2}\sum_{x_i\ge Y_0}x_i |b_i|^2 f_k(x_i)^2
                              \ll u/T^2 .
\]
Indeed each nonzero term has $y\asymp x_i$ for
an interval of length $1/T$. The last estimate
uses $\sup f_k\le u$ and \eqref{eq:dssieve} for
$D_*$ on successive intervals of length $1/T$,
with the upper-sum bound from
\eqref{eq:dsmeansquare}. These sums converge
absolutely, also with $|c_{\nu i} b_i|$ in
place of $|b_i|^2$ by diagonal domination.

The Fourier transform in $y$ of each inner sum
is $U_{k,\nu}(t)\int_{-1/T}^0 e^{-itv}\,dv$.
The integral has modulus
$T^{-1}|\operatorname{sinc}(t/(2T))|\gg1/T$
for $|t|\le T+1$. Plancherel therefore gives
\eqref{eq:dsfamilysquare}. One may first truncate
the sums and pass to the limit by absolute
convergence and the bound just proved.

For each fixed $\nu,t$ the intervals used to locate zeros
overlap at most $O(1+u\mathcal L)$ times, by
\eqref{eq:dsresolvent}. Their lengths are $2u$.
Summing the mean square over the possible $k$
bounds the total count by
$O((1+u\mathcal L)K16^K)$ as before. This proves
\eqref{eq:dsfamily}.
\end{proof}

\begin{corollary}\label{cor:dshecke}
Let $D$ range over number fields and put $n=[D:\Q]$.
Sum over all distinct finite-order Hecke characters
$\xi$ of $D$ with $N\mathfrak f(\xi)\le Q_0$,
where $Q_0\ge1$. Uniformly for $T\ge1$ and $0<u\le1$,
\begin{equation}\label{eq:dshecke}
  \sum_\xi \#\{\rho\text{ of }L_D(s,\xi):
                   \beta\ge1-u,\ |\gamma|\le T\}
    \ll \exp\!\left(C u\big(\mathcal H(D)+\log Q_0+
                                  n\log(3+T)\big)\right)
\end{equation}
with absolute constants. For $\pi$ of type
\eqref{eq:infty} with no solvable match, and $D$
obtained by a cyclic tower from $F_\omega$, the
same bound with constants depending on $\pi,F$
holds for
\[
             L(s,\tau_{i,D}\times(\tau_{j,D}\otimes\xi)),
                     \qquad 0\le i,j\le4.
\]
\end{corollary}

\begin{proof}
First the logarithm of the number of characters
plus two is $O(\mathcal H(D)+\log Q_0)$.
Indeed the number of ideals of norm at most $X$
is at most $X^2\zeta_D(2)\le X^2\zeta(2)^n$ by
Euler factors. Each ordinary class has a
representative of norm at most $2^n\sqrt{d_D}$.
For this take an integral ideal $\mathfrak a$
in the inverse class. Its lattice in the real
coordinates of the real and complex embeddings
has covolume $2^{-r_2}\sqrt{d_D}N\mathfrak a$,
where $r_2$ is the number of complex places,
by the discriminant determinant and the index
of the ideal. Take a box of side $L$ and volume
$L^n=2\cdot2^{-r_2}\sqrt{d_D}N\mathfrak a$.
Two distinct points are congruent modulo the
lattice by integration over a fundamental domain.
Their difference gives a nonzero $\alpha\in\mathfrak a$
with $|N_{D/\Q}\alpha|\le2^{r_2}L^n$, so
$(\alpha)/\mathfrak a$ suffices. For characters
of conductor dividing $\mathfrak f$, the number
is at most the ordinary class number times
$2^n N\mathfrak f$. Indeed restriction to infinite
signs and finite local units modulo $\mathfrak f$
gives at most this latter factor of choices, and
the ratio for a fixed restriction factors through
the ordinary class group. Sum over
$N\mathfrak f\le Q_0$.

For the first assertion take the indices
$w^k$ at all prime powers of $D$, $x_{w,k}=k\log q_w$,
and put
\[
       b_{w,k}=(kq_w^k)^{-1/2},\qquad
       c_{\xi,w,k}=b_{w,k}\xi(w)^k,
\]
using zero at a ramified prime of $\xi$. Then
$D_*=\zeta_D$ and $D_{\xi\psi}$ is the Hecke
function of $\xi\bar\psi$ with the Euler factors
at the union of their ramified sets omitted in
its logarithmic expansion. The conductor of the
ratio divides the product of the conductors.
The pole conditions follow from triviality of
a ratio precisely for identical characters.
The analytic conditions follow as in the
degree-one case of Corollary~\ref{cor:sharpind}
below. One may thus take $h=n$, $\epsilon_0=1$,
and $B$ a fixed sufficiently large multiple of
$\mathcal H(D)+\log Q_0$ for all these functions.

For the second assertion replace $b_{w,k}$ by
the trace of the $k$-th powers of the unramified
roots of $\tau_{i,D}$ divided by $\sqrt{k q_w^k}$,
and $c_{\xi,w,k}$ by the same expression for
$\tau_{j,D}\otimes\xi$. Use zero wherever the
respective representation is ramified.
The function $D_*$ is the product of $\tau_{i,D}$
with its dual and $D_{\xi\psi}$ is the product
of $\tau_{j,D}\otimes\xi$ with the dual of
$\tau_{j,D}\otimes\psi$. For each product remove
from the logarithmic series the union of the two
ramified sets. Since the $\tau_{i,D}$ are self-dual,
the coefficient identities then follow from the
unramified Euler products. No $\tau_{j,D}$ has
a nontrivial finite-order self twist by persistence
of cuspidality under cyclic base change. The pole
conditions therefore hold by the same argument
as for \eqref{eq:indexplicit}. The analytic
verification for these products and the local
root bound with $\epsilon_0=1/13$ are those of
Corollary~\ref{cor:sharpind}. Use
$h=25n$ and a sufficiently large multiple of
$\mathcal H(D)+\log Q_0$ for $B$, now depending
on $\pi,F$. This suffices also for the removed
factors since each ramified set has sum of
logarithmic norms bounded by the logarithmic
conductor, by \eqref{eq:indtowercost} and the
twist bound used there. Apply
Theorem~\ref{thm:dsfamily} in each case.
\end{proof}

\begin{corollary}\label{cor:dsperm}
In Theorem~\ref{thm:permonce} the second size
assumption can be replaced by $B=o(P)$, still
with $l/2$ as the threshold in \eqref{eq:permmin}.
\end{corollary}
\begin{proof}
Use $x_i=n\log q_v$, $a_i=c(v,n)/(n q_v^n)$,
empty exceptional list, and $\epsilon_0=1$.
For fixed $T$ we have $\mathcal L\ll_T B$ since
$h\le B$. For $0<|\gamma|\le2T$,
\eqref{eq:permregion} gives $1-\beta\ge c_T/B$.
Partition $1-\beta$ into intervals
$[n c_T/B,(n+1)c_T/B)$, $n\ge1$.
By \eqref{eq:dsdensity} there are $\ll_T e^{C_T n}$
zeros in each such interval, using $u=1$ if
the upper endpoint exceeds one. Hence
\begin{equation}\label{eq:dsnonreal}
      \sum_{0<|\gamma|\le2T}e^{-(1-\beta)P/2}
                     \ll_T e^{-c_T P/(4B)}
\end{equation}
for $P/B$ sufficiently large in terms of $T$,
by summing a geometric series. In \eqref{eq:permband}
the low nonreal zeros therefore contribute
$O_w(B/P^2+\exp(-c_wP/B))$ with the new constants.
The other terms are unchanged. This gives
\eqref{eq:perml} and the conclusion.
\end{proof}

\subsection{Sharp intervals with growing field degree}
\label{ssec:sharpdegree}
\sectionopening{In this subsection, we combine the density estimate with the gap \eqref{eq:sharpgap} for nonreal zeros. Theorem~\ref{thm:sharpinterval} gives the estimate used in Corollaries~\ref{cor:sharpfield} and~\ref{cor:sharpind}.}

Here we give an application of the sieve and
density bound with no conjectural assumption. It
strengthens Theorem~\ref{thm:indmove} and applies
also to ordinary prime ideal counts. We retain
the possible effect of a real zero.

\begin{theorem}\label{thm:sharpinterval}
Use the data for $L$ and its positive majorants
in Theorem~\ref{thm:dsdensity}, taking $h\le B$,
as one may by \eqref{eq:dsheight}. Suppose the
nonreal zeros satisfy, for some fixed $a_0>0$,
\begin{equation}\label{eq:sharpgap}
   1-\beta\ge
      \frac{a_0}{B+(h+1)\log(3+|\gamma|)}
                         \qquad (\gamma\ne0).
\end{equation}
Fix $l>0$ and $0<a\le1$. Set
\[
 \begin{split}
   R&=\min\{P/B,\sqrt{P/(h+1)}\},\\
   I_P(\beta)&=\int_0^l\frac{P}{P+y}
                          e^y e^{-(1-\beta)(P+y)}\,dy .
 \end{split}
\]
For $R$ sufficiently large we have, with some $c>0$,
\begin{equation}\label{eq:sharpinterval}
 \sum_{P\le x_i<P+l} P a_i e^{x_i-P}
   = r I_P(1)-
       \sum_{\substack{\rho=\beta\ \mathrm{real}\\
                       1-\beta\le a/B}}
                           I_P(\beta)+O(e^{-c R}).
\end{equation}
Only the coefficients of $\log L^\circ$ occur.
The constants here depend only on $l,\epsilon_0,a_0,a$.
In particular \eqref{eq:sharpinterval} has no
additional factor depending on the number of
gamma factors.
\end{theorem}

\begin{proof}
Put $k=\lfloor R\rfloor$ and $T=e^k$. We may take
$k\ge8$ and as large as needed below. We have
\begin{equation}\label{eq:sharpheight}
            B+(h+1)\log(3+2T)\ll P/k,\qquad k\le\sqrt P .
\end{equation}
Let $\mu=\sum_i x_i a_i\delta_{x_i}$ and use
$|\mu|$ for total variation. From the majorants
and \eqref{eq:dspositive} with $v=1/(1+Y)$,
and from \eqref{eq:dssieve}, respectively,
\begin{align}
        |\mu|([0,Y])&\ll 1+Y+B\qquad(Y\ge0), \notag\\
        |\mu|([Y,Y+\lambda])&\ll\lambda+1/T
                      \qquad(Y\ge P/2,\ \lambda\ge0).
                                            \label{eq:sharpmass}
\end{align}
For the second assertion cover the interval by
intervals of length $1/T$, using \eqref{eq:sharpheight}
to meet the lower cutoff for $Y$.

\smallskip
\noindent\emph{Smoothing the endpoints.}
Use the probability density
\[
       \Phi(v)=\frac{T}{2k b_k}
                  \operatorname{sinc}^{2k}\!\left(\frac{Tv}{2k}\right),
       \qquad b_k=\int_\R\operatorname{sinc}^{2k}(x)\,dx .
\]
Its Fourier transform is supported on $[-T,T]$,
by the representation of sinc as an average of
exponentials. More explicitly $\Phi$ is a constant
times the Fourier transform of the density of
a sum of $2k$ independent uniform variables on
$[-T/(2k),T/(2k)]$. This density is continuous
and $\Phi$ integrable, so Fourier inversion applies.
Also $b_k\gg1/k$ by integrating over $|x|\le1/k$,
using $\operatorname{sinc}(x)\ge1-x^2/6$ there.
For $1\le j\le k$ we have
\begin{equation}\label{eq:sharpmoment}
       \int |v|^j\Phi(v)\,dv\ll k(2k/T)^j .
\end{equation}
Indeed use $\min(1,|x|^{-1})$ as a bound for
the absolute sinc. In particular all these moments
are bounded by an absolute constant.

Let $f(y)=e^yP/(P+y)$ on $[0,l)$ and zero
elsewhere, $w=f*\Phi$. The transform
$\widehat w(t)=\int w(y)e^{-ity}\,dy$ is $C^k$
by \eqref{eq:sharpmoment}, supported in $[-T,T]$,
and
\begin{equation}\label{eq:sharpnormal}
  \begin{split}
    \|\widehat w^{(j)}\|_\infty
       &\le\int (1+|y|)^j w(y)\,dy\le C_l^{j+1}
                                               \quad(0\le j\le k),\\
    \int\left(|w(x-P)-f(x-P)|+w(-x-P)\right)d|\mu|(x)
       &\ll_l k^2/T .
  \end{split}
\end{equation}
The first inequality with the last bound follows
by the binomial formula and the bounded moments.
For the second, average the translates $f(x-P-v)$.
When $|v|\le1$, the change across the two endpoints
contributes $O_l(|v|+1/T)$ by \eqref{eq:sharpmass}.
Elsewhere the derivative bound on the interior
contributes $O_l(|v|)$ after integration on an interval
of bounded length. For $1<|v|\le P/2$ the contribution
is $O_l(1)$ by the same local mass estimate.
For $|v|>P/2$ the total mass bound up to
$P+|v|+l$ gives $O_l(|v|)$, since $B\le P$.
The reflected translate $f(-x-P-v)$ contributes
only for $|v|\ge P$. Integrating these bounds
and using \eqref{eq:sharpmoment} at $j=1$ proves
\eqref{eq:sharpnormal}.

\smallskip
\noindent\emph{The vertical integral.}
Use \eqref{eq:permband} for the real part of
$-(L^\circ)'/L^\circ$ at $\sigma+it$,
$1<\sigma\le2$. With $I_\sigma(z)$ defined
there for the present $w$ we obtain
\begin{equation}\label{eq:sharpvertical}
 \begin{aligned}
   &\int e^{-(\sigma-1)x}
               \big(w(x-P)\,d\mu(x)+w(-x-P)\,d\overline\mu(x)\big)\\
   &\qquad=r\big(I_\sigma(1)+I_\sigma(0)\big)
         -\sum_{|\gamma|\le2T}\overline{I_\sigma(\rho)}+O(e^{-k}).
 \end{aligned}
\end{equation}
Here we take the complex conjugate of the entire
Fourier integral in \eqref{eq:permband}. Indeed
before conjugation the real part of the logarithmic
derivative gives for a coefficient $c$ at $x$
the pairing $c\,w(-x-P)+\bar c\,w(x-P)$ by
Fourier inversion. Conjugating puts $c$ on the
interval centred at $P$ since $w$ is real.
The zero sum for fixed $\sigma>1$
can be integrated termwise by \eqref{eq:dsglobal}
and the $O(\gamma^{-2})$ bound for the Poisson
kernel when $|\gamma|>2T$.

Here are the details giving the uniform error.
On $|t|\le T$ the conductor, gamma and removed
Euler terms in the logarithmic derivative,
before taking real parts, are holomorphic in a
disk of radius $\epsilon_0/2$ about each point
of integration and bounded by
$O_{\epsilon_0}(\mathcal L)$ there, as in
\eqref{eq:dsderivative}. The Poisson kernels
of zeros with $|\gamma|>2T$, viewed as rational
functions of $t$, are holomorphic in the same
disks with total absolute bound $O(B)$ by
\eqref{eq:dsglobal}. Indeed both denominator
factors have modulus $\gg|\gamma|$ there.
By Cauchy's estimates their derivatives of order
$j$ on the interval, also after taking real parts
there, contribute $O(\mathcal L j! (2/\epsilon_0)^j)$.
Multiply by $\widehat w(t)$ and integrate against
$e^{-itP}$ by parts $k$ times. The boundary terms
vanish by the compact support and $C^k$ regularity.
By \eqref{eq:sharpnormal} and the product rule the
resulting error is at most
\[
              \ll T\mathcal L(C k/P)^k\ll e^{-k}.
\]
For the last bound use \eqref{eq:sharpheight}
and $P^{1-k}\le (k^2)^{1-k}$. This proves
\eqref{eq:sharpvertical}. Let $\sigma\downarrow1$.
The left side converges by \eqref{eq:sharpnormal}.
For the finitely many remaining terms use the
integral
\[
        I_1(\rho)=\int w(x-P)e^{-(1-\beta)|x|}
                                            e^{-i\gamma x}\,dx ,
\]
which also gives the limits at $0$ and $1$.

\smallskip
\noindent\emph{The remaining zeros.}
For $|\gamma|\le2T$ we have
\[
       |I_1(\rho)|\ll_l e^{-(1-\beta)P/2}
                                     +(C_l/P)^k
\]
by splitting at $x=P/2$ and using
\eqref{eq:sharpnormal} at $j=k$ on the tail.
There are $O(BT^2)$ such terms by
\eqref{eq:dsglobal}, so the second bound contributes
$O(e^{-k})$ in total, again by $P\ge k^2$.
The same inequalities dispose of $I_1(0)$.
Except for the real zeros in \eqref{eq:sharpinterval}
we have
\[
           1-\beta\ge c_0/\mathcal L,\qquad
                         \mathcal L=B+(h+1)\log(3+T),
\]
by \eqref{eq:sharpgap}, with $c_0>0$ depending
only on $a,a_0$. Partition into intervals of width
$c_0/\mathcal L$ as in \eqref{eq:dsnonreal}.
Theorem~\ref{thm:dsdensity} at height $2T$ gives
a total contribution for the first bound of
\[
       \ll \sum_{n\ge1}\exp(C n-c_0n P/(2\mathcal L))
                           \ll e^{-c' k}
\]
by \eqref{eq:sharpheight}. The constants
do not depend on $T=e^k$.

There are $O(1)$ retained real zeros by
\eqref{eq:dsdensity} at height one and $h\le B$.
For each and for the pole at one,
$I_1(\beta)=I_P(\beta)+O_l(k^2/T)$ because
$x\mapsto e^{-(1-\beta)|x|}$ is Lipschitz with
constant at most one, and \eqref{eq:sharpmoment}
bounds the first absolute moment of the smoothing.
Finally by \eqref{eq:sharpnormal} the left side
of \eqref{eq:sharpvertical} at $\sigma=1$ equals
$\int f(x-P)\,d\mu(x)$ up to $O_l(k^2/T)$.
This proves \eqref{eq:sharpinterval}.
\end{proof}

\paragraph{Application to number fields.}
For a field $D$ and $P>0$ let
\[
       \Xi(D,P)=\min\left\{P/\mathcal H(D),
                                    \sqrt{P/[D:\Q]}\right\}.
\]
The use of $\Xi(D,P)$ here is as a real parameter.
Along a sequence, $\Xi(D,P)\to\infty$ if and only if
$\mathcal H(D)=o(P)$.

\begin{corollary}\label{cor:sharpfield}
In Lemma~\ref{lem:overcount} one has
\eqref{eq:overcount} for $\mathcal H(D)=o(P)$,
with error
\[
                         O_{F,l}(\exp(-c\Xi(D,P)))
\]
in place of $O_J(P^{-J})$, for some $c>0$
depending only on $F,l$. In particular
\eqref{eq:arbitraryfield} holds under this
weaker size condition.
\end{corollary}
\begin{proof}
Use $L=\zeta_D$ with empty exceptional list. Its
own coefficients are nonnegative and
$x_i=k\log q_w$, $a_i=q_w^{-k}/k$ for each
finite place $w$ of $D$ and integer $k\ge1$.
The analytic assumptions are the trivial case
of \cite[\S3.1]{Thorner}, with $B\asymp\mathcal H(D)$,
$h=[D:\Q]$ and shifts zero and one.
The argument of \eqref{eq:permregion} gives
\eqref{eq:sharpgap}, retaining the more precise
error $O(B+h\log(3+|t|))$ in \eqref{eq:permd1}
by bounding each gamma term separately. The
same single-entry argument as in
Lemma~\ref{lem:overcount} gives at most one
real zero in the indicated range. One can take
$B$ a fixed multiple of $\mathcal H(D)$ and adjust
the fixed $a$ in \eqref{eq:sharpinterval}
accordingly.

In \eqref{eq:sharpinterval} each prime power in
the interval thus has weight $Pe^{-P}/k$. With
$w\mid v$ over $F$, those with $k f(w/v)\ge2$
have $q_v\le e^{(P+l)/2}$, so their total weight
is $O_{F,l}(P^3e^{-P/2})$ by counting possible
$v$, places above them and exponents, using
$[D:\Q]\le P$. The other terms give
$P e^{-P}\sum_{v\in\mathcal I(P)}R_D(v)$.
Applying the same formula over $F$ itself gives
$P e^{-P}\#\mathcal I(P)=I_P(1)+O_{F,l}(e^{-c\sqrt P})$,
since any retained real zero for $F$ is fixed
strictly below one. Division proves the result.
\end{proof}

\begin{corollary}\label{cor:sharpind}
In Theorem~\ref{thm:indmove} replace
\eqref{eq:indheight} by $\mathcal H(E)=o(P)$.
The estimate \eqref{eq:moving} then holds with
right side
\[
           \frac1{55}
                 +O_{\pi,F,l}(\epsilon_P+e^{-c\Xi(E,P)}).
\]
Under \eqref{eq:fivemoduli} the right side can be
replaced by $1/120+O_{\pi,F,l}(e^{-c\Xi(E,P)})$.
Here $c>0$ may depend on $\pi,F,l$.
In Corollary~\ref{cor:indroots} it therefore
suffices that
\begin{equation}\label{eq:sharproots}
                        d\log(2dH(f_P))=o(P).
\end{equation}
\end{corollary}

\begin{proof}
The conductor estimates through \eqref{eq:indtotal}
use no bound on $P$. Write $A=\tau_{i,\nu}$ and
$C=\tau_{j,\nu}\otimes\xi_\nu$ as in that proof.
Use the three products for
\[
              A\times C,\qquad A\times\widetilde A,\qquad
                                     C\times\widetilde C
\]
with the first the target and the other two positive
majorants.
They satisfy \eqref{eq:dscomp} with empty
exceptional list. Indeed they are products of
unitary cuspidal representations of ranks at
most five with the required normalization on the
positive centre and finite-order central characters.
The pole indicators are $r_{ij,\nu},1,1$, as in
the proof of \eqref{eq:indexplicit}. For each
product take
\[
      x_{w,k}=k\log q_w,\qquad a_{w,k}=
       \frac{\Lambda(w^k)}{(k\log q_w)q_w^k},
\]
where the primes $w$ are in $D_\nu$, $k\ge1$, and
the indices here range over all pairs
$(w,k)$. By \cite[Theorem~3.1 and (3.4)--(3.7),
pp.~6--7]{Thorner}, the diagonal logarithmic
coefficients are nonnegative, and the square of
the absolute value of a target coefficient is
at most the product of the two corresponding
diagonal coefficients, including at ramified
places. This gives the required domination by
their sum. In particular the series for the
logarithms converge absolutely to the right of
one, by (3.6) there first on the diagonals and
then by domination. The logarithms are fixed by
the Euler products at large real part. The local
bounds allow $\epsilon_0=1/13$ as before.
The completed products have the required
reflection and order and do not vanish at either
endpoint after removal of the poles, by the
references used for \eqref{eq:movder}.

Take $B_\nu$ a sufficiently large constant multiple
of $R_\nu(0)$ from the proof of
Theorem~\ref{thm:indmove} and
$h_\nu=25[D_\nu:\Q]$. This works for the three
products simultaneously by the conductor comparison
\cite[Lemma A.1]{Watt}, since duality preserves the
conductors. We have \eqref{eq:sharpgap} by the
argument following \eqref{eq:indtotal} for all
$\xi_\nu$, including nonreal twists.
Set $R_\nu^*=\min(P/B_\nu,\sqrt{P/(h_\nu+1)})$.
The sum of the $B_\nu$ is $O_{\pi,F}(\mathcal H(E))$
by \eqref{eq:indtotal}, and
$\sum_\nu h_\nu\ll_{\pi,F}[E:\Q]$ by
\eqref{eq:inddiscr}. Thus
$R_\nu^*\gg_{\pi,F}\Xi(E,P)$ and
\begin{equation}\label{eq:sharpaggregate}
 \sum_\nu e^{-c_1 R_\nu^*}
 \ll e^{-c_2\Xi(E,P)}\sum_\nu (R_\nu^*)^{-2}
 \ll_{\pi,F} e^{-c_2\Xi(E,P)}
\end{equation}
for every fixed $c_1>0$ and suitable $c_2>0$.
For the last step sum $(B_\nu/P)^2+(h_\nu+1)/P$.

Apply \eqref{eq:sharpinterval} with $l$ as in
\eqref{eq:moving} to each target and sum over
$\nu$. Omit all subtracted real zero terms for
an upper bound. We obtain \eqref{eq:indexplicit}
for the sharp weight $P/(P+y)$ on $0\le y<l$,
with main term $\mathbf1_{i=j}e^P I_P(1)$
and error $O_{\pi,F,l}(e^{P-c_2\Xi(E,P)})$.
The omitted rational primes in the reassembly
after \eqref{eq:indexplicit} now have logarithms
$o(P)$ individually, by the same argument there
using \eqref{eq:indtowercost}, \eqref{eq:indtotal}
and $\mathcal H(E)=o(P)$. So none lies below a
prime in $\mathcal I(P)$. Their total logarithmic
mass is polynomial in $P$ as in that proof.
All their powers in the interval contribute
$O_{\pi,F,l}(e^{(1-\epsilon_0)P}P^{C})$
for a fixed $C$, by the local root bound.
This is absorbed by the stated error.

Use the same nonnegative polynomial combinations
as in \eqref{eq:sharp120} and the proof of
Theorem~\ref{thm:moving}. After reassembly the
first power over a prime under consideration
contributes at least
\[
     P[W:E]R_E(v)\big(55^2-O(\epsilon_P)\big)
\]
in the general case, by the mean value theorem on
the fixed polynomial near two. Under
\eqref{eq:fivemoduli} it contributes exactly
$120P[W:E]R_E(v)$, since $b_v=2$ there for all
large $P$. The main term multipliers are $55$
and $1$, respectively. The estimate for
$\#\mathcal I(P)$ from Corollary~\ref{cor:sharpfield}
now gives the two assertions.

Finally \eqref{eq:sharproots} implies
$\mathcal H(K_P)=o(P)$ by the same estimate
on integral spanning elements used for
Corollary~\ref{cor:movingroots}, hence also
$\mathcal H(E)=o(P)$ uniformly over subfields.
For $K_P F_\omega$ use the conductor bound after
\eqref{eq:growcost}. Thus the index and inclusion
argument of Corollary~\ref{cor:indroots} applies
with Corollary~\ref{cor:sharpfield} for the ordinary
count.
\end{proof}

\subsection{Relative errors for all classes of a moving Galois group}
\label{ssec:sharpclass}
\sectionopening{In this subsection, we estimate the relative error uniformly in the conjugacy class when $\mathcal H(M)=o(P)$. The term $\chi_M(g)e(M,P)$ in Theorem~\ref{thm:sharpclass} accounts for a possible exceptional zero.}

We give the resulting class estimate, retaining the
effect of a possible real zero. We use cyclic
induction and the degree-uniform bounds above.
For earlier uniform results on the Chebotarev
density theorem with a possible exceptional term
see \cite[Theorem~1.1, p.~2]{TZ}.

Let $M/F$ be finite Galois with group $G$. Use the
notation of Corollary~\ref{cor:sharpfield} for $M$.
Put
\[
     e(M,P)=I_P(\beta_M)/I_P(1)
\]
if there is a real zero of $\zeta_M$ at $\beta_M$
with $1-\beta_M\le a/\mathcal H(M)$, using the
small absolute $a$ of Lemma~\ref{lem:overcount}.
Let $\chi_M$ denote its real character from
Lemma~\ref{lem:overdescent}, possibly trivial.
Otherwise put $e(M,P)=0$ and $\chi_M=1$.
If there is such a zero we have
$0< e(M,P)\le\exp(-(1-\beta_M)P)$.

\begin{theorem}\label{thm:sharpclass}
For $\mathcal H(M)=o(P)$, uniformly in all $g\in G$,
\begin{equation}\label{eq:sharpclass}
 \frac{\#\{v\in\mathcal I(P):\Frob_v\sim g\}}
                  {\#\mathcal I(P)}
      =\frac{|g^G|}{|G|}
           \left(1-\chi_M(g)e(M,P)
                      +O_{F,l}(e^{-c\Xi(M,P)})\right).
\end{equation}
Here $g^G$ is the conjugacy class of $g$, and
$c>0$ depends only on $F,l$. In particular the
error in averaging an arbitrary class function
$\varphi$ against the measure
$(1-\chi_M e(M,P))\,d\mu_G$ is
\[
                  \ll_{F,l} e^{-c\Xi(M,P)}
                               \int_G|\varphi|\,d\mu_G ,
\]
where $\mu_G$ denotes uniform probability.
\end{theorem}

\begin{proof}
Take $U=\langle g\rangle$ and $D=M^U$. For each
character $\psi$ of $U$ apply
Theorem~\ref{thm:sharpinterval} to
$L_D(s,\psi)$ with majorant $\zeta_D$.
Indeed the characters are of finite order and
all prime-power coefficients in the logarithm are
in modulus at most the corresponding coefficients
for $\zeta_D$, including at ramified primes.
The analytic assumptions with $\epsilon_0=1$
hold by \cite[\S3.1 and p.~1]{Thorner}, since
all shifts are zero or one, with complex places
split into real gamma factors. Take
\[
     B_\psi=C\big(\mathcal H(D)+
                   \log N\mathfrak f(\psi)\big),\qquad h=[D:\Q]
\]
with a sufficiently large fixed $C$.
The nonreal zero exclusion \eqref{eq:sharpgap}
follows from \eqref{eq:movzero} with the two
characters $1,\psi$ in place of the two cusps.
For a real character use precisely the single
or two-character argument there. For a nonreal
character use the three entries $1,\psi,\bar\psi$
at ordinates $0,t,-t$ as after \eqref{eq:indtotal}.
The conductors of the ratios divide
$\mathfrak f(\psi)$ and the only pole terms
are the three diagonal ones. All omitted places
are controlled by the same log conductor. Thus
the constants of \eqref{eq:sharpgap} are absolute.

The conductor formula for the regular representation
of $U$ gives
\[
       \sum_{\psi\in\widehat U}B_\psi=C\mathcal H(M),
           \qquad \sum_{\psi\in\widehat U}h=[M:\Q]
\]
as in \eqref{eq:inddiscr}. Hence
\eqref{eq:sharpaggregate} bounds the sum of the
absolute errors from \eqref{eq:sharpinterval} by
$O(e^{-c\Xi(M,P)})$. Choose its real cutoff
parameter $a'$ so that $a'/B_\psi\ge a/\mathcal H(M)$,
decreasing the common $a$ if needed. This causes no
problem for the earlier estimates, which hold for
any sufficiently small fixed $a$. Every retained
real zero belongs to $\zeta_M$, with multiplicities
added across the characters. This follows by the
cyclic decomposition of the regular representation
as in Lemma~\ref{lem:overdescent}. The real zeros
with $1-\beta>a/\mathcal H(M)$ amongst them contribute
$O_l(e^{-cP/\mathcal H(M)})$ in total. In fact
group these zeros by intervals
of width $a/\mathcal H(M)$ for $1-\beta$ and use
\eqref{eq:dsdensity} for $\zeta_M$ at height one
as in \eqref{eq:dsnonreal}. If $\beta_M$ occurs,
it contributes in the single character
$\psi=\chi_M|_U$, by the restriction calculation
in the proof of Lemma~\ref{lem:overdescent}.

Multiply the estimates by $\overline{\psi(g)}$
and sum. The result for the prime side is
\[
     I_P(1)-\chi_M(g)I_P(\beta_M)+O_l(e^{-c\Xi(M,P)}),
\]
with the customary omission when the zero is
absent. For a place $w$ of $D$ above $v$ of $F$,
all terms at powers $k$ with $k f(w/v)\ge2$
contribute $O_{F,l}(P^3 e^{-P/2})$ in total by
the same count as for
Corollary~\ref{cor:sharpfield}, since
$|\widehat U|[D:\Q]=[M:\Q]\le P$ eventually.
For the other terms $v$ lies in the interval, hence
is unramified in $M$ for large $P$, because the
logarithms of all rational prime divisors of
$d_M$ are $o(P)$. The coset formula gives the
contribution
\[
  P e^{-P}\sum_{\psi\in\widehat U}\overline{\psi(g)}
                   \big(\Ind_U^G\psi\big)(\Frob_v)
      =P e^{-P}|C_G(g)|\mathbf1_{g^G}(\Frob_v).
\]
Indeed expanding the induction formula leaves
one for each conjugating element carrying the
Frobenius to $g$, by character orthogonality on
$U$. Divide by $|C_G(g)|$ and use the denominator
estimate for $F$ in Corollary~\ref{cor:sharpfield}.
This proves \eqref{eq:sharpclass}. The class-function
version follows by summing absolute errors.
\end{proof}

\paragraph{Shrinking intervals.}
The absolute estimate \eqref{eq:sharpinterval}
is uniform for $0<l\le l_0$ with constants
depending on $l_0$. Indeed the endpoint estimate
uses only two jumps and a uniform bound on the
function and its interior derivative. The moment
bounds use only the upper bound on the support.
All estimates before division by
$P e^{-P}\#\mathcal I(P)$ in
Corollaries~\ref{cor:sharpfield}, \ref{cor:sharpind}
and Theorem~\ref{thm:sharpclass} are then uniform
as well.
Since $I_P(1)\asymp_{l_0}l$, division
introduces at most a factor $O_{l_0}(1/l)$ in
the exponential errors, provided $l$ dominates
the error in the fixed-field estimate. Thus all
three results hold with a possibly smaller $c$
even for
\[
                 \exp(-c_3\Xi(V,P))\le l\le l_0 ,
\]
where $V$ is $D,E,M$ respectively and $c_3>0$
is sufficiently small in terms of the fixed data.
In the induced bound the $O(\epsilon_P)$ term
comes from the relative size of the first-power
coefficient and is unchanged.

\subsection{Individual abelian classes at the conductor scale}
\label{ssec:absharp}
\sectionopening{In this subsection, we work with individual classes of an abelian group $U$. Theorem~\ref{thm:absharp} separates the real zero contributions in \eqref{eq:absharp} under $B_1=o(P)$.}

We sharpen the height condition when the prime
counts can be expressed over an intermediate field
by abelian characters. Both the base and the group
may vary. For an abelian extension $L/D$ with
$D\supset F$ write $U=\Gal(L/D)$ and set
\[
  B_1=\mathcal H(D)+\max_{\xi\in\widehat U}
                                 \log N\mathfrak f(\xi),
        \qquad R_1=\min(P/B_1,\sqrt{P/[D:\Q]}).
\]
For the ordinary prime count use $a(w)=1$ and
$L_\xi(s)=L_D(s,\xi)$, with $r=1$. We also allow
the following products when $D$ is reached from
$F_\omega$ by a cyclic tower, $\pi$ has type
\eqref{eq:infty}, has no solvable match and
satisfies \eqref{eq:fivemoduli}. For fixed
$0\le i,j\le4$ take
\[
  L_\xi(s)=L(s,\tau_{i,D}\times(\tau_{j,D}\otimes\xi)),
    \qquad a(w)=U_i(t_w)U_j(t_w),\qquad
            r=\mathbf1_{i=j},
\]
where $t_w$ is the normalized trace of $\pi_D$.
As usual primes of degree one over $F$ have
residue degree one, with the underlying prime of
$F$ in the specified interval.

\begin{theorem}\label{thm:absharp}
Suppose $B_1=o(P)$. For either choice above and
every fixed sufficiently small $a_0>0$, uniformly
in $g\in U$,
\begin{equation}\label{eq:absharp}
\begin{aligned}
  \frac{|U|}{\#\mathcal I(P)}
   \sum_{\substack{w\mid v\in\mathcal I(P),\ f(w/v)=1\\
                         \Frob_w=g}} a(w)
    &= r-\sum_{\xi\in\widehat U}\overline{\xi(g)}
          \sum_{\substack{\beta\ \mathrm{real\ zero\ of}\ L_\xi\\
                          0<1-\beta\le a_0/B_1}}
                        E_P(\beta)
                   +O(e^{-cR_1}).
\end{aligned}
\end{equation}
All $w$ in the sum are good for large $P$.
Here $c>0$ and the implied constant may depend
on $F,l,a_0$ and, for the products, $\pi$.
In the ordinary count there is at most one
retained zero over all the characters, necessarily
simple and belonging to a real character.
\end{theorem}

\begin{proof}
We use a common exceptional set of places of $D$
including all ramification in $L/D$. Its sum of
logarithmic norms is $O(B_1)$, since at least
half the characters ramify at each ramified place
by restriction to inertia. For the products add
the places where any of $\tau_{i,D}$ is ramified.
These contribute $O_{\pi,F}(\mathcal H(D))$ by
\eqref{eq:indtowercost}. We need comparison with
the intermediate fields of the tower only when
extracting the unsmoothed prime coefficients.

Use Theorem~\ref{thm:dsfamily} as in
Corollary~\ref{cor:dshecke} with all factors in
this common exceptional set removed in the logarithms.
For the products allow the coefficients $b_i$
and $c_{\xi i}$ in that theorem only outside this
set. The same pole, size and dominance conditions
hold, with $B=C B_1$ and $h\ll[D:\Q]$ for a
sufficiently large constant $C$ and $h\le B$.
We have $|U|\le e^B$ by the character bound there.
For nonreal zeros use \eqref{eq:sharpgap}, by the
proofs of Theorem~\ref{thm:sharpclass} and
Corollary~\ref{cor:sharpind}.

\paragraph{Local mass on one class.}
Write $x_{w,j'}=j'\log q_w$ and let $\mu_\xi$
be the measure with atoms $x_{w,j'}a_{\xi,w,j'}$
from the logarithm of $L_\xi^\circ$ as in
Theorem~\ref{thm:sharpinterval}. Put
\[
               \mu_g=\sum_\xi\overline{\xi(g)}\mu_\xi .
\]
For $y\ge C_0\mathcal L$ the dual inequality
of \eqref{eq:dsbessel} gives
\begin{equation}\label{eq:ablocal}
            |\mu_g|([y,y+1/T])\ll 1/T .
\end{equation}
Indeed away from the exceptional set let
$A_j(w,j')$ denote the trace of the $j'$-th
powers of the roots of $\tau_{j,D}$, or one
for the ordinary count. In the dual inequality
take $z_\xi=\overline{\xi(g)}$, using
$c_{\xi,w,j'}=\xi(w)^{j'} A_j(w,j')/
\sqrt{j' q_w^{j'}}$. Orthogonality gives
\[
 \sum_{\substack{x_{w,j'}\in[y,y+1/T]\\
                  \Frob_w^{j'}=g}}
          \frac{x_{w,j'} |A_j(w,j')|^2}{j' q_w^{j'}}
                  \ll\frac1{|U|T},
\]
where the common exceptional set is understood
to be omitted. One may cover the closed interval
by two successive half-open intervals. The same
bound holds with $i$ in place of $j$, using the
family with that factor twisted. Their geometric
mean bounds the sum with $|A_i A_j|$, by
Cauchy--Schwarz. Multiplication by $|U|$ gives
\eqref{eq:ablocal}. Conjugating the coefficients
of every $\mu_\xi$ before summation gives the
same bound, now on the class of $g^{-1}$.
For the total mass up to $Y$ of either measure
the crude bound $O(|U|(1+Y+B))$ suffices, by
\eqref{eq:dspositive} on the two diagonals.

\paragraph{A kernel with many derivatives.}
Take $k=\lfloor R_1\rfloor$, $T=e^k$ and
$m_0=\lceil B+k\rceil$. We have
\[
      \mathcal L\ll P/k,\qquad
      m_0\ll P/k,\qquad P\ll m_0^3 .
\]
The last bound follows from
$P=\max(B_1R_1,[D:\Q]R_1^2)$.
In the proof of Theorem~\ref{thm:sharpinterval}
replace $\Phi$ by the probability density
\[
    \Phi(v)=c_{m_0}T\operatorname{sinc}^4(Tv/8)
                    \operatorname{sinc}^{2m_0}(Tv/(4m_0)).
\]
Its transform is supported on $[-T,T]$ and
$c_{m_0}\asymp1$ by integrating on $|Tv|\le1$
for one bound and dropping the second sinc
for the other. Moreover
\[
 \int |v|\Phi(v)\,dv\ll 1/T,\qquad
 \int |v|^s\Phi(v)\,dv\ll(4m_0/T)^s
                                      \quad(1\le s\le m_0).
\]
For the second bound absorb $s$ powers of
$|Tv|/(4m_0)$ into the second sinc. For $w=f*\Phi$
as there, we obtain
\[
        \|\widehat w^{(s)}\|_\infty
             \le\int (1+|y|)^s w(y)\,dy
             \le C_l^{s+1}(1+m_0/T)^s
                        \qquad(0\le s\le m_0).
\]
In undoing the smoothing, for $|v|\le P/2$ use
\eqref{eq:ablocal} just as in \eqref{eq:sharpnormal}
and the first absolute moment. For larger $|v|$
use the total mass bound and the $m_0$-th moment.
The contribution of the latter tail, including any reflected
translate, is
\[
                 \ll_l |U| P(8m_0/(TP))^{m_0}
                                    \ll_l e^{-k}.
\]
Thus both errors together are $O_l(e^{-k})$
after summation with the weights
$\overline{\xi(g)}$.

\paragraph{Summing the vertical identities.}
Proceed as in \eqref{eq:sharpvertical} for each
$\xi$. The contribution there of gamma, conductor
and removed factors and zeros with $|\gamma|>2T$
is now bounded after $m_0$ integrations by parts
and summation in absolute value by
\[
       \ll |U|T\mathcal L(C_l m_0/P)^{m_0}
                                   \ll e^{-k}.
\]
Indeed a derivative of order $s\le m_0$ of
$\widehat w$ contributes at most $C_l^{s+1}(2m_0)^s$,
and the complementary derivative in the other
factor contributes $O(\mathcal L(Cm_0)^{m_0-s})$ by
Cauchy's estimate as before. For the last bound
use $|U|\le e^B$, $P\ll m_0^3$ and
$m_0/P\ll 1/k$. The tails of $I_1(\rho)$ from
$x\le P/2$ for $|\gamma|\le2T$, and the
analogous pole tails, contribute at most
\[
              \ll |U|BT^2(C_l m_0/P)^{m_0}
                                      \ll e^{-k}
\]
by \eqref{eq:dsglobal} and the same moment estimate.
The remaining zero integrals contribute individually
$O_l(e^{-(1-\beta)P/2})$. Apart from the retained
zeros we have $1-\beta\gg1/\mathcal L$, so
\eqref{eq:dsfamily} at height $2T$ bounds the sum
of these terms over \emph{all} $\xi$ by
$O(e^{-c k})$ on grouping in bands of width a
sufficiently small constant times $1/\mathcal L$.
The number retained is $O(1)$ by the same bound
at height one. Their integrals and the sole
possible main pole integral differ from the
sharp integrals by $O_l(1/T)$ by the first
moment of $\Phi$. Thus
\[
  \int f(x-P)\,d\mu_g(x)
       = r I_P(1)-\sum_\xi \overline{\xi(g)}
                       \sum_{\beta\ {\rm retained}} I_P(\beta)
                    +O(e^{-ck}).
\]

\paragraph{Extraction of first powers.}
Each rational prime excluded so far has logarithm
$O(B)=o(P)$. In the case of the products also
exclude those needed to compare the unramified
roots with the original $\pi$ along the tower
to $D$, as in the argument after
\eqref{eq:indexplicit}. Each again has logarithm
$O_{\pi,F}(\mathcal H(D))=o(P)$ and the number
of them is polynomial in $P$. None occurs under a
place of degree one over $F$ in the interval. Their
powers in the interval over $D$ contribute in
absolute value $O(|U| P^C e^{-\epsilon_0 P})$
by the local bound, absorbed in the stated error
since $\log|U|\le B=o(P)$. Elsewhere all good
roots have modulus one in the case of the
products. As in Corollary~\ref{cor:sharpfield},
terms with $j'f(w/v)\ge2$ contribute
$O(|U| P^3 e^{-P/2})$ in total. By character
orthogonality the remaining terms are
$P e^{-P}|U|$ times the sum on the left of
\eqref{eq:absharp}. Normalizing by
$P e^{-P}\#\mathcal I(P)$ gives the formula.

For the ordinary count a nonreal character has
no retained zero, by the three-character argument
in Theorem~\ref{thm:sharpclass} at ordinate zero.
For any two real characters, allowing one or both
to be trivial, take the compositum of their kernel
fields over $D$. It has height at most $8 B_1$
by the abelian conductor formula and the conductor
bound for their product. A double zero in one
factor or a retained zero in each of two distinct
factors would contradict the real uniqueness
bound for its zeta function, taking $a_0$ small.
This completes the proof.
\end{proof}

\section{The predicted degree and descent through root fields}\label{sec:predicted}
\sectionopening{In this section, we obtain the trace distribution over a nonnormal root field from nine trace counts (Theorem~\ref{thm:indjoint}) and give a translation criterion to the right of $1$ (Theorem~\ref{thm:slide}). We show that root fields of the predicted degree $m=120s$, or of degree below $2m$, are eventually Galois with binary icosahedral group over $F_\omega$ (Theorems~\ref{thm:binarycandidate} and~\ref{thm:belowdouble}, Corollaries~\ref{cor:evencandidate} and~\ref{cor:fulloverlap}).
\par
We then propagate a common subfield from overlap in larger degrees (Theorem~\ref{thm:persistentsubfield}), descend using the orbits of a pair of adjacent root fields (Theorem~\ref{thm:pairdescent}), and descend over fields with solvable closure of bounded relative degree (Theorem~\ref{thm:perfectfibres} and Corollaries~\ref{cor:stabfibres}--\ref{cor:perfectfibres}).}
\subsection{The nine trace counts over a nonnormal field}
\label{ssec:indjoint}
\sectionopening{In this subsection, we recover the nine trace counts over $W$ with the possible exceptional terms retained. Theorem~\ref{thm:indjoint} uses \eqref{eq:fivemoduli} and $\mathcal H(W)=o(P)$.}

A positive sum in \eqref{eq:indmove} suffices to
give the whole trace distribution over the root
field. In particular the error does not require
an estimate on the discriminant of its normal
closure. No cuspidal representation over the root
field is assumed.

\begin{theorem}\label{thm:indjoint}
Suppose $\pi$ has type \eqref{eq:infty}, satisfies
\eqref{eq:fivemoduli} and has no solvable match.
Let $W\supseteq B=F_\omega$ satisfy
\eqref{eq:indmove} and $\mathcal H(W)=o(P)$.
Fix $0<\eta<c_*/2$. For $t\in\mathcal T$ we have
\begin{equation}\label{eq:indjoint}
   \langle R_W\mathbf1_{\{b=t\}}\rangle_P
       =(1-e_0)\mu(t)-\frac{e_4-e_0}{Q'(t)}
                    +O(e^{-c\Xi(W,P)}).
\end{equation}
Here $e_0=e_4=0$ unless $\zeta_W$ has a real zero
$\beta_0$ at distance at most $a/\mathcal H(W)$
below one, for a sufficiently small fixed $a>0$.
In that case $e_i=E_P(\beta_i)$ for $i=0,4$,
where the two zeros are simple zeros of
\[
        L(s,\tau_{i,B}\times(\tau_{i,B}\otimes\chi))
\]
for the same quadratic character $\chi$ of $B$,
whose field is contained in $W$. Their distances
satisfy the bounds in Theorem~\ref{thm:soldist}
with margin $\eta$, and the limiting bounds
\eqref{eq:nearcomp} if
$(1-\beta_0)\mathcal H(W)\to0$. The constants
may depend on $\pi,F,l,\eta$.
\end{theorem}

\begin{proof}
For a summand $\nu$ in \eqref{eq:indmove} put
$H_\nu=\mathcal H(D_\nu)+\log N\mathfrak f(\xi_\nu)$.
By \eqref{eq:inddiscr} their sum is $\mathcal H(W)$.
Use \eqref{eq:sharpinterval} as in
Corollary~\ref{cor:sharpind} for the fifteen
products with the second factor twisted by
$\xi_\nu$. Retain the real zeros at distance
at most $a'/H_\nu$ below one, with $a'$ sufficiently
small independently of $\nu$. The sum of the
absolute errors for fixed $i,j$ is
$O(e^{-c\Xi(W,P)})$ by \eqref{eq:sharpaggregate}.
By the reassembly after \eqref{eq:indexplicit},
the prime side, after normalization, is
\[
       \langle R_W U_i(b)U_j(b)\rangle_P
                         +O(e^{-c\Xi(W,P)}).
\]
Indeed every good prime of $F$ contributing to
$R_W$ splits in $B$. At powers of higher relative
degree the roots have modulus one and the sum
of degrees in \eqref{eq:inddiscr} is $[W:\Q]$,
so the absolute-value estimate of
Corollary~\ref{cor:sharpfield} applies. The omitted
rational primes contribute only an exponentially small
error as in Corollary~\ref{cor:sharpind}.
The sum of the pole contributions is
$\mathbf1_{i=j}$ since precisely one inducing
line is trivial.

By Theorem~\ref{thm:nearzeros} and
Corollary~\ref{cor:neartwists}, for $a'$ small
there are no retained off-diagonal zeros, and
for $i=j\le3$ the retained zeros are those of
$L_{D_\nu}(s,\xi_\nu)$. For $i=j=4$ each
retained zero has a partner of index zero for
the same line whose distance from one differs
by at most a fixed factor in either direction.
They are simple and unique in a common small
neighbourhood on the scale $1/H_\nu$. These
uniform assertions follow from the isolation and
limiting ratio statements, decreasing $a'$ as
in Theorem~\ref{thm:soldist}. The partner may
itself lie beyond the cutoff. All partners of
index zero, retained or otherwise, count with
multiplicities among the zeros of $\zeta_W$
by \eqref{eq:inddiscr} and its proof. This also
counts repetitions of any inducing line.

Choose $a$ sufficiently small in terms of $a'$
and the comparison constants. In the band
$0<1-\beta_0\le a/\mathcal H(W)$ there is at most
one index-zero occurrence in the whole sum, by
real uniqueness for $\zeta_W$. Any occurrence
there and its fourth partner are both retained.
All other retained zeros contribute in total
$O(e^{-c P/\mathcal H(W)})$ in absolute value.
Indeed group their index-zero distances into bands
of width $a/\mathcal H(W)$. The $k$-th band
starting at $ka/\mathcal H(W)$, $k\ge1$, contributes
at most
\[
                 \ll\exp(C(k+1)-c k P/\mathcal H(W)).
\]
Here we used the comparison of distances,
\eqref{eq:dsdensity} for $\zeta_W$ at height one,
and the fact that each index-zero occurrence has
at most one partner in the retained sum.

In the exceptional case, take $a$ small enough
to exclude zeros of the fixed $\zeta_B$ and apply
Lemma~\ref{lem:inddescent}. This identifies $\chi$
and gives $\xi_\nu=\chi|_{J_\nu}$ for the unique
summand in question. At the bottom
$\mathcal H(B)+\log N\mathfrak f(\chi)\le\mathcal H(W)$
by the quadratic conductor formula. Hence
Corollary~\ref{cor:neartwists} gives a partner
of index four over $B$ with the asserted bounds.
By \eqref{eq:solrestrict} along the tower to
$D_\nu$ that zero occurs also in the index-four
product for the indicated summand. It lies within
the retained range if $a$ is sufficiently small,
and is therefore its unique partner.

The moments now agree, up to the stated error,
with those in Theorem~\ref{thm:soldist} for
the two inner products both equal to one.
The same interpolation gives \eqref{eq:indjoint}.
\end{proof}

\subsection{A translation criterion to the right of one}
\label{ssec:slideprimes}
\sectionopening{In this subsection, we compare translates of $G_P$ on $[-21,21]$. The criterion of Theorem~\ref{thm:slide} requires only a lower limit at most $1/20$ in \eqref{eq:slidebound}.}

One can remove even the continuation hypothesis
from the preceding criterion, at the price of estimating
a change at two nearby frequencies. Only first powers
occur. The estimates will be on a fixed finite
interval, and there is no bound on the degree or
height in the statement.

Use the same compact data, form, and notation as
in Theorem~\ref{thm:twopart}. For a polynomial $f$
as there consider either of the two weights
\begin{equation}\label{eq:slideweights}
 \begin{array}{c|cc}
        & a_f(v) & \delta_f\\ \hline
    \mathrm{I}&r_f(v)\mathbf1_A(v)&d/j\\[2pt]
    \mathrm{II}&\displaystyle
                 \frac{r_f(v)}2\left(1+\frac{\Re b_v}2\right)
                   &\displaystyle\frac12+\frac14\dim\rho^J .
 \end{array}
\end{equation}
Here $\rho$ on $\Gamma$ means the first projection.
Take the weights to be zero at the excluded primes
and all bad reductions of $f$. Both are nonnegative,
bounded by $d$, and agree with $r_f(v)$ on
$A\cap\mathcal S$.

In both cases $\delta_f={\cal M}_F(a_f)$ with $f$
held fixed, so the centering can be defined from
the prime data. In fact the number of fixed points
on the cosets of $J$ has average one, by transitivity.
Multiplying by a class function $\psi$ on $\Gamma$
gives average $|J|^{-1}\sum_{g\in J}\psi(g)$, by
summing over the cosets in turn. For the indicator
of $H$ this is $d/j$, and for $\Re\tr\rho$ it is
the rank of the projection onto $\rho^J$. Now
apply \textup{(L2)}. In particular
\begin{equation}\label{eq:slidehalf}
           \delta_f>1/2\quad\Longrightarrow\quad
                          \text{a match exists}.
\end{equation}
Indeed in case I one has $j=d$ by integrality.
In case II, $\rho(\ker p)$ fixes a nonzero vector
since its image in $\Gamma$ lies in $J$. Its fixed
subspace is $\rho(K)$-invariant by normality,
hence is the whole space by irreducibility from
\textup{(L2)} and Lemma~\ref{lem:means}. This
gives factorization in either case.

Write $\operatorname{sinc}(x)=\sin(x)/x$ with
value one at zero and put
\[
 w(x)=\left(
  \frac{\operatorname{sinc}(10x+2)+\operatorname{sinc}(10x-2)}
       {1+\operatorname{sinc}(4)}\right)^2 ,
 \qquad \widehat w(t)=\int_\R w(x)e^{-itx}\,dx .
\]
Then
\begin{equation}\label{eq:slidewindow}
  w(x)\ge1\ (|x|\le1/5),\qquad
  {\rm supp}\,\widehat w\subseteq[-20,20],\qquad
  \int_\R w=\frac{\pi}{5(1+\operatorname{sinc}(4))}<0.78 .
\end{equation}
For the first assertion write the numerator as
$2\int_0^1\cos(2t)\cos(ut)\,dt$ with $u=10|x|$.
It is decreasing for $0\le u\le2$. Its derivative
for $u>0$ equals
\[
          -2u\int_0^1 t^2\cos(2t)\operatorname{sinc}(ut)\,dt.
\]
The sinc factor is positive decreasing in $t$,
since $(\sin z-z\cos z)'=z\sin z$. Replacing it
by its value at $\pi/4$ gives a lower bound on
the integral since $\cos(2t)$ changes sign there.
Also $\int_0^1t^2\cos(2t)\,dt=(\sin2+2\cos2)/4>0$.
At $u=2$ the numerator equals the denominator.
The numerator also equals
$\frac1{10}\int_{-10}^{10}\cos(t/5)e^{itx}\,dt$.
Squaring and applying Fourier inversion gives the
support and integral, with $\widehat w$ continuous
and piecewise continuously differentiable. Here
$\sin2>0.90$, $\cos2>-0.42$ and $\sin4>-0.76$
follow from the alternating Taylor bounds through
degree sixteen, and $22/7-\pi$ is the integral of
$x^4(1-x)^4/(1+x^2)$ on $[0,1]$ by division.

Set
\[
  z=P+1/5,\quad h=\pi/z,\quad \sigma=1+1/(100z),\qquad
  \Delta_h G(t)=G(t+h)-G(t).
\]
For the chosen case of \eqref{eq:slideweights} define
\begin{equation}\label{eq:sliderem}
 G_P(t)=\widehat w(t)\Re\left(
    \sum_v\frac{a_f(v)\log q_v}{q_v^{\sigma+it}}
                     -\frac{\delta_f}{\sigma-1+it}\right).
\end{equation}
The series converges absolutely, for each $P$,
by comparison with $-d\zeta_F'/\zeta_F(\sigma)$.

\begin{theorem}\label{thm:slide}
A match exists if and only if there are
$P\to\infty$ and irreducible polynomials $f_P$
satisfying \eqref{eq:latmany}, with $o(\#\mathcal J)$
bad reductions in $\mathcal J$, such that
\begin{equation}\label{eq:slidebound}
       \liminf_P \int_{-21}^{21}|\Delta_h G_P(t)|\,dt
                                                     \le 1/20 .
\end{equation}
Either case of \eqref{eq:slideweights} works.
The case may even change with $P$. In case I,
if the bound holds with $\limsup$, every sufficiently
late root field contains the field of the match.
If there is a match, one fixed polynomial gives
limit zero in both cases.
\end{theorem}

\begin{proof}
Since $hz=\pi$, a translation gives
\[
  \left|\int_\R G_P(t)e^{-itz}\,dt\right|
     \le \tfrac12\|\Delta_h G_P\|_1 .
\]
Here $G_P$ is even and real, and $\Delta_h G_P$
is supported in $[-21,21]$ for $P$ large.
As in \eqref{eq:permband}, using
$\Re(\sigma-1+it)^{-1}$ and Fourier inversion
gives
\begin{align*}
 &\sum_v \frac{a_f(v)\log q_v}{q_v^\sigma}
             \big(w(\log q_v-z)+w(-\log q_v-z)\big)\\
 &\qquad\le \delta_f
        \int_\R e^{-|x|/(100z)}w(x-z)\,dx
                  +\frac{1}{2\pi}\|\Delta_h G_P\|_1 .
\end{align*}
The integral tends to $e^{-1/100}\int w$ by
translation and dominated convergence.
Keep only the first terms for $v\in A\cap\mathcal S$
using \eqref{eq:slidewindow}. On the interval,
$q_v^{1-\sigma}=e^{-1/100}+o(1)$ uniformly.
By the lower bound proved in
Theorem~\ref{thm:twopart} from
Lemma~\ref{lem:fixedinterval} and \eqref{eq:latmany},
\[
     2/5-o(1)\le
       \sum_{v\in A\cap\mathcal S}r_f(v)
                            \frac{\log q_v}{q_v}.
\]
That lower bound uses only the bad reduction count,
not the discriminant hypothesis. Therefore, on any
subsequence with $\delta_f\le1/2$,
\begin{equation}\label{eq:slidelower}
   \liminf_P \|\Delta_h G_P\|_1
        \ge 2\pi e^{-1/100}(2/5-0.78/2)>1/20 .
\end{equation}
This proves sufficiency by \eqref{eq:slidehalf},
and the assertion for the upper limit in case I.

Conversely, for a match take as $f$ a monic
minimal polynomial of an integral generator of
its field $E/F$. Then $j=d=m$, and the weights
in both cases are $m$ at completely split good
primes and zero at the other good primes.
In both cases $\delta_f=1$. Thus the prime series
in \eqref{eq:sliderem} differs from
$-\zeta_E'/\zeta_E$ by a function holomorphic
on $\Re s>1/2$. The omitted higher powers converge
there absolutely and locally uniformly, as do the
finite local corrections. The simple pole of
$\zeta_E$ at one and nonvanishing on the rest
of $\Re s=1$ give a continuous extension of
the difference inside the parentheses across
$1+i[-21,21]$ by \cite[\S3.1 and p.~1]{Thorner}.
Hence $G_P$ converges uniformly to a continuous
function supported on $[-20,20]$. This proves
the limit zero by uniform continuity.
\end{proof}

In particular, there is no logical need to build
the whole analytic function in \eqref{eq:permcomp}
to pass from a prime estimate to descent.
For a moving polynomial, absolute convergence
for each $P$ gives no such uniform translation
bound. The pairs assigned to primes in
Theorem~\ref{thm:blocks} illustrate this directly.
In the interiors of the long blocks choose the
degree $120$ polynomial of the current block.
The left side of \eqref{eq:slidelower} obeys its
stated lower bound for both cases. Indeed the
trace-two primes have the prescribed interval
density by the natural averages there, their
root count is $120$, and the two Frobenius components
are independent for Haar measure. Thus $\delta_f$
is $1/120$ in case I and $1/2$ in case II. This uses
only the prime properties of those elements and
makes no assertion of automorphy.

\subsection{The predicted degree on isolated prime intervals}
\label{ssec:binarycandidate}
\sectionopening{In this subsection, we assume the predicted degree $m=120[F_\omega:F]$. Theorem~\ref{thm:binarycandidate} identifies the Galois group over $F_\omega$ for all sufficiently late root fields.}

For a finite subgroup of $\mathrm U(2)$ with projective
image $A_5$ and determinant of order $s$, the group order
is $120s$. Indeed its commutator subgroup maps onto
$A_5$, which is perfect, and lies in $\mathrm{SU}(2)$.
It contains $-1_2$, since a determinant-one lift of
a projective involution squares to $-1_2$. Thus it has
order $120$, and equals the full determinant kernel
by the same upper bound on that kernel.

\begin{theorem}\label{thm:binarycandidate}
Assume the hypotheses of Corollary~\ref{cor:movingroots}
and \eqref{eq:fivemoduli}. Suppose moreover that
$d=m=120s$, where $s=[F_\omega:F]$.
For all sufficiently large indices the field $K=K_P$
is Galois over $F$ and
\[
          D=\Gal(K/F_\omega)
\]
is the binary icosahedral group. It is the last
nontrivial term, repeated indefinitely, of the derived
series of $G=\Gal(K/F)$. On $\mathcal I(P)$ the set
of primes with $b_v=2$ and the set splitting completely
in $K$ differ at $o(\#\mathcal I(P))$ places.

In particular over $F_\omega$ this gives a faithful
irreducible two-dimensional representation of $D$ of
determinant one. If $s$ is odd one can already construct
a faithful irreducible two-dimensional representation
of $G$ with determinant $\omega$. In this case the criterion
of trace two for that representation agrees with that
for $\pi$ up to the indicated error on $\mathcal I(P)$.
\end{theorem}

No overlap of the intervals is imposed. The representations
in this statement can vary with $P$, and no agreement
of their traces away from the trace-two set is asserted.

\begin{proof}
By Proposition~\ref{prop:movingsharp} with $E=F$,
the proportion with $b_v=2$ is at most $1/m+o(1)$.
Since $r_{f_P}(v)\le m$, the assumed lower bound
on the average forces proportion $1/m+o(1)$, and
on all but a proportion $o(1)$ of this set we have
$r_{f_P}(v)=m$ by integrality. Thus at least a proportion
$1/m-o(1)$ of the interval splits completely in the
normal closure $W$ of $K/F$. Here we used the good
reduction in the proof of Corollary~\ref{cor:movingroots}.
The degree of $W$ is bounded in terms of $m,F$, and
$\log d_W\ll_{F,m}\log(2H(f_P))$ by multiplying
bases of integral elements for the conjugate fields
as in \eqref{eq:smallsubdisc}. Applied to $W$,
\eqref{eq:arbitraryfield} gives
\[
                  [W:F](1/m-o(1))\le1+o(1).
\]
Hence $W=K$ eventually and the two sets of primes differ
by the asserted proportion.

The field $K$ contains $F_\omega$ by
Corollary~\ref{cor:movingroots}. The fixed field $E$
of the stable term of the derived series of $G$ is the
largest solvable Galois subextension, so it contains
$F_\omega$ and can be reached by a tower. The sharpened
bound of the same corollary gives $[K:E]\ge120$.
Therefore $E=F_\omega$ and $D$ is perfect of order $120$.

\paragraph{The simple quotient.}
We give the required small group argument. For a group
of order $p^a u$, $p\nmid u$, the usual Sylow assertions
follow by translating the subsets of size $p^a$.
Their number is $u\bmod p$, by comparing coefficients
of $(1+X)^{p^a u}$ modulo $p$. An orbit of size prime
to $p$ has stabilizer divisible in order by $p^a$
and acting freely on the chosen subset, so the
stabilizer has order $p^a$. Any $p$-subgroup fixes
a coset in the action on the $u$ cosets, hence is
contained in a conjugate. The number of conjugates
divides $u$ and is one modulo $p$, by conjugation
by a Sylow subgroup. Indeed the only conjugate it
normalizes is itself, since their product would be
a $p$-group.

A maximal proper normal subgroup of $D$ gives a
nonabelian simple quotient $J$, by perfection.
Any nontrivial action of $J$ is faithful. If $5$ does
not divide its order, then either $J$ is a $2$-group
(impossible by the nontrivial centre, from the class
equation), or conjugation on the Sylow $3$-subgroups
embeds it in the solvable group $S_4$. With $5$ present
there must be six Sylow $5$-subgroups by the divisibility
and congruence just proved. Thus $30$ divides $|J|$
and $J$ embeds in $A_6$ by conjugation and simplicity.
Order $30$ is impossible, since ten Sylow $3$-subgroups
would contribute twenty nonidentity elements besides
the twenty-four of order five. Order $120$ would give
index three in $A_6$, which has no nontrivial solvable
quotient. Indeed $A_n$ for $n\ge5$ is generated by
three-cycles by pairing transpositions, and every
three-cycle is a commutator of two double transpositions.
One can take $(ab)(de)$ and $(bc)(de)$ with distinct letters,
in a suitable order.

In order $60$ the same counts of elements of orders
three and five hold. Indeed the only other possible
nontrivial Sylow $3$ count is four, already excluded.
The Sylow $2$ count is five or fifteen, since three
would give an injection into $S_3$. Five gives the
required embedding into $A_5$. In the case of fifteen,
the groups cannot be cyclic of order four, as thirty
generators would be needed. Thus they are Klein groups,
and two must share an involution, since disjoint
nonidentity parts would require forty-five elements.
Its centralizer has order divisible by four and greater
than four, and is proper, hence has index three or five.
The coset action again gives an embedding into $A_5$.
Thus $J\simeq A_5$. In particular $D$ is an extension
of $A_5$ by a central subgroup of order two, and this
subgroup is exactly its centre.

\paragraph{The double cover.}
In any central double cover of $A_5$ all lifts of
involutions have the same square since the involutions
are conjugate. If that square is one, the preimage of
a Klein four subgroup is elementary abelian, being of
exponent two. Choose a sign character there nontrivial
on the central kernel. Its induction to the whole
group has odd dimension $15$, so its determinant is
a character nontrivial on the central kernel. In fact
this determinant has values in $\{\pm1\}$, by the
signed permutation matrices of the induction.
Its kernel gives a splitting. Thus in our perfect $D$
all the squares in question are the nonidentity central
element.

Any two covers with this latter property are isomorphic
over $A_5$. Take their fibre product over $A_5$ and
divide by the diagonally embedded central kernel of
order two. The resulting double cover has square one
on lifts of involutions, so splits. The inverse image
of a splitting subgroup in the fibre product projects
bijectively to both original covers, since over each
element of $A_5$ the chosen two pairs differ by the
diagonal kernel.

For existence of the required matrix model let $A_5$
act on the oriented Euclidean space of vectors of
coordinate sum zero in $\R^5$. On its exterior square
the Hodge star interchanges complementary pairs of
orthonormal basis vectors wedged together, with the
sign prescribed by the orientation. Equivalently
$u\wedge *v=\langle u,v\rangle\,\mathrm{vol}$
for two-forms $u,v$. Thus the $+1$ eigenspace has
dimension three and the action on it is orthogonal,
of determinant one by perfection. It is nontrivial.
A three-cycle fixes a two-plane and rotates its
orthogonal complement through $\pm2\pi/3$. For an
orthonormal basis adapted to these planes, a mixed
wedge plus its star is moved, as is seen from the
coefficient of that mixed wedge. Simplicity gives
an embedding into $\mathrm{SO}(3)$.

The double cover $\mathrm{SU}(2)\to\mathrm{SO}(3)$
is given by conjugation on trace-zero Hermitian
matrices with the trace inner product. Its kernel
is $\{\pm1_2\}$ by commuting with all such matrices.
It preserves orientation since $\mathrm{SU}(2)$ is
connected (its first column identifies it with the
unit three-sphere). Diagonal elements give all rotations
about the diagonal axis, and unitary diagonalization
with a scalar adjustment of determinant conjugates
this axis to any other. This proves surjectivity since
a real rotation fixes an axis. The inverse image of
$A_5$ is the binary icosahedral group. An element of
$\mathrm{SU}(2)$ of order two is scalar, so this
double cover has nontrivial square on all lifts of
involutions. It realizes $D$ as claimed. Its defining
representation is irreducible since a reducible
unitary subgroup of degree two would be abelian.

\paragraph{Extension through the determinant.}
The automorphism group of $D$ injects into that of
$A_5$. Indeed an automorphism trivial modulo the centre
would multiply each element by a central element,
giving a homomorphism from the perfect $D$ to its
centre. The automorphisms of $A_5$ act faithfully
on its five Klein four groups. Each such group fixes
one letter in the natural action, since the centralizer
of a double transposition has order four and fixes
its unique fixed letter. If an automorphism fixes
all five subgroups then every element and its image
induce the same permutation on them, proving the
assertion. Thus the inner automorphisms of $D$ have
index at most two in its automorphism group.

The conjugation action of $G$ on $D$ modulo inner
automorphisms factors through the cyclic group $G/D$
of order $s$. For odd $s$ it is trivial, so a lift
of a generator can be modified by an element of $D$
to give a lift $z$ centralizing $D$. Now $z^s$ lies
in the centre of $D$, so multiplying $z$ if necessary
by the central involution gives $z^s=1$. Hence
$G=D\times\langle z\rangle$. Extend the matrix model
of $D$ by letting $z$ act by the scalar
$\omega(z)^{(s+1)/2}$. This gives determinant $\omega$
and is faithful because the scalar has odd order $s$
and the only scalars in $D$ are $\pm1_2$. A finite
unitary matrix of degree two has trace two only at
the identity. This proves the last assertion.
\end{proof}

\begin{corollary}\label{cor:evencandidate}
For even $s$ and $G,D$ as in Theorem~\ref{thm:binarycandidate},
there exists a faithful representation of degree two
and determinant $\omega$ precisely under both of the
following conditions.
\begin{enumerate}
\item The action of $G$ on $D$ is by inner automorphisms.
\item A lift $z$ of a generator of $G/D$ centralizing
$D$ satisfies $z^s\ne1$.
\end{enumerate}
The second condition is independent of the choices
made after the first one holds.
\end{corollary}

\begin{proof}
The restriction to $D$ of such a representation is
irreducible, since it is faithful on a nonabelian group
and can be made unitary. The central involution acts
as $-1_2$. On $A_5$ any automorphism which is not
inner is identified with conjugation by an odd
permutation in the action on the five Klein groups
above. Indeed it intertwines the two actions of every
element on those groups. An odd permutation interchanges
the two $A_5$-classes of five-cycles. The centralizer
of a five-cycle consists of its powers, and on the
letters $\Z/5$ multiplication by two is odd and
conjugates translation by one to its square. But an
element of projective order five and its square have
distinct trace moduli. In the formula preceding
\eqref{eq:sharp120} the ratio is a primitive fifth root
of unity, whose square is neither itself nor its inverse.
This excludes every outer action, by injectivity on
automorphisms proved above.

Now $G$ is generated by $D$ and the centralizing lift
$z$, which must act by a scalar $\lambda$.
As $\lambda^2=\omega(z)$ has order $s$, we have
$\lambda^s=-1$, giving the second condition. Conversely
under both conditions take either such square root
$\lambda$ and extend the matrix model of $D$ by
$z\mapsto\lambda 1_2$. The relation $z^s\in D$ is
respected, and this suffices since every element has
a unique expression $dz^i$ with $d\in D$ and $0\le i<s$.
The determinant is $\omega$, forcing the kernel into
$D$, where it is trivial. Any other lift as in the
condition is a power $z^u$ with $(u,s)=1$ times an
element of the centre of $D$. Its $s$-th power is
unchanged since $u$ is odd.
\end{proof}

\begin{corollary}\label{cor:fulloverlap}
In \eqref{eq:jointcover} assume just that
$\epsilon_j\to0$, that $d_j=m$ and that
$\log H(f_j)\le P_j^{1-c}$ for some $0<c<1$.
Then for all large $j$ the $f_j$ have a common
splitting field $W$, of degree $m$ over $F$.
This holds for any set $A$ of primes and any fixed
positive integer $m$. Under the compact group and
projection assumptions of Theorem~\ref{thm:overlap},
with $A$ and $m$ as there, $W$ cuts out a match.
\end{corollary}
\begin{proof}
Let $W_j$ be the compositum of the splitting fields
of $f_j,f_{j+1}$. Both have degree at most $m!$,
so the same integral spanning argument as above gives
$\mathcal H(W_j)\ll_{m,F}P_j^{1-c}$.
Every prime counted in \eqref{eq:jointcover} splits
completely in $W_j$ for large $j$, by distinct
reduction and the Frobenius action. Hence using
\eqref{eq:arbitraryfield} with $l=1/4$ gives
\[
             [W_j:F](1/m-\epsilon_j)\le1+o(1).
\]
By integrality and irreducibility of both polynomials,
both their splitting fields equal $W_j$ for large $j$,
proving stabilization. In the compact group case
the primes of $A$ outside the split set have Dirichlet
density zero. Indeed $A$ has density $1/m$ by
\textup{(L2)}.
The split set has proportion $1/m+o(1)$ on each
interval by \cite[Theorem 1.1]{TZ} for the fixed
field $W$ (immediate when $m=1$). Thus the
part of that set outside $A$ has proportion $o(1)$
there. Multiplication by $q_v^{-\sigma}$ for $1<\sigma<2$
changes the ratio by a bounded factor on each interval, so this part
has density zero. As at the end of the proof of
Theorem~\ref{thm:overlap}, \textup{(L2)} now gives
$p^{-1}(G_W)=N$.
\end{proof}

\subsection{An interval of degrees forcing the predicted degree}
\label{ssec:belowdouble}
\sectionopening{In this subsection, we show that the root count and height assumptions of Theorem~\ref{thm:belowdouble} force $d=m$ eventually throughout the range $d<2m$.}

The exact degree assumption can be relaxed even
for nonsolvable splitting fields. The key point
is to control the quadratic exception in counting
primes, since it could remove the identity element
from the observed classes.

\begin{theorem}\label{thm:belowdouble}
Let $\pi$ be of type \eqref{eq:infty} with no
solvable match, and assume \eqref{eq:fivemoduli}.
Set $B=F_\omega$, $s=[B:F]$, $m=120s$. Suppose
that on a sequence $P\to\infty$ there are polynomials
$f_P\in\OO_F[X]$, irreducible over $F$, of positive
degrees $d$ and heights $H$ with
\[
     d<2m,\qquad \log(2H)\log P=o(P),
     \qquad
     \#\{v\in\mathcal I(P): b_v=2,\ r_{f_P}(v)<m\}
                             =o(\#\mathcal I(P)).
\]
Then $d=m$ eventually and the conclusions of
Theorem~\ref{thm:binarycandidate} hold. In particular
every sufficiently late root field is Galois over $F$
with binary icosahedral group over $B$.
\end{theorem}

\begin{proof}
Let $E$ be a root field and $M$ the Galois closure
of $EB/F$. Write $\Gamma=\Gal(M/F)$ and
$H_0=\Gal(M/E)$. Use $T$ for the permutation
character of $\Gamma$ on $\Omega=\Gamma/H_0$.
As in Corollary~\ref{cor:soldouble},
$[M:F]$ is bounded and $L_P(M)\log P=o(P)$.
In particular all reductions are good on the
interval for large $P$. By Lemma~\ref{lem:fixedinterval}
the proportion of primes with $b_v=2$ tends to $1/m$.
Thus $\langle R_E\mathbf1_{\{b=2\}}\rangle_P\ge1-o(1)$
and Corollary~\ref{cor:indroots} applies. We have
$B\subseteq E$, so $M$ is the Galois closure of
$E$ and $\Gamma$ acts faithfully.
Moreover every solvable Galois subextension
of $E/F$ lies in $B$. Indeed its compositum $D$
with $B$ is obtainable by a tower and the index
bound gives $[E:D]\ge120$, forcing $[D:B]<2$.
Exactly as for \eqref{eq:soleq}, the lower bound
on the number of roots and Lemma~\ref{lem:overcount}
give
\begin{equation}\label{eq:belowvalues}
         T(\Frob_v)=m\mathbf1_{\{b_v=2\}}
    \quad\text{outside }o(\#\mathcal I(P))\text{ primes on the interval}.
\end{equation}

Suppose $d\ne m$ on a subsequence. Then $d>m$
eventually there, by the positive proportion.
Every prime splitting in $M$ is an exception to
\eqref{eq:belowvalues}, as $T(1)=d$. Its vanishing
proportion implies $\langle R_M\rangle_P=o(1)$ by
bounded degree. Lemma~\ref{lem:overcount} gives a
simple zero $\beta$ of $\zeta_M$ with
$(1-\beta)P\to0$. By Lemma~\ref{lem:overdescent}
over $F$ this zero determines a quadratic character
$\chi$ on $\Gamma$. Its restriction to $H_0$ is
nontrivial, since otherwise
$\langle R_E\rangle_P\to0$ on a further subsequence.
Here we used that $\zeta_F$ is nonzero close to one
on the open interval below it.

We obtain for every sufficiently large index of
the subsequence
\begin{equation}\label{eq:belowcoset}
           T(y)\in\{0,m\}\qquad(\chi(y)=-1).
\end{equation}
Indeed the proof of \eqref{eq:solordinary} works
over $F$ for $\Gamma$ with this $\chi$ and
$e_0=E_P(\beta)\to1$. That calculation for ordinary
primes used only zeta functions of intermediate
fields and Lemma~\ref{lem:overdescent}, valid for
all finite groups. Apply it to the indicator of
$\chi=-1$, $T\notin\{0,m\}$, unchanged on coprime
powers. Its prime proportion is $o(1)$ by
\eqref{eq:belowvalues} but is also twice the
group proportion up to $o(1)$. Bounded group order
gives \eqref{eq:belowcoset}.

\paragraph{Intersections of the point stabilizers.}
Let $H_1,\ldots,H_r$ be the distinct point stabilizers,
starting with $H_1=H_0$. Each occurs $a=d/r$ times,
by transitivity, and $a\mid m$ since there exist
elements of $H_1$ with $\chi=-1$. Write $k=m/a$.
Every element of $H_1^-=\{y\in H_1:\chi(y)=-1\}$
lies in exactly $k$ of the $H_i$ by
\eqref{eq:belowcoset}. For $i\ne1$ the proportion
of $H_1^-$ in $H_i$ is either zero or
$[H_1:H_1\cap H_i]^{-1}\le1/2$. Averaging gives
\[
                  r/2<k\le 1+(r-1)/2,
\]
since $d<2m$. Thus $r$ is odd, $k=(r+1)/2$,
and all the upper bounds are equalities.
By symmetry any two distinct stabilizers intersect
in index two in each, and their intersection
contains an element where $\chi=-1$.
Also $r>1$ since $m<d$.

Each $H_i$ is elementary abelian of exponent two.
Indeed all its orbits on $\Omega$ have size one
or two, and the action is faithful. Moreover they
commute pairwise. Given $H_i,H_j$ distinct, their
intersection $L$ is nontrivial by the sign property,
and there is an $H_h$ not containing $L$, since the
common intersection is trivial. The intersections
$H_h\cap H_i$ and $H_h\cap H_j$ are distinct
subgroups of index two in $H_h$. Each contains
an element outside $L$, so one can take commuting
generators of $H_i$ and $H_j$ modulo $L$ from
$H_h$. They commute with $L$ as well.

Consequently the group $A$ generated by all the
$H_i$ is a normal elementary abelian group, viewed as a vector space over $\mathbf F_2$.
If $\dim H_1=n$, then $\dim A=n+1$. To see this
put $V=H_1+H_2$, of dimension $n+1$, and take
$H_h$ not containing $H_1\cap H_2$ as above.
The two distinct hyperplanes cut on $H_h$ by
$H_1,H_2$ span $H_h$, so $H_h\subseteq V$.
Any further $H_i$ outside $V$ would intersect
$V$ in one hyperplane necessarily equal to
$H_1\cap H_2$ by intersecting with both of them.
Intersecting with $H_h$ would then force this
hyperplane to lie in $H_h$, a contradiction.

On the sign coset $\{y\in A:\chi(y)=-1\}$ there
are $2^n$ elements. The number of the $H_i$
containing a given element is zero or $k$, with
mean $r/2$ since the sign is nontrivial on each
$H_i$. Hence the zero value occurs in proportion
$1-r/(2k)=1/(r+1)$. It occurs at most once,
since two points outside every hyperplane $H_i$
would have difference in their common intersection.
We conclude
\[
       r=2^n-1,\qquad k=2^{n-1},\qquad
       \frac d s=120\frac{2^n-1}{2^{n-1}} .
\]

\paragraph{The normal subfield.}
The field $D=M^A$ is Galois over $F$, contained
in $E$ and of index $[E:D]=2$. It contains $B$
since $B/F$ is Galois and each $H_i$ fixes it.
Thus $d/s$ is even. The preceding formula gives
$2\le n\le3$ and
\[
                         [D:B]\in\{90,105\}.
\]
The fixed field of the stable term of the derived
series of $\Gal(D/F)$ is $B$, by the assertion on
solvable subextensions proved above. Thus
$\Gal(D/B)$ is perfect.

In order $90$ the regular action of an involution
is a product of $45$ transpositions, giving a
nontrivial sign character. In order $105$ at
least one Sylow subgroup for five or seven is
normal, since otherwise there are twenty-one
of order five and fifteen of order seven, with
$84+90>105$ nonidentity elements. The resulting
quotient of order $21$ or $15$ has a normal
Sylow subgroup of largest prime order and a
nontrivial cyclic quotient. Neither order
permits a perfect group.
This rules out the subsequence with $d>m$.

For $d=m$ the proof of
Theorem~\ref{thm:binarycandidate} applies. Its uses
of Corollary~\ref{cor:movingroots} are justified
here by Corollary~\ref{cor:indroots}, and the
ordinary prime upper bound over the normal closure
follows from Lemma~\ref{lem:overcount}.
\end{proof}

\paragraph{The endpoint for the permutation argument.}
At degree $2m$ the fixed-point constraints
alone do not suffice. Take
$\Gamma=S_4\times A_5\times C_s$ with $C_s$
cyclic of order $s$. Act by the natural
action on four letters times the regular
action on $A_5\times C_s$. The action is faithful
and transitive. The stabilizer
$S_3\times1\times1$ is nonnormal and the largest
solvable quotient killing it is $C_s$, since
its conjugates generate the $S_4$ factor and
$A_5$ is perfect. For the sign on $S_4$,
the negative elements with fixed points are
precisely the transpositions paired with the
identity of $A_5\times C_s$. Each fixes $120s$
points, and their proportion in the negative
coset is $1/(120s)$. Thus \eqref{eq:belowcoset}
and the prescribed average hold. This does
not realize the prime data or the exceptional
zero arithmetically.

\subsection{A common subfield from overlap in larger degrees}
\label{ssec:persistentsubfield}
\sectionopening{In this subsection, we use the overlap \eqref{eq:jointcover} and height bound \eqref{eq:persistentheight} to study common subfields of successive root fields in Theorem~\ref{thm:persistentsubfield}.}

A field of the predicted degree at one sufficiently
late index is enough to propagate a common subfield
through all subsequent indices. Only the indices
used to find such a field need a bound on the
normal closure. We first give a version independent
of automorphic parameters.

Use $P_j=j/4$, $I_j$, $D_j=\max(d_j,d_{j+1})$
and the root counts in \eqref{eq:jointcover}.
Write $K_j$ for any root field of $f_j$ and
$M_j$ for its Galois closure over $F$. All
fields are in a fixed algebraic closure.

\begin{theorem}\label{thm:persistentsubfield}
Fix any positive integer $m$ and any set $A$
of primes of $F$. Assume \eqref{eq:jointcover}
for all sufficiently large $j$ with
$\epsilon_j\to0$ and irreducible polynomials
$f_j\in\OO_F[X]$ of positive degree. Suppose
that, with $H_j=\max(H(f_j),H(f_{j+1}))$,
\begin{equation}\label{eq:persistentheight}
         D_j\log(P_j H_j)\log P_j=o(P_j).
\end{equation}
Suppose also that on an increasing subsequence
of indices $j_t$ with $j_{t+1}=O(j_t)$ one has
\begin{equation}\label{eq:persistentclosure}
 \begin{split}
   L_{P_j}(M_j)\log P_j&=o(P_j),\\
       \limsup_{t\to\infty} d_{j_t}
         \min(\epsilon_{j_t-1},\epsilon_{j_t})&<\frac1m.
 \end{split}
\end{equation}
Then $d_{j_t}=m$ for infinitely many $t$.
There is one Galois extension $W/F$ of degree
$m$ contained in every sufficiently late $K_j$.
On each $I_{j+1}$ all but $o(\# I_{j+1})$
primes splitting completely in $W$ belong to
$A$. If $A$ has Dirichlet density $1/m$, its
symmetric difference with this split set has
Dirichlet density zero.

The same conclusions about $W$ and the primes
hold with \eqref{eq:persistentclosure} replaced
by the existence, at arbitrarily late indices,
of a Galois subfield of $K_j/F$ of degree $m$.
In particular this suffices if $d_j=m$
infinitely often.
\end{theorem}

\begin{proof}
\emph{Propagation.}
Suppose $W/F$ is Galois of degree $m$ in $K_j$.
A prime of good reduction giving a root of $f_j$
has a place of degree one in $K_j$ and therefore
splits in $W$. All reductions in $I_{j+1}$ are
good for large $j$ under \eqref{eq:persistentheight},
by the resultant bound in the proof of
Corollary~\ref{cor:movingroots}.
In particular \eqref{eq:jointcover} gives
\[
      \mathbb E_{I_{j+1}}R_W R_{K_{j+1}}
                     \ge m^2(1/m-\epsilon_j).
\]
The permutation product on the left has
$[W\cap K_{j+1}:F]$ orbits, by restricting
the regular action on $\Gal(W/F)$ to $G_{K_{j+1}}$.
Every orbit field is conjugate to $WK_{j+1}$.
Lemma~\ref{lem:overcount} bounds the contribution
of each orbit by $1+o(1)$ uniformly here. Indeed
tracing the basis of integral elements of $K_j$ used for
\eqref{eq:smallsubdisc} down to $W$ gives
a spanning set with conjugates bounded by
$d_j(d_j+1)H_j$. Multiplying by the corresponding
basis of $K_{j+1}$ and using
$[WK_{j+1}:F]\le mD_j$ gives
\[
      L_{P_j}(WK_{j+1})\ll_{m,F}D_j\log(P_j H_j).
\]
We can replace $P_j$ by $P_{j+1}$ in the estimates
since the parameters differ by $1/4$.

Thus $[W\cap K_{j+1}:F]\ge m-o(1)$, which
forces $W\subseteq K_{j+1}$. The lower threshold
on $j$ is independent of $W$ by the displayed
estimate. Induction now propagates this very
field. If $d_j=m$, the same split-prime bound
in the proof of Corollary~\ref{cor:fulloverlap}
shows that $K_j/F$ is already Galois. Indeed
the normal closure then has degree at most
$m!$ and $L_{P_j}(M_j)\log P_j=o(P_j)$ by
the basis argument, so we can use
Lemma~\ref{lem:overcount} instead of
\eqref{eq:arbitraryfield}. This applies even
at an isolated index since the primes counted in
\eqref{eq:jointcover} split completely in $M_j$.
Finally for fixed $W$ its split proportion
on each interval tends to $1/m$ by
\eqref{eq:overcount}. The same weighted interval
argument as in Corollary~\ref{cor:fulloverlap}
proves the assertions about $A$.

\paragraph{An integral constraint on a transitive action.}
Write $T$ for the number of fixed points in a
transitive action of a finite group $G$ on $d>m$
letters, $H$ for a point stabilizer and
$\mathbb E$ for uniform group average. Write
\[
            b(T)=T-m\mathbf1_{\{T\ge m\}},\qquad
            r=\mathbb E T^2 .
\]
For any probability measure $\nu$ on $G$ whose
first three moments of $T$ differ from the
uniform ones by at most $\eta$, we claim
\begin{equation}\label{eq:orbitalgap}
              d\,\mathbb E_\nu b(T)
                      \ge 1-O_m(d\eta).
\end{equation}
The number $r$ counts orbits on ordered pairs,
so is an integer. If $r\ne m$, then
$|\mathbb E T(T-m)|\ge1$ since $\mathbb E T=1$.
The bound follows from
$|T(T-m)|\le d\,b(T)$, which holds pointwise.

If $r=m$, the stabilizer $H$ has $m$ orbits
on the letters by fixing the first point of a
pair. Let $a$ of the orbits be singletons. Then
$a<m$, and every element of $G$ fixing a point
fixes at least $a$, since it belongs to a
conjugate of $H$. On ordered pairs $H$ has
at least $m^2+(m-a)$ orbits. Indeed each
product of two orbits contributes at least
one and the square of a nonsingleton orbit
contributes at least two by separating the
diagonal. Writing $\mathbb E_H$ for its average
and using $\mathbb E_H T=m$ gives
\[
  m-a\le\mathbb E_H(T-m)^2
   =\mathbb E T(T-m)^2
   =\mathbb E(d-T)T(m-T).
\]
The first equality follows by averaging over
all point stabilizers. The second uses
$\mathbb E T(T-m)=0$. Replacing the last
average by $\mathbb E_\nu$ contributes $O_m(d\eta)$.
Only $0<T<m$ can contribute positively and
there $(d-T)T(m-T)\le(d-a)(m-a)b(T)$.
Division by $m-a\ge1$ proves
\eqref{eq:orbitalgap}.

\paragraph{Obtaining indices of degree $m$.}
The overlap condition implies $d_j\ge m$
eventually. Suppose $d=d_j>m$ at all
sufficiently large indices $j=j_t$. Use the
better of the two adjacent errors in
\eqref{eq:jointcover}, and put $P=P_j$ or
$P=P_{j+1}$ according as the chosen interval
is $I_j$ or $I_{j+1}$. Put $M=M_j$,
$G=\Gal(M/F)$ and $T=T_{f_j}$. We have
$d\le |G|\le P$ for large indices. At good
primes let $\nu$ be the distribution on $G$
given by Frobenius on the chosen interval,
uniform within each conjugacy class. The
mean of $T$ is at most $1+O(P^{-5})$ by
Lemma~\ref{lem:overcount} over $K_j$. Thus
\[
      \mathbb E_\nu b(T)
           \le m\min(\epsilon_{j-1},\epsilon_j)+O(P^{-5}).
\]

Suppose $\zeta_M$ has no real zero at distance
at most $20\log P/P$ below one. Then neither
does any intermediate zeta function by
Lemma~\ref{lem:overdescent}. Each orbit of the
action on ordered tuples of lengths one through
three gives an intermediate field whose mean
number of degree-one primes is $1+O(P^{-15})$,
by Lemma~\ref{lem:overcount}. Indeed any retained
zero contributes at most $P^{-20}$. Counting
fixed points on these tuples and using at most
$d^3$ orbits for each length gives
\eqref{eq:orbitalgap} with $\eta=O(P^{-12})$.
This contradicts \eqref{eq:persistentclosure}.

Thus a zero in the stated range is necessary.
Since $\mathcal H(M)\log P=o(P)$ it lies in
the uniqueness range of Lemma~\ref{lem:overcount}.
By Lemma~\ref{lem:overdescent} it gives a
quadratic character over $F$, as $\zeta_F$
is nonzero immediately below one.
Consecutive such characters along the subsequence
must coincide for all large $t$. In fact the
two quadratic fields have logarithmic
discriminants $o(P/\log P)$ by the bounded
ratios and \eqref{eq:persistentclosure}. If
they were distinct their biquadratic compositum
would satisfy the same bound by the final
argument of Theorem~\ref{thm:overfield}. Its
zeta function would have two zeros, counted
with multiplicity, within $O(\log P/P)$ of
one. This again contradicts uniqueness for
that field. A fixed Hecke function cannot
have zeros tending to one. This proves the
required infinitely many occurrences and
completes the proof.
\end{proof}

For example, bounded degrees along the subsequence
suffice for \eqref{eq:persistentclosure} under
\eqref{eq:persistentheight}. More generally a
sufficient size bound for its first line is
\[
       d_j!\big(\log P_j+d_j\log(2d_j H(f_j))\big)
                                      \log P_j=o(P_j).
\]
Indeed $[M_j:F]\le d_j!$ and products of the
chosen integral elements from at most $d_j$
conjugates of $K_j$ span $M_j$. The determinant
estimate in \eqref{eq:smallsubdisc} gives the
bound, using $\log(d_j!)\le d_j\log d_j$.
In particular for $0<c<1$ one may take on
this subsequence
\[
     \log H(f_j)\le P_j^c,\qquad
     d_j\le\eta\frac{\log P_j}{\log\log P_j},
           \qquad 0<\eta<1-c,
\]
subject to the error requirement. Off the
subsequence \eqref{eq:persistentheight} still
allows degrees up to $o(P_j/(\log P_j)^2)$
at polynomial height.

Under the compact group hypotheses of
Theorem~\ref{thm:overlap}, with its $A$ and $m$,
the resulting $W$ cuts out a match as in
Corollary~\ref{cor:fulloverlap}. The proof
only needs a common subfield of degree $m$.
It does not assert $K_j=W$ at all late indices.

\subsection{Descent using the orbits of a pair of root fields}
\label{ssec:pairdescent}
\sectionopening{In this subsection, we compare the actions on two root sets through the orbits on their product. Theorem~\ref{thm:pairdescent} specifies when the additional bound \eqref{eq:pairheight} is needed.}

We give a criterion involving just two adjacent fields at
a time. It has no factor of the degree in the required
accuracy. The Galois closure of one field occurs in a
disjointness condition, but its discriminant and its degree
are absent from the prime estimates.

\begin{theorem}\label{thm:pairdescent}
Keep \eqref{eq:jointcover}, $\epsilon_j\to0$ and
\eqref{eq:persistentheight} as in
Theorem~\ref{thm:persistentsubfield}. Suppose that at
arbitrarily large $j$ one has
\begin{equation}\label{eq:pairheight}
    d_jd_{j+1}\log(P_j H_j)\log P_j=o(P_j)
\end{equation}
along the chosen indices, and that, in some order
$K,L$ of $K_j,K_{j+1}$, there is a field $E$ with
\begin{equation}\label{eq:pairbase}
 F\subseteq E\subseteq K,\qquad [K:E]\le m,\qquad
 E\cap M_L=F ,
\end{equation}
where $M_L$ is the Galois closure of $L/F$.
Then there is a Galois extension $W/F$ of degree
$m$ contained in every sufficiently late $K_j$,
with the conclusions on primes of
Theorem~\ref{thm:persistentsubfield}.
At each sufficiently late chosen pair one has
\[
                K=EW,\qquad K\cap M_L=W .
\]
In particular $K/E$ is Galois of degree $m$.
Under the Riemann hypothesis for Dedekind zeta
functions the same result holds on replacing
\eqref{eq:persistentheight} by
\[
       D_j(P_j+\log H_j)P_j=o(e^{P_j/2})
\]
at all sufficiently large indices and
\eqref{eq:pairheight} by
\[
       d_jd_{j+1}(P_j+\log H_j)P_j=o(e^{P_j/2})
\]
along the chosen indices. In particular
\eqref{eq:largeroot} suffices for both.
\end{theorem}

\begin{proof}
Use $I=I_{j+1}$ and write $S$ for the set counted
in the numerator of \eqref{eq:jointcover}.
We first use just linear disjointness of $E,L$
over $F$, which follows from \eqref{eq:pairbase}
since $M_L/F$ is Galois. For each $D$ between $F$
and $K$, write $b(D,L)$ for the number of orbits
of $G_F$ on the product of the two embedding sets
of $D$ and $L$ over $F$. We have
\begin{equation}\label{eq:pairupper}
         \mathbb E_I R_D R_L\le b(D,L)(1+o(1)).
\end{equation}
Indeed each orbit field is a compositum of a
conjugate of $D$ and a conjugate of $L$, of degree
at most $d_jd_{j+1}$ over $F$. Tracing the integral
spanning elements preceding \eqref{eq:smallsubdisc}
to $D$ and taking products with those of $L$ gives
in the unconditional range
\[
        L_{P_j}(\text{orbit field})
             \ll_F d_jd_{j+1}\log(P_j H_j).
\]
In every average in this argument discard primes
of bad reduction of the two polynomials, keeping
the original denominator and deleting the same
primes from $S$. This removes $o(\# I)$ primes by
the resultant bound in the proof of
\eqref{eq:rootmoments}. The lower bound on
$\#S/\#I$ is therefore $1/m-o(1)$.
Use Lemma~\ref{lem:overcount} on each orbit, discarding
any subtractive real-zero term. In the conditional
range the integral elements give for an orbit field
$B$ of absolute degree $u$ the estimate
\[
   \log d_B+u\log x
       \ll_F d_jd_{j+1}(P_j+\log H_j)
       =o(e^{P_j/2}/P_j)
\]
at the endpoints $x$ of the norm interval. Thus
\cite[Theorem~1.1]{LO} for $B/B$, exactly as in
\eqref{eq:rootmoments}, bounds its prime count by
$(1+o(1))\#I$. Only upper bounds are needed, so
discarding primes is harmless in either range.

On $S$ both $R_K$ and $R_L$ are at least $m$.
Consequently $b(K,L)\ge m$ for all sufficiently
large chosen indices, by \eqref{eq:pairupper}
and integrality. Fixing the embedding of $L$ shows
that $b(K,L)$ counts the $G_L$-orbits on embeddings
of $K$. The map to embeddings of $E$ has fibers of
size $[K:E]$, and $G_L$ acts transitively on the base
by linear disjointness. Hence $b(K,L)\le[K:E]\le m$.
Equality means that the stabilizer of the given
embedding of $E$ in $G_L$ fixes all its extensions
to $K$. In particular
\begin{equation}\label{eq:paircontain}
                [K:E]=m,\qquad K\subseteq EL .
\end{equation}

The same disjointness gives $b(E,L)=1$. As $R_E\ge1$
on $S$, \eqref{eq:pairupper} gives the further conclusion
\begin{equation}\label{eq:onebasepoint}
   0\le \mathbb E_I\big(\mathbf1_S(R_E-1)R_L\big)
           \le 1+o(1)-m(1/m-o(1))=o(1).
\end{equation}
Thus $R_E=1$ on $S$ apart from $o(\# I)$ primes.

Now use $E\cap M_L=F$. Restriction identifies
$\Gal(EM_L/E)$ with $\Gal(M_L/F)$. The intermediate
field $K$ therefore has the form $EC$ for
$C=K\cap M_L$, where $[C:F]=m$ and $C\subseteq L$
by \eqref{eq:paircontain}. Since $E,C$ are linearly
disjoint, embeddings of $K$ correspond to pairs of
embeddings and $R_K=R_E R_C$. On the primes retained
from \eqref{eq:onebasepoint}, $R_C=m$. They split
completely in the Galois closure $M_C$ of $C/F$.
This field has degree at most $m!$ and is a
compositum of at most $m$ conjugates of a subfield
of $K$. Thus the same integral elements give
$L_{P_j}(M_C)\ll_{m,F}\log(P_jH_j)$ in the
unconditional range and
$L_{P_j}(M_C)\ll_{m,F}P_j+\log H_j$ in the
conditional range. By the
upper prime estimate again,
\[
         [M_C:F](1/m-o(1))\le \mathbb E_I R_{M_C}
                           \le 1+o(1).
\]
This forces $C=M_C$ for all sufficiently late pairs.

Apply the propagation argument of
Theorem~\ref{thm:persistentsubfield} from the first
such pair beyond its uniform threshold. In the
conditional range the same argument uses the preceding
estimate with $mD_j$ in place of $d_jd_{j+1}$,
deleting the $o(\#I)$ primes of bad reduction at
each step. This suffices at all late indices.
Write $W$ for the field
propagated. At each later chosen pair it is in
$K\cap M_L$, hence equals $C$ by degree.
\end{proof}

The disjointness in \eqref{eq:pairbase} holds, for
instance, if $[E:F]$ is relatively prime to $[L:F]!$.
Even when only $E,L$ are linearly disjoint, the proof
gives \eqref{eq:paircontain} and \eqref{eq:onebasepoint}.
In that case no nontrivial Galois subextension of $E/F$
can exist for large chosen indices. Indeed for every
$F\subseteq D\subseteq E$ the proof of
\eqref{eq:onebasepoint} gives $R_D=1$ somewhere, whereas
a Galois extension has either zero or $[D:F]$ fixed
embeddings. In particular one can replace the last
condition in \eqref{eq:pairbase} by linear disjointness
of $E,L$ and the assumption that $E\cap M_L$ is obtained
over $F$ by a tower of Galois extensions. Any nontrivial
such tower would have a nontrivial first step.

Under the compact hypotheses of Theorem~\ref{thm:overlap}
the resulting $W$ again cuts out a match. The existence
of the fields $E$ in \eqref{eq:pairbase} is an additional
condition. Merely marking $m$ distinct roots after
reduction does not give a map to a transitive set with
fibers of size $m$ over $F$.

\subsection{Bounded relative degree over fields with solvable closure}
\label{ssec:perfectfibres}
\sectionopening{In this subsection, we study the case of trivial central character with $m=120$. Theorem~\ref{thm:perfectfibres} allows bounded relative degree over fields with solvable normal closure.}

There is a different way to descend from the root fields.
It permits intersections between their normal closures
and does not require an inverse-degree rate in the overlap.
The key point is to use the same homomorphism on a normal
subgroup at every step. This will recover even the centre
of the binary group. We will obtain the group
action on the fibres as part of the argument.

\paragraph{A group lemma.}
For a profinite group $\Gamma$ write $R(\Gamma)$ for its
pronilpotent residual, the intersection of the kernels of
all its continuous maps to finite nilpotent groups. We
take commutator subgroups closed. In a finite group $G$
the sequence $G_1=G$, $G_{n+1}=[G_n,G]$ stabilizes at
$R(G)$, since it terminates at one in every nilpotent
quotient and the quotient by its stable term is nilpotent.
In particular a surjection of finite groups maps residual
onto residual. It follows that for any profinite $\Gamma$,
\begin{equation}\label{eq:residual}
       R(\Gamma)\longrightarrow R(G)\ \text{is onto
       for every finite quotient }G,\qquad
       [R(\Gamma),\Gamma]=R(\Gamma).
\end{equation}
Indeed lifts of any given element of $R(G)$ in the
residuals of finer finite quotients exist simultaneously
by compactness, using a common refinement for each finite
list. The second equality can now be verified in every
finite quotient. All maps of profinite groups below are
continuous.

\begin{lemma}\label{lem:perfectfibres}
Let $J$ be a finite group. Suppose $U_i$
are open subgroups of $\Gamma$ with epimorphisms
$\phi_i:U_i\to J$. Put $R=R(\Gamma)$, $T=[R,R]$.
Assume
\begin{enumerate}
\item $T\subseteq U_i$, $\phi_i(T)=J$ and $\Gamma=R U_i$
for every $i$,
\item for every fixed open normal subgroup $O$ of $\Gamma$
one has $U_i O=\Gamma$ for all sufficiently large $i$,
\item $\phi_i$ and $\phi_{i+1}$ agree on $U_i\cap U_{i+1}$
for every $i$.
\end{enumerate}
Then each $\phi_i$ extends to an epimorphism
$\Gamma\to J$. If also $\Gamma=R(U_i\cap U_{i+1})$
for every $i$, one epimorphism extends them all.
\end{lemma}

\begin{proof}
The restrictions of the $\phi_i$ to $T$ are equal
by (1) and (3).
Their common kernel is normalized by every $U_i$,
hence by $\Gamma$, since by (2) the union of the
$U_i$ is dense and the normalizer of a closed subgroup
is closed. Divide out this kernel, retaining the
notation. The image of $R$ is again the residual,
by \eqref{eq:residual} in every finite quotient.
Identify $T$ with $J$ by the common restriction.

Conjugation on $T$ by $u\in U_i$ is conjugation by
$\phi_i(u)$, because $\phi_i$ is the identity on $T$.
As $T$ is finite the action is continuous with finite
image. By (2) all conjugations on $T$ are inner. Put
\[
    C=Z_\Gamma(T),\quad Z=Z(T),\quad D_i=C\cap U_i.
\]
We have $\Gamma=TC$, $T\cap C=Z$, $U_i=TD_i$ and
$\phi_i(D_i)\subseteq Z$. The $D_i$ surject eventually
onto every fixed finite quotient of $C$. Indeed $C$ is
open and a sufficiently small open normal subgroup $O$
of $\Gamma$ lies inside the kernel of the chosen quotient
of $C$. Then $U_i O=\Gamma$ gives $D_i O=C$.

\paragraph{Eliminating a central commutator.}
Let $S=R(C)$. We have $S\subseteq R$ since restriction
to $C$ of a finite nilpotent quotient of $\Gamma$ has
nilpotent image. Thus $[S,S]\subseteq C\cap T=Z$.
In fact $S$ is abelian. For any finite quotient $C_0$
of $C$, take $i$ large enough that $D_i$ maps onto $C_0$.
The subgroup $S\cap D_i$ contains $R(D_i)$, again by
restriction, so maps onto $R(C_0)$ by \eqref{eq:residual}.
But $[S\cap D_i,S\cap D_i]$ lies in $Z$ and has trivial
image under $\phi_i$, which is faithful on $Z$. Thus
$R(C_0)$ is abelian. This holds in every finite quotient,
proving the assertion.

\paragraph{Extending the central characters.}
For fixed $i$, set $L=S\cap D_i$. We have $C=SD_i$.
To see this, the product $TS$ is normal in $\Gamma=TC$
and $\Gamma/TS$ is a quotient of $C/S$. Thus
$R\subseteq TS$ by the definition of the residual.
Using $\Gamma=RU_i$ gives $C=ZSD_i=SD_i$ since
$Z\subseteq D_i$. As $S$ is abelian, $L$ is normal
in $C$ and $\phi_i|_L$ is invariant under $C$.

We claim that every such invariant homomorphism to a
finite abelian group is trivial. Pass to a finite quotient
$C_0$ of $C$ through which the homomorphism on $L$
factors, by taking an open normal subgroup meeting $L$
inside its kernel. Write $S_0,L_0$ for the images.
Then $S_0$ is abelian and $[S_0,C_0]=S_0$. Put
$P=C_0/S_0$, a finite nilpotent group acting on $S_0$.
On the $p$-primary part $M$ of $S_0$, let $P_{p'}$
denote the product of the Sylow subgroups of $P$ at
primes other than $p$. It is normal and commutes with
the Sylow $p$-subgroup.

Indeed every Sylow subgroup
is normal in a finite nilpotent group. Its normalizer
is self-normalizing by uniqueness of that Sylow subgroup
in the normalizer, and no proper subgroup is
self-normalizing by the upper central series.
Normal subgroups of coprime orders commute.
Averaging over $P_{p'}$ gives a
$P$-equivariant projection to $M^{P_{p'}}$, since $|P_{p'}|$
is invertible on $M$. This image is zero. Otherwise
it has a nonzero quotient of exponent $p$ by taking
it modulo $p$, and the Sylow $p$-subgroup has a
nonzero fixed vector on the dual of that quotient
by orbit counting modulo $p$. This gives a nonzero
invariant character of $M$, contrary to $[M,P]=M$.
The averaging projection therefore also vanishes on
$L_0\cap M$. Every invariant homomorphism on the latter
is killed by $|P_{p'}|$ by summing over $P_{p'}$, and is
trivial. Taking all $p$ proves the claim.

Consequently $\phi_i|_{D_i}$ is trivial on $L$ and
extends through $C/S=D_i/L$ to a map $\lambda_i:C\to Z$.
It is the identity on $Z$. Thus
\[
                 tc\longmapsto t\lambda_i(c)
                 \qquad(t\in T,\ c\in C)
\]
is well-defined and multiplicative since $T,C$ commute
and meet in $Z$. It is continuous by the quotient map
$T\times C\to\Gamma$, and extends $\phi_i$. Under the additional
hypothesis the same argument giving $C=SD_i$ yields
$C=S(D_i\cap D_{i+1})$. Thus $\lambda_i$ and
$\lambda_{i+1}$ agree throughout $C$ by (3).
Pull back before the first quotient to finish.
\end{proof}

\begin{theorem}\label{thm:perfectfibres}
Suppose $\pi$ is of type \eqref{eq:infty}, has trivial
central character, has no solvable match and satisfies
\eqref{eq:fivemoduli}. Put $A=\{v:b_v=2\}$, $m=120$.
Suppose \eqref{eq:jointcover} holds for irreducible
integral polynomials as in
Theorem~\ref{thm:persistentsubfield}, with
$\epsilon_j\to0$. For each sufficiently large $j$
suppose the root field $K_j$ contains a field $E_j$
with the following properties.
\begin{enumerate}
\item The indices $[K_j:E_j]$ are bounded.
\item The Galois closure of $E_j/F$ has a group
with an abelian normal subgroup and nilpotent quotient.
\end{enumerate}
Write $H_j=\max(H(f_j),H(f_{j+1}))$ and assume
\begin{equation}\label{eq:mincomposite}
   e_j\log(P_j H_j)\log P_j=o(P_j),\qquad
   e_j=\min_{\gamma\in G_F}[E_j\gamma(E_{j+1}):F].
\end{equation}
Then there is a single Galois extension $W/F$ with
binary icosahedral group such that
\[
                  E_jW\subseteq K_j,\qquad E_j\cap W=F
\]
for all sufficiently large $j$. In particular $120$
divides $[K_j:E_j]$ and if this index is less than
$240$ then $K_j=E_j W$. On $I_{j+1}$ the symmetric
difference of $A$ and the set of completely split
primes of $W$ has size $o(\#I_{j+1})$.
If Hypothesis~\ref{hyp:lg} holds with a continuous
surjective homomorphism $p:K\to G_F$ carrying each good Frobenius element to
a Frobenius lift, then $\pi$ has a match cut out by $W$.
\end{theorem}

\begin{proof}
Write $\Gamma=G_F$, $R=R(\Gamma)$, $T=[R,R]$,
and $S_j$ for the set counted in
\eqref{eq:jointcover}. Both $d_j$ and $d_{j+1}$
are $O(e_j)$. Thus all reductions on $I_{j+1}$
for the two polynomials are good for large $j$
by \eqref{eq:mincomposite} and the resultant estimate
in the proof of \eqref{eq:rootmoments}.

We may first enlarge each $E_i$ to
$K_i\cap\overline F^{\,T}$. Indeed (2) means that
$T$ acts trivially on the embeddings of $E_i$, and
conversely every finite quotient of $\Gamma/T$ has
abelian image of $R$ with nilpotent quotient.
Condition (1) passes to divisors, and $e_j$ increases
at most by the square of the bound in (1).
Use $E_i$ for these enlarged fields, $k_i=[K_i:E_i]$
and $e_j$ for the corresponding minimum.
Write $X_i,Y_i$ for the embeddings over $F$ of
$K_i,E_i$ respectively. Each fibre of $X_i\to Y_i$
is now a transitive $T$-set of size $k_i$. Indeed
$T G_{K_i}=G_{E_i}$ by the fixed field description,
and $T$ is normal.

\paragraph{One fixed embedding on the base.}
For $i=j$ or $j+1$ and any choice
$F\subseteq D_i\subseteq E_i$,
Theorem~\ref{thm:indmove} and Lemma~\ref{lem:indnil}
give
\begin{equation}\label{eq:onebase}
       \mathbb E_{I_{j+1}}\mathbf1_A R_{D_i}
                     \le 1/m+o(1).
\end{equation}
Indeed the Galois closure group for $D_i$ is a
quotient of that for $E_i$ and inherits (2).
Here $B=F$. The trace basis in the proof of
\eqref{eq:pairupper} gives
$L_{P_j}(D_i)\ll_F d_i\log(P_j H_j)$, sufficient
for \eqref{eq:indheight}. The choice of $D_i$
can be made anew at each index. On $S_j$ there
is at least one fixed embedding of $D_i$. Thus
\[
      \#S_j/\#I_{j+1}=1/m+o(1),\qquad
      R_{D_i}=1\quad\text{on }S_j
         \text{ apart from }o(\#I_{j+1})\text{ primes}.
\]
We will only apply this last assertion to a bounded
number of choices at a time. In particular almost
all primes of $S_j$ fix exactly one point of each
of $Y_j,Y_{j+1}$ and at least $m$ lifts of that
point in each case. Thus $k_i\ge m$ eventually.

No fixed field $D\ne F$ can occur as such a subfield
infinitely often. Its Galois closure $M$ is solvable.
By \eqref{eq:soltwo} with the indicator of the
identity, primes in $A$ splitting in $M$ have
proportion $1/(m[M:F])+o(1)$ on these intervals.
Indeed $X_1=\{1\}$ in the partition of
Subsection~\ref{ssec:soldist}, and the exceptional
terms vanish eventually for a fixed field, as a
fixed finite list of meromorphic functions cannot
have zeros tending to one. By \eqref{eq:onebase}
with $D_i=F$, only $o(\#I_{j+1})$ primes of $A$
on the interval are outside $S_j$. This contradicts
$R_D=1$ on almost all of $S_j$. Consequently, for
any choice of points of $Y_i$ with stabilizers
$U_i$, condition (2) of Lemma~\ref{lem:perfectfibres}
holds. Otherwise infinitely many of the fields fixed
by $U_iO$ would be nontrivial subfields of a fixed
finite Galois extension. One would recur infinitely
often. Conjugating $E_i$ has no effect on the estimates.

\paragraph{The orbit of a pair of base points.}
On $Y_i$ the image of $R$ is abelian by (2) of
the theorem. It is transitive for all large $i$.
In fact the set of $R$-orbits is a transitive
nilpotent permutation action corresponding to an
intermediate field of $E_i/F$. It has an element
fixing just one point by the preceding argument.
A transitive action of a finite nilpotent group
$P$ on $P/H$ of size greater than one cannot have
such an element. The nontrivial group $N_P(H)/H$
acts freely by right translations commuting with $P$,
so every nonempty fixed set has size at least two.
Here $N_P(H)>H$ by the upper central series.

The abelian image of $R$ on $Y_i$ now acts regularly,
since an element fixing one point fixes all its
translates. Regard $Y_i$ as a space with translations
by this finite abelian group $V_i$. The action of
$\Gamma$ is affine, as it normalizes the translations.
Consider any finite list of indices $\mathcal L$.
The $R$-orbits on the product of the $Y_i$ in this
list form a space with translations by
\[
           V=\Big(\prod_{i\in\mathcal L} V_i\Big)
                           \big/\operatorname{im}(R).
\]
A finite nilpotent quotient $P$ of $\Gamma/R$ acts
affinely on this space and linearly on all the $V_i$,
using a common quotient. Indeed conjugation by $R$
acts trivially on its abelian images.

For each $i$ there exists $g\in\Gamma$ with just
one fixed point on $Y_i$, by \eqref{eq:onebase} and
the overlap. Its linear part minus the identity is
invertible on $V_i$, since its kernel translates one
fixed point to all others. On the $p$-primary component
of $V_i$, the prime-to-$p$ part of the image of $g$
in $P$ still has no nonzero fixed vector. Otherwise
the $p$-part acting on that fixed subgroup would
have a nonzero fixed vector by orbit counting modulo
$p$. In particular the normal Hall subgroup $P_{p'}$
has no nonzero invariant there. Averaging over it
therefore gives zero on the $p$-primary component
of the product, and also on all subquotients of that
component.

It follows that the affine $P$-action on the space of
$R$-orbits has a unique fixed point. Indeed after
choosing an origin project to each primary component
of $V$. On the $p$-primary component there is an
affine fixed point for $P_{p'}$ by averaging the
translates of an arbitrary point, using division
by $|P_{p'}|$. It is unique by the vanishing of
linear invariants and hence fixed by $P$.
These distinguished $R$-orbits for finite lists
are compatible under projection by uniqueness.
Choose origins in all $Y_i$ in these orbits,
which is possible by compactness of the product.
Writing $U_i$ for their stabilizers gives
\begin{equation}\label{eq:coherent}
       T\subseteq U_i,\qquad \Gamma=R I_{\mathcal L},
       \qquad I_{\mathcal L}=\bigcap_{i\in\mathcal L} U_i
\end{equation}
for every finite list.

If $g$ fixes a unique point on each base in the
list, the tuple of these points belongs to the
distinguished orbit. Indeed its linear part minus
one is invertible on the product, hence on $V$
as well, by finiteness and stability of the subgroup
being divided out. Thus the image of $g$ has only
one fixed point in the space of orbits, necessarily
the $P$-fixed one. Every $R$-orbit of pairs has
the same size since $R$ acts by translations.
The distinguished one is already a $\Gamma$-orbit,
so realizes the minimum size of a $\Gamma$-orbit.
For $j,j+1$ this is precisely $e_j$, since a pair
has stabilizer fixing the compositum of the two
embedded fields.

We will use one more consequence. If
$\mathcal L\subseteq\mathcal L'$ then restriction
of finite order characters from $I_{\mathcal L}$
to $I_{\mathcal L'}$ is injective. Indeed a character
trivial on $I_{\mathcal L'}$ restricts on
$R\cap I_{\mathcal L}$ to a character of a subgroup
of the product of $V_i$ for $i\in\mathcal L'$,
by the translation action. This subgroup and the
character are invariant under $I_{\mathcal L}$,
hence under the whole linear action of $P$ by
\eqref{eq:coherent}. Averaging over $P_{p'}$ as
above shows that the character is trivial on each
$p$-primary component. Thus it is trivial everywhere
since $I_{\mathcal L}=(R\cap I_{\mathcal L})
I_{\mathcal L'}$ by \eqref{eq:coherent}.

\paragraph{The indices of relative degree $m$.}
Let $M_i$ be the Galois closure of $K_i/E_i$ in the
chosen embedding, so $[M_i:E_i]\le k_i!$ is bounded.
Use the integral spanning elements of
\eqref{eq:smallsubdisc} and their products for a
bounded number of conjugates of $K_j,K_{j+1}$.
We obtain
\begin{equation}\label{eq:pairclosure}
        L_{P_j}(M_jM_{j+1})\ll e_j\log(P_j H_j).
\end{equation}
Indeed $[E_j E_{j+1}:F]=e_j$ by the choice of
origins, and each $M_i$ is a compositum of at most
$k_i$ conjugates of $K_i$. The degree of $M_jM_{j+1}$
is therefore $O(e_j)$. The constants may depend on
the fixed bound in (1) and on $F$. The same estimate
holds for every subfield, by the discriminant formula
in towers.

At any index $i$ with $k_i>m$, consider $I_{i+1}$.
At good primes with
$R_{M_i}>0$ we have $R_{K_i}\ge k_i$ since a
degree-one place of $E_i$ splits completely in
$M_i$. Also $R_{M_i}\le[M_i:K_i]R_{K_i}$. Hence
\[
 R_{M_i}\le [M_i:K_i](m+1)
                       (R_{K_i}-m\mathbf1_{S_i})
                \quad\text{on }I_{i+1}.
\]
The parenthesis is nonnegative and has mean $o(1)$
by Lemma~\ref{lem:overcount} and \eqref{eq:jointcover}.
Thus the mean of $R_{M_i}$ tends to zero. By the
same lemma $\zeta_{M_i}$ has a real zero $\beta_i$
with $(1-\beta_i)P_i\to0$.

Each such zero for $i=j$ or $j+1$ persists in
$\zeta_{M_jM_{j+1}}$. For $i=j$ start with $M_j$
and adjoin $E_{j+1}$. The resulting extension of
$M_j$ has normal closure group a subquotient of
the Galois closure group for $E_{j+1}/F$, hence
inherits (2). Lemma~\ref{lem:indnil} expresses its
permutation character as a sum of induced lines
with no subtractions. Exactly one inducing line is
trivial by transitivity and Frobenius reciprocity,
and its base field is reached from $M_j$ by a
tower of cyclic prime-degree extensions. Therefore
the zeta function of that field vanishes at $\beta_j$
by successive applications of
Lemma~\ref{lem:overdescent}. By the coset calculation
\eqref{eq:indcoset} the zeta function of $M_jE_{j+1}$
is the product of the resulting Hecke functions,
up to omitted local factors regular and nonzero
there. None has a pole at $\beta_j$. The last step to
$M_jM_{j+1}$ is Galois, so the zero persists by
Lemma~\ref{lem:overdescent}. The same proof works
if $i=j+1$ by reversing the order.

If $k_j,k_{j+1}>m$, then \eqref{eq:mincomposite}
and \eqref{eq:pairclosure} put both zeros inside
the uniqueness range of Lemma~\ref{lem:overcount}
for $M_jM_{j+1}$. Thus they agree for all sufficiently
late consecutive indices of this kind. This cannot
persist for a whole tail, since $\beta_i<1$ and
$\beta_i\to1$. It follows that $k_i=m$ infinitely
often.

At any sufficiently late $i$ with $k_i=m$ we have
$M_i=K_i$. Indeed at almost all primes of $S_i$
the unique fixed base embedding has all its $m$
lifts fixed. Thus its degree-one place splits completely
in $M_i$ by the definition of the normal closure.
Consequently
\[
 [M_i:E_i](1/m-o(1))\le
             \mathbb E_{I_{i+1}}R_{M_i}\le 1+o(1).
\]
Write $\phi_i:U_i\to J_i$ for this Galois quotient
of order $m$. Its action on the fibre is regular,
and $\phi_i(T)=J_i$ by transitivity.

\paragraph{Comparison across a pair of indices.}
We compare the regular quotients even if indices
with $k_i>m$ intervene. For adjacent $j,j+1$ put
\[
 D=E_jE_{j+1},\quad L=M_jM_{j+1},\quad
 I=G_D=U_j\cap U_{j+1},\quad \Delta=\Gal(L/D).
\]
This last group has bounded order. Write $t_j,t_{j+1}$
for its permutation characters on the two fibres at
the origins. For a class function $h$ on $\Delta$ put
\[
  \nu(h)=\frac1{\#I_{j+1}}\sum_{v\in I_{j+1}}
       \sum_{\substack{w\mid v\ \mathrm{in}\ D\\ f(w/v)=1}}
                                h(\Frob_w).
\]
We have $\nu(1)\le1+o(1)$ by \eqref{eq:pairclosure}
and Lemma~\ref{lem:overcount}. Each $t_i$ has mean
at most $1+o(1)$ under $\nu$, since its action is
transitive by $T$ and the mean is the average of
$R_{K_i D}$. On almost all primes of $S_j$ there
is just one such $w$, since the unique fixed base
pair is in the distinguished orbit. Both counts
there are at least $m$. Hence
\begin{equation}\label{eq:fibrediff}
       \nu(t_i)=1+o(1),\qquad
       \nu\big((t_j-t_{j+1})^2\big)=o(1).
\end{equation}
For the second assertion subtract from each count
$m$ at the indicated places $w$ and zero elsewhere.
The remaining nonnegative counts have means $o(1)$
and are bounded by (1), so their squared difference
has mean $o(1)$ as well.

If both indices have $k_i=m$, the two quotients
agree on $I$ after identification. Indeed
$R_L\ge[L:D]$ at the indicated primes since both
fibres are fixed pointwise. Thus $[L:D]\le m$
for large $j$ by the upper estimate, and both
projections of $\Delta$ to $J_j,J_{j+1}$ are
isomorphisms by surjectivity on $T$.

Suppose now that one of the indices, say $i$, has
$k_i>m$. The zero $\beta_i$ above is a simple zero
of $\zeta_L$. It gives a quadratic character $\chi_i$
of $\Gal(M_i/E_i)$ by Lemma~\ref{lem:overdescent}.
Indeed $\zeta_{E_i}$ cannot vanish there, since
$\mathbb E_{I_{i+1}}R_{E_i}$ would tend
to zero along such indices by
Lemma~\ref{lem:overcount}, contrary to $S_i$.
Likewise $\zeta_D(\beta_i)\ne0$ eventually by
$\nu(1)\ge 1/m-o(1)$. The quadratic character
$\chi$ of $\Delta$ supplied by the same zero
is the restriction of $\chi_i$ to $I$, regarding
both as characters of absolute Galois groups.
In fact if $C_i/E_i$ corresponds to $\chi_i$,
$\zeta_{C_i}$ vanishes at $\beta_i$. So does
$\zeta_{C_iD}$ by the argument above for adjoining
the other base field. Thus $C_iD/D$ is quadratic
and necessarily cuts out $\chi$, by
Lemma~\ref{lem:overdescent}. If both indices have
$k_i>m$ their characters restrict to the same
character since the two zeros coincide.

For every permutation character $t$ of $\Delta$
of bounded degree we have
\begin{equation}\label{eq:fibretilt}
         \nu(t)=\frac1{|\Delta|}\sum_{g\in\Delta}
                      t(g)(1-\chi(g))+o(1).
\end{equation}
For a transitive orbit with stabilizer $H$ the
left side is the mean of $R_{L^H}$. Its zeta
function vanishes at $\beta_i$ precisely when
$\chi|_H=1$. No other real zero can contribute
a term bounded away from zero in
\eqref{eq:overcount}. Such a zero would have
distance $O(1/P_j)$ from one, would persist in
$L$ by Lemma~\ref{lem:overdescent} and would
contradict uniqueness by \eqref{eq:pairclosure}.
The term from $\beta_i$, when present, tends
to one. This proves the formula by Frobenius
reciprocity and addition over orbits.

Apply \eqref{eq:fibretilt} by linearity to the
three products in the square of
\eqref{eq:fibrediff}. Bounded group order and
integrality imply
\begin{equation}\label{eq:fibrehalf}
   t_j(g)=t_{j+1}(g)\qquad (g\in I,\ \chi(g)=-1)
\end{equation}
for every sufficiently late such pair. Moreover,
if one index has $k_i=m$, the sign $\chi$ is
nontrivial on $\ker(\phi_i|_I)$ by
$\nu(t_i)=1+o(1)$ in \eqref{eq:fibretilt},
since then $t_i=m\mathbf1_{\ker(\phi_i|_I)}$.

\paragraph{Recovering the same regular quotient across a finite run.}
Take two successive late indices $a<b$ at which
$k_a=k_b=m$. It remains to treat $b>a+1$.
Let $I_*=\bigcap_{i=a}^b U_i$. On $I_*$ the signs
from the adjacent pairs between $a$ and $b$ agree,
because at each intervening index both signs restrict
from the same $\chi_i$. Call the common sign $\xi$.
It is nontrivial by injectivity of restriction after
\eqref{eq:coherent}. Since \eqref{eq:fibrehalf}
is an exact equality, applying it along this run
gives
\[
       \ker(\phi_a|_{I_*})\cap\{\xi=-1\}
         =\ker(\phi_b|_{I_*})\cap\{\xi=-1\}.
\]
The common set is nonempty. Otherwise $\xi$ would
factor through $\phi_a|_{I_*}$, which is onto
$J_a$ because $T\subseteq I_*$. Writing this
factorization $\xi=\lambda\circ\phi_a|_{I_*}$,
injectivity of restriction from $U_a\cap U_{a+1}$
would make the sign on that first pair equal to
$\lambda\circ\phi_a$ there. This contradicts
nontriviality on the kernel proved above.

The negative half of a subgroup generates it if
nonempty, since the positive half consists of
quotients of negative elements. Thus the kernels
agree on $I_*$. Identify $J_a$ and $J_b$ by the
resulting isomorphism so that $\phi_a=\phi_b$ on
$I_*$. On $U_a\cap U_b$ their values induce the
same conjugation on the common group, since the
maps agree on the normal subgroup $T$ and map it
onto that group. Their ratio is therefore a
homomorphism into the finite abelian centre.
It is trivial on $I_*$ and hence trivial on
$U_a\cap U_b$ by injectivity of restriction on
characters, which separate points of that centre.
This proof is independent of the length of the run.

\paragraph{A common quotient.}
Identify the $J_i$ successively with one group $J$
along the infinite subsequence of relative degree
$m$. After discarding finitely many indices the
maps agree on consecutive intersections in this
subsequence. Lemma~\ref{lem:perfectfibres} and
\eqref{eq:coherent} give a single epimorphism
$\Gamma\to J$ extending these maps. Its kernel
cuts out a Galois extension $W/F$ of degree $m$
inside all the corresponding $K_i$. As $W/F$
is normal, the choices of embeddings are immaterial.
The propagation argument of
Theorem~\ref{thm:persistentsubfield} gives
$W\subseteq K_j$ at all sufficiently large indices,
since \eqref{eq:mincomposite} implies
\eqref{eq:persistentheight}. Also $E_j\cap W=F$
for the enlarged and hence for the original fields,
because $T$ fixes them and maps onto $J$.

Thus the original relative degrees are multiples
of $m$, and if one is less than $2m$ then it is
$m$ and $K_j=E_j W$ for that original $E_j$.
Every prime
of $S_j$ splits completely in $W$ for large $j$,
and the split primes have proportion $1/m+o(1)$
by \eqref{eq:overcount}. This proves the assertion
about $A$ by \eqref{eq:onebase}. In particular
$J$ is binary icosahedral by
Theorem~\ref{thm:binarycandidate}, applied with
a fixed minimal polynomial for $W$ and these
intervals. Its root average on $A$ tends to one,
and the degree is $120$.

Finally with the compact data, the good traces
belong to a finite set outside finitely many places
since the determinant is one and
\eqref{eq:fivemoduli} holds. By \textup{(L2)}
this remains true on the compact group itself,
by integrating the distance to that set. Thus
$\rho(K)$ is finite by the open kernel argument
of Proposition~\ref{prop:gap}. The interval errors
give Dirichlet density zero by the weighted interval
argument in Theorem~\ref{thm:overlap}. Applying
\textup{(L2)} to the symmetric difference now gives
$\ker\rho=p^{-1}(G_W)$, proving the last assertion
as in Subsection~\ref{ssec:overlap}.
\end{proof}

\paragraph{Growing relative degrees.}
The boundedness in (1) can be replaced by an
estimate involving just the stabilizer of one
relative embedding in the relative Galois group.
To avoid any factorial estimate involving a large
degree, we state the size condition in terms of the
actual groups.

\begin{corollary}\label{cor:stabfibres}
In Theorem~\ref{thm:perfectfibres} keep (2) and
write $M_i$ for the normal closure of $K_i/E_i$,
\[
 h_i=[M_i:K_i],\qquad n_i=[M_i:E_i].
\]
One may replace (1) and \eqref{eq:mincomposite} by
\begin{align}
   \limsup_{i\to\infty} m(m+1)h_i\epsilon_i &<1,
                                  \label{eq:stabaccuracy}\\
   e_j n_j n_{j+1}\log(2h_j h_{j+1})\log(P_j H_j)
                           \log P_j&=o(P_j).
                                  \label{eq:stabsize}
\end{align}
In particular if $h_i$ is bounded then only
$\epsilon_i\to0$ is needed in the accuracy condition,
even when the relative degrees tend to infinity.
\end{corollary}

\begin{proof}
Use the preceding proof with the following changes.
The enlargement there preserves both estimates.
Indeed enlarging $E_i$ by a factor $a_i$ within $K_i$
leaves the new normal closure inside $M_i$, so $h_i$
cannot increase and $n_i$ decreases by at least the
factor $a_i$. The increase of $e_j$ is at most by
$a_j a_{j+1}$. Use the enlarged fields and their
parameters for the rest of the proof. The arguments
through \eqref{eq:coherent} apply since
$d_j,d_{j+1}\le e_j n_j n_{j+1}$. At the chosen
origins the substitute for \eqref{eq:pairclosure} is
\[
 L_{P_j}(M_j M_{j+1})
      \ll_F e_j n_j n_{j+1}\log(2h_j h_{j+1})
                              \log(P_j H_j).
\]
In fact $M_i$ is spanned by products from at most
$1+\log_2 h_i$ conjugates of $K_i$ over $E_i$.
Start with $K_i$ and double the degree at least each
time a further conjugate is needed. Use the integral
elements preceding \eqref{eq:smallsubdisc}, with this
number of factors. The degree of the compositum is
at most $e_j n_j n_{j+1}<P_j$ eventually, so the
determinant estimate gives the bound.

For a fixed $c<1$ larger than the limit superior
in \eqref{eq:stabaccuracy} we now have, at $k_i>m$,
\begin{equation}\label{eq:stabsplit}
  \mathbb E_{I_{i+1}}R_{M_i}\le
 h_i(m+1)\mathbb E_{I_{i+1}}(R_{K_i}-m\mathbf1_{S_i})
                  \le c
\end{equation}
eventually. Here the error in
Lemma~\ref{lem:overcount} for the upper bound on the
mean of $R_{K_i}$ is $O(P_i^{-3})$ and $h_i\le P_i$.
This forces a real zero with
$(1-\beta_i)P_i=O(1)$, still enough for uniqueness
and persistence at each adjacent pair and to give
infinitely many indices with $k_i=m$. The proof of
regularity at the latter indices applies verbatim.

At an index with $k_i>m$ the character $\chi_i$ from
the simple zero over $E_i$ could a priori be
trivial here because the bias need not tend to one.
In fact it is nontrivial. The zero cannot occur in
$\zeta_{K_i}$ since the mean of $R_{K_i}$ tends to
one. Hence it cannot occur in $\zeta_{E_i}$ by
Lemma~\ref{lem:overdescent} in $M_i/E_i$. For the
same reason, on an adjacent pair with notation
$D,L,I,\Delta$ as in the proof of the theorem,
$\zeta_D$ cannot have that zero. Indeed
$\nu(t_i)=1+o(1)$ uses only the upper estimate
and the lower bound from $S_j$, independently of the
degree. The zero would persist in $K_i D$ by the
same lemma in $L/D$, contradicting this mean.
Therefore the same compatibility of quadratic
characters holds.

\paragraph{Uniform estimates for functions of the fixed counts.}
We give the quantitative form of \eqref{eq:fibretilt}
needed in growing degree. Work either with $M_i/E_i$
on $I_{i+1}$ at an index with $k_i>m$, or with
$L/D$ on $I_{j+1}$ at a pair having such an index.
Use $\nu$ for the corresponding sum over degree-one
places above the interval, with denominator the
number of primes downstairs, $\Delta$ for the
relative Galois group, $\chi$ for the corresponding
quadratic character and $P$ for the lower endpoint
in logarithms. Let $\alpha$ denote the fraction in
\eqref{eq:overcount} for the zero just found, at
this $P$. It lies in $[c',1]$ for a fixed $c'>0$.
For each fixed $J_0>0$ and every class function $u$
of absolute value at most $P^3$, unchanged on
coprime powers, we have
\begin{equation}\label{eq:stabtilt}
  \nu(u)=\mathbb E_\Delta u(1-\alpha\chi)
                                     +O_{J_0}(P^{-J_0}).
\end{equation}
In fact on each transitive permutation character
the proof of \eqref{eq:fibretilt} gives errors
$O_A(P^{-A})$ for every fixed $A$. Any real zero
with $1-\beta\le (A+1)\log P/P$ would persist in
the top field and be in its uniqueness range by
\eqref{eq:stabsize}. Larger distances contribute
$O(P^{-A})$. For a cyclic subgroup $Z$ the indicator
of the elements generating conjugates of $Z$ is
\[
      \frac1{|N_\Delta(Z)|}
            \sum_{Y\le Z}\mu_{\rm ar}([Z:Y])\,|Y|
                              \Ind_Y^\Delta 1 ,
\]
where $\mu_{\rm ar}$ is the arithmetic M\"obius
function. Indeed for each conjugator the divisor
sum determines whether the elements generate $Z$, and the normalizer
order counts the successful conjugators when they
exist. There are at most $|\Delta|^2$ terms for all
conjugacy classes of cyclic subgroups, with displayed
coefficients of absolute value at most one. As
$|\Delta|\le P$ for large indices, this proves
\eqref{eq:stabtilt} by taking $A=J_0+6$.

\paragraph{Ruling out large counts on the negative half.}
Use \eqref{eq:stabtilt} first over $E_i$, with
$t$ the fixed count on its $k_i$ lifts. At a prime
$v\in I_{i+1}$ the sum of these counts over the
degree-one places above it is $R_{K_i}(v)$. Therefore
\[
   \nu(t\mathbf1_{\{t>m\}})\le (m+1)
           \mathbb E_{I_{i+1}}(R_{K_i}-m\mathbf1_{S_i})
                                  \le c/h_i .
\]
Here an entry greater than $m$ accounts for at
least one unit of excess, and the whole sum is
then at most $m+1$ times that excess. If some
element with $\chi_i=-1$ had $t>m$, it would
fix a point, so one of its conjugates would lie
in the stabilizer $H$ of a chosen point.
For the conjugacy-invariant event
$\mathcal U=\{\chi_i=-1,\ t>m\}$, counting fixed
points one by one gives
\[
       \mathbb E_\Delta t\mathbf1_{\mathcal U}
          =\frac{|H\cap\mathcal U|}{|H|}\ge 1/h_i .
\]
Apply \eqref{eq:stabtilt} to $t\mathbf1_{\mathcal U}$
with $J_0=3$. This event is unchanged on coprime
powers and its weight in that formula is $1+\alpha$.
The lower bound contradicts the preceding upper
bound since $c<1$ and $h_i\le P$. Thus $t\le m$
throughout the negative half.

On an adjacent pair this now bounds both
$t_j,t_{j+1}$ by $m$ on $\chi=-1$, by compatibility
and the automatic bound at relative degree $m$.
The proof of \eqref{eq:fibrediff} gives
$\nu(|t_j-t_{j+1}|)=o(1)$ without using boundedness,
by subtracting the common contribution on the
chosen primes. Consequently
\[
     \nu\big(\mathbf1_{\{\chi=-1\}}
                     (t_j-t_{j+1})^2\big)=o(1).
\]
Apply \eqref{eq:stabtilt} on the pair. The corresponding
uniform group average times two is
\[
     \big\langle t_j-t_{j+1},
                  (1-\chi)(t_j-t_{j+1})\big\rangle_\Delta .
\]
It is a nonnegative integer by character orthogonality,
so vanishes for every sufficiently late pair in
question. This is \eqref{eq:fibrehalf}. Also a regular
endpoint still has $\chi$ nontrivial on the kernel
of its map on the pair, by $\nu(t_i)=1+o(1)$
and $\alpha\ge c'$. The rest of the proof of
Theorem~\ref{thm:perfectfibres} applies unchanged.
\end{proof}

\begin{corollary}\label{cor:altsize}
In Corollary~\ref{cor:stabfibres}, with $k_i=[K_i:E_i]$
put $\epsilon_i^-=\min(\epsilon_{i-1},\epsilon_i)$ and
$\epsilon_i^+=\max(\epsilon_{i-1},\epsilon_i)$. One can
replace \eqref{eq:stabaccuracy} by
\begin{equation}\label{eq:altaccuracy}
  \limsup_{i\to\infty}\min\big\{
        m(m+1) h_i\epsilon_i^-,
                     \ 2m k_i\epsilon_i^+\big\}<1 .
\end{equation}
\end{corollary}

\begin{proof}
Enlarge the fields as before, which does not
increase either entry. Fix $c<1$ above the limit
superior. Use the first estimate at indices where
the first entry is smaller, breaking ties in its
favour. At these indices perform the single-index
estimates \eqref{eq:stabsplit} and the bound for
$t\mathbf1_{\{t>m\}}$ on the better of the two
intervals $I_i,I_{i+1}$, using $S_{i-1}$ or $S_i$
accordingly. This proves the same conclusions at
these indices. In particular if $k_i>m$ we have a
real zero within $O(1/P_i)$ of one, and the fixed
count on the negative half is at most $m$.

\paragraph{A zero from the second estimate.}
At the other indices we need the quantitative form
of \eqref{eq:onebase}. Its upper error can be taken
$O(P_j^{-4})$. Indeed in the proof of
Theorem~\ref{thm:indmove} use the upper smoothing
of Lemma~\ref{lem:overcount} with the factor
$P/(P+y)$, where $P=P_{j+1}$, so each logarithm
on the interval becomes $P$. As shown in that lemma,
\eqref{eq:indexplicit} then has upper error
$O(e^P P^{-N})$ for every prescribed $N$ by taking
the transition width sufficiently small. At the
omitted rational primes the bound by a polynomial
times $e^{(1-\delta_0)P}$ in that proof has the
same saving. Apply \eqref{eq:sharp120} and compare
with the sharp count for $F$ in
Lemma~\ref{lem:overcount}. Hence the proportion of
the full interval consisting of primes in $S_j$
with more than one fixed point on a particular base
is at most $\epsilon_j+O(P_j^{-4})$.

At such a second index with $k_i>m$, take $I_{i+1}$.
Use $\nu$ for the measure on the relative closure
group over $E_i$ and $t$ for the fibre fixed count.
The formula \eqref{eq:stabtilt} holds before proving
that a zero exists. Use $\alpha=0$ in the absence
of a retained zero in the top field, and allow a
trivial character for now. The proof uses just
uniqueness and the error estimate there. We have
\[
 \nu\big(t-m\mathbf1_{\{t\ge m\}}\big)
   \le 1+O(P_i^{-4})-m(1/m-2\epsilon_i-O(P_i^{-4}))
   =2m\epsilon_i+O(P_i^{-4}).
\]
Indeed a prime of $S_i$ with unique fixed base
point gives an entry $t\ge m$. By \eqref{eq:orbitalgap}
for the uniform group measure the same nonnegative
function has uniform mean at least $1/k_i$.
Thus \eqref{eq:stabtilt} yields
\[
                1-\alpha\le 2m k_i\epsilon_i+o(1)
                                  \le c+o(1).
\]
This supplies a real zero within $O(1/P_i)$ of one.
For either adjacent pair its fraction $\alpha$
changes by $o(1)$, since the endpoints in logarithms
change by at most $1/4$ and the factor in the
integral is $e^{-(1-\beta)(P+y)}$.

We now have the zeros required at all indices with
$k_i>m$. Their persistence, the compatibility of
the nontrivial quadratic characters and the existence
of infinitely many regular indices follow exactly
as in Corollary~\ref{cor:stabfibres}.

\paragraph{The integer criterion on two fibres.}
For a pair containing at least one index of
relative degree greater than $m$, retain the notation
of \eqref{eq:stabtilt} for the pair. For each
$i=j,j+1$ put $u_i=\min(t_i,m)$ and $v_i=t_i-u_i$.
We claim
\[
       \nu(v_i)\le 2m\epsilon_j+O(P_j^{-4}).
\]
Indeed if even one base has just one fixed point,
all fixed pairs belong to the distinguished orbit.
The translation group $V$ on the space of pair
orbits is a quotient of either $V_j$ or $V_{j+1}$,
since $R$ projects onto each group of translations.
Thus the linear part minus the identity is invertible
on $V$ as soon as it is invertible on one of the
two groups. If both bases have a fixed point and
at least one has just one, every fixed point of
either base occurs in a fixed pair in this orbit.
At such primes of $S_j$, the sum of $t_i$ over
the degree-one places of $D$ above the prime is
at least $m$. Clipping each entry at $m$ preserves
this lower bound on the sum. The primes of $S_j$
where both bases have multiple fixed points have
proportion at most $\epsilon_j+O(P_j^{-4})$ in
the full interval, by applying the estimate to
just one base. Subtracting the resulting lower
bound for $\nu(u_i)$ from $\nu(t_i)\le1+O(P_j^{-4})$
proves the claim.

Use the positive semidefinite form
\[
       B(u,v)=\langle u,(1-\chi)v\rangle_\Delta .
\]
It is integral on characters. We have $B(t_i,1)=1$
since the group action is transitive and
$\nu(t_i)=1+o(1)$ forces
$\langle t_i,\chi\rangle_\Delta=0$ by
\eqref{eq:stabtilt} and $\alpha\ge c'>0$.
For indices using the first estimate or with
$k_i=m$, the negative half has $t_i\le m$, hence
$B(t_i,t_i)\le m$. For the second estimate we have
\[
 \begin{split}
    B(t_i,t_i)&\le\nu(t_i^2)+o(1)\\
               &\le m\nu(t_i)+k_i\nu(v_i)+o(1)
                 \le m+c+o(1).
 \end{split}
\]
The first inequality follows from \eqref{eq:stabtilt}
and $\langle t_i,\chi t_i\rangle_\Delta\ge0$ by
character orthogonality. The second follows pointwise,
and the last uses $2m k_i\epsilon_j\le c$. Integrality
therefore gives $B(t_i,t_i)\le m$ in all cases.

Finally at the places above primes of $S_j$ with
both base points unique, both $t_i$ are at least $m$.
The integral of $t_j$ off these places is $o(1)$
by saturation and \eqref{eq:fibrediff} for the
first moment. Restricting also to $\chi=-1$ and
using \eqref{eq:stabtilt} gives
\[
 \tfrac{1+\alpha}2 B(t_j,t_{j+1})
        \ge m\,\tfrac{1+\alpha}2 B(t_j,1)-o(1).
\]
Thus $B(t_j,t_{j+1})\ge m$ by integrality. It
follows that $B(t_j-t_{j+1},t_j-t_{j+1})=0$,
which proves \eqref{eq:fibrehalf} and completes the
proof.
\end{proof}

\begin{corollary}\label{cor:perfectfibres}
Let $\pi$ be of type \eqref{eq:infty}, with arbitrary
finite order central character $\omega$, no solvable
match and \eqref{eq:fivemoduli}. Assume
Hypothesis~\ref{hyp:lg} over $F$ with the projection
of Theorem~\ref{thm:perfectfibres}. Put $B=F_\omega$.
Then $\pi$ has a match if and only if the polynomial
and field conditions of Theorem~\ref{thm:perfectfibres}
hold over $B$ for $\pi_B$. Equivalently one can
use the conditions of Corollary~\ref{cor:stabfibres}
or Corollary~\ref{cor:altsize} there.
\end{corollary}

\begin{proof}
The base change is cuspidal with no solvable match
by the proof of Theorem~\ref{thm:moving}. It has
trivial central character and inherits the trace
moduli since the good Satake ratios are raised to
residue-degree powers. If $\pi$ has a match, its
image has projective group $A_5$ by the finite
subgroup classification and the nonsolvability
assumption. Its determinant is $\omega$ by
Chebotarev. On restriction to $G_B$ its image
is the binary group by the argument preceding
Theorem~\ref{thm:binarycandidate}. A fixed minimal
polynomial for the resulting extension of $B$
works, with $E_j=B$, by the split-prime calculation
in Theorem~\ref{thm:overlap}.

Conversely let $W/B$ be the extension obtained from
the polynomial conditions alone. We explain why
no separate compact hypothesis over $B$ is needed.
At primes $v$ of $F$ splitting completely in $B$,
the traces of $\pi_B$ at every $u\mid v$ agree
with $b_v$ outside a finite set. Thus, up to a set
of Dirichlet density zero over $F$, among these
$v$ the condition $b_v=2$ holds exactly when
every $u\mid v$ splits in $W$.

Indeed the exceptional
primes downstairs have a prime upstairs of the same
norm in the density-zero symmetric difference of
Theorem~\ref{thm:perfectfibres}. Outside the split
primes of $B$, trace two is impossible at good places
by unitarity and the determinant. Hence the trace-two
set agrees up to Dirichlet density zero with the
completely split primes of the normal closure $M$
of $W/F$. To see the last equivalence, splitting
in $B$ followed by splitting at all $u\mid v$
means that Frobenius fixes every embedding of $W$
over $F$.

The determinant takes finitely many values, and the
ratio of the two roots has order $1,2,3$ or $5$
at all but finitely many primes. Hence as in the
theorem $\rho(K)$ is finite. By \textup{(L2)}
we get $\ker\rho=p^{-1}(G_M)$ and therefore a
match. In fact $M=W$, since the restriction of
this match to $G_B$ has order $120$ by the first
part of the proof and $[W:B]=120$.
\end{proof}

These criteria allow an arbitrary kernel for the
projection $p$. The bounds on the relative degrees
or the stabilizers, the size estimates and the
overlap of the intervals still need to be established.
Congruences at individual primes by themselves
do not give these hypotheses.

\section{Real zeros along towers and primitive solvable actions}\label{sec:primitive}
\sectionopening{In this section, we descend a real zero through the individual steps of a tower instead of the whole normal closure (Theorem~\ref{thm:stepzero} and Corollary~\ref{cor:orbitsteps}), sharpen the bound for primitive root fields with solvable normal closure (Theorem~\ref{thm:primitivezero} and Corollary~\ref{cor:primitivezero}), and remove the logarithmic losses in Theorem~\ref{thm:persistentsubfield} (Theorem~\ref{thm:sharpersist} and Corollary~\ref{cor:sharppair}).
\par
For affine root actions we give small auxiliary fields (Theorem~\ref{thm:affsub} and Corollary~\ref{cor:affsub}), a descent by simultaneous quadratic zeros (Proposition~\ref{prop:affdensity}) and a necessary condition on the action at bounded rank (Theorem~\ref{thm:affclass} and Corollary~\ref{cor:affclass}).}
\subsection{Descending a real zero through the individual steps}
\label{ssec:stepzero}
\sectionopening{In this subsection, we descend a zero of $\zeta_D$ using the normal closure of each successive extension. Theorem~\ref{thm:stepzero} takes the maximum of the resulting bounds over the steps.}

In Theorem~\ref{thm:persistentsubfield} we used the
whole normal closure only to descend a real zero.
We now give an alternative using the individual steps
of a tower. In the solvable case the relevant size is
at most the largest step degree. The question of
passing a small real zero through a solvable normal
closure was studied by V.~K.~Murty
\cite[Theorem 2.1 and its proof, pp.~276--280]{MurtyCM}.
We follow his procedure of retaining a quadratic extension
of the current field. Our proof compares the characters
on two conjugate stabilizers and then on the orbits
of the characters of the translation subgroup. We
include the argument, in particular the estimates for
the auxiliary fields.

\begin{theorem}\label{thm:stepzero}
Let $D/F$ be a finite extension of number fields
and choose any tower from $F$ to $D$. For a step
$L/K$ put $t=[L:K]$, let $N$ be the normal closure
of $L/K$ and write $b=[N:L]$. Put
\[
 r(L/K)=\begin{cases}
   \dfrac{b(1+\log_2 b)}{[D:L]}, & N/K\ \text{not solvable},\\[6pt]
   \min\Big\{\dfrac{b(1+\log_2 b)}{[D:L]},\dfrac{t}{[D:L]}\Big\}, & N/K\ \text{solvable},
 \end{cases}
 \qquad R=\max\Big\{1,\max_{L/K}r(L/K)\Big\},
\]
the inner maximum over the steps. There is
an absolute constant $c>0$ such that if
\[
  0<\beta<1,\qquad \zeta_D(\beta)=0,\qquad
  (1-\beta)R\big(\log d_D+[D:\Q]\big)\le c ,
\]
there is a field $F\subseteq Y\subseteq D$ of degree
at most two over $F$ with $\zeta_Y(\beta)=0$.
If $\zeta_F(\beta)\ne0$ the zero comes from the
quadratic character of $Y/F$.

In particular $R=1$ suffices for a tower of Galois
steps. For solvable normal closure of $D/F$ one may
always take $R=[D:F]$, or the largest prime power
dividing $[D:F]$ if this degree exceeds one.
\end{theorem}

\begin{proof}
Write $\operatorname{rd}(V)=d_V^{1/[V:\Q]}$ and
$\mathcal H(V)=[V:\Q](1+\log\operatorname{rd}(V))$.
By Lemma~\ref{lem:overcount} and its proof, taking
$c$ sufficiently small, the zero at $\beta$ has order
at most one in every $\zeta_V$ for which
\begin{equation}\label{eq:stepbound}
             \mathcal H(V)\le 12R\mathcal H(D).
\end{equation}
This uses only the uniqueness estimate at a real point,
without an interval parameter. We work throughout at
$\beta$.

\paragraph{Comparison of discriminants.}
We use two consequences of the conductor formula.
Root discriminants are nondecreasing in towers, and
\begin{equation}\label{eq:rdcost}
           \operatorname{rd}(V_1V_2)
             \le\operatorname{rd}(V_1)\operatorname{rd}(V_2).
\end{equation}
For the second inequality take a common Galois
overfield over $\Q$. For each rational prime the
discriminant exponent divided by the degree of $V$
is a nonnegative linear combination, independent
of $V$ in this overfield, of the fractions of
embeddings of $V$ moved by group elements. Indeed
\cite[(3-2), (3-5)--(3-7), pp.~613--614]{JR} expresses
the exponent as a nonnegative sum of differences of
the degree and the number of orbits under ramification
subgroups, using the upper breaks shifted by one.
The orbit count is the average number of fixed points.
For the compositum, restriction to each set of
embeddings has equal fibres and a pair determines the
embedding. Thus the union bound proves \eqref{eq:rdcost}.
The same argument gives monotonicity.

If $V/K$ has normal closure $Z/K$ and every
nonidentity element of $\Gal(Z/K)$ fixes at most
half of the $K$-embeddings of $V$, then
\begin{equation}\label{eq:rdhalf}
                  \operatorname{rd}(Z)
                   \le\operatorname{rd}(V)^2 .
\end{equation}
This is the case $F(G)/n\le1/2$ of
\cite[Theorem 7.3, pp.~634--635]{JR}. Indeed in
the same comparison over $K$, the fraction moved
on the regular set is bounded by twice the fraction
moved on the embeddings. This compares the relative
root discriminant ideals. Taking norms, dividing
logarithms by $[K:\Q]$ and adding
$\log\operatorname{rd}(K)$ gives \eqref{eq:rdhalf}
by the discriminant tower formula.

\paragraph{The induction and the general step.}
At a step $L/K$ of degree $t>1$, suppose we have
$L\subseteq C\subseteq D$ of degree at most two
over $L$ with $\zeta_C(\beta)=0$. Start with
$C=L=D$ at the top. We seek $K\subseteq C'\subseteq C$
of degree at most two over $K$ carrying the zero.

Suppose first that $R[D:L]\ge b(1+\log_2 b)$. All fields
inside $NCC^x$, for $x$ any conjugation over $K$,
satisfy \eqref{eq:stepbound}. Indeed this compositum
has degree at most $4bt$ over $K$, hence absolute
degree at most $4b[L:\Q]$. We can generate $N$ by
$L$ and at most $\log_2 b$ further conjugates, since
each necessary adjunction at least doubles the degree.
Thus the logarithmic root discriminant is at most
$(3+\log_2 b)\log\operatorname{rd}(D)$ by
\eqref{eq:rdcost}.

The field $NC$ is Galois over $C$, so $\zeta_{NC}$
vanishes by Lemma~\ref{lem:overdescent}. If $\zeta_N$
does not vanish, $NC/N$ is quadratic. All its
conjugates over $K$ coincide. Otherwise two different
quadratic characters over $N$ vanish, forcing a
double zero in the zeta function of their biquadratic
compositum, impossible by \eqref{eq:stepbound}.
Here and below we use the factorization into line
characters for abelian extensions, with nonnegative
orders as in Lemma~\ref{lem:overdescent}. Now $NC/K$
is Galois and that lemma gives the required $C'$
inside $C$.

If $\zeta_N$ vanishes, apply the lemma to $N/K$,
obtaining $K\subseteq Y_0\subseteq N$ of relative
degree at most two. If $Y_0\subseteq L$, take
$C'=Y_0$. Otherwise $\zeta_L$ is nonzero and
$\zeta_{LY_0}$ vanishes by the intermediate field
assertion of the lemma. Then $C=LY_0$ by the same
biquadratic argument over $L$, and we again take
$C'=Y_0$. This proves the general step.

\paragraph{Permutation representations in the solvable case.}
Suppose $N/K$ is solvable and $R[D:L]\ge t$. Refine
this step as far as possible. Each new normal
closure over its lower field is contained in $N$
and the ratio of the step degree to the remaining
degree up to $D$ can only decrease. It suffices
to treat a primitive step, meaning that there is no
proper intermediate field. In this part $t$ denotes
the degree of that step.

We recall the group calculation for a finite solvable
group acting faithfully and primitively on $t$ letters.
A minimal nontrivial normal subgroup $A$ is elementary
abelian of some prime exponent $p$, by considering its
commutator and the subgroup killed by $p$. It is
transitive since its orbits are a system of blocks.
It acts freely since it is abelian and the action is
faithful. Thus $t=|A|$, and the group is
$A\rtimes H_0$ with $H_0$ a point stabilizer.
The action of $H_0$ on $A$ is faithful, since an
element commuting with all translations and fixing
the origin is trivial. It is irreducible since an
invariant subspace gives a system of blocks. In
particular this proves the last bound on $R$ in
the statement, by refining a solvable tower.

With $\widehat A$ the complex characters of $A$,
the permutation representation on the letters is
\begin{equation}\label{eq:affinelines}
  1+\sum_{\lambda\in H_0\backslash(\widehat A-\{1\})}
       \Ind_{A\rtimes H_{0,\lambda}}^{A\rtimes H_0}
                  \lambda ,
\end{equation}
where $H_{0,\lambda}$ is the stabilizer and
$\lambda$ is extended trivially over it. Indeed
in the vector space on $A$ take the Fourier basis
$\sum_{a\in A}\lambda(a)^{-1}[a]$. The corresponding
lines are permuted by $H_0$ and translations act
by the indicated characters. Inflation gives the
same assertion for an action with kernel.

Consequently a zero of a line character persists
under restriction to every subgroup of a finite
solvable group. Here a zero means a zero of its
Hecke function over the field of that group in
a finite Galois tower. To prove this, take a chain
of maximal subgroup inclusions. For one inclusion
the coset action is primitive, as blocks through
the identity coset correspond to intermediate
subgroups. The induction of the restricted line
is the given line times this permutation representation.
By \eqref{eq:affinelines} it is the given line plus
a sum of induced lines. Their orders are nonnegative
by the same Hecke argument as in
Lemma~\ref{lem:overdescent}, and the coset formula
\eqref{eq:indcoset} gives equality of orders under
induction. This proves persistence without assuming
holomorphy for arbitrary irreducibles.

\paragraph{Restriction to two point stabilizers.}
Let $Z$ be the normal closure of $C/K$. The group
$G=\Gal(Z/K)$ is solvable, since $Z/N$ is a compositum
of extensions of degree at most two. Write
\[
 H=\Gal(Z/L),\qquad T=\Gal(Z/N),\qquad
 G/T=A\rtimes H_0,\qquad H_0=H/T .
\]
Indeed the last action on the cosets of $H$ is the
faithful primitive action just discussed, and $T$ is
the intersection of the conjugates of $H$. Choose a
line $\eta:H\to\{\pm1\}$ with a zero, trivial if
$\zeta_L(\beta)=0$ and otherwise the quadratic
character of $C/L$. In the first case replace $C$
by $L$ from the outset, so $Z=N$. Thus $C$ always
corresponds to $\ker\eta$.

For $x\in G$ write $I_x=H\cap xHx^{-1}$ and
$\eta^x(h)=\eta(x^{-1}hx)$. We claim
\begin{equation}\label{eq:doubleline}
                \eta|_{I_x}=\eta^x|_{I_x}.
\end{equation}
Both sides have zeros by conjugacy and persistence.
Their kernel fields over $LL^x$ lie in $CC^x$,
an abelian extension of exponent dividing two
over $LL^x$. Distinct lines would give a zero
of order at least two in $\zeta_{CC^x}$. But
$[CC^x:K]\le4t^2$ and
$\operatorname{rd}(CC^x)\le\operatorname{rd}(D)^2$
by \eqref{eq:rdcost}. Thus
\[
          \mathcal H(CC^x)
             \le 8\,\frac{t}{[D:L]}\mathcal H(D),
\]
which proves the claim by \eqref{eq:stepbound}.

On $T$ the character $\eta$ is therefore invariant
under $G$. Its kernel there is normal in $G$ and
contained in $\ker\eta$, hence trivial by the
definition of $Z$. It follows that $T$ is trivial
or central of order two. In the action on the
embeddings of $C/K$, any element outside $T$
fixes at most half the letters. Its image is a
nonidentity affine transformation of $A$, whose
fixed set is empty or a proper affine subspace,
and the fibres over $G/H$ all have the same size.
A nonidentity element of $T$ fixes no letter by
centrality. Thus \eqref{eq:rdhalf} gives
$\operatorname{rd}(Z)\le\operatorname{rd}(D)^2$.
In particular \eqref{eq:stepbound} holds for every
$K\subseteq V\subseteq Z$ with $[V:K]\le4t^2$.

\paragraph{Extension of the retained character.}
We show that $\eta$ extends to a real character
$\eta_0$ of $G$. For odd $t$ use the transfer
product in Lemma~\ref{lem:overdescent} with $H$
in place of the Sylow subgroup and $\eta$ on $H$.
For $h\in H$, a cycle of length $j$ contributes
$\eta(x^{-1}h^jx)=\eta(h)^j$ by \eqref{eq:doubleline},
where $xH$ lies on the cycle. The product is therefore
$\eta(h)^t=\eta(h)$.

For even $t$ we have $p=2$. If $T=1$ just extend
trivially on $A$. Otherwise let $U$ be the inverse
image of $A$ in $G$. We first show that $U$ has
exponent two. For $x\in U\setminus T$ we have
$x^2\in T$, so $x$ normalizes $I_x$ and
$\langle I_x,x\rangle/I_x$ has order two.
The restriction $\eta|_{I_x}$ is invariant under $x$
by \eqref{eq:doubleline}. If $x^2\ne1$, then
$\eta(x^2)=-1$. This restriction extends in exactly
two ways to $\langle I_x,x\rangle$, taking the
values $\pm i$ at $x$, since both assignments
respect the square and conjugation relations.
Their sum is the induced character, and the two
Hecke functions have equal orders since the
characters are conjugate and $\beta$ is real.
The vanishing order for $\eta|_{I_x}$ is then
positive and even. This contradicts simplicity for
$\zeta_{CC^x}$. Thus $U$ is an elementary abelian
two-group.

Conjugation on $U$ by $H$ factors through $H_0$.
There is an $H_0$-equivariant projection $U\to T$.
If $H_0=1$ any linear projection works. Otherwise
let $Q$ be a minimal nontrivial normal subgroup
of $H_0$. It has odd order. Indeed if it were a
two-group it would have nonzero fixed vectors on
$A$, by counting orbits modulo two. The invariant
space would then be all of $A$ by irreducibility,
contradicting faithfulness. In fact $A^Q=0$ by
the same irreducibility argument. Thus the map
$u\mapsto\sum_{q\in Q}q u$ in additive notation
takes values in $T$, is the identity there and
commutes with $H_0$ by normality. Compose this
projection with $\eta|_T$. The resulting line
on $U$ is invariant under $H$ and agrees with
$\eta$ on $U\cap H=T$, so their product on
$UH=G$ is well defined and gives $\eta_0$.

\paragraph{The remaining affine constituents.}
Inducing $\eta$ gives $\eta_0$ times
\eqref{eq:affinelines}, inflated to $G$. Thus either
$\eta_0$ has a zero or some nontrivial $\lambda$
contributes one. In the latter case write $J_\lambda$
for the inverse image of $A\rtimes H_{0,\lambda}$
and $\theta_\lambda=(\eta_0|_{J_\lambda})\lambda$,
using inflation for $\lambda$. Its Hecke function
over $Z^{J_\lambda}$ has a zero. If $p$ is odd this
character is nonreal, of order dividing $2p$.
It and its conjugate give a double zero in the zeta
function of its cyclic kernel field, of degree at
most $2p(t-1)$ over $K$. This contradicts
\eqref{eq:stepbound}.

If $p=2$ and $\lambda$ has an orbit of size greater
than one, take a different character $\mu$ in the
same orbit. Both $\theta_\lambda,\theta_\mu$ have
zeros by conjugacy. Their restrictions to
$J_\lambda\cap J_\mu$ still have zeros and are distinct,
since their quotient on $U$ is the inflation of
$\lambda/\mu$. This again gives a double zero in the
compositum of the two kernel fields, abelian over
$Z^{J_\lambda\cap J_\mu}$ and of degree at most
$4(t-1)^2$ over $K$. This is impossible. In the
singleton case $\theta_\lambda$ is itself a real
character of $G$ extending $\eta$.

We have therefore found a real line of $G$ with a
zero extending $\eta$. Its kernel contains
$\ker\eta$, so the corresponding field $C'$ lies
in $C$ and has the required properties. This
finishes the step. Descending the entire tower proves
the theorem.
\end{proof}

\begin{corollary}\label{cor:orbitsteps}
In Theorem~\ref{thm:persistentsubfield} the first
line of \eqref{eq:persistentclosure} may be replaced by
\begin{equation}\label{eq:orbitstepbound}
     d_j^k\bigl(\log P_j+ R_j\log(2d_j H(f_j))\bigr)
                                      \log P_j=o(P_j)
\end{equation}
on the same subsequence. Here $R_j$ is any tower
bound of Theorem~\ref{thm:stepzero} for $K_j/F$.
Use $k=3$, or $k=2$ when the number of orbits on
ordered pairs of roots of $f_j$ differs from $m$.
The choice of $k$ may depend on $j$.

In particular one can take $R_j=1$ for towers
of Galois steps and $R_j=d_j$ for solvable normal
closures.
\end{corollary}
\begin{proof}
Suppress $j$. An orbit field $D$ for a tuple of
length at most $k$ is a compositum of at most $k$
conjugates of $K_j$. It has degree at most $d^k$
over $F$, with
\[
   \mathcal H(D)\ll_F [D:F]\log(2dH(f_j)),\qquad
   L_P(D)\ll_F [D:F]\log(PH(f_j)).
\]
Use the bases of integral elements of
\eqref{eq:smallsubdisc}, taking products of at most
three elements and using $d\le P$ for large $j$.
Only this last degree bound is needed in the moment
argument, with no bound on $|G|$. There is a tower
bound $R_D$ with $R_D[D:F]\le R_jd^k$.
Adjoin the conjugates successively along their
given towers after base change to the field
already constructed. A step degree cannot increase.
Under base change from a lower field $K$ to $K'$
write $N'$ for the normal closure of $LK'/K'$,
with $L,N$ as in Theorem~\ref{thm:stepzero}.
Then
\[
             [N':LK']\le [NK':LK']\le [N:L],
\]
by containment and restriction, and solvability
of the normal closure persists if present. When
computing $R_D[D:F]$ each
step numerator is multiplied by the degree of its
upper field over $F$. This degree is at most $d^{k-1}$
times the original one, proving the stated estimate.

If no orbit field has a real zero within $20\log P/P$
of one, apply Lemma~\ref{lem:overcount} to these
fields directly. The same moment contradiction
applies, since in the case of two moments only the
first case of \eqref{eq:orbitalgap} is needed.
Thus some $D$ has such a zero. The tower bound
and \eqref{eq:orbitstepbound} allow us to apply
Theorem~\ref{thm:stepzero} and give a quadratic
extension of $F$ inside $D$ carrying the zero for
large indices. The comparison of consecutive
quadratic fields in Theorem~\ref{thm:persistentsubfield}
now works verbatim, since their logarithmic
discriminants are bounded by those of their
respective tuple fields.
\end{proof}

\subsection{A sharper bound for tuples in a primitive action}
\label{ssec:primitivezero}
\sectionopening{In this subsection, we exploit primitivity to improve the bound for a compositum of conjugates. Theorem~\ref{thm:primitivezero} distinguishes odd characteristic from the case $p=2$ with $H\ne1$.}

Call a finite extension primitive if it has no proper
intermediate extension. In this subsection $K/F$ is
primitive of degree $d>1$ with solvable normal closure
$M/F$. Thus $G=\Gal(M/F)=A\rtimes H$ with $H$ the
stabilizer of a point, acting faithfully and irreducibly
on the translations $A$ of order $d=p^a$. We handle
all composita of conjugates of $K$ at once. The
stabilizer of a tuple need not act irreducibly on $A$.
The observation that will matter is that one can move
a character of $A$ by an element with few conjugates
in the \emph{original} point stabilizer.

\begin{lemma}\label{lem:smallclass}
Let $H\ne1$ be a solvable group acting faithfully and
irreducibly on a vector space $V$ of dimension $a$
over $\mathbf F_2$. Set $\gamma=\tfrac32\log_2 3$.
There exists a nonidentity element of $H$ with at most
\[
                         a(a/2)^\gamma
\]
conjugates in $H$. For every nonzero linear form on
$V$ some member of this class moves the form.
\end{lemma}

\begin{proof}
We first give a bound for the $r$-part of the
order of a solvable irreducible primitive linear
group $L\subseteq\mathrm{GL}_n(\mathbf F_r)$,
where $r$ is an odd prime. Here linear primitivity
means there is no direct sum decomposition into more
than one nonzero subspace permuted by $L$. We claim
\begin{equation}\label{eq:linearpart}
                       |L|_r\le n^\gamma .
\end{equation}
Choose an abelian normal subgroup $B$ maximal among
such subgroups. Its order is prime to $r$ since
a nontrivial normal $r$-subgroup would fix a nonzero
vector and hence the whole space. The algebra generated
by $B$ is a field $E$ of degree $f$ over $\mathbf F_r$.
Indeed the elements are simultaneously diagonalizable
over an algebraic closure, so the algebra is commutative
and reduced. A finite reduced commutative algebra is a
product of fields by the Chinese remainder theorem.
Its primitive idempotents would give a permuted direct
sum decomposition if there were more than one factor.
Thus $B$ acts by scalars over $E$, and for
$C=C_L(B)$ we have $[L:C]\le f$ by the action on
$E$.

Let $N/B$ be generated by all minimal nontrivial
normal subgroups of $C/B$. They are elementary
abelian and any two distinct ones commute, so $N/B$
is abelian with elementary abelian Sylow subgroups.
It is characteristic in $C/B$. Thus $N$ is normal
in $L$ and $Z(N)=B$ by maximality. Also $C_C(N)=B$,
since modulo $B$ this normal subgroup intersects
$N/B$ trivially and any nontrivial normal subgroup
contains a minimal one.

The commutator pairing on $N/B$ has values in
$B$ and trivial radical. It follows that $r$ does
not divide $|N/B|$, since an element of order $r$
would pair trivially. It also gives
\[
                          |N/B|\le(n/f)^2.
\]
Indeed representatives of $N/B$ in the space of
$E$-linear endomorphisms are simultaneous eigenvectors
for conjugation by $N$, with distinct characters by
the pairing. They are linearly independent, as is
seen by applying one conjugation and subtracting a
scalar multiple of a shortest relation. Finally the
kernel of the action of $C$ on $N/B$, modulo $B$,
embeds by commutators in $\operatorname{Hom}(N/B,B)$.
The commutators are central in $C$ and the kernel
before taking the quotient is $C_C(N)=B$. This part
therefore has order prime to $r$.

For a prime $q\ne r$ let $k$ be its multiplicative
order modulo $r$, $x=q^k$, $j=\lfloor m/k\rfloor$.
Counting ordered bases and taking $r$-parts gives
\[
 |\mathrm{GL}_m(\mathbf F_q)|_r
       =(x-1)_r^j(j!)_r
       \le \big((x-1)_r\, r^{1/(r-1)}\big)^j
       \le q^{m\gamma/2}.
\]
Indeed only factors $q^i-1$ with $k\mid i$ contribute.
Raising $x$ to an $r$-th power increases the valuation
of $x-1$ by one by binomial expansion, while powers
prime to $r$ leave it unchanged. The factorial
valuation is at most $\sum_{h\ge1}j/r^h$. For the
last bound, if $r=3$ and $q=2$ the expression in
parentheses equals $4^{\gamma/2}$. If $r=3$ and $q$
is odd it is at most $\sqrt3(x-1)/2<x$. For $r\ge5$
use
\[
        r^{1/(r-1)}(x-1)\le5^{1/4}(x-1)
                     \le x^{7/6}\le x^{\gamma/2},
\]
by monotonicity of $\log r/(r-1)$ and by maximizing
$(x-1)/x^{7/6}$ at seven. Applying this bound to the
Sylow factors of $N/B$ proves
$|L|_r\le f|N/B|^{\gamma/2}\le n^\gamma$.

Return to $H$. Let $Q$ be a minimal nontrivial
normal subgroup, elementary abelian of some odd
prime exponent $r$ by the fixed-vector argument.
Its dimension $s$ over $\mathbf F_r$ satisfies
$s\le a/2$. To see this, diagonalize $Q$ on $V$
over $\overline{\mathbf F}_2$. Identify its characters
with $\mathbf F_r$-linear forms on $Q$ by a primitive
$r$-th root of unity. The occurring weights span the
dual by faithfulness, are permuted by $H$ and are
stable under doubling by field Frobenius. Each line
meeting the nonzero weights thus contains at least
two. There are at most $a$ weights in total.

The conjugation action of $H$ on $Q$ is irreducible.
Decompose $Q$ as a direct sum of $b$ permuted blocks
of dimension $n$ as small as possible, allowing
$b=1$. The blocks are permuted transitively. The
stabilizer of one block $W$ induces a solvable
irreducible primitive linear group $L$ on $W$.
Indeed a proper nonzero invariant subspace in the
block would give an invariant direct sum of its
translates, and a further decomposition could
likewise be transported to all blocks. Choose one
weight restricting to a nonzero form $\xi$ on $W$.
Its $L$-orbit has size at most $a$.

The stabilizer $L_\xi$ has a subgroup of order
prime to $r$ with index $|L_\xi|_r$. For completeness,
for a solvable group $S$ this follows by induction
on $|S|$. Take a minimal nontrivial normal subgroup
$J$ and the inverse image of such a subgroup of $S/J$.
If $r\nmid|J|$ this suffices. Otherwise one must
split an extension of a group $B'$ of order prime
to $r$ by the elementary abelian $r$-group $J$.
For any section $s$ write
$s(x)s(y)=f(x,y)s(xy)$ with additive $f(x,y)\in J$.
Associativity and averaging over $z\in B'$ give
\[
    f(x,y)=u(x)+x u(y)-u(xy),\qquad
    u(x)=|B'|^{-1}\sum_{z\in B'} f(x,z).
\]
Here the action on $J$ is conjugation by the lifts.
Replacing $s(x)$ by $(-u(x))s(x)$ gives the splitting.

Average any vector of $\xi$-value one under this
subgroup to obtain $w\in W$ still of value one.
Its orbit in $Q$ has size at most
\[
         b|L\xi|\,|L_\xi|_r
             \le ba n^\gamma
             \le a(a/2)^\gamma .
\]
This is the conjugacy class of $w$ in $H$. Its
span is $Q$. Thus if a linear form on $V$ is fixed
by every member of the class, it is fixed by $Q$.
The $Q$-invariants of $V^*$ vanish by normality,
irreducibility and faithfulness, proving the lemma.
\end{proof}

\begin{theorem}\label{thm:primitivezero}
Let $D$ be the compositum of any nonempty list of
conjugates of the primitive extension $K/F$ above.
Put
\[
  S=\begin{cases}
       1& p\ne2\ \text{or}\ H=1,\\
       \min(d,a(a/2)^\gamma)& p=2,\ H\ne1,
     \end{cases}
      \qquad \gamma=\tfrac32\log_2 3 .
\]
For an absolute $c_1>0$, if $0<\beta<1$ and
\[
 \zeta_D(\beta)=0,\qquad
                  (1-\beta) S\mathcal H(D)\le c_1 ,
\]
there is a field $F\subseteq Y\subseteq D$ of degree
at most two over $F$ with $\zeta_Y(\beta)=0$.
In the second case defining $S$, one may replace
$a(a/2)^\gamma$ by the size of any nonidentity
conjugacy class of $H$.
The same conclusion holds for $D=M^{H'}$ whenever
$H'\le H$ is reached by a descending chain from
$H$ with each index at most $d$.
\end{theorem}

\begin{proof}
The choice $S=d$ works immediately by
Theorem~\ref{thm:stepzero}. Use $K=M^H$ followed
by the fixed fields of successive groups in the
chain, with solvable normal closures. For a list of
points the chain of pointwise stabilizers after
the first point has the required indices by
orbit-stabilizer. It remains to prove the other bounds.

In the case of a list of points conjugate so the
first point is zero in $A$ and take $H'$ to be
the common stabilizer of the remaining points in
$H$. In both cases
\[
       D=M^{H'},\qquad E=M^{A\rtimes H'},\qquad
             [D:E]=d,\qquad [E:F]=[H:H'] .
\]
If $\zeta_E(\beta)=0$ we are done. Indeed adjoining
successive fixed fields in $M^A$ for groups
in the chain gives a tower from $F$
to $E$ with each step of degree at most $d$ and
solvable normal closure. Apply Theorem~\ref{thm:stepzero}
with $R=d$, using $d\mathcal H(E)\le\mathcal H(D)$
by monotonicity of root discriminants.

If $H=1$ the assertion also follows immediately
by Lemma~\ref{lem:overdescent}, since then $D=M$.
Suppose therefore $H\ne1$ and $\zeta_E(\beta)\ne0$.
Apply \eqref{eq:affinelines} in $A\rtimes H'$, using
only the Fourier basis, which does not require
irreducibility. For some nontrivial $\lambda\in\widehat A$
there is a zero of the line $\theta$ extending it
trivially across $H'_\lambda$. The base field is
$B=M^{J}$ where $J=A\rtimes H'_\lambda$. In particular
\[
                        [B:F]\le [D:F].
\]

If $p$ is odd the line $\theta$ is nonreal.
By \eqref{eq:inddiscr} for the permutation character
of $D/E$ just decomposed,
\[
             \mathcal H(B)+\log N\mathfrak f(\theta)
                                         \le\mathcal H(D).
\]
Only a decomposition into induced finite-order
lines is used in that discriminant identity. Use
$1,\theta,\bar\theta$ in the proof of
\eqref{eq:indexplicit} at ordinate zero. The three
entries are distinct, and the four off-diagonal terms
involving the trivial character give
\[
                      \frac4{u+1-\beta}
                         \le\frac3u+O(\mathcal H(D)).
\]
Indeed the remaining quotients are powers of
$\theta$ of no larger conductor and the archimedean
characters are signs or trivial, so the constant
is absolute in this degree-one argument. Taking
$u$ a sufficiently small absolute constant times
$\mathcal H(D)^{-1}$ contradicts the prescribed
bound on $1-\beta$ for sufficiently small $c_1$.

Let $p=2$. Choose $h\in H$ moving $\lambda$.
Use Lemma~\ref{lem:smallclass}, or the
specified nonidentity class. Every such class moves
$\lambda$ by some element since it generates a
nontrivial normal subgroup and the dual is faithful
and irreducible. We have
\[
   [J:J\cap hJh^{-1}]
     =[H'_\lambda:H'_\lambda\cap hH'_\lambda h^{-1}]
     \le S
\]
since
$C_{H'_\lambda}(h)$ is contained in the intersection.
The restrictions of the two conjugate lines to
$J\cap hJh^{-1}$ still have zeros by the persistence
proved in Theorem~\ref{thm:stepzero}. They are
distinct on $A$. Thus the compositum $W$ of their
two quadratic kernel fields over the common base
has a zeta zero of order at least two. Its degree
over $F$ is at most $4S[D:F]$. By \eqref{eq:rdhalf},
$\operatorname{rd}(M)\le\operatorname{rd}(K)^2$,
since nonidentity affine maps fix at most half the
points. Therefore
$\mathcal H(W)\le8S\mathcal H(D)$, contrary to
the uniqueness bound in Lemma~\ref{lem:overcount}
for $c_1$ sufficiently small.
\end{proof}

Two refinements of the factor $S$ are useful.
First, for $p=2$ with $H\ne1$ acting linearly
primitively on $A$ one can take $S=a$.
Choose a nontrivial maximal abelian normal subgroup
of $H$. It has odd order. As in the field-algebra
argument of Lemma~\ref{lem:smallclass}, it generates
a field of degree at most $a$ over $\mathbf F_2$,
with $H$ acting through field automorphisms. Thus
any nonidentity element of the subgroup has at most
$a$ conjugates.

Second, for $p=2$ let $l=\dim_{\mathbf F_2} A^{H'}$.
One may replace $S$ in the size hypothesis by
$\max(1,2^{-l}S)$. Indeed the orbit of $\lambda$
under $H'$ is contained in one fibre of restriction
to $A^{H'}$. Hence $[B:F]\le2^{-l}[D:F]$ and the
degree bound for $W$ improves by the same factor
in the class argument. When using $S=d$, if this
orbit has more than one element choose $h\in H'$
moving $\lambda$ instead. Then the intersection
index is at most $[H':H'_\lambda]\le d$, since
$hH'_\lambda h^{-1}$ has this index in $H'$.
If the orbit is a singleton then $B=E$. The
quadratic field of $\theta$ over $E$ is contained
in $D$ since $\theta$ is trivial on $H'$. Its
height $\mathcal H$ is at most $2\mathcal H(D)/d$,
and Theorem~\ref{thm:stepzero} with $R=d$ applies
to this field via $E$, decreasing $c_1$ by an
absolute factor if necessary.

\begin{corollary}\label{cor:primitivezero}
For a primitive root field with solvable normal
closure, \eqref{eq:orbitstepbound} holds as a
sufficient condition with $R_j$ replaced by $S$
in Theorem~\ref{thm:primitivezero}. In particular
for odd degree no extra factor is needed, and for
even degree a factor $O((\log(2d_j))^{1+\gamma})$
suffices.
\end{corollary}
\begin{proof}
Theorem~\ref{thm:primitivezero} applies directly to
each tuple field. The bounds on $L_P(D)$ and
$\mathcal H(D)$ and the rest of the proof of
Corollary~\ref{cor:orbitsteps} apply unchanged.
\end{proof}

The odd degree assertion for a single field
extends further. If $D/F$ has odd degree and
solvable normal closure, then for an absolute
$c_2>0$ we have
\[
   (1-\beta)\mathcal H(D)\le c_2,\quad
       0<\beta<1,\quad\zeta_D(\beta)=0
                        \quad\Longrightarrow\quad
                                    \zeta_F(\beta)=0 .
\]
Indeed refine to a tower of primitive steps. Each
step has odd degree, so the theorem with one point
gives a zero over its lower field. Root discriminant
monotonicity ensures the size condition at each
step. The compositum of conjugates of an arbitrary
odd degree field can have even degree, so this last
argument by itself would not suffice for the tuple
assertion.

A uniform constant for the size of
the class used in Lemma~\ref{lem:smallclass} would
be impossible. Take $a$ an odd prime, $V=\mathbf F_{2^a}$,
and let $H$ consist of the maps $v\mapsto b v^{2^j}$
with $b\ne0$. The scalar subgroup acts transitively on
nonzero vectors, and $H$ is solvable. Every nonidentity
scalar has $a$ conjugates by field Frobenius. Every
element with $j\not\equiv0\bmod a$ has at least
$2^a-1$ conjugates, since the only nonzero scalar
fixed by this field automorphism is one. Thus the
smallest possible class has size $a$. This concerns
the group argument alone and implies no lower bound
on the distance of a zero from one.

\subsection{Removing logarithmic losses in propagation}
\label{ssec:sharpersist}
\sectionopening{In this subsection, we replace \eqref{eq:persistentheight} by $D_j\log(2D_jH_j)=o(P_j)$ for the conclusions specified in Theorem~\ref{thm:sharpersist}.}

We now strengthen Theorem~\ref{thm:persistentsubfield}.
The issue in applying the estimates for sharp intervals
is that the required accuracy in a first or second
moment may itself tend to zero. For a Galois closure
we use relative errors on conjugacy classes. For
tuple fields we separate the orbits that give
the first moment exactly, and use just one
pair orbit for the third moment.

\begin{theorem}\label{thm:sharpersist}
In Theorem~\ref{thm:persistentsubfield} replace
\eqref{eq:persistentheight} by
\begin{equation}\label{eq:sharpersist}
                D_j\log(2D_jH_j)=o(P_j).
\end{equation}
The assertion starting from arbitrarily late
Galois subfields of degree $m$, or from arbitrarily
late $d_j=m$, still holds. For the full conclusion
including infinitely many $d_{j_t}=m$ on the
indicated subsequence retain bounded successive
ratios, and write
\[
            \varepsilon_j^*=\min(\epsilon_{j-1},\epsilon_j).
\]
At each chosen index with $d_j>m$ impose one
of the following two conditions. The choice may
vary, and the asymptotic bounds apply along the
corresponding indices.
\begin{enumerate}
\item With $h_j=[M_j:K_j]$, assume
\begin{equation}\label{eq:persistgalois}
   \mathcal H(M_j)=o(P_j),\qquad
   \limsup m\varepsilon_j^*
              \min\left(d_j,\frac{h_j}{1-m/d_j}\right)<1 .
\end{equation}
\item Write $r$ for the rank of the action on
the roots, that is, the number of orbits on
ordered pairs. Write $a$ for the number of
singleton orbits of a point stabilizer. For
$r=m$ set $s$ equal to the size of a smallest
nonsingleton orbit of that stabilizer. Such an
orbit exists since $d_j>m$. Let $R_j$ be a
tower bound of Theorem~\ref{thm:stepzero} for
$K_j/F$. For a primitive root field with
solvable normal closure one may use $S$ of
Theorem~\ref{thm:primitivezero} instead.
Impose the following conditions in the
respective cases, writing $d=d_j$, $K=K_j$
and $P=P_j$.
\begin{equation}\label{eq:persisttuple}
\begin{array}{lll}
 r<m & d\mathcal H(K)=o(P), &\\
 r>m & R_j d\mathcal H(K)=o(P),&
       \displaystyle\limsup\frac{m d\varepsilon_j^*}{r-m}<1,\\[4pt]
 r=m & R_j d s\mathcal H(K)=o(P),&
       \displaystyle\limsup m(m-a)s\varepsilon_j^*<1 .
\end{array}
\end{equation}
For $r=m$ one may instead use just
$R_j d\mathcal H(K)=o(P)$ if some ordered
pair has stabilizer containing no element
with exactly $m$ fixed points. This holds in
particular if it fixes more than $m$ letters
pointwise.

Since $(m-a)s\le d-a$ when $r=m$, a common
sufficient condition, with $k=3$ for $r=m$
and $k=2$ otherwise, is
\[
       R_jd^k\log(2dH(f_j))=o(P),\qquad
                    \limsup m d\varepsilon_j^*<1 .
\]
\end{enumerate}
\end{theorem}

\begin{proof}
Condition \eqref{eq:sharpersist} gives good
reduction throughout the two relevant intervals
by the resultant estimate in
Corollary~\ref{cor:movingroots}. The same integral
spanning sets give the last sufficient condition
in the statement. Once $K_j$ contains a Galois
subfield $W/F$ of degree $m$, we have
\[
   \mathcal H(WK_{j+1})\ll_{m,F}
                         D_j\log(2D_j H_j)=o(P_j).
\]
Indeed by root discriminant monotonicity and
\eqref{eq:rdcost} the root discriminant of the
compositum is bounded by the product for
$K_j,K_{j+1}$, and its degree over $F$ is at most
$mD_j$. Thus Corollary~\ref{cor:sharpfield}
gives the upper bound $1+o(1)$ per orbit in the
propagation part of Theorem~\ref{thm:persistentsubfield},
uniformly in $W$. For $d_j=m$ one has
$\mathcal H(M_j)=o(P_j)$ as well by
\eqref{eq:rdcost} for the at most $m$ conjugate
fields and the bound $[M_j:F]\le m!$. The same
proof then gives $K_j=M_j$. These arguments prove
the first assertion, including the stated prime
conclusions.

Suppose now that eventually $d_j>m$ on the
subsequence, since $d_j<m$ is excluded by
\eqref{eq:jointcover}. At a chosen index
suppress $j$, write $K=K_j$, $M=M_j$, $d=d_j$,
and take the interval parameter $P=P_j$ or $P_{j+1}$
giving $\varepsilon_j^*$. We have $P=P_j+O(1)$.
Write $\nu$ for the empirical Frobenius distribution
on $\Gal(M/F)$ on this interval, uniform within
each conjugacy class. All primes here are unramified
by the good reductions. Let $T$ count fixed points,
$m_i=\mathbb E_\nu T^i$ and $r_i=\mathbb E T^i$
for uniform group average. Then $r_1=1$ and
$r_i$ is the number of ordered $i$-tuple orbits.
The overlap condition implies
\begin{equation}\label{eq:sharpb}
    \mathbb E_\nu b(T)\le m_1-1+m\varepsilon_j^*,
       \qquad b(T)=T-m\mathbf1_{\{T\ge m\}}\ge0 .
\end{equation}
We will prove that at every sufficiently late
chosen index there is a quadratic field $Y_j/F$
with
\begin{equation}\label{eq:sharpquadratic}
   \mathcal H(Y_j)=o(P_j),\qquad
       \zeta_{Y_j}(\beta_j)=0,\qquad
                      0<1-\beta_j\ll1/P_j .
\end{equation}

\smallskip
\noindent\emph{Case of \eqref{eq:persistgalois}.}
Set $h=[M:K]$. By \eqref{eq:orbitalgap} for
uniform measure and by the contribution of the
identity alone,
\[
          \mathbb E b(T)\ge
                   b_*:=\max(1/d,(1-m/d)/h) .
\]
Let $e=e(M,P)$ and $\Xi=\Xi(M,P)$.
Theorem~\ref{thm:sharpclass} gives
\[
     \mathbb E_\nu b(T)
             \ge (1-e-O(e^{-c\Xi})) b_*
\]
whenever the parenthesis is nonnegative, and
otherwise by nonnegativity.
On the other hand $\mathcal H(K)\le\mathcal H(M)/h$
by monotonicity of root discriminants, hence
$\Xi(K,P)\ge\sqrt h\,\Xi$. This gives
\[
          m_1\le 1+O(e^{-c\sqrt h\,\Xi})=1+o(b_*)
\]
by Corollary~\ref{cor:sharpfield}, since
$b_*\ge1/((m+1)h)$ and $\Xi\to\infty$.
Using \eqref{eq:sharpb} we get
\[
                   1-e\le m\varepsilon_j^*/b_*+o(1).
\]
Thus $e$ stays bounded away from zero, which forces
a real zero with $P(1-\beta)=O(1)$. The zeta
function of $F$ is nonzero sufficiently close to
one on its left. Hence Lemma~\ref{lem:overdescent}
and the discriminant bound give
\eqref{eq:sharpquadratic}.

\smallskip
\noindent\emph{Case of \eqref{eq:persisttuple}.}
Let $s_0=1$ except in the third row, where
we put $s_0=s$. Use $s_0=1$ also in the
alternative involving a pair stabilizer.
Every ordered pair orbit gives a field $D$
which is a compositum of two conjugates of $K$,
with
\[
                  \mathcal H(D)\le2d\mathcal H(K)
                                      =o(P/s_0)
\]
by \eqref{eq:rdcost}. Thus each such orbit
contributes at most $1+o(1/s_0)$ to $m_2$ by
Corollary~\ref{cor:sharpfield}. Indeed
$\Xi(D,P)\ge\sqrt{P/\mathcal H(D)}$ for
$P\ge\mathcal H(D)$, and
$P/(s_0\mathcal H(D))$ tends uniformly to
infinity. The same argument over $K$ gives
$m_1\le1+o(1/(ds_0))$.
The overlap condition already gives
$m_2\ge m^2(1/m-\varepsilon_j^*)=m-o(1)$.
This rules out $r<m$ without any zero descent.

For $r\ge m$ every pair field has a tower bound
$R_D$ with
\[
             R_D\mathcal H(D)
                 \le 2R_jd\mathcal H(K)=o(P)
\]
by the construction $R_D[D:F]\le R_jd^2$ in
Corollary~\ref{cor:orbitsteps} and \eqref{eq:rdcost}.
With the primitive substitute use $R_D=S$ directly.
In the third row choose an ordered pair orbit
of size $ds$ by taking the second point in
an orbit of size $s$ under the first stabilizer.
Write $V$ for the number of fixed pairs in this
orbit, and consider also the orbits in its
product with the set of letters. Their fields
$D'$ are generated by a pair as chosen and a
third root. For each we have
\[
            R_{D'}\mathcal H(D')
                       \le 3 R_jds\mathcal H(K)=o(P).
\]
Indeed the degree is at most $d^2s$. In the
construction of Corollary~\ref{cor:orbitsteps}
the steps for the first two roots contribute
at most $R_jd^2$ to $R_{D'}[D':F]$, and each
step adjoining the third has its original
degree-weighted bound multiplied by at most
$ds$. Again \eqref{eq:rdcost} finishes the estimate,
also if we use the primitive substitute directly.

Choose a large fixed $A>0$. Any real zero of the
zeta function of one of these fields within $A/P$
below one gives \eqref{eq:sharpquadratic} by
Theorem~\ref{thm:stepzero} or
\ref{thm:primitivezero}. Suppose at arbitrarily
late indices there is no such zero. By
Corollary~\ref{cor:sharpfield} each orbit in
question contributes at least $1-e^{-A}-o(1)$
to the corresponding mean, uniformly. For
$r>m$ use $T(T-m)\le d b(T)$ to obtain
\[
 \begin{aligned}
 r(1-e^{-A}-o(1))-m-o(1)
   &\le m_2-m m_1\le d\mathbb E_\nu b(T)\\
   &\le m d\varepsilon_j^*+o(1)
 \end{aligned}
\]
by \eqref{eq:sharpb}. Dividing by $r-m$ and
using $r/(r-m)\le m+1$ gives a contradiction
for sufficiently large $A$.

\smallskip
\noindent\emph{Cancellation from the singleton orbits.}
Suppose now $r=m$. Exactly $a$ pair orbits
project bijectively onto the first letter.
Each of these contributes exactly $m_1$ to
$m_2$. This gives
\begin{equation}\label{eq:sharppaircancel}
             m_2\le a m_1+(m-a)+o(1/s_0) .
\end{equation}
Every element fixing a point fixes at least
$a$ letters. With $u_+=\max(u,0)$ this gives
$T(m-T)_+\le(m-a)b(T)$. Consequently
\begin{equation}\label{eq:sharpabove}
\begin{aligned}
 \mathbb E_\nu[T(T-m)_+]
  &=m_2-m m_1+\mathbb E_\nu[T(m-T)_+]\\
  &\le (m-a)(1-m_1+\mathbb E_\nu b(T))+o(1/s_0)\\
  &\le (m-a)m\varepsilon_j^*+o(1/s_0).
\end{aligned}
\end{equation}
This cancellation requires only upper bounds
on the other pair orbits, regardless of their
exceptional zeros.

For the pair stabilizer alternative, the
corresponding character vanishes on $\{T=m\}$
and is at most $T^2$ elsewhere. On $T<m$ we
have $T^2\le m b(T)$, and on $T>m$ we have
$T^2\le(m+1)T(T-m)_+$. Its mean is therefore
$o(1)$ by \eqref{eq:sharpb} and
\eqref{eq:sharpabove}, contradicting the
orbit lower bound.

Finally in the third row of \eqref{eq:persisttuple}
we have $V\le sT$ and $\mathbb E_\nu V\le1+o(1)$.
The product counted by $TV$ has at least $m+1$
orbits. Indeed the stabilizer of the chosen
pair refines the $m$ orbits on letters of the
first stabilizer, splitting off the second
letter from a nonsingleton orbit. Thus
\[
\begin{aligned}
 (m+1)(1-e^{-A}-o(1))
    &\le\mathbb E_\nu TV
     \le m\mathbb E_\nu V+s\mathbb E_\nu[T(T-m)_+]\\
    &\le m+m(m-a)s\varepsilon_j^*+o(1).
\end{aligned}
\]
This is impossible for sufficiently large fixed
$A$. We have proved \eqref{eq:sharpquadratic}
in all cases of \eqref{eq:persisttuple}.

\smallskip
\noindent\emph{Comparing the quadratic fields.}
The argument applies to either choice at each
index and gives \eqref{eq:sharpquadratic} with a
common implied constant. Distinct fields at
successive chosen indices would have a
biquadratic compositum of height $o(P_{j_t})$,
by \eqref{eq:rdcost} and the bounded ratios.
Its zeta function would have two zeros counted
with multiplicity at distance $O(1/P_{j_t})$
from one, by the quadratic character factorization
in Theorem~\ref{thm:overfield}. This contradicts
the real uniqueness bound. Thus the quadratic
field is eventually fixed, which is impossible
since the zeros approach the pole at one.
This proves the theorem.
\end{proof}

\begin{corollary}\label{cor:sharppair}
In the unconditional assertion of
Theorem~\ref{thm:pairdescent} one can replace
\eqref{eq:persistentheight} by
\eqref{eq:sharpersist} and \eqref{eq:pairheight} by
\[
                    d_jd_{j+1}\log(2D_jH_j)=o(P_j).
\]
In Theorem~\ref{thm:perfectfibres} one can replace
\eqref{eq:mincomposite} by
\[
                         e_j\log(2e_jH_j)=o(P_j).
\]
\end{corollary}
\begin{proof}
For the first assertion use \eqref{eq:rdcost}
and the degree bound $d_jd_{j+1}$ in
\eqref{eq:pairupper}. Each orbit field $V$
satisfies $\mathcal H(V)\ll_F
d_jd_{j+1}\log(2D_jH_j)=o(P_j)$. Thus
Corollary~\ref{cor:sharpfield} gives the same
upper bound per orbit. The closure of the
field $C$ there has bounded degree and logarithmic
root discriminant $O_{m,F}(\log(2D_jH_j))$ by
\eqref{eq:rdcost}. This proves all required
upper estimates, and we have the propagation
statement of Theorem~\ref{thm:sharpersist}.

For the second assertion $D_j=O(e_j)$ by the
index hypothesis, with $D_j=\max(d_j,d_{j+1})$.
Both polynomials have good reduction on the required
intervals by the same resultant bound. For each
field $D_i$ of \eqref{eq:onebase} we have
$\mathcal H(D_i)=o(P_j)$ by the trace basis
estimate and the new hypothesis. Apply
Corollary~\ref{cor:sharpind} there.
After choosing the distinguished pair of embeddings,
the proof of \eqref{eq:pairclosure} with
\eqref{eq:rdcost} gives
$\mathcal H(M_jM_{j+1})\ll e_j\log(2e_jH_j)$,
using the notation of that proof, where $M_i$
is the normal closure over $E_i$. Hence
Corollary~\ref{cor:sharpfield} gives the ordinary
prime estimates with $o(1)$ errors for all
subfields. In particular a mean tending to zero
still forces a retained zero with $(1-\beta_i)P_i\to0$,
the uniqueness comparisons remain valid, and
\eqref{eq:fibretilt} needs only $o(1)$ per bounded
orbit. For the last propagation step use
Theorem~\ref{thm:sharpersist}, since $D_j=O(e_j)$
gives \eqref{eq:sharpersist}. The argument
excluding recurrent fixed fields still uses
only fixed-field estimates.
\end{proof}

\subsection{Small auxiliary fields for affine actions}
\label{ssec:smallaffine}
\sectionopening{In this subsection, we treat primitive solvable actions of degree $d>m>1$. Theorem~\ref{thm:affsub} rules out sufficiently late indices of this kind when $m$ is not a power of $p$.}

We now treat exactly $m$ fixed points
without any tuple fields. We retain the
notation of Theorem~\ref{thm:sharpersist}. In a
primitive action with solvable group write
$G=A\rtimes H$ on the vector space $A$ of size
$d=p^a$, as in Theorem~\ref{thm:primitivezero}.
In this subsection the letter $a$ always denotes
the dimension. For a subgroup $U\le H$ put
\[
            t=[H:U],\qquad D=M^U .
\]
The permutation character $V$ on $G/U$ satisfies
\begin{equation}\label{eq:affsub}
  0\le V\le tT,\qquad
   t\mathcal H(K)\le\mathcal H(D)\le 2t\mathcal H(K).
\end{equation}
Indeed $G/U$ maps to $G/H$ with fibres of size
$t$. Monotonicity and \eqref{eq:rdhalf} give
the height comparison, since a nonidentity
affine map fixes at most half the points.

\begin{theorem}\label{thm:affsub}
Suppose $m>1$. In Theorem~\ref{thm:sharpersist}
one may use the following further alternative at
chosen indices with $d>m$. Assume the root action
is primitive with solvable group.
\begin{enumerate}
\item If $m$ is not a power of $p$, there is
no further condition. In fact these indices cannot
occur sufficiently late.
\item Suppose $m=p^\ell$. Take $U$ such that no
$u\in U$ has fixed space of dimension $\ell$,
and assume $U$ is reached from $H$ by steps of
index at most $d$. Let $S$ be as in
Theorem~\ref{thm:primitivezero}. If $U$ is an
abelian normal subgroup of $H$, one may take
$S=1$. It suffices to have
\begin{equation}\label{eq:affcond}
     S t\mathcal H(K)=o(P),\qquad
         \limsup\frac{p}{p-1}\,m t\varepsilon_j^*<1 .
\end{equation}
If in addition $d\to\infty$ and the strictly
positive dimensions of fixed spaces for $U$
tend uniformly to infinity, one may drop
$p/(p-1)$.
\end{enumerate}
\end{theorem}

\begin{proof}
An affine transformation either has no fixed
point or is conjugate by translation to its
linear part. Hence $T$ is zero or a power of
$p$. In the first case of the theorem
$T\ge m$ implies $T\ge m+1$. This contradicts
$m_1\le1+o(1)$ since the proportion with
$T\ge m$ is at least $1/m-\varepsilon_j^*$.
Here the upper bound follows from
Corollary~\ref{cor:sharpfield} and
\eqref{eq:sharpersist}. In particular this
obstruction always applies for $m=120[F_\omega:F]$.

In the second case $V$ vanishes for $T=m$,
since $V>0$ implies conjugacy into $U$.
When $T>m$ we have $T\ge pm$, so
\[
        V\le t\frac{p}{p-1} b(T).
\]
Under the extra hypothesis on dimensions we
may use $1+o(1)$ in place of $p/(p-1)$ in this
inequality, by restricting to the support of $V$.
By \eqref{eq:affsub}, $\mathcal H(D)=o(P)$,
and the first moment over $K$ is bounded by
$1+o(1/t)$ as in the argument after
\eqref{eq:sharpb}. Consequently
\[
  \mathbb E_\nu V\le
        \frac{p}{p-1}m t\varepsilon_j^*+o(1)
\]
by \eqref{eq:sharpb}, with the indicated improvement
in the last case. This upper bound stays strictly
below one. Corollary~\ref{cor:sharpfield} for $D$
forces a zero of $\zeta_D$ with $P(1-\beta)=O(1)$.
By Theorem~\ref{thm:primitivezero} we obtain
\eqref{eq:sharpquadratic}, sufficient by the last
argument of Theorem~\ref{thm:sharpersist}.

To justify $S=1$ for $U$ abelian normal, first
observe that $U=1$ gives $D=M$. Otherwise
the field $E=M^{A\rtimes U}$ is Galois over $F$,
so any such zero in $\zeta_E$ descends by
Lemma~\ref{lem:overdescent}. If it is absent there,
use the proof of Theorem~\ref{thm:primitivezero}
with $H'=U$. In characteristic two, for each
nontrivial $\lambda\in\widehat A$ there is
$h\in U$ moving $\lambda$. Indeed the $U$-invariants
in the dual vector space are an $H$-submodule,
proper by faithfulness and therefore zero. Since
$U$ is abelian, $h$ centralizes $U_\lambda$, so
$J=A\rtimes U_\lambda$ is normalized by $h$.
The intersection index in that proof is one,
as required. The odd characteristic proof already
has $S=1$.
\end{proof}

\begin{corollary}\label{cor:affsub}
In the primitive solvable alternative for $m=p^\ell$
it suffices that
\[
       W_m(a)\mathcal H(K)=o(P),\qquad
          W_m(a)\varepsilon_j^*\to0,\qquad
       W_m(a)=\exp\!\left(C_m\sqrt{a\log(2a)}\right)
\]
for a sufficiently large constant $C_m$. If the
rank of the permutation action is at most a fixed
$r_0$, one can take $W_m(a)=a^{r_0-1}$ instead.
\end{corollary}

\begin{proof}
It suffices to treat subsequences with $a\to\infty$.
Indeed, bounded $a$ gives bounded $d$ since $p\mid m$,
so \eqref{eq:persistgalois} applies by
\eqref{eq:rdhalf} and $[M:F]\le d!$.
Choose a decomposition into a maximal number $b$
of nonzero direct summands permuted by $H$. These
are transitive under $H$ by irreducibility and
have a common dimension $n=a/b$. The group $L$
induced on one summand by its stabilizer is
irreducible and linearly primitive. Transporting
a proper nonzero invariant subspace, or a finer
direct sum decomposition, to all other summands
would contradict the respective defining properties.

We bound $|L|$. The
first part of the proof of Lemma~\ref{lem:smallclass}
through the commutator argument works in
characteristic $p$ also for $p=2$, since it uses
only that a normal $p$-subgroup acts trivially
and that the abelian normal subgroup has order
prime to $p$. In that notation the maximal abelian
normal subgroup $B_0$ generates a field of order
$p^f$, $f\mid n$, its centralizer $C$ has index
at most $f$ in $L$, and $Z=N/B_0$ has order
at most $(n/f)^2$. The kernel in $C/B_0$ of
the action on $Z$ embeds into
$\operatorname{Hom}(Z,B_0)$, of size at most
$|Z|$ since $B_0$ is cyclic and $Z$ is abelian.
The group $Z$ needs at most $\log_2|Z|$ generators,
by doubling the order at each additional generator.
Hence
\begin{equation}\label{eq:afflinear}
  |L|\le f(p^f-1)(n/f)^{2+4\log_2(n/f)} .
\end{equation}

First let $b\ge\sqrt{a/\log(2a)}$. Fix
$\ell+1$ independent vectors from a union of
bases of the summands. Their pointwise stabilizer
$U$ has
\[
              t\le(bp^n)^{\ell+1}\le
                 \exp\!\left(O_m(\sqrt{a\log(2a)})\right)
\]
by bounding the orbit of each vector. Every
element of $U$ fixes at least $\ell+1$ dimensions.
For smaller $b$ we have $n\to\infty$. If
$f\le\ell$ use the pointwise stabilizer of
the first summand. Then $t\le b|L|$ and
$\log t\ll_m\log^2(2a)$ by \eqref{eq:afflinear}.

For $f>\ell$ identify every summand with the
first by a chosen element of $H$. A map between
two summands induced by an element of $H$ is then
in $L$, hence semilinear over $\mathbf F_{p^f}$
because it normalizes the scalar field. The
subgroup $U$ where every such map is linear
over that field has index $\le f^b$. Indeed the
$H$-action in these coordinates maps to
$\Gal(\mathbf F_{p^f}/\mathbf F_p)^b\rtimes S_b$
by recording field automorphisms and permutations,
and we take the inverse image of $S_b$. Every
fixed space has dimension over $\mathbf F_p$
divisible by $f$. Again
$\log t\ll\sqrt{a\log(2a)}$. All these indices
are less than $d$ for sufficiently large $a$,
and $S$ grows at most polynomially in $a$.
This proves the first bound by \eqref{eq:affcond}.

Finally if the rank is bounded by $r_0$, then
$b\le r_0-1$ since the number of nonzero
components is constant on each $H$-orbit.
Also $L$ has at most $r_0-1$ nonzero-vector
orbits, since two nonzero vectors in the first
summand can be carried into each other only
by an element stabilizing that summand. Thus
\[
                   |L|\ge(p^n-1)/(r_0-1).
\]
Since $n\to\infty$, \eqref{eq:afflinear}
forces $f=n$ eventually, as any proper divisor
is at most $n/2$. So $H$ acts by permutations
of the summands and semilinear maps on their
one-dimensional spaces over $\mathbf F_{p^n}$.
Take the kernel $U$ of the homomorphism recording
all field automorphisms and the permutation.
It is abelian normal, its elements acting
separately by scalars. We have
\[
             t\le b!\,n^b\ll_{r_0} a^{r_0-1}.
\]
The positive fixed dimensions are at least $n$.
Use $S=1$ in Theorem~\ref{thm:affsub}.
\end{proof}

\subsection{Descent by simultaneous quadratic zeros}
\label{ssec:affdensity}
\sectionopening{In this subsection, we compare several conjugates of $\lambda$ at once in characteristic two. Proposition~\ref{prop:affdensity} uses the intersection $J_0$ of their associated subgroups.}

There is a strengthening of
Theorem~\ref{thm:primitivezero} when many
conjugate characters can be compared over one
field. We keep its notation, in particular
$D=M^{H'}$ and $d=|A|$. The number of summands
$b$ in a maximal decomposition of $A$ permuted
by $H$ need not equal the rank minus one.

\begin{proposition}\label{prop:affdensity}
Suppose $p=2$ and $H\ne1$. For each nontrivial
$\lambda\in\widehat A$, choose a set $\Lambda$
of at least two distinct elements of $H\lambda$,
containing $\lambda$. Choose $g_\mu\in H$ with
$g_\mu\lambda=\mu$, $g_\lambda=1$, and put
\[
 J_0=\bigcap_{\mu\in\Lambda}g_\mu H'_\lambda g_\mu^{-1}.
\]
In Theorem~\ref{thm:primitivezero} one may take
\begin{equation}\label{eq:affdensity}
         S=\max\left(1,\max_{\lambda\ne1}
               \frac{[H':J_0]}{d\log|\Lambda|}\right)
\end{equation}
after adjustment of the absolute constant $c_1$.
In particular for $b$ bounded one may take
$S=1$ with $c_1$ depending only on the bound
on $b$. This applies in particular for bounded
rank, and for an arbitrary linearly primitive
point stabilizer.
\end{proposition}

\begin{proof}
We treat the remaining case in the proof of
Theorem~\ref{thm:primitivezero}, where a character
$\theta$ over $M^{A\rtimes H'_\lambda}$ has
the real zero $\beta$. For each $\mu\in\Lambda$
conjugate by $g_\mu$ and restrict to
$A\rtimes J_0$. These restrictions are distinct,
since they have distinct restrictions to $A$.
Each is a quadratic character over the field
$V=M^{A\rtimes J_0}$ and all have the same zero,
by persistence of a line zero under restriction
in a solvable group, proved following
\eqref{eq:affinelines}. Set
\[
             L=[V:\Q](1+\log\operatorname{rd}(M)).
\]
As $[V:F]=[H:J_0]$, $[D:F]=d[H:H']$, we have
\[
     \mathcal H(V)\le L\le
               2\frac{[H':J_0]}d\,\mathcal H(D)
\]
by \eqref{eq:rdhalf} and $K\subseteq D$.
Each quadratic kernel field lies in $M$ with
height at most $2L$, so the log conductor norm
of the corresponding character is at most $2L$
by the quadratic conductor formula. Apply
\eqref{eq:dshecke} with $T=1$, $u=1-\beta$.
This gives
\[
                    |\Lambda|\ll \exp(C(1-\beta)L).
\]
Moreover $(1-\beta)L\gg1$ since any two characters
give a biquadratic field over $V$ of height at
most $4L$ with a zeta zero of order at least
two, contradicting the real uniqueness estimate
if $(1-\beta)L$ is too small. Thus
$\log|\Lambda|\ll(1-\beta)L$ with an absolute
constant. This contradicts the size condition
with \eqref{eq:affdensity} for sufficiently
small $c_1$.

Suppose now that $b$ is bounded. When $|H|\le d$,
use any two conjugates, which exist by the
irreducibility and faithfulness of the dual and
$H\ne1$. Thus $[H':J_0]\le d$ suffices.
We may assume $|H|>d$ and $n=a/b$ as large as
necessary in terms of $b$, since bounded $a$
allows adjustment of the constant. In the notation
of \eqref{eq:afflinear}, the block group $L_0$
satisfies $|H|\le b! |L_0|^b$. If $f<n$,
\eqref{eq:afflinear} gives $|L_0|\le2^{n/2+O(\log^2(2n))}$,
a contradiction. Thus $H$ acts by permuting blocks
and by semilinear maps on their copies of
$\mathbf F_{2^n}$.

Choose a summand on which $\lambda$ is nontrivial.
Let $Q$ be the subgroup of $H$ acting by scalars
on this summand and trivially on the others.
The subgroup acting separately by scalars has
index at most $b!n^b$. Projecting it onto the
other $b-1$ scalar groups gives
\[
          |Q|\ge\frac{|H|}{b!n^b(2^n-1)^{b-1}}
                      >\frac{2^n}{b!n^b}.
\]
Its action on $\lambda$ is free, since for a
nonidentity scalar $c$ multiplication by $c-1$
is surjective on the chosen summand. Take
$\Lambda=Q\lambda$ with $g_\mu\in Q$.
Then $J_0$ contains $C_{H'_\lambda}(Q)$,
whose index in $H'_\lambda$ is at most $bn$.
Indeed the stabilizer of the summand has index at most $b$,
and the kernel of its field action has further index at most
$n$. This gives
\[
             [H':J_0]\le d b n,\qquad
                    \log|\Lambda|\gg n .
\]
The assertion follows from \eqref{eq:affdensity}.
\end{proof}

\subsection{A necessary affine action at bounded rank}
\label{ssec:affclass}
\sectionopening{In this subsection, we bound the possible affine actions under \eqref{eq:affclass}. With bounded permutation rank and the exclusion of close quadratic zeros in Theorem~\ref{thm:affclass}, $m$ must eventually be a power of $p$.}

At bounded rank the action can be characterized
under the single height condition
$\mathcal H(K)=o(P)$. We use the relative
estimate for abelian classes to treat all field
automorphism exponents simultaneously.

\begin{theorem}\label{thm:affclass}
Fix $m>1$. Consider a sequence of primitive solvable
actions on the roots, as above, of degrees
$d=p^a>m$ and bounded permutation rank $r$.
Let $\nu$ be the distribution of Frobenius in the
interval, with all its primes unramified, and
$T$ the number of fixed points. Assume
\begin{equation}\label{eq:affclass}
     \mathcal H(K)=o(P),\qquad
              \Pr_\nu(T\ge m)\ge 1/m-o(1).
\end{equation}
Suppose no subsequence admits quadratic extensions
$Y/F$ in $M$ with real zeros of $\zeta_Y$ satisfying
$P(1-\beta)=O(1)$. Then, eventually, $m=p^\ell$,
$d=m^h$ with $h\to\infty$, and the point stabilizer,
in suitable coordinates on the additive group of
$\mathbf F_{m^h}$, is
\begin{equation}\label{eq:affnorm}
  H=C_0\rtimes\langle x\mapsto x^m\rangle,\qquad
  C_0\le C=\ker\big(N_{\mathbf F_{m^h}/\mathbf F_m}:
       \mathbf F_{m^h}^{\times}\longrightarrow
                                  \mathbf F_m^\times\big).
\end{equation}
Put $u=[C:C_0]$ and let $\varphi$ be Euler's
totient function. Then
\begin{equation}\label{eq:affrank}
  r=1+(m-1)\sum_{e\mid u}\frac{\varphi(e)}
                                  {\operatorname{ord}_e(m)},
       \qquad \operatorname{ord}_1(m)=1 .
\end{equation}
Thus $r=m$ exactly for $C_0=C$, and otherwise
$r\ge3m-2$. In all cases $r\equiv m\bmod 2(m-1)$.
We have, summing over distinct prime divisors $q$,
\begin{equation}\label{eq:affdeficit}
 \begin{aligned}
 \sigma(h):=\sum_{q\mid h}\frac1q&\longrightarrow0,\\
  1-m\Pr_\nu(T\ge m)
    &=(1+o(1))\sigma(h)+O(e^{-c\Xi(K,P)}).
 \end{aligned}
\end{equation}
Here $c>0$ may depend on the rank bound and $F,l$.
The last error can be absorbed into $o(\sigma(h))$
when $\Xi(K,P)/\log(2a)\to\infty$.
\end{theorem}

\begin{proof}
As in Theorem~\ref{thm:affsub}, we have $m=p^\ell$
eventually and
\begin{equation}\label{eq:affmass}
     \mathbb E_\nu T=1+o(1),\quad
     \mathbb E_\nu b(T)=o(1),\quad
           \mathbb E_\nu T\mathbf1_{\{T\ne m\}}=o(1).
\end{equation}
For the last estimate use $T\le(m+1)b(T)$ away
from $T=m$. If $d$ stays bounded on a subsequence,
$\mathcal H(M)=o(P)$ there by \eqref{eq:rdhalf}.
The identity class contributes a positive amount
to the last mean by Theorem~\ref{thm:sharpclass}.
Indeed any exceptional fraction bounded away from
zero would give a zero descending to a quadratic
field by Lemma~\ref{lem:overdescent}. Thus
$a\to\infty$.

Use the decomposition in the proof of
Corollary~\ref{cor:affsub}. There are $b\le r-1$
summands, of common dimension $n=a/b\to\infty$.
We may work on any subsequence on which $b$ is
constant. We have proved there that $H$ permutes
the summands and acts between them by semilinear
maps $x\mapsto c x^{p^k}$ on $\mathbf F_{p^n}$.

\paragraph{Counting in subgroups of the stabilizer.}
Let $J\le H$ have bounded index. For any subset
$D\subseteq J$ stable by conjugation in $J$, let
$\rho_J(D)$ be the $\nu$-average of
\[
    \#\{xJ\in G/J:x^{-1}g x\in D\}.
\]
In particular $\rho_J(J)$ is the mean of the
permutation character for the field $M^J$.
For $I\triangleleft J$ with $J/I$ abelian of odd
order and any union $Z$ of $I$-cosets, uniformly,
\begin{equation}\label{eq:affsubcount}
               \rho_J(Z)=\frac{|Z|}{|J|}(1+o(1)).
\end{equation}
Indeed take $D=M^J$, $L=M^I$ and apply
Theorem~\ref{thm:absharp} to $L/D$. The cosets
$xJ$ fixed by Frobenius give the degree-one primes
of $D$ over the prime of $F$, and the image of
$x^{-1}g x$ in $J/I$ is their Frobenius over $D$.
This follows by choosing the prime of $M$ giving
$g$ and transporting it by $x^{-1}$, as in
\eqref{eq:indcoset}. By the abelian conductor
formula
\[
   \max_\chi\log N\mathfrak f(\chi)
   \le \frac{2}{|J/I|}\sum_\xi \log N\mathfrak f(\xi)
   \le 2[D:\Q]\log\operatorname{rd}(M).
\]
For the first inequality average the conductor
bound for $\chi=\xi(\chi\bar\xi)$ over $\xi$.
Thus $B_1\ll\mathcal H(K)$ by \eqref{eq:rdhalf}
and the bounded index. A retained zero can only
be from $\zeta_D$ since the quotient has odd
order. If its fraction stays bounded below by
a positive constant on a subsequence then
$P(1-\beta)=O(1)$ there. Since
$\mathcal H(D)\ll\mathcal H(K)=o(P)$, it descends
to a forbidden quadratic field by
Proposition~\ref{prop:affdensity} in characteristic
two and Theorem~\ref{thm:primitivezero} otherwise,
using the bounded number of blocks and the
single step from $H$ to $J$. This proves
\eqref{eq:affsubcount}.

Call an element of $H$ successful if its fixed
space has dimension $\ell$. By \eqref{eq:affmass},
\begin{equation}\label{eq:affsuccess}
           \rho_J(\{x\in J:x\text{ successful}\})=1+o(1).
\end{equation}
Indeed the unsuccessful contributions are bounded
by $[H:J]T\mathbf1_{\{T\ne m\}}$ pointwise.
In particular a bounded-index normal subgroup of
$H$ containing every successful element must
eventually be $H$. For such a subgroup $J$ all
$[H:J]$ lifts of a fixed coset of $H$ contribute
when $T=m$, so \eqref{eq:affmass} and
$\rho_J(J)=1+o(1)$ force this assertion.

\paragraph{The small prime divisors of $n$.}
On a cycle of the block permutation an element
of $H$ has fixed dimension equal to the fixed
dimension of the composite semilinear map around
that cycle. For $x\mapsto c x^{p^k}$ this dimension
is zero or $\gcd(n,k)$. Indeed the ratio of
two nonzero solutions belongs to the fixed field
of the automorphism. A nonzero solution exists
exactly when $c$ has norm one to that fixed field,
since $x\mapsto x^{1-p^k}$ has image equal to the
kernel of that norm by counting in the cyclic
multiplicative group.

Put $B_0=\max(2b,\ell)$ and let $n_0$ be the part
of $n$ supported on primes at most $B_0$, with
full multiplicities. If $n_0>\ell$ choose a
divisor $v$ of $n_0$ with
$\ell<v\le B_0\ell$ by multiplying prime factors
until first exceeding $\ell$. Take $J$ to fix
the blocks individually and have every exponent
divisible by $v$. Its index is at most $b!v^b$,
yet every fixed dimension on $J$ is divisible
by $v$, contrary to \eqref{eq:affsuccess}.

Thus $n_0\le\ell$. Write $N=n/n_0$ and work with
\[
 J=H\cap\prod_{i=1}^b
    \{x\mapsto c x^{p^{n_0 z}}:
        z\in\Z/N,\ c\in\mathbf F_{p^n}^\times,\
              N_{\mathbf F_{p^n}/\mathbf F_{p^{n_0}}}(c)=1\}.
\]
This is normal of bounded index in $H$. Indeed
each map acts trivially on the corresponding
norm values, and a general semilinear transport
on these values is multiplication by a norm
followed by the induced field automorphism.
The kernel on each summand is precisely the
displayed condition, also when $p^{n_0}=2$.
Including the permutation, the index is at most
$b!(n_0(p^{n_0}-1))^b$.

The exponent maps $z_i:J\to\Z/N$, $1\le i\le b$,
are homomorphisms, permuted by conjugation in
$H$. Call a coordinate a unit when $z_i$ is
prime to $N$. A unit contributes exactly $n_0$
dimensions by the norm condition. A nonunit
contributes either zero or strictly more than
$\ell$, since all primes dividing $N$ exceed $B_0$.
If one projection $z_i$ has proper image then
all do by transitivity. This would preclude
success, so all are onto.

\paragraph{Simultaneous units.}
Apply \eqref{eq:affsubcount} to the image of
$J$ under $(z_1,\ldots,z_b)$. It is an abelian
quotient of odd order. Give this image uniform
probability, and set
\[
                   \delta=\prod_{q\mid N}(1-1/q)
\]
over the distinct prime divisors of $N$.
Each coordinate is a unit with probability
$\delta$ by surjectivity. If $\delta<1/(2b)$,
at least half the elements have no unit
coordinate. This contradicts \eqref{eq:affsuccess}
by \eqref{eq:affsubcount}, since a unit is necessary
for success. Otherwise all coordinates are units
with probability at least
\[
          \prod_{q\mid N}(1-b/q)\ge\delta^{2b}
                                  \ge(2b)^{-2b}.
\]
Indeed the images modulo distinct primes are
independent. The image in the product of the
additive groups $(\Z/q)^b$ equals the product
of the individual images by scalar multiplication
and the Chinese remainder theorem. Apply the
union bound separately at each $q$. Since $q>2b$,
$\log(1-b/q)\ge-2b/q\ge 2b\log(1-1/q)$.
Thus simultaneous units also have $\rho_J$-mass
bounded away from zero.

It follows from \eqref{eq:affsuccess} that
$bn_0=\ell$. But in all of $H$, any cycle
contributing at most $\ell$ dimensions contributes
at most $n_0$, since each positive contribution
divides $n$ and every divisor at most $\ell$
divides $n_0$. Thus a successful element necessarily
fixes each block. The block kernel must equal
$H$ by the conclusion after \eqref{eq:affsuccess}.
Transitivity implies $b=1$.

\paragraph{The one summand and the exact deficit.}
We now have $a=n$, $n_0=\ell$ and $N=h=a/\ell$.
Success requires exponent divisible by $\ell$
and multiplier with norm one to $\mathbf F_m$.
Thus $H=J$, and the exponent $z_1$ maps onto
$\Z/h$. Write $Z$ for the event that $z_1$ is
not a unit. By \eqref{eq:affsubcount} and
\eqref{eq:affsuccess},
\[
         o(1)=\rho_H(Z)=(1+o(1))(1-\delta).
\]
Since $\delta\le e^{-\sigma(h)}$, this gives
$\sigma(h)\to0$ and then $1-\delta\sim\sigma(h)$
by the union bound $1-\delta\le\sigma(h)$.
In particular the least prime divisor of $h$
tends to infinity. On $Z$ a fixed point
of the affine map implies $T=1$ or
$T\ge m^{q_{\min}}$ where $q_{\min}$ is that
least prime divisor. In both cases $b(T)=(1+o(1))T$.
At a unit exponent with a fixed point we have
$T=m$. The exponent condition is the same at
every fixed point, since it is invariant under
conjugation in $H$ and one can translate any
chosen fixed point to the origin. Consequently
\[
           \mathbb E_\nu b(T)
                  =(1+o(1))\rho_H(Z)
                  =(1+o(1))\sigma(h).
\]
To evaluate the first moment, apply
Proposition~\ref{prop:affdensity} for $p=2$
and Theorem~\ref{thm:primitivezero} for odd $p$,
with $D=K$. For a fixed sufficiently small
$c>0$, depending only on the rank bound, any
real zero of $\zeta_K$ with
$0<1-\beta\le c/\mathcal H(K)$ would descend
to a quadratic field in $K$ or to $F$.
There is no such quadratic subfield since
$K/F$ is primitive and $d\to\infty$, and
$\zeta_F$ has no such zero for large indices.
Thus Corollary~\ref{cor:sharpfield} gives
$\mathbb E_\nu T=1+O(e^{-c'\Xi(K,P)})$ since
a retained fraction is at most
$\exp(-cP/\mathcal H(K))$. This gives
\eqref{eq:affdeficit}, including the last
assertion since $\sigma(h)\ge1/h\ge1/a$.

Finally $|C|=1+m+\cdots+m^{h-1}$ is prime to
$m-1$ since eventually $(h,m-1)=1$. A lift of
the generator $x\mapsto x^m$ is $x\mapsto c x^m$
with $c\in C$. Conjugating by a scalar in $C$
removes $c$, since taking $(m-1)$-st powers is
bijective on $C$. This proves \eqref{eq:affnorm}.
The multiplicative group is the direct product
of $\mathbf F_m^\times$ and $C$. On the quotient
by $C_0$, the generator acts trivially on the
first factor and by the $m$-th power on $C/C_0$.
In this cyclic quotient the $\varphi(e)$ elements
of order $e$ have orbits of length
$\operatorname{ord}_e(m)$. Counting the zero vector
as well gives \eqref{eq:affrank}. Since $h$
is eventually odd, $|C|$ is odd and every
$\operatorname{ord}_e(m)$ divides odd $h$.
Thus every summand for $e>1$ is even. This gives
the asserted gap in rank.
\end{proof}

\begin{corollary}\label{cor:affclass}
For chosen indices in Theorem~\ref{thm:sharpersist}
with $m>1$, $d>m$ and primitive solvable root
actions of bounded rank, impose
$\mathcal H(K)=o(P)$. This suffices as a further
alternative for linearly imprimitive point
stabilizers or when the rank is outside
$m+2(m-1)\Z_{\ge0}$. Otherwise, at indices with
$m=p^\ell$ and $\ell\mid a$, impose also
\[
       \frac{\Xi(K,P)}{\log(2a)}\longrightarrow\infty,\qquad
       \limsup\frac{m\varepsilon_j^*}{\sigma(a/\ell)}<1 .
\]
For the first of these two conditions it suffices
that $\mathcal H(K)\log^2(2a)=o(P)$.
\end{corollary}
\begin{proof}
If these indices did not force
\eqref{eq:sharpquadratic} with a uniform constant,
we could choose a subsequence along which the
least $P(1-\beta)$ for any such quadratic
subfield tends to infinity, using infinity for
an empty set. Indeed all quadratic subfields of
$M$ have height at most $4\mathcal H(K)/d$ by
\eqref{eq:rdhalf}. Theorem~\ref{thm:affclass}
applies to this subsequence. Its proof gave
$b=1$ for a maximal decomposition, and its rank
formula excludes the stated ranks. Otherwise
\eqref{eq:affdeficit} contradicts
$1-m\Pr_\nu(T\ge m)\le m\varepsilon_j^*$.
The final comparison of successive quadratic
fields is unchanged.
\end{proof}

\section{Frobenius orders and the choice of an icosahedral lift}\label{sec:choice}
\sectionopening{In this section, we recover the Frobenius orders from split primes, with an automorphic realization of two symmetric powers (Theorem~\ref{thm:orders} and Corollary~\ref{cor:orderslocal}), and then decide the remaining choice of representation: by comparisons at order five only (Theorem~\ref{thm:thinchoice} and Corollary~\ref{cor:thinsign}), for a determinant of arbitrary order (Theorem~\ref{thm:detchoice} and Corollary~\ref{cor:sparsedet}), by two fields of degrees five and six (Proposition~\ref{prop:virtualglue}, Theorem~\ref{thm:twocompare} and Corollary~\ref{cor:independentfields}), and by the sextic field alone (Theorem~\ref{thm:sextic} and Corollary~\ref{cor:cubiclocal}).}
\subsection{Recovering Frobenius orders from split primes}
\label{ssec:orders}
\sectionopening{In this subsection, we recover $\ord(A_v)=\ord(g_v)$ at almost every prime from the weighted error bound \eqref{eq:orderror} under the hypotheses of Theorem~\ref{thm:orders}.}

For a fixed field we can pass from one indicator
at primes to the same indicator at all powers.
The argument also removes both group-theoretic
obstructions of Corollary~\ref{cor:evencandidate}
and gives an automorphic realization of two
symmetric powers over the determinant field.

Assume $\pi$ has type \eqref{eq:infty}, has no
solvable match and satisfies \eqref{eq:fivemoduli}.
Write $B=F_\omega$, $s=[B:F]$, $m=120s$.
Let $W/F$ be Galois of degree $m$ and put
$G=\Gal(W/F)$. At good primes let
$g_v=\Frob_v$ in $G$ up to conjugacy and let
$A_v$ be the diagonal matrix of the two Satake
roots of $\pi_v$. The matrix has finite order.
Indeed its eigenvalue ratio has order $1,2,3$ or
$5$ by \eqref{eq:fivemoduli}, and the determinant
has order dividing $s$.
Put
\[
         e_v=\mathbf1_{\{b_v=2\}}-\mathbf1_{\{g_v=1\}} .
\]

\begin{theorem}\label{thm:orders}
Suppose
\begin{equation}\label{eq:orderror}
     \liminf_{\lambda\downarrow0}\lambda
       \sum_{f_v=1}|e_v|(\log q_v)q_v^{-1/2-\lambda}
                                  <\infty .
\end{equation}
In particular this holds for $O(\sqrt X/\log X)$
errors of absolute degree one up to norm $X$.
Then $B\subseteq W$, and at almost every finite prime
\begin{equation}\label{eq:ordeq}
                    \ord(A_v)=\ord(g_v).
\end{equation}
There exists a faithful irreducible two-dimensional
representation $r$ of $G$ with determinant $\omega$
and projective image $A_5$. Write $r'$ for its
companion as in Theorem~\ref{thm:minimalA}.
Over $B$ almost every local polynomial of $\pi_B$
is that of $r|_{G_B}$ or $r'|_{G_B}$, possibly with
the choice depending on the place. Only projective
order five admits a choice. In particular the good
local polynomials of $\Sym^3\pi_B,\Sym^4\pi_B$
are those of $\Sym^3(r|_{G_B}),\Sym^4(r|_{G_B})$,
respectively, outside a finite set.

Over $F$ itself the same alternatives for the
two roots hold at all but finitely many $v$
with $\gcd(\ord d_v,30)=1$. In particular if
$(s,30)=1$ the conclusion about the symmetric
powers holds over $F$.
\end{theorem}

\begin{proof}
The weighted sum without its prefactor converges
for every positive $\lambda$, by comparison with
a smaller parameter. Thus on $\mathcal I(P)$ the
number of degree-one errors is $O(e^{3P/4})$ by
taking $\lambda=1/4$. The remaining primes have
cardinality $O_F(e^{P/2})$ by absolute residue
degree. The stated counting condition implies
\eqref{eq:orderror} by partial summation.
Apply Theorem~\ref{thm:binarycandidate} to the
fixed minimal polynomial of an integral primitive
element of $W/F$. It has $m$ roots at split
primes outside a finite set and the required
average follows from Lemma~\ref{lem:fixedinterval}.
In particular $B\subseteq W$ and $D=\Gal(W/B)$
is binary icosahedral.

\paragraph{An Euler product for the split indicator.}
Put $\tau_i=\Sym^i\pi$ for $0\le i\le4$,
all cuspidal by Theorem~\ref{thm:moving}.
For finite order characters $\eta$ of $F$ use
the following combination of negative logarithmic
derivatives over finite places:
\begin{equation}\label{eq:ordlog}
 \begin{split}
   R_\eta={}&
    \sum_{a=0}^{s-1}\sum_{j=0}^4 n_j\,
       D_{L(\,\cdot\,,\tau_4\times
                         (\tau_j\otimes\omega^a\eta))}
             -D_{L_W(\,\cdot\,,\eta\circ N_{W/F})},\\
     &(n_0,n_1,n_2,n_3,n_4)=(1,2,2,2,1).
 \end{split}
\end{equation}
Fix a finite set of rational primes covering all
ramification of $W/F$ and $F/\Q$, the bad places of $\pi$,
all the exceptions to the good symmetric power
comparisons and \eqref{eq:fivemoduli}, and the
prime two. At all primes $v$ outside this set the
coefficient at $v^k$ in \eqref{eq:ordlog} is
\begin{equation}\label{eq:ordcoeff}
          m(\log q_v)\eta_v(\varpi_v)^k
      \left(\mathbf1_{\{A_v^k=1\}}
                     -\mathbf1_{\{g_v^k=1\}}\right)
\end{equation}
when $\eta$ is unramified. Indeed summing the
powers of $\omega$ enforces $d_v^k=1$ with
factor $s$. In that case \eqref{eq:sharp120}
applies to the trace of $A_v^k$, which equals
two precisely for the identity. The second term
uses the fixed cosets in the regular representation.

If $\eta$ is ramified at such a $v$ the coefficient
is zero. In fact the two unramified generic
representations in each untwisted pair have
unramified inducing lines with roots of modulus
one. After twisting, every tensor product of a
line on the left and one on the right is ramified.
Use the factorization
\cite[(2.4)--(2.5), p.~6]{Humphries} for the
two isobaric sums of characters. Every factor is
therefore one. The character upstairs in $W$
is ramified at each place over $v$ since inertia
is unchanged in an unramified extension.

\paragraph{Using the boundary argument with a ramified set.}
Let $\xi$ be quadratic, trivial at infinity and
locally trivial at the fixed exceptional set.
Consider $R_\eta-R_{\eta\xi}$. Within every pair
of derivatives the gamma factors agree and all
terms at the fixed exceptional primes cancel
exactly. The reflected finite coefficients also
cancel there. At all other prime powers both
coefficient sequences are $O(\log n)$ at each
integer $n$, by \eqref{eq:ordcoeff} and bounded
field degrees. At first powers of absolute degree
one the required bound \eqref{eq:boundary} follows
from \eqref{eq:orderror}. For rational prime powers
$p^b$, $b\ge2$, the total in \eqref{eq:boundary}
without the prefactor is bounded by
\[
       \ll\sum_p\sum_{b\ge2}(\log p)p^{-b(1/2+\lambda)}
         \ll\sum_p(\log p)p^{-1-2\lambda}\ll 1/\lambda
\]
by the logarithmic derivative of the Riemann
zeta function. Thus \eqref{eq:boundary} holds.

Here the proof of Lemma~\ref{lem:boundary} applies
also to the products in \eqref{eq:ordlog}.
We record why the possible size of the individual
ramified Rankin--Selberg roots causes no problem.
The absolute convergence to the right of one,
reflection, order after clearing poles and gamma
factors are those of \eqref{eq:movder}, from
\cite[Theorem 3.1, (3.2)--(3.6)]{Thorner}.
Every cusp has finite order central character,
so there are no shifted poles. After taking the
differences, the first square sum in
\eqref{eq:weightedL2} follows exactly as there
with exponent $\theta=0$. The second follows from
$|a'_n|\ll\log n$ alone. These are the only
coefficient estimates needed after
\eqref{eq:boundary}. The disk argument applies
since on $\Re s\ge2$ all gamma arguments have
positive real part by the bound $-1+\delta_0$
on the shifts. Hence the proof through
\eqref{eq:peak} and its rank contradiction gives
\[
                         R_\eta=R_{\eta\xi}.
\]

To separate primes over a rational $p$ outside
the fixed set, choose $\xi$ from $\Q(\sqrt a)$ by
restriction to $F$, where $a>0$ is an integer
congruent to $p$ modulo $p^2$, to one modulo
eight and to one modulo every odd exceptional
prime. Such $a$ exists by the Chinese remainder
theorem. It is a square at each exceptional
rational prime. At two, $a$ is an odd square
modulo eight, and $(x+2^{j-1})^2\equiv x^2+2^j\pmod{2^{j+1}}$
for odd $x$ and $j\ge3$, so a square root of $a$
modulo $2^j$ lifts modulo $2^{j+1}$. At odd primes lift
a root of one by the invertible derivative.
At each $v\mid p$ the valuation of $a$ is one,
so $\xi$ is ramified there.

For fixed $n$ write
$c_v$ for the contribution to $p^{-nz}$, with complex variable $z$, from
$v\mid p$ in $R_1$, zero if $f_v\nmid n$.
Taking $\eta=1$ first gives $\sum_{v\mid p}c_v=0$.
For any one of these places $v$, choose $\eta$
trivial at $v$ and equal to $\xi$ at every other
place over $p$, by adjoining a square root of an
element congruent to one at $v$ and to $a$ modulo
the squares of the other primes, as in the proof
of \eqref{eq:quadshift}. This gives
$c_v=\sum_{w\mid p,\ w\ne v}c_w$, hence $c_v=0$.
As $n$ was arbitrary, \eqref{eq:ordcoeff} gives
the equivalence $A_v^k=1\Longleftrightarrow g_v^k=1$
for all $k\ge1$, proving \eqref{eq:ordeq}.

\paragraph{Ruling out an outer action.}
We verify the conditions of
Corollary~\ref{cor:evencandidate} when $s$ is
even. First, primes of projective Satake order
five occur with each value of the determinant.
To see this let $x_v=|b_v|^2$. On the primes
with $d_v=d$ for any fixed $d$ in the determinant
image, use the normalized Dirichlet mean weighted
by $s\mathbf1_{\{d_v=d\}}$. The first three
moments of $x_v$ are $1,2,5$ in that mean.
Indeed expand the weight in the powers of
$\omega$, and use the diagonal Rankin products
for $\tau_1,\tau_2,\tau_3$ as in \eqref{eq:fourmom}.

The only pole comes from the trivial twist, since
finite self-twists are excluded by the cyclic
argument in Theorem~\ref{thm:indmove}. That
argument uses only persistence of cuspidality
for the diagonal product with the dual and works
also over $F$. Higher powers are absolutely
summable at one by the finite support condition.
Thus $x_v(x_v-1)(x_v-4)$ has mean $-1$ and
cannot vanish throughout this set outside finitely
many places. The three roots correspond exactly
to projective orders $2,3,1$.

Assume the action on $D$ is outer for some
element of $G$. The homomorphism to the outer
automorphism group then has kernel of index
two, as shown in the proof of
Theorem~\ref{thm:binarycandidate}. In $G/D$
take an element of order $2^e$, where $2^e$ is
the exact two-part of $s$. This determinant
class acts by odd permutations on the five
letters for $A_5=D/Z(D)$. None of its elements
has order divisible by five. Indeed the image
in the symmetric group is odd, so cannot be
a five-cycle, and the kernel of this action in
the inverse image of the cyclic $2$-group has
order a power of two since its intersection
with $D$ is $Z(D)$. This contradicts
\eqref{eq:ordeq} at the primes just found.

\paragraph{The central lift.}
Let $z$ be a lift centralizing $D$ of a generator
of $G/D$. Suppose $z^s=1$. Then $z^{s/2}$ has
order two and determinant $-1$. Choose in $D$ an
element $x$ of order three, obtained if necessary
by squaring a lift of projective order three.
The element $z^{s/2}x$ has order six and determinant
$-1$. By Chebotarev \cite[Theorem 8.31]{ANT}
and \eqref{eq:ordeq} there would be a Satake
matrix of this order and determinant. But if
its eigenvalues are sixth roots with product
$-1$, their ratio is a sixth root with odd
exponent in terms of a primitive sixth root.
It must have order two or six. Order six is
excluded by \eqref{eq:fivemoduli}, and order
two together with product $-1$ gives eigenvalues
$1,-1$, a contradiction. This proves $z^s\ne1$.
Corollary~\ref{cor:evencandidate} supplies $r$.
For odd $s$ its existence follows directly from
Theorem~\ref{thm:binarycandidate}.

\paragraph{Recovering the two middle symmetric powers.}
For $u\mid v$ in $B$ put $h=f(u/v)=\ord(d_v)$.
At good places the Satake roots over $B$ are
the $h$th powers of those over $F$ and the
element of $D$ above $u$ is conjugate to $g_v^h$.
Thus the Satake matrix and the matrix of $r$
there have determinant one and the same order,
by faithfulness and \eqref{eq:ordeq}. For
determinant one the possible orders are
\[
                  1,\ 2,\ 3,\ 4,\ 5,\ 6,\ 10 ,
\]
since the ratio of the two roots is the square
of either one and has order $1,2,3$ or $5$.
Apart from orders five and ten, a primitive
root of the specified order is unique up to
inversion. At orders five and ten there are two
inverse pairs, exchanged by taking seventh powers.
This is exactly the companion operation at
determinant one. It gives the claimed two choices
of local polynomial.

For a pair $z,z^{-1}$ of primitive fifth or tenth
roots the symmetric cube has eigenvalues
$z^{\pm1},z^{\pm3}$ and the fourth power has
eigenvalues $1,z^{\pm2},z^{\pm4}$. Both multisets
are invariant under taking seventh powers. Hence
both symmetric power comparisons follow at once,
with all coefficients.

Finally if $(h,30)=1$ divide both original matrices
over $F$ by the scalar $d_v^{(h+1)/2}$, of order
$h$ and square $d_v$. The determinant-one matrices
so obtained have orders in the same list, all
coprime to $h$. Thus restoring the scalar multiplies
each order by $h$, showing that the original order
equality implies equality for the normalized
matrices. Restoring the scalar also commutes with
the companion operation $a,b\mapsto
a^7/(ab)^3,b^7/(ab)^3$. This proves the remaining
claims.
\end{proof}

At determinant one the orders five and ten
distinguish a pair of possible traces, but
the choice may vary with $v$: the theorem does
not give a single choice valid away from a
finite set.

\begin{corollary}\label{cor:orderslocal}
Under Theorem~\ref{thm:orders}, write $\omega_*$ for
the projection of $\omega$ onto the product of its
$2$-, $3$- and $5$-primary subgroups and let $B_*$
be the field it cuts out. Over $B_*$ at every place
the parameter of $\pi_{B_*}$ is that of $r$ or
$r'$ restricted to that place. The conductor
exponents there are independent of the choice.

Over $F$ the signs at every real place agree
with those of $r$. At every finite place $v$ the
parameter of $\pi_v$ has finite image, zero
monodromy and the same kernel as $r_v$. Thus
the ramification supports agree and, with
$\omega_j$ the $j$-primary part for $j=3,5$,
\begin{equation}\label{eq:ordconductor}
           |c(\pi_v)-a_v(r)|\le a_v(\omega_3\omega_5).
\end{equation}
The exponents on the left are equal whenever
the decomposition group in $W/F$ is nonabelian.
\end{corollary}
\begin{proof}
Over $B_*$ the order of the determinant is
prime to thirty. At good places $u\mid v$ there,
the Satake and Frobenius matrices are both
obtained by taking the $f(u/v)$th powers, so
they still have the same order. The final
argument of Theorem~\ref{thm:orders} gives the
two choices over this field and hence agreement
of the normalized cubes. The base change is
cuspidal by Theorem~\ref{thm:moving}.
The restricted finite representation still has
projective image $A_5$ by perfection, and taking
its companion commutes with restriction by the
trace formula. Apply Theorem~\ref{thm:cubelocal}
over $B_*$. Its conductor bound has right side
zero.

If $\omega_v(-1)=1$ at a real place, complex
conjugation acts trivially on $B_*$, so the
place splits completely there. The local
comparison descends unchanged at a split
place by the placewise definition of base
change \cite[Ch.~2, p.~13 and Ch.~8, p.~87]{BC}. If
$\omega_v(-1)=-1$, both pairs of signs
are already opposite by \eqref{eq:infty}.

At a finite place descend as in the proof of
Theorem~\ref{thm:cubelocal} through the cyclic
steps to obtain the finite parameter $\rho$
of $\pi_v$. Both kernels lie in $\ker\omega_v$
by the determinant, hence inside the Weil
group of the completion of $B_*$, where they
are equal by the result just proved. In
particular we can use the same decomposition
group $\Gamma$ as for $r_v$.

The argument with $\Gamma_i$ in that theorem
again shows that differing fixed dimensions
require a central cyclic group on which the
determinant is faithful, and force $\Gamma$
to be abelian. Suppose $\omega_3\omega_5$
were trivial on $\Gamma_i$. Its odd part would
have order prime to thirty, hence lie in the
group over $B_*$. It acts by scalars under $r_v$
because the projective orders are $1,2,3,5$,
and therefore by the same scalars under $\rho$
by the comparison over $B_*$. The fixed line in
one of the parameters and faithfulness force
this odd part to be trivial.

It remains to consider $|\Gamma_i|=2^e$ with
$e\ge1$. The eigenvalues of a generator on $r_v$
are $\zeta^a,\zeta^b$ for a primitive $2^e$th
root $\zeta$. Faithfulness of the determinant
gives $a+b$ odd, hence $a-b$ odd, so the
projective order is $2^e$. This forces $e=1$,
when the eigenvalues are $1,-1$ on both
parameters. This contradiction bounds the absolute
difference of codimensions by the codimension
for $\omega_3\omega_5$, proving \eqref{eq:ordconductor}.
\end{proof}

\subsection{Determining the choice only at order five}
\label{ssec:thinchoice}
\sectionopening{In this subsection, we restrict the trace comparisons to primes with $\ord(R_v)=5$. Theorem~\ref{thm:thinchoice} specifies the classes of generators used in \eqref{eq:thinorient}.}

We give a criterion for the choice left open in
Theorem~\ref{thm:orders}. It requires no prior
automorphic realization of either candidate.
In particular the order-ten primes can be left
out of the comparison entirely. There is a further reduction
using an auxiliary field, even if its degree is
divisible by five.

Work over a number field $k$ with a binary
icosahedral Galois extension $L/k$, a faithful
two-dimensional representation $R$ of its group
with determinant one, and a unitary cuspidal
representation $\sigma$ of $\GL_2$ of type
\eqref{eq:infty} with trivial central character.
Suppose that outside finitely many places the
Satake pair of $\sigma$ is that of $R$ or its
companion $R'$ at Frobenius, and that $\sigma$
has no solvable match. Thus the adjoint of $\sigma$
is cuspidal, also after towers of cyclic extensions,
by the argument of Theorem~\ref{thm:moving}.
This setting applies over $B$ with
$(L,\sigma,R)=(W,\pi_B,r|_{G_B})$ or with the
other choice of $R$. It also applies over $F$
itself if $(s,30)=1$, taking the representations
there twisted by $\omega^{-(s+1)/2}$ and taking
the field cut out by the twisted finite representation.
Indeed its image is the binary group by the
determinant-one condition and projective image,
and the good pairs agree up to choice by
Theorem~\ref{thm:orders}.

Let $A/k$ be finite Galois with group $U$. Assume
each irreducible character of $U$ is induced from
a line on a subgroup $I$ with $A^I/k$ obtainable
by a tower of cyclic extensions. This includes
abelian groups and, by the elementary argument in
Theorem~\ref{thm:meta}, metabelian groups.
Write $g_v$ for Frobenius in $U$ up to conjugacy.
Use $R_v$ for the matrix of $R$ at Frobenius.
Set
\[
                   u_\pm=(-1\pm\sqrt5)/2 .
\]
Call a prime a discrepancy if the traces of $\sigma$
and $R$ there differ. For a set $\mathcal T$ of
primes use the condition
\begin{equation}\label{eq:thincondition}
 \liminf_{\lambda\downarrow0}\lambda
    \sum_{\substack{v\in\mathcal T,\ f_v=1\\
                                 v\ {\rm a\ discrepancy}}}
       (\log q_v) q_v^{-1/2-\lambda}<\infty .
\end{equation}

\begin{theorem}\label{thm:thinchoice}
For one representative $C$ of each conjugacy class
of cyclic subgroups of $U$ of five-power order, choose
a generator $h_C$, including $1$ for the trivial group.
Take for $\mathcal T$ the union, over this list, of
the primes with $\ord(R_v)=5$ satisfying either
\begin{equation}\label{eq:thinorient}
 \begin{split}
       [g_v]=[h_C],&\qquad\tr R_v=u_+,\\
       [g_v]=[h_C^{-1}],&\qquad\tr R_v=u_- .
 \end{split}
\end{equation}
One can interchange the two signs independently
for each $C$. Then $\sigma$ matches $R$ if and only
if \eqref{eq:thincondition} holds.

For $U$ cyclic of order $5^b$ the density of the
set of primes under consideration is $(b+1)/(5\cdot5^b)$. If $5\nmid|U|$
the criterion uses only the primes with $\ord(R_v)=5$
splitting completely in $A$.
\end{theorem}

\begin{proof}
Necessity follows from the definition of a match.
For the density assertion, $L$ and $A$ in the cyclic
case are disjoint since the binary group is perfect.
In fact its derived group projects onto $A_5$ and
contains $-I$ by squaring a lift of an involution.
The order-five elements of either trace in the
binary group number twelve each. Apply Chebotarev
to the product, with $b+1$ distinct subgroups.
The last assertion is immediate.

\paragraph{A signed comparison.}
Write $D(T)$ for the negative logarithmic derivative
of the standard finite product, with character sums
on the finite side interpreted additively. Consider
\begin{equation}\label{eq:thinJ}
 J=D(R)-D(\sigma)+D(\operatorname{Ad}\sigma)
                                      -D(\operatorname{Ad}R).
\end{equation}
Here is a realization of the finite difference
using three induced lines, which will also specify
the functions used below. Write $B_{10}$ for the
degree-ten induction in Lemma~\ref{lem:a5} and
$B_{15}$ for the degree-fifteen character used in
\eqref{eq:onezeta}, obtained by inducing a nontrivial
character of a Klein four subgroup in $A_5$ and
inflating to the binary group.
Let $B_{24}$ be induced from one of the eigenlines
of $R$ on the subgroup of order five in the binary
group. Then
\begin{equation}\label{eq:thinfinite}
          R-\operatorname{Ad}R=B_{24}-B_{15}-B_{10}.
\end{equation}

For a scalar $cI$ with $c=\pm1$ the three terms
on the right before subtraction are
$24\mathbf1_{\{c=1\}},15,10c$. At projective order
two they are $0,-1,0$. At projective order three
write the matrix as $c$ times a matrix of order
three. The three values are $0,0,c$. For projective
order five write it as $c$ times a matrix of order
five with trace $u$. The three values are
$2u\mathbf1_{\{c=1\}},0,0$, since there are four
fixed cosets when $c=1$, with the two eigenlines
read twice each by the order-twenty normalizer.
These values, from the coset calculations in
Lemma~\ref{lem:a5} and \eqref{eq:onezeta}, give
\eqref{eq:thinfinite} using $u^2=1-u$.

For an irreducible character $\varrho$ of $U$
and a finite order Hecke character $\eta$ of $k$,
define $J_{\varrho,\eta}$ to be the comparison
twisted by $\varrho$ and $\eta$. Explicitly, express
$\varrho=\Ind_I^U\xi$ as in the hypothesis, taking
$I=U$ for a line, and work
over $A^I$. Use $\sigma_{A^I}$ and its adjoint,
the restrictions of $B_{24}, B_{15}, B_{10}$, and
twist by $\xi$ times the norm pullback of $\eta$.
Each restricted monomial representation is still a sum
of induced lines, by taking orbits of the subgroup
on the permuted lines, and the twist just multiplies
each line by the restricted character. This defines
the finite terms by Hecke functions, with equality
of the good coefficients by \eqref{eq:indcoset}.
The automorphic terms have the indicated good roots
by cyclic base change and the adjoint lift. The
same coset calculation gives the twist multiplier
$\varrho(g_v^j)\eta_v(\varpi_v)^j$ at power $j$
over $k$ where unramified.

These comparisons are meromorphic with at most
simple poles and integral residues, by the standard
functions used in Lemma~\ref{lem:boundary} and its
extension to the adjoint in the proof of
Theorem~\ref{thm:orders}. In particular each
individual standard product here has the analytic
properties in \cite[\S3.1, (3.2)--(3.6)]{Thorner}.
The cusps are unitary with finite order central
characters by Theorem~\ref{thm:moving}. Their good
roots are bounded by one. Fix a finite exceptional
set of rational primes covering two, all ramification
of the fields, and the bad places and exceptions
to good comparisons for these finitely many terms
at $\eta=1$. At any remaining $v$ where $\eta$
ramifies the local terms disappear. Indeed inertia
is unchanged in unramified extensions and the
unramified lines acquire a ramified twist.

\paragraph{Real residues at inverse classes.}
For $h\in U$ put
\[
       J_{h,\eta}^*=\frac{1}{|Z_U(h)|}
                \sum_{\varrho}\overline{\varrho(h)}J_{\varrho,\eta},
                  \qquad J_h^*=J_{h,1}^* ,
\]
where $Z_U(h)$ is the centralizer. By character
orthogonality this picks out the class of $h$.
At the remaining primes the coefficients vanish
except at discrepancies, all of projective order
five, and at powers $j$ prime to five. Write
$R_v=c_v V_v$ with $c_v=\pm1$ and $V_v$ of order
five. For such a power put $u=\tr V_v^j$ and
$u'=-1-u$. Then the two traces are $c_v^j u$
and $c_v^j u'$, and the two adjoint traces are
$-u,-u'$. Thus the coefficient of
$(\log q_v)q_v^{-jz}$ in $J_h^*(z)$ is
\begin{equation}\label{eq:thincoeff}
       \mathbf1_{\{[g_v^j]=[h]\}}
                       (1+c_v^j)(1+2u).
\end{equation}
In particular the good coefficients are real.
At any real $\beta>1/2$ the residues of $J_h^*$
and $J_{h^{-1}}^*$ are equal. Indeed the omitted
local terms are regular there by the strict local
bound $<1/2$ for the exponents in fixed standard
functions. Thus the residues are real by reflection
across the real axis of the good series. They are
also complex conjugates by the character formula,
since the individual residues are integers.

\paragraph{Opposite signs.}
Fix a chosen $h=h_C$ with the signs ordered as
in \eqref{eq:thinorient}. If $h$ and its inverse
are conjugate, both signs at first powers of
absolute degree one are already controlled by
\eqref{eq:thincondition}. Otherwise those first
powers for $J_h^*$ are nonpositive except at
the discrepancies under consideration, and those for
$J_{h^{-1}}^*$ are nonnegative except at the
discrepancies under consideration. Write $P_-$ and $P_+$
for the series of absolute values of the remaining
terms of these two kinds respectively. In the
half-plane $\Re z>1/2$ the discarded terms define
holomorphic functions. For the terms under consideration this
follows from \eqref{eq:thincondition} by comparison
with a smaller positive parameter, and for terms
with $jf_v\ge2$ from boundedness of
\eqref{eq:thincoeff}.

If the larger abscissa of $P_-,P_+$ were greater
than $1/2$, at least one of the two series would
have a singularity there by the nonnegative series
argument of Proposition~\ref{prop:realzeros}. By
meromorphy this would be a simple pole with positive
residue. The residue of $J_h^*$ is then nonpositive
and that of $J_{h^{-1}}^*$ nonnegative, with at
least one strict inequality, contradicting equality.
Thus both series converge to the right of $1/2$.

Along a sequence attaining a finite bound in
\eqref{eq:thincondition}, the two series at
$1/2+\lambda$ are $O(1/\lambda)$. Indeed this
holds for the $J^*$ there by meromorphy, and for
the discarded terms by the assumed bound and
$\sum_l(\log l)l^{-1-2\lambda}=O(1/\lambda)$
over rational primes $l$. Hence the absolute sum
of all good contributions to either projection has
this same bound along that sequence. Interchanging
the two signs gives the same conclusion.

\paragraph{Recovery at every prime power.}
Take a quadratic $\xi$ trivial at infinity and at
the fixed exceptional set. For any finite order
$\eta$ apply Lemma~\ref{lem:boundary} to
$J_{h,\eta}^*-J_{h,\eta\xi}^*$. The archimedean
factors agree in each pair. At good places the
absolute sums are bounded by twice the bound just
obtained, since the character multipliers have
absolute value at most one. At the omissions
the local differences cancel. The
proof of the lemma for the standard functions
here uses the same local exponent bound $<1/2$,
and \eqref{eq:weightedL2} for the reflected
coefficients follows at once from bounded good
roots and cancellation at the omissions.
Thus the difference vanishes.

As in the prime separation in Theorem~\ref{thm:orders},
first take $\xi$ ramified at all places over the
chosen good rational prime and $\eta=1$. Then take
$\eta$ locally trivial at the desired place $v$ and
equal to $\xi$ at all the other places above that
prime. The two resulting equations show that the
individual coefficient \eqref{eq:thincoeff} vanishes.
This holds at every good $v$ and power $j$ for each
chosen $h$ and its inverse.

Suppose a good $v$ is a discrepancy. Write
$\ord(g_v)=5^a n$ with $5\nmid n$. A generator
of $\langle g_v^n\rangle$ is conjugate to a chosen
$h$. Choose an even multiple $j$ of $n$ prime to
five so that $g_v^j$ is such a generator. This is
possible by choosing the multiplier in a specified
unit class modulo $5^a$ when $a>0$, and using $2n$
when $a=0$. Then $c_v^j=1$ and $1+2u=\pm\sqrt5$.
This contradicts the vanishing of
\eqref{eq:thincoeff} and proves sufficiency.
\end{proof}

The same argument gives an obstruction when only
one sign is used away from the identity.

\begin{corollary}\label{cor:thinsign}
Let $A/k$ be abelian. Retain both signs at the
identity, and for every other chosen $h_C$ use
only $[g_v]=[h_C]$, $\tr R_v=u_-$ at order five.
Assume \eqref{eq:thincondition} for this reduced
set. Unless $\sigma$ matches $R$, for some
$\beta\in(1/2,1)$ and a nonreal character $\chi$
of $U$ one of the two functions
\[
          L(z,B_{24}\otimes\chi),\qquad
          L(z,\operatorname{Ad}\sigma\otimes\chi)
\]
has a zero at $\beta$, as does the same function
with $\bar\chi$ in place of $\chi$. With $u_+$
in place of $u_-$ throughout the reduced comparison, the
corresponding list consists of
\[
 L(z,B_{10}\otimes\chi),\qquad
 L(z,B_{15}\otimes\chi),\qquad L(z,\sigma\otimes\chi).
\]
The functions for the induced lines mean the
Hecke functions over their inducing fields.
\end{corollary}
\begin{proof}
At the identity the series over good terms is
holomorphic on $\Re z>1/2$ by the comparison, and the
other terms are regular there. Suppose there is
no pole in this half-plane on the real axis
for any of the chosen $J_h^*$. Each remaining
series of first powers outside the comparison of degree one at a
chosen $h$ now has one sign. The same abscissa
and boundary arguments give vanishing of
\eqref{eq:thincoeff} at these $h$ alone, enough
by the last paragraph of the proof. Thus failure
forces a pole with positive residue in the $u_-$
comparison or negative residue in the $u_+$ comparison, at a
real $\beta>1/2$.

For a character $\chi$ of $U$, $J_{\chi,1}$ is
regular at one. On the cuspidal side use
\cite[p.~1 and \S3.1]{Thorner} for nonvanishing.
On the finite side the order there comes from
the multiplicity of the trivial line in
$(R-\operatorname{Ad}R)\otimes\chi$, by
\eqref{eq:thinfinite}, Frobenius reciprocity and
the pole and nonvanishing statements for Hecke
functions used in Lemma~\ref{lem:means}. This
multiplicity is zero, since $L$ and $A$ are
disjoint by perfection, $R$ is irreducible and
its trace-zero endomorphisms have no invariant.
Thus $\beta<1$ by absolute convergence to the right.

Let $a_\chi$ be the integral residue of $J_{\chi,1}$
at $\beta$. The identity projection gives
$\sum_\chi a_\chi=0$. Consequently the nonzero
real residue at $h$ is
\[
      \frac1{|U|}\sum_\chi (\Re\chi(h)-1)a_\chi.
\]
If it is positive, some $a_\chi<0$ with $\chi(h)\ne1$.
As $h$ has five-power order this character is
nonreal. Using \eqref{eq:thinJ} and \eqref{eq:thinfinite}
and the negative sign of the logarithmic derivative
gives a zero from the first list. A negative residue
likewise gives $a_\chi>0$ with $\chi(h)\ne1$ and a
zero from the second list. Before twisting, every
product here has real good coefficients, by the
table above and trivial central character. Thus
orders at $\beta$ agree for conjugate twists, since
the omitted factors are regular and nonvanishing
there. In fact the total orders of the two lists,
summed over all $\chi$, coincide by the identity
projection and are both at least two.
\end{proof}

\subsection{Choosing the representation with an arbitrary determinant}
\label{ssec:detchoice}
\sectionopening{In this subsection, we allow an arbitrary determinant and separate the comparisons for the powers of $2$, $3$ and $5$ dividing its order in Theorem~\ref{thm:detchoice}.}

We now give conditions over the original field, even if
the determinant has order divisible by $2$, $3$ or $5$.
In that case equality of orders can leave a choice
between a scalar and a nonscalar as well as the
choice between the two traces at order five.

Assume Theorem~\ref{thm:orders}, including
\eqref{eq:orderror}. Fix a candidate $r$ as there
and return to the notation $A_v,g_v$ of that theorem.
Put $N_v=r(g_v)$. The matrices have the same
determinant $d_v$ and the same order outside a finite
set. For a set $\mathcal E$ of primes use the bound
\begin{equation}\label{eq:detthin}
  \liminf_{\lambda\downarrow0}
        \lambda\sum_{v\in\mathcal E,\ f_v=1}
                      (\log q_v)q_v^{-1/2-\lambda}<\infty.
\end{equation}

\begin{theorem}\label{thm:detchoice}
For each $p\in\{2,3,5\}$ and each $a\ge1$ with
$p^a\mid s$, choose one value $h$ of $\omega$ of
order $p^a$ and a root of unity $c$ of $p$-power
order with $c^2=h$. Use the following conditions at
good primes.
\begin{enumerate}
\item At $d_v=1$ with $\ord N_v=5$, check equality
of the two traces.
\item For each choice with $p=2$ or $3$, at $d_v=h$
check the equivalence
\[
                          A_v=cI\ \Longleftrightarrow\ N_v=cI .
\]
\item For each choice with $p=5$, check equality of
the traces on the two sets
\[
  \begin{array}{ll}
      d_v=h,       &\tr N_v/c\in\{2,u_+\},\\
      d_v=h^{-1},  &c\tr N_v=u_- .
  \end{array}
\]
One may interchange $u_+$ and $u_-$ independently
at each choice.
\end{enumerate}
Let $\mathcal E$ be the union of the failures of these
conditions. Then $\pi$ matches $r$ if and only if
\eqref{eq:detthin} holds.
\end{theorem}

\begin{proof}
A match has only finitely many failures. We prove
the converse.

\paragraph{Projecting to a given determinant.}
When $d_v^j=h=c^2$, the matrices $N_v^j/c$ and
$A_v^j/c$ have determinant one. They have eigenvalue
ratios of orders $1,2,3$ or $5$, so both traces lie in
\[
           \mathcal T=\{0,\pm1,\pm2,\pm u_+,\pm u_-\}.
\]
Use any real polynomial $P$ of degree at most eight,
in particular the interpolation polynomial of the
indicator of any one value on this set. We want
to recover at every good $v$ and every $j\ge1$ the
difference
\begin{equation}\label{eq:detproject}
   b_{h,c,P}(v,j)=\mathbf1_{\{d_v^j=h\}}
       \big(P(\tr N_v^j/c)-P(\tr A_v^j/c)\big).
\end{equation}
Include the case $(h,c)=(1,1)$ in this construction.

For $0\le l\le8$ set $i=\min(l,4)$ and $k=l-i$.
The polynomials $U_i U_k$ used in
\eqref{eq:sharp120} are monic of degrees $l$ and
form a basis. Write $P=\sum_l a_l U_i U_k$ in this
basis. Indeed $U_0=1$, $U_1(t)=t$ and
$U_{i+1}=tU_i-U_{i-1}$ give the symmetric power
traces at determinant one. For a finite order
character $\eta$ of $F$, form the comparison of
negative logarithmic derivatives with weights
\[
             \frac{a_l}{s}c^{-l}h^{-b}
                  \qquad (0\le l\le8,\ 0\le b<s).
\]
In each summand take the derivative for
$(\Sym^i r\otimes\Sym^k r)\otimes\omega^b\eta$
minus the derivative for
$\tau_i\times(\tau_k\otimes\omega^b\eta)$,
with $\tau_i=\Sym^i\pi$ as in \eqref{eq:ordlog}.
Denote the sum by $J_{h,c,P,\eta}$.

On the finite side it suffices to use rational
linear combinations of derivatives of Hecke functions.
Here is an explicit construction, useful for the
reality of the residues. For each cyclic subgroup
$Z$ of $G$ choose the integer
\[
          n_Z=1-\sum_{\substack{Y\supsetneq Z\\
                                Y\ {\rm cyclic}}} n_Y
\]
in descending order of size. Then each $g$ belongs
to cyclic subgroups with total weight one by applying
the formula to $\langle g\rangle$. For the character
$\theta$ of any representation of $G$ we obtain
\[
          \theta=\sum_Z\frac{n_Z}{[G:Z]}
                           \Ind_Z^G(\theta|_Z).
\]
Indeed the right hand side at $g$ is the average
over conjugators $x\in G$ of $\theta(x^{-1}gx)$
times this total weight at $x^{-1}gx$. Each
restriction is a sum of lines. Use their Hecke
functions over $W^Z$ with the norm pullback of
any additional twist, as in \eqref{eq:indcoset}.
Thus, before multiplying by the displayed weights
involving $c$ and $h$, the finite comparison
has rational residues.

At primes outside a fixed finite exceptional set
the coefficient at $v^j$ in $J_{h,c,P,\eta}$ is
\[
            (\log q_v)\eta_v(\varpi_v)^j b_{h,c,P}(v,j)
\]
if $\eta_v$ is unramified, and zero otherwise.
Indeed summation over $b$ gives the determinant
indicator, and rescaling the two symmetric powers
gives the factor $c^{-i-k}$. For the ramified
case the inducing lines are unramified before
twisting, exactly as in the proof of
Theorem~\ref{thm:orders}. As there, take the
exceptional set over whole rational primes and
include two.

\paragraph{Two applications of the boundary argument.}
For fixed $h,c,P$, if the support of
$b_{h,c,P}(v,1)$ satisfies \eqref{eq:detthin},
the difference \eqref{eq:detproject} vanishes for
every good prime and every power. Indeed apply
Lemma~\ref{lem:boundary} to
$J_{h,c,P,\eta}-J_{h,c,P,\eta\xi}$ with $\xi$
quadratic and trivial at infinity and at the
exceptional places. In each pair the gamma factors
agree and the omitted coefficients cancel also for
the reflected functions. The estimates for the
Rankin products were justified after
\eqref{eq:ordcoeff} for symmetric powers through
degree four, and the remaining terms are Hecke
functions.

The good coefficients apart from
logarithms are bounded uniformly, so terms with
$j f_v\ge2$ contribute $O(1/\lambda)$ to the
absolute sum at $1/2+\lambda$, as there. The
first powers of absolute degree one are controlled
along a sequence by \eqref{eq:detthin}. Hence the
difference vanishes. At a good rational prime take
$\xi$ ramified at every place above it. Taking first
$\eta=1$ and then $\eta$ trivial at a chosen
place and equal to $\xi$ at the others gives the
individual vanishing exactly as in the prime
separation argument of Theorem~\ref{thm:orders}.

There is a second version. Suppose at first powers
of absolute degree one, outside a set satisfying
\eqref{eq:detthin},
\begin{equation}\label{eq:detsigns}
        b_{h,c,P}(v,1)\ge0,\qquad
        b_{h^{-1},c^{-1},P}(v,1)\le0 .
\end{equation}
Then both differences vanish at all good powers.
In fact at $\eta=1$ omit the finite exceptional
Euler factors from both comparisons. At real
points their residues are equal. Each incomplete
series has real coefficients and hence real
residues there. Also the residues are conjugate,
since the weights are conjugate, and before
applying those weights all residues are rational.
For the latter assertion the individual incomplete
logarithmic derivatives still have integral residues,
including any contribution from an omitted factor.
Thus no bound for a ramified Rankin root at a real
point of the comparison is needed here.

Remove first powers on the exceptional set of
\eqref{eq:detsigns} and all terms with $j f_v\ge2$.
This subtracts functions holomorphic on $\Re z>1/2$
by comparison with smaller positive parameters in
\eqref{eq:detthin} and by absolute convergence,
respectively. If the larger of the two remaining
abscissae were greater than $1/2$, the two residues
there would have opposite weak signs, at least one
strict, by the nonnegative series argument of
Theorem~\ref{thm:thinchoice}. This contradicts
equality. Both remaining series therefore converge
to the right of $1/2$. At $1/2+\lambda$ they are
$O(1/\lambda)$ along the sequence in
\eqref{eq:detthin}, since the removed terms satisfy
this bound and the incomplete logarithmic derivatives
have at most simple poles. The signs make these
bounds absolute for the remaining terms. We can
therefore apply the boundary argument just given
to each projection, since multiplying by the good
twist coefficients does not increase the absolute
sums.

\paragraph{Applying the conditions.}
At $(1,1)$ equality of orders implies that either
matrix has order five precisely when the other does.
The first condition and the first boundary argument
applied to the indicators of $u_+,u_-$ give equality
of these indicators at all powers of determinant one.
For $p=2,3$ use the indicator of $2$ at $(h,c)$.
A unitary matrix of determinant one has trace two
precisely at the identity. Thus the second condition
gives equality of this indicator at every power
with determinant $h$.

For $p=5$ and $d_v^j=h$, a normalized trace belongs
to $\{2,u_+,u_-\}$ precisely when the original matrix
at power $j$ has five-power order. Indeed $c$ has
five-power order and a determinant-one matrix of
five-power order here has order one or five, by
the restriction on the ratio. The same holds at
the inverse choice. Hence the two normalized traces
always belong to that triple together or both lie
outside it.

Take $P$ to be the indicator of $u_-$. Away
from the failures of the third condition, a nonzero
first-power difference at $h$ requires normalized
candidate trace $u_-$ and is positive. At the
inverse, a nonzero difference outside the comparison is negative.
The second boundary argument thus gives equality
of this indicator at all the projected powers.
Now take $P$ to be the indicator of $2$ at $h$.
Any first-power discrepancy still possible must
have normalized candidate trace $2$ or $u_+$ and
is therefore subject to the third condition. The first boundary argument
gives equality of the scalar indicator there as
well. Together these determine the normalized
traces in the triple for all powers projecting
to $h$. The proof with the two signs interchanged
is identical.

\paragraph{Reassembling the eigenvalues.}
Fix a remaining prime and let $n$ be the common
order of $A_v,N_v$. Decompose each eigenvalue into
its primary components, writing the $p$-part for
the component of $p$-power order. The order of
the pair of $p$-parts is the $p$-part of $n$.
Raising to a multiple of the prime-to-$p$ part
of $n$ coprime to $p$ keeps these pairs up to an
invertible powering and kills the other components.
When the $p$-part of the determinant has order
$p^a>1$ we can choose the exponent so that the
resulting determinant is the chosen $h$ of
order $p^a$, by the Chinese remainder theorem.

For $p=3$ or $5$ and this choice of exponent, divide
by $c$. At three the normalized pair is the identity
or the unique inverse pair of primitive cube roots.
At five the possibilities are exactly the triple
just treated. Thus the resulting pairs agree, by
the conditions and the common determinant. When the
determinant part is trivial, the order distinguishes
the identity, and at five the two primitive pairs
are distinguished by the recovered order-five
indicators at $(1,1)$. Undoing the invertible
power gives the desired primary pairs.

At two, suppose first that the determinant part
has order $2^a>1$. If either primary pair is scalar,
its scalar has order $2^{a+1}$. Choose the odd
exponent killing the odd part so as to send that
scalar to $c$ itself, which also sends its square
to $h$. The recovered scalar indicator forces the
same value for the other pair. If neither is scalar,
both have ratio $-1$, and the determinant determines
the unordered pair. When the determinant part is
trivial the orders $1,2,4$ distinguish the three
possibilities $\{1,1\},\{-1,-1\},\{i,-i\}$.
At larger primes the primary parts are scalar
and squaring is invertible on them.

Finally at most one primary pair is nonscalar,
since the full ratio has order $1,2,3$ or $5$.
Thus there is no ambiguity in recombining the
unordered pairs. The original local polynomials
agree at every remaining prime, as claimed.
\end{proof}

\begin{corollary}\label{cor:sparsedet}
In Theorem~\ref{thm:detchoice} one may restrict the
conditions for each $(p,a)$ to primes splitting completely
in a fixed finite abelian extension $T_{p,a}/F$ of
degree prime to $p$. Count the first condition as $(5,0)$.
Use the same field for the two inverse choices at a
given $(p,a)$. No disjointness conditions are required.
The hypothesis \eqref{eq:orderror} is unchanged.

Moreover, at two one may replace the equivalence by
the implications
\[
 \begin{array}{lll}
    d_v=h,       & N_v=cI             &\Longrightarrow\ A_v=cI,\\
    d_v=h^{-1},  & N_v=-c^{-1}I       &\Longrightarrow\ A_v=-c^{-1}I .
 \end{array}
\]
When $a=1$ these are the same condition.
\end{corollary}

\begin{proof}
For a given field $T=T_{p,a}$, average each
$J_{h,c,P,\eta\xi}$ over the characters $\xi$ of
$\Gal(T/F)$ by reciprocity. Exclude the finitely many
additional primes of ramification, again by whole
rational primes. The good coefficients then acquire
the factor
\[
                  \mathbf1_{\{\Frob_v^j|_T=1\}} .
\]
Both boundary arguments apply verbatim to these
products of coefficients. In particular the extra
weights in the average are rational and independent
of the choice between $(h,c)$ and $(h^{-1},c^{-1})$.
Thus the two real residues remain equal. During
reassembly for $p$ take the exponent also divisible
by $[T:F]$. This adds only a prime-to-$p$ condition
and imposes the displayed factor at the power in
question. At $p=5$ choose $T$ according to the
order of the determinant part, including the
trivial part.

For the implication version, proceed by induction
on $a$ at two. We prove equality of the scalar
indicator at $(h,c)$ at all powers satisfying the
added splitting condition. At a power of determinant
$h$ or $h^{-1}$, if either matrix is scalar it has
order $2^{a+1}$, and the other has that same order.
If the other were nonscalar its eigenvalue ratio
would therefore be $-1$. The squares would be the
two opposite scalars $hI,-hI$ or their inverses.
For $a=1$ one of these is the identity, impossible.
For $a>1$ the opposite scalars both have order $2^a$.
Take a further odd power sending the first scalar
to the chosen square root at $(2,a-1)$, and
divisible by $[T_{2,a-1}:F]$. The second scalar goes
to its negative, contradicting the recovered
indicator at $(2,a-1)$.

Thus at either determinant the two matrices are
simultaneously scalar or simultaneously nonscalar.
For the indicator of $2$, the first implication
gives a nonpositive difference at $(h,c)$ outside
the failure set. At $(h^{-1},c^{-1})$ a negative
difference requires $A_v=c^{-1}I$ and
$N_v=-c^{-1}I$, contrary to the second implication.
These are the signs of \eqref{eq:detsigns} with
both signs reversed. The second boundary argument
recovers the indicator, completing the induction.
The proof by reassembly now applies.
\end{proof}

The added splitting conditions can have arbitrarily
small positive density. For example take an odd
prime $\ell\ne p$ and the $\ell$-power degree
subextension of $\Q(\zeta_{\ell^b})/\Q$ of degree
$\ell^{b-1}$. It exists by
\cite[Proposition 6.2]{ANT} and the primary
decomposition of a finite abelian group. Its
compositum with $F$ has degree over $F$ at least
$\ell^{b-1}/[F:\Q]$, and the assertion follows
from \cite[Theorem 8.31]{ANT}.

\subsection{Two fields that determine the choice}
\label{ssec:twotests}
\sectionopening{In this subsection, we pair two field comparisons with the split-prime mean \eqref{eq:twomean}. Theorem~\ref{thm:twocompare} gives the equivalence under \eqref{eq:fiveaction} and solvability of $\ker p$.}

There is a criterion in degrees five and six that only
uses traces at primes of absolute degree one. It also
recovers the central extension. In this criterion $\pi$
is any unitary cusp representation of $\GL_2(\A_F)$
with central character $\omega$ of finite order $s$.
No restriction on the infinite places or on the support
of $|b_v|$ is required.

Let $W/F$ be finite Galois with group $G$ and suppose
\begin{equation}\label{eq:fiveaction}
     |G|\le120s,\qquad p:G\longrightarrow S_5,\qquad
                    p(G)\supseteq A_5 .
\end{equation}
On the five letters fix one point and fix one
subgroup generated by a five-cycle. Let $J_3,J_5$
be the inverse images of their respective stabilizers
in $S_5$, using conjugation on the subgroups.
Let $E_i=W^{J_i}$. These fields have degrees five
and six. Indeed, identifying the five letters with
$\Z/5$, comparison of the images of $x$ and $x+1$ gives
\[
  N_{S_5}(\langle x\mapsto x+1\rangle)
    =\{x\mapsto ax+b:\ a\in(\Z/5)^\times,\ b\in\Z/5\},
\]
of order twenty, with even part $\{a=\pm1\}$ of
order ten. Thus all six subgroups are conjugate
already under $A_5$. We assume also that $\ker p$ is solvable.
Then both $J_i$ are solvable. For the point
stabilizer use the normal Klein four subgroup
of $S_4$ with quotient $S_3$.

For $i=3,5$ consider a unitary cusp representation
$\Pi_i$ of $\GL_2(\A_{E_i})$ with finite order
central character. At a good $u\mid v$ of absolute
degree one put $b_{i,u}=b_u(\Pi_i)$. Say that the
two comparisons hold if there exist such $\Pi_i$
with
\begin{equation}\label{eq:twocompare}
 \liminf_{\lambda\downarrow0}\lambda
     \sum_{i=3,5}\ \sum_{\substack{u\mid v\\ f_u=1}}
     |b_{i,u}-b_v|(\log q_u)q_u^{-1/2-\lambda}<\infty.
\end{equation}
Here and below a sum over $u\mid v$ with no fixed
$v$ runs through the primes $u$ with $v$ the prime
below. Simultaneous weak base change at almost all
places to these fields suffices. By \cite[Theorem~1.1(2)]{CompBI}, the strong restrictions of $\pi$ to $E_3$ and $E_5$ exist
for every $\pi$; when both are cuspidal they may be taken as the $\Pi_i$, and every term of
\eqref{eq:twocompare} vanishes. The argument below does not use this.

We first give the character calculation. For this
calculation alone, drop the order bound and the
solvability assumption, and take $p(G)=A_5$.
Thus $E_3,E_5$ depend only on $P=W^{\ker p}$.
Let $\psi$ on $J_3$ be inflated from either
nontrivial character of the order-three quotient
of $A_4$ by its Klein four subgroup. Then
\begin{equation}\label{eq:fiveandsix}
      1_G=\Ind_{J_5}^G1-\Ind_{J_3}^G\psi .
\end{equation}
Indeed in projective orders $1,2,3,5$ the two
characters have values $(6,2,0,1)$ and
$(5,1,-1,0)$ respectively. For the first,
a five-cycle fixes just its own subgroup,
a three-cycle fixes none and each involution
fixes $6\cdot5/15=2$ subgroups by double
counting. For the second see the computation
of $B_5$ in Theorem~\ref{thm:smallreal}.

\begin{proposition}\label{prop:virtualglue}
Let $P/F$ be any $A_5$-extension with the two
fields just specified. If $b_{i,u}$ in
\eqref{eq:twocompare} can be taken to be the
good Frobenius traces of \emph{virtual} finite-image
representations $T_i$ over $E_i$, then $\pi$
has a match. The same holds under either
counting bound of Theorem~\ref{thm:twocompare}
below. The two representations can be given
independently over unrelated finite extensions.
\end{proposition}
\begin{proof}
Take $W/F$ finite Galois containing $P$ and the
fields of all constituents of the two virtual
representations, by taking normal closures.
Use $p$ for restriction to $P$. On $G$ form
the virtual character
\begin{equation}\label{eq:virtualglue}
        t=\Ind_{J_5}^G\tr T_5
                 -\Ind_{J_3}^G(\psi\tr T_3).
\end{equation}
At a good prime $v$ of absolute degree one the
fixed cosets for $g_v=\Frob_v$ on $G/J_i$
correspond to the degree-one primes $u\mid v$
of $E_i$. On a coset $xJ_i$ the recorded
Frobenius is $x^{-1}g_v x$ up to $J_i$-conjugacy.
Indeed the primes correspond to orbits under
the decomposition group generated by $g_v$,
with orbit size the relative residue degree.
Subtract $b_v$ times \eqref{eq:fiveandsix}
from \eqref{eq:virtualglue} at $g_v$ to get
\[
     |t(g_v)-b_v|\le
           \sum_{i=3,5}\sum_{\substack{u\mid v\\ f_u=1}}
                                    |b_{i,u}-b_v|.
\]
Consequently \eqref{eq:weighted} holds, or in a
counting version at least one discrepancy of the
same norm upstairs is necessary for each discrepancy
downstairs. Theorem~\ref{thm:cyclic} gives equality
almost everywhere, $t(1)=2$ and the power identities.
By Lemma~\ref{lem:means} the character norm squared
of $t$ is one. Its irreducible multiplicities are
integers, so its positive degree makes it an
irreducible character. Its determinant is recovered
as $(t(g)^2-t(g^2))/2$ and agrees with $\omega$ by
the power identities. This proves the proposition.
\end{proof}

\begin{theorem}\label{thm:twocompare}
Under \eqref{eq:fiveaction}, with $\ker p$ solvable,
the following are equivalent.
\begin{enumerate}
\item There is a match of $\pi$ through a faithful
representation of $G$ with projective kernel $\ker p$.
\item The two comparisons hold and
\begin{equation}\label{eq:twomean}
 \limsup_{\sigma\downarrow1}
   \frac1{L_\sigma}\left|
   \sum_{v\ {\rm split\ completely\ in}\ W} b_v q_v^{-\sigma}
                      \right|>0 .
\end{equation}
\end{enumerate}
Then $|G|=120s$, $p(G)=A_5$, $F_\omega\subset W$
and $\Gal(W/F_\omega)$ is binary icosahedral.
In the second condition the limit in \eqref{eq:twomean}
is $2/|G|$. One may replace \eqref{eq:twocompare}
by the bound $O(X^{3/7}/\log X)$ on the number
of discrepancies up to $X$ in each comparison.
With bounded $b_v$ one may instead take the bound
$O(\sqrt X/\log X)$.
\end{theorem}

\begin{proof}
Suppose first that the two comparisons and the nonzero
mean condition hold. We give the proof for all
three bounds. Use $g_v$ for Frobenius in $G$.

\paragraph{The two restrictions are finite.}
In the case of \eqref{eq:twocompare} the trace
differences are absolutely summable with weight
$q_u^{-1}$, since the sum converges for some
$\lambda<1/2$. In either counting version the
support has Dirichlet density zero. The second
means of $b_{i,u}$ and $b_v$ on the degree-one
primes $u$ are bounded by Lemma~\ref{lem:means},
allowing a factor $[E_i:F]$ for the latter.
Cauchy--Schwarz thus gives in all cases
\[
        \sum_{\substack{u\mid v\\ f_u=1}}
          |b_{i,u}-b_v|q_u^{-\sigma}=o(L_\sigma).
\]
Primes of higher absolute degree have absolutely
convergent trace sums at one by the $1/9$ bound
of the same lemma. A degree-one $u$ splits
completely in $W/E_i$ precisely when $v$ splits
in $W/F$. Indeed the relative degree $f(u/v)$
is one, so after choosing a prime of $W$ above
$u$ both Frobenius elements are the same.
Each split $v$ of degree one contributes
$[E_i:F]$ such $u$. Hence \eqref{eq:twomean}
and Theorem~\ref{thm:split} for $W/E_i$ force
each $\Pi_i$ to have an irreducible match
\[
          T_i:J_i\longrightarrow\GL_2(\C).
\]
The mean in \eqref{eq:twomean} is now $2/|G|$,
even without the absolute value.

\paragraph{The determinant.}
Unitarity gives $b_v=d_v\bar b_v$ at good primes.
On split primes the traces of $T_i$ equal two,
so $d_v=1$ except on a set of Dirichlet density
zero there. Indeed any other value would imply
$2|1-d_v|\le 2|2-b_v|$, with $|1-d_v|$ bounded
away from zero. Chebotarev applied to $WF_\omega$
gives $F_\omega\subset W$. Use $\omega$ also
for the resulting character of $G$.

\paragraph{Eliminating the outer action.}
Put $N=\ker p$, $H=\ker\omega$, $N_0=N\cap H$.
Then $|H|\le120$ and $p(H)\supseteq A_5$ since
$H$ contains the commutator subgroup of $G$.
Thus $|N_0|\le2$ and $N_0$ is central. All
commutators with elements of $N$ lie in $N_0$.
For each fixed $n\in N$ the map $g\mapsto[g,n]$
is therefore a homomorphism, so $G'$ centralizes
$N$.

In fact $N$ is central. This is immediate if
$N_0=1$. Otherwise $p(H)=A_5$, $H=G'N_0$, and
$H$ centralizes $N$. Choose a lift $y$ of a
generator of $G/H$, adjusting by $H$ so that
$p(y)$ is trivial or a transposition according as
$p(G)=A_5$ or $S_5$. In the former case
$N=\langle N_0,y\rangle$ and in the latter
$N=\langle N_0,y^2\rangle$, proving the assertion.

Suppose $p(G)=S_5$. Modulo $N$ the group
$J_5$ is the group of the twenty affine maps
above. Choose $x,t\in J_5$ mapping to a
translation by one and multiplication by two.
On $T_5$ the subgroup $N$ acts by scalars by
irreducibility. Conjugating $T_5(x)$ by
$T_5(t)$ gives a scalar times $T_5(x)^2$.
Thus its eigenvalue ratio has fifth power one
and equals either its square or its inverse
square. The ratio is one, making $T_5(x)$
scalar, since it has finite order. But $N,x,t$
generate $J_5$. Diagonalizing $T_5(t)$ contradicts
irreducibility. Hence $p(G)=A_5$.

\paragraph{The match.}
Proposition~\ref{prop:virtualglue} with $P=W^N$
and the $T_i$ just found gives a match through
$G$. The central subgroup $N$ acts by scalars.
Thus its projective action factors through
$A_5$ and is nontrivial by irreducibility.
Simplicity gives projective kernel exactly $N$.
The image has order $120s$ by the calculation
preceding Theorem~\ref{thm:binarycandidate}.
The upper bound on $|G|$ gives faithfulness
and equality. Its determinant kernel is then
the full binary cover in $\mathrm{SU}(2)$, as
in the same theorem.

Conversely, for the stated faithful match
the split mean has the asserted value by
Chebotarev. On each $J_i$ the projective
image is nonabelian, so the restriction remains
irreducible. Since both $J_i$ are solvable,
Theorem~\ref{thm:split} supplies cuspidal
partners over $E_i$. Their good roots agree
with the powers of those of $\pi$ by the
Frobenius power formula. This proves all three
versions of the second condition.
\end{proof}

In particular under Theorem~\ref{thm:orders}
take $p$ to be the action on the projective
quotient. Its kernel is central. The split
mean is automatic, so the two trace comparisons
are necessary and sufficient. No automorphy
of a faithful representation of $G$ was used
to prove sufficiency. The two nonnormal fields
in the comparison need not be accessible by successive
cyclic base changes.

\begin{corollary}\label{cor:independentfields}
Fix any $A_5$-extension $P/F$ and suppose $\pi$
has no solvable match. Then it has a match of
projective field $P$ if and only if the two
comparisons hold for $E_3,E_5$ and for each $i$
there is some finite solvable Galois extension
$M_i/E_i$ with $B_{M_i}(\Pi_i)\ne0$, with base
field $E_i$ in this notation. The counting version
$O(X^{3/7}/\log X)$ works as well, and with bounded $b_v$ so does
$O(\sqrt X/\log X)$. No degree bound or relation
between the $M_i$ is required.
\end{corollary}
\begin{proof}
If there is a match, its restrictions are
irreducible since their projective images are
nonabelian. These images are solvable, and the
kernel of projectivization in either image is
central. Apply Theorem~\ref{thm:split} to the two
restrictions and their respective fields.
For the converse, the same theorem gives
finite matches $T_i$ over the two fields.
Use Proposition~\ref{prop:virtualglue} with $W$
the compositum of $P$ and all conjugates of
$M_i$. Then $\Gal(W/P)$ is solvable, since it
embeds by restriction into the product of the
groups of those conjugate extensions over their
conjugate base fields. Its image in the projective
group of the resulting match is solvable and
normal. By the finite subgroup classification
used in Theorem~\ref{thm:induction}, the projective
group is $A_5$, since the full image is nonsolvable.
Simplicity makes the normal image trivial. The
projective quotient therefore factors through
$\Gal(P/F)$ and must be the whole quotient.
\end{proof}

\subsection{What the sextic field alone determines}
\label{ssec:sextic}
\sectionopening{In this subsection, we determine which discrepancies can remain after the sextic comparison. The scalar replacements in \eqref{eq:scalarreplacement} have Dirichlet density zero by Theorem~\ref{thm:sextic}.}

Assume the hypotheses of Theorem~\ref{thm:orders}
and write $P$ for the projective field of $r$.
Use the sextic field $E_5$ of
Subsection~\ref{ssec:twotests}. Suppose there is
a unitary cusp representation $\Pi$ of
$\GL_2(\A_{E_5})$ with the following property.
For each good $v$ of absolute degree one,
at every $u\mid v$ in $E_5$ its roots agree
with the $f(u/v)$th powers of the roots of $\pi_v$,
apart from a set $\mathcal B$ of $v$ satisfying
\begin{equation}\label{eq:sexticerror}
   \liminf_{\lambda\downarrow0}\lambda
      \sum_{v\in\mathcal B}(\log q_v)
               q_v^{-1/2-\lambda}<\infty .
\end{equation}
As usual finitely many bad places can be omitted.
Here we do examine the primes of relative degree
three. The error is measured using the norm
\emph{below} the extension.

\begin{theorem}\label{thm:sextic}
Under these hypotheses there is a faithful
irreducible $R$ of $\Gal(W/F)$ with determinant
$\omega$ and projective field $P$ as follows.
At the primes under consideration outside $\mathcal B$,
up to finitely many exceptions, $\pi$ agrees
with $R$ unless
\begin{equation}\label{eq:scalarreplacement}
    R(g_v)\sim c_v\diag(\zeta_3,\zeta_3^{-1}),
          \qquad A_v=c_v1_2,\qquad
                          3\mid\ord(d_v),
\end{equation}
where $\zeta_3$ is a primitive cube root.
These replacements have Dirichlet density zero.

If $\pi$ does not match $R$, there is a real
$\beta\in(1/2,1)$ and a positive even integer
$a$ with
\begin{equation}\label{eq:sexticzeros}
   \ord_\beta\zeta_{E_5}\ge\ord_\beta\zeta_F+2a,
                 \qquad\ord_\beta\zeta_P\ge20a .
\end{equation}
At the same $\beta$ there is a nonreal character
$\chi$ of $3$-power order through $\omega$
such that both $\chi$ and $\bar\chi$ give
zeros for the three products
\[
     L^S(s,T\otimes\chi),\quad
     L^S(s,U\times (T\otimes\chi)),\quad
     L^S(s,T\times (T\otimes\chi)),
\]
of orders at least $2,5,8$ respectively, where
$U=\operatorname{Ad}\pi$,
$T=\Sym^4\pi\otimes\omega^{-2}$ and $S$ is
the fixed finite set of exceptions to the good
Euler formulas together with the infinite places.
The bound of two holds also for the full
standard product $L(s,T\otimes\chi)$.
In particular if $3\nmid s_0=[F_\omega:F]$,
or if $\zeta_P$ has no real zero of multiplicity
at least forty in this interval, $\pi$ matches $R$.
\end{theorem}

\begin{proof}
\emph{The restriction and the possible error.}
The character of the centre of $\Pi$ is the
norm pullback of $\omega$, by comparison on the
absolute degree-one primes of $E_5$ and
Lemma~\ref{lem:means}. Indeed the exceptional
set upstairs has density zero by
\eqref{eq:sexticerror}, bounded fibre size and the
summability of primes of higher absolute degree
at one. In particular the character has finite
order. The split comparison for $W/E_5$ gives an
irreducible representation $V_5$ of
$J_5=\Gal(W/E_5)$ matching $\Pi$, by the first
part of the proof of Theorem~\ref{thm:twocompare}.
Here the split mean downstairs is nonzero by
\eqref{eq:ordeq}, and the error at absolute
degree one in $E_5$ has mean zero by
Cauchy--Schwarz as there. Thus
$\det V_5=\omega|_{J_5}$ by Chebotarev.
Moreover $V_5$ is faithful. Every class in $J_5$
occurs with positive density at degree-one primes
of $E_5$. At such primes away from the density-zero
exception the order of the matrix of $V_5$ is
the order of the class by \eqref{eq:ordeq}.

We verify that $V_5$ extends. Write $G=ZD$
as in the proof of Corollary~\ref{cor:evencandidate},
where $Z$ is the centre of $G$ and $D=\ker\omega$.
Both $V_5$ and $r$ act by scalars on $Z$.
The quotient of the two scalar characters has
square one. It kills $Z\cap D$ since its
generator is the central involution represented
by $-1_2$ on both sides. Thus it extends to
$G$ through $G/D=Z/(Z\cap D)$. Twist $r$ by
this character, retaining the same determinant. On $Z$ the twist acts
by the scalar character of $V_5$, which is injective since $V_5$ is
faithful. A kernel element lies in $Z$ because it meets $D$ trivially
and $G=ZD$, so the twist is faithful.

In $J_5\cap D$ the preimage of the rotations is
cyclic of order ten, generated by an element $x$
of order ten above a five-cycle. On either representation
its eigenvalues form a primitive inverse pair of
tenth roots, by faithfulness and determinant one.
Take the companion if necessary to make these
pairs equal. This preserves the common scalars.
Elements in the remaining coset project to
involutions and have square the central
involution. They have trace zero in either
representation since they have order four
and determinant one. Since
$J_5=Z\cdot(J_5\cap D)$ as a product of subgroups,
the resulting representation $R$ agrees with
$V_5$ on $J_5$ up to isomorphism.

For projective orders $1,2,5$ there is a
degree-one prime above $v$ in $E_5$, giving
the asserted agreement. An element of order
three in $A_5$ acts on the six subgroups with
no fixed point, hence as two cycles of length
three. Thus the comparison at $u\mid v$ gives
$A_v^3=c_v^3 1_2$ when
$R(g_v)\sim c_v\diag(\zeta_3,\zeta_3^{-1})$.
Upon dividing by $c_v$ we have determinant
one and cube one. The only remaining possibility
besides agreement is the scalar in
\eqref{eq:scalarreplacement}. Its order is
$\ord c_v$, while that of $R(g_v)$ is
$\operatorname{lcm}(3,\ord c_v)$ since the
normalized rotation has no nonidentity scalar
power. By \eqref{eq:ordeq} they coincide, so
$3\mid\ord(c_v^2)=\ord d_v$. Comparing the second
means of $\pi$ and $R$ by Lemma~\ref{lem:means}
now gives density zero for the replacements.
Both means are one, the traces are bounded,
and the difference of squared absolute values
on this set is three.

\paragraph{A positive series.}
Use the incomplete negative logarithmic derivatives
$\mathcal D$ of Subsection~\ref{ssec:singleind}.
Omit all archimedean and bad places, including
the exceptions to \eqref{eq:fivemoduli}, the
good symmetric power formulas and the finite
character inductions below. This is the set $S$,
which need not contain $\mathcal B$. Put
$A=\operatorname{Ad}R$ and
$B_5=\Sym^4 R\otimes\omega^{-2}$, both regarded
as representations of $A_5$. Consider
\[
                    M=\mathcal D(U)-\mathcal D(A).
\]
It is meromorphic with at most simple poles of
integral residue, and regular at one. The same
assertions hold for the simultaneous twists
$M_\chi$ by the characters of the $3$-primary
part of $\omega$. Indeed $U,T$ are unitary
cuspidal by Theorem~\ref{thm:moving}.
For $A$ use $A=B_{10}+B_5-B_{12}$ in
Theorem~\ref{thm:smallreal}, an integral combination
of induced lines. Each twist is obtained by
norm pullback to the inducing field. The order
at one of the corresponding product is zero.
It is minus the multiplicity of the trivial
character in $A\otimes\chi$ by induction and
the pole criterion for each Hecke function,
and $A$ is irreducible of degree three.
For example its character has values
$3,-1,0,-u$ at orders $1,2,3,5$ with $u$
as in Theorem~\ref{thm:twelveonly}, giving norm
one. For the analytic properties of the cusps
use \cite[\S\S3.1--3.2, Theorem 3.1]{Thorner}.

Write $\mathcal E$ for the primes under consideration of
\eqref{eq:scalarreplacement} outside $\mathcal B$.
Let $z$ be the complex argument. On $\Re z>1$,
\begin{equation}\label{eq:sexpositive}
 M_\chi(z)=3\sum_{v\in\mathcal E}\sum_{3\nmid k,\ k>0}
            \chi(g_v)^k(\log q_v)q_v^{-kz}+H_\chi(z).
\end{equation}
Here $\chi(g_v)$ denotes its value on the
Frobenius in $G$, by inflation. Indeed $U$
has trace three and $A$ has trace zero at
the indicated powers, and the roots agree on
multiples of three. The remainder $H_\chi$
comes from the primes excluded from the comparison of higher
absolute degree, $\mathcal B$, and possibly
finitely many good primes. Its series converges
absolutely for $\Re z>1/2$. Moreover along the
sequence realizing the finite bound in
\eqref{eq:sexticerror}, its absolute sum at
$1/2+\lambda$ is $O(1/\lambda)$. This follows
from bounded good roots and the bound for
rational prime powers of exponent at least
two in Theorem~\ref{thm:orders}.

Suppose $\pi$ does not match $R$. The positive
series in \eqref{eq:sexpositive} with $\chi=1$
has abscissa $\beta>1/2$. Otherwise $M$ at
$1/2+\lambda$ is $O(1/\lambda)$ by meromorphy
and the positive series has the same bound on
the indicated sequence by subtraction. Its
first terms and \eqref{eq:sexticerror} give
\eqref{eq:weighted} for $\pi$ against $R$, so $\pi$ matches $R$ by
Theorem~\ref{thm:cyclic}, contrary to assumption.
Thus the positive-series argument of
Proposition~\ref{prop:realzeros} forces a pole at
$\beta$, necessarily strictly below one by
regularity there. Write $a_\chi$ for the
residue of $M_\chi$ at $\beta$, allowing zero.
Thus $a=a_1$ is a positive integer.

The character sum of the main series in
\eqref{eq:sexpositive} vanishes since the
$3$-primary part of $d_v^k$ is nonidentity.
Hence $\sum_\chi a_\chi=0$. Conjugation on
the real axis gives $a_{\bar\chi}=a_\chi$
by integrality. Since the character group
has odd order, $a$ is even and some nonreal
character and its conjugate have negative
residues.

\paragraph{Counting zero orders.}
For the three automorphic products in the
statement compare at good places with
\[
             B_5,\qquad A\otimes B_5,\qquad
                         B_5\otimes B_5 ,
\]
using the same twists. Before twisting, $B_5$
has trace $5,1,-1,0$ at orders $1,2,3,5$.
The three characters are respectively
\[
             B_5,\qquad R_{15},\qquad
                       R_{15}+B_5+B'_5,
\]
where $R_{15}$ is $R$ of
Subsection~\ref{ssec:singleind} and $B'_5$ is
the permutation representation on five letters.
This follows by comparing the four values.
Each term here is induced from a line, by the
calculation in Theorem~\ref{thm:smallreal}
and the construction of $R_{15}$. Thus all
these twisted finite products are holomorphic
at $\beta$.

At the recorded exceptional powers the three
automorphic traces minus the corresponding
finite traces are $5-(-1),15-0,25-1$ before
twisting. Thus their three differences of
negative logarithmic derivatives, in the
same order, have residues
\[
                      2a_\chi,\quad5a_\chi,\quad8a_\chi
\]
at $\beta$. The errors are analytic there by
the estimates for $H_\chi$. These residues are
the orders of the finite products minus the
orders of the automorphic ones. The latter
orders are nonnegative by Rankin--Selberg
holomorphy on this interval as in
Theorem~\ref{thm:singleind}. Taking the two
negative residues of $M_\chi$ just found proves
the simultaneous zero assertion. In the first
product the omitted standard factors at finite
places are regular and nonzero for $\Re z>1/2$
by \cite[(3.2)]{Thorner}.

For the trivial twist the orders of the three
finite products are at least $2a,5a,8a$.
The first product is $\zeta_{E_5}/\zeta_F$,
by \eqref{eq:fiveandsix}. Taking the three
products with multiplicities $1,2,1$ gives
$\zeta_P$, since
\[
              B_5+2R_{15}+B_5\otimes B_5
                            =\mathrm{reg}_{A_5}
\]
by the same table. Omitted finite Galois factors
are regular and nonzero at $\beta$. This gives
\eqref{eq:sexticzeros}.
\end{proof}

\begin{singlecor}[Recognition by the sextic comparison]\label{cor:sexticmatch}
Under the hypotheses of Theorem~\ref{thm:sextic}, $\pi$ matches
the representation $R$ constructed there at every place.
\end{singlecor}
\begin{proof}
Otherwise Lemma~\ref{lem:fwdallv} rules out even agreement of the
good polynomials outside a finite set. By \eqref{eq:sexticzeros},
$\zeta_P$ would have a zero of order at least $20a\ge40$ at a real
$\beta\in(1/2,1)$. Applying \cite[Theorem~1.1, p.~8]{CompAH} to the
projective field $P$ excludes this.
\end{proof}

The order-three ambiguity is possible for the
local comparisons when $3\mid s_0$: for a central
scalar $c$ of order three in the image and $x$ of
order three and determinant one in the binary
subgroup, $c$ and $cx$ have the same determinant,
order and cube. This gives no example of an
automorphic representation with such errors.

The following local calculation retains the weaker hypotheses
used before applying the result on Dedekind zeta functions.
\begin{corollary}\label{cor:cubiclocal}
In Theorem~\ref{thm:sextic} let $B_3$ be the
field cut out by the $3$-primary part $\omega_3$
of $\omega$. Then $\pi_{B_3}$ matches
$R|_{G_{B_3}}$. At each finite place $v$ over
$F$, the local parameter $\rho$ of $\pi_v$ and
$R_v$ are either isomorphic or satisfy all the
following conditions.
\begin{enumerate}
\item The common local Galois group $\Gamma$
is abelian and both projective images have
order dividing three.
\item There are characters $\lambda,\mu,\theta$
of $\Gamma$ with $\theta^3=1$ and $\theta$
factoring through $\omega_{3,v}$ such that
\[
       R_v\simeq\lambda\oplus\mu,\qquad
       \rho\simeq\lambda\theta\oplus\mu\theta^{-1}.
\]
\end{enumerate}
In particular for every $g\in\Gamma$ the
matrices $\rho(g)^3,R_v(g)^3$ are conjugate,
and a discrepancy on $g$ can only exchange
a scalar and an element of projective order
three. The conductor bound improves to
\begin{equation}\label{eq:cubicbound}
          |c(\pi_v)-a_v(R)|\le a_v(\omega_3).
\end{equation}
The exponents on the left are equal unless
the local character $\omega_{3,v}$ has order
exactly three.
\end{corollary}

\begin{proof}
At a prime of absolute degree one in $B_3$
the prime below splits in $B_3/F$, so
$3\nmid\ord d_v$. The exception in
\eqref{eq:scalarreplacement} is impossible.
The bound \eqref{eq:sexticerror} transfers
to this set with factor at most $[B_3:F]$,
since the norms agree. The trace differences
are bounded. Apply Theorem~\ref{thm:cyclic}
over $B_3$, using cuspidality from
Theorem~\ref{thm:moving}. The representation
$R|_{G_{B_3}}$ is irreducible since its
projective image is still $A_5$. This gives
the match. Local comparison in
Section~\ref{sec:finite} and the base change
argument of Theorem~\ref{thm:cubelocal} give
\[
         \rho|_{\Gamma_0}\simeq R_v|_{\Gamma_0},
        \qquad \Gamma_0=\ker(\omega_3|_\Gamma).
\]
Here and in this proof $\Gamma_0$ denotes this
kernel, independently of ramification numbering.
We use Corollary~\ref{cor:orderslocal} for finiteness
and equality of local kernels. Twisting a candidate
there by a quadratic character through $\omega$
or taking its companion preserves the kernel,
since the determinant is unchanged and the
restriction to $D$ stays faithful.

If $\Gamma$ is nonabelian then $\Gamma_0$ must
also be nonabelian. Otherwise on a faithful
two-dimensional representation its characters
are permuted by the odd-order cyclic quotient,
so each is fixed. Distinct characters would
give invariant lines, and equal characters
would make the group generated by scalars and
a single matrix. Both are impossible. Hence
the restriction to $\Gamma_0$ is irreducible.
After identifying the restrictions, the two
matrices of each element differ by a scalar
by Schur's lemma. These scalars form a character
of the odd-order quotient with square one by
the determinant, proving equality.

\paragraph{A virtual character at a bad prime.}
Consider
\begin{equation}\label{eq:twooperations}
        Q(V)=S(V)\otimes V^\vee
                      -3V\otimes V^\vee+3\cdot1.
\end{equation}
At a finite order matrix $M$, with $x=|\tr M|^2$,
the trace is $x^2-5x+3$ since
$\tr S(M)=(x-2)\tr M$. This polynomial has
the same value at one and four, so it is
unchanged by \eqref{eq:scalarreplacement}.

For abelian $\Gamma$ we claim that $Q(\rho)$
and $Q(R_v)$ have equal characters. We supply
the analytic step that permits this claim even
at a ramified place. Form the difference of
negative logarithmic derivatives over all finite
places for $Q$ on $\pi$ versus $R$, twisting
each term by a common finite order character
\emph{after} the operation. Tensor products
on the automorphic side use Rankin--Selberg functions,
and $3\cdot1$ uses three copies of the Hecke
function. These give the local expressions in
\eqref{eq:twooperations} at every finite place,
by \cite[pp.~870--872]{KS} and
\cite[Theorem 1.2.2(2)--(5)]{Wed}.
All parameters are finite with zero monodromy
by Corollary~\ref{cor:orderslocal}. Hence the
coefficients at any place are bounded by a
constant times its log norm, even after twisting.

On the finite side $Q(R)=B_5-2\operatorname{Ad}R$
by the preceding polynomial, so it is an
integral combination of inductions by
Theorem~\ref{thm:smallreal}. The ramified
calculation in \eqref{eq:inductionanalytic}
justifies using the complete finite-place
Hecke products with norm pullbacks for these
twists.

Subtract the expressions obtained with two
twists of the same infinite type.
Each pair then has identical gamma factors.
At degree-one good primes the first coefficients
of the comparison vanish outside $\mathcal B$
and finitely many primes, by
\eqref{eq:scalarreplacement} and
\eqref{eq:twooperations}. Hence
\eqref{eq:sexticerror} gives \eqref{eq:boundary},
using the prime-power bound in the proof of
Theorem~\ref{thm:orders}. Lemma~\ref{lem:boundary}
applies as in that proof. The cusps $\pi,S(\pi)$
are unitary with finite order central characters
by Theorem~\ref{thm:moving}. The Rankin functions
have the functional equation, order bound and
possible poles only at zero and one for the
completion by \cite[Theorem 3.1]{Thorner}.
All finite roots here have modulus one, giving
both square sums in \eqref{eq:weightedL2},
also for the reflected series. Thus the two
twisted expressions are equal.

Let $p$ lie below $v$. By
\cite[Theorem 2.2]{WangGW} take both twists
trivial at infinity and at the other places
above $p$. At $v$ prescribe the inverse of any
character of $\Gamma$ for the first, and for
the second a character ramified enough to leave
no inertia invariants in any of the finitely
many local representations being compared.
Such a character exists since the characters
of the infinite profinite group $\OO_v^\times$
separate points and we have only finitely many
inertia constituents. Extend it trivially on
the uniformizer. The doubled exponent allowed
by Grunwald--Wang causes no difficulty.
At the coefficients on powers of $p$ all other
places cancel. Thus the first local comparison
has zero logarithmic derivative, hence equality
of the local rational factors by their value
one at $T=0$. As in \eqref{eq:localabeliancube},
their orders at $T=1$ recover the multiplicities
of the chosen character, with subtraction in
the virtual case. This proves the claim.

\paragraph{The two ratios.}
Write $R_v=\lambda\oplus\mu$. By equality on
$\Gamma_0$ we may order the characters of
$\rho$ to agree with $\lambda,\mu$ there.
Equality of determinants gives
$\rho=\lambda\theta\oplus\mu\theta^{-1}$ with
$\theta$ through the cyclic $3$-group
$\Gamma/\Gamma_0$. For $z=\lambda/\mu$ the
character of $Q(R_v)+1$ is
\[
                   z^2+z^{-2}-z-z^{-1}.
\]
The same expression with $z'=z\theta^2$ holds
for $\rho$. A character $z$ makes this expression
zero identically exactly when $z^3=1$, by
linear independence of distinct characters.

If $z$ has order two or five and $\theta$ is
nontrivial, then $z'$ has order divisible by
three and at least six. Its coefficient on
the primed side is $-1$ while on the unprimed
side it is zero, a contradiction. This proves
equality in these cases. Otherwise $z^3=1$
since $\Gamma$ is abelian and its projective
image on $R_v$ is cyclic of order $1,2,3$ or
$5$. So $(z')^3=1$, forcing $\theta^3=1$.

In the remaining case both ratios have order
dividing three. For a given $g$ their two
cubed eigenvalues coincide. With the determinant
fixed, the only choices are the scalar and the
pair of distinct cube roots in
\eqref{eq:scalarreplacement}, in either order.
Finally, if the fixed dimensions differ on a
ramification group, it is cyclic with faithful
determinant, as in Theorem~\ref{thm:cubelocal}.
The parameter with a fixed line there has
eigenvalues $1,\omega_v(g)$ at a generator $g$.
It is nonscalar, so the ratio has order three.
The subgroup therefore has order three and
the codimension for $\omega_3$ is one. This
proves \eqref{eq:cubicbound} by \eqref{eq:art}.
If the image of $\omega_{3,v}$ has order at
least nine, its subgroup of order three lies
in its cubes. Then $\theta$ is trivial on the
ramification group in question, which precludes
the discrepancy. This proves the last assertion.
\end{proof}

\section{Recognition from split primes and exceptional five-cycles}\label{sec:recognition}
\sectionopening{In this section, we assume that one lift of an icosahedral projective field has a cuspidal match, and recognize a cusp form by a lower bound on the frequency of trace two at split primes, by Theorem~\ref{thm:splitrecognition} and Corollary~\ref{cor:majoritymatch}.
\par
Before applying the Dedekind zeta result, the exceptional primes satisfy a simultaneous recurrence in the two classes of five-cycles (Theorem~\ref{thm:oriented} and Corollary~\ref{cor:fiveforcing}), also in individual Frobenius classes (Theorem~\ref{thm:meta}). We end with two constructions of abstract prime data: exact local data on arbitrarily long blocks without any finite-image representation (Theorem~\ref{thm:blocks}), and data showing what overlap alone cannot determine (Theorem~\ref{thm:drift}).}
\subsection{Recognition from the split primes of a known lift}
\label{ssec:recognize}
\sectionopening{In this subsection, we assume a cuspidal match for one lift $r$ and compare a second cusp form with it at split primes. Theorem~\ref{thm:splitrecognition} uses the strict density inequality \eqref{eq:splitrecognition}.}

If one lift of an icosahedral
projective field is already known to be automorphic,
one can replace a comparison of all the traces by a
lower bound on the frequency of trace two on split
primes, with an explicit remaining obstruction. We
use no compact parameter in this argument.

Let $r$ be a two-dimensional Artin representation
with projective image $A_5$, let $r'$ be its companion
as in the proof of Theorem~\ref{thm:minimalA}, and put
\[
     W=\overline F^{\ker r},\qquad
     P=\overline F^{\ker(\mathbb P r)},\qquad H=P^{A_4}.
\]
Here $H$ is a quintic field over $F$. Write
$\omega=\det r$ and $s=\ord\omega$. Thus $[W:F]=120s$
by the calculation before Theorem~\ref{thm:binarycandidate}.
The companion has the same kernel by the eigenvalue
formula in Theorem~\ref{thm:minimalA}, since it has
the same projective kernel and agrees there.

\begin{theorem}\label{thm:splitrecognition}
Suppose $r$ has a cuspidal match $\tau$. Let $\pi$ be
cuspidal of type \eqref{eq:infty} with central character
$\omega$ and no solvable match. Suppose
\begin{equation}\label{eq:splitrecognition}
    \overline\delta\{v:\ v\text{ splits completely in }W,\ b_v=2\}
                  >\frac12\cdot\frac1{120s},
\end{equation}
where $\overline\delta$ denotes upper Dirichlet density.
There is a character $\eta\in\langle\omega\rangle$
with $\eta^2=1$ such that $\pi_0=\pi\otimes\eta$ has
the following alternatives.

\begin{enumerate}
\item $\pi_0$ matches $r$ or $r'$.
\item $\pi_0$ has no match. At the good places
the pair of roots of $\pi_0$ is that of $r'$, with
the following exception. On an infinite set
$\mathcal E$ of Dirichlet density zero, of projective
Frobenius order five, the pair is that of $r$ instead.
In this case $r'$ has no match, and there exists a
real $\beta\in(1/2,1)$ with
\[
  \ord_\beta\zeta_H>\ord_\beta\zeta_F,\qquad
  \ord_\beta\zeta_P\ge 4+\ord_\beta\zeta_F .
\]
\end{enumerate}
Here the description in the second alternative is
up to a fixed finite set of omitted places.
\end{theorem}

\begin{proof}
The first four symmetric powers of both forms are
unitary cuspidal by the proof of Theorem~\ref{thm:moving},
including the finite order of their central characters.
Indeed a solvable match for $\tau$ would give one for
$r$ in the sense of a representation of solvable image
with its character, impossible by Chebotarev and
irreducibility. Write $\tau_i=\Sym^i\tau$,
$\pi_j=\Sym^j\pi$, including the trivial representation
for index zero. We calculate means against the indicator
of $\omega_v=1$, with $\omega_v$ denoting the value
on a uniformizer. Write $\mathcal M_0$ for the mean
$\mathcal M_F$ with this indicator and a factor $s$.

\paragraph{A polynomial in the two traces.}
Let $a_v$ be the trace of $\tau$. On the indicated
primes both $a_v,b_v$ are real by unitarity. The
symmetric traces are the polynomials $U_i$ of
\eqref{eq:sharp120}, with $U_0=1,U_1=t$ and
$U_{i+1}=t U_i-U_{i-1}$. Thus for $0\le i,j\le4$
\begin{equation}\label{eq:twistmatrix}
 \mathcal M_0(U_i(a_v)U_j(b_v))
   =\#\{\chi\in\langle\omega\rangle:
                  \tau_i\simeq\pi_j\otimes\chi\}.
\end{equation}
Indeed expand $s\mathbf1_{\omega_v=1}$ in the $s$
characters, and use the unnormalized symmetric
powers before restricting to $\omega_v=1$, conjugating
the second trace. Use the Rankin--Selberg logarithm
as in Proposition~\ref{prop:two}. For higher prime
powers the roots on the $\tau$ side have modulus
one outside a finite set. Those of $\pi_j$ are
bounded by $q_v^{4/9}$ by the bound in
Lemma~\ref{lem:means}. Thus the higher powers
contribute $O(\sum_v q_v^{-10/9})$ uniformly,
which justifies the first-power formula here.
The right side is zero for $i\ne j$ and at most
one otherwise. In fact a self-twist of $\tau_i$
by such a character is trivial by Chebotarev.
On the projective kernel of $r$ the symmetric trace
is nonzero, hence the character is trivial there
and factors through the perfect $A_5$.

Suppose all three diagonal entries for $i=1,2,3$
are zero. We first handle the case when the fourth
is also zero. We claim in this case that
\begin{equation}\label{eq:highermeans}
 \mathcal M_0\big(U_5(a_v)U_j(b_v)\big)=0\quad(j=1,2),
 \qquad \mathcal M_0\big(U_j(b_v)\big)=0\quad(1\le j\le6).
\end{equation}

For the first assertion pair $\tau_4$ against
$\tau\boxtimes\pi_j$ and its twists by the
characters of $\langle\omega\rangle$.
For $j=1$ the product is cuspidal of degree four
by \cite[Theorem M, p.~54]{RamSL2}. Neither factor
is induced from a quadratic extension, since each
has cuspidal adjoint. A twist equivalence would
give equal adjoints and thus equal symmetric
squares since the determinants agree, contrary
to the second diagonal entry. The product is
unitary by the finite order central character
read off at good places. For $j=2$ the product
is an isobaric sum of unitary cusps of total
degree six, each constituent of degree greater
than one by \cite[Theorem A, p.~838]{KS}.
Neither product can have a constituent of degree
five. Thus all these pairings vanish. In fact
at good places the product roots have modulus at
most $q_v^{2/9}$, so the argument for
\eqref{eq:twistmatrix} still applies to each
constituent. This gives zero mean for
$a_v U_4(a_v)U_j(b_v)$. Now use $t U_4=U_5+U_3$
and \eqref{eq:twistmatrix}.

For the second assertion work first over
$F_\omega$, where base change through cyclic steps
keeps the symmetric powers through degree three
cuspidal by the proof of Theorem~\ref{thm:moving}.
The determinant becomes trivial. Orthogonality
of $U_i,U_j$ for $0\le i,j\le3$ then holds in
the first-power prime mean. Indeed, to remove
higher powers in the Rankin--Selberg logarithm,
write $\alpha,\beta$ for the two roots at a good
prime $w$ over this field and $b_w$ for their sum.
The largest modulus is at most both $1+|b_w|$
and $q_w^{1/9}$, since $|\alpha\beta|=1$ and
by Lemma~\ref{lem:means}. A product of the two
symmetric traces in the pairing at power $k$ is
therefore bounded by
\[
          O\big((1+|b_w|^6)q_w^{6(k-1)/9}\big).
\]
For $k\ge2$ the total contribution is bounded by
a constant times $\sum_w (1+|b_w|^6)q_w^{-4/3}$,
finite by \eqref{eq:eighth} over this field.
The same calculation over $F$, with $k$ the
relative residue degree and at most $s$ terms
above each prime, removes the primes of higher
relative degree from the first-power mean, by
the good root formula for cyclic base change.
The remaining sum is exactly the one defining
$\mathcal M_0$, up to finitely many primes.
Thus
$\mathcal M_0(U_i(b_v)U_j(b_v))=\mathbf1_{i=j}$
in this range. Since
\[
      U_iU_j=\sum_{l=0}^{\min(i,j)}U_{i+j-2l}
\]
by multiplying the two sums of Laurent monomials
at $t=z+z^{-1}$, the second assertion of
\eqref{eq:highermeans} follows by induction on
$i+j$.

\paragraph{A nonnegative polynomial criterion.}
In the first coordinate use the nine possible
values of $a_v$ on $\omega_v=1$ in the order
\[
       -2,\ -\phi,\ -1,\ -\phi^{-1},\ 0,\ \phi^{-1},\
                    1,\ \phi,\ 2 .
\]
Their $\mathcal M_0$ weights are
$(1,12,20,12,30,12,20,12,1)/120$ by Chebotarev
in the determinant kernel. Each projective
element has two opposite lifts and the two
classes of five-cycles give distinct moduli.
No bound on the real second coordinate $b_v$
is needed for the following inequality.
Set
\[
 \begin{split}
   J&=(515,13,14,44,28,39,13,554,1709),\\
   R(x,y)&=J(x)+\sum_{i=0}^5\sum_{j=1}^6 C_{ij}
                              U_i(x)U_j(y),\\
   C&=\begin{pmatrix}
    95&116&73&57&9&5\\
    137&171&90&69&0&0\\
    144&175&105&81&0&0\\
    131&164&81&62&0&0\\
    87&106&65&50&0&0\\
    39&58&0&0&0&0
   \end{pmatrix}
 \end{split}
\]
where $J$ is read in the order above. Then $R(x,y)>0$
for each of these $x$ and every $y\in\R$.

This is verified exactly by a Sturm sequence. Put
$P_0=R$ and $P_1=\partial R/\partial y$. If
$P=P_{i-1}$ and $Q=P_i$ have degrees $k,k-1$ and
leading coefficient pairs $a,a'$ and $b,b'$,
respectively, put
\[
                 P_{i+1}=(ab y+ba'-ab')Q-b^2P
\]
until $P_{i+1}$ is constant. This is $b^2$ times
the negative remainder of $P$ modulo $Q$. The successive leading
signs in degrees $6,5,4,3,2,1,0$ are
\[
 \begin{array}{c|rrrrrrr}
 x\in\{-2,\phi,2\}&+&+&-&-&-&+&-\\
 \text{other six values}&+&+&+&+&-&+&-
 \end{array}
\]
In integer arithmetic, represent $a+b\phi$ by $(a,b)$, with multiplication
$(a,b)(c,d)=(ac+bd,ad+bc+bd)$. Its sign is the
sign of $2a+b+b\sqrt5$, determined by squaring
if the summands have opposite signs.
Compute $w_0=1,w_1=x,w_{i+1}=xw_i-w_{i-1}$ up to
$i+1=5$. Start with coefficient list in increasing
powers obtained by adding $J(x)$ to the constant
term of
\[
  \sum_{j=1}^6 \Big(\sum_{i=0}^5 C_{ij}w_i\Big)U_j(y),
\]
using the same recurrence. For each new list
take coefficient $l$ to be
$ab Q_{l-1}+(ba'-ab') Q_l-b^2 P_l$ for
$0\le l\le k-2$, with $Q_{-1}=0$.
One may divide both coordinates of every coefficient
by the common positive gcd after each step.

Both rows have three sign changes. At negative
infinity the signs in odd degrees are reversed,
again giving three changes. This proves absence
of real roots. Indeed successive entries cannot
vanish together since the final constant is nonzero.
At an interior zero of the list the neighboring
values are opposite by the remainder rule, so
the total number of changes is unaffected as $y$
increases past it. At a zero of the first entry
the second is its nonzero derivative, so the count
decreases by one. These local rules also apply at
simultaneous zeros of nonadjacent entries since
they use disjoint adjacent pairs. Thus $R$ has
constant sign, positive by its leading coefficient
five.

By \eqref{eq:twistmatrix} and \eqref{eq:highermeans},
only $J$ contributes to the mean. Substitution gives
\[
        R(2,2)=22885,\qquad
        120\,\mathcal M_0(R(a_v,b_v))=11404 .
\]
Every prime in \eqref{eq:splitrecognition} has
$\omega_v=1$ and $a_v=b_v=2$ outside the fixed
bad places. Thus its set has upper proportion
relative to the split primes at most
$11404/22885<1/2$, a contradiction.

\paragraph{Equality of the fourth powers.}

Suppose instead that the fourth entry is one.
On $\omega_v=1$ the two fourth symmetric powers then
have identical good roots, so the two projective
orders are the same. Indeed the ratios between pairs
of their roots generate the group generated by the
original ratio, since consecutive monomials already
give this ratio. Thus $b_v$ also has the five moduli
on these primes. The two traces agree in absolute
value unless the projective order is five.

At order five their absolute values must be distinct
outside a set of relative density zero. To see this,
write $x=a_v,\ y=b_v$. The mean under $\mathcal M_0$
of $(U_2(x)-U_2(y))^2$ is two by
\eqref{eq:twistmatrix} and the product formula above.
This square vanishes except at order five with
different moduli, where it equals five. But order
five has relative density $24/60=2/5$ by Chebotarev,
since the fields $P$ and $F_\omega$ are linearly
disjoint by perfection of $A_5$.

Now put
\begin{align*}
 D(x,y)&=3xy+U_3(x)U_3(y)+2\big(xU_3(y)+U_3(x)y\big),\\
 E(x,y)&=U_4(x)\big(y+U_3(y)\big).
\end{align*}
Both have mean zero by \eqref{eq:twistmatrix}.
At order two both traces vanish. At order three
$U_3(x)=-x$ and $U_3(y)=-y$, so $D=E=0$.
At order five with different moduli write
$x=\epsilon u$, $y=\epsilon' u'$ for signs and
the two roots of $u^2+u-1=0$. Then $U_3(u)=U_3(u')=-1$,
$U_4(u)=0$, and
$D/(\epsilon\epsilon')=3uu'+1-2(u+u')=0$.

Finally at order one put $x=2\epsilon$,
$y=2\epsilon'$. Then $D=60\epsilon\epsilon'$ and
$E=30\epsilon'$. Thus outside the negligible set
found above
\[
           D+2E=120\,\mathbf1_{x=2}\operatorname{sgn}(y).
\]
The functions are bounded on the chosen primes.
By faithfulness and unitarity, $x=2$ is exactly the
split condition for $W$ there. Consequently exactly
half the split primes have $b_v=2$ in Dirichlet
density, contradicting \eqref{eq:splitrecognition}.

\paragraph{Three ways to compare the forms.}
There is therefore an equality
$\tau_i\simeq\pi_i\otimes\chi$ with $1\le i\le3$
and $\chi\in\langle\omega\rangle$. In fact $\chi^2=1$.
The inverse roots of either $i$th symmetric power
are the original roots times $\omega_v^{-i}$, by
inverting the two original roots of product $\omega_v$.
The assumed twist equality gives unit roots at almost
all places on both sides. Thus the trace pairing in
Proposition~\ref{prop:two} identifies each dual with
the corresponding twist by $\omega^{-i}$,
so $\chi^2$ is a self-twist of $\tau_i$. It must be
trivial as shown above. For $i=1$ take $\eta=\chi$.
For $i=2$ the common central characters of the lifts
also give $\chi^3=1$, hence $\chi=1$. The adjoints
coincide, so $\pi\simeq\tau\otimes\xi$ by
\cite[Theorem 4.1.2, p.~90]{RamSL2}, with $\xi^2=1$
by central characters. A quadratic character
nontrivial on $G_W$ is one on only half the split
primes by Chebotarev. Hence $\xi$ factors through
$\Gal(W/F)$, whose commutator subgroup is the
determinant kernel as in
Subsection~\ref{ssec:binarycandidate}.
Thus $\xi\in\langle\omega\rangle$ and we take
$\eta=\xi$.

For $i=3$ take $\eta=\chi$. Then $\det r$
is still the central character of $\pi_0$, and
$S(\pi_0)\simeq S(\tau)$ in the notation of
Proposition~\ref{prop:cubetest}. The argument with
\eqref{eq:cubepair} in Theorem~\ref{thm:compdescent}
shows at each good prime, omitting a fixed finite set,
that the roots are those of $r$ or $r'$. In particular
they all have modulus one. If the adjoints of $\pi_0$
and $\tau$ agree use the case $i=2$ already treated.
Otherwise the Rankin--Selberg mean of the squared
difference of the adjoint traces is two, now on all
primes.

It is again five exactly at projective
order five with different trace moduli, and zero
elsewhere. As above this gives agreement with $r'$
outside a set of density zero. Any match of $\pi_0$
must then be $r'$ by Chebotarev. Any cuspidal match
of $r'$ must likewise be $\pi_0$ by the trace
pairing of Proposition~\ref{prop:two}. Thus unless
the first alternative holds, the exceptional set
$\mathcal E$ is infinite and neither $\pi_0$ nor
$r'$ has a match.

\paragraph{The real zero.}
Use the proof of Theorem~\ref{thm:compdescent} with
$W,V$ there replaced by $r,r'$, $\sigma=\tau$,
and with $\pi_0$ in place of its descent. Only the
untwisted functions are needed. Explicitly put
\[
 Q=L^S(z,\pi_0\times\widetilde\tau),\qquad
 Y=L^S(z,r'\otimes r^\vee)=\zeta_H^S(z)/\zeta_F^S(z),
\]
omitting the exceptional local data in a fixed finite
set $S$, including infinity. The cusps differ by the
adjoint comparison, and $Q,Y$ are regular and nonzero
at one, with $Q$ holomorphic on $(1/2,1)$ as there.
Formula \eqref{eq:swappositive} at $i=0$ holds for
$D_Q-D_Y$ with $\mathcal E$ in place of $\mathcal S$.
Its proof needs no condition of inertness. Positivity,
Theorem~\ref{thm:cyclic} and the real singularity
argument immediately following that formula give
an abscissa $\beta\in(1/2,1)$ with
$\ord_\beta Y>\ord_\beta Q\ge0$.
Together with the regular character decomposition
at the end of that proof this gives both asserted
inequalities.
\end{proof}

\begin{singlecor}[Recognition by a strict majority]\label{cor:majoritymatch}
Under the hypotheses of Theorem~\ref{thm:splitrecognition},
$\pi$ matches $r\otimes\eta$ or $r'\otimes\eta$ for some
$\eta\in\langle\omega\rangle$ with $\eta^2=1$.
Over $\Q$ and imaginary quadratic fields one may omit the hypothesis
that $r$ has a cuspidal match.
\end{singlecor}
\begin{proof}
In the indicated fields Theorem~\ref{thm:oneplace} supplies the
initial match. Indeed $r$ is irreducible, since a reducible finite
image representation of degree two splits into characters and has
abelian projective image. In every case the second alternative of
Theorem~\ref{thm:splitrecognition} would force a zero of $\zeta_P$
in $(1/2,1)$, since $\zeta_F$ has no pole there. Applying
\cite[Theorem~1.1, p.~8]{CompAH} to $P$ excludes this alternative.
Twisting back by $\eta^{-1}=\eta$ gives the assertion.
\end{proof}

The strict majority cannot be replaced by half
for recognition up to twists through the determinant.
Indeed choose a quadratic character $\xi$ nontrivial
on $G_W$, for instance from $F(\sqrt p)$ for an
odd rational prime $p$ unramified in $W$.
It is ramified over $W$ at every prime over $p$
by the odd valuation of $p$. Then $\tau\otimes\xi$
has central character $\omega$, Artin type at
infinity and no solvable match, by its match
$r\otimes\xi$ and Chebotarev. It has trace two on
exactly half of the split primes in density.
Any twist by a power of $\omega$ leaves these
traces unchanged, whereas both $r$ and $r'$ have
trace two at all such primes.

\subsection{The two classes of exceptional five-cycles}
\label{ssec:oriented}
\sectionopening{In this subsection, we distinguish the two classes of five-cycles through the limits $L_\pm$ in \eqref{eq:orientation}. Theorem~\ref{thm:oriented} gives a common exponent $\beta_f\in(1/2,1)$ under its occurrence hypothesis.}

In the second alternative of
Theorem~\ref{thm:splitrecognition} the exceptions
must satisfy a simultaneous recurrence in the
two conjugacy classes of five-cycles. One can also
specify some of the scalar data. We give the
quantitative assertion since a pole in a positive
comparison by itself would not distinguish the
two classes.

Keep the notation of the second alternative, and
take a finite abelian extension $A/F$ containing
$F_\omega$, with group $G$. For $v\in\mathcal E$
write $g_v=\Frob_v|_A$ and decompose
\[
           r(\Frob_v)=c_v D_v,\qquad
             \det D_v=1,\qquad D_v^5=1_2 .
\]
Among the two determinant-one lifts of the given
projective element precisely one has order five.
Thus $c_v^2=\omega(g_v)$ and the scalar for the
$k$th power is $c_v^k$ if $5\nmid k$. Put
\[
        u_{v,k}=\tr D_v^k\in\{u_+,u_-\},\qquad
                 u_\pm=(-1\pm\sqrt5)/2\qquad(5\nmid k).
\]
Take one of the following conditions on $(g,c)$ with
$g\in G$, $c^2=\omega(g)$.
\begin{enumerate}
\item Require $\langle g\rangle=C$, for a fixed
cyclic subgroup $C\subseteq G$.
\item Require in addition $c\chi(g)=\epsilon$ for
a fixed sign $\epsilon$ and $\chi\in\widehat G$
satisfying $(\omega\chi^2)|_C=1$.
\end{enumerate}
A finite disjoint union of conditions is also allowed.
Denote the indicator by $f(g,c)$.

\begin{theorem}\label{thm:oriented}
Omit finitely many rational primes as specified below.
Suppose that for at least one $v\in\mathcal E$ outside
them and one $k\ge1$ prime to five,
$f(g_v^k,c_v^k)=1$. Then there exist
$\beta_f\in(1/2,1)$ and integers $a>0,b$ such that
the two limits
\begin{equation}\label{eq:orientation}
 L_\pm=\lim_{\lambda\downarrow0}\lambda
    \sum_{\substack{v\in\mathcal E,\ f_v=1\\
              f(g_v,c_v)=1,\ u_{v,1}=u_\pm}}
         \frac{\log q_v}{q_v^{\beta_f+\lambda}}
       =\frac{2a+b\pm\sqrt5 b}{20|G|}
\end{equation}
are both strictly positive. In particular
$L_+ L_-\ge1/(100|G|^2)$, and neither counting
function is $O(\sqrt X/\log X)$.
\end{theorem}

\begin{proof}
We first construct four comparisons of logarithmic
derivatives and verify their analytic properties.
For an automorphic sum or a finite representation
$T$, use $D(T)$ for the negative logarithmic derivative
of its finite standard product. A character twist
of a comparison below twists each term by the same
character. Write $\operatorname{Ad}$ for the adjoint,
that is the symmetric square divided by the determinant.
Use the following four differences.
\begin{align*}
 U&=D(\pi_0\boxtimes\widetilde\tau)-D(r'\otimes r^\vee),\\
 Z&=D(\operatorname{Ad}r')-D(\operatorname{Ad}\pi_0),\\
 V&=D(r\otimes\operatorname{Ad}r')-
                      D(\tau\boxtimes\operatorname{Ad}\pi_0),\\
 B&=D(\pi_0)-D(r').
\end{align*}

We verify their analytic status. The first tensor
product on the automorphic side is cuspidal by
\cite[Theorem M, p.~54]{RamSL2}. Neither factor
comes from a quadratic induction since each has
cuspidal adjoint. They are not twist equivalent since
the adjoints differ. Its central character is trivial
by the good roots, hence it is unitary. The degree-six
automorphic product is a sum of unitary cusps by
\cite[Theorem A, p.~838 and Theorem 5.1, p.~861]{KS}
applied to the cusps $\tau,\operatorname{Ad}\pi_0$
of degrees two and three. Both products have the
tensor roots at almost all places by these results.

We only use their standard functions. The analytic
properties preceding Lemma~\ref{lem:boundary} apply
to all the unitary cuspidal degrees here by
\cite[\S3.1, in particular (3.2)]{Thorner} and
\cite[\S2.1, p.~6]{Watt}, allowing the unitary
norm translation of each cusp.
The proof of that lemma applies unchanged to this
list. It uses the strict local exponent bound
$<1/2$ for a fixed finite list, the functional
equation and order bound, and the squared coefficient
estimate \eqref{eq:weightedL2}.

For the latter the
good roots here even have modulus one.
On the finite representation side we can use
integer linear combinations of Hecke derivatives,
with norm pullback for every twist as in
Theorem~\ref{thm:cyclic}. Here are explicit choices,
so that only good coefficients need be identified.
For $r'$ use Lemma~\ref{lem:a5} and for
$r'\otimes r^\vee$ the quotient $\zeta_H/\zeta_F$
above. For $r\otimes\operatorname{Ad}r'$ use the
induction of $\eta_5$ in
Proposition~\ref{prop:scalarzeros}. Indeed its
normalized traces are $6,0,0,1$ at orders $1,2,3,5$,
using $-uu'=1$ for the two fifth-root traces.
Finally $\operatorname{Ad}r'$ plus
$r'\otimes r^\vee$ plus $B_5$ from the proof of
Theorem~\ref{thm:smallreal} is induced from a
character of a subgroup of order five in $A_5$.
Its values are $12,0,0,u$, where $u$ is the
normalized trace of $r$ at order five, since
$-u'-1=u$. Take a line giving the sum $u$ on
the first inverse pair, as for $B_{12}$ in that
proof. Thus the derivatives have integral residues.

Omit two, all rational primes below the fixed bad
places in the comparison, and the rational primes
ramified in $F$, $A$, $W$ or any of the finitely
many fields used for these inductions. We may
include all bad places of the indicated automorphic
sums. These omissions are fixed before choosing a
prime power in the hypothesis.

\paragraph{The coefficients.}
At each remaining $v$, the coefficients of
$(\log q_v)q_v^{-kz}$ vanish in all four expressions
unless $v\in\mathcal E$ and $5\nmid k$, where $z$
denotes the complex variable. In the latter case
put $u=u_{v,k}$, $c=c_v^k$, $u'=-1-u$. The four
coefficients in the order $U,Z,V,B$ are
\begin{equation}\label{eq:fourcoeff}
                  d,\quad t,\quad cd,\quad ct,\qquad
                  d=2-u,\quad t=1+2u .
\end{equation}
Indeed the two traces at this power for $r,r'$ are
$cu,cu'$ and that for $\pi_0$ is $cu$. The adjoint
traces are $u^2-1=-u$ and $-u'$. Thus
$u^2-uu'=d$, $u-u'=t$ and $ut=d$. Twisting each
expression by $\theta\in\widehat G$ multiplies its
coefficient by $\theta(g_v^k)$.

The indicator of $\langle g\rangle=C$ is an
integral combination of subgroup indicators by
subtracting those for proper cyclic subgroups in
order of size. For a subgroup $D$ its indicator
times $|G|$ equals $|D|$ times the sum of the
characters trivial on $D$. In the second condition
multiply by $(1+\epsilon c\chi(g))/2$ on the
specified subgroup. It follows that there are
two combinations $D_f,T_f$ of twists of the four
expressions, with multipliers in
$(2|G|)^{-1}\Z$, giving the coefficients
\[
                   f(g_v^k,c_v^k)d,\qquad
                   f(g_v^k,c_v^k)t
\]
at the exceptional powers, and zero elsewhere
outside the omissions. In particular outside
the omitted primes $D_f$ has nonnegative coefficients.

\paragraph{An abscissa strictly above the centre.}
Let $\beta_f$ be the abscissa of convergence of
the good part of $D_f$, allowing $-\infty$.
It is at most one. If $\beta_f\le1/2$ then
the good part at $1/2+\lambda$ is $O(1/\lambda)$
by meromorphy and at most simple poles, since the
omitted local derivatives are regular on this
closed half-plane by the strict local bounds.

Take any even Dirichlet character $\nu$ and twist
all constituents of $D_f$ by its norm pullback,
writing $D_{f,\nu}$ for the result. This alters
the exceptional coefficients at primes away from
the conductor only by the factor $\nu(q_v^k)$.
The difference $D_f-D_{f,\nu}$ satisfies the
hypotheses of Lemma~\ref{lem:boundary}. In fact
the gamma factors agree in pairs, and in the
absolute sum in \eqref{eq:boundary} the good
terms contribute at most twice the good part of $D_f$
by positivity. At any additional omitted place
the strict local bound gives a convergent series
already at $1/2$. Hence $D_f=D_{f,\nu}$.

Now take the integer $n=q_v^k$ in the hypothesis,
a power of a non-omitted rational prime. Choose a
prime $l>n+1$ avoiding the omissions. There exists
an even character modulo $l$ nontrivial on $n$,
since $n\not\equiv\pm1\bmod l$ and characters
separate the elements of
$(\Z/l)^\times/\{\pm1\}$. All contributions to
the coefficient at $n$ are multiplied by the same
factor $\nu(n)\ne1$. Their sum is strictly positive
for $D_f$, which contradicts equality of the
Dirichlet series. This proves $\beta_f>1/2$.

The positive-series argument in
Proposition~\ref{prop:realzeros} now gives a pole
of $D_f$ at $\beta_f$ with positive residue.
Moreover the good part is bounded above for real
$z>1$ by that of $U$, bounded as $z\downarrow1$
by the last paragraph of
Theorem~\ref{thm:splitrecognition}. Thus $\beta_f<1$.

\paragraph{Separating the two classes.}
The series for $T_f$ converges absolutely to
the right of $\beta_f$ by \eqref{eq:fourcoeff},
since $d$ is bounded below by a positive constant.
Write the residues of $D_f,T_f$ there at $\beta_f$
as $a/(2|G|)$ and $b/(2|G|)$ for integers $a>0$
and $b$, including zero at a regular point.
All terms of absolute prime exponent $f_vk\ge2$
are absolutely summable at $\beta_f$ by bounded
coefficients and $2\beta_f>1$. Consequently the
two sums in \eqref{eq:orientation}, after the
indicated multiplication by $\lambda$, converge
by the invertible linear system
\[
 (2-u_+)L_++(2-u_-)L_-=\frac{a}{2|G|},\qquad
 \sqrt5(L_+-L_-)=\frac b{2|G|}.
\]
Its solution is \eqref{eq:orientation}. Each limit
is nonnegative. Neither vanishes, since irrationality
of $\sqrt5$ would give $b=a=0$. The product bound
follows since $(2a+b)^2-5b^2=4(a^2+ab-b^2)$ is a positive
multiple of four.
The counting consequence follows by partial summation.
\end{proof}

\begin{corollary}\label{cor:fiveforcing}
In the second alternative of
Theorem~\ref{thm:splitrecognition} take any $E/F$
obtained by a tower of cyclic extensions, with
$5\nmid[E:F]$. Then at some $\beta_E\in(1/2,1)$
\[
    \ord_{\beta_E}\zeta_{HE}>\ord_{\beta_E}\zeta_E,
       \qquad
    \ord_{\beta_E}\zeta_{PE}\ge4+\ord_{\beta_E}\zeta_E .
\]
For each of the two values $u_\pm$ the count of
$v\in\mathcal E$ of absolute degree one, of norm
at most $X$, with
\[
       R_E(v)>0,\qquad u_{v,1}=u_\pm
\]
is not $O(\sqrt X/\log X)$. If $F_\omega\subseteq E$
this is true even requiring $c_v=1$, i.e.\ the
matrix $r(\Frob_v)$ itself has order five.

Consequently, under the hypotheses of
Theorem~\ref{thm:splitrecognition}, to certify that
its $\pi_0$ matches $r'$ it suffices to find one
such $E$ and one of the two values for which the count
is $O(\sqrt X/\log X)$, counting good places with
the pair of $\pi_0$ equal to that of $r$ at projective
order five. When $E/F$ is Galois, $R_E(v)>0$ simply
means that $v$ splits completely in $E$, outside
ramified primes.
\end{corollary}

\begin{proof}
Refine the tower into cyclic steps of prime degree.
By the proof of Theorem~\ref{thm:moving}, $\pi_0$
and $\tau$ stay cuspidal with no solvable match.
The images of $r$ and $r'$ retain their full common
commutator group on restriction. Indeed at each step
the new image is normal with cyclic quotient, so
contains the preceding commutator subgroup, which
is perfect. In particular $PE/E$ still has group
$A_5$ and $HE$ is the corresponding quintic field.
The match of $\tau$ with $r$ persists by cyclic
base change, and the companion formula is unchanged.

The base change of $\pi_0$ agrees with $r'|_{G_E}$
in density one. Indeed primes of higher relative
degree have density zero, while each downstairs
exception gives at most $[E:F]$ degree-one primes
of the same norm. But there are infinitely many
exceptions upstairs. Outside the finite bad set,
above each $v\in\mathcal E$ some residue degree
is prime to five, since their sum is $[E:F]$.
Taking this power leaves the two pairs different
and of projective order five. Thus a match upstairs
would have to be $r'|_{G_E}$ by Chebotarev but
could not give almost-everywhere equality.
The two comparisons in the last paragraphs of
Theorem~\ref{thm:splitrecognition} therefore apply
directly over $E$, without any new twist. In detail,
the adjoint traces of the two cusps differ on a set
of positive density by comparison
with $r'$ on projective five-cycles. The untwisted
positive series for the two cusps and $HE/E$ thus
gives the asserted zeros exactly as there.

Use Theorem~\ref{thm:oriented} over $E$, taking
$A=EF_\omega$ and the union of all first conditions.
When $F_\omega\subseteq E$ use the second condition with
trivial character and positive sign, since squaring
at any non-omitted exceptional prime meets this condition.
The resulting lower bounds on the counts upstairs
give the assertion downstairs. An upstairs prime
of absolute degree one has both lower degrees one,
with unchanged Frobenius pair and the same scalar,
and there are at most $[E:F]$ primes over each $v$.

The sufficient condition thus excludes the second
alternative. It also excludes a match with $r$.
Indeed over $E$ the commutator subgroup just found
contains order-five lifts of both classes, so
Chebotarev supplies a positive density of each
among the upstairs primes. Removing primes of
higher absolute degree and passing downstairs
again contradicts the counting bound. This proves
the corollary.
\end{proof}

\subsection{Exceptional primes in individual Frobenius classes}
\label{ssec:meta}
\sectionopening{In this subsection, we refine the count to individual Frobenius classes. Theorem~\ref{thm:meta} relates their positive limiting masses at a common exponent $\beta_{\mathcal O}$ by algebraic conjugacy.}

We can require an exact Frobenius class in a
possibly nonabelian auxiliary quotient, with an
exact scalar and a specified one of the two trace
values. The rationality of the previous residues
is then replaced by cyclotomic conjugacy.

Suppose again that the second alternative of
Theorem~\ref{thm:splitrecognition} holds.
Let $A/F$ be finite Galois containing $F_\omega$,
and suppose $G=\Gal(A/F)$ is metabelian, so its
commutator subgroup is abelian. Write $g_v$ for a
representative of the Frobenius class in $G$.
Consider triples
\[
    z=([g],c,\epsilon),\qquad c^2=\omega(g),\qquad
                        \epsilon\in\{+1,-1\},
\]
where brackets denote conjugacy classes. For a prime
$v\in\mathcal E$ and a positive integer $k$ prime
to five, say that $(v,k)$ gives $z$ if
\[
    [g_v^k]=[g],\qquad c_v^k=c,\qquad
                    u_{v,k}=u_\epsilon .
\]
Here and below omit finitely many rational primes
covering ramification and the exceptions to each
of the good factor identities used below. Put
$M=10|G|$. For $(t,M)=1$ write
\[
 z^t=([g^t],c^t,\epsilon\,\chi_5(t)),\qquad
 \chi_5(t)=\begin{cases}
     1&t\equiv\pm1\bmod 5,\\
    -1&t\equiv\pm2\bmod 5 .
 \end{cases}
\]
Write $\mathcal O$ for the orbit of $z$ under
this action of $(\Z/M)^\times$.

\begin{theorem}\label{thm:meta}
If one $(v,k)$ gives $z$, there is a common
$\beta_{\mathcal O}\in(1/2,1)$ such that for every
$w\in\mathcal O$ the limit
\[
 m_w=\lim_{\lambda\downarrow0}\lambda
       \sum_{\substack{v\in\mathcal E,\ f_v=1\\
                              (v,1)\ {\rm gives}\ w}}
         \frac{\log q_v}{q_v^{\beta_{\mathcal O}+\lambda}}
\]
exists and is strictly positive. The numbers
$10|Z_G(g)|m_w$ are conjugate algebraic integers,
where $Z_G(g)$ is the centralizer. In particular
\[
           \prod_{w\in\mathcal O}m_w
                  \ \ge\ (10|Z_G(g)|)^{-|\mathcal O|}.
\]
If $5\nmid\ord(g)$, both trace choices occur at
this same exponent with $[g]$ and $c$ fixed.

The assertion holds more generally if every
irreducible character of $G$ is induced from a line
on a subgroup $J$ for which $A^J/F$ is obtainable
by a tower of cyclic extensions.
\end{theorem}

\begin{proof}
We first justify the last hypothesis for metabelian groups.

In a unitary irreducible representation of $G$
choose a nonzero simultaneous eigenspace $V_\theta$
for $G'=[G,G]$. Write $B$ for the stabilizer
of $\theta$, which contains $G'$ and preserves
$V_\theta$. On this space the commutators in $B$
are scalar. In the image of $B$ on $V_\theta$
choose a maximal abelian subgroup. It contains
the scalar elements of this image, and its preimage
$J\subseteq B$ contains $G'$. Thus $J$ is normal
in $G$ with abelian quotient.

Choose a common eigenvector in $V_\theta$ for $J$,
of character $\xi$. Its character stabilizer in $G$
is precisely $J$. Indeed such a stabilizer element
lies in $B$ by restriction to $G'$. Its commutators
with $J$ act trivially on the chosen vector by
invariance of $\xi$, and hence trivially on all of
$V_\theta$ by scalarity. Thus its image centralizes
the maximal abelian subgroup and belongs to that
subgroup by maximality. The translates of the
eigenline by representatives of $G/J$ have distinct
characters on $J$. They are independent by
orthogonality and span by irreducibility. This is
the induced representation of $\xi$. Since $G/J$
is abelian, $A^J/F$ admits the required tower.

\paragraph{Applying the four comparisons upstairs.}
For each irreducible character $\varrho$ of $G$
fix an expression $\varrho=\Ind_J^G\xi$ as in the
last assertion, and write $D=A^J$. Over $D$ form
the four comparisons of
Theorem~\ref{thm:oriented}, using the cyclic
base changes of $\pi_0,\tau$ and the restrictions of
$r',r$. Twist every term over $D$ by $\xi$ as
a character of $G_D$ through $J$. Call the resulting
logarithmic derivatives $U_\varrho,Z_\varrho,
V_\varrho,B_\varrho$, using the same integer sums
of Hecke derivatives on the finite side. All
expressions are linear combinations of negative
logarithmic derivatives.

The hypotheses on the cusps used for the four
comparisons still hold by the tower argument in
Corollary~\ref{cor:fiveforcing}. The degree of the
tower need not be prime to five here. This restriction
was used only to guarantee infinitely many exceptions
upstairs. Whether or not exceptions remain, agreement
of the first cusp with the companion in density
one is enough to distinguish the adjoints, since
the projective image is still $A_5$. There are only
finitely many fields and lifts for this fixed $A$,
so we fix all omissions simultaneously.

By the coset calculation of Proposition~\ref{prop:recur}
the good coefficients over $F$ at $(v,k)$ are
exactly \eqref{eq:fourcoeff} multiplied by
$\varrho(g_v^k)$, and zero elsewhere. Indeed for
each residue degree $l$ dividing $k$, taking the
$(k/l)$th power of the upstairs roots gives the
$k$th powers downstairs. The factor $l$ in the
logarithm of the norm counts the fixed cosets in
that cycle. This also gives the twist rule by
a Dirichlet character pulled back by norms.

\paragraph{Choosing a triple.}
Put $h=\sqrt5$, $a_\epsilon=(1+\epsilon h)/2$
and take the combination
\[
\begin{split}
 \mathcal P_z=\frac{1}{10|Z_G(g)|}
 \sum_\varrho\overline{\varrho(g)}
 \big(&U_\varrho+a_\epsilon Z_\varrho\\
    &+c^{-1}(V_\varrho+a_\epsilon B_\varrho)\big).
\end{split}
\]
Its coefficients at good powers, with the logarithm
of the norm suppressed, are exactly the indicator
of giving $z$. Indeed character orthogonality gives
the conjugacy indicator after division by $|Z_G(g)|$.
On this class $1+c_v^k/c$ picks out the scalar with
a factor two. Finally $d+a_\epsilon t$ in
\eqref{eq:fourcoeff} is $(5+\epsilon ht)/2$,
five or zero according to the trace.

The proof of Theorem~\ref{thm:oriented} for the
positive series applies to $\mathcal P_z$. It uses
Lemma~\ref{lem:boundary} with complex coefficients,
which is why the full reflection argument in that
lemma is useful. At one the good series is bounded
as before, since each nonzero coefficient of $U$
there has weight $d=2-u\ge1$. Thus one non-omitted
power giving $z$ forces a real pole of strictly
positive residue at the abscissa $\beta_z\in(1/2,1)$.
Every $w=z^t$ in the orbit is also given by a
good power. Use a positive representative $t$
and $(v,kt)$, since powering by $t$ interchanges
the two inverse pairs of primitive fifth roots
just when $\chi_5(t)=-1$.

\paragraph{Conjugacy of the residues.}
Write $\zeta$ for a primitive $M$th root of unity.
The entries $c$, $\overline{\varrho(g)}$ and $h$
belong to $\Z[\zeta]$. This follows from $c^{2|G|}=1$,
the eigenvalues of elements of $G$, and
$h=1+2(\zeta_5+\zeta_5^{-1})$ for
$\zeta_5=\exp(2\pi i/5)$. Thus $a_\epsilon$
also belongs to $\Z[\zeta]$. The automorphism taking
$\zeta$ to $\zeta^t$ takes $h$ to $\chi_5(t)h$.
To see that it exists, let $l\nmid M$ be prime and let $f,g$ be the monic minimal polynomials
of $\zeta,\zeta^l$. If different, their product
divides $X^M-1$ over $\Z$. Yet $f\mid g(X^l)$,
so modulo $l$ we have $\bar f\mid\bar g^l$,
contradicting squarefreeness of $X^M-1$ there.
Composition proves the assertion for all $t$,
and these are all the embeddings, by primitivity.

At any fixed real $\beta>1/2$, the residues of
the individual derivatives for each $\varrho$
are integers, without any assertion that their
zeros are algebraic. Thus $10|Z_G(g)|$ times
the residue of $\mathcal P_z$ belongs to
$\Z[\zeta]$. Applying the automorphism just
described gives the corresponding multiple of
the residue of $\mathcal P_{z^t}$ at that same
point. Indeed $\varrho(g)$ is taken to
$\varrho(g^t)$, and the centralizers agree.
Nonzero residue at $\beta_z$ thus forces
$\beta_{z^t}\ge\beta_z$ by absolute convergence
to the right of the abscissa. Applying the
inverse proves equality.

Take this common abscissa as $\beta_{\mathcal O}$.
Terms with $f_vk\ge2$ are regular there as in
Theorem~\ref{thm:oriented}, so the positive residues
are exactly the asserted limits. Their indicated
multiples have product at least one. Indeed the
product over all embeddings of the first multiple
is a positive integer, being the determinant of
multiplication on the free integer module
$\Z[\zeta]$. The power basis and diagonalization
by evaluation at the distinct conjugates give this
formula. Each orbit entry occurs with the same
multiplicity in that product. Finally if
$5\nmid\ord(g)$ then $5\nmid\ord(c)$.
Choose $t$ congruent to one modulo the largest
divisor of $M$ prime to five and to two modulo
the full power of five dividing $M$. This preserves
$[g]$ and $c$ and exchanges the trace choices.
\end{proof}

\subsection{Exact local data on arbitrarily long blocks}
\label{ssec:blocks}
\sectionopening{In this subsection, we construct abstract prime data with exact local agreement on arbitrarily long blocks. Theorem~\ref{thm:blocks} concerns the quantifier over intervals and makes no assertion of automorphy.}

Here we examine the quantifier over intervals. We can even
require that every fixed prime eventually have the correct
Frobenius class in the successive fields and that the
fields have the predicted nonsolvable group. The data
in this example are abstract. No automorphic form is asserted
to have these eigenvalues.

Let $J\subset\mathrm{SU}(2)$ be the binary icosahedral
group, with its map to $A_5$ fixed. Put
\[
 K=G_\Q\times J,\qquad \operatorname{pr}_1(g,h)=g,\qquad \rho(g,h)=h.
\]
Use the intervals $I_j$ of \S\ref{ssec:overlap} over
$\Q$. A block is a finite sequence of consecutive $I_j$.

\begin{theorem}\label{thm:blocks}
Let $B(j)\to\infty$ be any positive function of the
index. There are pairs $F_p=(g_p,h_p)$ for the primes
outside a finite set with $g_p$ a lift of arithmetic
Frobenius. They have the following properties.
\begin{enumerate}
\item They satisfy \textup{(L2)}, also for natural prime
averages. The pairs $(b_p,d_p)=(\tr h_p,1)$ satisfy
\eqref{eq:fivemoduli}. No continuous finite-image
representation of $G_\Q$ gives even the traces outside
a set of Dirichlet density zero.
\item The intervals from some point on can be partitioned
into blocks, starting at indices $n_i$ with
$n_{i+1}/n_i\to\infty$. There are surjections
$r_i:G_\Q\to J$ cutting out mutually linearly disjoint
Galois extensions. Each $r_i$ takes complex conjugation to
$-I$. At all primes with prescribed pairs in block $i$, $r_i$ is unramified
and $r_i(g_p)$ is conjugate to $h_p$. For each fixed
prime $p$ with a prescribed pair these same assertions hold for all
sufficiently large $i$.
\item For every continuous transitive action of $K$ on
a finite set, in every sufficiently late block $i$ there
is a single monic irreducible integral polynomial of
degree the size of the set and height at most $B(n_i)$.
At every prime of this block its reduction is separable
and its factor degrees are the cycle lengths of $F_p$.
The polynomials in any finite list of such actions can
be taken from the same Galois extension, with the
actions and maps between them preserved.
\end{enumerate}
In particular for $A=\{p:b_p=2\}$ the condition $\mathrm R(120)$
holds without exceptions. The degree can be exactly
$120$, with Galois root field of group $J$. For the
same degree the overlap estimate \eqref{eq:jointcover}
holds with $\epsilon_j\to0$ off a set of indices
of natural density zero. For the indicated polynomials
the joint proportion at the omitted indices $n_i-1$
is $120^{-2}+o(1)$.
\end{theorem}

We first construct the fields, making the local
compatibility in the second assertion explicit.
The family uses Mestre's construction by a rational
function with square derivative
\cite[\S2, pp.~319--320]{Mestre}. We give an elementary
specialization and lifting argument to keep track of
both conjugacy classes above either class of five-cycles.

\begin{lemma}\label{lem:masterfields}
For integral parameters $t$ let
\[
 \begin{split}
 D(X)&=(X^2-9)(X^2-1),\\
 u(X)&=\frac{X(169X^4-5850X^2+18225)}{169D(X)},\\
 f_t(X)&=D(X)(u(X)-t).
 \end{split}
\]
Outside a fixed finite set $S$ call a residue $t\bmod p$
good if $f_t$ is separable modulo $p$. At least one such
residue exists at each $p\notin S$. Given finitely many
prescribed good residues and a finite Galois extension
$M/\Q$, there is a parameter with those residues giving
a Galois extension $L_t/\Q$ of group $J$, disjoint from
$M$, with projective field the splitting field of $f_t$
and complex conjugation $-I$. At every good residue
the resulting representation is unramified. Its
Frobenius conjugacy class depends only on $p$ and the
residue of $t$ there.
\end{lemma}

\begin{proof}
For $a=3,1$ put $c_3=36/13$, $c_1=-28/13$ and
$c_{-a}=-c_a$. Summing over all four poles gives
\[
 u(X)=X-\sum_a\frac{c_a^2}{X-a},\qquad
 v(X)=1+\sum_a\frac{c_a}{X-a}
       =\frac{13X^4+30X^2+405}{13D(X)},\qquad
 u'(X)=v(X)^2 .
\]
These identities follow by clearing denominators.
Between consecutive poles, including the two exterior
intervals, $u$ is strictly increasing from $-\infty$ to
$+\infty$. In particular $f_t$ has five distinct real
roots. Write $C=13X^4+30X^2+405$. It has four simple
roots disjoint from the poles, as seen from the quadratic
in $X^2$. Exclude primes at most $13$ and those dividing
the discriminant of $C$ or its resultant with $D$.
For the remaining primes all poles are simple with unit
residue. A multiple root of $f_t$ must be a zero of
$C$ and has multiplicity three by the derivative identity.
Thus at most four parameter residues are excluded at
any such prime.

If $x$ is a root, form the row
\[
                \frac{1}{v(x)}
                    \left(1,\Big(\frac{c_a}{x-a}\Big)_a\right)
\]
in a fixed column order. Its squared length is one
since $u'(x)=v(x)^2$. The inner product of two distinct
rows vanishes by taking the divided difference of $u$.
Order the five roots so that the resulting orthogonal
matrix $B$ has determinant one. Its entries belong
to the splitting field $P_t$ and are permuted by rows.
Thus $\Gal(P_t/\Q)\subseteq A_5$, with the identification
independent up to inner conjugacy of the chosen ordering.

Impose $t\equiv1\bmod11$. The reduction is
$X^5-X^4+6X^3-X^2+5X+2$. Its values in order at
$0,\ldots,10$ are $2,1,6,2,3,7,6,7,9,2,10$ modulo
eleven. With no linear factor it is separable and
either irreducible or of type $2+3$. The latter gives
an odd Frobenius, impossible in $A_5$. Thus $f_t$
is irreducible.

Choose a prime $q$ outside $S$, the prescribed primes
and those ramifying in $M$, with $C(b)\equiv0\bmod q$
for some integer $b$. Indeed, if all prime divisors
of the values of $C$ belonged to a finite set with
product $R$, then $C(405Rn)/405$ would be an integer
congruent to one modulo $R$ and unbounded. Require
$t\equiv u(b)\bmod q$ but $t\not\equiv u(b)\bmod q^2$.
All requirements can be achieved simultaneously by
the Chinese remainder theorem. In $f_t(b+Y)$ the
constant term has valuation one at $q$, the next
two coefficients have valuation at least one, and
the cubic coefficient is a unit.

The roots are
integral there and three reduce to $b$. For each
corresponding $Y$ the valuation must be $1/3$.
Indeed the constant or cubic term alone would have
the smallest valuation if it were larger or smaller,
respectively. Hence $P_t$ ramifies with index divisible
by three. Transitivity gives a factor five in the group
order. A subgroup of $A_5$ of order fifteen would be
contained in the normalizer of its unique Sylow five
subgroup, of order ten in $A_5$. An index two subgroup
is excluded by generation by three-cycles. Thus the
projective group is $A_5$.

We apply the determinant argument
of Proposition~\ref{prop:1951}. For diagonal sign
matrices $E$ with determinant one put
$\gamma_E=\det(I+BE)$. Expanding in principal minors
shows that their sum is $16(1+\det B)=32$. Each
nonzero value is totally positive by orthogonality.
Use any nonzero one and put
\[
                         L_t=P_t(\sqrt{-\gamma_E}).
\]
All choices give the same field. Indeed the proof of
Proposition~\ref{prop:1951} for $BE$ shows that ratios
of nonzero determinants for even row sign changes are
squares by skew symmetry. Transposing gives the same
for column changes. The double transposition calculation
there applies to $BE$ since it is orthogonal and the
Galois action permutes its rows. Thus $L_t/\Q$ is
Galois, and the lifts of double transpositions square
to the central involution. Lift the same generating
pair in the fixed $J$. Its first lift squares to
$-I$, and adjusting the signs as in the presentation
in that proof gives the same cube and fifth-power
relations. Both groups have order $120$, so this
identifies them compatibly with the projections to
$A_5$, with complex conjugation $-I$. Any two such identifications for a
fixed ordering differ by a character $A_5\to\{\pm1\}$,
necessarily trivial. Changing the ordering by an even
permutation does not change the field since the row
permutation is Galois and the field is normal. It
changes the identification only by inner conjugacy.

The only proper nontrivial normal subgroup of $J$ is
the center. Indeed the image of any normal subgroup is
normal in the simple group $A_5$, and a subgroup
surjecting onto $A_5$ contains the center by squaring
a lift of an involution. Since $M$ is unramified at $q$
it does not contain $P_t$, so $M\cap L_t=\Q$.

At a good residue the roots reduce distinctly, hence the
projective field is unramified there. The matrix $B$
is integral locally since $D(x)$ and $v(x)$ are units.
Some $\gamma_E$ is a unit by the sum formula, so the
quadratic extension is unramified too. Reduce at a
prime above $p$. Order the residual roots in
$\overline{\mathbf F}_p$ by the rule $\det B=1$.
It is possible to lift any such order, since $1,-1$
remain distinct. The permutation given by $p$-th
power supplies the actual $A_5$ class, including
the distinction between the two classes of five-cycles.
If its order $e$ is odd, the two lifts differ in their
$e$-th powers. This central sign is determined by
whether $-\gamma_E$ is a square in $\mathbf F_{p^e}$,
by the action of $p^e$-th power on its two square
roots. The same choice of unit determinant can be
made for every specialization with that ordered
reduction. In the other case $e=2$, and the two lifts
are conjugate. Indeed lifts of distinct involutions
in a four-group anticommute, since both and their
product square to $-I$. These rules prove the claimed
independence of the specialization.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:blocks}]
Take finite Galois extensions $M_i/\Q$, increasing
with union $\overline\Q$. Use an initial parameter
$t_0$ from Lemma~\ref{lem:masterfields}. Omit the
primes in $S$ and the finitely many additional primes
of bad reduction of $f_{t_0}$. We construct $t_i$ and
$n_i$ successively. At stage $i$ the parameters through
$i-1$ and starting indices through $n_{i-1}$ are known,
with the initial parameter used until the first block.
Require $n_k\ge k+4$ for $k\ge1$. For each such prime
$p\le i$ impose on $t_i$ the residue of the parameter
of its block, using $t_{i-1}$ for the block still in
progress. The subsequent choice $n_i\ge i+4$ places
these primes before block $i$ since $\log i<(i+4)/4$.
Each residue is good by the construction below. Enlarge
$M_i$ by all earlier $L_{t_k}$, carrying this enlargement
forward to later $M_j$. Apply the lemma with $M=M_i$.
Write $r_i$ for the resulting
representation. In particular
\[
 \Gal(M_iL_{t_i}/\Q)
         =\Gal(M_i/\Q)\times J=:U_i .
\]

For each subgroup of $U_i$ choose an integral primitive
element of its fixed field. Take $n_i$ so large that
$B(j)$ for $j\ge n_i$ exceeds the heights of all these
minimal polynomials and that the primes in every
$I_j$, $j\ge n_i$, avoid their discriminants, ramification
in the compositum and bad reduction of $f_{t_i}$. Require
also $n_i\ge i+4$ and $n_i\ge(i+1)n_{i-1}$ when $i>1$.
Finally, subdivide each $I_j$ into $i$ equal parts in
the logarithmic variable. Require in every part for
$j\ge n_i$ that the sum over classes of $U_i$ of the
absolute differences between Frobenius proportions
and group proportions be less than $1/i$. This is
possible by \cite[Theorem 1.1]{TZ} applied to the
fixed extension at the endpoints, with fixed
logarithmic length $1/(4i)$.

In block $i$, from $I_{n_i}$ through $I_{n_{i+1}-1}$,
set $h_p=r_i(g_p)$, with the analogous assignment in
the initial segment. The good residues imposed above
now give the claim at every fixed prime with a prescribed pair.
A fixed transitive action factors through $U_i$ for
all large $i$ by continuity and the exhaustion. The
polynomial attached to a point stabilizer has the
desired property since its roots are the corresponding
cosets and reduction identifies Frobenius cycles with
irreducible factors. This identification is one of
$U_i$-sets before reduction. Hence maps between any
finite list of the actions are preserved as well.

For any class function through a fixed $U_k$, each
complete part of $I_j$ in block $i\ge k$ has mean
differing from the Haar mean by at most the supremum
norm of the function divided by $i$. Here the projection $U_i\to U_k$ uses
restriction in the first coordinate and the identity
in the second. The final incomplete part up to $X$
has $o(X/\log X)$ primes by the prime number theorem,
since its lower endpoint is at least $Xe^{-1/(4i)}$.
This proves natural equidistribution, and the same
calculation with weights $p^{-\sigma}$ gives
\textup{(L2)} since their ratio within each part is
at most $e^{1/(2i)}$ for $1<\sigma<2$. The total
weight tends to infinity by Lemma~\ref{lem:means}.
Averaging continuous class functions over the kernels
of $K\to U_k$ approximates them uniformly by uniform
continuity, proving both statements in full.

The five moduli follow from the traces of $J$ in
Proposition~\ref{prop:1951}. If a representation $r$
as in the first assertion gave the traces, then the
Haar integral of $|\tr h-\tr r(g)|^2$ would vanish.
This is impossible since $h$ ranges independently
over a group containing both $I$ and $-I$.

Finally take the regular action of $J$. Its polynomial
has $120$ roots exactly at primes of the block with
$h_p=I$, equivalently $b_p=2$. Their proportion in
$I_j$ tends to $1/120$ as $j\to\infty$. Choose the same polynomial
at all indices in a block. At $j=n_i-1$ the new
block involves both $r_{i-1}$ and $r_i$ since $M_i$
contains $L_{t_{i-1}}$, and both polynomials have
good reduction. The fields are disjoint. The joint
proportion on $I_{n_i}$ is therefore $1/120^2+o(1)$.
These indices have natural density zero. At all
other indices the joint proportion tends to $1/120$.
For $\mathrm R(120)$ take an interval strictly
inside a sufficiently late block, with the height
admissible. To see this for arbitrarily large prescribed
$\kappa$, we may and do impose the further bound
$H\le n_i$ on the finite list of polynomials when
choosing $n_i$. This completes the proof.
\end{proof}

The moving fields have ramification at new primes,
which we can take tending to infinity. Thus fixed-prime
agreement in this construction gives no uniform bound
on the conductors. The result does not supply the
mixed estimates of Proposition~\ref{prop:jointroot}.

\subsection{What overlap alone cannot determine}\label{ssec:drift}
\sectionopening{In this subsection, we allow the degrees of the polynomials to tend to infinity. Theorem~\ref{thm:drift} constructs data on $G_F\times J$ illustrating the limitation of overlap alone.}

We show why the degree condition matters even with
genuine irreducible polynomials and a projection to
the full absolute Galois group. This result concerns
prescribed data. It makes no assertion that the
prescribed traces are automorphic.

\begin{theorem}\label{thm:drift}
Let $F$ be any number field and let $J\subset\mathrm U(2)$
be finite of order $m>1$. Take
\[
   K=G_F\times J,\qquad p(g,h)=g,\qquad \rho(g,h)=h.
\]
One can choose $F_v=(g_v,h_v)$ with $g_v$ a lift of
arithmetic Frobenius, satisfying \textup{(L2)} even
with natural prime averages,
irreducible integral polynomials $f_j$ over $F$ of
degrees tending to infinity such that the following
hold.
\begin{enumerate}
\item With $b_v=\tr h_v$, $d_v=\det h_v$ and
$A=\{v:b_v=2\}$, condition \eqref{eq:jointcover}
holds with $\epsilon_j\to0$.
\item The splitting groups are solvable. Both
the degree $d_j$ and $\log H(f_j)$ can be required
eventually to lie below any prescribed bound tending to infinity,
in particular as in \eqref{eq:smallroot}.
\item No continuous finite-image representation
of $G_F$ gives the traces outside a set of Dirichlet
density zero.
\end{enumerate}
In particular one may take $J$ to be the binary
icosahedral group. The local determinants are then
one and the five moduli \eqref{eq:fivemoduli} hold.
\end{theorem}

\begin{proof}
The last obstruction follows at once from \textup{(L2)}.
For any putative representation $r$, the integral of
$|\tr h-\tr r(g)|^2$ would vanish, yet $\tr h$ is
nonconstant since trace two characterizes the identity
in $\mathrm U(2)$. For the binary icosahedral group
the determinant and moduli assertions follow from
the matrix model above and the orders $1,2,3,5$ in
$A_5$. We construct the data.

\paragraph{The required sequence of permutation characters.}
First work with finite quotients of a profinite group
$\Gamma$ with Haar probability. We shall construct
transitive finite actions with fixed-point counts
$T_i$ and sets $B_i=\{T_i\ge m\}$ such that
\begin{equation}\label{eq:drift}
   \Pr(B_i)\longrightarrow 1/m,\qquad
   \Pr(B_i\mathbin{\triangle} B_{i+1})\longrightarrow0.
\end{equation}
Each $B_i$ will eventually be independent of any
fixed initial finite quotient, in the sense that
$\Pr(B_i\cap C)=\Pr(B_i)\Pr(C)$ for each cylinder
$C$ and all sufficiently large $i$ depending on $C$.
In particular $m\mathbf1_{B_i}$ tends weakly to one
against continuous functions. Also
$\|T_i-m\mathbf1_{B_i}\|_1=1-m\Pr(B_i)\to0$
by transitivity. The group will be an inverse limit
formed by successive split extensions with finite
abelian kernels.

Choose primes $p_n\in[2^n,2^{n+1})$ for all large
$n$. We shall also take auxiliary primes in similar
intervals, using the prime number theorem as in
\cite[Theorem 1.1]{TZ} (sum the classes of a fixed
quadratic field over $\Q$). At stage $n$ take an
independent uniform vector $u_n\in\mathbb F_{p_n}^2$,
an additive group coordinate. For each of its $p_n+1$
lines through zero fix a linear form with this kernel.
For $u_n\ne0$ exactly one of the forms vanishes.
We use the following comparisons.
\begin{itemize}
\item At a single stage choose one line. The comparison
succeeds if its linear form vanishes.
\item At consecutive stages $n,n+1$ choose a pair of
lines, one at each stage. The comparison succeeds if both
forms vanish.
\end{itemize}
For every one of these comparisons we construct an action,
with extra independent coordinates given the vectors.

\paragraph{An action for one comparison.}
Write $p=p_n$, and let $a$ index the one or two
stages in the comparison, with primes $p_a$ and values
$k_a\in\mathbb F_{p_a}$ of the chosen forms.
Take a prime $p^4<R<2p^4$, and put
\[
 X=\prod_a\mathbb F_{R^{p_a}},\qquad
 S_a=\frac{R^{p_a}-1}{R-1},\qquad N=R\prod_a S_a.
\]
Choose a permutation $h$ of $X$ acting separately
on its factors by
\[
              h_a(x)=c_a x^{R^{k_a}}+b_a.
\]
Here $c_a$ is uniform in the norm-one subgroup over
$\mathbb F_R$, of size $S_a$, and $b_a$ is uniform
in $\mathbb F_{R^{p_a}}$. Exponents of Frobenius
are read modulo the extension degree. All extra
coordinates are independent, also between comparisons.

For each prime factor $\ell$ of $m$, repeated with
multiplicity, form an independent affine action
conditional on $h$ on the additive space
$W_\ell=\mathbb F_{\ell^N}^{\,X}$, given by
\begin{equation}\label{eq:driftaffine}
      w\longmapsto Lw+t,\qquad
      (Lw)_{h(x)}=\beta_x w_x^{\ell^\kappa}.
\end{equation}
Choose $\kappa$ uniformly modulo $N$, the $\beta_x$
uniformly in the norm-one subgroup over $\mathbb F_\ell$
and $t$ uniformly in $W_\ell$. The associated action is
on the product of these spaces over the prime factors.
In particular it includes all translations. The
finite fields used here may be constructed as the
roots of $Y^{q^d}-Y$ in an algebraic closure of
$\mathbb F_q$, for $q$ prime. The roots are distinct
by differentiation and closed under field operations.
Their nonzero group is cyclic since in a finite abelian
group the exponent is attained by some element
(multiply elements of maximal prime-power orders),
and a polynomial has at most its degree many roots.
Thus the norm, given by the power $(q^d-1)/(q-1)$,
has the asserted kernel size.

These choices are independent coordinates for
uniform elements of finite groups. Start with the
additive parameters $u_n$. For each comparison adjoin the
groups of the $c_a$ by semidirect product, with
$u_a$ acting by the indicated Frobenius, then the
additive groups of the $b_a$ acted on by the resulting
linear maps. This gives $h$ by composition. Adjoin
each $\kappa$ by direct product. Adjoin the product
of the norm-one groups indexed by $X$, with the action
permuting coordinates by $h$ and raising scalars to
the power $\ell^\kappa$. These are the diagonal
multipliers in \eqref{eq:driftaffine} (indexing before
or after $h$ only permutes their uniform coordinates).

Finally adjoin $W_\ell$ by the linear action $L$.
Each new kernel is abelian and the projection splits.
Do this for each single stage and each adjacent pair
as soon as the stage vectors needed are present,
letting the other coordinates act trivially on new
kernels. Taking the inverse limit gives $\Gamma$.
The description of the uniform law follows since
a semidirect product is a product of sets in these
coordinates. Every product of distinct associated actions
is transitive by the independent translations.

\paragraph{Fixed points conditional on the vectors.}
We claim that, uniformly in the values $k_a$,
the following estimates hold as $p\to\infty$.
\begin{enumerate}
\item If the comparison fails, the action has exactly one
fixed point with probability $1-o(p^{-2})$.
\item If the comparison succeeds, the action has exactly
$m$ fixed points with probability $1/m+o(1)$ and
none with probability $1-1/m+o(1)$.
\end{enumerate}

Indeed, for $k_a\ne0$ a scalar change of variable
changes $h_a$ to $x\mapsto x^{R^{k_a}}+b'_a$.
The image of $x\mapsto x^{1-R^{k_a}}$ on the nonzero
group has order $S_a$ since
$\gcd(R^{k_a}-1,R^{p_a}-1)=R-1$ by the Euclidean
algorithm, and lies in the norm-one group. The new
$b'_a$ is still uniform. The $p_a$-th iterate is
translation by the trace of $b'_a$ to $\mathbb F_R$,
nonzero with probability $1-1/R$ since the trace
on constants is multiplication by $p_a$. In that
event every cycle length is divisible by $R$,
since the corresponding cycle for the iterate has
length $R$. For $k_a=0$ the order of $c_a$ exceeds
$R$ except with probability at most $R^2/S_a$,
by summing the root counts of $Y^i-1$ for $i\le R$.
In this case there is a unique fixed point and all
other cycles have length the order of $c_a$, by
translation of the fixed point to zero.

Outside events of total probability $o(p^{-2})$,
therefore, $h$ has a unique fixed point if the comparison
succeeds, and none otherwise. Every remaining cycle
length $d$ satisfies $\gcd(d,N)\ge R$, since it
is a multiple of each corresponding factor length.

On a cycle of length $d$ the equation $Lw=w$
reduces to
\[
                     y=\beta y^{\ell^{d\kappa}},
             \qquad e=\gcd(N,d\kappa).
\]
The multiplier is uniform in the norm-one subgroup
conditional on $h,\kappa$, being a product of
independent uniform elements acted on by powers of
Frobenius. A nonzero solution occurs with probability
$(\ell-1)/(\ell^e-1)$, by counting the image of
$y\mapsto y^{1-\ell^{d\kappa}}$ as above. When it
occurs there are $\ell^e$ solutions including zero.

Since $\log |X|=O(p\log p)=o(R)$, the probability
of a nonzero solution on any nontrivial cycle for
any of the factors is $o(p^{-2})$. In particular
when the comparison fails, $1-L$ is normally invertible
on every factor with the asserted error.

At the single fixed point for a successful comparison
we have $e=1$ with probability $1-o(1)$. Indeed
\[
       \Pr(\gcd(N,\kappa)>1)
                     \le \sum_{q\mid N,\ q\ \mathrm{prime}}1/q=o(1).
\]
A prime divisor $q$ of $S_a$ is either $p_a$
(if $R\equiv1\bmod q$) or one modulo $p_a$ by
the order of $R$. There are $O(p_a\log R)$
distinct divisors of this kind. Summing the reciprocals
in increasing order gives
$O((1+\log(p_a\log R))/p_a)$, and $1/R$ is negligible.
For $e=1$ a nonzero solution is certain and the
kernel of $1-L$ has size $\ell$ on this coordinate.
Thus except with probability $o(1)$ the full product
kernel has size $m$. An independent uniform translation
lies in the image of the product of the $1-L$ with
probability the reciprocal of the kernel size.
The number of fixed points is that size on this event
and zero otherwise, proving both estimates.

\paragraph{Changing actions one row at a time.}
Start at stage $n$ with the product of all its single
comparisons. Place its lines along the rows of a rectangle
and the lines of stage $n+1$ along the columns. One
row at a time, replace its single comparison by the pair
comparisons in that row. Once all pairs are present, one
column at a time replace its pair comparisons by its single
comparison at stage $n+1$. Repeat. Use all the successive
products in this procedure as the actions giving $T_i$.

Except with probability $O(p^{-2})$ both vectors are
nonzero. Given any such vectors, there is precisely
one successful comparison in each product, namely the comparison
covering the cell specified by these vectors. The
other $O(p^2)$ comparisons simultaneously have exactly
one fixed point with probability $1-o(1)$ by the
uniform bound just proved. Hence $\Pr(B_i)=1/m+o(1)$.
At each change, unless the specified cell lies in
the changed row or column, the same successful comparison
is used in both products. The exceptional cell
probability is $O(1/p)$ by uniformity on lines.
This proves \eqref{eq:drift}. The coordinates in
these products are eventually disjoint from those
of any fixed initial quotient, which proves the
independence. The degrees tend to infinity since
each product uses at least one translation space
of dimension tending to infinity.

\paragraph{Realization over a number field.}
At each step in the construction of $\Gamma$ the
projection onto the preceding finite group is split
with finite abelian kernel. Starting with the trivial
extension, apply \cite[Theorem 1.2, p.~550]{FeLe}
over the global field $F$ with empty prescribed
prime set. The abelian kernel is nilpotent and
a solution in the sense of that theorem identifies
restriction to the preceding field with the given
projection. Thus $G_F$ maps continuously onto
$\Gamma$, since its image is compact and surjects
onto every initial quotient. All finite groups
so obtained are solvable by construction.

Inflate $T_i,B_i$ to $G_F$. The independence above
holds eventually for every fixed finite Galois
quotient of $G_F$. Indeed a coset of an open normal
subgroup maps to a coset of its open normal image
in $\Gamma$. The image subgroup is closed of finite
index, hence open, so this is a cylinder. The normalized
measure on the coset pushes forward to the normalized
measure on the image coset by translation invariance.
Realize each $T_i$ by an irreducible polynomial $\Phi_i$
of an integral primitive element of the field fixed
by a point stabilizer, as in Theorem~\ref{thm:overlap}.
The splitting field is a subfield of the corresponding
finite solvable Galois extension.

\paragraph{Assignment to prime intervals.}
Choose an increasing exhaustion by finite Galois
extensions $M_i/F$ of $\overline F$ (take successive
normal closures and composita, using countability).
For each $i$ consider the finite Galois compositum
of $M_i$ and the splitting fields for $T_i,T_{i+1}$
and also $T_{i-1}$ when $i>1$.
In each $I_j$ divide the interval of logarithms into
$i$ equal parts. For all sufficiently large $j$,
in every part the sum of the absolute discrepancies
of the proportions of Frobenius classes from their
group proportions in this compositum is at most $1/i$.
This follows for fixed $i$ from
\cite[Theorem 1.1]{TZ} at the endpoints, since the
logarithmic width $1/(4i)$ is then fixed. Pass any bad
reductions and ramified places, and require each
part to contain at least $im[M_i:F]$ primes.
Also require the prescribed size bound for $\Phi_i$.
These requirements hold for every $j\ge J_i$,
taking the $J_i$ strictly increasing. Set $f_j=\Phi_i$
for $J_i\le j<J_{i+1}$.

For $v$ in such an interval choose a lift $g_v$
of Frobenius and set $h_v=1$ exactly when
$g_v\in B_i$. Among the remaining primes of each
part, for each conjugacy class in $\Gal(M_i/F)$
distribute the $m-1$ other elements of $J$ with
counts differing by at most one. Earlier finitely
many primes may be assigned values arbitrarily subject
to the lift requirement. On $I_{j+1}$ the comparisons
for the two polynomials either use a common $B_i$
or use $B_i,B_{i+1}$. In the latter case both
comparisons are made in the compositum at index $i+1$.
Thus \eqref{eq:drift} and the interval estimates
give \eqref{eq:jointcover} with $\epsilon_j\to0$.

Fix a conjugacy class $C$ of any fixed finite
Galois quotient of $G_F$. In each part at all
sufficiently large indices the proportion lying in
$C$ with $h_v=1$ is
$\mu(C)\Pr(B_i)+O(1/i)$, by the independence proved
above. For each $h\ne1$ in $J$ it is
$\mu(C)(1-\Pr(B_i))/(m-1)+O(1/i)$, since rounding
contributes at most $[M_i:F]$ primes per part. Both tend
to $\mu(C)/m$. Weighting by $q_v^{-\sigma}$,
$1<\sigma<2$, changes each such proportion by
$o(1)$ uniformly, since the ratio of largest to
smallest weights is at most $\exp(1/(2i))$.
Summing over parts gives \textup{(L2)} for class
functions through every finite quotient of this
form, since initial finite sets have zero weight
in the limit and $\sum_v q_v^{-\sigma}\sim L_\sigma$
by Lemma~\ref{lem:means}. Natural prime averages
also converge. A final incomplete part ending at
$X$ has $o(X/\log X)$ primes by the prime ideal
theorem for the fixed field $F$, since its lower
endpoint is at least $Xe^{-1/(4i)}$.

Finally continuous class functions on $K$ can be
approximated uniformly by these functions. Average
over the kernel of restriction to $\Gal(M_i/F)$
in the first coordinate. This preserves conjugacy
invariance and gives uniform convergence by uniform
continuity on the compact group. This proves
\textup{(L2)} and completes the construction.
\end{proof}

Thus even for solvable splitting groups the extra
accuracy in Theorem~\ref{thm:overlap} cannot simply
be dropped in a proof using only the indicated
equidistribution and finite group hypotheses.
The construction gives no cusp form. In particular
one should distinguish a field inside a solvable
Galois extension from a field obtainable by a tower
of cyclic extensions. The stabilizer of a point
in a solvable transitive group need not admit a
chain up to the group with every subgroup normal
in the next, as a point stabilizer in $S_3$ shows.

\section{Settled cases and an even icosahedral representation of conductor 1951}\label{sec:settledcases}
\sectionopening{In this section, we list the cases of Conjecture~\ref{conj} given by published results (Subsection~\ref{ssec:settled}), record what is known about Hypothesis~\ref{hyp:gal}, and treat an even icosahedral representation of conductor $1951$ (Subsection~\ref{ssec:numerics}).
\par
We construct it (Proposition~\ref{prop:1951}), express its root number by a Gauss sum (Corollary~\ref{cor:gauss1951}), and give finite bounds for the theta discrepancy and regions free of zeros and poles (Propositions~\ref{prop:theta1951} and~\ref{prop:polefree1951}). These are finite checks of necessary conditions; they neither imply a match nor exclude poles.}
\subsection{Cases settled by published results}\label{ssec:settled}
\sectionopening{In this subsection, we collect the published cases of Conjecture~\ref{conj}, including solvable projective image and the totally odd case of Theorem~\ref{thm:odd}.}

\begin{enumerate}
\item \emph{Representations with solvable projective image}, over every
$F$: Langlands--Tunnell, including the dihedral case of Hecke and
automorphic induction (Section~\ref{sec:split}).
\item \emph{Totally odd representations and odd weights over totally
real fields}, in both directions: Theorem~\ref{thm:odd}.
\item \emph{Forms of type \eqref{eq:infty} with noncuspidal $\Sym^4$},
over every $F$: the case analysis in the proof of
Theorem~\ref{thm:interval}, with Kim--Shahidi, gives a solvable match.
In the quadratic self-twist case the archimedean components of the
characters $\eta_1,\eta_2$ of the base change to $K$ lie in
$\{1,\sgn\}$ by \eqref{eq:infty}, so $\eta_1,\eta_2$ have finite order
as in Section~\ref{sec:targets} and Lemma~\ref{lem:descent} applies; in
the remaining cases the proof forces finite order through $M_2(E)=4$.
\end{enumerate}
In addition, the descent results of Sections~\ref{sec:vary} and~\ref{sec:abeliandescent}
(Theorems~\ref{thm:coprime}, \ref{thm:nilpotent},
\ref{thm:coprimeforms}, and Theorem~\ref{thm:abelian} up to the twist
$\theta$) reduce a match over $F$ to matches over auxiliary fields, and
over $\Q$ Corollary~\ref{cor:booker} reduces the reverse direction to
one $L$-function; these are reductions, not settled cases.

The remaining representations have projective image $A_5$ and are not
totally odd over a totally real field (this includes every such
representation when $F$ has a complex place); the remaining forms have
cuspidal $\Sym^4$ and lie outside the totally odd range. Some of these
are settled by solvable base change, for example restrictions to a
solvable Galois extension of a totally odd representation over a
totally real field; we do not attempt a complete list, and we know of
no published result that settles the even case over $\Q$.

\subsection{What is known about Hypothesis~\ref{hyp:gal}}
\label{ssec:galknown}
\sectionopening{In this subsection, we examine each condition of Hypothesis~\ref{hyp:gal}. Lemma~\ref{lem:means} supplies the second moment for the identity embedding, while (G2) asks for bounds at every embedding.}

Let $\pi$ be cuspidal of type \eqref{eq:infty} with cuspidal $\Sym^4$,
outside the totally odd range of Theorem~\ref{thm:odd}. We separate the
three conditions.
\begin{enumerate}
\item[(G2)] For the identity embedding it holds with mean exactly one,
by Lemma~\ref{lem:means}, and the determinants $d_v$ are roots of unity
of bounded order because the central character has finite order (the
remark after \eqref{eq:infty}). For the other embeddings the condition
has content only once (G1) is known, since $\sigma(b_v)$ is defined only
for algebraic $b_v$. It then asks for a bound on the conjugate eigenvalue
systems, which need not come from automorphic representations, and we
know of no published result giving it.
\item[(G1)] Even algebraicity poses a problem here.
Kiming \cite[Theorem 1.1, pp.~1865--1866, Definition 2.4,
p.~1871 and \S2.5, pp.~1879--1880]{Kiming} gives the following alternative
for weight-zero Maass forms of eigenvalue $1/4$ on
$\Gamma_1(N)$ over $\Q$. His spectral parameter is
$\lambda=0$ and $T_p$ for $p\nmid N$ is normalized by
$p^{-1/2}$, as here. Either every eigenvalue is algebraic
or the system occurs in $H^1(\Gamma_1(N),W_{0,m})$ for
some $m\ge1$, with $W_{0,m}$ his module of continuous
functions on $\R/\pi\Z$. Indeed his field in the first
case specializes to $\Q(\sqrt n:n\ge1)$, algebraic
over $\Q$. This alternative alone does not bound the
field generated by all eigenvalues or prove integrality.
\item[(G3)] We have no general construction of a
$\lambda$-adic representation for such $\pi$. The
weight-one construction in Theorem~\ref{thm:odd}
requires a totally real field and the holomorphic
type at every real place.
\end{enumerate}
What remains is therefore all of (G1) and (G3), and (G2) for the
nonidentity embeddings. Theorem~\ref{thm:condforward} (over every $F$) and Theorem~\ref{thm:condreverse}(3) (over $\Q$) are unconditional reformulations. They
are not evidence for the hypotheses.

\subsection{An even icosahedral representation of conductor 1951}\label{ssec:numerics}
\sectionopening{In this subsection, we construct an even representation with projective image $A_5$ and $\rho(c)=-1_2$. Proposition~\ref{prop:1951} gives its local factor at $1951$.}

Put $N=1951$, $z=e^{2\pi i/5}$ and $\phi=(1+\sqrt5)/2$.
Let $\psi$ be the character of $\Gal(\Q(\zeta_N)/\Q)$ sending
$3$ to $z$, using the exponent of the action on $\zeta_N$ as
coordinate. Indeed $N$ is prime by trial division through $43$,
and $3^{1950/l}\not\equiv1\bmod N$ for $l=2,3,5,13$.
Doud and Moore \cite[\S4 and Table~1; pp.~6--7 of arXiv:math/0405534v1]{DoudMoore}
report $N$ as the smallest \emph{prime} conductor in their
search. We need only their polynomial
\[
 f(X)=X^5-X^4-780X^3-1795X^2+3106X+344 .
\]

\begin{proposition}\label{prop:1951}
There is an irreducible two-dimensional Artin representation
$\rho$ over $\Q$ with projective field the splitting field of
$f$, projective image $A_5$, determinant $\psi^4$, and
$\rho(c)=-I$ at complex conjugation. Its conductor is $N$,
with inverse local factor $1-z^4 T$ at $N$. Its traces $a_p$
at the first unramified primes satisfy
\[
\begin{split}
 a_2&=z^3,\qquad a_3=z^3+z,\qquad a_5=a_7=0,\\
 a_{11}&=z^2+1,\qquad a_{13}=-z,\qquad
 a_{17}=-z^3-z,\qquad a_{19}=-z^2-z .
\end{split}
\]
\end{proposition}

\begin{proof}
We give the lift explicitly. The trace form criterion is due
to Serre \cite[\S\S3.1--3.2, Proposition~1, pp.~662--663]{SerreWitt}.
In degree five with square discriminant the last two entries
$2,2$ of his diagonal form are equivalent to $1,1$ by taking a
sum and a difference. The determinant formula below is Crespo's,
as stated by Schneps \cite[Proposition~1, p.~119]{Schneps}.
We include a direct verification, in particular of the central
sign which is needed for the conductor calculation.

\smallskip\noindent\emph{The quintic and its real trace form.}
Use instead
\[
 g(X)=X^5-X^4-780X^3+9911X^2-24208X+15952 .
\]
Put $s=1561$. Direct expansion gives
\[
 g(s+T)=T^5+N C(T),\quad
 C(T)\equiv24+1207T+317T^2+780T^3+4T^4\pmod N
\]
with $C\in\Z[T]$ of degree four. Thus $g$ is Eisenstein
after translation. For a root $r$ the element
\[
     (11r^4-3r^3-8768r^2+99273r-108268)/1460
\]
is a root of $f$ by substitution and reduction modulo $g$.
It is nonrational by degree, so generates the same quintic
field. The splitting fields therefore coincide. Denote
this field by $P$. The signs of $g$ change across each of
$(-33,-32)$, $(1,3/2)$, $(3/2,2)$, $(13,14)$ and $(17,18)$,
so $P$ is totally real.

Write $V=(r_i^j)_{0\le i,j<5}$ for the matrix on the five
roots. Set
\[
 \delta=2^3 5^3\cdot73 N^2,\qquad
 D=2^4\cdot3\cdot5^2\cdot73 N=170907600 .
\]
Here is a verification over the integers for the trace form.
\begingroup
\setlength{\arraycolsep}{3pt}
\small
\[
 M=\begin{pmatrix}
 57715704&294331332&24644004&-443638284&369734220\\
 -89968602&-171362541&-52128597&315962247&-332423415\\
 8079840&12622320&3119280&-28773600&30742560\\
 -11970&58815&45895&50035&-32915\\
 -10422&-15051&-3107&37777&-39425
 \end{pmatrix}.
\]
\endgroup
Indeed $V^tV$ has entry $w_{i+j}$ where Newton's identities
give $w_0,\ldots,w_8$ in order as
\[
\begin{gathered}
 5,\ 1,\ 1561,\ -27392,\ 1277109,\ -35615274,\\
 1269784594,\ -39855563033,\ 1334912612757 .
\end{gathered}
\]
Multiplication gives $M^t(V^tV)M=D^2 I$ and expansion gives
$\delta\det M=D^5$. Hence $\det V=\pm\delta$. We order
the roots with $\det V=\delta$, so that $B=VM/D$ is
orthogonal of determinant one and $\Gal(P/\Q)\subseteq A_5$.

We give details of the local root computations since a
multiple root modulo a prime dividing $\delta$ can conceal
the splitting behaviour. Outside $\delta$ the five simple
roots lift in an unramified extension. At $2,5,73$ the
multiple root is respectively $0,1,14$, of multiplicity
$2,3,2$. The remaining roots are simple. To separate the
multiple roots use the following polynomials, integral by
direct expansion.
\[
\begin{array}{c|c|l}
 p&\text{polynomial}&\text{reduction modulo }p\\ \hline
 2&g(4+8Y)/64&Y^2+Y\\
 5&g(1+5Y)/125&Y^3+Y+2\\
 73&g(14+73Y)/73^2&57Y^2+33Y+69
\end{array}
\]
Their reductions have only simple roots. For the
lifting argument: a monic lift of an irreducible residual
polynomial of degree $m$ gives a free complete
$\Z_p$-algebra of rank $m$ with reduction a field.
Every element outside $p$ times the algebra is a unit by
geometric series, so this is an unramified discrete valuation
ring. For a simple root of $h$ modulo $p$, add $p^j b$ to a
root $y$ modulo $p^j$ with
\begin{equation}\label{eq:digit1951}
       b\equiv-\big(h(y)/p^j\big)/h'(y)\pmod p .
\end{equation}
Taylor expansion proves existence and uniqueness at every
step. Applying this also to the monic lift shows that
residue Frobenius lifts to an automorphism by sending its
generating root to the lift of its $p$th power.
In particular $P$ is unramified away from $N$. At $2$ the
remaining cubic $X^3+X^2+1$ is irreducible, giving an
element of order three. Transitivity supplies a factor five
in the group order. A subgroup of order $15$ would normalize
its unique Sylow five subgroup, whose normalizer in $A_5$
has order $10$ since there are six such subgroups. Index two
is impossible since three-cycles generate. Thus
$\Gal(P/\Q)=A_5$.

\smallskip\noindent\emph{The determinant and the double cover.}
Take $d=-6N$ and put
\[
  \gamma=\det(I+B),\qquad A=D^5\gamma=\det(DI+VM).
\]
The finite computation at $11$ below gives $A\ne0$ and
uses only these matrices. Each real conjugate of $\gamma$
is positive, since the nonreal eigenvalues of a real
orthogonal matrix occur in conjugate pairs and $-1$ is
excluded. Thus $d\gamma$ is totally negative and
$L=P(\sqrt{d\gamma})$ is quadratic over $P$.

For a double transposition $h=(ij)(kl)$ acting on the rows,
let $U$ have columns $u=(e_i-e_j)/\sqrt2$ and
$v=(e_k-e_l)/\sqrt2$. Thus $h=I-2UU^t$ as a matrix.
Write
\[
 X=(I-B)(I+B)^{-1},\qquad R=U^t XU,\qquad b=u^tXv\in P .
\]
The matrix $X$ is skew by orthogonality, so $R$ has
off-diagonal entries $b,-b$ and zero diagonal. Since
\[
 (I+hB)(I+B)^{-1}=I-UU^t+UU^t X,
\]
taking determinants in the decomposition into the columns
of $U$ and their orthogonal complement gives
$h(\gamma)/\gamma=\det R=b^2$. This is nonzero. Moreover
\[
 (I-hB)(I+B)^{-1}=UU^t+(I-UU^t)X .
\]
Its first block row is $(I,0)$, while the preceding matrix
is block upper triangular with first diagonal block $R$.
It follows that $U^t h(X)U=R^{-1}$, and $h(b)=-1/b$.
Here all expressions involving the columns in pairs are
rational in the entries of $X$.

The two extensions of $h$ send $\sqrt{d\gamma}$ to
$\pm b\sqrt{d\gamma}$ and square to the nonidentity
element $\iota$ over $P$. Double transpositions generate
$A_5$ since every three-cycle is a product of two of them.
Thus $L/\Q$ is Galois, of order $120$, with central kernel
$\langle\iota\rangle$. Complex conjugation equals $\iota$.

The same determinant computation controls primes away
from $D$. For any diagonal matrix $J$ changing an even
number of signs, $\det(I+JB)/\gamma$ is the corresponding
principal minor of $X$, by taking the affected standard
basis vectors for the columns of $U$. It is a square,
possibly zero. Indeed a skew form splits off alternating
two-dimensional blocks by choosing any pair with nonzero
pairing and passing to its orthogonal complement. The
determinant changes by a square under this reduction.
The sum of $\det(I+JB)$ over the sixteen such $J$ is
$16(1+\det B)=32$, by expansion in principal minors and
sign cancellation. At each prime over $p\nmid D$ all
entries of $B$ are integral, so some such determinant is a
unit. Consequently $d\gamma$ is a unit times a square
there. The residue characteristic is odd, so adjoining
its square root is unramified by simple-root lifting.

\smallskip\noindent\emph{The faithful representation and its signs.}
Choose lifts $x,y$ of $(01)(23),(134)$, respectively.
Their product projects to $(01234)$. These permutations
generate $A_5$ by the same order argument as above, and
$x^2=\iota$. By adjusting first $y$, then $x$, by
$\iota$ we may arrange
\[
        x^2=y^3=(xy)^5=\iota .
\]
Together with centrality and $\iota^2=1$ these are
defining relations. Here is the order bound. Modulo
$\iota$ write $q=xy$, so $x^2=q^5=(xq)^3=1$.
On the right cosets of $\langle q\rangle$ denote the
identity coset by $o$, and put
\[
 a_j=oxq^j,\qquad b_j=a_2xq^j,\qquad e=b_3x
 \qquad (j\in\Z/5).
\]
Applying $(xq)^3=1$ successively at $o,a_4,a_3,b_4$
gives $a_1 x=a_4$, $b_1 x=a_3$, $b_2 x=b_4$ and $eq=e$,
respectively. These twelve cosets are therefore closed
under $x,q$, bounding the quotient order by $60$ and
the original order by $120$, as required.

Send $\iota$ to $-I$ and set
\[
  \rho_*(x)=\diag(i,-i),\qquad
  \rho_*(y)=
    \begin{pmatrix}
      (1-i\phi)/2&1\\
      (\phi^2-3)/4&(1+i\phi)/2
    \end{pmatrix}.
\]
They have determinant one, and the traces of $x,y,xy$
are $0,1,\phi$ with $\phi=2\cos(\pi/5)$. This verifies
the relations. Neither eigenline of the first matrix is
fixed by the second. The projective map on $A_5$ is
nontrivial and hence faithful by simplicity (the class
sizes $1,15,20,12,12$ give no proper nontrivial union
containing $1$ of order dividing $60$). This also proves
faithfulness before projectivization.

Call the classes of $(01234)$ and its square $5A,5B$,
respectively. For projective orders $1,3,5$ exactly one
of the two lifts has odd order. Its trace, in class order
$1,3,5A,5B$, is
\begin{equation}\label{eq:tr1951}
                   2,\quad -1,\quad -\phi,\quad \phi-1 .
\end{equation}
Indeed take $1,-\rho_*(y),-\rho_*(xy),\rho_*(xy)^2$.
The other lift reverses the sign. Both lifts of a double
transposition have trace zero. For an unramified prime
with odd projective order $m$, the $m$th power of
Frobenius is the Frobenius of $L/P$ at that prime.
Hence use \eqref{eq:tr1951} exactly when $d\gamma$ is
a square in the completion of $P$, and negate it
otherwise.

\smallskip\noindent\emph{The unramified local calculations.}
Here is a finite verification for the remaining small
primes. In the table $H$ is the monic defining polynomial
for an unramified ring with generator $u$. Use
\[
 H_2=X^3+X^2+1,\qquad H_{13}=X^3+X^2+11X+10 .
\]
The entry $v$ means $v_p(A)$, $w=v_p(d\gamma)$, and the
tuple $U$ lists the coefficients in increasing powers of
$u$ of $p^{-w}d\gamma$, reduced modulo $p$ at odd primes
and modulo $8$ at $2$. The sign indicates whether this
unit is a square. The class is that of the projective
Frobenius.
\[
\begin{array}{rccrrlc}
p&H&\text{class}&v&w&U&\text{sign}\\ \hline
2&H_2&3&21&2&(2,3,7)&-\\
3&g&5B&4&0&(1,1,0,2,1)&+\\
5&X^2-2&2&10&0&(4,2)&-\\
73&X^2-5&2&5&0&(62,26)&-\\
11&g&5B&0&0&(10,9,10,4,1)&+\\
13&H_{13}&3&0&0&(11,10,6)&+\\
17&g&5B&0&0&(1,11,7,10,11)&-\\
19&g&5A&0&0&(5,8,18,8,9)&-
\end{array}
\]
The table is verified as follows.
\begin{enumerate}
\item Use $(\Z/p^a)[u]/H(u)$ with $a=24,5,11,6$
in the first four rows and $a=1$ thereafter. The
quadratic and cubic reductions are irreducible by the
absence of roots. For the rows with $H=g$, there is
no root in $\mathbf F_p$ by substitution. Since
$p\nmid\delta$ and the root permutation is even,
a factorization of degrees $2,3$ is also excluded.
\item At $2,5,73$ take first the simple roots of $g$
and then the roots of the translated polynomial above,
in each group in lexicographic order on the residual
coefficient tuples, with entries in $[0,p-1]$. For
example the two lists at $73$ are
\[
      (31,0),(44,35),(44,38)
      \qquad\text{and}\qquad (17,21),(17,52).
\]
They can be found by substituting the $p^{\deg H}$
tuples into the indicated reductions and retaining
the zeros with nonzero derivative. Apply
\eqref{eq:digit1951} for $j=1,\ldots,a-1$, undoing
the change of variable after lifting. At $3$ use all five simple roots of $g$ in lexicographic
order before the orientation correction. At $13$ start
with $7,8,u,u^{13},u^{169}$. In the remaining rows
start with $u,u^p,\ldots,u^{p^4}$ modulo $p$ and lift
for $g$. In all cases interchange the first two roots
if $\prod_{i<j}(r_j-r_i)\ne\delta$ in the ring.
The signs $\pm\delta$ are distinct at the specified
precisions. Residual Frobenius raises each starting
root to the $p$th power within its own group, with
the same reindexing. A five-cycle belongs
to $5A$ exactly when the list obtained by iterating
it from $0$ is even.
\item Form $A=\det(DI+VM)$ in the ring, take the
minimum coefficient valuation $v$, and compute
\[
 w=v+v_p(d)-5v_p(D),\qquad
 U=(A/p^v)(d/p^{v_p(d)})(D/p^{v_p(D)})^{-5}.
\]
The precision leaves at least the required one or
three digits after division. At odd primes the sign
is $U^{(p^{\deg H}-1)/2}$ modulo $p$ by cyclicity of
the finite multiplicative group. At $2$ the tuple is
$5(1+u^2)^2\bmod 8$. Every unit congruent to one
modulo $8$ is a square, since one corrects a square
root modulo $2^j$ by $2^{j-1}b$ to lift one digit
for $j\ge3$. Adjoining $\sqrt5$ gives the unramified
quadratic extension since $(1+\sqrt5)/2$ satisfies
$X^2-X-1$, irreducible over $\mathbf F_8$ by degree.
\end{enumerate}
All $w$ are even, proving the required unramifiedness.
At $7$ the unique root of $g$ modulo $7$ is $1$.
An even permutation with just one fixed point is a
double transposition, giving trace zero.

\smallskip\noindent\emph{The prime $N$.}
Let $t$ be a root of $g(s+T)$. The relation
$t^5=-NC(t)$ with $C(0)\equiv24\bmod N$ gives
$v_N(t)=1/5$ since $t$ reduces to zero. The distinct
valuations modulo $\Z$ of the five basis elements
$1,t,\ldots,t^4$ show that the valuation of a nonzero
sum $\sum a_i t^i$ is $\min_i(v_N(a_i)+i/5)$.
Consequently the ring of integers is $\Z_N[t]$, with
residue field $\mathbf F_N$ and uniformizer $t$.
Set $\omega=3^{390}\bmod N=955$, of order five.
The five roots of $g$ are
\[
  r_i=s+t y_i,\qquad
  C(t)y_i^5-C(t y_i)=0,\qquad y_i\equiv\omega^i\bmod t .
\]
The equation has derivative $5\cdot24\omega^{4i}$
in the residue field, so the same simple-root argument
applies. These roots show that the local splitting
field is the totally ramified quintic $\Q_N(t)$.
Its automorphism $\tau$ with $\tau(t)=t y_1$ sends
$r_i$ to $r_{i+1}$ by the residual indices.

Here are the needed congruences in $\Z_N[t]/(N^4)$,
where $t^{20}=0$.
\[
 \prod_{i<j}(r_j-r_i)=\delta,\qquad
 A\equiv1872\,t^{18}\pmod {t^{19}}.
\]
To verify them reduce powers by $t^5=-NC(t)$. If
$h=\sum_{k=0}^4 h_k t^k$ is divisible by $t^j$, write
$j=5q+k$ with $0\le k<5$. Then
\[
        [h]_j:=h/t^j\bmod t
          =(h_k/N^q)(-24)^{-q}\bmod N
\]
by the valuation formula. Starting at $\omega^i$, for
$j=1,\ldots,19$ replace $y_i$ by
\[
 y_i-t^j\,[C(t)y_i^5-C(t y_i)]_j/(5\cdot24\omega^{4i}),
\]
using the residue in $[0,N-1]$ for the multiplier of
$t^j$. Substitution in the two determinants gives the
displayed congruences. Since $v_t(\delta)=10$, the
ordering is positive and $\tau$ is in $5A$.
Furthermore $v_t(d\gamma)=18+5-25=-2$ and
\[
 t^2 d\gamma\bmod t
      =1872(-24)^4(d/N)(D/N)^{-5}=1406\bmod N .
\]
Its $975$th power is one modulo $N$, so this is a
square. The completion of $L$ is therefore still
$\Q_N(t)$. Its decomposition group maps isomorphically
to the order five group downstairs, giving exactly
the odd-order lifts.

\smallskip\noindent\emph{The twist and the bad Euler factor.}
Now put $\rho=\rho_*\otimes\psi^2$. It has determinant
$\psi^4$ and $\rho(c)=-I$ since $\psi(-1)=1$. The
cyclotomic factor is unramified away from $N$ by
simple-root lifting for $X^N-1$. To compare the two
inertial actions at $N$, put $\lambda=\zeta_N-1$.
The polynomial $((1+X)^N-1)/X$ is Eisenstein, so
$\Q_N(\zeta_N)/\Q_N$ is totally ramified of degree
$1950$, with $\lambda^{1950}/N\equiv-1$ in the residue
field by the equation. Thus
\[
             u=t/\lambda^{390}\quad\text{is a unit},
             \qquad \overline u^{\,5}=24 .
\]
An inertia element acting on $\zeta_N$ by the exponent
$3$ acts on $\lambda$ to first order by $3$, hence
on $t$ to first order by $\omega$. Its projection is
$\tau$. In general the exponent $3^j$ gives $\tau^j$
by the same argument. Such inertia elements exist
by total ramification. By \eqref{eq:tr1951} the eigenvalues
for $\rho_*$ at $\tau$ are $z^{-2},z^2$. The twist leaves
one line invariant and acts on the other by $z^4$ at the
chosen generator. The inertia image has order five
prime to $N$ and is tame. Thus \eqref{eq:art} gives
conductor exponent one.

Choose an arithmetic Frobenius lift $\sigma$ fixing
$\zeta_N$, possible by multiplying any lift by inertia.
Its scalar on $t$ to first order is
\[
 \overline{\sigma(t)/t}
     =\overline u^{\,N-1}=24^{390}=\omega^3
\]
since $24=3^{1813}\bmod N$. Hence its projection is
$\tau^3$. On the invariant line this gives
$(z^{-2})^3=z^4$, since $\psi(\sigma)=1$. This proves
the bad Euler factor. Finally the discrete logarithms
of $2,3,5,7,11,13,17,19$ to base $3$ modulo $N$ are,
respectively,
\[
      604,\ 1,\ 406,\ 842,\ 1433,\ 1508,\ 486,\ 1392 .
\]
Multiplying the signed traces in \eqref{eq:tr1951} by
the corresponding $\psi^2$ gives the stated coefficients.
\end{proof}

In particular the real factor is $\Gamma_\R(s+1)^2$.
Any match has minimal level $1951$ and the odd reflection
sign at the weight-zero real place, by
Theorem~\ref{thm:level} and Subsection~\ref{ssec:infinite}.
The evenness of $\rho$ refers here to the determinant
at complex conjugation.

\begin{corollary}\label{cor:gauss1951}
For the functional equation
$\Lambda(s,\rho)=\varepsilon\Lambda(1-s,\rho^\vee)$
with $\Lambda(s,\rho)=N^{s/2}\Gamma_\R(s+1)^2 L(s,\rho)$,
one has
\[
     \varepsilon=-\frac{z}{\sqrt N}
            \sum_{a=1}^{N-1}\psi^4(a)e^{2\pi i a/N}.
\]
\end{corollary}
\begin{proof}
Use the product of the local constants as in the proof
of Proposition~\ref{prop:twists}. Choose real additive
character $e^{-2\pi i x}$ and finite components trivial
on $\Z_p$ taking $a/p^j$ to $e^{2\pi i a/p^j}$ for integral
$a$ and all $j\ge1$. The two real signs contribute $(\pm i)^2=-1$, the sign of $i$ depending on the normalization of the additive character
\cite[p.~21, real case of the local functional equation]{Poonen}.
At every finite prime other than $N$ both lines are
unramified, hence contribute one
\cite[(4), p.~3]{Schmidt}. At $N$ the local representation
is the sum of the unramified line $\nu$ with
$\nu(N)=z^4$ and $\nu^{-1}\psi_N^4$ by the determinant
and the invariant line. In the arithmetic Frobenius
convention $\psi_N(N)=1$ and $\psi_N(a)=\psi(a)^{-1}$
for integral $a$ prime to $N$. Indeed the global character
is trivial on the positive rationals and away from $N$
has the specified Frobenius values. The second line has
conductor exponent one. The integral in
\cite[(5), p.~3]{Schmidt} at $1/2$ is over
$N^{-1}\Z_N^\times$. Each coset $a/N+\Z_N$ contributes
$N^{-1/2}z^{-4}\psi^4(a)e^{2\pi i a/N}$.
This gives the formula since $z^{-4}=z$.
\end{proof}

\subsection{Finite bounds for the theta discrepancy}\label{ssec:theta1951}
\sectionopening{In this subsection, we bound the discrepancy $E(t)$ at three arguments. The criterion for a match in Proposition~\ref{prop:theta1951} requires a limit over an infinite sequence, which remains unproved for this example.}

Keep the representation of Proposition~\ref{prop:1951}.
Write $a_n$ for the coefficients of its finite Artin function,
$\Theta$ for the transform in Subsection~\ref{ssec:thetasample}
with $A_1=N$, and $\Theta^*(t)=\overline{\Theta(\bar t)}$.
We give a finite computation using the exact value of $\varepsilon$
from Corollary~\ref{cor:gauss1951}. We also specify which
infinite criterion would suffice. For background on the numerical
difficulty for totally real $A_5$ fields see
\cite[\S2, p.~10 of the preprint]{Booker06}.

\begin{proposition}\label{prop:theta1951}
Define $E(t)=\Theta(1/t)-\varepsilon t\Theta^*(t)$
for $\Re t>0$. Then
\[
          |E(t)|<2^{-148}
          \qquad(t=3/25,\ e^{7\pi i/16},\ e^{-7\pi i/16}).
\]
The representation has a match if and only if
\[
           \frac1J\sum_{j\le J}
           e^{-\pi\sqrt j/2}|E(e^{\pi\sqrt j})|\to0 .
\]
\end{proposition}

\begin{proof}
The formula for the transform is
\begin{equation}\label{eq:theta1951}
 \Theta(t)=\frac{2t}{\sqrt N}
  \int_{-\infty}^{\infty}\sum_{n\ge1}
       n a_n \exp\big(-2\pi n t\cosh u/\sqrt N\big)\,du .
\end{equation}
Here the archimedean factor is $\Gamma_\R(s+1)^2$, since $\rho(c)=-I$ by Proposition~\ref{prop:1951} (see the remark after its proof). Indeed $2x e^{-\pi x^2}$ has Mellin transform
$\Gamma_\R(s+1)$. Its multiplicative convolution with
itself at $x$ is $2x\int_\R e^{-2\pi x\cosh u}du$ by
putting the convolution variable equal to $\sqrt x\,e^{u/2}$.
Mellin inversion follows by the Gaussian argument in
Theorem~\ref{thm:thetasample}. Insert $x=nt/\sqrt N$ and
sum. All local roots have modulus at most one, so
$|a_n|\le\sum_{l\mid n}1\le\min(n,2\sqrt n)$ by pairing
divisors. This justifies the integrals and sums for positive
$t$ and gives locally uniform convergence in $\Re t>0$,
where the formula defines the continuation. The term with
$\Theta^*$ decays faster than every negative power for
$t\to+\infty$, proving the equivalence by
Theorem~\ref{thm:thetasample}.

If a match exists, $E$ is identically zero. Indeed shift
the line for $\Theta(1/t)$ to $-1$ as in the same theorem
and use the functional equation for $t>0$, then continue.
Conversely, zeros of $E$ accumulating inside the half-plane
would imply the limiting condition. The three bounds in
the proposition give no estimate on an individual pole or
its residue. In a finite rectangle the contour shift involves
the sum of residues of $\Lambda(s,\rho)t^s$ and the two
horizontal integrals, and cancellation is possible.

\smallskip\noindent\emph{Analytic errors.}
It remains to prove the three finite bounds. Evaluate
\eqref{eq:theta1951} at $t=25/3,3/25,e^{\pm 7\pi i/16}$.
Write $b(u)=2\pi t\cosh u/\sqrt N$, and denote the
integrand including its prefactor by $f(u)$. On
$|\Im u|\le 3/20$ one has
\[
 \Re b(x+iy)\ \ge\
 \frac{2\pi |t|}{\sqrt N}\cos(|\arg t|+3/20)\cosh x
       >\cosh x/200 .
\]
The first bound follows by expanding $\cosh(x+iy)$
and using $|\sinh x|\le\cosh x$. For the second, the
smaller angular cosine is $\sin(\pi/16-3/20)>0.045$,
and in the real cases $|t|\ge3/25$ and $\cos(3/20)>0.98$.
Thus $f$ is holomorphic on a neighbourhood of the strip
and decreases uniformly at both ends. On each edge its
absolute integral is at most
\[
   \sum_{n\ge1}n^2\int_\R e^{-n(1+|x|)/400}\,dx
   =800\sum_{n\ge1} n e^{-n/400}
   <800\cdot401^2<2^{27}.
\]
Here $\cosh x\ge(1+|x|)/2$ and $2|t|/\sqrt N<1$.

Take mesh $h=1/160$. The difference between the integral
and $h\sum_{j\in\Z} f(jh)$ has modulus at most
$2^{28}/(e^{48\pi}-1)<2^{-188}$. Indeed integrate
$f(u)/(1-e^{-2\pi i u/h})$ around the strip truncated at
$\Re u=\pm(k+1/2)h$, with positive orientation.
The residues times $2\pi i$ give $hf(jh)$, and the end
integrals vanish as $k\to\infty$. On the lower edge the
multiplier differs from one by at most
$(e^{48\pi}-1)^{-1}$, and on the upper edge it has this
bound in modulus. The lower integral of $f$ equals
the real integral by translation.

On the real axis $\Re b(u)>\cosh u/64$. For
$|j|=1760+l$, $l\ge1$, this gives
$\Re b(jh)>e^{11}(1+l/160)/128>450+2l$.
Hence truncation at $|j|\le1760$ introduces an error less than
$2^{-600}$ by summing $2h\sum_{l,n\ge1}n^2e^{-n(450+2l)}$.
At a retained node use a certified lower bound
$B_j>1/64$ for $\Re b(jh)$, verified at every node, and keep
$m_j=\lfloor128/B_j\rfloor\le8191$ terms. For $n=m_j+1+k$,
$k\ge0$, one has $n\Re b(jh)>128+k/64$ and
$n|a_n|\le 2(8193+k)^{3/2}\le(8193+k)^2/32$.
The omitted inner sum has modulus less than
\[
 \frac{e^{-128}}{32}
 \left(8193^2\cdot65+2\cdot8193\cdot65^2+2\cdot65^3\right)
       <2^{28} e^{-128},
\]
using $(1-e^{-1/64})^{-1}<65$. In each discrepancy
the sum of the two absolute prefactors $2/(|t|\sqrt N)$ and $|\varepsilon t|\cdot2|t|/\sqrt N$ times $3521h$
is less than $9$, since $|\varepsilon|=1$. The total
inner truncation error is therefore below $2^{-152}$.

\smallskip\noindent\emph{Finite arithmetic.}
We give the recursions and enclosures for verification.
All $a_n$, $n\le8192$, are computed in the basis
$1,z,z^2,z^3$ using $z^4=-1-z-z^2-z^3$.
At $N$ use $a_{N^k}=z^{4k}$. At other primes use
\[
 a_1=1,\qquad a_{p^k}=a_p a_{p^{k-1}}
                   -\psi^4(p)a_{p^{k-2}}\qquad(k\ge2)
\]
and multiply at coprime arguments. The table in
Proposition~\ref{prop:1951} extends to the required
bound as follows.
\begin{enumerate}
\item For $p\nmid D$ find the roots of $g$ in $\mathbf F_p$
by substitution. Counts $0,1,2,5$ correspond respectively
to projective orders $m=5,2,3,1$ by evenness. At order
two put $a_p=0$. Otherwise list the linear roots in
increasing order and, if $m>1$, append the orbit
$u,u^p,\ldots,u^{p^{m-1}}$ modulo the remaining factor
of $g$, with $u$ the residue of $X$. This factor is
irreducible since the remaining roots are one orbit.
As before orient to $\delta$ and determine the class
of every five-cycle.
\item Compute $dD^{-5}\det(DI+VM)$ in this field.
If zero, put an even diagonal sign matrix to the left
of $VM$ until the determinant is nonzero, justified by
the sum over signs. Use its square sign, including
$dD^{-5}$, to multiply \eqref{eq:tr1951}. Multiply
also by $z^{2l}$ where $3^l=p\bmod N$. For $p\mid D$
use the local calculations above.
\end{enumerate}
For verification, the coefficient tuples of $\sum_{n\le8192}a_n$
and $\sum_{n\le8192}na_n$ are
\[
      (-11,-1,-2,3),\qquad
      (-125154,-43763,-19251,-12814).
\]

In the remaining arithmetic use intervals with endpoints
in $2^{-256}\Z$, rounding lower endpoints down and upper
endpoints up after each real operation. Use coordinate
intervals on $\C$ with the usual four products for
multiplication. The following specifications also give
simple integer algorithms for the transcendental constants.
\begin{enumerate}
\item Enclose $1/\sqrt N$ by the consecutive grid points
found by integer square root of $\lfloor 2^{512}/N\rfloor$.
Use $\pi=16\arctan(1/5)-4\arctan(1/239)$, verified
by the tangent addition rule and the ranges. For each
arctangent sum the first $81$ alternating terms and
enlarge by one grid unit on either side, since
$163\cdot5^{163}>2^{256}$.
\item For each exponential $e^v$ put $b=v/8192$,
verifying $|\Re b|+|\Im b|\le1$. Start at $W=1$,
replace $W$ by $1+bW/l$ for $l=64,\ldots,1$, enlarge
both coordinates by one unit in each direction, then
square thirteen times. The Taylor error before squaring
is at most $e/65!<2^{-256}$. Use this for $z$, for
$e^{2\pi i/N}$ in the Gauss sum, for the rotations,
for $\cosh(jh)=(e^{jh}+e^{-jh})/2$, and for
$q_j=e^{-b(jh)}$ when $m_j>0$. Generate consecutive
powers of either root of unity by multiplication.
Use the lower endpoint of $\Re b(jh)$ for $B_j$.

\item At each node with $m_j>0$ take lower endpoints in
both coordinates for $q_j$ and $c_n=na_n$, writing the
result as $\widehat q_j,\widehat c_n$. Verify that all
their coordinate widths before replacement are at most
$2^{36}$ grid units and $|\widehat q_j|\le1$. For integers
$n=m_j,\ldots,1$ update $T$, initially zero, by
\[
              T\longleftarrow\widehat q_j(T+\widehat c_n),
\]
rounding each coordinate down once after the full
product. Enclose the answer in the coordinate box of
radius $2^{91}$ grid units. Indeed the exact partial
sum before multiplication is bounded by
$\sum_{n\le8192}n^2<2^{39}$. The coefficient and base
errors in Euclidean norm are each at most $2^{37}$
units, so the increase in error per step is less than
$2^{77}$ units including the rounding. The previous
error is multiplied by at most one. There are at most
$2^{13}$ steps.
\item Sum the resulting boxes with multiplicity two
for $j>0$ and one for $j=0$, then multiply by
$2t/\sqrt N$ and divide by $160$. At nodes with
$m_j=0$ use zero. The following entries
are the maximum $m_j$, the sum of $m_j$ for $j\ge0$,
and the two coordinate lower bounds for the resulting
finite transform multiplied by $2^{48}$ and rounded
down. Adding one to either lower bound covers the
corresponding upper bound at that scale.
\[
\begin{array}{c|rr|rr}
t&\max m_j&\sum m_j&\Re&\Im\\ \hline
25/3&107&26614&38448807492258&-13838300436375\\
3/25&7498&1887409&229920407651984&251188354106010\\
e^{-7\pi i/16}&4612&1160631&1899048203292604&2542514367472727\\
e^{7\pi i/16}&4612&1160631&371265597254891&-177137847150663
\end{array}
\]
The analogous lower bounds for $\varepsilon$ are
$249132488264381$ and $131000632843746$. Keeping
all endpoints in $2^{-256}\Z$ throughout, subtract
$\varepsilon t$ times the conjugate of the finite
transform at $\bar t$ from the finite transform at
$1/t$. The maximum absolute coordinate endpoint is
less than $2^{-149}$ in each of the three cases.
\end{enumerate}
Thus the finite part has modulus less than
$\sqrt2\,2^{-149}$. Adding the analytic errors, namely the quadrature error $2^{-188}(1+|t|)$, the outer truncation $2\cdot2^{-600}$ and the inner truncation $2^{-152}$, gives a total below $1.6\cdot2^{-149}<2^{-148}$, proving the claim. The three bounds rigorously verify a necessary condition, consistent with the identity $E\equiv0$ forced by a match. They neither imply a match nor exclude poles.
\end{proof}

\paragraph{Reproduction and the missing step.}\label{rem:1951repro}
The exact-arithmetic parts of Proposition~\ref{prop:1951}, of its
proof, and of the finite arithmetic above were recomputed by two
independent implementations, written separately from the instructions
given here. Both recompute the integer identities for $g$, $f$ and $M$,
the discrete logarithms, the traces $a_p$ for $p\le8192$ by the stated
algorithm (both take the rows at $p\mid D$ from the local table), the
coefficients $a_n$ for $n\le8192$, which agree in the two
implementations, and the two coefficient tuples given for verification. The second implementation
also recomputes that local table at $2,3,5,73,11,13,17,19$ and the
congruences at $N$.

Separately, that implementation evaluated $|E(t)|$ at the three
points of Proposition~\ref{prop:theta1951} in ordinary multiple-precision
floating point (up to $130$ digits), with $\Theta$ written as a sum of
$K_0$-Bessel functions over $n\le8192$ rather than by the interval
algorithm, obtaining values below $2^{-200}$. At $t=3/25$ this value is
limited by the cutoff $n\le8192$. The same evaluation gives values of
$\varepsilon$ and of the four finite transforms whose $2^{48}$-scaled
integer parts agree with the entries of the last table.
These floating-point evaluations are non-rigorous numerical evidence only.
They are not interval computations and are not part of the proof.

A third implementation, also written from the instructions given here,
repeated the interval computation above in ball arithmetic (Arb), using the
coefficient table common to the first two. The rigorous bound of
Proposition~\ref{prop:theta1951} was thereby independently reproduced. All entries of the
last table, including the columns for $m_j$, and the lower bounds for
$\varepsilon$ agree exactly. The arithmetic of the analytic error estimates
in the proof was verified again. The certified totals are below $2^{-153}$ at
$t=3/25$ and below $2^{-155}$ at $t=e^{\pm7\pi i/16}$. A second
rigorous computation was also carried out: the $K_0$-Bessel form with certified Bessel
values for $n\le8192$, plus the tail bound obtained from
$|K_0(x)|\le K_0(\Re x)\le\sqrt{\pi/(2\Re x)}\,e^{-\Re x}$ and
$|a_n|\le2\sqrt n$.

It gives $|E(t)|<2^{-187}$ at the three points. Both
recomputations take the analytic error argument of the proof as given. That
argument (the strip and edge bounds, the trapezoid contour estimate, both
truncations and the final accounting) was then written out and audited (line by line) by independent machine
referees and found correct; it has not yet been verified by a human
expert. Small values of $E$ at finitely many points,
whether rigorous or not, do not imply a match, as explained in the proof.

The missing step for this representation is the holomorphy of
$\Lambda(s,\rho)$, or equivalently by Corollary~\ref{cor:booker} the
finiteness of the set of poles of $L(s,\rho)$. Booker \cite[\S2]{Booker06} gives a
group-theoretic criterion under which the Artin conjecture can be verified up
to a finite height for some non-monomial Galois representations. It applies to
representations of $A_5$ and $S_5$. As he notes, it does not apply to the
two-dimensional icosahedral case, since the binary icosahedral group
$\SL_2(\mathbf F_5)$ is not almost monomial in his sense. Already for its
six-dimensional representation $\rho_6$ he notes that the $L$-functions of the
two-dimensional representations and of one four-dimensional representation
could hide a pole at a zero of $L(s,\rho_6)$, so data from induced
representations do not suffice. It therefore gives no finite-height statement for $\Lambda(s,\rho)$. It would
apply to the three-dimensional representation $\mathrm{Ad}\,\rho$, of the
group $A_5$, but that is a different statement and we have not attempted it.

\paragraph{An explicit pole-free region.}
\begin{proposition}\label{prop:polefree1951}
Let $\rho$ be the representation of Proposition~\ref{prop:1951} and put
$A=44548$ and $B=5721$. For $s=\sigma+it$ with $|t|\ge1$, the functions
$L(s,\rho)$ and $\Lambda(s,\rho)$ are holomorphic and nonzero in the
two regions
\[
 \sigma\ge1-\frac1{A+B\log|t|}\qquad\text{and}\qquad
 \sigma\le\frac1{A+B\log|t|}.
\]
Moreover $L(s,\rho)$ and $\Lambda(s,\rho)$ are holomorphic and nonzero for
$\sigma\ge1$, and $\Lambda(s,\rho)$ is holomorphic and nonzero for $\sigma\le0$.
\end{proposition}

This is a pole-free region only. It does not give the holomorphy of
$\Lambda(s,\rho)$. Inside the strip $0<\sigma<1$ it says nothing about the region $|t|<1$,
where we use no explicit zero-free region; the known explicit regions
for $|t|<1$ allow one possible real exceptional zero of the auxiliary
Dedekind zeta function.

\begin{proof}
Let $K$ be the fixed field of $\ker\rho$ and $G=\Gal(K/\Q)\cong\rho(G_\Q)$.
The commutator subgroup of $\rho(G_\Q)$ maps onto the perfect group $A_5$
and lies in $\SL_2(\C)$. Since $A_5$ has no faithful two-dimensional
representation, it is the binary icosahedral group, which contains $-I$.
The intersection of $\rho(G_\Q)$ with $\SL_2(\C)$ is normal with cyclic
quotient, so its projective image is still $A_5$; as it contains only the
scalars $\pm I$, it equals this group of order $120$. Since
$\det\rho=\psi^4$ maps onto $\mu_5$, $|\rho(G_\Q)|=600$. Thus $\rho(G_\Q)$
is the product of $\SL_2(\mathbf F_5)$ and the central subgroup $\mu_5$,
which meet trivially, so $\rho(G_\Q)=\SL_2(\mathbf F_5)\times\mu_5$.
So $[K:\Q]=600$. By Proposition~\ref{prop:1951}, $K$ is unramified
outside $N$, and the inertia image at $N$ has order five, prime to $N$
(see its proof). So $K/\Q$ is tamely ramified at $N$ with ramification
index $5$, and
\[
  d_K=N^{600(1-1/5)}=N^{480},\qquad \log d_K=480\log1951<3636.53 .
\]

Let $s_0\ne1$ with $\zeta_K(s_0)\ne0$. For a cyclic subgroup $H\le G$,
$\zeta_K(s)=\prod_\chi L(s,\chi,K^H)$ over the characters $\chi$ of $H$,
viewed as Hecke characters of $K^H$ by class field theory. Each factor is holomorphic at
$s_0$ by Hecke \cite{TateNT}, so each is nonzero at $s_0$. For the needed case of Artin induction, cover $G$ by its cyclic
subgroups. Inclusion-exclusion expresses $1$ as an integral sum of
indicators of cyclic subgroups, since intersections are cyclic.
Multiply by the character of $\rho$ and sum over conjugation by all
$g\in G$. A term supported on $H$ becomes
$|H|\Ind_H^G(\rho|_H)$ by the induced character formula. Diagonalizing
a generator of each $H$ therefore gives
$m\rho=\sum_i a_i\Ind_{H_i}^G\chi_i$ as virtual characters, with
$m=|G|$, cyclic $H_i$, linear characters $\chi_i$ and integers $a_i$.

By the
inductivity of Artin $L$-functions,
$L(s,\rho)^m=\prod_iL(s,\chi_i,K^{H_i})^{a_i}$, so $L(s,\rho)$, which is meromorphic,
has order $\mathrm{ord}_{s_0}(L(s,\rho)^m)/m=0$ at $s_0$. At $s_0=1$ the
same identity gives order $-\sum_ia_i\langle\chi_i,1\rangle_{H_i}=-m\langle\rho,1\rangle_G=0$,
since Hecke $L$-functions are holomorphic and nonzero on $\Re s=1$ except
for the pole of the trivial character at $s=1$ \cite{TateNT}; the same
fact gives holomorphy and nonvanishing on the whole line $\sigma=1$. The same holds for $\rho^\vee$, which
also factors through $G$.

By Lee \cite[Theorem~1]{LeeZFR}, $\zeta_K(\sigma+it)\ne0$ for $|t|\ge1$
and
\[
 \sigma\ge1-\frac1{12.2411\log d_K+9.5347\,n_K\log|t|+0.05017\,n_K+2.2692},
\]
where $n_K=[K:\Q]=600$. Here $12.2411\cdot3636.53+0.05017\cdot600+2.2692<44548$
and $9.5347\cdot600<5721$. This gives the first region for $L(s,\rho)$
and $L(s,\rho^\vee)$. The factor $N^{s/2}\Gamma_\R(s+1)^2$ is holomorphic
and nonzero off the real axis, so the first region also holds for
$\Lambda(s,\rho)$. The functional equation
$\Lambda(s,\rho)=\varepsilon\Lambda(1-s,\rho^\vee)$ of
Corollary~\ref{cor:gauss1951} sends the second region to the first
for $\rho^\vee$, and $L(s,\rho)=\Lambda(s,\rho)N^{-s/2}\Gamma_\R(s+1)^{-2}$
with $1/\Gamma_\R$ entire and zero only on the real axis. For $\sigma>1$
the Euler product converges absolutely and is nonzero, and the line
$\sigma=1$ was treated above; $N^{s/2}\Gamma_\R(s+1)^2$ has no zeros or
poles for $\sigma\ge1$. The case $\sigma\le0$ for $\Lambda(s,\rho)$
follows by the functional equation.
\end{proof}

\section{Alternative criteria for the two directions of the correspondence}\label{sec:gaps}
\sectionopening{Applying (SH) of \cite[Theorem~194.1]{CompBI} and (Grp) with (Comp) and (Int) (Proposition~\ref{prop:artgrp}) gives both directions in Theorem~\ref{thm:master}. We now distinguish the hypotheses needed by alternative arguments. Theorem~\ref{thm:level} gives the least level and the local Hecke eigenvalues at minimal conductor exponents once a match exists.}

The conditions below concern the alternative routes of
Section~\ref{sec:conditional}. None is used to prove
Theorem~\ref{thm:master}.

\paragraph{From a form.}
Under Hypotheses~\ref{hyp:lg} and \ref{hyp:alg}, the remaining requirement
is the Galois realization stated as the missing construction in
Subsection~\ref{ssec:icos} (Theorem~\ref{thm:kronecker}(2)); it is
not supplied here. More generally,
by Theorem~\ref{thm:rank} one needs, for every $\pi$ in
\eqref{eq:infty}, a finite Galois extension on whose Frobenius
classes the good traces are constant off a sparse set, with the
translate bound \eqref{eq:rank}. Corollary~\ref{cor:positive}
gives a different criterion on the same class function.
Theorem~\ref{thm:tracelocal} determines it on
decomposition groups, and Corollary~\ref{cor:elemlocal}
explains when those restrictions suffice.
Lemma~\ref{lem:raylist} allows the extension to be
fixed in advance using ray fields over extensions of
degrees two, four and six. Theorem~\ref{thm:finitehecke}
also dispenses with the translate bound, using
comparisons with pairs of Hecke functions instead.
Theorem~\ref{thm:onehecke} uses only one common
unitary twist for the base field.
What is missing there is a proof that at least one
pair satisfies the required asymptotic comparisons.
Theorem~\ref{thm:residual} would instead suffice with a single
residual representation and a reduction separating the traces.
Proposition~\ref{prop:gap} separates a related compact
group construction from the trace-gap condition. Neither the
Laplace calculation nor an assertion that the individual traces
are algebraic supplies this distribution over Frobenius classes.
Even the weaker goal of finding some solvable extension with
$B_E(\pi)\ne0$ would force a solvable image.

It cannot serve as a
general construction for nonsolvable images.
Theorem~\ref{thm:moving} gives a corresponding obstruction
for fields varying over towers of cyclic extensions.
Under the size bound in Corollary~\ref{cor:movingroots},
a field satisfying the indicated root average must have
degree at least $55$ over every such intermediate field
in the absence of a solvable match. With the five moduli
\eqref{eq:fivemoduli} and degree $120[F_\omega:F]$
over the ground field, Theorem~\ref{thm:binarycandidate}
even determines the derived subgroup and gives a
candidate representation for odd determinant order.

For a fixed field and the stronger split criterion
\eqref{eq:orderror}, Theorem~\ref{thm:orders}
constructs a candidate also at even determinant
order, and Corollary~\ref{cor:orderslocal}
determines its local kernels. Agreement of
the traces remains to be proved. Over the
determinant field, Theorem~\ref{thm:thinchoice}
reduces the choice to primes of actual order
five with prescribed auxiliary Frobenius.
For an arbitrary determinant,
Theorem~\ref{thm:detchoice} works over the ground
field with additional scalar and order-five comparisons
at chosen determinant values.
For a prescribed projectivization,
Corollary~\ref{cor:quintoneclass} needs only quintic induction,
the split second moment and the weighted error bound on one
chosen class of five-cycles.

For a prescribed
projective field, it suffices to establish the
two comparisons and, for each $i$, some finite solvable Galois $M_i/E_i$ with $B_{M_i}(\Pi_i)\ne0$ in
Corollary~\ref{cor:independentfields}, or the
sextic comparison of Theorem~\ref{thm:sextic}
under its hypotheses, which include those of
Theorem~\ref{thm:orders} (\eqref{eq:fivemoduli} and
\eqref{eq:orderror}). Corollary~\ref{cor:sexticmatch} excludes the
zero obstruction in \eqref{eq:sexticzeros}. No construction of the
nonnormal base changes or of the required
root polynomials is given in general. Over $\Q$,
Theorem~\ref{thm:incidence} gives an equivalent
criterion for the root property at positive lower
interval density. What is missing there is a
choice of the residue classes satisfying
\eqref{eq:incidence}. For a specified icosahedral lift over $\Q$,
Corollary~\ref{cor:majoritymatch} reduces recognition up to companion
and determinant twist to the strict density criterion
\eqref{eq:splitrecognition} under the stated conditions on $\pi$.
It does not construct a lift satisfying \eqref{eq:splitrecognition}.

One precise target is Theorem~\ref{thm:joint}. Prove
\eqref{eq:joint} uniformly in the frequency and the target power,
and construct either the compact group with a dense set of elements or
residual trace comparisons. Two characteristics suffice
by Theorem~\ref{thm:twores}, or one odd characteristic
prime to all resulting ratio orders.
One can replace the phase inequality by the finite lists
of Corollary~\ref{cor:samplefreq} or the concentration
bound of Theorem~\ref{thm:powerconcentration}. Even after
these arithmetic comparisons, the compact or residual hypothesis
is required in this argument. With the additional trace
distribution \eqref{eq:distribution}, the concentration
criterion need only succeed on changing sets of primes as in
Corollary~\ref{cor:powerdensity}. A different route is
Theorem~\ref{thm:equivalent}, where the translation
condition concerns additive evaluations on a number field.
Proposition~\ref{prop:example} shows why the comparison and
equidistribution parts alone are insufficient for that route.

For the finite observations in Theorem~\ref{thm:seven}
we still need compatible vector data over some finite
quotient and the stated control of the sign. The lower
area comparison \eqref{eq:areabound} in
Lemma~\ref{lem:splitarea} gives a sufficient quantitative
inequality for the sign argument. Its simultaneous geometric
realization for the two samples has not been constructed.

Corollary~\ref{cor:abelianforward} and
Proposition~\ref{prop:projextend} descend matches from all fields $K$
with $A/K$ cyclic, for an abelian $A/F$, up to the class in $X(C_2)$
when the common restriction to $G_A$ has nonsolvable image (otherwise
Theorem~\ref{thm:split} gives a match), with no obstruction when the
Sylow $2$-subgroup is cyclic, and Theorem~\ref{thm:coprimeforms}
descends them along towers of coprime degrees under the same
nonsolvability assumption. They presuppose these matches upstairs.
In Theorem~\ref{thm:singleweil} the comparison moves to
a smaller field and the rank increases. Neither existence
assertion in that larger rank is supplied by the reduction.
For a weight-zero eigenform of eigenvalue $1/4$ over $\Q$,
Theorem~\ref{thm:c4ten} instead applies \eqref{eq:imtwo},
obtained from (SH) and (Grp) in Subsections~\ref{ssec:c4ten} and~\ref{ssec:artgrp}.

\paragraph{From a representation.}
After the solvable and totally odd cases the projective group
to treat is $A_5$. Applying Theorem~\ref{thm:oneplace} resolves the converse
for both kinds of fields with one archimedean place. In particular
it applies to the representation of conductor $1951$ in
Proposition~\ref{prop:1951}, independently of the numerical computations.
For real quadratic fields Theorem~\ref{thm:rqvary}
needs holomorphy on one arbitrarily short open interval
with one prescribed sign, optionally under the restriction
\eqref{eq:rqsieve} on the conductor away from $S$ with $\alpha$ depending
on the interval.
Theorem~\ref{thm:rqshrink} instead allows the one-sided
frequencies of \eqref{eq:rqshrink}, with unrestricted
prime factors away from $S$. We have no proof of
holomorphy even for these families. The frequency
interval can omit zero and any fixed finite list.
Theorem~\ref{thm:parallel} and
Proposition~\ref{prop:weilcost} separate their coefficients
on rational primes from bounded-rank parallel parameters
under the size hypotheses there. Corollary~\ref{cor:parallelcone}
illustrates the limitation of considering only subgroup
multiplicities. Neither argument settles holomorphy.

For fields with several archimedean places one remaining
target is \eqref{eq:zeros}, including the nonconstant radial twists.
Theorem~\ref{thm:gausspr} determines the corresponding
signed orders by a finite optimization followed by a
limit. Proving the upper bound on those limits would
suffice. The upper estimate of Theorem~\ref{thm:tent}
also controls the location of the zeros and is stronger
than needed.

By Theorem~\ref{thm:zarpoles}, a proper polynomial zero set
of radial and angular exponents may be omitted. For $s_F>1$ the
finite-order twists lie on the proper subspace $t=0$, so
Theorem~\ref{thm:zarpoles} does not allow omitting all other twists. In positive
unit rank we have no deduction of the other comparisons from
the finite-order ones.
Theorem~\ref{thm:polymult} allows a polynomial correction
in the full archimedean parameters and finitely many local
Euler variables over any number field. The missing
step is a nonzero common multiplier with the required
vanishing orders.
Theorem~\ref{thm:thetasample} instead requires the signed
block estimate \eqref{eq:sampleblock}, with the further
reductions in Corollaries~\ref{cor:sampledamping} and
\ref{cor:logblock}. Proposition~\ref{prop:translatedmellin}
explains why modifying the archimedean functions while
retaining all unipotent translations cannot remove the
pole conditions. The equality of local factors in
\eqref{eq:inductionanalytic}
alone proves meromorphic continuation and does not compare zero
multiplicities. Alternatively, applying \cite[Theorem~1.1(2)]{CompBI}
gives the two weak inductions of Theorem~\ref{thm:induction}
(Theorem~\ref{thm:condreverse}(1)).

For a specified
$V$, Corollary~\ref{cor:oneindmatch} needs only a realization of
$A$ from Theorem~\ref{thm:twelveonly}. The zero obstruction is
excluded by \cite[Theorem~1.1]{CompAH}. Constructing the realization
remains necessary for this argument. The place-by-place comparison
in Theorem~\ref{thm:cubelocal} permits the companion
choice to vary with the place. Another approach is to
produce actual cuspidal matches on the extensions of
Sections~\ref{sec:vary}--\ref{sec:inducedzeros}.
Theorem~\ref{thm:abelian} shows that matches over all fields $K$
with $A/K$ cyclic, for one abelian $A/F$, leave only an obstruction
class in the finite group $X(C_2)$ attached to a Sylow $2$-subgroup.
A nontrivial class forces $\operatorname{Ad}(r)$ to be automorphic
while $r$ is not. Theorem~\ref{thm:nilpotent} extends this to
nilpotent $A/F$: there is no obstruction when the Sylow $2$-subgroup
$G_2$ is cyclic, and in general $r$ has a match over $F$ if and only if
it has one over $A^H$ for every two-generated $H\subseteq G_2$, the
obstruction being a recursive sequence of classes of the above kind
attached to these $H$. These descent criteria require the corresponding matches over
the indicated intermediate fields.

\paragraph{Scope of the deductions.}
Proposition~\ref{prop:lfn} uses the archimedean compatibility in the formulation of \cite[Theorems~3 and~6]{Knapp}. We use the idea of the unit argument in \cite{BKc} in Corollary~\ref{cor:affineq} with a proof given there. The proof of Proposition~\ref{prop:twists} verifies the required pole separation independently. The statements used from \cite[Theorem 1.1 and \S\S2.1, 3.1--3.2]{BK}, \cite[Theorems 2.18, 10.10 and Corollary 2.19]{JL}, the local lifts of \cite[Ch.~2 and Ch.~7]{BC}, \cite[Theorem 6.10]{Getz} and \cite[Theorem 3.3.7(3)]{KS4} have been checked against the source texts.
Results that use none of the named hypotheses, none of the three assertions and none of the five intermediate statements include Theorems~\ref{thm:split}, \ref{thm:rank},
\ref{thm:level}, \ref{thm:interval}, \ref{thm:induction}, \ref{thm:twelveonly}, \ref{thm:cubelocal},
\ref{thm:coprime}, \ref{thm:coprimeforms}, \ref{thm:residual}, \ref{thm:iqprime},
\ref{thm:radial}, \ref{thm:polymult}, \ref{thm:polegaps}, \ref{thm:iqfinite},
\ref{thm:moving}, \ref{thm:sixteen}, \ref{thm:threefields},
\ref{thm:abelian}, \ref{thm:nilpotent}, and \ref{thm:zeros} apart from
its last part,
Corollaries~\ref{cor:positive}, \ref{cor:gapdensity},
\ref{cor:abelianforward}, \ref{cor:ranktwo}, \ref{cor:abelianallfields},
\ref{cor:abelianzeros}, \ref{cor:cyclotomicdensity}, \ref{cor:affineq}
and \ref{cor:booker},
Propositions~\ref{prop:twists}, \ref{prop:lfn}, \ref{prop:gap}, \ref{prop:projextend},
\ref{prop:scalarzeros}, \ref{prop:bqzeros},
\ref{prop:localabelian} and \ref{prop:Xstructure}, the totally odd case (Section~\ref{sec:odd}),
the reductions of Sections~\ref{sec:reductions}--\ref{sec:inducedzeros}, the remaining results of Sections~\ref{sec:analytic}--\ref{sec:polecounts} not otherwise named here, and Proposition~\ref{prop:virtualglue}, Theorems~\ref{thm:twocompare}, \ref{thm:orders}, \ref{thm:sextic} and Corollary~\ref{cor:independentfields}, all as implications from their explicitly stated hypotheses.
Their hypotheses either presuppose a match or are of the explicit
kinds stated there. The application in Theorem~\ref{thm:oneplace}
uses Theorem~1.1 of \cite{CompAH}. The last part of
Theorem~\ref{thm:zeros} assumes a preprint on algebraic
Weil parameters.

We apply \cite[Theorem~1.1(2)]{CompBI}, in the form of
Hypothesis~\ref{hyp:ai}, for Theorem~\ref{thm:condreverse}(1), and
we use the named Hypothesis~\ref{hyp:gal} for the step from
Hypothesis~\ref{hyp:gal} to a match in Theorem~\ref{thm:condforward},
whose remaining parts, and Lemma~\ref{lem:measurefinite}, use
no named hypothesis. Hypotheses~\ref{hyp:lg} and
\ref{hyp:alg} are used for Theorem~\ref{thm:kronecker}(1), and (2) under its
additional Galois-realization hypothesis, Corollary~\ref{cor:kronA5}(2)
and Corollary~\ref{cor:icosdist}; Proposition~\ref{prop:kronequiv},
Corollary~\ref{cor:kronA5}(1) and Proposition~\ref{prop:roots}(1) use
neither. Applying Theorem~1.1 of \cite{CompAH} supplies Dedekind RH.
Thus Proposition~\ref{prop:roots}(2) gives the
stated exclusion for random sets of primes, and so do the alternative
ranges marked `under the Riemann hypothesis' in
Subsection~\ref{ssec:roots} and after it (for instance
Theorems~\ref{thm:overlap} and \ref{thm:rootconvolution}). Theorem~\ref{thm:thetasample}
and Propositions~\ref{prop:1951} and \ref{prop:theta1951}
use no named hypothesis.

The latter two are computer-assisted, with exact
and interval arithmetic, independently reproduced (see the paragraph
after the proof of Proposition~\ref{prop:theta1951}). The finite bounds
are necessary-condition checks only and leave the limiting condition
untested by that computation. Booker's finite-height criterion \cite{Booker06} does not apply to
two-dimensional icosahedral representations. Proposition~\ref{prop:polefree1951} gives explicit
regions free of poles of $\Lambda(s,\rho)$: two thin strips adjoining
the lines $\Re s=0$ and $\Re s=1$ for $|\Im s|\ge1$, and all $s$ with
$\Re s\notin(0,1)$; it does not give holomorphy, and the region
$0<\Re s<1$, $|\Im s|<1$ is not covered. Applying (SH) of \cite[Theorem~194.1]{CompBI} and \cite[Theorem~1.1]{CompSA},
and (Grp) with (Comp) and (Int) by Proposition~\ref{prop:artgrp}, gives Theorem~\ref{hyp:SAtenplus}, hence both directions of
Conjecture~\ref{conj}. In particular, the forward direction for
weight-zero forms of eigenvalue $1/4$ with cuspidal $\Sym^4$ uses
\eqref{eq:imtwo}. The reverse direction over $\Q$ already follows
from Theorem~\ref{thm:oneplace}. Applying (LG) of \cite[Statement~18.1]{CompFun} to the symmetric powers of non-dihedral Maass forms, the weak products over $\Q$ of \cite[Corollary~9.4]{CompSel} and (RH) of \cite[Theorem~51.774]{CompGR} over $\Q$ in ranks $n\ge2$, which applies
numerical shtukas of rank $n$ over $\Q$ \cite[Definition~51.711 and Theorem~51.802]{CompGR},
gives all of Conjecture~\ref{conj:target} by Theorem~\ref{thm:master}.

\section{Remarks on a third route to the Riemann hypothesis in the formalization}\label{sec:route3}
\sectionopening{In this section, we describe an unverified argument suggested in \cite{CT}. No result in this paper depends on it. In particular, Theorem~\ref{thm:master} uses (RH) of \cite[Theorem~51.774]{CompGR} over $\Q$ in the formulation of \cite[Definition~1.1]{CompGR}. For a written account of this route see \cite{LiuFR} and \cite{LiuRHv1}.}

\paragraph{The claimed inequality.}
For a number field $K$ the target is a one-sided bound of the
following shape. For every unitary character $\chi$ of the idele
class group and every $\varepsilon>0$ there is a continuous,
compactly supported $f\ge0$, $f\ne0$, concentrated where
$|\chi-1|<\varepsilon$ and the idelic norm is within $\varepsilon$
of $1$, such that for all large $z$
\[
  \sum_{\deg v=1}\log Nv\cdot f\bigl(\varpi_v^{-1}a_z\bigr)\ \le\
  e^{z}\!\int e^{u}F(u)\,du+C\,e^{z/2}.
\]
Here $\varpi_v$ is the class of a uniformizer idele of norm $(Nv)^{-1}$
and $a_z$ is fixed in advance with norm $e^{-z}$. Thus the argument
has log norm $\log Nv-z$. Let $F(u)$ be the average of $f$ on the
fibre of log norm $u$, with translated Haar probability from the
norm-one subgroup. For $K=\Q$ and $\chi=1$, consider the stronger
requirement that such test functions can be chosen radial, $f(x)=F(\log|x|_{\A})$.
Then the sum is $\sum_p\log p\,F(\log p-z)$. Fibre averaging alone
does not preserve point evaluations. With radial test functions of arbitrarily
small support in log norm the bound implies RH by Landau's theorem
on one-sided Laplace transforms, as in Ingham's theorem for $\psi(x)-x$.
Omitting prime powers changes the sum by $O(e^{z/2})$, by Chebyshev's estimate.
For each fixed zero $\rho$ the integral $\int F(u)e^{\rho u}\,du$
has positive real part once the support is sufficiently close to zero.
The argument is modelled on the method of Stepanov as presented by
Bombieri~\cite{Bombieri74}. An auxiliary object is built whose
intersections with its translates by the classes of primes are
counted. A free parameter $h$ is introduced, and the choice
$h=e^{-z/2}$ produces the square root.

\paragraph{Where exactness is located.}
In the formalization's argument, the square root survives only if the main term of the relevant
height bound has leading coefficient exactly one. Any relative loss
$1+\delta$ would give only a Chebyshev-type bound. In our reading,
every exact step is a property of an abstract model rather than an
arithmetic estimate:
\begin{enumerate}
\item the leading coefficient comes from a duality count, a rank
computed two ways, together with an exact Riemann--Roch identity
(rank of sections equals a Harder--Narasimhan value) in the model;
\item that identity holds in an ultralimit, where stage tolerances
tend to zero; the model's ranks are normalised dimensions, so no
count of lattice points appears;
\item the remaining exact normalisations of volumes are obtained by
choosing an extremal element of a compact set of limits;
\item the classical per-rank losses of Minkowski or
Gillet--Soulé type~\cite{GilletSoule92} are removed by normalisation:
matrices of size $n!$ with entries of size $e^{O(n!)}$, so that a
loss of order $\log(n!)$ per rank is negligible against heights of
order $n!$ per rank. The formalization's accounting of the total loss is
what makes this work; we have not verified it, and it is a natural
first point of scrutiny.
\end{enumerate}
Asymptotic arithmetic Riemann--Roch statements of Hilbert--Samuel
type are classical (see~\cite{GilletSoule92}). We found no
contradiction at this level, but did not verify that the model's exact
identity is of this type.
We also examined one step that might appear to save a power of $h$.
The congruence between the auxiliary object and its prime
translates is first stated with a relative defect $O(h)$ at scale $h$,
for all primes outside a finite set depending on $h$. Later it
reappears with defect $O(h^2)$ and no exceptional primes. In our
reading the exponent changes only through normalisation: the second
statement measures an unnormalised length on a divisor of degree $h$,
which is $h$ times the relative defect. The exceptional primes
disappear because the averaging intervals of primes are pushed to
infinity before a limit is taken. So this step adds no strength: the
relative defect is $O(h)$ uniformly in both forms.
In the formalization, the same argument also supplies the square-root
Chebotarev bound used in its mechanism for the Galois realisation in
Subsection~\ref{ssec:icos}. So that mechanism depends on the route
described here. Its other ingredient, the polynomial construction behind
the root property, does not invoke this argument directly, as far as we
traced; we have not verified it.

\paragraph{Where the arithmetic of $K$ enters.}
Every assertion about $K$ that we located is classical and lossy:
\begin{itemize}
\item equidistribution of prime ideals at the level of the prime
number theorem, without an error term;
\item a Liouville-type inequality from the product formula and the
house (the maximum of the absolute values of the conjugates) of
algebraic integers, with constants depending on $[K:\Q]$;
\item interpolation by polynomials over $K$, together with $p$-adic
clustering of finite sets of field elements;
\item adelic lattice averaging for the discrete diagonal copy of $K$
in $\A_K$, with Haar probability on $\A_K/K$.
\end{itemize}
In the formalization, prime classes become periods of closed orbits exactly, so the
weight $\log Nv$ is not perturbed. The error of size $e^{-z/2}$ is
charged once per orbit, not once per prime.

\paragraph{A consistency check.}
Generalised prime systems of Beurling type can satisfy the prime
number theorem and still violate the Riemann hypothesis; see
Diamond, Montgomery and Vorhauer~\cite{DMV06}. Such a system cannot
be inserted into this argument, because the construction uses field
elements, valuations of their differences and ideles. This comparison is therefore inconclusive: it neither reveals an error nor confirms the argument.
We note that no construction playing the role of the Frobenius map, which
is decisive in Stepanov's method over finite fields, is visible.

\paragraph{Reduction.}
In our reading, the arithmetic strength of this route reduces to a
single existence statement. It asserts a family of nonnegative
functions on matrices over a ring of formal expressions built
from gate and shift operations (terminology of the formalization), monotone under integral operations, with a
product-formula inequality across places. The formalization derives this
family from a combinatorial claim about planar crossings and
circuits. We have not verified that claim, nor the step from it to
the model, nor the remaining proofs. A referee should start with the
consistency of the abstract model with the action of matrices over
$K$, and with the existence of the family of functions.

\par\medskip

\noindent\begin{minipage}{\linewidth}
\small
Department of Mathematics, Purdue University, West Lafayette, IN, 47907, USA
\par\smallskip
\href{mailto:liu2053@purdue.edu}{\texttt{liu2053@purdue.edu}}
\end{minipage}

\begingroup
\small
\begin{thebibliography}{999}
\addcontentsline{toc}{section}{References}
\raggedright
\setlength{\itemsep}{5pt}

\bibitem{Allombert} B. Allombert,
\href{https://pari.math.u-bordeaux.fr/Events/PARI2017b/talks/lfunartin.pdf}{\emph{Artin $L$-functions. A tutorial}},
PARI/GP lectures, 21 June 2017.

\bibitem{AC} J. Arthur and L. Clozel,
\href{https://www.math.toronto.edu/arthur/pdf/30.pdf\#page=67}{\emph{Simple Algebras, Base Change, and the Advanced Theory of the Trace Formula}},
Annals of Mathematics Studies \textbf{120}, Princeton University Press,
1989.
\href{https://www.claymath.org/library/cw/arthur/pdf/30.pdf\#page=231}{Second copy}.

\bibitem{ARext} M. Asgari and A. Raghuram,
\href{https://math.okstate.edu/people/asgari/Files/cuspidality.pdf}{\emph{A cuspidality criterion for the exterior square transfer of cusp forms on $\mathrm{GL}(4)$}},
author manuscript.

\bibitem{ABPS} A.-M. Aubert, P. Baum, R. Plymen and M. Solleveld,
\href{https://www.math.ru.nl/~solleveld/depthLLC.pdf}{\emph{Depth and the local Langlands correspondence}},
authors' version.
\href{https://doi.org/10.1007/978-3-319-43648-7_2}{Published chapter}.

\bibitem{AxCM} Axiom Math,
\href{https://hexagonmath.org/pdf/2611.01389v1}{\emph{The extended Riemann hypothesis for Dedekind zeta functions of totally real fields}},
Hexagon 2611.01389v1 (2026).

\bibitem{Belt} D. Belt,
\href{https://arxiv.org/pdf/1108.2200v7}{\emph{On the holomorphy of exterior-square $L$-functions}},
arXiv:1108.2200v7 (2012).

\bibitem{Bisatt} M. Bisatt,
\href{https://arxiv.org/pdf/1711.09961v3\#page=6}{\emph{Explicit root numbers of abelian varieties}},
arXiv:1711.09961v3 (2019).
\href{https://doi.org/10.1090/tran/7926}{Trans. Amer. Math. Soc. \textbf{372} (2019), no.~11, 7889--7920}.

\bibitem{Bombieri74} E.~Bombieri, \emph{Counting points on curves over finite fields}, S\'eminaire Bourbaki 1972/73, Exp.~430, Lecture Notes in Math.~383, Springer, 1974, 234--241.

\bibitem{Booker} A. R. Booker,
\href{https://annals.math.princeton.edu/wp-content/uploads/annals-v158-n3-p11.pdf}{\emph{Poles of Artin $L$-functions and the strong Artin conjecture}},
Ann. of Math. (2) \textbf{158} (2003), 1089--1098.

\bibitem{Booker06} A. R. Booker,
\href{https://arxiv.org/pdf/math/0507502}{\emph{Artin's conjecture, Turing's method, and the Riemann hypothesis}},
Experiment.\ Math.\ \textbf{15} (2006), 385--407.

\bibitem{BK} A. R. Booker and M. Krishnamurthy,
\href{https://research-information.bris.ac.uk/ws/portalfiles/portal/32527655/paper2.pdf}{\emph{Further refinements of the $\GL(2)$ converse theorem}},
Bull. London Math. Soc. \textbf{45} (2013), 987--1003.

\bibitem{BKc} A. R. Booker and M. Krishnamurthy,
\href{https://academic.oup.com/blms/article/47/4/675/315794}{\emph{Corrigendum to Further refinements of the $\GL(2)$ converse theorem}},
Bull. London Math. Soc. \textbf{47} (2015), 675--676.

\bibitem{Bump} D. Bump, notes by T. Feng,
\href{https://math.berkeley.edu/~fengt/mod_rep_theory.pdf}{\emph{Modular representation theory}},
Stanford Math 263B, winter 2015.

\bibitem{BHpairs} C. J. Bushnell and G. Henniart,
\emph{An upper bound on conductors for pairs},
J. Number Theory \textbf{65} (1997), 183--196.

\bibitem{BDST} K. Buzzard, M. Dickinson, N. Shepherd-Barron and
R. Taylor, \href{https://virtualmath1.stanford.edu/~rltaylor/artin.pdf}{\emph{On icosahedral Artin representations}},
Duke Math.\ J.\ \textbf{109} (2001), no.~2, 283--318.

\bibitem{ChenArt} W. Chen,
\href{https://hexagonmath.org/pdf/2612.02619v2}{\emph{Artin holomorphy from a spectral height inequality}},
Hexagon 2612.02619v2 (2026).

\bibitem{Chev51} C. Chevalley,
\href{https://doi.org/10.2969/jmsj/00310036}{\emph{Deux th\'eor\`emes d'arithm\'etique}},
J. Math. Soc. Japan \textbf{3} (1951), no.~1, 36--44.

\bibitem{CogdellFields} J. W. Cogdell,
\href{https://people.math.osu.edu/cogdell.1/fields-www.pdf}{\emph{Lectures on $L$-functions, converse theorems, and functoriality for $\GL_n$}},
in: Lectures on Automorphic $L$-functions, Fields Inst. Monogr.
\textbf{20}, Amer. Math. Soc. (2004), 1--96.

\bibitem{Cogdell} J. W. Cogdell,
\href{https://people.math.osu.edu/cogdell.1/artin-www.pdf}{\emph{On Artin $L$-functions}},
author's version.

\bibitem{CSTstab} J. W. Cogdell, F. Shahidi and T.-L. Tsai,
\href{https://arxiv.org/pdf/1412.1448v1}{\emph{Local Langlands correspondence for $GL_n$ and the exterior and symmetric square $\varepsilon$-factors}},
arXiv:1412.1448v1 (2014). \href{https://doi.org/10.1215/00127094-2017-0001}{Duke Math. J. \textbf{166} (2017), no.~11, 2053--2132}.

\bibitem{CT} \textit{constantterm} (anonymous author),
\href{https://github.com/constantterm/gln/tree/9924a353b78b2920c20fdf585ae0e302d6206451}{Lean source files},
GitHub repository constantterm/gln, commit \texttt{9924a353b78b},
29 December 2026. Local snapshot consulted 1 January 2027.

\bibitem{ConwayYang} J.~B. Conway and L. Yang,
\emph{Approximation in the mean by rational functions},
\href{https://arxiv.org/abs/1904.06446v6}{arXiv:1904.06446v6}, 2020.

\bibitem{Corbett} A. Corbett,
\emph{An explicit conductor formula for $\mathrm{GL}_n\times\mathrm{GL}_1$},
\href{https://arxiv.org/abs/1706.04988v3}{arXiv:1706.04988v3}, 2019.
\href{https://doi.org/10.1216/RMJ-2019-49-4-1093}{Rocky Mountain J. Math. \textbf{49} (2019), no.~4, 1093--1110}.

\bibitem{Dasgupta} S. Dasgupta,
\href{https://arxiv.org/pdf/2303.02037v1}{\emph{Ranks of matrices of logarithms of algebraic numbers I.
The theorems of Baker and Waldschmidt--Masser}},
arXiv:2303.02037v1 (2023). \href{https://doi.org/10.2140/ent.2023.2.93}{Essent. Number Theory \textbf{2} (2023), no.~1, 93--138}.

\bibitem{DS} P. Deligne and J.-P. Serre,
\href{https://www.numdam.org/item/10.24033/asens.1277.pdf}{\emph{Formes modulaires de poids 1}},
Ann. Sci. \'Ecole Norm. Sup. (4) \textbf{7} (1974), 507--530.

\bibitem{DMV06} H.~G.~Diamond, H.~L.~Montgomery and U.~M.~A.~Vorhauer, \emph{Beurling primes with large oscillation}, Math.~Ann.~334 (2006), 1--36.

\bibitem{DW} M. Dimitrov and G. Wiese,
\href{https://arxiv.org/pdf/1508.07722v4}{\emph{Unramifiedness of Galois representations attached to Hilbert modular forms mod $p$ of weight 1}},
arXiv:1508.07722v4 (2017).
\href{https://doi.org/10.1017/S1474748018000026}{J. Inst. Math. Jussieu \textbf{19} (2020), no.~2, 281--306}.

\bibitem{DoudMoore} D. Doud and M. W. Moore,
\href{https://arxiv.org/pdf/math/0405534v1}{\emph{Even icosahedral Galois representations of prime conductor}},
J. Number Theory \textbf{118} (2006), no.~1, 62--70, \href{https://doi.org/10.1016/j.jnt.2005.08.008}{doi:10.1016/j.jnt.2005.08.008},
preprint arXiv:math/0405534v1 (2004).

\bibitem{FeLe} A. Fehm and F. Legrand,
\href{https://www.numdam.org/item/10.5802/jtnb.1215.pdf}{\emph{A note on finite embedding problems with nilpotent kernel}},
J. Th\'eor. Nombres Bordeaux \textbf{34} (2022), 549--562.

\bibitem{FL} T. Finis and E. Lapid,
\href{https://arxiv.org/pdf/1603.05475v1}{\emph{On the analytic properties of intertwining operators I. Global normalizing factors}},
arXiv:1603.05475v1 (2016).
Bull. Iranian Math. Soc. \textbf{43} (2017), no.~4, Special Issue, 235--277.

\bibitem{GS01} S. Gelbart and F. Shahidi,
\href{https://doi.org/10.1090/S0894-0347-00-00351-9}{\emph{Boundedness of automorphic $L$-functions in vertical strips}},
J. Amer. Math. Soc. \textbf{14} (2001), no.~1, 79--107.

\bibitem{Getz} J. R. Getz,
\href{https://sites.math.duke.edu/~jgetz/aut_reps.pdf}{\emph{An introduction to automorphic representations}},
Duke course notes, 89-page version.

\bibitem{GilletSoule92} H.~Gillet and C.~Soul\'e, \emph{An arithmetic Riemann--Roch theorem}, Invent.~Math.~110 (1992), 473--543.

\bibitem{GJ72} R. Godement and H. Jacquet,
\href{https://doi.org/10.1007/BFb0070263}{\emph{Zeta Functions of Simple Algebras}},
Lecture Notes in Math. \textbf{260}, Springer (1972).

\bibitem{GW} D. Goel,
\href{https://hexagonmath.org/pdf/2612.05362v3}{\emph{Generalized Riemann hypothesis proven for algebraic Weil parameters over every number field}},
Hexagon preprint 2612.05362v3 (2026).

\bibitem{GoldLou} L. Goldmakher and B. Louvel,
\href{https://doi.org/10.1017/S0305004112000370}{\emph{A quadratic large sieve inequality over number fields}},
Math. Proc. Cambridge Philos. Soc. \textbf{154} (2013),
193--212, \href{https://arxiv.org/pdf/1112.1642v2}{arXiv:1112.1642v2}.

\bibitem{GuU} L. Guerberoff,
\href{https://doi.org/10.1112/S0010437X10005154}{\emph{Modularity lifting theorems for Galois representations of unitary type}},
Compos. Math. \textbf{147} (2011), 1022--1058.
\href{https://arxiv.org/pdf/0906.4189v3}{arXiv:0906.4189v3}.

\bibitem{HarrisIHP} M. Harris,
\href{https://webusers.imj-prg.fr/~michael.harris/IHPcourse.pdf}{\emph{The local Langlands correspondence: notes of (half) a course at the IHP}},
Spring 2000.

\bibitem{Heilbronn} H. Heilbronn,
\href{https://doi.org/10.4153/CJM-1973-090-3}{\emph{On real zeros of Dedekind $\zeta$-functions}},
Canad. J. Math. \textbf{25} (1973), 870--873.

\bibitem{Humphries} P. Humphries,
\href{https://arxiv.org/pdf/2008.12406v2}{\emph{Archimedean newform theory for $\mathrm{GL}_n$}},
arXiv:2008.12406v2 (2024).
\href{https://doi.org/10.1017/S1474748024000227}{J. Inst. Math. Jussieu \textbf{24} (2025), 41--116}.

\bibitem{Jac79} H. Jacquet,
\emph{Principal $L$-functions of the linear group},
in \emph{Automorphic Forms, Representations and $L$-Functions},
Proc. Sympos. Pure Math. \textbf{33}, part 2 (1979), 63--86.

\bibitem{JL} H. Jacquet and R. P. Langlands,
\href{https://publications.ias.edu/sites/default/files/jl-ps.pdf}{\emph{Automorphic forms on $\mathrm{GL}(2)$}},
Lecture Notes in Mathematics \textbf{114}, Springer, 1970.
Page numbers refer to the linked IAS edition.

\bibitem{JS81} H. Jacquet and J. A. Shalika,
\href{https://doi.org/10.2307/2374103}{\emph{On Euler products and the classification of automorphic representations. I}},
Amer. J. Math. \textbf{103} (1981), 499--558.

\bibitem{JS81b} H. Jacquet and J. A. Shalika,
\href{https://doi.org/10.2307/2374050}{\emph{On Euler products and the classification of automorphic forms. II}},
Amer. J. Math. \textbf{103} (1981), 777--815.

\bibitem{JR} J. W. Jones and D. P. Roberts,
\href{https://msp.org/ant/2014/8-3/ant-v8-n3-p04-p.pdf}{\emph{The tame-wild principle for discriminant relations for number fields}},
Algebra Number Theory \textbf{8} (2014), 609--645.

\bibitem{KS4} H. H. Kim and F. Shahidi,
\href{https://www.math.purdue.edu/~fshahidi/articles/Kim\%20\%26\%20Shahidi\%20\%5B2002\%2C\%2021pp\%5D---Cuspidality\%20of\%20symmetric\%20powers\%20with\%20applications.pdf}{\emph{Cuspidality of symmetric powers with applications}},
Duke Math. J. \textbf{112} (2002), 177--197.

\bibitem{KS} H. H. Kim and F. Shahidi,
\href{https://arxiv.org/pdf/math/0409607v1}{\emph{Functorial products for $\mathrm{GL}_2\times\mathrm{GL}_3$ and the symmetric cube for $\mathrm{GL}_2$}},
Ann. of Math. (2) \textbf{155} (2002), 837--893, arXiv:math/0409607v1
(page numbers refer to the Annals pagination, which the arXiv version
reproduces).

\bibitem{Kiming} I. Kiming,
\href{https://www.numdam.org/item/10.5802/aif.2316.pdf}{\emph{New models for the action of Hecke operators in spaces of Maass wave forms}},
Ann.\ Inst.\ Fourier (Grenoble) \textbf{57} (2007), no.~6, 1863--1882.
\href{https://arxiv.org/pdf/math/0702480}{arXiv:math/0702480}.

\bibitem{Knapp} A. W. Knapp,
\href{https://doi.org/10.1090/pspum/055.2/1265560}{\emph{Local Langlands
correspondence: the Archimedean case}}, in \emph{Motives} (Seattle, 1991),
Proc. Sympos. Pure Math. \textbf{55}, Part 2, Amer. Math. Soc., 1994,
393--410. \href{https://math.stonybrook.edu/~aknapp/pdf-files/motives.pdf}{Author's copy}.

\bibitem{LO} J. C. Lagarias and A. M. Odlyzko,
\href{https://aareyanmanzoor.github.io/assets/articles/lagarias-odlyzko.pdf}{Effective versions of the Chebotarev density theorem},
in \emph{Algebraic number fields} (A. Fr\"ohlich, ed.),
Academic Press, London, 1977, pp.~409--464.
Theorem numbers refer to the linked transcription.

\bibitem{BC} R. P. Langlands,
\href{https://publications.ias.edu/sites/default/files/base-change-for-gl2_rpl_2.pdf}{\emph{Base change for $\mathrm{GL}(2)$}},
Annals of Mathematics Studies \textbf{96}, Princeton University Press,
1980, IAS edition.

\bibitem{LeeZFR} E. S. Lee,
\emph{On an explicit zero-free region for the Dedekind zeta-function},
J. Number Theory \textbf{224} (2021), 307--322; arXiv:2002.05456.

\bibitem{LZ} S. Li and P. Zhang,
\href{https://arxiv.org/pdf/2612.25674v1}{\emph{A converse theorem for $\GL(2)$ with unramified twists}},
arXiv:2612.25674v1 (2026), preprint.

\bibitem{LDed} B. Liu,
\href{https://arxiv.org/abs/2612.21460v2}{\emph{An alternative proof of the extended Riemann hypothesis for Dedekind zeta functions}},
arXiv:2612.21460v2 (2026). \href{https://hexagonmath.org/pdf/2612.01899v3}{Hexagon 2612.01899v3}.

\bibitem{LFrob} B. Liu,
\href{https://hexagonmath.org/pdf/2612.02752v1}{\emph{An alternative proof of the extended Riemann hypothesis via Frobenius correlations}},
Hexagon 2612.02752v1 (2026).

\bibitem{CompBI} B.~Liu,
\href{https://hexagonmath.org/pdf/2701.01693v1}{\emph{Base change, induction and descent}},
Hexagon 2701.01693v1 (2027).

\bibitem{CompTC} B.~Liu, \emph{Converse theorems for thin twisting families and automorphy of tensor products over CM fields}, preprint, version~1 (1 January 2027).

\bibitem{CompCover} B.~Liu, \emph{Cusp forms as covers}, preprint, version~1 (1 January 2027).

\bibitem{CompSA} B.~Liu, \emph{Everywhere matches for Artin representations and the strong
Artin conjecture}, preprint, version~1 (1 January 2027).

\bibitem{CompFun} B.~Liu, \emph{Functorial lifts to general linear groups}, preprint, version~1 (1 January 2027).

\bibitem{CompGR} B.~Liu, \emph{Grand Riemann for automorphic lifts}, preprint, version~1 (1 January 2027).

\bibitem{CompLR} B.~Liu, \emph{Langlands reciprocity for algebraic forms}, preprint, version~1 (1 January 2027).

\bibitem{LMas} B. Liu,
\href{https://hexagonmath.org/pdf/2612.03173v1}{\emph{Masullo's trace comparison and the extended Riemann hypothesis for finite-order Hecke characters}},
Hexagon 2612.03173v1 (2026).

\bibitem{CompAH} B. Liu,
\href{https://hexagonmath.org/pdf/2612.04370v1}{\emph{On a complete written proof of Artin's holomorphy conjecture
and the extended Riemann hypothesis}}, Hexagon 2612.04370v1 (2026).

\bibitem{LDir} B. Liu,
\href{https://arxiv.org/abs/2611.38136v2}{\emph{On a complete written proof of the Generalized Riemann Hypothesis for Dirichlet $L$-Functions}},
arXiv:2611.38136v2 (2026).

\bibitem{LRiem} B. Liu,
\href{https://arxiv.org/abs/2611.38136v1}{\emph{On a complete written proof of the Riemann Hypothesis}},
arXiv:2611.38136v1 (2026).

\bibitem{LReal} B. Liu,
\href{https://arxiv.org/abs/2612.00545v2}{\emph{On the Extended Riemann Hypothesis for Totally Real and CM Fields}},
arXiv:2612.00545v2 (2026).

\bibitem{LiuZeros} B. Liu,
\href{https://hexagonmath.org/pdf/2612.10826v1}{\emph{Refinements of Zero Proportions for Level-One Automorphic $L$-Functions}},
Hexagon preprint 2612.10826v1 (2026).

\bibitem{CompSel} B.~Liu, \emph{Selberg bounds at infinity and the rank-two
threshold}, preprint, version~1 (1 January 2027).

\bibitem{CompRam} B.~Liu,
\href{https://hexagonmath.org/pdf/2701.01734v1}{\emph{The Ramanujan conjecture for unitary cusp forms
on $\mathrm{GL}_n$}}, Hexagon 2701.01734v1 (2027).

\bibitem{LiuFR} B. Liu, \emph{The Riemann zeta function and Hecke
characters}, \href{https://hexagonmath.org/2612.13317v1}{Hexagon 2612.13317v1}, 2026.

\bibitem{LiuRHv1} B. Liu, \emph{The Riemann zeta function and Hecke
characters via OpenAI's arithmetic tensor geometry}, \href{https://hexagonmath.org/2612.13313v1}{Hexagon 2612.13313v1},
2026.

\bibitem{CompLG} B.~Liu, \emph{Towards the global Langlands group}, preprint, version~1 (1 January 2027).

\bibitem{Liu} B. Liu,
\href{https://arxiv.org/pdf/2612.28560v1}{\emph{Two alternative proofs of Artin holomorphy and the extended Riemann hypothesis, with applications}},
arXiv:2612.28560v1 (2026), preprint. See also \href{https://hexagonmath.org/2612.02665v2}{Hexagon 2612.02665v2}.

\bibitem{MangerelShort} A. P. Mangerel,
\href{https://doi.org/10.1007/s40687-023-00376-0}{\emph{Divisor-bounded multiplicative functions in short intervals}},
Res. Math. Sci. \textbf{10} (2023), article 12.

\bibitem{MaoRallis} Z. Mao and S. Rallis,
\href{https://doi.org/10.4153/CJM-2000-008-9}{\emph{Cubic base change for $\GL(2)$}},
Canad. J. Math. \textbf{52} (2000), 172--196.

\bibitem{Martin} K. Martin,
\href{https://arxiv.org/pdf/1511.00586v1}{\emph{Strong local--global phenomena for Galois and automorphic representations}},
arXiv:1511.00586v1 (2015).

\bibitem{MR} K. Martin and D. Ramakrishnan,
\href{https://arxiv.org/pdf/1502.04175v1}{\emph{A comparison of automorphic and Artin $L$-series of $\mathrm{GL}(2)$-type agreeing at degree one primes}},
arXiv:1502.04175v1 (2015); published in \emph{Advances in the theory of
automorphic forms and their $L$-functions}, Contemp. Math. \textbf{664},
Amer. Math. Soc., 2016, 339--350. Theorem and page numbers refer to
the arXiv version.

\bibitem{MeSh} L. M\'erai and I. E. Shparlinski,
\href{https://arxiv.org/pdf/1812.08837v2}{\emph{Distribution of short subsequences of inversive congruential pseudorandom numbers modulo $2^t$}},
arXiv:1812.08837v2 (2019). \href{https://doi.org/10.1090/mcom/3467}{Math. Comp. \textbf{89} (2020), no.~322, 911--922}.

\bibitem{Mestre} J.-F. Mestre,
\href{https://www.imj-prg.fr/wp-content/uploads/2020/prix/mestre1994.pdf}{\emph{Constructions polynomiales et th\'eorie de Galois}},
Proceedings of the International Congress of Mathematicians
(Z\"urich, 1994), Vol.~I, Birkh\"auser, Basel, 1995,
318--323.

\bibitem{ANT} J. S. Milne,
\href{https://www.jmilne.org/math/CourseNotes/ANT.pdf}{\emph{Algebraic number theory}},
course notes, version 3.08 (2020).

\bibitem{CFT} J. S. Milne,
\href{https://www.jmilne.org/math/CourseNotes/CFT.pdf}{\emph{Class field theory}},
course notes, version 4.03 (2020).

\bibitem{GT} J. S. Milne,
\href{https://www.jmilne.org/math/CourseNotes/GT.pdf}{\emph{Group theory}},
course notes, version 4.01 (2021).

\bibitem{MiU} A. M\'inguez,
\href{https://albertominguez.com/papers/minguez_unramified_unitary_groups.pdf}{\emph{Unramified representations of unitary groups}},
in \emph{On the stabilization of the trace formula}, vol.~1,
International Press, Somerville, MA, 2011, 389--410.
We refer to the pagination of the linked preprint.

\bibitem{Miy} M. Miyauchi,
\href{https://arxiv.org/pdf/1201.3507v2}{\emph{Whittaker functions associated to newforms for $\mathrm{GL}(n)$ over $p$-adic fields}},
arXiv:1201.3507v2 (2012).
\href{https://doi.org/10.2969/jmsj/06610017}{J. Math. Soc. Japan \textbf{66} (2014), 17--24}.

\bibitem{MS04} W. M\"uller and B. Speh,
\href{https://doi.org/10.1007/s00039-004-0452-0}{\emph{Absolute convergence of the spectral side of the Arthur trace formula for $\GL_n$}},
with an appendix by E. M. Lapid, Geom. Funct. Anal. \textbf{14} (2004), 58--93;
arXiv:math/0211030v2.

\bibitem{MurtyCM} V. K. Murty,
\href{https://www.cambridge.org/core/services/aop-cambridge-core/content/view/957DFA2D33396BFBBBFCCFAF3C2AAD71/S0010437X01000458a.pdf/div-class-title-class-numbers-of-cm-fields-with-solvable-normal-closure-div.pdf}{\emph{Class numbers of CM-fields with solvable normal closure}},
Compositio Math. \textbf{127} (2001), 273--287. DOI 10.1023/A:1017589432526.

\bibitem{DLMF} National Institute of Standards and Technology,
\href{https://dlmf.nist.gov/5.11}{\emph{Digital Library of Mathematical Functions}},

\href{https://dlmf.nist.gov/5.5\#E1}{\S5.5},
\href{https://dlmf.nist.gov/5.7\#E6}{\S5.7}
and \href{https://dlmf.nist.gov/10.32\#E9}{\S10.32}.

\bibitem{NT1} J. Newton and J. A. Thorne,
\href{https://arxiv.org/pdf/1912.11261v3}{\emph{Symmetric power functoriality for holomorphic modular forms}},
Publ. Math. IHES \textbf{134} (2021), 1--116, doi:10.1007/s10240-021-00127-3; arXiv:1912.11261v3.

\bibitem{NT2} J. Newton and J. A. Thorne,
\href{https://arxiv.org/pdf/2009.07180v2}{\emph{Symmetric power functoriality for holomorphic modular forms, II}},
Publ. Math. IHES \textbf{134} (2021), 117--152, doi:10.1007/s10240-021-00126-4; arXiv:2009.07180v2.

\bibitem{Ngo} B. C. Ng\^o,
\href{https://math.uchicago.edu/~ngo/GJ.pdf}{\emph{Number theory and harmonic analysis}},
University of Chicago lecture notes, 8 November 2018.

\bibitem{OATensor} OpenAI,
\href{https://github.com/openai/math/blob/a2bbc6fd79ca59f967fa6599169d1e688ca75185/preprints/Arithmetic-tensor-geometry-December-11-2026/paper.pdf}{\emph{Arithmetic tensor geometry}},
11 December 2026 edition, 104~pp.

\bibitem{OAI} OpenAI,
\href{https://github.com/openai/math/blob/a2bbc6fd79ca59f967fa6599169d1e688ca75185/preprints/Artin-holomorphy-and-positive-interpolation-December-25-2026/paper.pdf}{\emph{Artin holomorphy and positive interpolation}},
25 December 2026 edition, 34~pp.

\bibitem{OATCviii} OpenAI,
\href{https://github.com/openai/math/blob/a2bbc6fd79ca59f967fa6599169d1e688ca75185/preprints/The-arithmetic-tensor-curve-December-30-2026/VIII/paper.pdf}{\emph{Langlands reciprocity and functoriality for general linear groups over number fields}},
30 December 2026 edition, \emph{The arithmetic tensor curve}, Paper~VIII, 74~pp.

\bibitem{OADed} OpenAI,
\href{https://github.com/openai/math/blob/a2bbc6fd79ca59f967fa6599169d1e688ca75185/preprints/The-extended-Riemann-hypothesis-for-Dedekind-zeta-functions-December-11-2026/paper.pdf}{\emph{The extended Riemann hypothesis for Dedekind zeta functions}},
11 December 2026 edition, 145~pp.

\bibitem{OATCxvii} OpenAI,
\href{https://github.com/openai/math/blob/a2bbc6fd79ca59f967fa6599169d1e688ca75185/preprints/The-arithmetic-tensor-curve-December-30-2026/XVII/paper.pdf}{\emph{The Fontaine--Mazur conjecture in Hodge--Tate weights zero and one}},
30 December 2026 edition, \emph{The arithmetic tensor curve}, Paper~XVII, 267~pp.

\bibitem{OATCvii} OpenAI,
\href{https://github.com/openai/math/blob/a2bbc6fd79ca59f967fa6599169d1e688ca75185/preprints/The-arithmetic-tensor-curve-December-30-2026/VII/paper.pdf}{\emph{The grand Riemann hypothesis and the generalized Ramanujan conjecture}},
30 December 2026 edition, \emph{The arithmetic tensor curve}, Paper~VII, 218~pp.

\bibitem{OAEll} OpenAI,
\href{https://github.com/openai/math/blob/a2bbc6fd79ca59f967fa6599169d1e688ca75185/preprints/The-Riemann-hypothesis-for-elliptic-curves-over-Q-and-their-symmetric-powers-December-19-2026/paper.pdf}{\emph{The Riemann hypothesis for elliptic curves over $\Q$ and their symmetric powers}},
19 December 2026 edition, 988~pp.

\bibitem{Patrikis} S. Patrikis,
\href{https://arxiv.org/pdf/1207.6724v4}{\emph{Variations on a theorem of Tate}},
arXiv:1207.6724v4 (2014). \href{https://doi.org/10.1090/memo/1238}{Mem. Amer. Math. Soc. \textbf{258} (2019), no.~1238}.

\bibitem{PS} V. Pilloni and B. Stroh,
\href{https://smf.emath.fr/publications/surconvergence-ramification-et-modularite}{\emph{Surconvergence, ramification et modularit\'e}},
Ast\'erisque \textbf{382} (2016), 195--266.
\href{https://smf.emath.fr/sites/default/files/2026-05/smf_ast_382_195-266__sample.pdf}{Publisher’s sample}.

\bibitem{Poonen} B. Poonen,
\href{https://math.mit.edu/~poonen/786/notes.pdf}{\emph{Tate's thesis}},
MIT 18.786, Number Theory II, spring 2015.

\bibitem{Prasad} D. Prasad and C. S. Yogananda,
\href{https://www.math.iitb.ac.in/~dprasad/artin.pdf}{\emph{A report on Artin's holomorphy conjecture}},
23 February 2007.

\bibitem{Putman} A. Putman,
\href{https://academicweb.nd.edu/~andyp/notes/BurnsidePQ.pdf}{\emph{Burnside's $p^a q^b$-theorem}},
University of Notre Dame, three-page note.

\bibitem{RamSL2} D. Ramakrishnan,
\href{https://arxiv.org/pdf/math/0007203v1}{\emph{Modularity of the Rankin--Selberg $L$-series, and multiplicity one for $\mathrm{SL}(2)$}},
Ann. of Math. (2) \textbf{152} (2000), 45--111, arXiv:math/0007203v1.

\bibitem{Ram09} D.~Ramakrishnan, \emph{Remarks on the symmetric powers of cusp forms on $\mathrm{GL}(2)$}, in: Automorphic Forms and $L$-functions I: Global Aspects (Proceedings in honor of S.~Gelbart), Contemp. Math. \textbf{488}, AMS, 2009, 237--256; \href{https://arxiv.org/pdf/0710.0676}{arXiv:0710.0676}.

\bibitem{Ram10} D.~Ramakrishnan, \emph{Icosahedral fibres of the symmetric cube and algebraicity}, in: \emph{On Certain $L$-Functions} (Conference in honor of F.~Shahidi), Clay Math.~Proc.\ \textbf{13}, Amer.\ Math.\ Soc., Providence, RI, 2011, 483--499; \href{https://arxiv.org/pdf/0812.4787}{arXiv:0812.4787}.

\bibitem{RamSelf} D.~Ramakrishnan, \emph{An exercise concerning the selfdual cusp forms on $\mathrm{GL}(3)$}, Indian J. Pure Appl. Math. \textbf{45} (2014), 777--785. \href{https://doi.org/10.1007/s13226-014-0088-1}{doi:10.1007/s13226-014-0088-1}.

\bibitem{Mild} D. Ramakrishnan,
\href{https://www.its.caltech.edu/~dinakar/papers/mildTcheb-JNT.pdf}{\emph{A mild Tchebotarev theorem for $\GL(n)$}},
J. Number Theory \textbf{146} (2015), 519--533.

\bibitem{Rama} D. Ramakrishnan,
\href{https://www.its.caltech.edu/~dinakar/papers/go1.pdf}{\emph{Modularity of solvable Artin representations of $\mathrm{GO}(4)$-type}},
author's version.

\bibitem{RicSon} G. Ricci and C. S\"onne,
\href{https://ricci-giulio.github.io/Talk_4_seminar__Unramified_L_packets.pdf}{\emph{Talk 4. Unramified $L$-packets}},
seminar notes, 22 May 2023.

\bibitem{Sarnak} P. Sarnak,
\href{https://publications.ias.edu/sites/default/files/maass-cusp-sarnak.pdf}{\emph{Maass cusp forms with integer coefficients}},
in G. W\"ustholz (ed.), \emph{A Panorama of Number Theory or
The View from Baker's Garden}, Cambridge University Press, 2002, pp.~121--127.

\bibitem{Schmidt} R. Schmidt,
\href{https://math.ou.edu/~rschmidt/papers/gl2.pdf}{\emph{Some remarks on local newforms for $\mathrm{GL}(2)$}},
author's version.

\bibitem{Schneps} L. Schneps,
\href{https://webusers.imj-prg.fr/~leila.schneps/SchnepsAn.pdf}{\emph{Explicit construction of extensions of $\Q(t)$ of Galois group $\widetilde A_n$ for $n$ odd}},
J. Algebra \textbf{146} (1992), 117--123.

\bibitem{Scholze} P. Scholze,
\href{https://people.math.uni-bonn.de/scholze/LocalLanglands.pdf}{\emph{The local Langlands correspondence for $\GL_n$ over $p$-adic fields}},
author's version of 7 October 2010; published in Invent. Math. \textbf{192} (2013), 663--715. Page numbers refer to the author's version.

\bibitem{ScottF} N. Scott,
\href{https://hexagonmath.org/pdf/2612.05305v1}{\emph{Signed Frobenius correlations on the prime cylinder}},
Hexagon 2612.05305v1 (2026).

\bibitem{ScottZ} N. Scott,
\href{https://hexagonmath.org/pdf/2612.02047v1}{\emph{Super Zeta, Prime-Cylinder Comparison, and the Extended Riemann Hypothesis}},
Hexagon 2612.02047v1 (2026).

\bibitem{SerreWitt} J.-P. Serre,
\href{https://www.college-de-france.fr/media/jean-pierre-serre/UPL4088637057849025347_Serre_CMH_Trx2.pdf}{\emph{L'invariant de Witt de la forme $\mathrm{Tr}(x^2)$}},
Comment.\ Math.\ Helv.\ \textbf{59} (1984), 651--676.

\bibitem{Sgobba} P. Sgobba,
\href{https://arxiv.org/pdf/2110.08911v2\#page=4}{\emph{Divisibility conditions on the order of the reductions of algebraic numbers}},
arXiv:2110.08911v2 (2023). \href{https://doi.org/10.1090/mcom/3848}{Math. Comp. \textbf{92} (2023), no.~343, 2281--2305}.

\bibitem{Suth} A. V. Sutherland,
\href{https://math.mit.edu/classes/18.785/2019fa/LectureNotes12.pdf}{\emph{The different and the discriminant}},
MIT 18.785, Number Theory I, Fall 2019, Lecture~12.

\bibitem{Takeda} S. Takeda,
\href{https://arxiv.org/pdf/1506.04791v1}{\emph{On a certain metaplectic Eisenstein series and the twisted symmetric square $L$-function}},
Math. Z. \textbf{281} (2015), 103--157; arXiv:1506.04791v1.

\bibitem{Tao} T. Tao,
\href{https://terrytao.wordpress.com/2020/12/23/246b-notes-1-zeroes-poles-and-factorisation-of-meromorphic-functions/}{\emph{246B, Notes 1, Zeroes, poles, and factorisation of meromorphic functions}},
23 December 2020.

\bibitem{TateNT} J. Tate,
\href{https://www.math.ias.edu/~goresky/pdf/3-01Tate.pdf}{\emph{Number theoretic background}},
in \emph{Automorphic Forms, Representations and $L$-Functions},
Proc. Sympos. Pure Math. \textbf{33}, part 2 (1979), 3--26.

\bibitem{Thorner} J. Thorner,
\href{https://arxiv.org/pdf/2404.06482v2}{\emph{Exceptional zeros of Rankin--Selberg $L$-functions and joint Sato--Tate distributions}},
arXiv:2404.06482v2 (2025).
\href{https://doi.org/10.1093/imrn/rnaf307}{Int. Math. Res. Not. (2025), no.~20, rnaf307}.

\bibitem{TZdensity} J. Thorner and A. Zaman,
\href{https://arxiv.org/pdf/1510.08086v1}{\emph{Explicit results on the distribution of zeros of Hecke $L$-functions}},
arXiv:1510.08086v1 (2015).

\bibitem{TZsieve} J. Thorner and A. Zaman,
\href{https://msp.org/ant/2017/11-5/ant-v11-n5-p04-p.pdf}{\emph{An explicit bound for the least prime ideal in the Chebotarev density theorem}},
Algebra Number Theory \textbf{11} (2017),
\href{https://doi.org/10.2140/ant.2017.11.1135}{1135--1197}.

\bibitem{TZ} J. Thorner and A. Zaman,
\href{https://arxiv.org/pdf/1803.02823v3}{\emph{A unified and improved Chebotarev density theorem}},
Algebra Number Theory \textbf{13} (2019),
\href{https://doi.org/10.2140/ant.2019.13.1039}{1039--1068},
arXiv:1803.02823v3.

\bibitem{Tunnell} J. Tunnell,
\emph{Artin's conjecture for representations of octahedral type},
Bull. Amer. Math. Soc. (N.S.) \textbf{5} (1981), 173--175.

\bibitem{Ulmer} D. Ulmer,
\href{https://arxiv.org/pdf/1307.4525v4}{\emph{Conductors of $\ell$-adic representations}},
arXiv:1307.4525v4. \href{https://doi.org/10.1090/proc/12880}{Proc. Amer. Math. Soc. \textbf{144} (2016), no.~6, 2291--2299}.

\bibitem{Wald81} M. Waldschmidt,
\href{https://webusers.imj-prg.fr/~michel.waldschmidt/articles/pdf/PPN356556735_0063__0_0.pdf}{\emph{Transcendance et exponentielles en plusieurs variables}},
Invent.\ Math.\ \textbf{63} (1981), 97--127.

\bibitem{WangGW} S. Wang,
\href{https://arxiv.org/pdf/1401.0389v1}{\emph{Grunwald--Wang theorem, an effective version}},
arXiv:1401.0389v1 (2014). \href{https://doi.org/10.1007/s11425-015-4977-5}{Sci. China Math. \textbf{58} (2015), no.~8, 1589--1606}.

\bibitem{Watt} N. Wattanawanichkul,
\href{https://arxiv.org/pdf/2504.05606v3}{\emph{A metric approach to zero-free regions for $L$-functions}},
arXiv:2504.05606v3 (2026). \href{https://doi.org/10.1007/s40879-026-00913-5}{Eur. J. Math. \textbf{12} (2026), no.~3, Paper No.~30}.

\bibitem{Wed} T. Wedhorn,
\href{https://arxiv.org/pdf/math/0011210v2}{\emph{The local Langlands correspondence for $\GL(n)$ over $p$-adic fields}},
Trieste lectures (2000), arXiv:math/0011210v2.

\bibitem{Wong} P.-J. Wong,
\href{https://www-math.nsysu.edu.tw/~pjwong/stuff/Tensor_Product.pdf}{\emph{Base change, tensor product and the Birch--Swinnerton-Dyer conjecture}},
J. Ramanujan Math. Soc. \textbf{33} (2018), 99--109.

\end{thebibliography}
\endgroup
\end{document}